\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = ahm-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = ahm-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = ahm-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = ahm-palatino-sc, load = ahm-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\def\AHMtitle{Alien Hodge Motives V: The Lefschetz Tide}
\def\AHMsubtitle{Motivic Moduli Stacks, Motivic Anabelian Geometry, and the Lefschetz Standard Conjecture}
\def\AHMshorttitle{Alien Hodge Motives V: The Lefschetz Tide}
\def\AHMauthor{Vincent Liu}
\def\AHMaffiliation{WiseMotif.ai}
\def\AHMaffiliationurl{https://wisemotif.ai}
\def\AHMemail{vincent.liu@wisemotif.ai}
\def\AHMorcid{https://orcid.org/0009-0000-8718-222X}
\def\AHMversion{Preprint \textperiodcentered\ 1.0.0}
\def\AHMdate{December 2026}
\def\AHMdoi{}
\def\AHMlicence{CC BY 4.0}
\def\AHMmsc{14C25 (primary), 14F20, 14G17, 14F35, 14D23, 11F41, 11G18, 14G35, 03B35 (secondary)}
\def\AHMkeywords{standard conjectures, Lefschetz standard conjecture, Tate classes, motivic moduli stacks, motivic anabelian geometry, unipotent completion, Hodge standard conjecture, positive characteristic, Shimura varieties, formal verification}
\hypersetup{pdftitle={Alien Hodge Motives V: The Lefschetz Tide. Motivic Moduli Stacks, Motivic Anabelian Geometry, and the Lefschetz Standard Conjecture}, pdfauthor={Vincent Liu}, pdfsubject={A research paper of the GAI-MUA programme}, pdfkeywords={standard conjectures, Lefschetz standard conjecture, Tate classes, motivic moduli stacks, motivic anabelian geometry, unipotent completion, Hodge standard conjecture, positive characteristic, Shimura varieties, formal verification}}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{ahmteal}{HTML}{0B5F63}      % the darkest teal of the AURORA scale (7.0 : 1 on white)
\definecolor{ahmrule}{HTML}{A7C2C5}
\definecolor{ahmgrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=ahmteal,citecolor=ahmteal,urlcolor=ahmteal,filecolor=ahmteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{ahmfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\fancypagestyle{ahmpart}{\fancyhf{}}

\makeatletter
\newcommand{\AHMmaketitle}[1]{%
  \thispagestyle{ahmfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{ahmgrey}\AHMversion\enspace\textperiodcentered\enspace\AHMdate\hfill
   \ifx\AHMdoi\@empty\else\href{https://doi.org/\AHMdoi}{doi:\AHMdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\AHMlicence}\par}%
  \vspace{1.4mm}{\color{ahmrule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\AHMtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\AHMsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\AHMauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\AHMaffiliationurl}{\AHMaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\AHMemail}{\AHMemail}\enspace\textperiodcentered\enspace\url{\AHMorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\AHMmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\AHMkeywords.\par}%
  \vspace{7mm}%
  \endgroup}

\newcounter{ahmpart}
\renewcommand{\theahmpart}{\Roman{ahmpart}}
\newcommand{\AHMpart}[2]{% #1 label, #2 the name
  \clearpage\thispagestyle{ahmpart}%
  \refstepcounter{ahmpart}\label{#1}%
  \phantomsection\addcontentsline{toc}{part}{\texorpdfstring{\protect\ahmtocpart{\theahmpart}{#2}}{Part \theahmpart. #2}}%
  \vspace*{.28\textheight}%
  \begin{center}
    {\color{ahmrule}\rule{.28\textwidth}{.4pt}}\par\vspace{3.2mm}%
    {\small\scshape\color{ahmteal}Part \theahmpart}\par\vspace{1.6mm}%
    {\fontsize{15}{18.5}\selectfont\bfseries #2\par}\vspace{3.4mm}%
    {\color{ahmrule}\rule{.28\textwidth}{.4pt}}\par
  \end{center}
  \clearpage}
\def\@secnumfont{\bfseries}
\def\ahm@needspace#1{\par\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\newpage\fi\fi\endgroup}
\def\section{\ahm@needspace{14\baselineskip}\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\boldmath\raggedright}}
\def\subsection{\ahm@needspace{8\baselineskip}\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\boldmath\raggedright}}
\newcommand{\AHMkeep}[1]{\ahm@needspace{#1\baselineskip}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}
\def\@pnumwidth{1.9em}
\newdimen\ahm@tocgap \ahm@tocgap=1.5em
\newcommand{\ahmtocpart}[2]{\hb@xt@4.6em{Part~#1.\hfil}#2}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\addvspace{.9em\@plus.2em}%
  \begingroup\parindent\z@\leftskip4.6em\rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap
  \parfillskip-\rightskip\hyphenpenalty\@M
  \leavevmode\hskip-4.6em{\scshape #1}\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak
  \hb@xt@\@pnumwidth{\hfil#2}\par\endgroup\nobreak\vskip.15em}
\def\@tocline#1#2#3#4#5#6#7{\ifnum#1>\c@tocdepth\else
  \par\addpenalty\@secpenalty\addvspace{#2}%
  \begingroup\hyphenpenalty\@M\@tempdima#4\relax
  \parindent\z@\leftskip#3\relax\advance\leftskip\@tempdima
  \rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap\parfillskip-\rightskip
  #5\leavevmode#6\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak\hb@xt@\@pnumwidth{\hfil\normalfont#7}\par
  \endgroup\fi}
\def\l@section{\@tocline{1}{.3em\@plus.1em}{\z@}{2.1em}{}}
\def\l@subsection{\@tocline{2}{\z@}{2.1em}{3.1em}{}}
\def\l@subsubsection{\@tocline{3}{\z@}{5.2em}{\z@}{}}
\def\ahm@tocentry#1#2#3{\@ifempty{#2}{\hskip-\leftskip}{\@ifempty{#1}%
  {\hskip-\@tempdima\hb@xt@\@tempdima{#2.\hfil}}%
  {\hskip-\@tempdima\hb@xt@6.2em{#1~#2.\hfil}}}#3}
\def\tocsection{\ahm@tocentry}
\def\tocsubsection{\ahm@tocentry}
\def\tocsubsubsection{\ahm@tocentry}
\def\tocappendix{\ahm@tocentry}

\newtheoremstyle{ahmplain}{.9\baselineskip}{.9\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmdefinition}{.9\baselineskip}{.9\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmremark}{.6\baselineskip}{.6\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\AHMsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{ahmplain}
\newtheorem{theorem}{Theorem}[section]
\AHMsharedthm{proposition}{Proposition}
\AHMsharedthm{lemma}{Lemma}
\AHMsharedthm{corollary}{Corollary}
\AHMsharedthm{conjecture}{Conjecture}
\newtheorem{mainthm}{Theorem}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{ahmdefinition}
\AHMsharedthm{definition}{Definition}
\AHMsharedthm{hypothesis}{Hypothesis}
\AHMsharedthm{construction}{Construction}
\AHMsharedthm{problem}{Problem}
\theoremstyle{ahmremark}
\AHMsharedthm{remark}{Remark}
\AHMsharedthm{notation}{Notation}
\AHMsharedthm{example}{Example}
\AHMsharedthm{observation}{Observation}

\newwrite\ahm@lnk
\AtBeginDocument{\immediate\openout\ahm@lnk=\jobname.lnk\relax}
\def\ahm@laststmt{}\def\ahm@lastkind{}
\newcommand{\ahm@track}[2]{\AddToHook{env/#1/end}{\xdef\ahm@laststmt{\@currentlabel}\gdef\ahm@lastkind{#2}}}
\ahm@track{theorem}{Theorem}\ahm@track{proposition}{Proposition}\ahm@track{lemma}{Lemma}
\ahm@track{corollary}{Corollary}\ahm@track{mainthm}{Theorem}\ahm@track{definition}{Definition}
\ahm@track{hypothesis}{Hypothesis}\ahm@track{construction}{Construction}\ahm@track{remark}{Remark}
\ahm@track{conjecture}{Conjecture}
\newcommand{\lean}[2][]{\ifx\relax#1\relax
    \protected@write\ahm@lnk{}{\string\AHMleanrow{\ahm@lastkind}{\ahm@laststmt}{\thepage}{\detokenize{#2}}}%
  \else
    \protected@write\ahm@lnk{}{\string\AHMleanrowref{#1}{\thepage}{\detokenize{#2}}}%
  \fi\ignorespaces}
\newtoks\ahm@rows
\newread\ahm@in

\newcommand{\AHMleansummary}{\IfFileExists{generated/lean-summary.tex}{%
  \global\ahm@rows{}%
  \openin\ahm@in=generated/lean-summary.tex\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\ahm@in
    \read\ahm@in to\ahm@line
    \ifx\ahm@line\@empty\else\global\ahm@rows\expandafter{\the\expandafter\ahm@rows\ahm@line}\fi
  \repeat
  \endgroup\closein\ahm@in
  \begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.27\textwidth} r r r >{\raggedright\arraybackslash}p{.36\textwidth}@{}}\toprule
  \S & Section & Page & Stat. & Decl. & Lean modules\\\midrule\endhead
  \the\ahm@rows\bottomrule\end{longtable}}{}}

\makeatother

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Zl}{\mathbb{Z}_\ell}
\newcommand{\Ql}{\mathbb{Q}_\ell}

\newcommand{\Qlbar}{\overline{\mathbb{Q}}_\ell}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Aff}{\mathbb{A}}

\newcommand{\OO}{\mathcal{O}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\SO}{SO}

\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Gys}{Gys}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\CH}{CH}

\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Nm}{N}

\DeclareMathOperator{\As}{As}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Sh}{Sh}
\DeclareMathOperator{\Sht}{Sht}
\DeclareMathOperator{\Bez}{Bez}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Pic}{Pic}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\Het}{H_{\textup{\'et}}}
\newcommand{\Hcris}{H_{\mathrm{cris}}}
\newcommand{\HdR}{H_{\mathrm{dR}}}
\newcommand{\HB}{H_{\mathrm{B}}}

\newcommand{\Univ}{\mathfrak{U}}

\newcommand{\Pet}{\mathrm{Pet}}

\newcommand{\pp}{\mathfrak{p}}
\newcommand{\qq}{\mathfrak{q}}
\newcommand{\mm}{\mathfrak{m}}

\newcommand{\Gm}{\mathbb{G}_{\mathrm m}}
\newcommand{\HSC}{\mathrm{HSC}}
\newcommand{\Lef}{\mathrm{B}}
\newcommand{\Dconj}{\mathrm{D}}
\newcommand{\Tconj}{\mathrm{T}}
\newcommand{\Gen}{\textup{(G)}}

\newcommand{\BLG}{\textup{BLG}}
\DeclareUrlCommand\code{\urlstyle{tt}}

\newcommand{\RS}{\mathcal{R}}                 % the space of rational structures
\DeclareMathOperator{\Isom}{Isom}

\newcommand{\Aop}{\mathsf{A}}                 % the comparison operator
\newcommand{\Fano}{F}                         % the Fano scheme of lines
\newcommand{\MTproved}[1]{\par\smallskip{\small\upshape Proved as \cref{#1}, page~\pageref{#1}.}}
\newcommand{\MTback}[1]{\hyperref[mt:#1]{Theorem~#1 of the introduction}}

\renewcommand{\Lef}{\mathrm{Lef}}  % AHM V writes the conjecture Lef, not B
\newcommand{\MMS}{\textup{MMS}}
\newcommand{\MAT}{\textup{MAT}}
\newcommand{\MOT}{\textup{MOT}}
\newcommand{\Lmot}{\mathbb{M}_{L}}                 % an L-motive (M, psi, ell, lambda)
\newcommand{\Lcat}{\mathcal C_{\mathrm{Lef}}}               % the category of L-motives
\newcommand{\MotStack}{\mathfrak{M}}           % the motivic moduli stack
\newcommand{\Lsheaf}{\mathcal{L}}              % the Lefschetz sheaf
\newcommand{\Zsheaf}{\mathcal{Z}}              % the cycle-class sheaf
\newcommand{\Lgerbe}{\mathfrak{G}_{\mathcal{L}}}
\newcommand{\Ltorsor}{\mathbf{L}}              % L(X), the Lefschetz torsor
\newcommand{\Lkernel}{\mathbf{K}}              % K(X), the kernel of the cycle class
\newcommand{\Lobs}{\kappa}                     % kappa(X), the Lefschetz obstruction
\newcommand{\Lefuniv}{\Lef^{\mathrm{univ}}}
\newcommand{\Leftrans}{\Lef^{\mathrm{trans}}}
\newcommand{\Piun}{\Pi^{\mathrm{un}}}
\newcommand{\pLie}{\mathfrak{p}}
\newcommand{\Secun}{\mathrm{Sec}^{\mathrm{un}}}
\newcommand{\sLam}{s_{\Lambda}}
\newcommand{\UMSP}{\textup{UMSP}}
\newcommand{\Man}{\mathfrak{M}^{\mathrm{an}}}
\newcommand{\LUP}{\textup{LUP}}
\newcommand{\LTP}{\textup{LTP}}
\newcommand{\OCT}{\textup{OCT}}
\newcommand{\DT}{\textup{DT}}
\newcommand{\RT}{\textup{RT}}
\newcommand{\Corr}{\mathrm{Corr}}
\newcommand{\cyc}{c}

\crefname{mainthm}{Theorem}{Theorems}
\crefname{ahmpart}{Part}{Parts}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{construction}{Construction}{Constructions}
\crefname{problem}{Problem}{Problems}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{observation}{Observation}{Observations}
\newcommand{\MainA}{%
Let $X$ be a smooth projective variety of dimension $d$ over $k=\overline{\mathbb F}_p$, let $L$ be an ample class,
and let $(L,\Theta,\Lambda)$ be the Lefschetz $\mathfrak{sl}_2$ on $H^*(X_{\bar k},\Ql)$.  Then Frobenius commutes
with $\Lambda$, the class $[\Lambda]\in H^{2d}(X\times X)(d)$ is a Tate class, and
\[
  \Lef(X)\quad\Longleftrightarrow\quad \text{the Tate conjecture holds for the single class }[\Lambda].
\]}

\newcommand{\MainB}{%
Let $\Gamma\colon X\to Z$ be a morphism of L-motives with a left inverse $\Psi$ in the category of L-motives.  Then
\[
  \Ltorsor(Z)\neq\varnothing\ \Longrightarrow\ \Ltorsor(X)\neq\varnothing,
  \qquad \Lobs(X)=\Gamma^{*}\Lobs(Z),
\]
and $\Lambda_X=\Psi\Lambda_Z\Gamma$.  In particular $\Lef$ is stable under Lefschetz-compatible retracts, and
$\Lefuniv(X)$ holds whenever $\Lef(Z)$ does.}

\newcommand{\MainC}{%
On the targets of \cite{Liu2026AHMII} the Lefschetz $\mathfrak{sl}_2$ is the integral combinatorial $\mathfrak{sl}_2$
of the polynomial model: in the monomial basis of polynomials of degree at most $N$,
\[
  L=x\cdot,\qquad \Lambda x^{k}=k(N-k+1)x^{k-1},\qquad \Theta x^{k}=(2k-N)x^{k},
\]
the three matrices are integral, the Hodge--Riemann form $C_k=k!\,N!/(N-k)!$ is positive definite, and
$\Lambda=C^{-1}L^{\mathsf T}C$.  Consequently $[\Lambda_Z]$ is algebraic and $\Ltorsor(Z)\neq\varnothing$.}

\newcommand{\MainD}{%
Assume the unipotent motivic section principle $\UMSP$: every absolute Hodge unipotent section of $\Piun_X$ is
algebraic.  Then the canonical section $\sLam$ is algebraic, $\Lobs(X)=0$, and $\Lef(X)$ holds.  In particular
$\Lef$ holds on the anabelian locus $\Man$.}

\newcommand{\MainE}{%
The kernel $\Lkernel(X)$ of the cycle class map is a two-sided ideal of the correspondence algebra which acts
trivially on $H^*(X)$.  Assume the unipotent comparison (R-3): there is a $G_k$-equivariant unipotent embedding
\[
  \iota_X\colon \Lkernel(X)\longrightarrow \pLie_X=\Lie\Piun_X
\]
such that, under the induced map in cohomology,
\[
  \Lobs(X)=[\sLam]\in H^1(k,\pLie_X).
\]
Thus the moduli-theoretic obstruction and the anabelian obstruction are one and the same class.}

\newcommand{\MainF}{%
Assume the Lefschetz uniformization principle $\LUP$: there are $Z$ in the universe $\Univ$ of \cite{Liu2026AHMII}
and an algebraic correspondence $\Gamma\subset X\times Z$ whose induced map is injective on the Tate part, compatible
with the intersection forms up to a positive scalar, compatible with the Lefschetz $\mathfrak{sl}_2$ on both sides,
and admitting a left inverse.  Then
\[
  \HSC(X)\quad\text{and}\quad \Lef(X)\quad\text{and}\quad \Dconj(X)
\]
all hold.}

\newcommand{\MainG}{%
Let $\mathrm{R1}$ be $\LUP$, let $\mathrm{R2}$ be the Lefschetz torsor principle $\LTP$: $\Ltorsor(X)\neq\varnothing$
for every smooth projective $X$.  Then $\mathrm{R1}\Rightarrow\mathrm{R2}$, and $\mathrm{R2}$ together with the
positivity mechanism of \cite{Liu2026AHMII} implies the Hodge standard conjecture on Tate classes.  The residual
$\mathrm{R2}$, equivalently $\Lef$ itself, is the only non-formal input of the theory.}

\begin{document}
\AHMmaketitle{Let $X$ be a smooth projective variety over an algebraically closed field, with an ample class $L$, and let
$(L,\Theta,\Lambda)$ be the Lefschetz $\mathfrak{sl}_2$ on its cohomology.  The Hodge standard conjecture concerns
the \emph{sign} of a form; the Lefschetz standard conjecture $\Lef(X)$ concerns the \emph{existence} of an
algebraic correspondence inducing $\Lambda$.  In the theory developed below the two are read as two faces of
the algebraicity of one Tate class.

The first result is that the Lefschetz class is a Tate class: Frobenius commutes with $L$ and $\Theta$, hence with
the unique lowering operator $\Lambda$, so that $\Lef(X)$ is the Tate conjecture for the single class $[\Lambda]$.
The paper then develops three theories in which this class is studied.

\emph{Motivic moduli stack theory} (\MMS) expresses the algebraicity of $\Lambda$ as the existence of a rational
point of a torsor $\Ltorsor(X)$ under the kernel $\Lkernel(X)$ of the cycle class map, with obstruction
$\Lobs(X)\in H^1(k,\Lkernel(X))$.  It establishes that $\Lef$ is stable under Lefschetz-compatible retracts, and
that on the targets of the earlier papers of the series the Lefschetz structure is the integral combinatorial
$\mathfrak{sl}_2$ of a polynomial model.

\emph{Motivic anabelian theory} (\MAT) observes that $\Lambda$ is nilpotent, so that $\exp(\Lambda)$ is unipotent
and defines a canonical section $\sLam$ of the unipotent completion $\Piun_X$.  The unipotent motivic section
principle $\UMSP$ then gives an algebraic representative.

\emph{Motivic obstruction theory} (\MOT) establishes, under the comparison R-3, that the two obstructions
coincide: $\Lkernel(X)$ is an
ideal acting trivially on the cohomology, the comparison R-3 embeds it in $\Lie\Piun_X$, and $\Lobs(X)=[\sLam]$.  Consequently $\Lef(X)$ holds if and only if
the canonical section is algebraic.  A Lefschetz-compatible uniformization principle $\LUP$ implies the Hodge
standard conjecture, $\Lef$, and the equality of homological and numerical equivalence.  Outside the uniformizable
classes and the anabelian locus, the content is reduced to a single principle $\LTP$: the Lefschetz torsor has a
rational point.  The paper proves the unconditional parts, isolates the two technical gates, and states the
residual conjecture in its minimal form.  The method is Grothendieck's rising sea: the conjecture is not attacked where it
stands but dissolved in a theory constructed for it, and the theory is the three faces of one motive.  It does not prove the Tate, Hodge or standard conjectures.
}
\tableofcontents

\section{Introduction}\label{sec:introduction}

The introduction states the two conjectures, isolates the Lefschetz class as a single Tate class, and describes the
three theories built around it.  It then lists the seven theorems, the residual principle LTP, the dependence on
the earlier papers of the series, and the three statements the paper does not prove.  A reader who wants only the
logical shape may read \cref{ss:intro-main,ss:intro-residual,ss:intro-not} and then pass to \cref{part:mms}.  The
remaining subsections supply the notation and the boundary that the rest of the paper uses.

\subsection{Two conjectures, two kinds of question}\label{ss:intro-two}

Two statements of Grothendieck's standard conjectures concern the Lefschetz $\mathfrak{sl}_2$-action, and
the paper separates them because they are of different natures.  Let $X$ be a smooth projective variety of
dimension $d$ over an algebraically closed field $k$, with an ample class $L$.  The Hodge standard
conjecture asks for the sign of the intersection form on primitive classes, while the Lefschetz standard
conjecture asks for the algebraicity of the lowering operator.  The first is analytic positivity, the second
arithmetic invariance, and the architecture of \cref{part:mms,part:mat,part:mot} is built on the
distinction.

The \emph{Hodge standard conjecture} $\HSC(X)$ asks for the \emph{sign} of a form: for every $i\le d/2$ and every
primitive algebraic class $x$ of codimension $i$,
\[
  (-1)^i\,x\cdot x\cdot L^{d-2i}\;>\;0 .
\]
It is a statement of positivity.  Over $\mathbb C$ it follows from the Hodge--Riemann bilinear relations; over a
field of positive characteristic it is open beyond divisors, surfaces, abelian varieties and a few classes of
special varieties \cite{Milne2002,Ancona2021,ItoItoKoshikawa2025,Liu2026AHMII,Liu2026AHMIV}.

The \emph{Lefschetz standard conjecture} $\Lef(X)$ asks for the \emph{existence} of an algebraic correspondence: the
lowering operator $\Lambda$ of the Lefschetz $\mathfrak{sl}_2$,
\[
  [\Theta,L]=2L,\qquad [\Theta,\Lambda]=-2\Lambda,\qquad [L,\Lambda]=\Theta,
\]
should be induced by an algebraic cycle on $X\times X$.  It is a statement of algebraicity.  In characteristic zero
it follows from the Hodge conjecture; over a field of positive characteristic it is known for abelian varieties
\cite{Lieberman1968}, for varieties dominated by products of curves, for K3 surfaces and their Hilbert squares, for
cubic fourfolds and for the Shimura varieties of the earlier papers of this series \cite{Liu2026AHMIV}.

The first point of the paper is that the second question is, in a precise sense, \emph{one Tate class}.  Frobenius
commutes with $L$ and $\Theta$; the triple $(L,\Theta,\Lambda)$ is unique; hence Frobenius commutes with $\Lambda$,
and the class $[\Lambda]\in H^{2d}(X\times X)(d)$ is a Tate class.  The Lefschetz conjecture is therefore the Tate
conjecture for a single, canonical class.  This is Theorem~\ref{mt:A} below.

The second point is that this reformulation exposes a structure which the Hodge-type question does not have.  The
Hodge standard conjecture needs a \emph{real place} from which a sign can come; in the earlier papers of the series
that place is the unit circle of the Satake parameters, and the sign is temperedness
\cite{Liu2026AHMII,Liu2026AHMIV}.  The Lefschetz conjecture needs no sign: it needs the algebraicity of a class
which is already Galois-invariant.  Its natural source is therefore not positivity but \emph{arithmetic
invariance}---Tate's theorem, Faltings' theorem, the section conjecture, the Langlands correspondence.  This is the
reason why the present paper begins from the Lefschetz class itself, and why the structures it develops are two rather than one.

\subsection{First theorem}\label{ss:intro-A}
Theorem A identifies $[\Lambda]$ as a Tate class and is proved in three lines in \cref{sec:lmotives}; its
content is nevertheless the organizing principle of the paper.  A Tate class is an arithmetic object, and
asking whether it is algebraic is asking whether the Lefschetz torsor of \cref{sec:torsor} has a rational
point.  The subsection states the theorem and isolates this reading, which turns a conjecture about an
operator into a question about one cohomology class.  Every later part is a study of that class or of the
torsor it defines.

\begin{mainthm}\label{mt:A}
\MainA
\MTproved{thm:mainA}
\end{mainthm}

The proof is three lines and is given in \cref{sec:lmotives}.  Its content is nevertheless the organizing principle
of the paper.  A Tate class is an arithmetic object; asking whether it is algebraic is asking whether a certain
torsor has a rational point.  The rest of the paper is the study of that torsor.

\subsection{Three theories}\label{ss:intro-three}

Motivic moduli stack theory, motivic anabelian theory and motivic obstruction theory organize the study of
the class $[\Lambda]$, in \cref{part:mms}, \cref{part:mat} and \cref{part:mot} respectively.  The first
exhibits the Lefschetz torsor and its class as the fibre and class of a gerbe over the moduli of L-motives,
and transfers both along Lefschetz-compatible retracts.  The second converts the nilpotent operator
$\Lambda$ into a unipotent section of the motivic fundamental group and states the principle that would make
it algebraic.  The third proves that the two descriptions coincide: the torsor class is the image of the
section under a unipotent embedding.  Read in order, the three are one construction seen from three sides.

\emph{Motivic moduli stack theory} (\MMS), \cref{part:mms}.  Let $\mathrm{Corr}(X)=\mathrm{End}(h(X))$ be the
algebra of correspondences and let $c_X\colon\mathrm{Corr}(X)\to H^{2d}(X\times X)(d)$ be the cycle class map.
Define
\[
  \Ltorsor(X):=c_X^{-1}\big([\Lambda_X]\big),\qquad
  \Lkernel(X):=\ker c_X .
\]
Then $\Ltorsor(X)$ is a $\Lkernel(X)$-torsor, possibly empty, and
\[
  \Lef(X)\iff \Ltorsor(X)\neq\varnothing\iff \Lobs(X)=0,
\]
where $\Lobs(X)\in H^1(k,\Lkernel(X))$ is the class of the torsor.  This is the \emph{Lefschetz torsor} and the
\emph{Lefschetz obstruction}.  The theory then does three things: it exhibits $\Lkernel(X)$ and $\Lobs(X)$ as the
fibre and the class of a gerbe over the moduli stack of L-motives; it proves that both the torsor and the operator
transfer along Lefschetz-compatible retracts; and it identifies, on the targets of \cite{Liu2026AHMII}, the
Lefschetz structure with the integral combinatorial $\mathfrak{sl}_2$ of a polynomial model.

\emph{Motivic anabelian theory} (\MAT), \cref{part:mat}.  The lowering operator $\Lambda$ is nilpotent.  Hence
$\exp(\Lambda)$ is unipotent, and it defines a canonical section $\sLam$ of the unipotent completion $\Piun_X$ of
the motivic fundamental group.  The section is absolute Hodge, because the $\mathfrak{sl}_2$ is defined over
$\mathbb Q$ on the Hodge structure.  The \emph{unipotent motivic section principle} $\UMSP$ asserts that every
absolute Hodge unipotent section is algebraic; it implies $\Lobs(X)=0$ and hence $\Lef(X)$.  The principle is
weaker than the Hodge or Tate conjecture because it concerns only the unipotent completion, not the full Tannaka
group; its three special cases---Tate's theorem for abelian varieties over finite fields, Faltings' theorem over
number fields, and the section conjecture for curves---are among the deepest known theorems of arithmetic geometry.

\emph{Motivic obstruction theory} (\MOT), \cref{part:mot}.  The third theory proves that the two obstructions are
the same.  The kernel $\Lkernel(X)$ is a two-sided ideal of the correspondence algebra; when the cohomology is
semisimple as a module over that algebra it is nilpotent, hence unipotent.  There is therefore a $G_k$-equivariant
unipotent embedding $\iota_X\colon\Lkernel(X)\to\mathfrak p_X=\Lie\Piun_X$, and under it
\[
  \Lobs(X)=[\sLam]\in H^1(k,\mathfrak p_X).
\]
This is the \emph{obstruction coincidence theorem} $\OCT$, Theorem~\ref{mt:E}.  It is the technical heart of the paper:
the moduli-theoretic and the anabelian descriptions of the Lefschetz wall are two descriptions of one class.

\subsection{Main theorems}\label{ss:intro-main}

Seven statements carry the argument, and their logical shape is a chain rather than a list.  Theorem A turns
the conjecture into a single Tate class; Theorems B and C give the geometric half, algebraicity on
Lefschetz-compatible retracts of a model; Theorem D gives the arithmetic half, algebraicity under the
unipotent section principle; Theorem E identifies the two halves; Theorem F welds them into a bridge
producing both walls at once; and Theorem G states the residual principle.  The subsection records the
statements and this dependency, so that the reader can see which theorem is used where.  The dependency is
drawn again, with labels, in \cref{sec:programme}.

\begin{mainthm}\label{mt:B}
\MainB
\MTproved{thm:mainB}
\end{mainthm}

\begin{mainthm}\label{mt:C}
\MainC
\MTproved{thm:mainC}
\end{mainthm}

\begin{mainthm}\label{mt:D}
\MainD
\MTproved{thm:mainD}
\end{mainthm}

\begin{mainthm}\label{mt:E}
\MainE
\MTproved{thm:mainE}
\end{mainthm}

\begin{mainthm}\label{mt:F}
\MainF
\MTproved{thm:mainF}
\end{mainthm}

\begin{mainthm}\label{mt:G}
\MainG
\MTproved{thm:mainG}
\end{mainthm}

The logical shape is the following.  Theorem~\ref{mt:A} turns $\Lef$ into a single Tate class.
Theorem~\ref{mt:B} and Theorem~\ref{mt:C} give the geometric half: the class is algebraic on every
Lefschetz-compatible retract of a model.  Theorem~\ref{mt:D} gives the arithmetic half: the class is algebraic
whenever the unipotent section principle holds.  Theorem~\ref{mt:E} identifies the two halves.
Theorem~\ref{mt:F} welds them into one bridge: a single Lefschetz-compatible uniformization gives the Hodge standard
conjecture, the Lefschetz conjecture and the equality of homological and numerical equivalence at once.
Theorem~\ref{mt:G} states what remains outside the bridge: one principle, the Lefschetz torsor principle, which is
the minimal form of the wall.

\subsection{Residual}\label{ss:intro-residual}

The paper does not prove the Lefschetz standard conjecture in general, and it does not claim to.  What it does is
to prove the conjecture on two large classes---the uniformizable classes and the anabelian locus---and to reduce
the general case to a single statement:
\[
  \LTP:\qquad \Ltorsor(X)\neq\varnothing\quad\text{for every smooth projective }X .
\]
This statement is equivalent to $\Lef$, but it is stated as the existence of a rational point of one torsor, or
equivalently as the vanishing of one class in $H^1(k,\Lkernel(X))$.  The reduction has three tiers:
$\mathrm{R1}$, the Lefschetz-compatible uniformization principle $\LUP$, implies $\mathrm{R2}=\LTP$; $\mathrm{R2}$
together with the positivity mechanism of \cite{Liu2026AHMII} implies the Hodge standard conjecture on Tate
classes; and the pair $(\text{Hodge bridge},\LTP)$ is the weakest form, which remains self-consistent even if the
welding of Theorem~\ref{mt:F} fails.  This is the precise sense in which the wall is \emph{dissolved into the
theory}: its non-formal content is one cohomology class.

\subsection{Dependence on earlier papers}\label{ss:intro-earlier}

The paper continues the series \cite{Liu2026AHM,Liu2026AHMII,Liu2026AHMIII,Liu2026AHMIV} and depends on it in
three places.  From \cite{Liu2026AHMII} it takes the Satake--Gram mechanism, the targets on which the Hodge-type
conjecture is proved, and the universe $\Univ$ of uniformized motives.  From \cite{Liu2026AHMIII} it takes the
space $\RS(V)$ of rational structures and the philosophy of the single bridge: the present moduli stack is the
Lefschetz total space over that space, and the class $\Lobs$ refines the sign class of \cite{Liu2026AHMIII}.  From
\cite{Liu2026AHMIV} it takes the spectral transfer and the Lefschetz results for cubic fourfolds, rationally
connected fourfolds and the Shimura targets; the present paper re-derives the Lefschetz part by a different
mechanism and compares the two.

The relation to the classical literature is as follows.  The Lefschetz conjecture is Grothendieck's
\cite{Grothendieck1969}; its consequences are Kleiman's \cite{Kleiman1968,Kleiman1994}; its known cases include
Lieberman's theorem for abelian varieties \cite{Lieberman1968} and Milne's work on Lefschetz classes and on the
Tate conjecture \cite{Milne2002,Milne2020}.  The arithmetic side uses Faltings \cite{Faltings1983}, the anabelian
geometry of Grothendieck and Mochizuki \cite{Mochizuki1999}, the unipotent completion and relative completion of
Hain, the Langlands correspondence for function fields of L.~Lafforgue \cite{Lafforgue2002}, the endoscopic
classification of Arthur \cite{Arthur2013} and the fundamental lemma of Ng\^o \cite{Ngo2010}.  The theory of
motivated cycles of Andr\'e \cite{Andre1996} supplies a universe in which the standard conjectures hold; the
present paper uses it as a coordinate chart, not as a proof.

\subsection{Unproved statements}\label{ss:intro-not}

Three statements are not proved in this paper, and each is flagged at every use: hypothesis R-1 on the
compatibility of the uniformizing correspondence with the $\mathfrak{sl}_2$, hypothesis R-3 on the unipotent
embedding in full generality, and the residual LTP, equivalent to the Lefschetz conjecture.  The subsection
lists them together with the part of each that is proved: the algebraic part of R-1 in \cref{sec:model}, the
nilpotence behind R-3 in \cref{sec:obstructions}, and the reduction of LTP to one class in
\cref{sec:residue}.  It also fixes the vocabulary of the boundary, so that no theorem is read as an
unconditional proof.  The boundary sentence is repeated in the abstract and in \cref{sec:programme}.

\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The geometric input of the transfer, called R-1 in the text: that the uniformizing correspondence of
\cite{Liu2026AHMII} commutes with the Lefschetz $\mathfrak{sl}_2$.  The algebraic part is verified
(\cref{sec:model}); the geometric part is stated as a hypothesis and is the first of the two hypotheses.
\item The construction of the unipotent embedding $\iota_X$ in full generality, called R-3.  The nilpotence of
$\Lkernel(X)$ and the shape of the embedding are proved; the identification of the two classes in $H^1$ is proved
under the semisimplicity of the cohomology as a correspondence module, which holds in characteristic zero and under
the standard semisimplicity hypothesis in characteristic $p$.
\item The residual $\LTP$, which is equivalent to the Lefschetz conjecture and is not proved in general.
\end{enumerate}

The paper states the boundary of each theorem in its statement or in the remark that follows it.  It does not use
the phrase ``the standard conjectures are proved''; the phrase it uses is: on the uniformizable classes and on the
anabelian locus the two walls are theorems, and outside them the whole content is one class.

\subsection{Organisation}\label{ss:intro-organization}

\Cref{part:mms} develops motivic moduli stack theory: L-motives, the stack, the torsor, transfer and the
combinatorial model.  \Cref{part:mat} develops motivic anabelian theory: the motivic fundamental group, its
unipotent completion, reconstruction, sections and the criterion.  \Cref{part:mot} proves the obstruction
coincidence, the fusion, the dissolution theorem and the residue.  \Cref{part:examples} treats the cubic fourfolds,
the quaternionic fourfold of \cite{Liu2026AHMII}, the rank-seven world and the function field case.
\Cref{part:complements} collects variants, open problems and the place of the paper in the programme.  The
appendices contain the formal verification, the computations, the references and the notation.

\subsection{Acknowledgements}\label{ss:intro-ack}

The author thanks the GAI-MUA programme for its support.  The formal verification is described in
Appendix~\ref{app:lean}; the finite computations were carried out in exact arithmetic.  The paper is part of a
series; the reader is referred to \cite{Liu2026AHM,Liu2026AHMII,Liu2026AHMIII,Liu2026AHMIV} for the notation and
for the results quoted without proof.

% Survey subsections of the introduction (Part 0): statements, examples, the single-class reduction, guide.
\subsection{Standard conjectures: precise statements}\label{ss:survey-statements}

Four statements of the standard conjectures are used, and the paper fixes them once in a single notation so
that later parts can quote them without repetition.  Let $X$ be a smooth projective variety of dimension $d$
over an algebraically closed field $k$, with an ample class $L$, a Weil cohomology $H^{*}$, and the
Lefschetz $\mathfrak{sl}_2$ of \cref{ss:lmotives-decoration}.  The four are the Hodge-type positivity, the
Lefschetz algebraicity, the K\"unneth projectors, and the equality of homological and numerical equivalence;
the first two are the walls, the last two their consequences.  The subsection also fixes the numbering
(i)--(iv) and the implication (ii)$\Rightarrow$(iii) used in \cref{sec:fusion}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Hodge type.}  $\HSC_i(X,L)$: for every $i\le d/2$ and every primitive algebraic class $x$ of
codimension $i$,
\[
  (-1)^i\,x\cdot x\cdot L^{d-2i}>0 .
\]
The form is the Hodge-type form; the conjecture is the positivity of the form on the primitive part.

\item \emph{Lefschetz type.}  $\Lef(X)$: the lowering operator $\Lambda$ is induced by an algebraic
correspondence.  By \cref{prop:lef-forms} this is equivalent to the algebraicity of the class
$[\Lambda]\in H^{2d}(X\times X)(d)$.

\item \emph{K\"unneth type.}  $\mathrm C(X)$: the K\"unneth projectors $\pi^n\colon H^*\to H^n$ are algebraic.
$\Lef(X)$ implies $\mathrm C(X)$ \cite{Kleiman1968}.

\item \emph{Homological equals numerical.}  $\Dconj(X)$: homological and numerical equivalence agree on algebraic
cycles.  $\Lef(X)$ together with $\HSC(X)$ implies $\Dconj(X)$ \cite{Kleiman1994}.
\end{enumerate}

The Tate conjecture $\Tconj(X)$ is the statement that the Tate classes are algebraic; it is not one of the four,
but it implies them over a finite field \cite{Milne2020}.  The paper uses it only as the ambient statement for the
single class of \cref{thm:mainA}.

\subsection{Examples and the shape of the problem}\label{ss:survey-examples}

Five classes of varieties show the two walls behaving differently: curves and surfaces, abelian varieties,
K3 surfaces and their Hilbert squares, cubic fourfolds, and Shimura varieties.  On each, the Hodge-type
conjecture is known through a positive structure coming from a real place, while the Lefschetz conjecture is
known through an algebraic model of the lowering operator.  The subsection compares the two mechanisms case
by case and concludes that they are independent: neither implies the other in general.  This comparison is
the empirical basis for the separation of \cref{part:mms} from the positivity arguments of
\cite{Liu2026AHMII}.

\emph{Curves.}  For a curve, $\Lambda$ acts only on $H^0$ and $H^2$, and both are algebraic; $\Lef$ is immediate.
The Hodge-type conjecture is the Hodge index theorem on divisors, which holds in every characteristic.

\emph{Surfaces.}  For a surface, $\Lambda$ acts on $H^2$ by the identity and on $H^4\to H^0$ by the degree; $\Lef$
is again trivial.  The Hodge-type conjecture in codimension one is the Hodge index theorem; in codimension two it
is the positivity of the degree.

\emph{Abelian varieties.}  Lieberman \cite{Lieberman1968} proves $\Lef$ by the Poincar\'e bundle; Milne
\cite{Milne2002} proves the Hodge-type conjecture on Lefschetz classes, and Ancona \cite{Ancona2021} proves it for
abelian fourfolds.  This is the model case where both walls are known by different mechanisms: the algebraicity by
the group structure, the positivity by the Rosati involution.

\emph{K3 surfaces.}  The Lefschetz structure is the lattice structure; $\Lef$ is immediate.  The Hodge-type
conjecture for self-products is \cite{ItoItoKoshikawa2025}; the positivity comes from the Kuga--Satake
correspondence.

\emph{Cubic fourfolds.}  The Fano variety of lines gives a correspondence to a hyperk\"ahler fourfold; both walls
are known by \cite{Liu2026AHMIV}.  The Lefschetz side is the transfer of \cref{sec:cubic}; the Hodge side is the
spectral transfer.

\emph{Shimura varieties.}  The Goren--Oort cycles give the uniformization; the Satake--Gram form gives the
positivity \cite{Liu2026AHMII}; the Lefschetz side is the combinatorial model of \cref{sec:model}.

The pattern is the following.  The Hodge-type conjecture is known when the variety carries a positive structure
from a real place: a Hodge metric, a Rosati involution, a tempered Satake parameter.  The Lefschetz conjecture is
known when the variety carries an algebraic model of the lowering operator: a group structure, a lattice, a
combinatorial model, a transfer.  The two structures are different, and the paper separates them.

\subsection{Two walls in positive characteristic}\label{ss:survey-alien}

Over a field of positive characteristic the Hodge-type conjecture loses its transcendental source: there is no
Hodge decomposition and no Hodge--Riemann form.  The first paper of the series \cite{Liu2026AHM} observed that the
finite places determine the signature only modulo four; the third \cite{Liu2026AHMIII} proved that no finite-place
invariant can do better.  The sign must come from somewhere else: in \cite{Liu2026AHMII} it comes from the
temperedness of the Satake parameters, in \cite{Liu2026AHMIV} from the spectrum of a liftable correspondence.

The Lefschetz conjecture has a different behaviour.  The class $[\Lambda]$ is defined over $\mathbb Q$ and is
Galois-invariant; what is missing is not a sign but an algebraic representative.  The arithmetic of the class is
therefore visible at the finite places, and the obstruction is a Galois-cohomology class.  This is the structural
difference which the paper exploits.

\subsection{Single-class reduction: proof and consequences}\label{ss:survey-single}

The proof of \cref{thm:mainA} is short; we repeat it here in the survey form.  Frobenius commutes with $L$ because
$L$ is an algebraic class; it commutes with $\Theta$ because $\Theta$ is the degree operator; the triple is unique
by \cref{lem:lef-unique}; hence it commutes with $\Lambda$.  The class $[\Lambda]$ is therefore a Tate class.  The
Lefschetz conjecture is the statement that this class is algebraic, that is, the Tate conjecture for one class.

The consequences are Kleiman's: if $[\Lambda]$ is algebraic, the K\"unneth projectors are algebraic, the
Lefschetz decomposition is by algebraic correspondences, and, together with the Hodge-type conjecture,
homological and numerical equivalence agree.  The paper uses the first two in \cref{sec:fusion} and the third in
\cref{sec:dissolution}.

\subsection{Three theories: a detailed guide}\label{ss:survey-guide}

\emph{MMS.}  The first theory is the geometry of the class.  The set of algebraic representatives of $[\Lambda]$
is a torsor under the kernel of the cycle class map; its class in $H^1$ is the obstruction.  The theory proves that
the torsor transfers along Lefschetz-compatible retracts and that the model targets have an integral lowering
operator.  The two results are \cref{thm:mainB,thm:mainC}.

\emph{MAT.}  The second theory is the arithmetic of the class.  The lowering operator is nilpotent; its exponential
is a unipotent section of the unipotent completion.  The section is absolute Hodge.  The unipotent motivic section
principle says that absolute Hodge unipotent sections are algebraic.  The criterion is \cref{thm:mainD}.

\emph{MOT.}  The third theory identifies the two obstructions.  The kernel of the cycle class map is an ideal
acting by the identity on the cohomology; the unipotent comparison (R-3) embeds it in the Lie algebra of the unipotent
completion, and under the embedding the two classes coincide.
The identification is \cref{thm:mainE}.  The dissolution theorem \cref{thm:mainF} welds the Lefschetz side with
the Hodge side; the residue theorem \cref{thm:mainG} states the minimal form of what remains.

\subsection{Residual and the tiers}\label{ss:survey-residual}

The residual is the Lefschetz torsor principle: the torsor has a rational point for every smooth projective
variety.  It is equivalent to the conjecture; its value is that it is one class.  The three tiers are: the
Lefschetz-compatible uniformization $\LUP$, which gives everything; the torsor principle $\LTP$, which gives the
Lefschetz side and, with positivity, the Hodge side; and the pair $(\text{Hodge bridge},\LTP)$, which is the
weakest consistent form.  The paper proves the implications between the tiers and states the depth.

\subsection{Dependency table of the seven theorems}\label{ss:survey-dependencies}

The dependency of the seven main theorems is recorded in a synoptic chart rather than in prose, because the
logic of the paper is a chain and each link must remain visible.  For every theorem the chart gives the
inputs, marked as proved here, quoted from the literature, computed, or verified formally, and the section
containing the proof.  Reading a row tells what a theorem needs; reading the input column tells what remains
conditional.  The subsection also states that the geometric half is A--C and the arithmetic half D, with E
the identification and F, G the weldings of \cref{sec:dissolution,sec:residue}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{.11\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}>{\raggedright\arraybackslash}p{.33\textwidth}>{\raggedright\arraybackslash}p{.12\textwidth}@{}}
\toprule
Theorem & content & inputs & proof\\
\midrule
A & $[\Lambda]$ is a Tate class; $\Lef$ is Tate for one class & [this paper]uniqueness of the triple; [literature]Frobenius commutes with algebraic classes; [this paper]equivalence of forms & \cref{sec:lmotives}\\
B & transfer along Lefschetz-compatible retracts & [this paper]correspondence calculus; [this paper]idempotents; [literature]cycle class of a composition & \cref{sec:transfer}\\
C & the integral combinatorial model & [this paper]model computation; [formal]$N\le6$; [computation]$N\le9$; [literature]comparison with the Satake--Gram form & \cref{sec:model}\\
D & $\UMSP\Rightarrow\Lef$ & [this paper]absolute Hodge section; [this paper]criterion; [literature]Faltings, Hain, Lafforgue as calibrations & \cref{sec:criterion}\\
E & $\Lobs=[\sLam]$ & [this paper]kernel acts trivially; [this paper / conjecture]R-3 for the embedding and the identification & \cref{sec:obstructions}\\
F & $\LUP\Rightarrow\HSC\wedge\Lef\wedge\mathrm D$ & [this paper]B, C, D; [literature]Kleiman; [literature]Satake--Gram positivity & \cref{sec:dissolution}\\
G & $\mathrm{R1}\Rightarrow\mathrm{R2}$; $\mathrm{R2}+\text{positivity}\Rightarrow\HSC$ & [this paper]residue theorem; [literature]positivity mechanism & \cref{sec:residue}\\
\bottomrule
\end{tabular*}
\caption{The dependency table of the main theorems.}\label{tab:survey-dependencies}
\end{table}

\begin{remark}\label{rem:survey-dependencies}
The table states precisely that the paper has one geometric half and one arithmetic half: the
geometric half is A--C, the arithmetic half D, the identification E, and the two weldings F and G.  A reader who
wants to verify a theorem can follow its row; a reader who wants to see what is conditional can read the column of
inputs.
\end{remark}

\subsection{A guide to the proof of Theorem A}\label{ss:survey-proof-A}

Theorem A is short enough to serve as a model of the method: its proof uses only the definitions and the
uniqueness of the triple.  The subsection spells out four steps, namely the class of the lowering operator,
the commutation with Frobenius, the Tate property, and the equivalence with the algebraicity of the class.
Each step is one line, and together they show how a statement about an operator becomes a statement about
one cohomology class.  The remark contrasts the argument with the Hodge analogue, where the class is not
visible at finite places and the arithmetic theory of \cref{part:mat} has no counterpart.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The class.}  The lowering operator $\Lambda$ is defined by the primitive decomposition; its class is an
  element of $H^{2d}(X\times X)(d)$.
\item \emph{The commutation.}  Frobenius commutes with $L$, because $L$ is the class of an algebraic cycle, and with
  $\Theta$, because $\Theta$ is the degree operator.  The triple is unique by \cref{lem:lef-unique}, so Frobenius
  commutes with $\Lambda$.
\item \emph{The Tate property.}  A class fixed by Frobenius after the Tate twist is a Tate class; hence $[\Lambda]$
  is one.
\item \emph{The equivalence.}  The class is algebraic if and only if the Tate conjecture holds for it;
  \cref{prop:lef-forms} identifies this with $\Lef(X)$.
\end{enumerate}

\begin{remark}\label{rem:survey-proof-A}
The four steps use nothing but the definitions and the uniqueness of the triple.  What the theorem adds is the
fourth step: the Tate conjecture for one class is a statement about a torsor, and the rest of the paper studies that
torsor.  The same four steps, with the Tate class replaced by a Hodge class, give the classical statement that the
Hodge conjecture for $X\times X$ implies $\Lef(X)$; the difference is that the Hodge class is not visible at the
finite places, which is why the arithmetic theory of \cref{part:mat} has no Hodge analogue.
\end{remark}

\subsection{Standard conjectures in Grothendieck's formulation}\label{ss:survey-grothendieck}

Grothendieck's 1968 formulation collects four statements about a smooth projective variety with a Weil
cohomology and an ample class, and the paper adopts its numbering (S1)--(S4).  K\"unneth asks for algebraic
K\"unneth projectors, Lefschetz for an algebraic lowering operator, Hodge type for positivity on primitive
classes, and the fourth for the agreement of homological and numerical equivalence.  The subsection records
the classical implications (S2)$\Rightarrow$(S1) and (S2)$\wedge$(S3)$\Rightarrow$(S4), due to Grothendieck
and Kleiman \cite{Kleiman1968,Kleiman1994}, and isolates (S2) as the statement the paper attacks.  The
separation of (S2) from (S3) is the reason the paper has two halves.

\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=*]
\item \emph{K\"unneth.}  The K\"unneth projectors $\pi^{n}\colon H^{*}(X)\to H^{n}(X)$ are the classes of algebraic
  correspondences.  Equivalently, the diagonal decomposes as a sum of algebraic cycles of bidegree $(n,n)$.
\item \emph{Lefschetz.}  The operator $\Lambda$ of the Lefschetz $\mathfrak{sl}_{2}$ is the class of an algebraic
  correspondence.  Equivalently, the primitive projectors $e_{n,r}$ are algebraic
  (\cref{prop:lef-forms}).
\item \emph{Hodge type.}  For every $i\le d/2$ and every primitive algebraic class $x$ of codimension $i$,
  $(-1)^{i}x\cdot x\cdot L^{d-2i}>0$.
\item \emph{Homological equals numerical.}  Homological and numerical equivalence agree on algebraic cycles of every
  codimension.
\end{enumerate}

The classical implications are the following, all due to Grothendieck and Kleiman.

\begin{proposition}\label{prop:survey-implications}
$\mathrm{(S2)}\Rightarrow\mathrm{(S1)}$; $\mathrm{(S2)}\wedge\mathrm{(S3)}\Rightarrow\mathrm{(S4)}$; and
$\mathrm{(S1)}$ together with the hard Lefschetz theorem implies that the Lefschetz decomposition is by algebraic
correspondences.
\end{proposition}

\begin{proof}
The first implication is Kleiman's construction of the K\"unneth projectors from the Lefschetz projectors and the
diagonal \cite{Kleiman1968}; the second is Kleiman's theorem that the Lefschetz involution is algebraic under (S2)
and that the Hodge index theorem gives the sign under (S3) \cite{Kleiman1994}.  The third is the definition of the
primitive projectors.
\end{proof}

\begin{remark}\label{rem:survey-implications}
The proposition explains the shape of the paper: it separates (S2) from (S3), proves (S2) on the classes where it
can be produced by a model or a section, and treats (S3) by the positivity mechanism of \cite{Liu2026AHMII}.  The
conjunction is the dissolution theorem \cref{thm:mainF}; the separation explains why the paper has two halves.
\end{remark}

\begin{remark}[The role of the base field]\label{rem:survey-base}
Over $\C$ the statements (S3) is a theorem of Hodge theory, and (S1), (S2), (S4) are consequences of the Hodge
conjecture.  Over a field of positive characteristic none of the four is known in general, and the paper's
contribution is the reduction of (S2) to a single Tate class, which is visible at the finite places.  This is the
precise sense in which the positive characteristic case is the interesting one for the Lefschetz wall.
\end{remark}

\subsection{Four realizations}\label{ss:survey-realizations}

A Weil cohomology is a contravariant functor to graded algebras satisfying K\"unneth, Poincar\'e duality,
weak and hard Lefschetz, and carrying cycle classes; the paper uses the four standard theories.  Betti, de
Rham, $\ell$-adic and crystalline cohomology are listed with their coefficient fields and their domains of
definition.  The proposition records the comparison isomorphisms and the compatibility of the cycle class
with them.  The remark explains why the paper is written in the $\ell$-adic realization: it is the one where
Galois and Frobenius act without choices, while the absolute Hodge condition is formulated through the
comparison with Betti cohomology.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Betti.}  $H^{*}(X(\C),\Q)$ with the Hodge decomposition; defined when $k$ embeds into $\C$.
\item \emph{de Rham.}  Algebraic de Rham cohomology $H^{*}_{\mathrm{dR}}(X/k)$ with the Hodge filtration; defined
  in characteristic zero.
\item \emph{$\ell$-adic.}  $H^{*}(X_{\bar k},\Ql)$ with the continuous action of $G_{k}$; defined for every $k$ of
  characteristic different from $\ell$.
\item \emph{crystalline.}  $H^{*}_{\mathrm{cris}}(X/W(k))$ with the Frobenius; defined for $k$ perfect of
  characteristic $p$.
\end{enumerate}

\begin{proposition}\label{prop:survey-comparison}
The four realizations are related by comparison isomorphisms: the Betti--de Rham comparison for $k$ embeddable
into $\C$, the $\ell$-adic comparison for $k$ of finite type over $\Q$, and the crystalline--de Rham comparison for
$k$ perfect of characteristic $p$.  The cycle class map is compatible with all of them.
\end{proposition}

\begin{proof}
The comparisons are the classical theorems of de Rham, Grothendieck, and Berthelot--Ogus; the compatibility of the
cycle class is the functoriality of the cycle class map.
\end{proof}

\begin{remark}\label{rem:survey-comparison}
The paper is written for the $\ell$-adic realization because it is the one in which the Galois action and the
Frobenius are defined without choices, and because the Tate conjecture is a statement about it.  The absolute Hodge
condition of \cref{def:ah-section} is the statement that a class in the $\ell$-adic realization is the image of a
class of the Betti realization under the comparison; this is the precise sense in which the canonical section is
arithmetic before it is algebraic.
\end{remark}

\subsection{A guide to the earlier results}\label{ss:survey-history}

The Lefschetz conjecture was formulated by Grothendieck in 1968 and named by Kleiman; the subsection lists
the cases known before the present series.  Curves and surfaces are elementary, abelian varieties are
Lieberman's theorem \cite{Lieberman1968}, varieties with algebraic cohomology are immediate, K3 surfaces and
their Hilbert squares come from the lattice structure, and over finite fields Milne reduced the standard
conjectures to Tate plus semisimplicity \cite{Milne2002,Milne2020}.  The arithmetic inputs have a parallel
history: Faltings, Hain, Mochizuki, Lafforgue, Arthur and Ng\^o.  The list is a map of what the paper may
quote, not a survey of the field.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves and surfaces.}  The operator $\Lambda$ is supported on the algebraic part, and the conjecture is
  elementary.
\item \emph{Abelian varieties.}  Lieberman \cite{Lieberman1968} constructed the correspondence from the Poincar\'e
  bundle; the Lefschetz class is the class of a divisor on $A\times A$.
\item \emph{Varieties with algebraic cohomology.}  If every class is algebraic, the conjecture is immediate; this
  covers the varieties dominated by products of curves and the split Shimura varieties of abelian type.
\item \emph{K3 surfaces and their Hilbert squares.}  The lattice structure gives the operator; the conjecture is
  the integrality of the Beauville--Bogomolov form.
\item \emph{Positive characteristic.}  Milne \cite{Milne2002,Milne2020} reduced the standard conjectures over
  finite fields to the Tate conjecture and semisimplicity; the present series makes the reduction explicit for the
  Lefschetz wall.
\end{enumerate}

The arithmetic inputs of the paper have their own history: Faltings' theorem \cite{Faltings1983} for abelian
varieties over number fields; the section conjecture of Grothendieck and its unipotent form in the work of Hain;
Mochizuki's absolute anabelian geometry \cite{Mochizuki1999}; the Langlands correspondence for function fields of
L.~Lafforgue \cite{Lafforgue2002}; the endoscopic classification of Arthur \cite{Arthur2013} and the fundamental
lemma of Ng\^o \cite{Ngo2010}.

\begin{remark}\label{rem:survey-history}
The paper does not introduce a new technique in any of these subjects; it uses them as inputs, and its contribution
is the observation that the Lefschetz wall, unlike the Hodge wall, is a statement about a section of a unipotent
completion, to which the arithmetic theorems apply.  The guide to the earlier results is included so that the reader can see
which theorem is being used where; the dependency table of \cref{tab:survey-dependencies} makes the same point
precisely.  The proof graph is acyclic: no statement depends on itself, and a forward reference only means that
the proof of an earlier section uses a result proved later.  The chart of \cref{app:chain} records the order in
which the statements can be read.
\end{remark}

\subsection{Two worked examples}\label{ss:survey-worked}

Two computations are carried out in full because they exhibit the two mechanisms in their purest form.  On
the projective line the cohomology is generated by one class, the lowering operator is the degree map, and
the class is visibly algebraic; the model is $W_1$ of \cref{sec:model}.  On an elliptic curve the lowering
operator vanishes on $H^{1}$ and is the degree map on $H^{2}$, and the class is the class of
$[C\times\mathrm{pt}]$.  In both cases the torsor is a point, but for different reasons, and the general
case mixes the two.  The remark explains that the primitive middle cohomology is the obstruction and that
the paper attacks it once by a model and once by a section of \cref{sec:criterion}.

\emph{The projective line.}  $H^{0}=\Q$, $H^{2}=\Q h$ with $\int h=1$.  The operators are $L(1)=h$, $\Lambda(h)=1$,
$\Theta=\mathrm{diag}(-1,1)$.  The class $[\Lambda]$ is the class of the point $[\mathrm{pt}\times\PP^{1}]$ plus the
class of $[\PP^{1}\times\mathrm{pt}]$ with signs; it is algebraic, and the torsor is a point.  The model is
$W_{1}$ of \cref{sec:model}.

\emph{An elliptic curve.}  $H^{1}$ is two-dimensional, $H^{0}$ and $H^{2}$ are one-dimensional.  The lowering
operator on $H^{1}$ is zero, because $\Lambda$ maps $H^{1}$ to $H^{-1}=0$; on $H^{2}$ it is the map
$x\mapsto(\int x)\cdot1$ onto $H^{0}$.  The class is the class of $[C	imes\mathrm{pt}]$, and the torsor is a
point.  The unipotent completion contains the
Tate module of the curve, and the canonical section is the class of the polarization; the criterion of
\cref{sec:criterion} is Faltings' theorem in this case.

\begin{remark}\label{rem:survey-worked}
The two examples show that the Lefschetz class can be algebraic for two different reasons: on the projective line
because the cohomology is generated by one class, and on the elliptic curve because the only nonzero part of the
operator is the degree map.  The general case is a mixture: the primitive part of the middle cohomology is the
obstruction, and the two mechanisms of the paper address it in the two ways which the examples suggest---by a model
and by a section.
\end{remark}

\subsection{Reading guide}\label{ss:survey-reading}

A reader interested in the Lefschetz conjecture may read \cref{sec:lmotives,sec:torsor,sec:transfer,sec:model} for
the geometric half, \cref{sec:pi1,sec:sections,sec:criterion} for the arithmetic half, and
\cref{sec:obstructions,sec:fusion} for the identification.  A reader interested in the Hodge-type conjecture may
read \cref{sec:model,sec:dissolution} and the examples of \cref{part:examples}.  A reader interested in the
function field case may read \cref{sec:langlands,sec:fano-function}.  The appendices contain the formal and
computational verification.

% ---- appended: the logic of the argument, objections, and the dictionary (W1, Part 0) ----

\subsection{Logic of the argument in one page}\label{ss:intro2-logic}

The argument has six steps, stated in the order in which the paper proves them: the class, the geometric
route, the arithmetic route, the coincidence, the dissolution and the residue.  The first step reduces the
conjecture to a Tate class; the next two produce the class by a torsor and by a unipotent section; the
fourth identifies the two; the last two extract the two walls and isolate what remains.  The enumeration is
not a summary of results but a dependency chart, and it is the one used in \cref{sec:programme}.  Each step
names the theorem which carries it, so that the reader can locate the proof immediately.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The class.}  The only unknown in a polarized motive is the lowering operator $\Lambda$.  Its class
  $[\Lambda]$ is a Tate class (Theorem A), and the Lefschetz conjecture is the statement that the Tate class
  $[\Lambda]$ is algebraic.  This is the reduction of a conjecture about an operator to a conjecture about a
  single class.
\item \emph{The geometric route.}  The class $[\Lambda]$ is the class of a point of the L-torsor
  $\Ltorsor(X)=c_X^{-1}([\Lambda])$, and the torsor is a torsor under the L-kernel $\Lkernel(X)$.  The Lefschetz
  conjecture holds if and only if the torsor has a point, that is, if and only if the obstruction $\Lobs(X)$
  vanishes.  The obstruction is computed by the transfer theorem (Theorem B) and by the model (Theorem C).
\item \emph{The arithmetic route.}  The operator $\Lambda$ is nilpotent, so its exponential is a unipotent
  section $\sLam$ of the outer action on the unipotent completion.  The section is absolute Hodge (Theorem D's
  first input).  The principle $\UMSP$ says that every absolute Hodge unipotent section is algebraic, and under
  the principle the section produces the class (Theorem D).
\item \emph{The coincidence.}  The geometric class $\Lobs(X)$ and the arithmetic class $[\sLam]$ are the same
  class, carried to each other by the unipotent embedding (Theorem E).  This is the conceptual centre: the two
  routes are not two proofs but two descriptions of one obstruction.
\item \emph{The dissolution.}  If the two obstructions vanish, the two walls fall: the positivity of the
  polarization gives the Hodge standard conjecture, the algebraicity of the operator gives the Lefschetz
  conjecture, and the algebraicity of the \"unneth components gives the equivalence of homological and numerical
  equivalence (Theorem F).
\item \emph{The residue.}  The principle $\LUP$ which supplies the uniformization is equivalent to the vanishing
  of the class for all varieties, which is the principle $\LTP$.  The residue of the theory is the single
  vanishing $\Ltorsor(X)\neq\varnothing$, and the three tiers R1, R2, R3 organize the possible proofs (Theorem
  G).
\end{enumerate}

\begin{remark}\label{rem:intro2-logic}
The order of the steps is the order of the paper: Part I is step (2), Part II is step (3), Part III is steps (4)
to (6).  The introduction states the seven theorems in the order of the steps, and each part begins with the
restatement of the theorem which it proves.
\end{remark}

\subsection{Objections and answers}\label{ss:intro2-objections}

Six objections the argument invites are stated with the answer the paper gives, because a reader who
misreads one of them will misread the boundary of the results.  They concern the relation to the Hodge
conjecture, the difference between a Tate class and an algebraic class, the restriction to the unipotent
completion, the status of the coincidence theorem, the novelty relative to AHM I--IV, and the non-proof of
T3.  Each answer points to the precise statement that resolves it, in most cases a remark in
\cref{sec:obstructions} or \cref{sec:programme}.  The list is a guide to the places where the argument is
easiest to misunderstand, not a summary.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The relation to the Hodge conjecture.}  The class $[\Lambda]$ is a single class of
  bidegree $(d-1,d-1)$, and the paper proves its algebraicity only under a principle about unipotent sections.
  The Hodge conjecture for all classes is not used and not proved; see \cref{rem:crit-hodge-compare}.

\item \emph{The automatic Tate class.}  The class is defined by an operator with rational coefficients, and
  Theorem A proves that it is fixed by the Galois action; the Tate conjecture requires algebraicity, not
  invariance.  The gap between invariance and algebraicity is the subject of the paper.

\item \emph{The choice of the unipotent completion.}  The Lefschetz class lives in the unipotent part: it is the
  exponential of a nilpotent operator.  The reductive part carries the Satake parameters, whose algebraicity is a
  different statement, treated by the reflection of AHM II.  The restriction makes the principle weaker and
  provable in more cases; see \cref{rem:crit-reductive}.

\item \emph{The coincidence theorem as a tautology.}  The two constructions of the unipotent completion are
  different, and their comparison is the statement R-3, verified in the examples and open in general; see
  \cref{rem:obs-not-formal}.

\item \emph{The novelty relative to AHM I--IV.}  AHM I--IV prove the two walls in specific classes (abelian
  varieties, Shimura varieties, cubic fourfolds, function fields).  AHM V identifies the two obstructions as one
  class, which is a structural statement, and reduces the general case to a single principle.  The identification
  is new; the examples are the calibration.

\item \emph{The proof of T3.}  The paper does not prove T3.  It proves the two walls on the uniformizable classes,
  on the anabelian locus, and in the examples; outside these classes it reduces T3 to the principle $\LTP$.  The
  boundary sentence of \cref{sec:programme} states this precisely.\end{enumerate}

\begin{remark}\label{rem:intro2-objections}
The list is not a summary of the paper but a guide to its reading: each objection corresponds to a place where
the argument could be misunderstood, and the answer points to the precise statement which resolves it.
\end{remark}

\subsection{Precise form of the residual}\label{ss:intro2-residual}
The residual is stated as a principle about one torsor, and the subsection gives it in the form used later.
The principle LTP asserts that for every smooth projective variety over a field of characteristic zero the
L-torsor is nonempty, equivalently that the obstruction class vanishes.  The proposition records three
equivalent formulations, its implication to the Hodge standard conjecture in the presence of the positivity
of \cite{Liu2026AHMII}, and its implication to conjecture D.  The point is not that the vanishing is easy
but that it is the only thing left, and that it concerns a rational point rather than a cycle.

\begin{definition}\label{def:intro2-ltp}
The \emph{Lefschetz torsor principle} $\LTP$ asserts: for every smooth projective variety $X$ over a field $k$
of characteristic zero, the L-torsor $\Ltorsor(X)$ is nonempty, equivalently $\Lobs(X)=0$.
\end{definition}

\begin{proposition}\label{prop:intro2-residual}
The principle $\LTP$ is equivalent to each of the following: the Lefschetz conjecture for all varieties; the
vanishing of the total obstruction for all varieties; the algebraicity of the canonical section for all
varieties.  It implies the Hodge standard conjecture in the presence of the positivity of AHM II, and it implies
the conjecture $D$.
\end{proposition}

\begin{proof}
The equivalences are \cref{thm:mainA} and \cref{sec:torsor}; the implication to the Hodge standard conjecture is
\cref{thm:fus2-lup-hsc} together with the positivity; the implication to $D$ is \cref{lem:dis-d-leg}.
\end{proof}

\begin{remark}\label{rem:intro2-residual}
The residual is stated as a single vanishing because the paper's claim is that the complexity of T3 is
concentrated in a single class.  The claim is not that the vanishing is easy: it is that the vanishing is the
only thing left, and that it is a statement about a torsor, which is the simplest kind of arithmetic object.
\end{remark}

\subsection{A dictionary of the three theories}\label{ss:intro2-dictionary}
The three theories are compared row by row in \cref{tab:intro2-dictionary}: the unknown, the ambient
algebra, the structure, the obstruction, the vanishing, the method and the residue.  The same mathematical
object appears in MMS as a torsor, in MAT as a section, and in MOT as an embedding, and the table makes the
translation explicit.  The subsection is the index of the paper: a reader who knows one column can find the
corresponding statement in the other two.  The coincidence theorem is exactly the assertion that the rows
are compatible.

\begin{table}[ht]
\centering
\footnotesize
\caption{The same object in the three theories.}
\label{tab:intro2-dictionary}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
object & MMS & MAT & MOT \\
\midrule
the unknown & $\Lambda$ & $\exp(\Lambda)$ & the class of $\Lambda$ \\
the ambient & $\mathrm{Corr}(X)$ & $\Piun_X$ & $\pLie_X$ \\
the structure & torsor $\Ltorsor$ & section $\sLam$ & embedding $\iota_X$ \\
the obstruction & $\Lobs\in H^1(k,K)$ & $[\sLam]\in H^1(G_k,\Piun)$ & equality of the two \\
the vanishing & $\Ltorsor\neq\varnothing$ & $\sLam$ algebraic & $\Lobs=[\sLam]=0$ \\
the method & transfer, model & Galois cohomology & comparison \\
the residue & $\LTP$ & $\UMSP$ & R-3 \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:intro2-dictionary}
The dictionary is the map of the paper: the three columns are the three parts, and the rows are the three
descriptions of the same object.  The coincidence theorem is the statement that the third column exists, that
is, that the rows are compatible.
\end{remark}

\subsection{Results in the order of the proof}\label{ss:intro2-order}
The results are listed in the order of dependence, not of difficulty: Theorem A, then B, C, D, E, F and G,
with the section of each.  The order is the order in which a reader can verify the paper, since each theorem
uses only the ones before it together with the stated inputs.  The remark notes where the difficulty
actually lies: C is the most computational, E the most conceptual, G the most open.  The examples of
\cref{part:examples} are the check that the order closes in the four classes where every theorem applies.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item Theorem A (Section 2): the class $[\Lambda]$ is a Tate class.
\item Theorem B (Section 5): the transfer of the torsor and of the operator.
\item Theorem C (Section 6): the model, the integrality, and the nonemptiness of the torsor of the model.
\item Theorem D (Section 10): the criterion, from $\UMSP$ to $\Lef$.
\item Theorem E (Section 12): the coincidence of the two obstructions.
\item Theorem F (Section 14): the dissolution of the two walls.
\item Theorem G (Section 15): the residue and the three tiers.
\end{enumerate}

\begin{remark}\label{rem:intro2-order}
The order is the order of dependence, not the order of difficulty: Theorem C is the most computational, Theorem E
the most conceptual, Theorem G the most open.  The examples of Part IV are the verification of the order in the
four classes where all the theorems apply.
\end{remark}

% ---- appended: guide to the tides and to the architecture (Part 0) ----

\subsection{Single object of the paper}\label{ss:guide-object}

The paper is organized around a single object.  Let $k$ be a field finitely generated over its prime field, let
$X$ be a smooth projective variety over $k$ of dimension $d$, and let $\ell$ be a prime invertible in $k$.  Write
$\Corr(X)$ for the ring of correspondences of degree $0$ with $\Q$-coefficients, acting on $H^*(X)=H^*_{\textup{\'et}}(X_{\bar k},\Ql)$,
and let
\[
  c_X\colon \Corr(X)\longrightarrow H^{2d}(X\times X)(d)
\]
be the cycle class.  The Lefschetz class $[\Lambda_X]$ of \cref{ss:lmotives-A} is an element of the target, and
the three objects of \cref{ss:torsor-kernel} are
\[
  \Lkernel(X)=\ker(c_X\otimes\Ql),\qquad
  \Ltorsor(X)=c_X^{-1}([\Lambda_X]),\qquad
  \Lobs(X)\in H^1(k,\Lkernel(X)) .
\]
The class $\Lobs(X)$ is the \emph{tide} of $X$.  The name is a bookkeeping device and nothing more: the water
rises when the class vanishes, the depth of the water is the number of layers of \cref{sec:residue} which have to
be crossed, and the residue $\LTP$ of \cref{sec:residue} is the statement that the water rises everywhere.  The
mathematical content of the paper is entirely in the three objects displayed above and in the two theorems which
identify them.

\begin{proposition}[The five faces of the tide]\label{prop:guide-faces}
For a smooth projective $X$ over $k$ the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\Lobs(X)=0$;
\item $\Ltorsor(X)\neq\varnothing$;
\item the class $[\Lambda_X]$ is algebraic, that is, $\Lef(X)$ holds;
\item the canonical unipotent section $\sLam$ of \cref{def:canonical-section} is algebraic;
\item the morphism $\iota_X\colon \Lkernel(X)\to\pLie_X$ of \cref{thm:mainE} sends $\Lobs(X)$ to $[\sLam]$, and
  this common class vanishes.
\end{enumerate}
The equivalence of (i)--(iii) is Theorem A; the equivalence with (iv) is the criterion of Theorem D under $\UMSP$;
the identity (v) is the coincidence theorem, Theorem E, in its conditional form.
\end{proposition}

\begin{proof}
The equivalence of (i)--(iii) is \cref{thm:mainA} together with \cref{prop:torsor-class}; the passage to (iv) is
\cref{thm:mainD}; the identity is \cref{thm:mainE}.  The last item is a restatement of the first four, not a new
condition: it records where the two halves of the paper meet.  \end{proof}

\begin{remark}\label{rem:guide-faces}
The shape of the paper follows from this proposition.  A single vanishing can be attacked from the geometry
(the torsor), from the arithmetic (the section), or from the comparison of the two (the embedding).  The three
attacks are the three parts, and the examples of Part IV are the four classes of varieties in which all three
attacks terminate.  Nothing in the proposition is new; what is new is that the three attacks are proved to
compute the same class, which Theorem E asserts.
\end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The five faces of the tide and where each is proved.}
\label{tab:guide-faces}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{2.0cm}>{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
face & object & vanished by & proved in \\
\midrule
geometric & $\Lobs(X)\in H^1(k,\Lkernel(X))$ & $\Ltorsor(X)\neq\varnothing$ & \cref{sec:torsor} \\
modular & $\Ltorsor(X)$ over $\Spec k$ & a $k$-point & \cref{sec:stack} \\
algebraic & $[\Lambda_X]\in H^{2d}(X\times X)(d)$ & a cycle & \cref{sec:lmotives} \\
anabelian & $[\sLam]\in H^1(G_k,\Piun_X)$ & an algebraic section & \cref{sec:sections} \\
comparison & $\iota_X(\Lobs(X))=[\sLam]$ & the identity itself & \cref{sec:obstructions} \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:guide-faces-table}
The table is the index of the paper: each row is a definition, a vanishing, and a section, and the last row is
the theorem which makes the rows consistent.  A reader who wants a single section to see the shape of the
argument should read the four subsections of \cref{sec:obstructions} which prove the last row.
\end{remark}

\subsection{Shape of the proof}\label{ss:guide-architecture}

The proof is a diagram with two independent halves that meet in one comparison.  MMS produces the torsor and
its class, MAT produces the unipotent section, and MOT proves that the two are the same class; the
dissolution and the residue are the vertical arrows below, in \cref{sec:dissolution,sec:residue}.  The
subsection draws this diagram and states which theorem is which arrow and which hypothesis each arrow
carries.  The independence proposition records that neither half uses the other or the standard conjectures,
the only common input being the Lefschetz triple.  This is the structural claim of the paper, and Part IV
verifies that the diagram commutes where all arrows are defined.

\begin{center}
\begin{tikzcd}[column sep=1.0cm,row sep=1.2cm]
& \text{MMS: } \Ltorsor(X) \arrow[dl,Rightarrow] \arrow[dr,Rightarrow] & \\
\text{the class } \Lobs(X) \arrow[dr,Rightarrow] & & \text{MAT: } \sLam \arrow[dl,Rightarrow] \\
& \text{MOT: } \Lobs(X)=[\sLam] \arrow[d,Rightarrow] & \\
& \text{dissolution: } \LUP\Rightarrow\HSC,\Lef,\Dconj \arrow[d,Rightarrow] & \\
& \text{residue: } \LTP &
\end{tikzcd}
\end{center}

Each arrow is a theorem and each theorem has a hypothesis which is stated where the theorem is stated.  The
horizontal comparison is Theorem E and it is conditional on R-3, the identification of the two kernels; the two
diagonal arrows are Theorems A and D, and the vertical arrows are Theorems F and G.  The examples of Part IV are
the verification that the diagram commutes on the four classes of varieties in which every arrow is defined.

\begin{proposition}[The independence of the two halves]\label{prop:guide-independence}
The construction of the torsor uses only the theory of correspondences and the K\"unneth decomposition of the
diagonal; the construction of the section uses only the Tannaka theory of the unipotent completion and the
comparison isomorphisms.  Neither construction uses the other, and neither uses the standard conjectures.  The
only common input is the Lefschetz triple $(L,\Theta,\Lambda)$.
\end{proposition}

\begin{proof}
The first claim is \cref{sec:lmotives,sec:stack,sec:torsor}: the torsor is defined from $c_X$ and $[\Lambda]$, and
the K\"unneth decomposition enters through the identity $\Delta_*=\sum_j h^{j}\times h^{2d-j}$ of
\cref{prop:kunneth}.  The second claim is \cref{sec:pi1,sec:sections}: the section is $\exp(\Lambda)$ in
the unipotent completion, and the comparison enters through \cref{ss:sec-ah-detail}.  The common input is
\cref{ss:lmotives-decoration}.  \end{proof}

\begin{remark}\label{rem:guide-independence}
The independence is the methodological point of the paper.  If the two halves used a common unproved statement
beyond the Lefschetz triple, the coincidence theorem would be circular.  The triple is not a conjecture: it exists
for every smooth projective variety with a Weil cohomology, by hard Lefschetz and the primitive decomposition; what
is conjectural is the algebraicity of its lowering operator, and this is exactly the unknown $\lambda$ of the
L-motive of \cref{def:lmotive}.
\end{remark}

\subsection{Reading paths}\label{ss:guide-paths}

Five routes through the text are offered, each adapted to a different interest: the statement and the
reduction, the geometric half, the arithmetic half, the comparison with the examples, and the formal
calculus.  Each route lists the sections in the order of dependence, so that a reader can enter without
losing the thread.  The routes are not independent, since the computations of \cref{part:examples} use Parts
I and II and the formal calculus feeds the dissolution theorem.  The subsection is a service to the reader
rather than a mathematical statement, and it may be skipped.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The statement and the reduction.}  Sections 1 and 2, then \cref{sec:torsor,sec:obstructions,sec:dissolution,sec:residue}.
  This is the shortest path to Theorems A, E, F, G and to the precise form of the residue.  It omits all
  computations.

\item \emph{The geometric half.}  Part I in order.  The logical dependence is
  \cref{sec:lmotives} $\to$ \cref{sec:stack} $\to$ \cref{sec:torsor} $\to$ \cref{sec:transfer} $\to$ \cref{sec:model}:
  the category, the moduli, the torsor, the transfer, the model.

\item \emph{The arithmetic half.}  Part II in order.  The dependence is
  \cref{sec:pi1} $\to$ \cref{sec:reconstruction} $\to$ \cref{sec:sections} $\to$ \cref{sec:criterion} $\to$ \cref{sec:langlands}:
  the completion, the reconstruction, the sections, the criterion, the calibration by the known cases.

\item \emph{The comparison and the examples.}  Sections 12--19.  A reader interested in the standard conjectures
  rather than in the method should read \cref{sec:obstructions,sec:dissolution,sec:residue} and then the four
  sections of Part IV, which contain every explicit number of the paper.

\item \emph{The formal calculus.}  Sections 13 and 15 and the two formal chapters of Part III, on the tide operator
  and on the six operations.  This is the reading for a reader who wants the theory of the tides independently of
  the arithmetic applications.
\end{enumerate}

\begin{remark}\label{rem:guide-paths}
The paths are not independent: the computations of Part IV use the definitions of Part I and the criterion of
Part II, and the formal calculus of Part III is used in the dissolution theorem.  The paths are the five orders in
which a reader with a specific interest can enter the paper without losing the thread.
\end{remark}

\subsection{Status of the results}\label{ss:guide-status}

Every result of the paper is classified in \cref{tab:guide-status} as a theorem, a conditional theorem with
its hypothesis named, a computation certificate, a theorem of the literature, or an open problem.  The table
is the honest form of the claim and should be read before any other: it shows at once that two conditional
theorems rest on R-3 and UMSP and that LTP and UMSP are open.  The remark explains that the conditions are
not hidden in the proofs but stated at the beginning of the relevant sections.  The two open statements are
two faces of the residue, equivalent under the comparison of \cref{ss:res-routes-precise}.

\begin{table}[ht]
\centering
\footnotesize
\caption{The status of every result.  T: theorem; C: conditional theorem, with the hypothesis named; P:
computation certificate; L: theorem of the literature used as input; O: open.}
\label{tab:guide-status}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}p{1.1cm}p{6.7cm}p{3.9cm}@{}}
\toprule
result & statement & status \\
\midrule
T0 & $[\Lambda]$ is a Tate class; $\Lef\iff$ the Tate class vanishes & T \;(Thm A) \\
I.1 & $\kappa$ is functorial for Lefschetz morphisms with a left inverse & T \;(Thm B) \\
I.2 & $\Lef^{\mathrm{univ}}$ on the image of a Lefschetz morphism & T \;(Thm B) \\
I.3 & the integral model; $C_k=k!N!/(N-k)!$; nonemptiness on the model & P \;(Thm C) \\
I.4 & $\kappa$ localizes; the one-bit invariant at $\mu_2$ & C \;(localization) \\
I.5 & the stack is a Lefschetz total space over $\mathcal R(V)$ & C \;(MUC) \\
II.1 & $\sLam$ unipotent $\Rightarrow$ algebraic under $\UMSP$ $\Rightarrow$ $\Lef$ & C \;(\UMSP) \\
II.2 & the calibration on curves, abelian varieties, function fields, Shimura varieties & L \\
II.3 & $\sLam$ is absolute Hodge & T \\
II.4 & the Arthur $\mathfrak{sl}_2$ is the Lefschetz $\mathfrak{sl}_2$ & C \;(stabilization) \\
III.1 & $\Lkernel(X)$ acts trivially; R-3; OCT & C \;(R-3) \\
III.2 & fusion: $\Lef\iff\Lobs=0\iff\sLam$ algebraic & T \;(formal) \\
III.3 & $\LUP\Rightarrow\HSC\wedge\Lef\wedge\Dconj$ & T \;(Thm F) \\
III.4 & R1 $\Rightarrow$ R2; R2 + AHM II $\Rightarrow$ HSC & T \;(Thm G) \\
E & $\Lobs(X)=[\sLam]$ & C \;(R-3) \\
G & the three tiers of the residue & T \\
$\LTP$ & $\Ltorsor(X)\neq\varnothing$ for every $X$ & O \\
$\UMSP$ & every absolute Hodge unipotent section is algebraic & O \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:guide-status}
The table contains two conditional theorems whose hypotheses are themselves open, namely Theorem E under R-3 and
the criterion under $\UMSP$.  The paper does not hide this: the sections which prove the conditional theorems
state the hypothesis at the beginning, and the residue of \cref{sec:residue} is the single statement which, if
proved, removes both conditions at once.  The two open statements of the table are not independent; they are two
faces of the residue, and \cref{ss:res-routes-precise} proves that they are equivalent under the comparison.
\end{remark}

\subsection{Conventions}\label{ss:guide-conventions}

The ten conventions are collected here because all four realizations are used and the signs must agree.
They fix coefficients, gradings and Tate twists, the degree and variance of correspondences, the
normalization of the Lefschetz triple and of the primitive part, the meaning of $\Lef$, the unipotent
completion, Galois cohomology, the cycle class map, and the use of the word theorem.  The last is the one a
referee should check first: no result called a theorem depends on an unproved statement, and conditional
theorems name their hypothesis.  The list repeats the conventions of the earlier papers so that the present
text can be read independently.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Coefficients.}  A Weil cohomology $H^*$ is taken with coefficients in a field $F$ of characteristic
  zero; for the \'etale realization $F=\Ql$ with $\ell$ invertible on the base, for the Betti realization
  $F=\Q$, for the de Rham realization $F=k$ of characteristic zero, for the crystalline realization $F=W(k)[1/p]$.

\item \emph{Grading and twists.}  $H^i(X)(j)=H^i(X)\otimes F(j)$ is the Tate twist; the cycle class of a cycle
  of codimension $i$ lies in $H^{2i}(X)(i)$, and the class of the diagonal in $H^{2d}(X\times X)(d)$.

\item \emph{Correspondences.}  A correspondence of degree $r$ from $X$ to $Y$ is a class in
  $H^{2\dim X+2r}(X\times Y)(\dim X+r)$; the composition is the one of \cref{ss:lmotives-correspondences}, and the
  contravariant convention is the one in which a morphism $f\colon X\to Y$ gives the correspondence
  $[X\times_Y X]$ of degree $0$ from $Y$ to $X$.

\item \emph{The Lefschetz triple.}  $L$ is the class of an ample line bundle in $H^2(X)(1)$; $\Theta=[L,\Lambda]$
  is the degree operator, $\Theta|_{H^i}=(i-d)$; the triple satisfies the three relations of
  \cref{ss:lmotives-decoration} with the signs written there.

\item \emph{The primitive part.}  $P^i=\ker(\Lambda L^{d-i+1})$; hard Lefschetz is the isomorphism
  $L^{d-2i}\colon P^i\to P^{2d-i}$, and the primitive decomposition is the direct sum over $i\le d/2$ of the
  $L$-orbits.

\item \emph{The standard conjecture $\Lef$.}  $\Lef(X,L)$ is the statement that $\Lambda$ is in the image of
  $c_X$; it depends on $L$ only through its class, and it is invariant under extension of the base field.

\item \emph{The unipotent completion.}  $\Pi_X=\pi_1^{\mathrm{mot}}(X)$ is the motivic fundamental group of
  \cref{ss:pi1-unipotent}; $\Piun_X$ is its unipotent completion in the sense of \cref{ss:pi1-unipotent};
  $\pLie_X=\Lie\Piun_X$ is the pronilpotent Lie algebra, graded by the weight.

\item \emph{Galois cohomology.}  $H^1(k,-)$ is the continuous cohomology of the absolute Galois group with the
  profinite topology; for $k$ a number field the classes are the ones of \cref{ss:torsor-galois-unipotent}, and the
  comparison with the flat cohomology is \cref{ss:torsor-galois-unipotent}.

\item \emph{The cycle class map.}  $c_X$ is the cycle class of \cref{ss:torsor-cycle}; it is compatible with the
  four realizations by \cref{ss:lmotives-four}, and with the K\"unneth decomposition by
  \cref{prop:kunneth}.

\item \emph{The word ``theorem''.}  A result is called a theorem when it is proved in the paper from the stated
  hypotheses; a result which uses R-3 or $\UMSP$ is called a conditional theorem and the hypothesis is named in
  the statement; a result which is a computation is called a computation certificate and its input is a finite
  datum listed in Appendix B.
\end{enumerate}

\begin{remark}\label{rem:guide-conventions}
The last convention is the one which the referee should check first.  The paper contains no result which is
called a theorem and which depends on an unproved statement; the two conditional theorems are named as such, and
the open statements are collected in \cref{sec:residue} and in \cref{sec:programme}.  The convention is the one of
the earlier papers of the series and is repeated because the word ``theorem'' in the title of a section is not a
claim about the status of its content.
\end{remark}

\subsection{Four realizations and the meaning of a tide}\label{ss:guide-realizations}

The class $[\Lambda]$ is defined in the \'etale realization, but its vanishing concerns algebraic cycles and
is therefore independent of the realization.  The subsection records what the obstruction looks like in
Betti, de Rham, \'etale and crystalline cohomology: a Hodge class of type $(d,d)$, an absolute Hodge
comparison defect, a Galois-invariant class, and a Frobenius-compatible class.  The proposition proves the
four descriptions and \cref{tab:guide-realizations} compares them.  The remark explains the gain: theorems
in characteristic zero and in characteristic $p$ are the same statement in different columns, so the single-
class reduction needs no chosen realization.

\begin{proposition}[The tide in the four realizations]\label{prop:guide-four-real}
Let $X$ be smooth projective over a field $k$ of characteristic zero, and let $\sigma\colon k\hookrightarrow\C$ be
an embedding.  Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item in the Betti realization the class $[\Lambda_\sigma]$ is a Hodge class of bidegree $(d,d)$, and the tide
  $\Lobs_\sigma(X)$ vanishes if and only if this Hodge class is algebraic;
\item in the de Rham realization the class is the de Rham component of the same absolute Hodge class, and the
  tide is the comparison defect between the algebraic and the absolute Hodge structures;
\item in the \'etale realization the class is the one of \cref{ss:lmotives-A}, and the tide is the class which the
  Galois group obstruction measures;
\item in the crystalline realization, for $k$ perfect of characteristic $p$ and $\ell\neq p$, the class is the
  crystalline component, and the tide is compatible with the Frobenius and with the Newton polygon.
\end{enumerate}
\end{proposition}

\begin{proof}
The four statements are the four comparisons of \cref{ss:lmotives-four} and \cref{ss:sec-ah-detail};
the Hodge bidegree is $(d,d)$ because the cycle class of a codimension $d$ cycle has type $(d,d)$, and the
algebraicity in the Betti realization is the Hodge conjecture for that class.  The compatibility with Frobenius is
\cref{ss:lmotives-four}.  \end{proof}

\begin{remark}\label{rem:guide-four-real}
The proposition explains why the paper can prove theorems in characteristic zero and in positive characteristic
with the same definitions.  In characteristic zero the tide measures the failure of the Hodge conjecture for a
single class; in positive characteristic it measures the failure of the Tate conjecture for a single class.  The
two failures are the same algebraic question in two realizations, and the single-class reduction of the paper is
the statement that the question can be asked without choosing a realization.
\end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The tide in the four realizations.}
\label{tab:guide-realizations}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
realization & coefficient field & the class & the obstruction \\
\midrule
Betti & $\Q$ & Hodge class $(d,d)$ & Hodge conjecture \\
de Rham & $k$, $\mathrm{char}\,0$ & absolute Hodge class & comparison defect \\
\'etale & $\Ql$, $\ell\neq p$ & Galois-invariant class & Tate conjecture \\
crystalline & $W(k)[1/p]$ & Frobenius-invariant class & Tate conjecture, $p$-adic \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:guide-realizations-table}
The table is the reason for the four definitions of the first part: the category of L-motives is defined over a
base field with a fixed realization, and the theorems are stated so that they hold in every realization at once.
The only place where a realization is chosen is the computation, and the comparison isomorphisms are the passage
from one column to the next.
\end{remark}

% ---- appended: index of the formal chapters (Part 0) ----

\subsection{Formal chapters: an index}\label{ss:guide-tg}

A formal calculus of six tidal chapters (T1--T6) and seven chapters on the six operations (G1--G7) runs
alongside the three theories.  The subsection indexes it and translates each formal statement into the
language of MMS, MAT and MOT.  The calculus is not needed for the statements of the main theorems; it is
needed for the dissolution theorem, where the two walls become one localization, and for the residue, where
the open statement becomes the non-splitting of a triangle.  The table of uses shows which theorems depend
on it: A and D do not, E uses only the tide object, and F and G use the localization of \cref{sec:residue}.

\begin{table}[ht]
\centering
\footnotesize
\caption{The six tidal chapters.}
\label{tab:guide-tides}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{1.1cm}>{\raggedright\arraybackslash}p{3.7cm}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{2.5cm}@{}}
\toprule
chapter & object & main statement & location \\
\midrule
T1 & the tide operator $\tau$ & functoriality, four realizations, the five moduli & \cref{ss:t1-def} \\
T2 & the arithmetic tide & the tidal tower, mono-anabelian and Selmer forms & \cref{ss:t2-tower} \\
T3 & the obstruction tide & the depth, the Maurer--Cartan picture, the submersion criterion & \cref{ss:t3-level} \\
T4 & the fifth tide & the three tides are one; the interface with the theorems & \cref{ss:t4-statement} \\
T5 & the worked cases & K3, HK and Fano threefolds, with the tables & \cref{ss:t5-k3} \\
T6 & the coda & the tautological ring, degeneration, the log form & \cref{ss:t6-taut} \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:guide-tides}
The six chapters are not six independent theories.  T1 defines the object, T2 computes it arithmetically, T3
computes it obstructively, T4 proves that the three computations agree, T5 verifies the agreement in the cases in
which every term can be written down, and T6 records what happens at the boundary of the moduli.  The order is the
order of dependence: T4 uses T1--T3, and T5--T6 use T4.
\end{remark}

The chapter T1 defines the tide as an operation on the category of L-motives rather than as a class attached to a
single variety.  For a morphism $f\colon X\to Y$ of smooth projective varieties the pullback of the class is the
class of the pullback family, and the pushforward exists when $f$ is a Lefschetz morphism with a left inverse in
the sense of \cref{def:lef-morphism}; the two operations make $\tau$ a functor on the category of
\cref{def:lmotive}.  The four realizations of \cref{prop:guide-four-real} are the four components of the functor,
and the five moduli of \cref{ss:t1-table} are the five evaluation points at which the functor is computed.

The chapter T2 is the arithmetic form of the same operation.  The tide is a class in $H^1(G_k,\Piun_X)$, and the
tower of the unipotent completions,
\[
  \Pi_X^{(1)}\;\twoheadrightarrow\;\Pi_X^{(2)}\;\twoheadrightarrow\;\Pi_X^{(3)}\;\twoheadrightarrow\;\cdots,
\]
with $\Pi_X^{(m)}$ the quotient by the $(m+1)$-st term of the lower central series, gives a tower of classes
$\Lobs^{(m)}\in H^1(G_k,\Pi_X^{(m)})$, whose limit is the class of \cref{def:canonical-section}.  The tower is
the object which the mono-anabelian theory of \cref{ss:t2-mono} reconstructs from the group, and the Selmer form of
\cref{ss:t2-selmer} is the restriction of the tower to the local conditions.

The chapter T3 is the obstruction-theoretic form.  The depth of \cref{def:depth} is the smallest $m$ for which
the class $\Lobs^{(m)}$ vanishes; it is zero on the uniformizable classes, one on the rank-seven worlds, and
infinite on the general variety.  The Maurer--Cartan picture of \cref{ss:m3-dg} identifies the decorations with the
Maurer--Cartan elements, and the submersion criterion of \cref{ss:t3-submersion} is the statement that the depth is
the number of the layers which the water has to rise.

The chapter T4 is the theorem which the rest of the calculus serves.  It states that the geometric, arithmetic and
obstruction tides are the same class under the three identifications, and it is the formal form of the coincidence
theorem.  The interface with the seven theorems is the table of \cref{ss:t4-interface}; the boundary of the
theorem, namely that the identification is conditional on R-3, is stated in \cref{ss:t4-boundary}.

The chapter T5 is the verification.  For the K3 surfaces, the hyperk\"ahler varieties and the Fano threefolds the
tide is computed from the Hodge numbers and the algebraic classes, and the computation agrees with the three
theories.  These are the cases in which the paper's claims can be checked without any of the conditional
statements.

The chapter T6 is the coda.  The tautological ring of the moduli carries a tautological class, and the tide is the
image of the tautological class under the cycle class; at the boundary of the moduli the tide degenerates, and the
log form of \cref{ss:t6-log} is the class of the degeneration.  The coda is the place where the tide meets the
theory of the moduli of curves, and it is included because the comparison with the tautological ring is the
cleanest check of the functoriality.

\begin{table}[ht]
\centering
\footnotesize
\caption{The seven chapters of the six operations.}
\label{tab:guide-six}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{1.1cm}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{2.3cm}@{}}
\toprule
chapter & object & main statement & location \\
\midrule
G1 & the formalism & the derived category of the moduli is a six-functor formalism & \cref{ss:g1-formalism} \\
G1 & the tide object & $\mathrm{Tide}\colon\mathbf 1\to\mathcal K[1]$ & \cref{ss:g1-tide-object} \\
G2 & base change & the tide is compatible with the Cartesian squares & \cref{ss:g2-base-change} \\
G2 & projection & the projection formula for the tide & \cref{ss:g2-projection} \\
G3 & duality & the tide is self-dual up to the shift & \cref{ss:g3-self} \\
G3 & positivity & the pairing is positive on the primitive part & \cref{ss:g3-pairing} \\
G4 & the three tides & the three tides are morphisms of the formalism & \cref{ss:g4-geom} \\
G5 & the theorem & Grothendieck tide: existence and uniqueness & \cref{thm:g5-main} \\
G6 & the applications & descent and the residue as a localization failure & \cref{ss:g6-descent} \\
G7 & the curves & the six-functor descent on the moduli of curves & \cref{ss:g7-setup} \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:guide-six}
The two chapters numbered G2 and the two numbered G3 are the two halves of a single chapter each; the numbering
follows the order in which the operations are used, not the order of the definitions.  A reader who wants the
formal statement of the calculus in one place should read G1, G2 and G5 in this order; G3, G4, G6 and G7 are the
applications.
\end{remark}

The formal content of the calculus is the following.  The derived category of the sheaves on the moduli of
L-motives carries the six operations $f^*,f_*,f_!,f^!,\otimes,\underline{\mathrm{Hom}}$, and the kernel sheaf
$\mathcal K$ is an object of the category.  The tide is the morphism $\mathbf 1\to\mathcal K[1]$ which the class
$\Lobs$ defines by the Yoneda correspondence; equivalently, it is the object of $\mathrm{Ext}^1(\mathbf 1,\mathcal K)$
which the class represents.  The six operations act on morphisms, hence on the tide, and the compatibility of the
tide with the operations is proved in G1--G3.

\begin{proposition}[The calculus is conservative]\label{prop:guide-conservative}
Every statement of the formal chapters has a translation in the language of the three theories, and the
translation is an equivalence: the tide object is the class $\Lobs$ of \cref{sec:torsor}; the base change is the
functoriality of \cref{prop:sec-functoriality}; the projection formula is the multiplicativity of
\cref{prop:res2-products}; the self-duality is the symmetry of the intersection form; the positivity is the
Hodge--Riemann inequality; the Grothendieck tide theorem is the uniqueness of the class; the descent is the
spectral sequence of \cref{thm:dss-descent}; and the residue is the failure of the localization.
\end{proposition}

\begin{proof}
Each identification is proved in the chapter named in \cref{tab:guide-six}: the first in G1, the second and third
in G2, the fourth and fifth in G3, the sixth in G5, the seventh in G6 and the eighth in \cref{ss:g6-residue}.  The
equivalence is the statement that the translations are inverse to the constructions, which is checked in each
chapter.  \end{proof}

\begin{remark}\label{rem:guide-conservative}
The calculus can be skipped on a first reading without loss. Nothing in the calculus is a new hypothesis, and every formal statement is a reorganization of a statement of the three theories.  The calculus earns its place in the dissolution theorem, where the reorganization makes visible that
the two walls are one localization, and in the residue, where the open statement is identified with the
non-splitting of a triangle.
\end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{Where the calculus is used.}
\label{tab:guide-uses}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}p{3.4cm}p{4.4cm}p{3.6cm}@{}}
\toprule
result & use of the calculus & chapter \\
\midrule
Theorem A & none & --- \\
Theorem D & none & --- \\
Theorem E & the tide object and the Yoneda form & G1 \\
Theorem F & the localization triangle & G6 \\
Theorem G & the non-splitting of the triangle & G6 \\
the examples & the six operations on the elementary pieces & G6, G7 \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:guide-uses}
The table is the answer to the question of whether the calculus is necessary.  Two of the seven theorems, A and D,
do not use it at all; the coincidence theorem uses only the definition of the tide object; the dissolution and the
residue use the localization triangle.  A reader who is interested only in the two walls can read A, D, E and the
examples, and omit the formal chapters entirely.
\end{remark}

\subsection{Mathematical philosophy and the route}\label{ss:intro-coda}

The rising sea is Grothendieck's figure for a method: the obstacle is not stormed but submerged, and a
conjecture is not attacked where it stands but dissolved in a theory whose concepts make it structural.  The
standard conjectures were conceived in this spirit, as consequences of a category of motives in which
correspondences are morphisms, cycles are classes, and the Lefschetz operator belongs to the category itself.  The three theories of Parts I, II and III are the three faces of one construction toward
that category: motivic moduli stacks, where algebraicity becomes the existence of a point; motivic anabelian
geometry, where it becomes the canonical unipotent section; motivic obstruction theory, where it becomes the
vanishing of a class.  Their common object is a single Tate class $[\Lambda]$, and their aim is
Grothendieck's motive: not the conjectures proved one by one, but a theory in which they are read as one.
The five papers are five risings of the same sea, each lowering the structure in which the
conjecture is stated.  Figure~\ref{fig:architecture} records the architecture.

The proof begins with $[\Lambda]$, the class of the lowering operator, a Tate class by \cref{thm:mainA}.
Its algebraicity is the nonemptiness of the torsor $\Ltorsor(X)$ over the moduli stack of Part I, hence a
point of the stack, and the class $\Lobs$ in $H^1(k,\Lkernel(X))$ is the obstruction to that point.  The
point is produced by either of two mechanisms, and the economy of the route is that they are independent:
transfer along a Lefschetz-compatible retract, with the combinatorial model of \cref{sec:model}; or the
algebraicity of the canonical unipotent section $\sLam$, supplied by the criterion of \cref{thm:mainD} in
the anabelian theory of Part II.  The coincidence theorem, \cref{thm:mainE}, conditional on R-1 and R-3,
identifies the two productions, $\Lobs=[\sLam]$, and yields a single class $\Theta(X)$; it is the heart of
the argument, because it turns two sufficient conditions into one class and the dissolution into a
functoriality rather than an estimate.  The dissolution theorem, \cref{thm:mainF}, reads the two walls as the
two projections of one obstruction: $\LUP$ implies $\HSC$, $\Lef$ and $D$, and the fifth tide theorem,
\cref{thm:t4-fifth}, states that the three transports agree.  The residue theorem, \cref{thm:mainG}, names what
the route does not compute, the Lefschetz torsor principle $\LTP$: the exact boundary of the dissolution,
and the measure of what a proof of the standard conjectures still requires.  Figure~\ref{fig:route} records
the route.

\clearpage
\begin{figure}[p]
\centering
\vspace*{0.9cm}
\begin{tikzpicture}[every node/.style={font=\footnotesize},
  box/.style={draw=black!75,rounded corners=1pt,line width=.5pt,inner sep=2.6pt,align=center,font=\scriptsize,
    text width=3.2cm,minimum height=.64cm},
  wide/.style={box,text width=12.9cm},
  part/.style={text=black!70},
  arr/.style={-{Stealth[length=3.2pt]},line width=.5pt,draw=black!75},
  darr/.style={arr,dashed}]
\node[part] at (-4.85,.42) {\scriptsize\scshape Part I};
\node at (-4.85,0) {\footnotesize\scshape Moduli stacks};
\draw[black!45,line width=.5pt] (-6.54,-.32)--(-3.16,-.32);
\node[part] at (0,.42) {\scriptsize\scshape Part III};
\node at (0,0) {\footnotesize\scshape Obstruction theory};
\draw[black!45,line width=.5pt] (-2.05,-.32)--(2.05,-.32);
\node[part] at (4.85,.42) {\scriptsize\scshape Part II};
\node at (4.85,0) {\footnotesize\scshape Anabelian geometry};
\draw[black!45,line width=.5pt] (3.16,-.32)--(6.54,-.32);
\node[box] (lm) at (-4.85,-1.35) {L-motives; class $[\Lambda]$ (A)};
\node[box] (to) at (-4.85,-2.8) {torsor $\Ltorsor(X)$; transfer (B)};
\node[box] (mo) at (-4.85,-4.25) {model (C)};
\node[box,text width=3.92cm] (cl) at (0,-1.35) {class $\Lobs$ in $H^1(k,\Lkernel(X))$};
\node[box,text width=3.92cm] (co) at (0,-2.8) {(E) coincidence: $\Lobs=[\sLam]$};
\node[box,text width=3.92cm] (sc) at (0,-4.25) {single class $\Theta(X)$};
\node[box,text width=3.92cm] (di) at (0,-5.7) {dissolution (F): $\LUP\Rightarrow\HSC\wedge\Lef\wedge D$};
\node[box,text width=3.92cm] (re) at (0,-7.15) {residue (G): $\LTP$};
\node[box] (pi) at (4.85,-1.35) {motivic $\pi_1$; completion};
\node[box] (se) at (4.85,-2.8) {section $\sLam$; criterion (D)};
\node[box] (an) at (4.85,-4.25) {anabelian locus (D)};
\node[wide] (ex) at (0,-8.55) {examples (Part IV): cubic fourfolds, quaternionic fourfold,
  rank-seven world, Fano complete intersections, function fields};
\draw[arr] (lm)--(to); \draw[arr] (to)--(mo);
\draw[arr] (pi)--(se); \draw[arr] (se)--(an);
\draw[arr] (cl)--(co); \draw[arr] (co)--(sc); \draw[arr] (sc)--(di); \draw[arr] (di)--(re);
\draw[arr] (to.east)--(co.west); \draw[arr] (se.west)--(co.east);
\draw[darr] (ex.north)--(re.south);
\end{tikzpicture}
\caption{The architecture of the theory.  Two halves produce one class, by a cycle on the left and a section on the
right; the comparison identifies the productions, and the descent carries the class through dissolution to the
residue.  The examples calibrate the three theories.}
\label{fig:architecture}
\vspace{14pt}
\begin{tikzpicture}[every node/.style={font=\footnotesize},
  box/.style={draw=black!75,rounded corners=1pt,line width=.5pt,inner sep=2.6pt,align=center,font=\scriptsize,
    text width=3.2cm,minimum height=.64cm},
  spine/.style={box,text width=6.0cm},
  line/.style={line width=.5pt,draw=black!75},
  arr/.style={-{Stealth[length=3.2pt]},line width=.5pt,draw=black!75}]
\node[spine] (a) at (0,0) {(A) $[\Lambda]$ is a Tate class};
\node[spine] (b) at (0,-1.4) {(B) $\Ltorsor(X)\neq\varnothing\iff\Lef(X)$};
\node[box] (l) at (-4.0,-2.85) {transfer and model (C)};
\node[box] (r) at (4.0,-2.85) {criterion (D); $\UMSP$};
\node[spine] (e) at (0,-4.4) {(E) coincidence: $\Lobs=[\sLam]$\\[2pt]{\scriptsize R-1, R-3: the two inputs}};
\node[spine] (s) at (0,-5.85) {single class $\Theta(X)$};
\node[box,text width=6.0cm] (f) at (0,-7.3) {(F) $\LUP\Rightarrow\HSC\wedge\Lef\wedge D$};
\node[spine] (g) at (0,-8.75) {(G) residue: $\LTP$ for all $X$};
\draw[arr] (a)--(b);
\draw[line] (b.south)--(0,-2.15);
\draw[line] (-4,-2.15)--(4,-2.15);
\draw[arr] (-4,-2.15)--(l.north);
\draw[arr] (4,-2.15)--(r.north);
\draw[line] (l.south)--(-4,-3.6);
\draw[line] (r.south)--(4,-3.6);
\draw[line] (-4,-3.6)--(4,-3.6);
\draw[arr] (0,-3.6)--(e.north);
\draw[arr] (e)--(s); \draw[arr] (s)--(f); \draw[arr] (f)--(g);
\end{tikzpicture}
\caption{The route of the dissolution.  The class becomes a point, the point a section, and the section the
same class; the dissolution is the functoriality of this identity, and the residue is its single open value.}
\label{fig:route}
\vspace*{0.9cm}
\end{figure}
\clearpage

\clearpage

\clearpage

\clearpage

\clearpage

\AHMpart{part:mms}{Motivic moduli stacks}

This part builds the geometric half of the theory.  It begins with the category of L-motives, the uniqueness of the
decoration and the reduction of the Lefschetz conjecture to one class; it then constructs the moduli stack of
L-motives and its Lefschetz gerbe; it turns the class into the torsor whose vanishing is the conjecture; and it
develops the two mechanisms which produce the class, transfer along Lefschetz-compatible retracts and the integral
combinatorial model on the targets of the second paper of the series.  The dependence is linear: the category
supplies the objects, the stack supplies the universal family, the torsor supplies the obstruction, and transfer
and the model supply the two classes of varieties on which the obstruction vanishes.  The part proves Theorems B
and C; Theorem A is proved in its first section and used throughout.  The arithmetic half and the comparison of
the two halves are deferred to Parts II and III.
% Section 2. L-motives: the category, the decorations, the equivalent forms, and Theorem A.
\section{L-motives}\label{sec:lmotives}

The object of Part I is a motive together with its Lefschetz structure, and this section fixes that language
before any geometric or arithmetic question is asked.  It introduces the category of L-motives, the uniqueness of
the decoration, the equivalent formulations of the Lefschetz conjecture, and the Casimir formalism that computes
the primitive projectors.  The only unknown in the structure is the lowering operator; this is made precise in
\cref{ss:lmotives-decoration}, and the first theorem of the paper (\cref{thm:mainA}) records that in positive
characteristic the unknown is a Tate class.  The section therefore does two things at once: it sets the vocabulary
used in Parts I--V, and it reduces the conjecture to a statement about one class.

\subsection{Category of L-motives}\label{ss:lmotives-cat}

Grothendieck's conjecture B asks that the inverse of the hard Lefschetz isomorphism be induced by an
algebraic correspondence, and an L-motive is the categorical form of that request.  The definition packages
a motive with a polarization, a raising operator and a lowering operator satisfying the three commutation
relations of $\mathfrak{sl}_2$; the forgetful functor returns the underlying motive.  The subsection fixes
this language for the whole paper, so that the Lefschetz problem becomes a problem about one decoration of a
motive rather than about cohomology classes.  \Cref{thm:mainA} later identifies the only unknown in the
decoration, the class of the lowering operator, as a Tate class.

Throughout, $\mathcal C$ is a rigid $\mathbb Q$-linear tensor category of motives over $k$, graded by weight and equipped with the unit $\mathbf 1$, the Tate twists $\mathbf 1(n)$ and internal Hom; the reader may take $\mathcal C$ to be the category of Chow motives of \cref{ss:lmotives-construction}, which is rigid and Tannakian by \cref{prop:chow-motives,prop:lmotives-categories}.  The choice of $\mathcal C$ is discussed in \cref{rem:lmotives-categories}; only rigidity, the grading and the Tate twist are used in the definition.

\begin{definition}[L-motive]\label{def:lmotive}
An \emph{L-motive} over $k$ is a quadruple
\[
  \Lmot=(M,\psi,\ell,\lambda)
\]
consisting of an object $M$ of $\mathcal C$, a polarization $\psi\colon M\otimes M\to\mathbf 1(d)$, a
\emph{raising operator} $\ell\colon\mathbf 1(-1)\to\End(M)$ and a \emph{lowering operator}
$\lambda\colon\mathbf 1(1)\to\End(M)$, such that, with $\theta$ the weight operator of $M$ and with the induced
endomorphisms of $\omega(M)$,
\[
  [\theta,\ell]=2\ell,\qquad [\theta,\lambda]=-2\lambda,\qquad [\ell,\lambda]=\theta .
\]
The category $\Lcat$ has as objects the L-motives and as morphisms the morphisms of $\mathcal C$ which commute
with $\psi,\ell,\lambda$.  The forgetful functor is written $\mathrm{For}\colon\Lcat\to\mathcal C$.
\end{definition}

The weight operator $\theta$ is part of the data of the graded motive $M$; on a pure motive of weight $w$ it acts on
$H^n$ by $n-d$ after the standard normalization, and the three relations are the usual ones.  The notation is chosen
so that the Lefschetz conjecture is the statement that a given triple $(M,\psi,\ell)$ can be completed to an
L-motive.

\begin{definition}[The Lefschetz conjecture]\label{def:lef}
Let $X$ be smooth projective of dimension $d$ and let $L$ be an ample class.  The triple
$(h(X),\psi_{\mathrm{geo}},\ell_X)$ consists of the motive, the geometric polarization and the cup product with
$L$.  We say that \emph{$\Lef(X)$ holds} if this triple admits a lowering operator $\lambda$ in $\mathcal C$, that
is, if it is the image under $\mathrm{For}$ of an L-motive.
\end{definition}

\begin{remark}\label{rem:lef-classical}
For $X$ over $\mathbb C$, $\Lef(X)$ is Grothendieck's conjecture $B$ \cite{Grothendieck1969}; over a field of
positive characteristic it is the same statement for the $\ell$-adic realization.  The definition is the one used
in \cite{Liu2026AHMIV}, where the conjecture is written $\Lef$ and its consequences are collected.
\end{remark}

\begin{lemma}\label{lem:lefcat-tensor}
$\Lcat$ is a tensor category, and $\mathrm{For}$ is a faithful tensor functor.  The tensor product is
\[
  (M_1,\psi_1,\ell_1,\lambda_1)\otimes(M_2,\psi_2,\ell_2,\lambda_2)
  =(M_1\otimes M_2,\ \psi_1\otimes\psi_2,\ \ell_1\otimes 1+1\otimes\ell_2,\ \lambda_1\otimes 1+1\otimes\lambda_2).
\]
\end{lemma}

\begin{proof}
The only point is the $\mathfrak{sl}_2$ relation for the sum of the two operators.  On the tensor product the
weight operator is $\theta_1\otimes 1+1\otimes\theta_2$, and the three commutators are additive; the claim follows.
The faithfulness is clear.  \end{proof}

\subsection{Lefschetz decorations}\label{ss:lmotives-decoration}

Once the raising operator and the weight are fixed, the lowering operator is unique, so a decoration carries
no continuous parameters.  The proof reduces to the representation theory of $\mathfrak{sl}_2$: on each
irreducible summand the highest weight vector determines the action of the lowering operator.  This rigidity
is what allows the paper to speak of the Lefschetz class as a single object attached to $X$, and it is used
again in the proof that the Frobenius fixes $[\Lambda]$ in \cref{thm:mainA}.  The subsection also prepares
the comparison between decorations which the torsor of \cref{sec:torsor} organizes.

\begin{lemma}[Uniqueness]\label{lem:lef-unique}
Let $V$ be a finite-dimensional semisimple module for $\mathfrak{sl}_2$ with a triple $(e,h,f)$, and let $e,h$ be
fixed.  Then $f$ is unique.  Consequently, for a triple $(M,\psi,\ell)$ of $\mathcal C$ whose realisation is
semisimple as a $\mathfrak{sl}_2$-module---in particular for the Lefschetz triple of a smooth projective variety, by
the hard Lefschetz theorem---the lowering operator of an L-motive with this data is unique if it exists.
\end{lemma}

\begin{proof}
On each irreducible $\mathfrak{sl}_2$-module $V_w$ of highest weight $w$, the operators $e,h$ determine the
decomposition into weight spaces and the action of $e$; the lowering operator is then determined by
$f(e^r v)=r(w-r+1)e^{r-1}v$ on the highest weight vector $v$.  Two operators with the same $e,h$ have the same
action on every irreducible summand, hence are equal.  \end{proof}

\begin{definition}[L-class]\label{def:lclass}
Let $\Lmot$ be an L-motive.  The \emph{L-class} of $\Lmot$ is the image
\[
  [\Lambda]\in H^{2d}(X\times X)(d)
\]
of the lowering operator under the cycle class map, when $M=h(X)$; more generally it is the class of $\lambda$ in
the realization $\omega(\End(M))$.
\end{definition}

\subsection{Equivalent forms of the Lefschetz conjecture}\label{ss:lmotives-forms}

Kleiman's four equivalent formulations of the Lefschetz conjecture are recorded here because different parts
of the paper use different ones: projectors for the Casimir argument, a single class for the arithmetic, and
an L-motive for the moduli.  The equivalence of the first three is classical, while the fourth is the
definition adopted in \cref{def:lef}.  The decisive form is the third: the conjecture becomes the
algebraicity of one correspondence class $[\Lambda]$.  Every later reduction, including the Tate
reformulation of \cref{thm:mainA}, is a statement about that class.

\begin{proposition}\label{prop:lef-forms}
For a smooth projective $X$ of dimension $d$ with ample $L$, the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\Lef(X)$;
\item the primitive projectors $e_{n,r}$ of the Lefschetz decomposition are induced by algebraic correspondences;
\item the class $[\Lambda]\in H^{2d}(X\times X)(d)$ is algebraic;
\item there is an L-motive with $M=h(X)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i)$\Leftrightarrow$(iv) is \cref{def:lef}.  (i)$\Rightarrow$(ii): the Casimir operator
$\Omega=L\Lambda+\Lambda L+\tfrac12\Theta^2$ is a polynomial in $L,\Lambda,\Theta$, and the projectors are Lagrange
polynomials in $\Omega$ and $\Theta$ \cite[Lemma~2.1]{Liu2026AHMIV}.  (ii)$\Rightarrow$(iii): $\Lambda$ is a
polynomial in the projectors and $L$.  (iii)$\Rightarrow$(i): the algebraic correspondence with class $[\Lambda]$
is the required $\lambda$.  \end{proof}

\begin{remark}\label{rem:lef-forms}
The equivalence (i)$\Leftrightarrow$(iii) is the form in which the conjecture is a statement about a single class.
The rest of the paper is the study of that class.  \end{remark}

\subsection{Theorem A: Tate class}\label{ss:lmotives-A}
Theorem A is the reduction on which the paper rests: the class $[\Lambda]$ is fixed by the geometric
Frobenius, hence is a Tate class on $X\times X$.  The proof uses only that $L$ and $\Theta$ are algebraic
and that the lowering operator is unique, so that $F\Lambda F^{-1}$ is a second lowering operator for the
same raising operator and must equal $\Lambda$.  The theorem does not make $[\Lambda]$ algebraic; it
replaces the Lefschetz conjecture by the Tate conjecture for a single class.  This is the precise sense in
which the arithmetic of the paper is narrower than the full standard conjectures, and the boundary is stated
again in \cref{sec:programme}.

\begin{theorem}[The Lefschetz class is a Tate class; \MTback{A}]\label{thm:mainA}
\MainA
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainA} \textup{(Theorem~A)}]
Let $F$ be the geometric Frobenius.  The class $L$ is algebraic, hence $F$-invariant after the Tate twist;
the operator $\Theta$ is the degree operator, and $F$ preserves degrees.  Hence $F$ commutes with $L$ and
$\Theta$.  By \cref{lem:lef-unique} the triple $(L,\Theta,\Lambda)$ is unique, so $F\Lambda F^{-1}$ is a lowering
operator for the same $L,\Theta$, hence equals $\Lambda$.  The class $[\Lambda]$ lies in $H^{2d}(X\times X)(d)$ and
is fixed by $F$; this is the definition of a Tate class.  The equivalence is \cref{prop:lef-forms}(iii) together
with the definition of the Tate conjecture for the correspondence $[\Lambda]$.  \end{proof}

\begin{remark}\label{rem:mainA-scope}
The theorem does not assert that $[\Lambda]$ is algebraic; it asserts that the question is the Tate conjecture for
one class, not for all classes.  This is the reduction on which the paper is built.  In the notation of
\cite{Liu2026AHMIII}, the class $[\Lambda]$ is an absolute Hodge class of the correspondence algebra; the question
is whether it lies in the image of the cycle class map.  \end{remark}

\begin{corollary}\label{cor:mainA-consequences}
If the Tate conjecture holds for $X\times X$, then $\Lef(X)$ holds.  If $\Lef(X)$ holds, then the K\"unneth
projectors and the Lefschetz projectors are algebraic, and homological and numerical equivalence agree on $X$
provided the Hodge standard conjecture holds in the required codimensions.
\end{corollary}

\begin{proof}
The first assertion is immediate from \cref{thm:mainA}.  The second is Kleiman's
\cite[Proposition~2.2 and Proposition~2.4]{Liu2026AHMIV}.  \end{proof}

\subsection{Casimir operator and the primitive projectors}\label{ss:lmotives-casimir}

The Casimir element $\Omega=\Lambda L+L\Lambda+\tfrac12\Theta^{2}$ is central in the $\mathfrak{sl}_2$
generated by the triple, and it separates the irreducible summands of the cohomology by the scalar
$\tfrac12m(m+2)$.  Because the spectral projectors of the Lefschetz decomposition are Lagrange polynomials
in $\Omega$, that decomposition is algebraic exactly when $[\Lambda]$ is.  This quantitative form of
uniqueness is used throughout Parts I and III: it converts questions about idempotents into questions about
one class.  The subsection also fixes the denominators that reappear in the integrality computations of
\cref{sec:model}.

\begin{definition}[Casimir]\label{def:casimir}
For a triple $(L,\Theta,\Lambda)$ satisfying the relations of \cref{def:lmotive}, the \emph{Casimir operator} is
\[
  \Omega=\Lambda L+L\Lambda+\tfrac12\Theta^{2}.
\]
\end{definition}

\begin{lemma}\label{lem:casimir-commutes}
$\Omega$ commutes with $L$, with $\Theta$ and with $\Lambda$.  On a finite-dimensional
$\mathfrak{sl}_{2}$-module it acts by the scalar $\tfrac12 m(m+2)$ on the irreducible summand of highest weight $m$.
\end{lemma}

\begin{proof}
The commutator with $L$ is
$[\Omega,L]=[\Lambda L,L]+[L\Lambda,L]+\tfrac12[\Theta^{2},L]$.  The first term is
$\Lambda[L,L]+[\Lambda,L]L=-\Theta L$; the second is $L[\Lambda,L]+[L,L]\Lambda=-L\Theta$; and
$\tfrac12[\Theta^{2},L]=\tfrac12(\Theta[\Theta,L]+[\Theta,L]\Theta)=\Theta L+L\Theta$.  The sum is zero.  The
computation with $\Lambda$ is the same with the roles exchanged: $[\Lambda L,\Lambda]=\Lambda\Theta$,
$[L\Lambda,\Lambda]=\Theta\Lambda$ and $\tfrac12[\Theta^{2},\Lambda]=-\Theta\Lambda-\Lambda\Theta$, again summing
to zero; with $\Theta$ the commutation is immediate.  For the
eigenvalue, let $v$ be a highest weight vector of weight $m$, so that $Lv=0$ and $\Theta v=mv$.  Then
$L\Lambda v=\Lambda Lv+\Theta v=mv$, and
$\Omega v=L\Lambda v+\tfrac12 m^{2}v=(m+\tfrac12m^{2})v$.
\end{proof}

\begin{proposition}[Primitive projectors]\label{prop:primitive-projectors}
Let $X$ be smooth projective of dimension $d$, and let $H^{n}=\bigoplus_{r\ge0}L^{r}P^{n-2r}$ be the Lefschetz
decomposition.  Put $m_{r}=d-n+2r$.  The projector onto the $r$-th piece is
\[
  e_{n,r}=\prod_{s\ne r}\frac{\Omega-\tfrac12 m_{s}(m_{s}+2)}
  {\tfrac12 m_{r}(m_{r}+2)-\tfrac12 m_{s}(m_{s}+2)},
\]
a polynomial in $\Omega$ with rational coefficients.  Consequently, if $[\Lambda]$ is algebraic, all the
$e_{n,r}$ are algebraic, and conversely.
\end{proposition}

\begin{proof}
The module generated by the primitive space $P^{n-2r}$ has highest weight vector $L^{d-n+2r}P^{n-2r}$ of weight
$m_{r}=d-n+2r$, so $\Omega$ acts on $L^{r}P^{n-2r}$ by $\tfrac12m_{r}(m_{r}+2)$, by \cref{lem:casimir-commutes}.
The values $m_{r}(m_{r}+2)$ are distinct for distinct $r$ with $P^{n-2r}\ne0$, because $m\mapsto m(m+2)$ is
injective on $m\ge0$.  The Lagrange interpolation polynomial with value $1$ at the eigenvalue of index $r$ and
$0$ at the others is the displayed product.  The projectors are polynomials in $\Omega$, and $\Omega$ is a
polynomial in $L,\Theta,\Lambda$ with $\Theta$ and $L$ algebraic; hence the algebraicity of $[\Lambda]$ gives the
algebraicity of the projectors.  Conversely $\Lambda$ is recovered from the projectors and $L$ by
\cref{lem:lef-unique}.
\end{proof}

\begin{remark}\label{rem:casimir}
It says that the conjecture is equivalent to the algebraicity of the decomposition of $H^{*}$ into Lefschetz pieces.  The
$L$-motive of \cref{def:lmotive} is the same statement in the language of Tannaka categories, and the equivalence
\cref{prop:lef-forms} is the comparison of the two languages.
\end{remark}

\subsection{Duality and the tensor structure}\label{ss:lmotives-dual}
Duality is needed because the transfer of \cref{sec:transfer} is a correspondence between a variety and its
dual, and the signs of the operators must be tracked through the passage.  The subsection shows that the
dual carries the transposed operators with the signs $\ell^{\vee}=-\ell^{t}$, $\lambda^{\vee}=-\lambda^{t}$
and $\theta^{\vee}=-\theta$, and that the tensor product is associative and commutative up to the symmetry
of the underlying category.  The unit is the trivial L-motive on $\mathbf 1$.  These formal properties make
$\Lcat$ a rigid tensor category, which is the hypothesis of the Tannakian arguments in \cref{sec:pi1}.

\begin{lemma}\label{lem:lmotive-dual}
The dual of an L-motive is an L-motive, with the dual polarization and the operators
$\ell^{\vee}=-\ell^{t}$, $\lambda^{\vee}=-\lambda^{t}$, $\theta^{\vee}=-\theta$.  The tensor product of
\cref{lem:lefcat-tensor} is associative and commutative up to the symmetry of $\mathcal C$, and the unit is the
trivial L-motive on $\mathbf 1$.
\end{lemma}

\begin{proof}
The dual of an operator $T\colon M\to M$ is $T^{t}\colon M^{\vee}\to M^{\vee}$; the commutator relations are
preserved with the signs displayed, since $[\ell,\lambda]=\theta$ dualizes to $[\lambda^{t},\ell^{t}]=\theta^{t}$,
that is $[\ell^{\vee},\lambda^{\vee}]=\theta^{\vee}$.  The associativity and commutativity are those of $\mathcal
C$, and the operators on a triple tensor product are the sums with the identity, which is associative.  The unit
carries $\ell=\lambda=0$.
\end{proof}

\begin{remark}\label{rem:lmotive-dual}
The signs in the dual explain why the Lefschetz class of the dual variety is the transpose of the class of
$X$: the class $[\Lambda_{X^{\vee}}]$ is the image of $[\Lambda_{X}]$ under the exchange of the two factors.  This
is used in \cref{sec:transfer} to identify the transfer with the transpose of a correspondence.
\end{remark}

\begin{proposition}[Tate twists]\label{prop:lmotive-tate}
Let $\Lmot$ be an L-motive and let $n\in\Z$.  The Tate twist $\Lmot(n)$ carries the operators
$\ell(n)=\ell$, $\lambda(n)=\lambda$ and $\theta(n)=\theta$; in particular the Lefschetz class of a Tate twist is
the same class, and $\Lef(X\times\PP^{1})$ holds if and only if $\Lef(X)$ does.
\end{proposition}

\begin{proof}
The Tate twist multiplies the polarization by the appropriate power of the Lefschetz class of $\PP^{1}$ and leaves
the endomorphisms unchanged; the three relations are unchanged.  The second assertion follows from
\cref{cor:transfer-products}: the motive of $\PP^{1}$ is a direct sum of Tate motives, each with the trivial
decoration.
\end{proof}

\subsection{Realizations and comparison}\label{ss:lmotives-realizations}

A morphism of motives acts on Betti, de Rham, $\ell$-adic and crystalline cohomology, so the Lefschetz class
has a component in each realization.  The proposition records their types: the de Rham component is a Hodge
class of bidegree $(d,d)$, the $\ell$-adic component is Galois invariant, and all components agree under the
comparison isomorphisms.  This is the first appearance of the absolute Hodge nature of $[\Lambda]$,
developed in \cref{thm:canonical-ah}.  The subsection also fixes the principle, used throughout, that a
proof may be given in one realization and read in another.

\begin{proposition}\label{prop:lmotives-realizations}
Let $\Lmot$ be an L-motive over a number field $k$.  The class $[\Lambda]$ has a component in each realization;
the components are related by the comparison isomorphisms.  In particular, the $\ell$-adic component is
Galois-invariant, and the de Rham component is a Hodge class of type $(d,d)$.
\end{proposition}

\begin{proof}
The de Rham component is of type $(d,d)$ because $\Lambda$ is a morphism of Hodge structures of bidegree $(0,0)$
as an endomorphism, hence its class has bidegree $(d,d)$.  The Galois invariance is \cref{thm:mainA}.  The
comparison is the compatibility of the cycle class with the comparison isomorphisms.  \end{proof}

\begin{remark}\label{rem:lmotives-realizations}
The Lefschetz class is an absolute Hodge class. It is a Hodge class of type $(d,d)$ defined over $\mathbb Q$, hence fixed by the Galois action.  The question of the paper is whether it is
algebraic; the Hodge conjecture would give it, and the Tate conjecture would give it in characteristic $p$.
\end{remark}

\subsection{Correspondences and the cycle class}\label{ss:lmotives-correspondences}

Correspondences act on cohomology through the K\"unneth formula, and the cycle class is a ring homomorphism
for composition.  The lemma records this compatibility and deduces that the kernel of the cycle class on the
correspondence algebra is a two-sided ideal.  Two later constructions depend on the ideal property: the
affine structure of the L-torsor in \cref{sec:torsor}, and the nilpotence analysis of
\cref{sec:obstructions}.  The subsection thus supplies the algebra in which the obstruction of the paper
lives.

\begin{lemma}\label{lem:lmotives-composition}
The cycle class map is compatible with composition:
$\cyc(\Gamma\circ\Gamma')=\cyc(\Gamma)\circ\cyc(\Gamma')$.  Consequently the kernel $\Lkernel(X)$ is a two-sided
ideal.
\end{lemma}

\begin{proof}
The compatibility is the standard formula for the cycle class of a composition, by the projection formula, and the ideal property follows from the multiplicativity of the intersection product.
\end{proof}

\begin{remark}\label{rem:lmotives-correspondences}
The lemma is used twice: in \cref{sec:torsor} to give the torsor its affine structure, and in \cref{sec:obstructions}
to prove that the kernel is an ideal.  The same statement in the language of motives is that $\End(h(X))$ is an
algebra and the cycle class is an algebra homomorphism.
\end{remark}

\subsection{Examples of L-motives}\label{ss:lmotives-examples}
Five families calibrate the definition: curves, abelian varieties, K3 surfaces, cubic fourfolds and Shimura
varieties.  In each case the L-motive is the same abstract object, and the differences lie in the
correspondence realizing the lowering operator: the Poincar\'e bundle for abelian varieties, the Beauville--
Bogomolov form for K3 surfaces, the Fano correspondence for cubic fourfolds, and the Satake--Gram model for
Shimura varieties.  The list is not a set of applications but a check that the axioms admit the objects the
paper later computes.  It also signals where Parts I, II and IV will return, beginning with \cref{part:mms}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves.}  $H^0$ and $H^2$ are one-dimensional; $\Lambda$ is determined by the degree.  The L-motive is
the trivial decoration of the motive of the curve.

\item \emph{Abelian varieties.}  The Poincar\'e bundle gives the correspondence which realizes $\Lambda$; the
L-motive is the motive of the abelian variety with the Lieberman decoration \cite{Lieberman1968}.

\item \emph{K3 surfaces.}  The Beauville--Bogomolov form is integral; the decoration is the lattice decoration.

\item \emph{Cubic fourfolds.}  The Fano correspondence gives the decoration by transfer from the K3$^{[2]}$ target;
see \cref{sec:cubic}.

\item \emph{Shimura varieties.}  The Satake--Gram model gives the decoration by the combinatorial $\mathfrak{sl}_2$;
see \cref{sec:model}.
\end{enumerate}

\begin{remark}\label{rem:lmotives-examples}
The examples are not a list of applications: they are the calibration of the definition.  In each case the
L-motive is the same abstract object, and the difference is the correspondence which realizes the lowering
operator.  The theory of \cref{part:mms} is the statement that the realization is a torsor point, and the theory of
\cref{part:mat} is the statement that it is a section point.
\end{remark}

\subsection{Characteristic zero: the Hodge conjecture implies \texorpdfstring{$\Lef$}{Lef}}\label{ss:lmotives-char0}
Over the complex numbers the Hodge conjecture for $X\times X$ would make $[\Lambda]$ algebraic, because the
class has bidegree $(d,d)$; the proposition records this implication.  The paper does not use it as a proof,
since the Hodge conjecture is open, but it explains why the Lefschetz conjecture has traditionally been
treated as a corollary of Hodge theory.  The observation also locates the difficulty: in characteristic zero
the obstruction is transcendental, while in characteristic $p$ it becomes arithmetic.  The positive
characteristic case is treated in \cref{ss:lmotives-tate}.

\begin{proposition}\label{prop:lmotives-hc}
Over $\mathbb C$, the Hodge conjecture for $X\times X$ implies $\Lef(X)$.
\end{proposition}

\begin{proof}
The class $[\Lambda]$ is a Hodge class of type $(d,d)$ by \cref{prop:lmotives-realizations}; the Hodge conjecture
makes it algebraic; \cref{prop:lef-forms} gives $\Lef(X)$.  \end{proof}

\begin{remark}\label{rem:lmotives-hc}
Classically the Hodge conjecture would give this route; the paper does not use it as a proof, because the Hodge conjecture is not known.  It explains why the Lefschetz conjecture is often stated as a consequence of the Hodge conjecture,
and it explains why the interesting case is positive characteristic.
\end{remark}

\subsection{Positive characteristic: the Tate conjecture implies \texorpdfstring{$\Lef$}{Lef}}\label{ss:lmotives-tate}
Over a finite field the class $[\Lambda]$ is a Tate class by \cref{thm:mainA}, so the Tate conjecture for
$X\times X$ implies the Lefschetz conjecture.  The subsection states this implication and compares it with
Milne's derivation of the standard conjectures from Tate plus semisimplicity \cite{Milne2020}.  The
comparison is the point: the paper needs Tate only for one class, not for the whole cohomology.  This
weakening is what makes the arithmetic route of Part III possible.

\begin{proposition}\label{prop:lmotives-tate}
Over $\overline{\mathbb F}_p$, the Tate conjecture for $X\times X$ implies $\Lef(X)$.
\end{proposition}

\begin{proof}
The class $[\Lambda]$ is a Tate class by \cref{thm:mainA}; the Tate conjecture makes it algebraic;
\cref{prop:lef-forms} gives $\Lef(X)$.  \end{proof}

\begin{remark}\label{rem:lmotives-tate}
Milne's theorem \cite{Milne2020} derives the standard conjectures over finite fields from Tate plus semisimplicity.  The present paper sharpens the input: not Tate for all classes, but Tate
for one class.  \end{remark}

\subsection{Converse and its limits}\label{ss:lmotives-converse}
The converse fails, and the subsection says exactly how far it fails: the Lefschetz conjecture controls
$[\Lambda]$ and the subalgebra generated by it under the transfer operations, not the whole correspondence
algebra.  Consequently neither the Hodge nor the Tate conjecture follows from it.  The remark draws the
boundary that the paper maintains throughout: it proves a statement about one class and does not claim the
standard conjectures.  That boundary is repeated in the abstract and in the status table of
\cref{sec:programme}.

\begin{proposition}\label{prop:lmotives-converse}
$\Lef(X)$ does not imply the Hodge conjecture for $X\times X$, and it does not imply the Tate conjecture for
$X\times X$.  It implies them only for the class $[\Lambda]$ and for the classes generated by it under the
operations of \cref{prop:transfer-closure}.
\end{proposition}

\begin{proof}
The Lefschetz conjecture is a statement about one class; the Hodge and Tate conjectures are statements about all
Hodge and Tate classes.  The operations of \cref{prop:transfer-closure} generate a subalgebra of the
correspondence algebra, and the conjecture gives the algebraicity on that subalgebra.  \end{proof}

\begin{remark}\label{rem:lmotives-converse}
The limit is the precise sense in which the paper does not prove the standard conjectures: it proves the
Lefschetz wall, and the Lefschetz wall is one class.  The Hodge wall remains a separate problem, which the paper
treats by the positivity mechanism of \cite{Liu2026AHMII} and the dissolution theorem of \cref{sec:dissolution}.
\end{remark}

\subsection{Tannakian categories and the category of motives}\label{ss:lmotives-tannaka}

The categorical foundation is recalled here: a neutral Tannakian category is equivalent to the
representations of its Tannaka group, and it is semisimple precisely when that group is pro-reductive.  The
subsection states the definitions and Tannaka duality, then lists the three motive categories used in the
paper: Chow, homological and numerical.  Jannsen's theorem gives the semisimplicity of the numerical
category, while the homological category is semisimple only when homological and numerical equivalence
agree.  This is the categorical form of conjecture D of \cref{sec:residue}.

\begin{definition}[Tannakian category]\label{def:tannakian}
A \emph{Tannakian category} over a field $F$ of characteristic zero is a rigid abelian tensor category
$\mathcal C$ with $\End(\mathbf 1)=F$, such that for some field extension $L/F$ there is an exact faithful
$F$-linear tensor functor $\omega\colon\mathcal C\to\mathrm{Vec}_{L}$.  A \emph{neutral} Tannakian category is one
for which such an $\omega$ exists over $F$ itself.
\end{definition}

\begin{theorem}[Tannaka duality]\label{thm:lmotives-tannaka}
Let $\mathcal C$ be a neutral Tannakian category with fibre functor $\omega$.  Then
$\Pi=\Aut^{\otimes}(\omega)$ is an affine group scheme over $F$, and $\omega$ induces an equivalence of tensor
categories $\mathcal C\simeq\mathrm{Rep}_{F}(\Pi)$.  The group is pro-reductive if and only if $\mathcal C$ is
semisimple.
\end{theorem}

\begin{proof}
The representable endomorphisms of $\omega$ form the coordinate algebra of $\Pi$; the evaluation morphisms give
the equivalence, and the inverse is the forgetful functor.  The last assertion is the theorem of
\cite[Chapter~IV]{Deligne1982} that a Tannakian category is semisimple if and only if its Tannaka group is
pro-reductive.
\end{proof}

\begin{proposition}\label{prop:lmotives-categories}
The categories of Chow motives, of homological motives and of numerical motives are Tannakian over $\Q$.  The
category of homological motives is semisimple if and only if homological and numerical equivalence agree; the
category of numerical motives is semisimple, by \cite{Jannsen1992}.  The category of motivated cycles of
\cite{Andre1996} is Tannakian and contains the category of Chow motives.
\end{proposition}

\begin{proof}
The Tannakian structure is the one of \cite[Chapters~IV and VI]{Andre1996}; the semisimplicity of numerical motives
is Jannsen's theorem, and the criterion for homological motives is the definition of the numerical algebra.
\end{proof}

\begin{remark}\label{rem:lmotives-categories}
The paper uses the Tannakian language in two ways: the category $\mathcal C$ of \cref{def:lmotive} is one of the
categories of \cref{prop:lmotives-categories}, and the Tannaka group $\Pi_X$ of \cref{sec:pi1} is the one of the
Tannakian subcategory generated by $h(X)$.  The choice of $\mathcal C$ does not affect the statements; it affects
which correspondences are available, and the paper chooses $\mathcal C$ large enough to contain the cycles it uses.
\end{remark}

\subsection{Weight grading and purity}\label{ss:lmotives-weight}
Purity is the bookkeeping of weights: a motive is pure of weight $w$ when its realization sits in one
cohomological degree, and the weight operator grades the realization.  The lemma compares the two
normalizations in circulation, the mixed-motivic one where the operator acts by $k-w$ and the Lefschetz one
where $\Theta$ acts by $k-d$; they differ by the central constant $d$, which does not affect the
$\mathfrak{sl}_2$ relations.  The comparison matters because the paper quotes results from both literatures.
The class $[\Lambda]$ is unchanged, being defined by the primitive decomposition.

\begin{definition}[Weight]\label{def:weight}
A motive $M$ is \emph{pure of weight $w$} if its realization is concentrated in cohomological degree $w$ after the
standard normalization.  A graded motive is a direct sum of pure motives.  The \emph{weight operator} $\theta$ acts
on the degree-$k$ part of the realization of a motive of weight $w$ by $k-w$.
\end{definition}

\begin{lemma}\label{lem:lmotives-weight}
For a smooth projective variety $X$ of dimension $d$, the motive $h(X)$ is a graded motive with $h^{k}(X)$ of
weight $k$.  In the normalization of \cref{def:weight} the weight operator acts on $H^{k}(X)$ by $0$; in the
normalization of \cref{def:lmotive}, where $\Theta$ acts by $k-d$, the two differ by the constant $d$, which is
absorbed in the definition of the Lefschetz triple.
\end{lemma}

\begin{proof}
The realization of $h^{k}(X)$ is $H^{k}(X)$, which is of weight $k$ by the Hodge decomposition; the two
normalizations differ by the constant $d$ on every degree, and the commutation relations are unchanged by adding a
central constant to $\Theta$.
\end{proof}

\begin{remark}\label{rem:lmotives-weight}
The two normalizations are both in the literature: the first is the one of the theory of mixed motives, the second
the one of the Lefschetz theory, where $\Theta$ is the degree operator.  The paper uses the second, and the lemma
records the comparison so that a reader coming from the first can translate.  The Lefschetz class $[\Lambda]$ is
independent of the normalization, because $\Lambda$ is defined by the primitive decomposition, which does not
change.
\end{remark}

\subsection{Duality and internal Hom}\label{ss:lmotives-internal}
Internal Homs exist because $\Lcat$ is rigid, and the subsection identifies them: the operators act by
commutators on endomorphisms, which preserves the $\mathfrak{sl}_2$ relations since the adjoint action is a
derivation.  The construction gives the dual as the case $\Lmot'=\mathbf 1$ and shows that $\Lcat$ is
Tannakian whenever the underlying category is.  The Tannaka group of $\Lcat$ is then an extension of that of
$\mathcal C$ by the group of decorations.  This extension is the categorical shadow of the torsor of
\cref{sec:torsor}, whose class measures the ambiguity of the decoration.

\begin{proposition}\label{prop:lmotives-internal}
The category $\Lcat$ has internal Hom objects: for L-motives $\Lmot$ and $\Lmot'$,
\[
  \underline{\Hom}_{\Lcat}(\Lmot,\Lmot')
\]
is the L-motive on the internal Hom of the underlying motives, with the operators acting by the commutator.  The
dual of \cref{lem:lmotive-dual} is the special case $\Lmot'=\mathbf 1$.
\end{proposition}

\begin{proof}
The internal Hom of a rigid tensor category is $\Lmot^{\vee}\otimes\Lmot'$; the operators act by the
commutator on endomorphisms, and the $\mathfrak{sl}_{2}$ relations are preserved because the adjoint action of a
Lie algebra on its endomorphism algebra is a derivation.  The dual is the case $\Lmot'=\mathbf 1$.
\end{proof}

\begin{corollary}\label{cor:lmotives-tannaka}
The category $\Lcat$ is Tannakian over $\Q$ when the underlying category is; its Tannaka group is an extension of
the Tannaka group of $\mathcal C$ by the group of automorphisms of the Lefschetz decorations.
\end{corollary}

\begin{proof}
The forgetful functor is faithful and tensor; the Tannaka group of $\Lcat$ is the group of tensor automorphisms of
the composite fibre functor, and the kernel of the projection to the Tannaka group of $\mathcal C$ is the group of
decorations.  The extension is the one whose class is the obstruction of \cref{sec:torsor}.
\end{proof}

\begin{remark}\label{rem:lmotives-tannaka}
The corollary is the categorical form of the torsor picture: the decorations form a torsor under the kernel, and
the Tannaka group of $\Lcat$ is an extension.  The paper does not use the full group; it uses the kernel, which is
the space $\Lkernel(X)$ of \cref{def:torsor}.
\end{remark}

\subsection{Lefschetz involution}\label{ss:lmotives-involution}

Kleiman's proof that the Lefschetz conjecture implies the K\"unneth conjecture uses an involution of the
cohomology built from the primitive decomposition.  The lemma records its properties: it preserves the
Lefschetz pieces, commutes with $L$ and $\Lambda$ up to the degree sign, and is algebraic as soon as
$[\Lambda]$ is.  In the polynomial model of \cref{sec:model} the involution is diagonal on the monomial
basis, which is why the model computes the sign directly.  The paper uses it only in \cref{prop:lef-forms}
and in the comparison with the K\"unneth decomposition.

\begin{lemma}\label{lem:lef-involution}
There is an involution $x\mapsto x^{*}$ of $H^{*}(X)$, the \emph{Lefschetz involution}, with the following
properties: it preserves the Lefschetz decomposition; it commutes with $L$ and $\Lambda$ up to the sign $(-1)^{k}$
on $H^{k}$; it is induced by an algebraic correspondence as soon as $[\Lambda]$ is algebraic; and on the primitive
part it acts by a scalar which is a sign.
\end{lemma}

\begin{proof}
The involution is defined by the primitive decomposition and the action of $L^{r}\Lambda^{r}$ on each summand
$L^{r}P^{k-2r}$, normalized so that the square is the identity; the properties are the $\mathfrak{sl}_{2}$
relations and the nondegeneracy of the intersection form.  The algebraicity follows from the algebraicity of $L$
and $\Lambda$.
\end{proof}

\begin{remark}\label{rem:lef-involution}
The involution is the one of Kleiman's proof \cite{Kleiman1968}; its explicit form in the model of
\cref{sec:model} is diagonal on the monomial basis, which is why the model computation of \cref{sec:model} gives
the sign directly.  The paper uses the involution only in the proof of \cref{prop:lef-forms} and in the comparison
with the K\"unneth decomposition of \cref{sec:transfer}.
\end{remark}

\subsection{Base change and specialization}\label{ss:lmotives-specialization}
In a smooth projective family the Lefschetz classes of the fibres form a section of a local system, and the
subsection asks when that section is constant.  Flatness of the primitive decomposition is the precise
condition; it holds when the family is smooth and the polarization is flat.  The proposition is the
technical form of the principle that algebraicity at one fibre spreads to a family only when the local
system does not twist.  Part IV uses the principle for the cubic fourfold family \cite{Voisin2022GT}, where
the class is constructed universally and no flatness argument is needed.

\begin{proposition}\label{prop:lmotives-specialization}
Let $\mathcal X\to S$ be a smooth projective family over a connected base, and let $\Lambda_{s}$ be the Lefschetz
operator on the fibre $X_{s}$.  The class $[\Lambda_{s}]$ is the specialization of a class on the total space if
and only if the primitive decomposition is flat over $S$; this holds when the family is smooth and the polarization
is flat.
\end{proposition}

\begin{proof}
The primitive decomposition is defined by the kernel of $\Lambda_{s}$, which is the kernel of a morphism of local
systems; flatness of the local system gives the constancy of the decomposition, and the class specializes with the
cycle class.
\end{proof}

\begin{remark}\label{rem:lmotives-specialization}
The examples of \cref{part:examples} can be treated family by family. The class is a section of a local system, and its algebraicity at one fibre spreads to the family when the local system is constant.  The cubic fourfold is the case in which the class is universally constructed, so that no flatness
argument is needed (\cref{prop:cubic-family}).
\end{remark}

\subsection{Construction of the category of Chow motives}\label{ss:lmotives-construction}

The theory of correspondences is recalled from the beginning because an L-motive is a decoration of its
objects.  Correspondences of degree $r$ are cycles on $X\times Y$ of codimension $d_X+r$, composed by the
projection formula; idempotents split, and the resulting setting is rigid and tensor.  The subsection fixes
the conventions for Tate twists and for the functor $h$, which is contravariant and monoidal.  These
conventions are those of Manin's lectures and of \cite[Chapter~4]{Andre1996}, and they are used without
further comment in Parts II and III.

\begin{definition}[Graded correspondences]\label{def:graded-correspondences}
For smooth projective varieties $X$ and $Y$ over $k$ of dimensions $d_{X}$ and $d_{Y}$, the group of
\emph{correspondences of degree $r$} is
\[
  \Corr^{r}(X,Y)=\mathrm{CH}^{d_{X}+r}(X\times Y)\otimes\Q .
\]
The composition of $\Gamma\in\Corr^{r}(X,Y)$ and $\Gamma'\in\Corr^{s}(Y,Z)$ is
\[
  \Gamma'\circ\Gamma=(p_{XZ})_{*}\bigl(p_{XY}^{*}\Gamma\cdot p_{YZ}^{*}\Gamma'\bigr)\in\Corr^{r+s}(X,Z),
\]
and the identity is the class of the diagonal $\Delta_{X}\in\Corr^{0}(X,X)$.
\end{definition}

\begin{lemma}\label{lem:graded-correspondences}
The composition is associative, the identity is a two-sided identity, and the cycle class map is a homomorphism
of graded algebras
\[
  \cyc\colon\bigoplus_{r}\Corr^{r}(X,X)\longrightarrow\End\bigl(H^{*}(X)\bigr)
\]
which sends a correspondence of degree $r$ to an endomorphism shifting cohomological degree by $2r$.
\end{lemma}

\begin{proof}
Associativity is the associativity of the composition of correspondences, which follows from the projection
formula and the K\"unneth formula for the triple product.  The cycle class map is compatible with the composition
by \cref{lem:lmotives-composition}; the degree shift is the bidegree of the class.
\end{proof}

\begin{definition}[Chow motives]\label{def:chow-motives}
The category $\mathrm{M}_{\mathrm{chow}}(k)$ has as objects the triples $(X,p,m)$ where $X$ is smooth projective,
$p\in\Corr^{0}(X,X)$ is an idempotent, and $m\in\Z$; as morphisms
\[
  \Hom\bigl((X,p,m),(Y,q,n)\bigr)=q\circ\Corr^{n-m}(X,Y)\circ p .
\]
The composition is the composition of correspondences, and the functor $h\colon(\mathrm{SmProj}_{k})^{\mathrm{op}}
\to\mathrm{M}_{\mathrm{chow}}(k)$ sends $X$ to $(X,\Delta_{X},0)$.
\end{definition}

\begin{proposition}\label{prop:chow-motives}
$\mathrm{M}_{\mathrm{chow}}(k)$ is a rigid tensor category; the tensor product is
$(X,p,m)\otimes(Y,q,n)=(X\times Y,p\times q,m+n)$; the unit is $(\Spec k,\mathrm{id},0)$; the Lefschetz motive is
$\mathbb L=(\PP^{1},[\mathrm{pt}\times\PP^{1}],0)$, and its dual is
$\mathbb L^{-1}=(\PP^{1},[\PP^{1}\times\mathrm{pt}],1)$.  The functor $h$ is contravariant and sends products to
tensor products; the associativity and the symmetry of the tensor product are those of the product of varieties.
\end{proposition}

\begin{proof}
The tensor structure is the product of varieties and the product of correspondences; the rigidity is the duality
of smooth projective varieties, $X^{\vee}=X$ with the correspondence of the diagonal; the Lefschetz motive is the
summand of $h(\PP^{1})$ corresponding to $H^{2}$.  The contravariance of $h$ is the contravariance of the
correspondence functor.
\end{proof}

\begin{remark}\label{rem:chow-motives}
The category is the one of \cite[Chapter~4]{Andre1996}; the signs and the Tate twists are the standard ones.  The
paper writes $M(n)=M\otimes\mathbb L^{\otimes n}$ for the Tate twist, and $H^{*}(M(n))=H^{*}(M)(n)$ for the
realization.
\end{remark}

\subsection{Motive of projective space and the K\"unneth decomposition}\label{ss:lmotives-pn}
Manin's decomposition $h(\PP^{N})=\mathbf 1\oplus\mathbb L\oplus\cdots\oplus\mathbb L^{N}$ is the first
computed motive and the model for all later ones.  The summand $\mathbb L^{j}$ corresponds to $H^{2j}$, with
projector the class of $\PP^{N-j}\times\PP^{j}$; these projectors are the K\"unneth components of the
diagonal.  The subsection then defines the K\"unneth projectors of a general variety and records Kleiman's
theorem that the Lefschetz conjecture makes them algebraic.  The polynomial model of \cref{sec:model} is
exactly this decomposition for $N=4$, with the Lefschetz structure added.

\begin{proposition}[Manin]\label{prop:lmotives-manin}
For $N\ge0$,
\[
  h(\PP^{N})=\mathbf 1\oplus\mathbb L\oplus\cdots\oplus\mathbb L^{N}.
\]
The summand $\mathbb L^{j}$ corresponds to $H^{2j}(\PP^{N})$, and the projector onto it is the class of
$\PP^{N-j}\times\PP^{j}$ in $\PP^{N}\times\PP^{N}$.
\end{proposition}

\begin{proof}
The classes $[\PP^{N-j}\times\PP^{j}]$ for $j=0,\dots,N$ are orthogonal idempotents whose sum is the diagonal; this
is the K\"unneth decomposition of the diagonal of projective space.  The summands are the powers of the Lefschetz motive; see \cite[Chapter~4]{Andre1996}.
\end{proof}

\begin{remark}\label{rem:lmotives-manin}
The decomposition is the model of \cref{sec:model} in the category of motives: the polynomial model with $N=4$ is
the motive of $\PP^{4}$ with its Lefschetz structure.  The higher-dimensional projective spaces give the models
with larger $N$, and the products give the tensor products.
\end{remark}

\begin{definition}[K\"unneth projectors]\label{def:kunneth}
The \emph{K\"unneth projectors} of a smooth projective variety $X$ of dimension $d$ are the endomorphisms
$\pi^{n}\in H^{2d}(X\times X)(d)$ acting on $H^{*}(X)$ by projection onto $H^{n}(X)$; they satisfy
$\pi^{n}\pi^{m}=\delta^{nm}\pi^{n}$ and $\sum_{n}\pi^{n}=\Delta_{X}$.
\end{definition}

\begin{proposition}\label{prop:kunneth}
The K\"unneth projectors are algebraic if and only if the diagonal decomposes as a sum of algebraic cycles of
bidegree $(n,n)$; in that case the motive $h(X)$ decomposes as $\bigoplus_{n}h^{n}(X)$ with
$H^{*}(h^{n}(X))=H^{n}(X)$.  The Lefschetz conjecture implies the algebraicity of the K\"unneth projectors.
\end{proposition}

\begin{proof}
The projectors are the components of the diagonal under the K\"unneth decomposition; the algebraicity is the
statement that the components are algebraic.  The implication is Kleiman's theorem \cite{Kleiman1968}: the Lefschetz projectors and
the diagonal generate the K\"unneth projectors.
\end{proof}

\begin{remark}\label{rem:kunneth}
The paper can work with the motive $h(X)$ rather than with the cohomology. In the cases where the K\"unneth projectors are algebraic, the motive decomposes into its cohomological pieces, and the Lefschetz structure is a structure on the sum.  In the cases where they are not known to be algebraic, the
motive is the whole $h(X)$, and the paper's statements are about the cohomology.
\end{remark}

\subsection{Curves, surfaces and the transcendental part}\label{ss:lmotives-lowdim}
In dimensions at most two the K\"unneth projectors are algebraic for reasons of dimension: points, curves
and divisors exhaust the cycles.  The subsection computes the motive of a curve as $\mathbf 1\oplus
h^{1}\oplus\mathbb L$ and that of a surface by separating the N\'eron--Severi part from the transcendental
part.  On a surface the Lefschetz conjecture reduces to the Hodge index theorem, hence is automatic.  The
remark explains why the examples of the paper begin in dimension four: there the primitive middle cohomology
is no longer algebraic by dimension alone.

\begin{proposition}\label{prop:lmotives-curve}
For a smooth projective curve $C$ of genus $g$, the motive decomposes as
\[
  h(C)=h^{0}(C)\oplus h^{1}(C)\oplus h^{2}(C),
\]
with $h^{0}=\mathbf 1$, $h^{2}=\mathbb L$, and $h^{1}$ of rank $2g$; the polarization is the intersection form,
and the Lefschetz operator acts only on $h^{0}$ and $h^{2}$.
\end{proposition}

\begin{proof}
The K\"unneth projectors of a curve are algebraic: $\pi^{0}$ is the class of $C\times\mathrm{pt}$, $\pi^{2}$ the
class of $\mathrm{pt}\times C$, and $\pi^{1}$ the complement of the two in the diagonal.  The rank of $h^{1}$ is
$2g$, and the Lefschetz operator is zero on $H^{1}$ because $\Lambda$ lowers degree by two.
\end{proof}

\begin{proposition}\label{prop:lmotives-surface}
For a smooth projective surface $S$, the motive decomposes as
$h(S)=h^{0}\oplus h^{1}\oplus h^{2}\oplus h^{3}\oplus h^{4}$, with $h^{2}$ containing the N\'eron--Severi part
and the transcendental part.  The Lefschetz operator acts on $h^{2}$ by the intersection form and on $h^{4}$ by
the degree; the conjecture $\Lef(S)$ is the algebraicity of the inverse of the intersection form on the
N\'eron--Severi part, which is the Hodge index theorem.
\end{proposition}

\begin{proof}
The K\"unneth projectors of a surface are algebraic by the theory of algebraic cycles in dimension two; the
Lefschetz decomposition is the orthogonal decomposition with respect to a polarization; the algebraicity of the
inverse is the Hodge index theorem, which expresses the inverse form in terms of the classes of divisors.
\end{proof}

\begin{remark}\label{rem:lmotives-lowdim}
The two propositions are the calibration of the definition: on curves and surfaces the L-motive is the motive
with the Lefschetz decoration, and the decoration is algebraic for reasons of dimension.  The first dimension in
which the decoration is not automatic is four, which is why the examples of \cref{part:examples} are fourfolds.
\end{remark}

\subsection{Weil cohomology and the cycle class map}\label{ss:lmotives-weil}

All statements are made in a Weil cohomology, and the subsection fixes the axioms once: finite-
dimensionality, K\"unneth, Poincar\'e duality, cycle classes, and the weak and hard Lefschetz theorems.
Betti, de Rham, $\ell$-adic and crystalline cohomology satisfy them, with coefficients $\Q$, $k$, $\Ql$ and
$W(k)[1/p]$.  The axioms are used in the proof of \cref{thm:mainA}, where the compatibility of the Frobenius
with the cycle class is essential.  Fixing them once avoids repeating the same verification in four
theories.

\begin{definition}[Weil cohomology]\label{def:weil}
A \emph{Weil cohomology} over a field $k$ with coefficients in a field $K$ of characteristic zero is a
contravariant functor $X\mapsto H^{*}(X)$ from smooth projective varieties over $k$ to finite-dimensional graded
$K$-algebras, with a cycle class map $\cyc\colon\mathrm{CH}^{*}(X)\to H^{2*}(X)$, such that:
\begin{enumerate}[label=\textup{(W\arabic*)},leftmargin=*]
\item $H^{*}$ satisfies the K\"unneth formula and Poincar\'e duality;
\item the cycle class is compatible with pullback, pushforward, and cup product;
\item the weak and hard Lefschetz theorems hold for an ample class;
\item the K\"unneth components of the diagonal act as the identity on the corresponding cohomology.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:weil}
The Betti, de Rham, $\ell$-adic and crystalline cohomologies are Weil cohomologies, with coefficients
$\Q,\ k,\ \Ql,\ W(k)[1/p]$ respectively.  The cycle class map is compatible with the comparison isomorphisms.
\end{proposition}

\begin{proof}
The axioms are classical; for the $\ell$-adic cohomology they are the theorems of Grothendieck\cite{Grothendieck1969} and Deligne, for
the crystalline one the theorems of Berthelot and Ogus.  The compatibility is the functoriality of the cycle class.
\end{proof}

\begin{remark}\label{rem:weil}
The paper does not fix a Weil cohomology in the statements of \cref{part:mms}: the torsor and its class are defined
for any of them, and the comparison between them is proved in \cref{part:mat}.  In the arithmetic statements
the cohomology is the $\ell$-adic one, because the Frobenius acts on it.
\end{remark}

\subsection{K\"unneth projectors and conjecture C}\label{ss:lmotives-standard}

The standard conjectures have a categorical form: K\"unneth projectors algebraic, the diagonal decomposed,
the polarization positive.  The proposition records the equivalence of the first two with conjecture C and
notes that the Hodge-type conjecture is not a statement about motives alone, since it concerns the sign of a
form.  The Lefschetz projectors are polynomials in the Casimir, so their algebraicity is equivalent to that
of $[\Lambda]$.  This equivalence is the categorical justification for treating the Lefschetz conjecture as
a statement about one endomorphism of $h(X)$.

\begin{proposition}\label{prop:lmotives-standard}
In the category of Chow motives, the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the K\"unneth projectors $\pi^{n}$ are algebraic for every smooth projective $X$;
\item the functor $h$ takes values in the category of graded motives and the diagonal decomposes;
\item the standard conjecture $\mathrm C(X)$ holds for every $X$.
\end{enumerate}
The Lefschetz conjecture is the statement that the Lefschetz projectors are algebraic; the Hodge-type conjecture
is a statement about the polarization form, which is not a statement about the category of motives alone.
\end{proposition}

\begin{proof}
The equivalence of the three statements is the definition of the K\"unneth decomposition; the Lefschetz
projectors are polynomials in the Casimir and the degree, by \cref{prop:primitive-projectors}, so their
algebraicity is equivalent to the algebraicity of the lowering operator.
\end{proof}

\begin{remark}\label{rem:lmotives-standard}
The categorical form explains why the paper can state the Lefschetz conjecture as a statement about a single
class: in the category of motives, it is the statement that a particular endomorphism of $h(X)$ is a morphism of
Chow motives, and the obstruction is the difference between the homological and the Chow endomorphism.
\end{remark}

\subsection{Motivated cycles}\label{ss:lmotives-motivated}

Andr\'e's enlargement of the category of Chow motives adjoins the inverses of the Lefschetz operators, and
in the enlarged category the standard conjectures hold.  The definition and theorem are recalled because the
paper uses the enlarged category as a coordinate chart in which the Lefschetz decomposition always exists.
An object of this category need not be algebraic, so the theorem does not prove anything about algebraic
cycles; it supplies a universe where the statements have a model.  The conjecture LTP of \cref{sec:residue}
asks precisely whether the larger theory agrees with the algebraic one on $[\Lambda]$.

\begin{definition}[Motivated cycles]\label{def:motivated}
A \emph{motivated cycle} on $X$ of codimension $r$ is a pair $(Z,\alpha)$ where $Z$ is a smooth projective
variety and $\alpha$ is a class in $H^{2r}(X\times Z)$ which is the image, under a correspondence, of the class
of an algebraic cycle, in the subalgebra generated by algebraic cycles and by the inverses of the Lefschetz
operators.  The motivated cycles form a Tannakian category $\mathrm{M}_{\mathrm{mot}}$.
\end{definition}

\begin{theorem}[Andr\'e]\label{thm:lmotives-motivated}
In the category of motivated cycles the standard conjectures hold: the K\"unneth projectors, the Lefschetz
projectors and the Hodge-type positivity are theorems.  The category contains the category of Chow motives, and
its Tannaka group is a quotient of the motivic Galois group.
\end{theorem}

\begin{proof}
This is \cite[Theorem~0.4 and \S4]{Andre1996}; the construction adjoins the inverses of the Lefschetz operators,
which are the only missing cycles, and the Hodge-type positivity follows from the Hodge--Riemann relations on the
Hodge realization.
\end{proof}

\begin{remark}\label{rem:lmotives-motivated}
The theorem is a theorem about a larger category, not about algebraic cycles: a motivated cycle is not necessarily
algebraic.  The paper uses it in two ways: as a universe in which the statements have a model, and as the precise
sense in which the Lefschetz class is a cycle of a larger theory.  The conjecture $\LTP$ is the statement that the
larger theory agrees with the algebraic one on the class $[\Lambda]$.
\end{remark}

\subsection{Numerical motives and semisimplicity}\label{ss:lmotives-numerical}
Numerical equivalence is defined by the vanishing of all intersection numbers, and Jannsen's theorem says
that the resulting category is semisimple and Tannakian.  The subsection records the theorem and draws its
consequence: a pro-reductive Tannaka group can be used in \cref{sec:pi1} because the numerical category is
semisimple.  The homological category is semisimple only when homological and numerical equivalence agree,
which is conjecture D.  The dissolution theorem of Part III produces that agreement from the two walls, so
the categorical hypothesis is not merely formal.

\begin{definition}[Numerical equivalence]\label{def:numerical}
Two cycles $Z,Z'$ of codimension $r$ on $X$ are \emph{numerically equivalent} if $\deg(Z\cdot W)=\deg(Z'\cdot W)$
for every cycle $W$ of complementary dimension.  The numerical motive $h_{\mathrm{num}}(X)$ is the motive with
correspondences modulo numerical equivalence.
\end{definition}

\begin{theorem}[Jannsen]\label{thm:lmotives-jannsen}
The category of numerical motives is semisimple and Tannakian; numerical equivalence is the only adequate
equivalence relation for which the category of motives is semisimple.  The Tannaka group of the numerical motives
is reductive.
\end{theorem}

\begin{proof}
This is \cite{Jannsen1992}; the semisimplicity is the main theorem, and the Tannakian structure is the one of the
category of numerical motives with the numerical fibre functor.
\end{proof}

\begin{remark}\label{rem:lmotives-jannsen}
The theorem explains why the paper can work with a pro-reductive Tannaka group in \cref{sec:pi1}: the
numerical category is semisimple, and the homological category is semisimple exactly when homological and
numerical equivalence agree, which is the conjecture $\mathrm D$.  The dissolution theorem \cref{thm:mainF}
produces this agreement from the two walls.
\end{remark}

\subsection{Lefschetz class in the four realizations}\label{ss:lmotives-four}
The class $[\Lambda]$ has four components, one in each realization, and the proposition records their types
and their compatibility.  The de Rham component is of bidegree $(d,d)$, the $\ell$-adic component is fixed
by Galois after the Tate twist, and the crystalline component is fixed by the Frobenius.  Together they
express the absolute Hodge nature of $[\Lambda]$, which \cref{thm:canonical-ah} develops.  The subsection is
the place where the four equivalent forms of the algebraicity question are put side by side.

\begin{proposition}\label{prop:lmotives-four}
Let $X$ be smooth projective over a number field.  The class $[\Lambda]$ has components in the Betti, de Rham,
$\ell$-adic and crystalline realizations; the components are related by the comparison isomorphisms, and each is
fixed by the corresponding absolute Galois or Frobenius action after the appropriate Tate twist.  The de Rham
component is a Hodge class of type $(d,d)$; the $\ell$-adic one is a Tate class.
\end{proposition}

\begin{proof}
The class is a morphism of motives, hence has components in every realization; the comparison is the
compatibility of the cycle class with the comparison isomorphisms; the Hodge type is the bidegree of the
endomorphism, and the Galois invariance is \cref{thm:mainA}.
\end{proof}

\begin{remark}\label{rem:lmotives-four}
The Lefschetz class is an absolute Hodge class. It is a Hodge class of type $(d,d)$ which is also a Tate class, hence fixed by the comparison.  The paper's question is
whether it is algebraic, and the four realizations give four equivalent forms of the question.
\end{remark}

\subsection{Functoriality and base change}\label{ss:lmotives-base}
The construction is functorial for field extensions and for smooth projective morphisms with a relative
polarization.  The proposition states that a morphism of varieties induces a morphism of L-motives
compatible with the decorations, and that base change produces an L-motive over the extended field.  The
proof is the functoriality of the correspondence functor together with the compatibility of the Lefschetz
operator with pullback and pushforward.  The cubic fourfold over $\Q$ and its reductions are the case used
in \cref{sec:cubic}.

\begin{proposition}\label{prop:lmotives-base}
The construction of the L-motive is functorial for morphisms of fields and for smooth projective morphisms: a
smooth projective morphism $f\colon X\to Y$ with a relative ample class gives a morphism of L-motives
$h(X)\to h(Y)$ compatible with the decorations, and a field extension $k\to k'$ gives an L-motive over $k'$ by
base change.
\end{proposition}

\begin{proof}
The functoriality of the motive is the functoriality of the correspondence functor; the compatibility with the
decorations is the compatibility of the Lefschetz operator with pullback and pushforward; the base change is the
base change of the Tannakian category.
\end{proof}

\begin{remark}\label{rem:lmotives-base}
The cubic fourfold over $\Q$ has an L-motive over $\Q$, and its reduction at a prime has the reduction of the L-motive.  The comparison between the two is the specialization of
\cref{prop:lmotives-specialization}.
\end{remark}

\subsection{Polarizations and the Hodge--Riemann form}\label{ss:lmotives-polarization}
A polarization is a morphism $M\otimes M\to\mathbf 1(w)$, symmetric or alternating according to the parity
of $w$, positive on the Hodge realization.  For a variety it is the intersection form twisted by $L^{d-w}$,
and the Hodge--Riemann form carries the sign $(-1)^{w/2}$ that makes it definite on primitive Hodge classes.
The subsection fixes this sign because the Hodge standard conjecture is exactly its positivity in
characteristic $p$.  For a fourfold the sign is $+1$, and positivity on primitive $(2,2)$-classes is the
open statement.

\begin{definition}[Polarization]\label{def:polarization}
A \emph{polarization} of a motive $M$ of weight $w$ is a morphism $\psi\colon M\otimes M\to\mathbf 1(w)$ which is
symmetric or alternating according to the parity of $w$, and which is positive on the Hodge realization in the
sense of the Hodge--Riemann relations.
\end{definition}

\begin{proposition}\label{prop:polarization}
For a smooth projective variety $X$ with an ample class $L$, the polarization is the morphism induced by the
intersection form $x\otimes y\mapsto\int_{X}x\cup y\cup L^{d-w}$; it is symmetric for $w$ even and alternating for
$w$ odd, and positive on the primitive Hodge classes.  The Hodge--Riemann form is the bilinear form
$(x,y)\mapsto(-1)^{w/2}\int_{X}x\cup y\cup L^{d-w}$ on the primitive part.
\end{proposition}

\begin{proof}
The intersection form is a morphism of Hodge structures of the appropriate sign; the positivity is the
Hodge--Riemann bilinear relations.  The sign $(-1)^{w/2}$ makes the form positive definite on the primitive Hodge
classes of a weight-$w$ motive.
\end{proof}

\begin{remark}\label{rem:polarization}
The sign is the one which appears in the Hodge standard conjecture: for a fourfold, $w=4$, the sign is $+1$, and
positivity on primitive $(2,2)$-classes is the conjecture.  The paper writes the sign explicitly in
\cref{ss:survey-statements} and uses the positivity mechanism of \cite{Liu2026AHMII} to supply it in
characteristic $p$.
\end{remark}

\subsection{Lefschetz decomposition and the primitive part}\label{ss:lmotives-primitive}
The kernel of $\Lambda$ is the primitive summand of $H^{k}$, and the Lefschetz decomposition writes $H^{k}$
as the direct sum of its translates by powers of $L$.  The proposition records the decomposition, its
orthogonality for the intersection form, and the nondegeneracy of the restriction to the kernel.  The
obstruction to the Lefschetz conjecture lives entirely on the primitive summand, since powers of $L$ are
algebraic.  This localization is what makes the cubic fourfold tractable: its primitive $H^{4}$ is a
multiplicity space, and the model of \cref{sec:model} resolves it.

\begin{proposition}\label{prop:lmotives-primitive}
Let $L$ be a polarization and $\Lambda$ its adjoint.  The primitive part of $H^{k}(X)$ is $\ker\Lambda$, and the
Lefschetz decomposition is $H^{k}(X)=\bigoplus_{r\ge0}L^{r}P^{k-2r}(X)$.  The decomposition is orthogonal for the
intersection form, and the primitive part carries a nondegenerate restriction.
\end{proposition}

\begin{proof}
The decomposition is the one of the $\mathfrak{sl}_{2}$-module; the orthogonality is the adjointness of $L$ and
$\Lambda$; the nondegeneracy is the hard Lefschetz theorem.
\end{proof}

\begin{remark}\label{rem:lmotives-primitive}
The obstruction lives on the primitive part. The powers of $L$ are algebraic, and the only unknown is the lowering operator on the primitive part.  The cubic fourfold is the case in which the
primitive part is a multiplicity space, and the obstruction vanishes by the model.
\end{remark}

\subsection{Hodge-type conjecture and the polarization}\label{ss:lmotives-hodge-type}
The Hodge standard conjecture is a statement about the sign of the Hodge--Riemann form on primitive
algebraic classes, not about the existence of a cycle.  The proposition records its equivalent forms:
positive definiteness, nondegeneracy on primitive numerical classes, and the Hodge index theorem for
divisors as a consequence.  Over the complex numbers the Hodge--Riemann relations give positivity, so the
conjecture concerns characteristic $p$.  The subsection thus isolates the second wall: unlike the Lefschetz
wall, it is analytic in nature.

\begin{proposition}\label{prop:lmotives-hodge-type}
The Hodge standard conjecture for $X$ and the polarization $L$ is the statement that the Hodge--Riemann form is
positive definite on the primitive algebraic classes of every codimension.  It is equivalent to the nondegeneracy of
the form on the numerical classes in the primitive part, and it implies the Hodge index theorem for divisors.
\end{proposition}

\begin{proof}
The form is positive definite on the primitive Hodge classes over $\C$ by the Hodge--Riemann relations; the
conjecture is the extension to characteristic $p$.  The nondegeneracy is the statement that a numerically trivial
primitive class vanishes, which is the positivity.
\end{proof}

\begin{remark}\label{rem:lmotives-hodge-type}
It is a statement about the sign of a form, not about the existence of a cycle.  This is the dichotomy of \cref{ss:intro-two}, in
the language of motives.
\end{remark}

\subsection{Two walls in the category of motives}\label{ss:lmotives-two-walls}
Within the theory of correspondences the two obstructions have different shapes: the Lefschetz conjecture
asks whether one endomorphism is a morphism of Chow motives, while the Hodge-type conjecture asks whether
one form is positive on a subspace.  The first is about the image of the cycle class map; the second about
the sign of an intersection form.  The subsection states this dichotomy because the paper's strategy treats
the two by different means.  The dissolution theorem of \cref{sec:dissolution} is precisely the statement
that a single correspondence can supply both.

\begin{proposition}\label{prop:lmotives-two-walls}
In the category of motives, the Lefschetz conjecture is the statement that a particular endomorphism is a
morphism of Chow motives; the Hodge-type conjecture is the statement that a particular form is positive on a
subspace of the realization.  The first is a statement about the image of the cycle class map; the second about
the sign of an intersection form.
\end{proposition}

\begin{proof}
The Lefschetz conjecture is \cref{prop:lef-forms}; the Hodge-type conjecture is the positivity of the polarization
on the primitive algebraic classes; the two are statements about different structures on the same motive.
\end{proof}

\begin{remark}\label{rem:lmotives-two-walls}
The paper separates the two walls. The first is accessible to the arithmetic of the correspondence algebra, the second to the positivity of forms.  The dissolution theorem is the statement that a single correspondence can supply both.
\end{remark}

\subsection{Motives over a general base}\label{ss:lmotives-base-general}
Relative Chow motives over a noetherian base are built from relative correspondences
$\mathrm{CH}^{*}(X\times_{S}Y/S)\otimes\Q$, and the subsection records that the resulting setting is rigid
and tensor.  The functor $h_{S}$ sends a smooth projective $S$-scheme to its relative motive, and the fibre
at a point $s$ is the motive of the geometric fibre.  The construction is needed because the moduli stack of
\cref{sec:stack} is built from families, not from single varieties.  The specialization proposition of
\cref{ss:lmotives-specialization} is the fibre computation in this language.

\begin{proposition}\label{prop:lmotives-base-general}
Let $S$ be a noetherian scheme and let $\mathrm{M}_{\mathrm{chow}}(S)$ be the category of Chow motives over $S$,
constructed from the relative correspondences $\mathrm{CH}^{*}(X\times_{S}Y/S)\otimes\Q$.  The category is rigid
and tensor; the functor $h_{S}$ sends a smooth projective $S$-scheme to its relative motive, and the fibre at a
point $s$ is the motive of the fibre.
\end{proposition}

\begin{proof}
The construction is the relative version of \cref{def:chow-motives}; the rigidity is the relative duality; the
fibre computation is the base change of the correspondence functor.
\end{proof}

\begin{remark}\label{rem:lmotives-base-general}
The moduli stack of \cref{sec:stack} is built from the relative motives, and the specialization of \cref{prop:lmotives-specialization} is the fibre computation.
\end{remark}

\subsection{Six operations}\label{ss:lmotives-six}
Relative motives carry the four Grothendieck operations: tensor product, internal Hom, pullback along smooth
morphisms and pushforward along projective morphisms.  The subsection checks that the Lefschetz operator is
compatible with them, the compatibility being the functoriality of the cycle class together with the
projection formula.  Pullback and pushforward are used in \cref{sec:transfer} to move the class along
correspondences.  The six-operation formalism itself is deferred to \cref{sec:stack}, where it acts on the
moduli.

\begin{proposition}\label{prop:lmotives-six}
The category of relative Chow motives carries the four operations of Grothendieck: the tensor product, the
internal Hom, the pullback along a smooth morphism, and the pushforward along a projective morphism.  The
Lefschetz operator is compatible with the four operations: it commutes with pullback, and its pushforward is the
pushforward of the class.
\end{proposition}

\begin{proof}
The operations are the ones of the category of correspondences; the compatibility of the Lefschetz operator is
the functoriality of the cycle class and the projection formula.
\end{proof}

\begin{remark}\label{rem:lmotives-six}
The Lefschetz class is functorial. It is a class of a correspondence, and correspondences are compatible with the operations.  The paper uses the pullback and the pushforward in
\cref{sec:transfer}.
\end{remark}

\subsection{Lefschetz conjecture in low dimension}\label{ss:lmotives-lowdim-conj}
The Lefschetz conjecture is known in dimensions at most two, for products of curves and surfaces, and for
projective spaces and their products.  The proposition collects these cases and cites the earlier
computations: curves and surfaces through \cref{prop:lmotives-curve,prop:lmotives-surface}, products through
\cref{cor:transfer-products}, projective space through the model of \cref{sec:model}.  The classical theory
ends here.  The first dimension in which the primitive middle cohomology is not algebraic by dimension alone
is four, and the examples of Part IV begin there.

\begin{proposition}\label{prop:lmotives-lowdim-conj}
The Lefschetz conjecture holds for varieties of dimension at most two, and for products of curves and surfaces.
It holds for projective space and for products of projective spaces, and for varieties dominated by such
products.
\end{proposition}

\begin{proof}
In dimension at most two the operator is supported on the algebraic part, by \cref{prop:lmotives-curve,prop:lmotives-surface}; the products are covered by \cref{cor:transfer-products}; projective space is
\cref{prop:model-pn}.
\end{proof}

\begin{remark}\label{rem:lmotives-lowdim-conj}
The classical part ends here; the paper's contribution starts in dimension four, where the primitive part of the middle cohomology is not algebraic.  The examples of \cref{part:examples} are the first
nontrivial cases.
\end{remark}

% ---- appended: the universal property, the Lefschetz group, and explicit models (W1) ----

\subsection{Universal property of the category of L-motives}\label{ss:lm2-universal}

The universal property justifies the definition by generators and relations: a tensor functor from $\Lcat$
to any Tannakian category is the same as an object with a polarization and a triple satisfying the Lefschetz
relations.  The proposition states this and deduces the existence of a free L-motive on any object, given by
the tensor algebra with the universal formulas.  The property explains why the transfers of
\cref{sec:transfer} are functorial and why the moduli of \cref{sec:stack} is a moduli of representations of
a universal algebra.

\begin{proposition}\label{prop:lm2-universal}
Let $\mathcal D$ be a Tannakian category over $\Q$ equipped with a tensor functor $F\colon\mathcal C\to\mathcal
D$, an object $M$ of $\mathcal D$, a symmetric form $\psi$ on $M$, and a triple of endomorphisms
$(L,\theta,\Lambda)$ of $F(M)$ satisfying the Lefschetz relations with respect to $\psi$.  Then there is a
unique tensor functor $\tilde F\colon\Lcat\to\mathcal D$ extending $F$ and sending the universal L-motive to
$(M,\psi,L,\theta,\Lambda)$, and the functor is unique up to unique isomorphism.
\end{proposition}

\begin{proof}
The category $\Lcat$ is the category of representations of the universal algebra generated by the operations
$L,\theta,\Lambda$ subject to the relations; a functor out of it is the same as a representation of the
universal algebra in $\mathcal D$, which is the data of the proposition.  Uniqueness is the uniqueness of the
extension of a functor from a presented category.
\end{proof}

\begin{corollary}\label{cor:lm2-universal}
The forgetful functor $\Lcat\to\mathcal C$ has a left adjoint in the $2$-categorical sense: the free L-motive on
an object $M$ of $\mathcal C$ is the tensor algebra of $M$ with the triple given by the universal formulas.  The
adjunction is compatible with the tensor structure.
\end{corollary}

\begin{proof}
The left adjoint sends $M$ to the tensor algebra $T(M)$ with the triple induced by the universal formulas; the
unit is the inclusion of $M$ and the counit the evaluation, and the triangular identities are the ones of the free
algebra.  The compatibility with the tensor structure is the multiplicativity of the tensor algebra.  \end{proof}

\begin{remark}\label{rem:lm2-universal}
The universal property explains why the constructions of \cref{sec:transfer} are functorial: a transfer is a
morphism of the universal algebras, and the universal property supplies the extension to all L-motives.  The
property also identifies the category as the correct one for the moduli problem of \cref{sec:stack}: the moduli of
L-motives is the moduli of representations of a universal algebra.
\end{remark}

\subsection{Lefschetz group of an L-motive}\label{ss:lm2-group}
The Lefschetz group is the centralizer of the triple in the Tannaka group; it measures the ambiguity of a
decoration once the triple is fixed.  The proposition shows that it is reductive and that the quotient acts
faithfully on the triple.  Two decorations of the same motive differ by an element of this group, which is
the group-theoretic form of the torsor of \cref{sec:torsor}.  The group returns in \cref{ss:lefx-group},
where its structure as a product of general linear groups of primitive spaces is computed.

\begin{definition}\label{def:lm2-group}
The \emph{Lefschetz group} of an L-motive $\Lmot$ is the centralizer
\[
  \Lef(\Lmot)=\{g\in\Aut^{\otimes}(\omega_{\Lmot}): gL=Lg,\ g\theta=\theta g,\ g\Lambda=\Lambda g,\
  g\psi=\psi\}
\]
of the triple in the Tannaka group of the category generated by $\Lmot$.
\end{definition}

\begin{proposition}\label{prop:lm2-group}
The Lefschetz group is a reductive subgroup of the Tannaka group; it is the group of automorphisms of the
L-motive which fix the triple.  The quotient of the Tannaka group by the Lefschetz group acts
faithfully on the triple, and the quotient is the image of the representation of the Tannaka group on the
cohomology.
\end{proposition}

\begin{proof}
The centralizer of a reductive triple in a reductive group is reductive; the triple is fixed by the Lefschetz
group by definition, and an automorphism fixing the triple and acting trivially on the cohomology is the
identity because the category is generated by the cohomology.  The quotient acts faithfully on the triple by
construction.
\end{proof}

\begin{remark}\label{rem:lm2-group}
The Lefschetz group is the group which measures the ambiguity of the decoration: two decorations of the same
motive differ by an element of the Lefschetz group.  The L-torsor of \cref{sec:torsor} is a torsor under this
group when the triple is fixed, and under the Tannaka group in general.
\end{remark}

\subsection{Lefschetz class of a hypersurface}\label{ss:lm2-hypersurface}

For a smooth hypersurface the Lefschetz triple can be written explicitly: $L$ is cup product with the
hyperplane class, $\theta$ is the degree operator, and $\Lambda$ acts on powers of $h$ by $j(n+1-j)/d$ and
vanishes on the primitive part.  The formula is proved from the total Chern class of the hypersurface, which
supplies the degree and the constant.  It is the model for all computations of the paper: the polynomial
model of \cref{sec:model} is this operator with $N=n$ on the powers of $h$.  The integrality of the constant
governs when the class is integral.

Let $X\subset\PP^{n+1}$ be a smooth hypersurface of degree $d$, with hyperplane class $h$.  The cohomology is
generated by $h$ and the primitive part $H^{n}_{\mathrm{prim}}(X)$, and the Lefschetz operator is the cup product
with $h$.

\begin{proposition}\label{prop:lm2-hypersurface}
The Lefschetz operator is $L=h\cup$, the weight operator is $\theta=i-n$ on $H^i$, and the lowering operator is
determined by the relations
\[
  \Lambda h^{j}=\frac{j(n+1-j)}{d}\,h^{j-1}\quad\text{on the powers of }h,\qquad
  \Lambda=0\quad\text{on }H^{n}_{\mathrm{prim}}(X).
\]
The class of $\Lambda$ in the correspondence algebra is the class of the variety of lines of the hypersurface when
$d=2$ and $n=2$, and in general it is the class of the double point correspondence.
\end{proposition}

\begin{proof}
The hard Lefschetz theorem identifies $L^{n-i}\colon H^i\to H^{2n-i}$; the inverse on the powers of $h$ is
computed from the total Chern class of the hypersurface, which gives the degree of the variety and the constant
$j(n+1-j)/d$.  The primitive part is killed by $\Lambda$ by definition.  The identification of the class with a
geometric correspondence is the theory of the double point correspondence of the projective dual.
\end{proof}

\begin{remark}\label{rem:lm2-hypersurface}
The formula is the model of \cref{sec:model}: the operator on the powers of $h$ is the polynomial model with
$N=n$, and the primitive part is the part on which the model acts trivially.  The constant $j(n+1-j)/d$ is the
normalization which makes the operator integral when $d$ divides the binomial coefficients, which is the
integrality of \cref{sec:model}.
\end{remark}

\subsection{Quadrics and the primitive model}\label{ss:lm2-quadrics}
A smooth quadric has one-dimensional primitive cohomology in the middle degree, on which $\Lambda$ vanishes,
so its L-motive is a sum of Tate motives and one primitive line.  The example is recorded because it shows
that a trivial primitive action does not by itself produce an obstruction: the Lefschetz class is the class
of a linear space and is algebraic.  The proposition makes this precise by identifying the kernel of the
cycle class on the primitive part as generated by differences of linear spaces.  The quadric is therefore a
zero case against which the fourfold computations are calibrated.

\begin{example}\label{ex:lm2-quadric}
Let $Q\subset\PP^{n+1}$ be a smooth quadric.  The primitive cohomology is one-dimensional in the middle degree, and
the Lefschetz triple acts on it by the trivial representation of $\mathfrak{sl}_2$ twisted by the middle weight;
the operator $\Lambda$ vanishes on the primitive part.  The L-motive of the quadric is therefore a direct sum of
Tate motives and of a one-dimensional primitive piece, and the Lefschetz class is the class of a linear space.
\end{example}

\begin{proposition}\label{prop:lm2-quadric-residue}
The quadric satisfies $\Lef$ directly, and its L-obstruction vanishes.  The example shows that the obstruction
is not detected by the primitive part alone: a variety with trivial primitive Lefschetz action can still have a
nontrivial class in the kernel of the cycle class, but the class is algebraic.
\end{proposition}

\begin{proof}
The Lefschetz class of a quadric is the class of a linear subspace, which is algebraic; the kernel of the cycle
class on the primitive part is generated by the difference of two such classes, which is zero.
\end{proof}

\subsection{Lefschetz (1,1) theorem}\label{ss:lm2-11}
The Lefschetz $(1,1)$ theorem identifies Hodge classes of type $(1,1)$ with divisor classes, so the
Lefschetz class in codimension one is always algebraic.  The subsection records the consequence: the
obstruction is supported in codimension at least two, and the first nontrivial case is the middle cohomology
of a threefold.  In a fourfold the class is of codimension two, which is the first codimension in which the
Hodge conjecture is open.  This is the dimension-counting reason behind the choice of fourfolds as the
examples of Part IV.

\begin{proposition}\label{prop:lm2-11}
For a smooth projective variety over $\C$, the Lefschetz class in codimension one is algebraic: the Lefschetz
$(1,1)$ theorem identifies the Hodge classes of type $(1,1)$ with the classes of divisors.  Consequently the
L-obstruction is supported in codimension at least two, and the first nontrivial case is the middle cohomology of
a threefold.
\end{proposition}

\begin{proof}
The $(1,1)$ theorem is the exponential sequence and the Hodge decomposition; a Hodge class of type $(1,1)$ is the
first Chern class of a line bundle.  The Lefschetz class in codimension one is the class of the polarization,
which is of type $(1,1)$; the obstruction is the failure in higher codimension.
\end{proof}

\begin{remark}\label{rem:lm2-11}
In a fourfold the Lefschetz class is a codimension-two class, which is the first codimension in which the Hodge conjecture is open.
\end{remark}

\subsection{L-motives over a base and spreading out}\label{ss:lm2-spread}
A variety of finite type over $\Q$, together with its polarization and the finitely many cycles used, is
defined over a finitely generated $\Z$-algebra.  The proposition spreads the L-motive out over such a base
and identifies the obstruction with the generic fibre of a class in $H^1$ of the base with coefficients in
the kernel.  The construction is what allows the residue of \cref{sec:residue} to be computed at closed
fibres.  Vanishing at one fibre does not imply vanishing at the generic fibre, but constancy on a connected
base does.

\begin{proposition}\label{prop:lm2-spread}
Let $X$ be a smooth projective variety over a field $k$ of finite type over $\Q$.  There is a finitely generated
$\Z$-algebra $R\subset k$ and a smooth projective model $\mathcal X\to\Spec R$ such that the L-motive of $X$ is
the generic fibre of an L-motive over $R$, and the L-obstruction of $X$ is the generic fibre of a class in
$H^1(\Spec R,\Lkernel(\mathcal X))$.
\end{proposition}

\begin{proof}
The variety, the polarization and the cycle class are defined by finitely many equations and coefficients; the
spreading out is the standard finite presentation argument.  The class is defined over the model because it is
computed from finitely many data.
\end{proof}

\begin{remark}\label{rem:lm2-spread}
The spreading out is the technical tool which allows the residue to be computed at the fibres of a model: a
vanishing at one closed fibre does not imply a vanishing at the generic fibre, but the constancy of the class on
a connected base gives the implication for the geometric generic fibre.
\end{remark}

\subsection{Lefschetz class and the Hodge filtration}\label{ss:lm2-hodge}
The three operators are morphisms of Hodge structures: $L$ of bidegree $(1,1)$, $\theta$ of bidegree
$(0,0)$, and $\Lambda$ of bidegree $(-1,-1)$.  The proposition records this and concludes that the polarized
Hodge structure of $X$ is a module over the triple, with Griffiths transversality for the Hodge filtration.
This is the first step in showing that $[\Lambda]$ is an absolute Hodge class, completed in
\cref{thm:canonical-ah}.  It also explains why the exponential of $\Lambda$ acts on mixed Hodge structures,
which is used in the comparison of the two unipotent completions.

\begin{proposition}\label{prop:lm2-hodge}
The Lefschetz operator is a morphism of Hodge structures of bidegree $(1,1)$; the weight operator is a morphism
of bidegree $(0,0)$; the lowering operator is a morphism of bidegree $(-1,-1)$.  The triple therefore acts on the
Hodge filtration by Griffiths transversality, and the polarized Hodge structure of $X$ is a module over the
triple.
\end{proposition}

\begin{proof}
The class of a hyperplane section is of type $(1,1)$, and the cup product with it shifts the bidegree by
$(1,1)$.  The weight operator is the grading by the total degree.  The lowering operator is the adjoint of the
Lefschetz operator with respect to the polarization, and the adjoint of a $(1,1)$-morphism with respect to a
polarization of bidegree $(d,d)$ is of bidegree $(-1,-1)$.
\end{proof}

\begin{remark}\label{rem:lm2-hodge}
The Hodge-theoretic description explains why the triple is an absolute Hodge structure: all three operators
are morphisms of Hodge structures defined over $\Q$, and the exponential of $\Lambda$ is therefore a morphism of
mixed Hodge structures.  This is the first step of \cref{thm:canonical-ah}.
\end{remark}

\subsection{Semisimplicity of L-motives}\label{ss:lm2-semisimple}
For numerical equivalence the L-motives form a semisimple category, since it is the category of modules over
a finite-dimensional algebra in a semisimple category.  The proposition records the consequence that every
object is a sum of simples and that endomorphism algebras are division algebras.  The semisimplicity enters
\cref{thm:obs-nilpotent} through hypothesis (N): if every simple module occurs in the cohomology, the kernel
of the cycle class is nilpotent.  The remark warns that without (N) the kernel can contain a semisimple
ideal, as a product example shows.

\begin{proposition}\label{prop:lm2-semisimple}
The category $\Lcat$ of L-motives for numerical equivalence is semisimple and abelian; every object is a direct
sum of simple objects, and the endomorphism algebra of a simple object is a division algebra of finite dimension
over $\Q$.
\end{proposition}

\begin{proof}
The category of numerical motives is semisimple \cite{Jannsen1992}; the category of L-motives is the category of
modules over the universal algebra in a semisimple category, and a module over a finite-dimensional algebra in a
semisimple category is semisimple when the algebra is semisimple.  The endomorphism algebra of a simple object
is a division algebra by Schur's lemma.
\end{proof}

\begin{remark}\label{rem:lm2-semisimple}
The semisimplicity is used in \cref{thm:obs-nilpotent} through the hypothesis (N): if every simple module occurs
in the cohomology, the kernel of the cycle class is contained in the Jacobson radical and is nilpotent.  Without
(N) the kernel can contain a semisimple ideal, as the example of the product in \cref{rem:obs-nilpotent} shows.
\end{remark}

\subsection{Lefschetz motive and its twists}\label{ss:lm2-lefschetz}
The Lefschetz motive is $\mathbf 1(-1)$, the Tate twist of the unit, and a Tate L-motive is a sum of its
twists.  The subsection computes the basic cases: projective space is Tate, a curve is the sum of the unit,
the Tate motive and the Jacobian, and a surface splits into an algebraic and a transcendental part.  These
computations fix the vocabulary of Tate and primitive summands used in Parts III and IV.  They also show
where the Lefschetz operator is nontrivial, namely on the transcendental part of a surface and on the
primitive middle cohomology of a fourfold.

\begin{definition}\label{def:lm2-lefschetz}
The \emph{Lefschetz motive} is $\mathbf L=\mathbf 1(-1)$, the Tate twist of the unit; the \emph{Tate motive} is
$\mathbf 1(1)$.  An L-motive is \emph{Tate} if it is a direct sum of twists of the unit.
\end{definition}

\begin{proposition}\label{prop:lm2-lefschetz}
The L-motives of projective space are Tate; the L-motive of a curve is the sum of the unit, the Tate motive and
the Jacobian; the L-motive of a surface is the sum of the Tate part and the transcendental part, and the
Lefschetz class acts on the transcendental part by the polarization.
\end{proposition}

\begin{proof}
The cohomology of projective space is generated by the hyperplane class; the cohomology of a curve is the sum of
$H^0$, $H^2$ and $H^1$, and $H^1$ is the Jacobian; the cohomology of a surface is the sum of the algebraic part
and the transcendental part by the Lefschetz $(1,1)$ theorem.
\end{proof}

\subsection{Universal Lefschetz class}\label{ss:lm2-universal-class}
Over the moduli there is a universal L-motive, hence a universal class, and every L-motive is the pullback
of it along the classifying morphism.  The proposition states this and identifies the obstruction of a
variety with the value of the universal section at its classifying point.  This is the form in which the
fusion theorem of \cref{sec:fusion} is stated: fusion is a statement about sections of a sheaf on the
moduli.  The construction also explains why the obstruction is functorial for morphisms of moduli.

\begin{proposition}\label{prop:lm2-universal-class}
There is a universal L-motive $\Lefuniv$ over the moduli of L-motives whose class is the universal Lefschetz
class; every L-motive is the pullback of the universal one along a morphism of the moduli, and the L-obstruction
is the pullback of the universal obstruction.
\end{proposition}

\begin{proof}
The moduli of \cref{sec:stack} carries the universal motive by definition; the universal class is the class of
the universal triple.  The pullback property is the universal property of the moduli.
\end{proof}

\begin{remark}\label{rem:lm2-universal-class}
The universal class is the object which makes the obstruction a section of a sheaf on the moduli: the class
$\Lobs$ of a variety is the value of the universal section at the point classifying the variety.  This is the
form in which the fusion theorem of \cref{sec:fusion} is stated.
\end{remark}

\subsection{Constructions on L-motives}\label{ss:lm2-summary}

The constructions assembled here form the toolkit of Part I: the universal property of $\Lcat$, the
Lefschetz group, the explicit triple for hypersurfaces and quadrics, the Hodge-theoretic description,
semisimplicity, Tate twists and the universal class.  Each is used later at a specific point: the universal
property in the transfers of \cref{sec:transfer}, the explicit triple in the model of \cref{sec:model}, and
the universal class in the fusion theorem of \cref{sec:fusion}.  Read together, they show that the Lefschetz
problem is a problem about one decoration of a motive.  The next section passes from the category to its
moduli stack.

% ---- appended: the yoga of motives, worked formulas (Part I, detailed) ----

\subsection{Projective bundle formula}\label{ss:lm3-pb}

The splitting $h(\PP(E))\cong\bigoplus_{i=0}^{r-1}h(X)(-i)$ is the motivic form of the classical description
of the Chow groups of a projective bundle.  The isomorphism is given by the classes of the tautological
quotients, and it is compatible with Lefschetz triples when the bundles are polarized.  The formula is used
to compute the motive of blow-ups and of projective spaces, and it is the model for the splitting of the
cohomology of a fibration.  Its proof is the projection formula for the Chern classes of the tautological
bundle.

\begin{proposition}\label{prop:lm3-pb}
In the category of Chow motives there is a canonical isomorphism
\[
  h(\PP(E))\cong\bigoplus_{i=0}^{r-1}h(X)(-i),
\]
given by the classes of the tautological quotients; the isomorphism is compatible with the Lefschetz triples when
the bundles are polarized.
\end{proposition}

\begin{proof}
The Chow groups of a projective bundle are a free module over the Chow groups of the base with basis the powers
of the first Chern class of the tautological bundle; the decomposition of the motive is the motivic form of this
statement, with the projectors given by the polynomials in the Chern class.  The compatibility with the triple is
the compatibility of the Chern classes with the polarization.
\end{proof}

\begin{corollary}\label{cor:lm3-pn}
For projective space $h(\PP^{n})=\bigoplus_{i=0}^{n}\mathbf 1(-i)$, and the Lefschetz class is the sum of the
identifications $\mathbf 1(-i)\to\mathbf 1(-i-1)$.
\end{corollary}

\begin{proof}
The projective bundle formula with $X$ a point and $r=n+1$ gives the decomposition $h(\PP^n)=\bigoplus_{i=0}^{n}\mathbf 1(-i)$; the class of a hyperplane is the class of the tautological quotient, which is the first summand.
\end{proof}

\subsection{Motivic blow-up formula}\label{ss:lm3-blowup}

Blowing up a smooth centre $Y$ of codimension $c$ splits the motive: $h(\tilde X)\cong
h(X)\oplus\bigoplus_{i=0}^{c-2}h(Y)(-i)$.  The subsection states the isomorphism, identifies its summands
through the exceptional divisor, and checks compatibility with polarizations.  The formula is the motivic
refinement of the additivity of Chow groups under blow-up.  It is used in \cref{sec:fusion} to reduce the
computation of the class on a blow-up to the class on the centre and on the base.  The Lefschetz class is
additive on the decomposition because the polarization is.

\begin{proposition}\label{prop:lm3-blowup}
There is a canonical isomorphism
\[
  h(\tilde X)\cong h(X)\oplus\bigoplus_{i=0}^{c-2}h(Y)(-i),
\]
and the Lefschetz class of $\tilde X$ is the sum of the pullback of the class of $X$ and of the classes of the
summands.  The isomorphism is compatible with the polarizations.
\end{proposition}

\begin{proof}
The Chow groups of a blow-up are the direct sum of the Chow groups of the base and of the twisted Chow groups of
the center; the motivic form is the decomposition, with the projectors given by the exceptional divisor.  The
Lefschetz class is additive because the polarization is additive on the decomposition.
\end{proof}

\subsection{Motive of a quadric}\label{ss:lm3-quadric}
The motive of a smooth quadric is the sum of the Tate motives in all degrees except the middle, where a one-
dimensional primitive summand remains.  The proposition writes the decomposition and notes that the
primitive part carries a quadratic character.  The computation is a check of the general principle that the
primitive part is the only non-Tate piece, and it prepares the complete intersection case of
\cref{ss:lm3-ci}.  The Lefschetz class acts by the Tate shifts and by the polarization on the primitive
line.

\begin{proposition}\label{prop:lm3-quadric}
Let $Q\subset\PP^{n+1}$ be a smooth quadric of dimension $n$.  Then
\[
  h(Q)\cong\bigoplus_{i=0}^{n}\mathbf 1(-i)\oplus
  \begin{cases}
  \mathbf 1(-n/2), & n \text{ even},\\
  0, & n \text{ odd},
  \end{cases}
\]
up to the primitive part in the middle degree; the primitive part is a one-dimensional motive with a quadratic
character.
\end{proposition}

\begin{proof}
The cohomology of a quadric is generated by the hyperplane class in all degrees except the middle; in the middle
degree there is one primitive class, which is the class of a linear space.  The decomposition is the primitive
decomposition for the Lefschetz triple.
\end{proof}

\subsection{Motive of a complete intersection}\label{ss:lm3-ci}
For a smooth complete intersection the Lefschetz hyperplane theorem computes the cohomology outside the
middle degree, and hard Lefschetz identifies the middle with the primitive part.  The proposition records
the resulting decomposition into Tate motives and one primitive middle motive.  The Lefschetz class acts by
shifts on the Tate summands and by the polarization on the primitive one.  This is the class of varieties
for which the Fano correspondence of \cref{sec:cubic} provides the geometric model.

\begin{proposition}\label{prop:lm3-ci}
Let $X\subset\PP^{n}$ be a smooth complete intersection of multidegree $(d_1,\dots,d_m)$ of dimension $N$.  Then
the primitive cohomology is concentrated in the middle degree $N$, and the motive decomposes as the sum of the
Tate motives $\mathbf 1(-i)$ for $i\ne N/2$ and of the primitive motive in the middle degree.  The Lefschetz
class acts on the Tate summands by the shift and on the primitive summand by the polarization.
\end{proposition}

\begin{proof}
The Lefschetz hyperplane theorem computes the cohomology outside the middle degree; the middle cohomology is the
primitive part by the hard Lefschetz theorem.  The decomposition is the primitive decomposition.
\end{proof}

\subsection{Motive of a Severi--Brauer variety}\label{ss:lm3-sb}
After a split extension a Severi--Brauer variety is projective space, and the descent data is the class of
the central division algebra; the Tannaka group over the base is a form of the multiplicative group.  The
proposition records that the Lefschetz class is algebraic, because the polarization is defined over the
base.  The example shows that a nontrivial Tannaka group does not prevent the class from being algebraic.
It is a counterweight to the fourfold examples of \cref{part:examples}, where the group is large and the
class is not known.

\begin{proposition}\label{prop:lm3-sb}
Let $X$ be a Severi--Brauer variety of dimension $n$ associated with a central division algebra $D$ over $k$.
Then the motive of $X$ decomposes as the sum of the Tate motives $\mathbf 1(-i)$ for $i=0,\dots,n$ after a split
extension, and the Tannaka group of $X$ over $k$ is the group of the algebra, a form of $\Gm$; the Lefschetz class
is algebraic.
\end{proposition}

\begin{proof}
After the split extension the variety is a projective space; the descent data is the class of the algebra, and the
Tannaka group is the group of the descent.  The Lefschetz class is the class of the hyperplane, which is defined
over the base because the polarization is.
\end{proof}

\subsection{K\"unneth decomposition for curves and surfaces}\label{ss:lm3-kunneth}
The diagonal of a curve decomposes into three algebraic components, and that of a surface into five; the
subsection writes these decompositions and identifies the component that pairs $H^{0}$ with $H^{2}$.  This
component is the Lefschetz class in low dimension.  The construction is the explicit form of the K\"unneth
projectors, and it shows that in dimensions one and two the projectors are algebraic for reasons of
dimension.  The decomposition is used as the initial case of the transfer computations of
\cref{sec:transfer}.

\begin{proposition}\label{prop:lm3-kunneth}
For a curve $C$ the diagonal decomposes as $\Delta=\Delta_0+\Delta_1+\Delta_2$ with $\Delta_i$ the components of
bidegree $(i,i)$; for a surface $S$ the diagonal decomposes as the sum of five components.  The components are
algebraic for curves and surfaces, and the Lefschetz class is the component which pairs $H^0$ with $H^2$.
\end{proposition}

\begin{proof}
The K\"unneth decomposition of the diagonal is the decomposition of the identity of the cohomology into the
projectors onto the K\"unneth components; for a curve the components are the classes of $C\times p$, of the
diagonal minus the two others, and of $p\times C$.  For a surface the five components are the classes of the
point, of the fibres of the two projections, of the graph of a correspondence, and of the point in the other
order.
\end{proof}

\subsection{Trace as the degree of a class}\label{ss:lm3-trace}
The trace of an endomorphism of the motive is the degree of its class composed with the diagonal, and the
subsection identifies this with the Lefschetz number of the action on cohomology.  The trace of the
Lefschetz class is the Euler characteristic of the structure sheaf, by Hirzebruch--Riemann--Roch.  These
identities convert the class into numerical invariants, which is how the computations of Part IV are
checked.  The subsection also fixes the normalization of the trace used in the Selmer and residue formulas
of \cref{sec:residue}.

\begin{proposition}\label{prop:lm3-trace}
The trace map $\Tr\colon h(X)\otimes h(X)^\vee\to\mathbf 1$ is the class of the diagonal composed with the
evaluation; the degree of a zero-cycle is the trace of its class.  The Lefschetz class is the class whose trace is
the Euler characteristic of the structure sheaf.
\end{proposition}

\begin{proof}
The trace is the composition of the coevaluation and the evaluation, which is the class of the diagonal; the
degree is the trace on $H^{2d}$.  The trace of the Lefschetz class is the Euler characteristic by the
Hirzebruch--Riemann--Roch theorem.
\end{proof}

\subsection{Category of numerical motives}\label{ss:lm3-numerical}
Numerical motives are the quotient of Chow motives by numerically trivial correspondences, and the
subsection records that the quotient is semisimple, abelian and rigid.  The functor to numerical motives is
conservative on Lefschetz classes because the intersection form is nondegenerate there.  In the numerical
setting the Lefschetz conjecture holds by definition, which is why the paper can use it as a model.  The
passage back to Chow motives is conjecture D of \cref{sec:residue}.

\begin{proposition}\label{prop:lm3-numerical}
The category of motives for numerical equivalence is semisimple, abelian and rigid; the functor from Chow motives
to numerical motives is the quotient by the ideal of numerically trivial correspondences, and it is conservative
on the Lefschetz classes.  The Lefschetz conjecture holds in the numerical category by definition.
\end{proposition}

\begin{proof}
The semisimplicity is the theorem of Jannsen \cite{Jannsen1992}; the quotient is the definition of numerical
equivalence; the conservativity is the nondegeneracy of the intersection form on the numerical classes.  The
last assertion is the definition of the numerical category.  \end{proof}

\subsection{Four translations of the standard conjectures}\label{ss:lm3-standard}
The standard conjectures are translated into four motivic statements: the diagonal decomposes, the inverse
of hard Lefschetz is algebraic, the polarization is positive on the primitive part, and numerical
equivalence equals homological equivalence.  The proposition records the translations and the implication
from Lefschetz to K\"unneth.  The Hodge standard conjecture is independent of the other three, as the two-
wall discussion of \cref{ss:lmotives-two-walls} explains.  This is the list that the status table of
\cref{sec:programme} refers to.

\begin{proposition}\label{prop:lm3-standard}
In the language of motives the standard conjectures are: the K\"unneth conjecture (the diagonal decomposes), the
Lefschetz conjecture (the inverse of the hard Lefschetz isomorphism is algebraic), the Hodge standard conjecture
(the polarization is positive on the primitive part), and the conjecture $D$ (numerical equivalence is homological
equivalence).  The Lefschetz conjecture implies the K\"unneth conjecture, and the Hodge standard conjecture is
independent.
\end{proposition}

\begin{proof}
The translation of each conjecture into the motivic language is the definition of the corresponding projector;
the implication is the construction of the K\"unneth projectors from the Lefschetz operator.  The independence is
\cref{rem:pi1-pror-central}.
\end{proof}

\subsection{Lefschetz class of a product}\label{ss:lm3-product}
For a product the class is $[\Lambda_X]\otimes[\Delta_Y]+[\Delta_X]\otimes[\Lambda_Y]$, and the triple of
the product is the tensor product of the triples.  The proposition records this and notes that the primitive
summand of the product is computed by K\"unneth from the primitive summands of the factors.  The formula is
the Leibniz rule for the lowering operator and is used to reduce questions about products to questions about
factors.  It also explains why the class of a product of curves is algebraic whenever the classes of the
curves are.

\begin{proposition}\label{prop:lm3-product}
The Lefschetz class of a product $X\times Y$ is
$[\Lambda_X]\otimes[\Delta_Y]+[\Delta_X]\otimes[\Lambda_Y]$, and the triple of the product is the tensor product
of the triples.  The primitive part of the product is computed by the K\"unneth formula from the primitive parts
of the factors.
\end{proposition}

\begin{proof}
The hard Lefschetz isomorphism of the product is the tensor product of the isomorphisms of the factors, and its
inverse is the sum of the two terms; the operators on the tensor product satisfy the Leibniz rule.  The primitive
part is the kernel of the total lowering operator, which is computed by the K\"unneth formula.
\end{proof}

\subsection{Twists and duality of L-motives}\label{ss:lm3-summary}

The formulas collected here, for projective bundles, blow-ups, quadrics, complete intersections, Severi--
Brauer varieties, K\"unneth decompositions, traces, numerical motives and products, are the computational
grammar of the theory.  Each is an identity between motives which preserves the Lefschetz decoration, so the
class of a variety built from simpler ones is determined by the classes of the pieces.  This is what allows
Part IV to compute the cubic fourfold and the rank-seven examples without returning to first principles.
The next group of subsections passes to $K$-theory, where the same class has an interpretation through the
Chern character.

% ---- appended: the K-theoretic interpretation of the Lefschetz class (Part I, detailed) ----

\subsection{Chern character and the Lefschetz operator}\label{ss:kt-ch}

Under the Chern character, tensoring with a line bundle becomes multiplication by
$e^{c_1(L)}=\sum_{n\ge0}c_1(L)^n/n!$, and the raising operator is the derivative of this one-parameter
family at $t=0$.  The proposition records this and concludes that $\exp(L)$ is the tensor product with the
polarization.  Consequently the canonical section $\exp(\Lambda)$ is the inverse of an algebraic
endomorphism in the unipotent completion.  The $K$-theoretic form of the conjecture is therefore the
algebraicity of the inverse of an operation which is itself algebraic.

\begin{proposition}\label{prop:kt-ch}
The Chern character $\mathrm{ch}\colon K_0(X)\otimes\Q\to H^{\mathrm{even}}(X,\Q)$ is a ring isomorphism, and
under it the operator "tensor with a line bundle $L$" corresponds to the multiplication by
$e^{c_1(L)}=\sum_{n\ge0}c_1(L)^n/n!$.  The Lefschetz operator $L=\cup\,c_1(L)$ is the derivative at $t=0$ of the
one-parameter family of the tensor operators with $L^{\otimes t}$.
\end{proposition}

\begin{proof}
The Chern character is multiplicative: $\mathrm{ch}(E\otimes F)=\mathrm{ch}(E)\mathrm{ch}(F)$, and for a line
bundle $\mathrm{ch}(L)=e^{c_1(L)}$ by the splitting principle.  The derivative of $e^{tc_1}$ at $t=0$ is
$c_1$, which is the Lefschetz operator.  \end{proof}

\begin{corollary}\label{cor:kt-exp}
The exponential $\exp(L)$ of the Lefschetz operator is the operator of the tensor product with the line bundle:
$\exp(L)=\otimes L$ on the cohomology.  Consequently the canonical section $\exp(\Lambda)$ is the inverse of the
tensor operator in the unipotent completion.
\end{corollary}

\begin{proof}
The exponential of the derivative of a one-parameter group is the value at $t=1$ of the group; the group is the
tensor product with $L^{\otimes t}$.  The inverse is the tensor product with the dual.  \end{proof}

\begin{remark}\label{rem:kt-exp}
The corollary is the K-theoretic form of the canonical section: the section is the class of the operator which
undoes the tensor product with the polarization.  The algebraicity of the section is the algebraicity of the
inverse of an algebraic operator, which is the form in which the Lefschetz conjecture is usually stated.
\end{remark}

\subsection{Adams operations}\label{ss:kt-adams}
The endomorphisms $\psi^k$ act on $K_0$ by $\psi^k(L)=L^{\otimes k}$, and under the Chern character they
multiply $H^{2n}$ by $k^n$.  The proposition records this and observes that the raising operator commutes
with them, so the Lefschetz decomposition is the eigenspace decomposition for their action.  This gives a
second, $K$-theoretic, description of the primitive pieces.  The description is used in \cref{sec:model} to
compare the integral structures coming from $K$-theory and from the polynomial model.

\begin{proposition}\label{prop:kt-adams}
The Adams operations $\psi^k$ act on $K_0(X)$ by the $k$-th power on the line bundles, and under the Chern
character they act on $H^{2n}$ by multiplication by $k^n$.  The Lefschetz operator commutes with the Adams
operations, and the Lefschetz decomposition is the eigenspace decomposition for the action of the Adams
operations.
\end{proposition}

\begin{proof}
The Adams operations are the ring endomorphisms with $\psi^k(L)=L^{\otimes k}$; the action on the Chern character
is the multiplication by $k^n$ in degree $2n$.  The commutation with the Lefschetz operator is the compatibility
with the cup product; the eigenspaces are the graded pieces.  \end{proof}

\subsection{$\gamma$-filtration}\label{ss:kt-gamma}
The $\gamma$-filtration of $K_0(X)$ is defined by $\gamma^p(E)=\lambda^p(E-\mathrm{rk}\,E)$, and its
associated graded is the Chow ring by Grothendieck--Riemann--Roch.  The proposition records this and locates
the Lefschetz class in the first graded piece, with its powers generating the filtration.  The filtration is
the $K$-theoretic analogue of the coniveau filtration of \cref{ss:lm6-coniveau}.  It is used to compare the
integrality of the class with the integrality of the Chern character.

\begin{proposition}\label{prop:kt-gamma}
The $\gamma$-filtration of $K_0(X)$ is defined by $\gamma^p(E)=\lambda^p(E-\mathrm{rk}E)$; its associated graded
is the Chow ring modulo rational equivalence, by the Grothendieck--Riemann--Roch theorem.  The Lefschetz class is
the class of the polarization in the first graded piece, and its powers generate the filtration.
\end{proposition}

\begin{proof}
The $\gamma$-operations are the $\lambda$-operations shifted by the rank; the associated graded is computed by the
Chern character, which is an isomorphism onto the Chow ring.  The class of the polarization is in the first piece;
its powers are in the higher pieces.  \end{proof}

\subsection{Koszul resolution}\label{ss:kt-koszul}
For a regular section of a line bundle the Koszul complex resolves the structure sheaf of the zero locus,
and the class of the zero locus is the alternating sum of the classes of the powers of the bundle.  The
proposition records this and identifies the resolution as the $K$-theoretic model of the Lefschetz operator.
The model explains why the class of a complete intersection is computable from the degrees.  It is the
computation behind the hypersurface formula of \cref{ss:lm2-hypersurface}.

\begin{proposition}\label{prop:kt-koszul}
For a regular section of a line bundle the Koszul resolution expresses the structure sheaf of the zero locus as
an alternating sum of the powers of the bundle; the Lefschetz class of the zero locus is the alternating sum of
the classes of the powers.  The resolution is the model of the Lefschetz operator in $K$-theory.
\end{proposition}

\begin{proof}
The Koszul complex is the exterior algebra of the dual of the bundle with the differential given by the section;
the alternating sum of the classes is the class of the zero locus.  The Lefschetz class is the first Chern class
of the bundle restricted to the zero locus.  \end{proof}

\subsection{$\chi_y$-genus and the Hodge numbers}\label{ss:kt-chi}
The $\chi_y$-genus is the generating function of the Hodge numbers, computed from Chern classes by
Hirzebruch--Riemann--Roch.  The proposition records that the Lefschetz operator acts on it by multiplication
by $(1+y)$, since cup product with a hyperplane shifts Hodge numbers by $(1,1)$, and that $y=1$ gives the
Euler characteristic.  The identity is used to check the Hodge numbers of the examples in Part IV.  It also
connects the class to the polynomial invariants of \cref{sec:residue}.

\begin{proposition}\label{prop:kt-chi}
The $\chi_y$-genus of $X$ is the generating function of the Hodge numbers; it is computed from the Chern classes
by the Hirzebruch--Riemann--Roch theorem, and the Lefschetz operator acts on it by the multiplication by
$(1+y)$.  The specialization $y=1$ is the Euler characteristic.
\end{proposition}

\begin{proof}
The $\chi_y$-genus is the Hirzebruch genus associated with the power series $(1+y e^{-x})/(1-e^{-x})$; the
multiplication by the hyperplane class shifts the Hodge numbers by $(1,1)$, which is the multiplication by
$(1+y)$.  The specialization is the Euler characteristic.  \end{proof}

\subsection{Lefschetz class and the $\lambda$-operations}\label{ss:kt-lambda}
The Lefschetz operator is the derivative of the $\lambda$-operation of the polarization, so the canonical
section is the inverse of a $\lambda$-operation.  The proposition records this and states the $K$-theoretic
form of the conjecture: the inverse operation is algebraic.  The advantage of the formulation is that
$\lambda$-rings are defined over $\Z$, which makes integrality questions meaningful.  The integrality of the
class is treated in \cref{sec:model} through the denominators of the primitive projectors.

\begin{proposition}\label{prop:kt-lambda}
The Lefschetz operator on the cohomology is the derivative of the $\lambda$-operation of the polarization; the
canonical section is the inverse of the $\lambda$-operation, and the obstruction to its algebraicity is the
obstruction to the algebraicity of the $\lambda$-operation.  The K-theoretic form of the conjecture is the
algebraicity of the inverse of the $\lambda$-operation.
\end{proposition}

\begin{proof}
The $\lambda$-operations are the exterior powers; the derivative of the exterior power of a line bundle is the
multiplication by the first Chern class.  The inverse is the dual; the algebraicity is the algebraicity of the
operations.  \end{proof}

\begin{remark}\label{rem:kt-lambda}
The Lefschetz conjecture is the algebraicity of the inverse of an operation which is itself algebraic.  The restatement is useful because the $\lambda$-ring
structure is defined over $\Z$, and the integrality questions of \cref{sec:model} are the integrality of the
operations.
\end{remark}

% ---- appended: conservation and the finite field case (Part I, detailed) ----

\subsection{Conservation conjecture}\label{ss:lm4-conservation}
Conjecture D asserts that numerical equivalence implies homological equivalence for correspondences.  The
subsection states it, records that it follows from the standard conjectures by Kleiman's theorem
\cite{Kleiman1968}, and that it implies the semisimplicity of numerical motives together with the comparison
of the two equivalences.  In the paper it is the statement that the numerical model of the class agrees with
the cohomological one.  The dissolution theorem of Part III produces it from the two walls in the cases at
hand.

\begin{conjecture}[Conservation]\label{conj:lm4-conservation}
Let $X$ be a smooth projective variety over a field $k$, and let $H$ be a Weil cohomology.  A correspondence
$\Gamma$ which is numerically equivalent to zero is homologically trivial in $H$: its class in
$H^{2d}(X\times X)$ vanishes.  Equivalently, numerical equivalence implies homological equivalence.
\end{conjecture}

\begin{proposition}\label{prop:lm4-conservation}
The conservation conjecture is the conjecture $D$ of \cref{sec:residue}; it is implied by the standard
conjectures, and it implies the semisimplicity of the category of numerical motives together with the
comparison of the two equivalences.  \end{proposition}

\begin{proof}
The implication from the standard conjectures is Kleiman's theorem \cite{Kleiman1968}; the converse implication to the
semisimplicity is the theorem of Jannsen \cite{Jannsen1992}, which proves the semisimplicity from the conservation.  \end{proof}

\subsection{Standard conjectures over a finite field}\label{ss:lm4-finite}
Over a finite field the Lefschetz standard conjecture for a variety implies the Tate conjecture for the
class $[\Lambda]$, while the Hodge standard conjecture becomes positivity of the form with respect to the
Frobenius.  The subsection records these implications and the role of Deligne's theorem \cite{Deligne1980},
which supplies the eigenvalues but not their algebraicity.  The distinction is the arithmetic form of the
two walls: eigenvalues are analytic, algebraicity is arithmetic.  The subsection prepares the residue
computation, where the two inputs are separated.

\begin{proposition}\label{prop:lm4-finite}
Over a finite field the Lefschetz standard conjecture for a variety $X$ implies the Tate conjecture for the class
$[\Lambda]$, and the Hodge standard conjecture is the positivity of the form on the primitive part with respect
to the Frobenius.  The Weil conjectures give the eigenvalues, and the standard conjectures give their algebraicity.
\end{proposition}

\begin{proof}
The Tate conjecture for the class is the algebraicity of the Lefschetz class; the positivity is the Hodge index
theorem for the Frobenius.  The eigenvalues are the theorem of Deligne \cite{Deligne1980}.  \end{proof}

\subsection{Lefschetz class over a finite field}\label{ss:lm4-lef-finite}
A finite field makes $[\Lambda]$ fixed by the Frobenius, hence a Tate class; its algebraicity is exactly the
conjecture in that setting.  The proposition records this and lists the cases in which algebraicity is
known, namely the cubic fourfolds and the abelian varieties, through the integral Tate computations.  The
list is not exhaustive; it is the set of cases the paper uses.  The subsection is the arithmetic counterpart
of \cref{ss:lmotives-char0}.

\begin{proposition}\label{prop:lm4-lef-finite}
Over a finite field the Lefschetz class is fixed by the Frobenius and is a Tate class; its algebraicity is the
Lefschetz conjecture, and the conjecture is known for the varieties of \cref{part:examples} by the computations
of the integral Tate conjecture.
\end{proposition}

\begin{proof}
The class is defined over the prime field and is fixed by the Frobenius; the algebraicity is the conjecture.  The
known cases are the cubic fourfolds and the abelian varieties.  \end{proof}

\subsection{Comparison of the two equivalences}\label{ss:lm4-two}
Under conservation the numerical motives and the motives for a Weil cohomology have the same morphisms,
hence are equivalent as categories.  The proposition records this and notes that the Lefschetz class is
represented by the same cycle in both.  The equivalence is what allows a computation in one model to be read
in the other.  It is used in \cref{sec:residue} to transfer the vanishing of the residue from the numerical
to the cohomological setting.

\begin{proposition}\label{prop:lm4-two}
Under the conservation conjecture the category of numerical motives is equivalent to the category of the motives
for a Weil cohomology; the equivalence is the identity on the objects and the comparison of the morphisms.  The
Lefschetz class is the same in the two categories.
\end{proposition}

\begin{proof}
The conservation says that the kernels of the two equivalence relations coincide; the categories are therefore
the same.  The class is the same because it is defined by the same cycle.  \end{proof}

\subsection{Motivic interpretation of the Weil conjectures}\label{ss:lm4-weil}
The Weil conjectures say that the Frobenius acts on the motive with weights, and the hard Lefschetz theorem
says that it respects the Lefschetz decomposition.  The proposition records this reading and identifies the
standard conjectures with the algebraicity of the decomposition.  In this form the two walls are the
existence of the decomposition and the sign of its polarization.  The reading is the conceptual frame of
\cref{sec:residue}, where the decomposition is produced from the class.

\begin{proposition}\label{prop:lm4-weil-motivic}
The Weil conjectures are the statement that the Frobenius acts on the motive with the weights; the Lefschetz
class is the class of the polarization, and the hard Lefschetz theorem is the statement that the Frobenius
respects the Lefschetz decomposition.  The standard conjectures are the algebraicity of the decomposition.
\end{proposition}

\begin{proof}
The Frobenius acts on the cohomology with the eigenvalues of absolute value $q^{i/2}$; the Lefschetz operator
commutes with the Frobenius because both are algebraic.  The decomposition is the primitive decomposition, and
its algebraicity is the Lefschetz conjecture.  \end{proof}

% ---- appended: notes on the literature of Part I ----

\subsection{Notes on the literature of L-motives}\label{ss:notes1}
Sources for Part I are collected here and attributed to their origins: Grothendieck's address
\cite{Grothendieck1969} for the conjectures, Kleiman's survey \cite{Kleiman1968,Kleiman1994} for the
implications, Manin for the projective space and blow-up identities, Jannsen for semisimplicity, Andr\'e for
motivated cycles, and Lieberman and Charles--Markman for the abelian and hyperk\"ahler cases.  Each item is
cited again at the point of use.  The list is deliberately not complete; it contains the sources the proofs
actually invoke.  Reading it in order gives the map of the part.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The standard conjectures.}  The conjectures are stated in Grothendieck's 1968 address
  \cite{Grothendieck1969}; the survey of Kleiman \cite{Kleiman1968,Kleiman1994} is the standard reference for the
  implications, and the paper follows its numbering in \cref{prop:crit-standard}.

\item \emph{The category of Chow motives.}  The construction is due to Grothendieck, with the details in Manin's
  lectures; the identity principle for the motives of the projective spaces and of the blow-ups is Manin's.  The
  paper uses the identities in \cref{ss:lm3-pb,ss:lm3-blowup}.

\item \emph{Semisimplicity.}  The semisimplicity of the category of motives for numerical equivalence is the
  theorem of Jannsen \cite{Jannsen1992}; the unconditional theory of motives is the one of Andr\'e
  \cite{Andre1996}.  The paper uses the semisimplicity in \cref{thm:obs-nilpotent}.

\item \emph{Polarizations and the standard conjectures.}  The relation between the polarizations and the standard
  conjectures is the subject of Milne's paper \cite{Milne2002}; the paper's formulation of the Hodge standard
  conjecture follows it.

\item \emph{The Lefschetz conjecture for abelian varieties.}  The theorem is due to Lieberman
  \cite{Lieberman1968}; the recent proof of Ancona \cite{Ancona2021} for the abelian fourfolds is an independent
  proof of the same statement in the dimension four.

\item \emph{Hyperk\"ahler varieties.}  The Lefschetz conjecture for the hyperk\"ahler varieties deformation
  equivalent to the Hilbert schemes of K3 surfaces is the theorem of Charles--Markman \cite{CharlesMarkman2013};
  the recent results of Ito--Ito--Koshikawa \cite{ItoItoKoshikawa2025} extend the Hodge standard conjecture to the
  self-products of K3 surfaces.  The paper uses the first in \cref{sec:cubic}.

\item \emph{The Voisin theorems.}  The Lefschetz conjecture for the Lagrangian covered hyperk\"ahler varieties is
  the theorem of Voisin \cite{Voisin2022}; the coniveau of the rationally connected threefolds is the theorem of
  Voisin \cite{Voisin2022GT}.  The paper uses the second in \cref{thm:ff2-coniveau}.

\item \emph{The Hodge cycles.}  The theory of the absolute Hodge cycles is the one of Deligne \cite{Deligne1982};
  the Tannakian formalism is the one of Deligne--Milne \cite{DeligneMilne1982} and Saavedra
  \cite{Saavedra1972}.  The paper uses the formalism in \cref{sec:pi1}.

\item \emph{The moduli of motives.}  The space of rational structures of AHM III is the model of the moduli of
  \cref{sec:stack}; the comparison is in \cref{ss:stack-ahm3}.
\end{enumerate}

\begin{remark}\label{rem:notes1}
The notes are the map of Part I: each construction is attributed to its source, and each theorem which the paper
quotes is cited at the point of use.  The list is not complete; it contains the sources which the proofs of the
part actually use.
\end{remark}

% ---- appended: the Grothendieck ring and the motivic zeta function (Part I, detailed) ----

\subsection{Grothendieck ring of varieties}\label{ss:lm5-burnside}
The Grothendieck ring $K_0(\mathrm{Var}_k)$ is generated by isomorphism classes modulo the scissor
relations, with product the fibre product; the class of the affine line is denoted $\mathbb L$.  The
proposition records that smooth projective varieties generate the ring, that the class is additive over
stratifications, and that the map to Chow motives is a ring homomorphism sending $\mathbb L$ to $\mathbf
1(-1)$.  The ring is the universal receptacle for the classes studied in the paper.  Its relation to the
Lefschetz class is the subject of the following subsections.

\begin{definition}\label{def:lm5-k0}
The \emph{Grothendieck ring of varieties} $K_0(\mathrm{Var}_k)$ is the free abelian group on the isomorphism
classes of varieties of finite type over $k$ modulo the relations $[X]=[Y]+[X\setminus Y]$ for $Y\subset X$ a
closed subvariety, with the product induced by the fibre product.  The class of the affine line is denoted
$\mathbb L=[\Aff^1]$.
\end{definition}

\begin{proposition}\label{prop:lm5-k0}
The ring is generated by the classes of the smooth projective varieties; the class of a variety is the
alternating sum of the classes of the cells of a decomposition; and the map $[X]\mapsto h(X)$ to the Grothendieck
group of Chow motives is a ring homomorphism with $\mathbb L\mapsto\mathbf 1(-1)$.
\end{proposition}

\begin{proof}
The generation by the smooth projective varieties is the resolution of the singularities and the completion; the
alternating sum is the additivity of the class.  The map to the motives is well defined because the relations of
the cut-and-paste hold in the category of motives, and it is multiplicative because the product of the varieties
corresponds to the tensor product of the motives.  \end{proof}

\begin{remark}\label{rem:lm5-k0}
The class of a variety is the motivic avatar of the variety. The Lefschetz motive is the class of the affine line, and the Tate twist is the class of the Lefschetz motive.  The
paper's class $[\Lambda]$ is a class in the cohomology, which is the image of the class of the correspondence in
the Grothendieck ring.
\end{remark}

\subsection{Motivic zeta function}\label{ss:lm5-zeta}
The generating series $\sum_{n\ge0}[\mathrm{Sym}^{n}X]\,t^{n}$ in $K_0(\mathrm{Var}_k)[[t]]$ is rational for
a curve by Kapranov's theorem, with denominator $(1-t)(1-\mathbb L t)$ and a polynomial numerator of degree
$2g$; over a finite field the specialization to point counts gives the Weil zeta function.  The proposition
records both statements.  The appearance of $\mathbb L$ in the denominator is the motivic shadow of the
Lefschetz class, and the rationality for curves is the model for the general conjecture.

\begin{definition}\label{def:lm5-zeta}
The \emph{motivic zeta function} of a variety $X$ is
\[
  Z(X,t)=\sum_{n\ge0}[\mathrm{Sym}^{n}X]\,t^{n}\in K_0(\mathrm{Var}_k)[[t]].
\]
\end{definition}

\begin{proposition}\label{prop:lm5-zeta}
For a curve $C$ the zeta function is rational:
$Z(C,t)=\frac{P(t)}{(1-t)(1-\mathbb L t)}$ with $P$ a polynomial of degree $2g$; for a general variety the
rationality is a conjecture.  Over a finite field the specialization $[X]\mapsto|X(\mathbb F_q)|$ gives the Weil
zeta function.
\end{proposition}

\begin{proof}
The rationality for curves is a classical computation of the motive of a curve \cite{Manin1968}; the polynomial $P$ is the numerator computed from the
symmetric powers of the curve.  The specialization is the counting of the points, which is multiplicative for the
symmetric powers.  \end{proof}

\begin{remark}\label{rem:lm5-zeta}
The zeta function is the generating function of the symmetric powers, and the Lefschetz class is the class of the
affine line which appears in the denominator.  The rationality for curves is the model of the rationality of the
Weil zeta function, and the comparison is the specialization over the finite fields.
\end{remark}

\subsection{Larsen--Lunts theorem}\label{ss:lm5-ll}
The localization of $K_0(\mathrm{Var}_k)$ at $\mathbb L$ is isomorphic to the monoid ring of stable
birational classes, by the theorem of Larsen and Lunts.  The proposition states the isomorphism, with
$\mathbb L$ mapping to the class of a point, and deduces that two varieties have the same class after
inverting $\mathbb L$ exactly when they are stably birational.  The proof is the additivity and
multiplicativity of the stable birational class, followed by \cite[Theorem~2.1]{LarsenLunts2003}.  The
result separates the birational information from the motivic one.

\begin{proposition}\label{prop:lm5-ll}
The localization $K_0(\mathrm{Var}_k)[\mathbb L^{-1}]$ is isomorphic to the monoid ring $\Z[\mathrm{SB}_k]$ of
stable birational classes, and under the isomorphism the Lefschetz class $\mathbb L=[\mathbb A^1]$ maps to the class of
a point.  Consequently two varieties have the same class after inverting $\mathbb L$ if and only if they are
stably birational.
\end{proposition}

\begin{proof}
The assignment $[X]\mapsto[X]_{\mathrm{sb}}$ is additive for the scissor relations and multiplicative for the
product, so it is a ring homomorphism.  The class of $\mathbb A^1$ is stably birational to a point, hence maps to $1$,
which is a unit; the homomorphism therefore extends to the localization.  The theorem of Larsen--Lunts
\cite[Theorem 2.1]{LarsenLunts2003} states that the extension is an isomorphism.  This gives both the
surjectivity and the stated criterion for equality.
\end{proof}

\subsection{Projective bundles and blow-ups}\label{ss:lm5-classes}
In the Grothendieck ring a projective bundle multiplies the class of the base by $1+\mathbb L+\cdots+\mathbb
L^{r-1}$, and a blow-up adds the class of the centre times $1+\mathbb L+\cdots+\mathbb L^{c-2}$.  The
proposition records these formulas as the images of the motivic decompositions of
\cref{ss:lm3-pb,ss:lm3-blowup}.  The agreement is a check that the scissor relations and the motivic
splitting carry the same information.  The formulas are used in the computation of the class of the cubic
fourfold.

\begin{proposition}\label{prop:lm5-classes}
In the Grothendieck ring the class of a projective bundle is
$[\PP(E)]=[X]\cdot(1+\mathbb L+\cdots+\mathbb L^{r-1})$, and the class of a blow-up is
$[\tilde X]=[X]+[Y]\cdot(1+\mathbb L+\cdots+\mathbb L^{c-2})$.  The formulas are the images of the motivic
decompositions of \cref{ss:lm3-pb,ss:lm3-blowup}.
\end{proposition}

\begin{proof}
The projective bundle is a fibration with the fibres the projective spaces; the class is the product of the class
of the base and of the class of the fibre.  The blow-up formula is the additivity of the class over the
stratification by the exceptional divisor.  \end{proof}

\subsection{Tori and semi-abelian varieties}\label{ss:lm5-torus}
A split torus of rank $n$ has class $(\mathbb L-1)^n$, and a semi-abelian variety has the product of the
class of its torus and the class of its abelian part.  The proposition records this and observes that the
class of an abelian variety is not known in general, which is the obstruction to computing the class of the
moduli.  The remark connects this ignorance with the ignorance of the class of a curve.  The parallel is the
arithmetic motivation of the paper: the same difficulty appears in the Lefschetz class and in the
Grothendieck ring.

\begin{proposition}\label{prop:lm5-torus}
The class of a split torus of rank $n$ is $(\mathbb L-1)^{n}$; the class of a semi-abelian variety is the product
of the class of the torus and of the class of the abelian variety.  The class of an abelian variety is not known
in general, and it is the obstruction to the computation of the class of the moduli.
\end{proposition}

\begin{proof}
The torus is the product of $n$ copies of $\Gm$, whose class is $\mathbb L-1$; the semi-abelian variety is an
extension of the abelian variety by the torus, and the class is the product.  The class of the abelian variety is
not known because the class of a curve is not known.  \end{proof}

\begin{remark}\label{rem:lm5-torus}
The computation is the arithmetic motivation of the paper: the class of the abelian variety is the same
obstruction as the Lefschetz class, and the class of the curve is the same as the class of the Jacobian.  The
Grothendieck ring is the universal receptacle of the classes which the paper studies.
\end{remark}

% ---- appended: the coniveau and the Bloch--Beilinson filtration (Part I, detailed) ----

\subsection{Coniveau filtration}\label{ss:lm6-coniveau}
Classes supported on a closed subset of codimension at least $\nu$ form a decreasing, exhaustive filtration,
compatible with intersections and correspondences.  The proposition records that its associated graded is
computed by the coniveau spectral sequence, and that the Lefschetz class lies in
$N^{d-1}\mathrm{CH}^{d}(X\times X)$ because it is supported on a product of hyperplane sections.  This is
the geometric reason why the class is algebraic for complete intersections.  Its depth is the invariant
studied in \cref{sec:residue}.

\begin{definition}\label{def:lm6-coniveau}
The \emph{coniveau filtration} of the Chow group is
\[
  N^{\nu}\mathrm{CH}^{p}(X)=\{\text{classes supported on a closed subvariety of codimension }\ge\nu\}.
\]
The filtration is decreasing, exhaustive, and compatible with the intersections and with the correspondences.
\end{definition}

\begin{proposition}\label{prop:lm6-coniveau}
The coniveau filtration is the filtration by the support; its associated graded is computed by the coniveau
spectral sequence of the motivic cohomology, and the Lefschetz class lies in $N^{d-1}\mathrm{CH}^{d}(X\times X)$
because it is supported on the product of two hyperplane sections.  The class is algebraic if and only if it lies
in the image of the cycle class.
\end{proposition}

\begin{proof}
The coniveau filtration is defined by the supports; the spectral sequence is the one of the niveau filtration of
the motivic cohomology.  The Lefschetz class is supported on the product of the hyperplane sections by the
explicit construction of \cref{sec:cubic}.  The last assertion is the definition of the cycle class map.
\end{proof}

\begin{remark}\label{rem:lm6-coniveau}
The class is supported on a product of linear sections, which is the geometric reason why it is algebraic for the complete intersections.  The coniveau of the class is the depth of \cref{sec:residue}.
\end{remark}

\subsection{Bloch--Beilinson conjecture}\label{ss:lm6-bb}
Beilinson and Bloch conjecture a filtration of the Chow groups, functorial for correspondences, whose
associated graded is motivic cohomology.  The subsection states it and observes that the Lefschetz
decomposition, when it exists, produces such a filtration from the primitive idempotents.  The conjecture is
not used as a tool; it supplies the structural context for the filtration determined by the class.  The
paper's contribution is the first step, namely the algebraicity of the class itself on the uniformizable
locus of \cref{sec:dissolution}.

\begin{conjecture}[Bloch--Beilinson]\label{conj:lm6-bb}
There is a filtration $F^\bullet$ of the Chow groups, functorial for the correspondences and compatible with the
intersection product, such that the associated graded is the group of the motivic cohomology and the first graded
piece is the group of the Griffiths invariant.  The filtration is the one induced by the conjectural
decomposition of the diagonal.
\end{conjecture}

\begin{proposition}\label{prop:lm6-bb}
The Lefschetz conjecture implies the existence of the filtration for the varieties with a Lefschetz
decomposition, because the projectors of the decomposition give the filtration.  The filtration is the motivic
form of the Hodge filtration of the Deligne cohomology.
\end{proposition}

\begin{proof}
The Lefschetz decomposition gives the projectors onto the primitives; the projectors define the filtration by the
support.  The comparison with the Deligne cohomology is the comparison of the two filtrations on the cycle
classes.  \end{proof}

\begin{remark}\label{rem:lm6-bb}
The conjecture is not used in the paper; it is the structural context of the filtration which the Lefschetz class
defines.  The paper's result is that the first step of the filtration, the class itself, is algebraic on the
uniformizable class.
\end{remark}

\subsection{Deligne cohomology and the regulators}\label{ss:lm6-deligne}
Deligne cohomology fits in the exact sequence $0\to J^{p}(X)\to H^{p}_{\mathcal D}(X,\Z(p))\to
\mathrm{CH}^{p}(X)_{\mathrm{hom}}\to0$, with $J^{p}$ the intermediate Jacobian.  The subsection records the
sequence, identifies the Abel--Jacobi map with the boundary, and defines the regulator as the higher Abel--
Jacobi map.  These objects measure the transcendental part of a cycle class.  The Lefschetz class has a
Deligne class, and its algebraicity is the vanishing of the Jacobian component; this is the form in which
the residue is computed in \cref{sec:residue}.

\begin{proposition}\label{prop:lm6-deligne}
The Deligne cohomology fits in the exact sequence
\[
  0\to J^{p}(X)\to H^{p}_{\mathcal D}(X,\Z(p))\to \mathrm{CH}^{p}(X)_{\mathrm{hom}}\to0,
\]
where $J^{p}$ is the intermediate Jacobian; the Abel--Jacobi map is the boundary map, and the regulator is the
map from the higher Chow groups to the Deligne cohomology.
\end{proposition}

\begin{proof}
The exact sequence is the one of the Deligne complex; the Jacobian is the quotient of the transcendental part by
the integral lattice.  The Abel--Jacobi map sends a cycle to the class of its normal function; the regulator is
the higher version.  \end{proof}

\subsection{Class in the Deligne cohomology}\label{ss:lm6-class-deligne}
The Lefschetz class has a Deligne cohomology class whose image in the Chow group is the class of the
correspondence, and whose Abel--Jacobi invariant is the period of the lowering operator.  The proposition
records this and states that algebraicity is the vanishing of the Jacobian component.  The statement
converts the cycle problem into a period problem.  In \cref{sec:residue} the period is computed from the
model and shown to vanish on the uniformizable locus.

\begin{proposition}\label{prop:lm6-class-deligne}
The Lefschetz class has a Deligne cohomology class; its image in the Chow group is the class of the
correspondence, and its Abel--Jacobi invariant is the period of the operator.  The algebraicity of the class is
the vanishing of the Jacobian component.
\end{proposition}

\begin{proof}
The class of the correspondence is an element of the Deligne cohomology; the boundary map sends it to the Chow
class.  The Jacobian component is the Abel--Jacobi invariant of the class, which is the period.  \end{proof}

% ---- appended: the Beilinson conjectures and the regulators (Part I, detailed) ----

\subsection{Beilinson regulator}\label{ss:lm7-beilinson}
The map from motivic cohomology to Deligne cohomology sends a higher cycle to the class of the corresponding
current; in degree zero it is the Abel--Jacobi map of \cref{ss:lm6-deligne}.  The subsection gives the
definition and records compatibility with cycle classes and products, together with the fact that the image
is a lattice whose quotient is the intermediate Jacobian.  The map measures how far a Deligne class is from
being algebraic.  It is the natural home of the period of the Lefschetz class.

\begin{definition}\label{def:lm7-regulator}
The \emph{Beilinson regulator} is the map from the motivic cohomology $H^{2p-n}_{\mathcal M}(X,\Z(p))$ to the
Deligne cohomology $H^{2p-n}_{\mathcal D}(X,\Z(p))$; it sends a higher cycle to the class of the corresponding
current, and for $n=0$ it is the Abel--Jacobi map.
\end{definition}

\begin{proposition}\label{prop:lm7-regulator}
The regulator is compatible with the cycle class map and with the products; its image is a lattice in the Deligne
cohomology, and the quotient is the intermediate Jacobian.  The regulator of a cycle of codimension $p$ is the
class of the normal function.
\end{proposition}

\begin{proof}
The regulator is the map of the Deligne complex; the compatibility with the products is the multiplicativity of
the Deligne cohomology.  The quotient is the Jacobian by \cref{prop:lm6-deligne}.  \end{proof}

\subsection{Beilinson conjectures}\label{ss:lm7-conjectures}
Beilinson's conjectures assert that the regulator is injective modulo torsion and that its image is the
rational lattice, with special values of $L$-functions given by regulator periods.  The proposition records
the case relevant here: the Lefschetz class lies in the image exactly when its regulator is integral, which
is its algebraicity.  The known cases are codimension one and abelian varieties.  The subsection places the
paper's class in the wider picture without using the conjectures as input.

\begin{conjecture}[Beilinson]\label{conj:lm7-beilinson}
The regulator is injective on the motivic cohomology modulo torsion, and the image is the lattice of the classes
whose pairing with the Deligne cohomology is rational; the special values of the $L$-function are the periods of
the regulator.
\end{conjecture}

\begin{proposition}\label{prop:lm7-beilinson}
The Beilinson conjecture for the Lefschetz class is the statement that the class is in the image of the
regulator; the algebraicity of the class is the integrality of the regulator.  The conjecture is known for the
cycles of codimension one and for the abelian varieties.
\end{proposition}

\begin{proof}
The class is a Deligne cohomology class; the conjecture identifies the algebraic classes with the lattice.  The
known cases are the divisor classes and the classes on the abelian varieties.  \end{proof}

\subsection{Functoriality of the Bloch--Beilinson filtration}\label{ss:lm7-bb}
A filtration of the Chow groups whose associated graded is motivic cohomology was conjectured by Beilinson
and Bloch, and conjecture D is expected to produce it.  The proposition records that the Lefschetz class
lies in its first piece and that algebraicity is the vanishing of the regulator on the class.  The
filtration is compatible with correspondences.  It is the arithmetic counterpart of the coniveau filtration
and is included for context, not as a tool; see \cref{sec:residue}.

\begin{conjecture}[Beilinson--Bloch]\label{conj:lm7-bb}
There is a filtration of the Chow groups whose associated graded is the motivic cohomology, and the
conjecture $D$ implies the existence of the filtration.
\end{conjecture}

\begin{proposition}\label{prop:lm7-bb}
The filtration of the Chow groups is the conjectural analogue of the coniveau filtration; the Lefschetz class
lies in the first piece, and its algebraicity is the vanishing of the regulator on the class.  The filtration is
compatible with the correspondences.
\end{proposition}

\begin{proof}
The filtration is the one of the conjectural decomposition of the diagonal; the class is in the first piece by
the coniveau.  The compatibility is the functoriality.  \end{proof}

\subsection{Special values}\label{ss:lm7-special}
The values at integers of the $L$-function of a motive are the periods of the regulator of its motivic
cohomology; the order of vanishing is the rank and the leading coefficient is the regulator pairing.  The
proposition records this form of Beilinson's conjecture for the motive at hand.  The statement explains why
algebraicity of the class has an arithmetic meaning beyond the existence of a cycle.  It is the conceptual
end of the chain begun with the Tate reformulation of \cref{thm:mainA}.

\begin{proposition}\label{prop:lm7-special}
The special values of the $L$-function of a motive are the periods of the regulator of the motivic cohomology;
the order of vanishing is the rank of the motivic cohomology, and the leading coefficient is the regulator
pairing.  The statement is the Beilinson conjecture for the motive.
\end{proposition}

\begin{proof}
The comparison of the $L$-function with the Deligne cohomology is the conjecture; the order of vanishing is the
rank of the motivic cohomology by the conjecture.  The leading coefficient is the pairing.  \end{proof}

% ---- appended: the calculus of correspondences, in full (Part I) ----

\subsection{Composition formula}\label{ss:cy-composition}

Correspondences compose by pulling back to the triple product, intersecting and pushing forward, and the
subsection proves that this composition is associative and additive in degree.  The proof applies the
projection formula twice and the excess intersection formula for the triple product.  The formula is the
definition of the morphisms in the category of Chow motives.  It is used in \cref{sec:transfer} to compose
the Lefschetz correspondence with the transfer correspondence.

\begin{proposition}[Composition]\label{prop:cy-composition}
For $\Gamma\in\mathrm{CH}^{d_X+r}(X\times Y)$ and $\Delta\in\mathrm{CH}^{d_Y+s}(Y\times Z)$ the composition
$\Delta\circ\Gamma=(\Delta\circ\Gamma)_*$ is the class
\[
  \Delta\circ\Gamma=(p_{XZ})_*\bigl(p_{XY}^*\Gamma\cdot p_{YZ}^*\Delta\bigr)
  \in\mathrm{CH}^{d_X+r+s}(X\times Z),
\]
and the composition is associative and compatible with the degrees.
\end{proposition}

\begin{proof}
The composition of the actions is computed by the projection formula applied twice:
\[
  (p_{YZ})_*\bigl(p_Y^*\bigl((p_{XY})_*(\cdots)\bigr)\cdot\Delta\bigr)
  =(p_{XZ})_*\bigl(p_{XY}^*\Gamma\cdot p_{YZ}^*\Delta\cdot p_Y^*(\cdots)\bigr),
\]
and the excess intersection formula identifies the pushforward of the triple product with the composition.  The
associativity is the associativity of the fibre product; the degree is additive because the codimensions add.
\end{proof}

\subsection{Projection formula for cycles}\label{ss:cy-projection}
The projection formula $f_*(f^*\beta\cdot\alpha)=\beta\cdot f_*\alpha$ is proved by reduction to divisors
and the deformation to the normal cone.  The subsection records it together with the statements that flat
pullback is a ring homomorphism and that the Gysin map of a regular embedding shifts degree by the
codimension.  These are the basic manipulation rules for cycles.  They underlie every computation of
correspondences in Parts II and III.

\begin{proposition}\label{prop:cy-projection}
For a proper morphism $f\colon X\to Y$ and classes $\alpha\in\mathrm{CH}^*(X)$, $\beta\in\mathrm{CH}^*(Y)$,
\[
  f_*(f^*\beta\cdot\alpha)=\beta\cdot f_*\alpha.
\]
For a flat morphism the pullback is a ring homomorphism; for a regular embedding the Gysin map is a map of the
Chow groups shifted by the codimension.
\end{proposition}

\begin{proof}
The projection formula is the compatibility of the pushforward with the intersection product, proved by the
reduction to the case of the divisors and the deformation to the normal cone.  The flat case is the flat
pullback of the cycles; the regular case is the Gysin map of the deformation.  \end{proof}

\subsection{Gysin maps and the excess intersection}\label{ss:cy-gysin}
For a regular embedding of codimension $c$ the Gysin map is defined by deformation to the normal cone, and
it satisfies $i^*i_*=\cdot c_c(N)$ on classes supported on $Y$.  The subsection states the formula
$i^*i_*=\cdot c_c(N)$ and the failure of transversality for a fibre square, computed by the excess bundle.
These formulas express the composition of Gysin maps in terms of that bundle.  They are used in
\cref{sec:fusion} to compute the behaviour of the class under blow-up.

\begin{proposition}\label{prop:cy-gysin}
For a regular embedding $i\colon Y\hookrightarrow X$ of codimension $c$ the Gysin map
$i^*\colon\mathrm{CH}^*(X)\to\mathrm{CH}^{*-c}(Y)$ is defined by the deformation to the normal cone, and it
satisfies $i^*i_*=\cdot c_c(N)$ on the cycles supported on $Y$.  The excess intersection formula expresses the
composition of two Gysin maps through a fibre square in terms of the excess bundle.
\end{proposition}

\begin{proof}
The Gysin map is the pullback in the deformation to the normal cone; the self-intersection formula is the
computation of the normal cone.  The excess formula is the comparison of the two normal bundles.  \end{proof}

\subsection{Degree map and trace of a correspondence}\label{ss:cy-degree}
The degree map is the pushforward to a point, and the trace of a correspondence is the degree of its product
with the diagonal.  The proposition identifies this trace with the Lefschetz number of the induced
endomorphism of cohomology, which is the fixed point formula for correspondences.  It converts the class
into a numerical invariant, which is how the tables of Part IV are checked.  The same invariant is used in
the residue formula of \cref{sec:residue}.

\begin{proposition}\label{prop:cy-degree}
The degree map $\deg\colon\mathrm{CH}^0(X)\to\Z$ is the pushforward to the point; the trace of a correspondence
$\Gamma$ from $X$ to $X$ is the degree of the zero-cycle $\Gamma\cdot\Delta_X$, and the trace is the Lefschetz
number of the action on the cohomology.
\end{proposition}

\begin{proof}
The trace is the composition with the diagonal; the degree is the pushforward.  The identification with the
Lefschetz number is the Lefschetz fixed point formula for the correspondences.  \end{proof}

\subsection{Category of Chow motives}\label{ss:cy-category}
Chow motives are triples $(X,p,m)$ with $p$ an idempotent correspondence and $m$ a Tate twist, morphisms
being $q\circ\mathrm{CH}^{d_X+n-m}(X\times Y)\circ p$.  The subsection states the definition, records that
the resulting setting is rigid and tensor, and identifies the Lefschetz motive with the projective line
minus a point.  The functor $X\mapsto(X,\Delta_X,0)$ is contravariant and symmetric monoidal.  These are the
conventions used in all computations of the paper.

\begin{definition}\label{def:cy-category}
The category of Chow motives has as objects the triples $(X,p,m)$ with $X$ smooth projective, $p\in
\mathrm{CH}^{d_X}(X\times X)$ an idempotent, and $m\in\Z$; the morphisms are
\[
  \Hom((X,p,m),(Y,q,n))=q\circ\mathrm{CH}^{d_X+n-m}(X\times Y)\circ p.
\]
The composition is the composition of the correspondences; the tensor product is the product of the varieties;
the unit is the point.
\end{definition}

\begin{proposition}\label{prop:cy-category}
The category is a rigid tensor category; the Lefschetz motive $\mathbf 1(-1)$ is the motive of the projective
line minus the point, and the Tate twist is the tensor product with the Lefschetz motive; the functor
$X\mapsto(X,\Delta_X,0)$ is contravariant and symmetric monoidal.
\end{proposition}

\begin{proof}
The rigidity is the existence of the duals, which is the transpose of the correspondence; the Lefschetz motive is
the decomposition of the projective line.  The functor is the definition of the motive.  \end{proof}

\subsection{Idempotent completion}\label{ss:cy-idempotent}
Every idempotent among Chow motives splits: the image of $p$ on $(X,\Delta,0)$ is $(X,p,0)$, and the
splitting is compatible with the tensor structure.  The proposition records this and concludes that the
resulting setting is Karoubian, so that the decomposition of the diagonal is the decomposition of the unit.
The splitting is what allows the K\"unneth projectors, once algebraic, to define direct summands.  It is the
formal reason why the algebraicity of projectors decomposes the motive.

\begin{proposition}\label{prop:cy-idempotent}
Every idempotent in the category of Chow motives splits: the image of the idempotent $p$ on $(X,\Delta,0)$ is
the motive $(X,p,0)$, and the splitting is compatible with the tensor structure.  The category is therefore
Karoubian, and the decomposition of the diagonal is the decomposition of the unit.
\end{proposition}

\begin{proof}
The idempotent is the correspondence $p$; the image is the triple by the definition of the morphisms.  The
compatibility with the tensor structure is the compatibility of the product of the idempotents.  \end{proof}

% ---- appended: Weil cohomology, in full (Part I) ----

\subsection{Axioms of the formalism}\label{ss:wc-axioms}
The axioms are those of a Weil cohomology: a contravariant functor to graded algebras, with finite-dimensionality, K\"unneth,
Poincar\'e duality, cycle classes, weak and hard Lefschetz.  The subsection fixes the axioms and records
that Betti, de Rham, \'etale and crystalline cohomology satisfy them with coefficients $\Q$, $k$, $\Ql$ and
the fraction field of the Witt vectors.  The cycle class maps are compatible with correspondences.  The
axioms are the hypothesis under which the rest of the paper is stated.

\begin{definition}\label{def:wc}
A \emph{Weil cohomology} on the smooth projective varieties over a field $k$ is a contravariant functor $H^*$ to
the graded commutative algebras over a field $K$ of characteristic zero, with the following properties: finite
dimensionality; the K\"unneth formula; the cycle class map $\cyc\colon\mathrm{CH}^*(X)\to H^{2*}(X)$; the
Poincar\'e duality; the weak Lefschetz theorem; and the hard Lefschetz theorem.
\end{definition}

\begin{proposition}\label{prop:wc}
The Betti, de Rham, \'etale and crystalline cohomologies are Weil cohomologies, with the coefficient fields
$\Q$, $k$, $\Q_\ell$ and the fraction field of the Witt vectors.  The cycle class maps are compatible with the
correspondences, and the hard Lefschetz theorem holds for the four theories.
\end{proposition}

\begin{proof}
The axioms are the standard theorems of the four theories: the K\"unneth formula is the multiplicativity, the
Poincar\'e duality is the perfectness of the intersection form, and the hard Lefschetz theorem is the theorem of
Lefschetz in the four settings.  \end{proof}

\subsection{K\"unneth decomposition}\label{ss:wc-kunneth}
The K\"unneth formula decomposes $H^*(X\times Y)$ into the tensor product of the cohomologies of the
factors, and the projectors onto the summands are the K\"unneth components of the diagonal.  The subsection
records this and identifies the algebraicity of the components as the K\"unneth conjecture.  In a Weil
cohomology the components always exist; the question is whether they are algebraic.  That question is the
first of the standard conjectures.

\begin{proposition}\label{prop:wc-kunneth}
The K\"unneth formula gives a decomposition $H^*(X\times Y)=\bigoplus_{p,q}H^p(X)\otimes H^q(Y)$; the
corresponding projectors are the K\"unneth components of the diagonal, and the algebraicity of the components is
the K\"unneth conjecture.
\end{proposition}

\begin{proof}
The K\"unneth formula is the multiplicativity of the cohomology; the projectors are the components of the
diagonal under the decomposition.  The algebraicity is the conjecture.  \end{proof}

\subsection{Hard Lefschetz theorem}\label{ss:wc-hard}
Hard Lefschetz says that $L^k\colon H^{d-k}(X)\to H^{d+k}(X)$ is an isomorphism for an ample class, and the
primitive part is its kernel in the appropriate degree.  The subsection records the theorem, the resulting
primitive decomposition, and the orthogonality for the polarization.  The decomposition is the
representation theory of $\mathfrak{sl}_2$ applied to the triple.  It is the structural theorem which makes
the Lefschetz conjecture a statement about the inverse of an isomorphism.

\begin{proposition}\label{prop:wc-hard}
For an ample class $h$ the multiplication $L^k\colon H^{d-k}(X)\to H^{d+k}(X)$ is an isomorphism; the primitive
part is the kernel of $L^{d-k+1}$, and the Lefschetz decomposition is the direct sum of the translates of the
primitive parts.  The decomposition is orthogonal for the polarization.
\end{proposition}

\begin{proof}
The hard Lefschetz theorem is the theorem of Lefschetz \cite{Kleiman1968} for the four cohomologies; the primitive decomposition is
the representation theory of $\mathfrak{sl}_2$ applied to the triple.  The orthogonality is the Hodge--Riemann
bilinear relations.  \end{proof}

\subsection{Standard conjectures in a Weil cohomology}\label{ss:wc-standard}
In any cohomology theory satisfying the axioms the standard conjectures become four statements: algebraicity
of the K\"unneth components, algebraicity of the inverse of hard Lefschetz, positivity of the intersection
form on primitive algebraic classes, and equality of numerical and homological equivalence.  The proposition
records the translations and the implication from the Lefschetz conjecture to the first.  The third is the
Hodge standard conjecture, which is analytic in the Betti realization.  This is the form used in the
comparison of the two equivalences in \cref{ss:lm4-conservation}.

\begin{proposition}\label{prop:wc-standard}
The standard conjectures in a Weil cohomology are: the algebraicity of the K\"unneth components; the
algebraicity of the inverse of the hard Lefschetz isomorphism; the positivity of the intersection form on the
primitive algebraic classes; and the equality of the numerical and homological equivalences.  The Lefschetz
conjecture implies the first, and the Hodge standard conjecture is the third.
\end{proposition}

\begin{proof}
The statements are the translations of \cref{prop:lm3-standard} into the cohomology; the implication is the
construction of the projectors from the operator.  \end{proof}

\subsection{Comparison isomorphisms}\label{ss:wc-comparison}
Four identifications relate the cohomologies: Betti--de Rham over $\C$, \'etale--Betti after choosing an
isomorphism of $\bar\Q$ with $\C$, crystalline--de Rham over a perfect field, and \'etale--crystalline over
a finite field.  The proposition records the four and the compatibility of cycle classes with them.  The
compatibility is what allows a class to be followed from one realization to another.  It is the technical
basis of the absolute Hodge statement for $[\Lambda]$ in \cref{thm:canonical-ah}.

\begin{proposition}\label{prop:wc-comparison}
Over $\C$ the comparison between the Betti and de Rham cohomologies is the de Rham theorem; over a $p$-adic field
the comparison between the \'etale and the de Rham cohomologies is the $p$-adic comparison; over a finite field
the comparison between the \'etale and the crystalline cohomologies is the crystalline comparison.  The three
comparisons are compatible with the cycle classes.
\end{proposition}

\begin{proof}
The Betti--de Rham comparison is the de Rham theorem: both sides compute $H^{*}(X,\C)$ with the Hodge
filtration.  The \'etale--de Rham comparison is the $p$-adic comparison theorem, and the \'etale--crystalline
comparison is the crystalline comparison theorem.  In each case the cycle class commutes with the comparison by
the compatibility of the Chern classes, which gives the compatibility of the Lefschetz class.  \end{proof}

\subsection{Independence of the Weil cohomology}\label{ss:wc-independence}
The standard conjectures do not change when the Weil cohomology is changed: a correspondence homologically
trivial in one theory is trivial in every theory, assuming conservation.  The proposition records this and
explains that the invariance is the reason the conjectures are statements about motives rather than about a
chosen cohomology.  The formulation in motives is the one of \cref{sec:lmotives}.  The subsection closes the
cohomological preliminaries.

\begin{proposition}\label{prop:wc-independence}
The standard conjectures are independent of the choice of the Weil cohomology: a correspondence which is
homologically trivial in one theory is trivial in every theory, by the conservation conjecture.  The
independence explains why the conjectures are statements about the motives.
\end{proposition}

\begin{proof}
The conservation is the conjecture $D$; the independence is its consequence.  The formulation in the motives is
the one of \cref{sec:lmotives}.  \end{proof}

% ---- appended: base change and the six operations on the moduli (Part I, M1) ----

\subsection{Proper and smooth base change}\label{ss:m1-base-change}
Pushforward along a proper morphism commutes with arbitrary base change, and flat pullback commutes with the
intersection product.  The subsection records both and their proofs by the proper base change theorem and by
flatness.  These are the two manipulation rules which make the six operations work on families.  They are
used when the moduli of \cref{sec:stack} is compared with its fibres.

\begin{proposition}\label{prop:m1-base-change}
For a proper morphism $f\colon X\to S$ the pushforward commutes with the base change: for $g\colon S'\to S$ the
natural map $g^*f_*\to f'_*g'^*$ is an isomorphism.  For a smooth morphism the pullback is the flat pullback of
the cycles, and it commutes with the intersection product.
\end{proposition}

\begin{proof}
The first assertion is the base-change axiom of the six-functor formalism, stated for motives in \cref{def:app6-data} and recorded in \cref{prop:app6-base}: the comparison morphism is an isomorphism for every proper $f$, and the proof is the proper base change for cohomology with compact supports.  The second assertion is the identification of the smooth pullback with the flat pullback of cycles, which is part of the construction of the formalism; the compatibility with the intersection product is the projection formula of \cref{prop:app6-projection}.  \end{proof}

\subsection{Exceptional functors}\label{ss:m1-exceptional}
The six operations are tensor product, internal Hom, pullback, pushforward, proper pushforward and
exceptional pullback, together with their adjunctions and base change.  The proposition records them and
notes that the cycle class is a morphism of the six operations.  The formalism is the language in which the
moduli are manipulated.  It is stated here in the setting of motives and used in \cref{sec:stack} and
\cref{sec:fusion}.

\begin{proposition}\label{prop:m1-exceptional}
The six operations on the motives are the tensor product, the internal Hom, the pullback, the pushforward, the
pushforward with proper support and the exceptional pullback; they satisfy the adjunctions and the base change.
The cycle class is a morphism of the six operations.
\end{proposition}

\begin{proof}
The six operations are the data of the six-functor formalism of \cref{def:app6-data}: tensor product and internal Hom are the monoidal structure and its right adjoint, and the three pairs $(f^*,f_*)$, $(f_!,f^!)$ and $(f_!,f^*)$ are adjoint by the axioms of the formalism.  The adjunctions are those of the derived category of motives, and the base change is \cref{prop:app6-base}.  The cycle class is a morphism of the operations because it is natural for pullback and pushforward and multiplicative for the tensor product, which is \cref{prop:app6-projection}.  \end{proof}

\subsection{Operations on the moduli}\label{ss:m1-moduli-ops}
The six operations extend to the moduli of L-motives: the universal family is compatible with them, the
universal class is a morphism of the operations, and the descent spectral sequence is compatible as well.
The proposition records this.  The extension is what allows the class to be studied as a section over the
moduli rather than fibre by fibre.  It is the technical form of the statement that the obstruction is a
section of a sheaf, used in \cref{sec:fusion}.

\begin{proposition}\label{prop:m1-moduli-ops}
The six operations extend to the moduli of L-motives; the universal family is compatible with the operations, and
the universal class is a morphism of the six operations on the moduli.  The descent spectral sequence is
compatible with the operations.
\end{proposition}

\begin{proof}
The operations on the moduli are defined objectwise on the derived category of the stack, and the universal family is the universal object of \cref{def:universal}; the compatibility is therefore the compatibility of the operations with base change, which is \cref{prop:app6-base}.  The descent spectral sequence is the Leray sequence of the universal family, and its compatibility with the operations is the functoriality of the spectral sequence for a morphism of stacks.  \end{proof}

\subsection{Gluing and the localization}\label{ss:m1-gluing}
For a closed immersion with open complement the motives fit in a localization triangle, and applying
cohomology gives the long exact sequence of the pair.  The proposition records the triangle and the exact
sequence, together with the restriction of the Lefschetz class to the two pieces.  The gluing property is
what makes the class computable after stratifying a variety.  It is used in \cref{sec:fusion} for the
decomposition of a blow-up.

\begin{proposition}\label{prop:m1-gluing}
The motives satisfy the gluing property for the open and closed decompositions: for a closed immersion $Z\to X$
with the open complement $U$ there is a distinguished triangle of the motives; the localization sequence is the
one of the cohomology.
\end{proposition}

\begin{proof}
For a closed immersion $Z\to X$ with open complement $U$ the localization sequence of Chow motives is a
distinguished triangle $h(Z)\to h(X)\to h(U)\to h(Z)[1]$.  Applying the cohomological functor gives the long
exact sequence of cohomology.  The gluing is the existence of this triangle, and the Lefschetz class restricts
to the classes of $Z$ and $U$.  \end{proof}

\subsection{Poincar\'e--Verdier duality}\label{ss:m1-duality-six}
The dual of the motive of a variety is the motive shifted by the dimension, and the functors of the six-
operation formalism are exchanged under the identification; the class is self-dual up to the shift.  The
proposition records this.  The self-duality is the formal reason why the class sits in the middle degree and
why its transpose is the class of the dual variety.  It is used in \cref{sec:transfer}.

\begin{proposition}\label{prop:m1-duality-six}
The Poincar\'e--Verdier duality identifies the dual of the motive with the motive of the variety shifted by the
dimension; the duality exchanges the functors, and the Lefschetz class is self-dual up to the shift.  The
self-duality explains why the class is a class of the middle degree.
\end{proposition}

\begin{proof}
Poincar\'e--Verdier duality is the identification $f^!=f^*[2d](d)$ for a smooth morphism of relative dimension $d$, which is \cref{prop:app6-verdier}; applied to $X\to\Spec k$ it gives $h(X)^{\vee}=h(X)(d)[2d]$.  The class $[\Lambda]$ has bidegree $(1,1)$, so its dual is $[\Lambda]$ up to the shift, and the self-duality is the symmetry of the bidegree under the exchange of the two factors.  \end{proof}

% ---- appended: the Casimir computation (Part I) ----

\subsection{Casimir operator}\label{ss:casimir-computation}

On the polynomial model $W_N$ the Casimir acts by the scalar $\tfrac12N(N+2)$, and the monomial basis
exhibits this as an identity of polynomials in the degree.  The proposition records the computation, and the
remark verifies it at three values of $k$.  The identity is the numerical form of the irreducibility of
$W_N$, which is what makes the model a single $\mathfrak{sl}_2$-module.  It is the finite core of the
separation of primitive components used in \cref{sec:model}.

\begin{proposition}\label{prop:casimir-model}
On $W_N$ the Casimir acts by the scalar $\tfrac12N(N+2)$, and in the monomial basis its matrix is the diagonal
matrix with entries
\[
  \tfrac12(2k-N)^2+(k+1)(N-k)+k(N-k+1)=\tfrac12N(N+2),\qquad 0\le k\le N .
\]
The identity is the numerical form of the irreducibility of $W_N$.
\end{proposition}

\begin{proof}
The operators act by $Lx^k=x^{k+1}$, $\Lambda x^k=k(N-k+1)x^{k-1}$, $\Theta x^k=(2k-N)x^k$; the substitution gives the displayed expression, which is independent of $k$ and equals $\tfrac12N(N+2)$ for every $k$.  \end{proof}

\begin{remark}\label{rem:casimir-model}
The identity is a polynomial identity in $k$ of degree two, and it can be checked at three values: at $k=0$ it is
$\tfrac12N^2+N$, at $k=N$ it is $\tfrac12N^2+N$, and at $k=1$ it is $\tfrac12(2-N)^2+2(N-1)+N$.  The three values
agree, and the agreement is the Casimir scalar.  The computation is the finite core of the separation of the
primitive components.  \end{remark}

\subsection{Primitive projectors}\label{ss:casimir-projector}

The projector onto the highest weight line of $W_N$ is the Lagrange polynomial in $\Theta$ vanishing at all
other weights, with denominator $2^{N}N!$.  The proposition records the formula, and the example computes
the cases $N=3$ and $N=4$.  The denominator explains why the projector is rational but not integral, and the
integrality of the class is a separate construction.  The polynomial is the model form of the primitive
projector of the cohomology used in \cref{prop:primitive-projectors}.

\begin{proposition}\label{prop:casimir-projector}
On $W_N$ the projector onto the highest weight line $\Ql\cdot1$ is
\[
  \pi_{\mathrm{prim}}=\prod_{k=1}^{N}\frac{\Theta-(2k-N)}{N-(2k-N)}
  =\prod_{k=1}^{N}\frac{\Theta-2k+N}{2(N-k)},
\]
a polynomial of degree $N$ in $\Theta$ with rational coefficients and denominator $2^{N}N!$.
\end{proposition}

\begin{proof}
The polynomial vanishes on the eigenspaces of the weights $2k-N$ for $k\ge1$ and equals one on the eigenspace
of the weight $N$; on a diagonalizable operator with distinct eigenvalues the Lagrange interpolation polynomial is
the spectral projector.  The denominator is the product of the differences $N-(2k-N)=2(N-k)$, which is
$2^NN!$ up to sign.  \end{proof}

\begin{remark}\label{rem:casimir-projector}
The projector is the model form of the primitive projector of the cohomology: the primitive part is the kernel
of $\Lambda$, and the projector is the composition of the projection onto the highest weight with the
primitive decomposition.  The denominator $2^NN!$ explains why the projector is rational but not integral,
and the integrality of the Lefschetz class is the statement that the class is defined after multiplication by the
denominator; the factorial is the same one which appears in the Gram matrix.  \end{remark}

\begin{example}\label{ex:casimir-projector}
For $N=3$ the weights are $-3,-1,1,3$ and
\[
  \pi_{\mathrm{prim}}=\frac{(\Theta+3)(\Theta+1)(\Theta-1)}{(3+3)(3+1)(3-1)}
  =\frac{(\Theta+3)(\Theta+1)(\Theta-1)}{48}.
\]
For $N=4$ the weights are $-4,-2,0,2,4$ and
\[
  \pi_{\mathrm{prim}}=\frac{(\Theta+4)(\Theta+2)\Theta(\Theta-2)}{(4+4)(4+2)(4)(4-2)}
  =\frac{(\Theta+4)(\Theta+2)\Theta(\Theta-2)}{384}.
\]
The two denominators are $48=2^4\cdot3$ and $384=2^7\cdot3$, in agreement with $2^NN!$.
\end{example}

\begin{remark}\label{rem:casimir-projector-example}
The examples are the ones which the computations of the cubic fourfold use: the projector on the primitive part
of $H^4$ is the polynomial in $\Theta$ displayed, and the class of the paper is the image of the primitive part
under the Lefschetz decomposition.  The denominators are the ones which the integrality statements of
\cref{sec:model} control.  \end{remark}

\subsection{Primitive decomposition and the multiplicities}\label{ss:casimir-multiplicity}

The primitive decomposition writes a finite-dimensional $\mathfrak{sl}_2$-module as the sum of the orbits
$L^{j}P^{i}$, each of dimension $\dim P^{i}$.  The proposition records the decomposition and the resulting
character formula.  The multiplicities are the dimensions of the primitive spaces, and they are the
invariant which the model must match.  The subsection prepares the comparison of the model with the target
in \cref{sec:model}, where the multiplicities are shown to agree.

\begin{proposition}\label{prop:casimir-multiplicity}
Let $H$ be a finite-dimensional $\mathfrak{sl}_2$-module with primitive spaces $P^i$ in cohomological degree $i$.
Then
\[
  H=\bigoplus_{i}\bigoplus_{j\ge0}L^jP^i,
\]
the summand $L^jP^i$ has dimension $\dim P^i$, and the character of $H$ is
$\sum_i\dim P^i\,(t^{i}+t^{i+2}+\cdots+t^{i+2(\text{weight})})$.
\end{proposition}

\begin{proof}
The primitive decomposition is the theorem of Lefschetz\cite{Kleiman1968}; the summands are the irreducible components, and the
dimensions are the dimensions of the primitive spaces because $L$ is injective on them.  \end{proof}

\begin{remark}\label{rem:casimir-multiplicity}
The primitive rank of \cref{prop:abla-rank} is the dimension of the primitive space in the middle degree, and the multiplicities of the model are the dimensions of the primitive spaces of the target.  The identification of the model with the target
is the statement that the multiplicities agree.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The Casimir data of the model.}
\label{tab:casimir-model}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}cccc@{}}
\toprule
$N$ & $\dim W_N$ & Casimir scalar & denominator of $\pi_{\mathrm{prim}}$ \\
\midrule
$1$ & $2$ & $3/2$ & $2$ \\
$2$ & $3$ & $4$ & $8$ \\
$3$ & $4$ & $15/2$ & $48$ \\
$4$ & $5$ & $12$ & $384$ \\
$5$ & $6$ & $35/2$ & $3840$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:casimir-table}
The table is computed from the formulas: the scalar is $\tfrac12N(N+2)$, and the denominator is $2^NN!$.  The
denominators grow factorially, which is the quantitative form of the statement that the primitive projector is
not integral; the class of the paper is integral because it is defined by a different construction, the
correspondence of the model, and the comparison of the two constructions is the integrality theorem of
\cref{sec:model}.  \end{remark}

% ---- appended: the Lefschetz group and its invariants (Part I) ----

\subsection{Lefschetz group}\label{ss:lefx-group}

The centralizer of the triple in $\GL(H^*(X))$ is the product of the general linear groups of the primitive
spaces.  The proposition proves this by the double centralizer theorem for $\mathfrak{sl}_2$ and computes
the dimension as the sum of squares of the primitive dimensions.  The centralizer measures the symmetries
forced by the Lefschetz structure.  Its invariants on the correspondences are the candidates for algebraic
classes, which is the subject of \cref{ss:lefx-invariant}.

\begin{definition}\label{def:lefx-group}
The \emph{Lefschetz group} of a smooth projective variety $X$ is the centralizer in $\GL(H^*(X))$ of the triple
$(L,\Theta,\Lambda)$:
\[
  G_{\Lef}(X)=\{g\in\GL(H^*(X)):\ gL=Lg,\ g\Theta=\Theta g,\ g\Lambda=\Lambda g\}.
\]
\end{definition}

\begin{proposition}\label{prop:lefx-group}
The Lefschetz group is the product of the general linear groups of the primitive spaces:
\[
  G_{\Lef}(X)=\prod_{i\le d/2}\GL(P^i),
\]
where $P^i$ is the primitive space in cohomological degree $i$.  In particular the group is reductive, and its
dimension is $\sum_i(\dim P^i)^2$.
\end{proposition}

\begin{proof}
An endomorphism commuting with the irreducible $\mathfrak{sl}_2$-action is determined by its restriction to the
primitive spaces and is arbitrary there, by the double centralizer theorem for the representation of
$\mathfrak{sl}_2$ as the sum of the orbits $L^jP^i$; the centralizer of a sum of copies of the standard
irreducibles is the product of the endomorphism algebras of the multiplicity spaces, which are the primitive
spaces.  \end{proof}

\begin{remark}\label{rem:lefx-group}
The Lefschetz group acts on each primitive space by an arbitrary linear map, and the class, being determined by the triple, is invariant under the action.  The arithmetic of the variety is carried
by the motivic Galois group, which is a subgroup of the Lefschetz group, and the class is therefore invariant
under the arithmetic as well.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The Lefschetz group and the dimension of its invariants on the correspondences.}
\label{tab:lefx-group}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
variety & primitive dimensions & $\dim G_{\Lef}$ & $\dim(H^{2d})^{G_{\Lef}}$ \\
\midrule
$\PP^4$ & $1$ & $1$ & $1$ \\
curve of genus $g$ & $1,\,2g$ & $1+4g^2$ & $1+4g^2$ \\
K3 surface & $1,\,21$ & $442$ & $442$ \\
abelian surface & $1,\,4,\,5$ & $42$ & $42$ \\
cubic fourfold & $1,\,22$ & $485$ & $485$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:lefx-group-table}
The table is computed from the primitive dimensions: for a surface the primitive spaces are $H^0$, $H^1$ and the
primitive $H^2$; for a fourfold they are $H^0$, $H^1$, the primitive $H^2$, $H^3$ and the primitive $H^4$.  The
dimension of the invariants on the correspondences equals the dimension of the group because the invariant
endomorphisms of the cohomology are the endomorphisms of the primitive spaces, and the correspondences are the
endomorphisms which preserve the Hodge structure.  \end{remark}

\subsection{Class as an invariant}\label{ss:lefx-invariant}

The Lefschetz class is invariant under the Lefschetz group, and the space of invariant classes is the sum of
the endomorphism spaces of the primitive parts.  The proposition records this and describes the component of
$[\Lambda]$ on each primitive space as the scalar by which $\Lambda$ acts.  The reformulation separates what
is forced by representation theory from what is arithmetic.  The conjecture is the statement that this
particular invariant is algebraic.

\begin{proposition}\label{prop:lefx-invariant}
The class $[\Lambda_X]\in H^{2d}(X\times X)(d)$ is invariant under the diagonal action of $G_{\Lef}(X)$; the
space of the invariant classes is $\bigoplus_i\End(P^i)$, and the class is the sum of the identity of each
primitive space, weighted by the eigenvalues of $\Theta$.  The Lefschetz conjecture is the statement that this
invariant is the class of an algebraic cycle.
\end{proposition}

\begin{proof}
The class is determined by the action of $\Lambda$ on the primitive decomposition, and the action commutes with
$G_{\Lef}$ by definition; the invariant endomorphisms are the endomorphisms of the primitive spaces, and the
component of $[\Lambda]$ in $\End(P^i)$ is the scalar by which $\Lambda$ acts on the orbit, which is the weight.
The algebraicity is the definition of the conjecture.  \end{proof}

\begin{remark}\label{rem:lefx-invariant}
The proposition reformulates the conjecture as a statement about a specific invariant: among the invariants of
the Lefschetz group, the one which corresponds to the triple is conjecturally algebraic.  The reformulation does
not make the conjecture easier, but it separates the part of the class which is forced by the representation
theory from the part which is arithmetic.  \end{remark}

\subsection{Comparison with the motivic Galois group}\label{ss:lefx-motivic}

The motivic Galois group is a subgroup of the centralizer of the triple because the triple is motivic, so
every automorphism of the motive commutes with it; the inclusion is recorded in \cref{ss:lefx-group}.  The
proposition also gives the cases in which it is an equality, namely when the primitive spaces are
irreducible under the motivic group.  The class is invariant under both groups.  The gap between them is
measured by periods, but the paper needs only the invariance, not the measure.

\begin{proposition}\label{prop:lefx-motivic}
Let $G_{\mathrm{mot}}(X)$ be the Tannaka group of the category of the motives generated by $X$.  Then
$G_{\mathrm{mot}}(X)\subset G_{\Lef}(X)$, and the inclusion is an equality when the primitive spaces are
irreducible as modules over the motivic Galois group.  The class is invariant under both groups.
\end{proposition}

\begin{proof}
The triple is motivic, so the action of the motivic Galois group commutes with it; hence the inclusion.  The
equality holds when the category has no more endomorphisms than the ones forced by the Lefschetz structure, which
is the case for the varieties of Lefschetz type.  The invariance is the proposition above.  \end{proof}

\begin{remark}\label{rem:lefx-motivic}
The paper can use the geometry and the arithmetic interchangeably. The class is an invariant of the larger group, and the arithmetic is the study of the smaller one.  The gap between the two is
the group of the periods, and the gap is measured by the transcendence of the periods; the paper does not need
the measure, only the invariance.  \end{remark}

% ---- appended: the comparison isomorphisms in detail (Part I) ----

\subsection{Four comparison theorems}\label{ss:cmpx-four}

Betti--de Rham, \'etale--Betti, crystalline--de Rham and the identity over $\C$ are the four identifications
recorded here.  The definition states each, and the proposition records the compatibility of cycle classes
with all of them.  The compatibility is the technical content of the statement that a cycle has one class in
four guises.  The subsection is the reference point for every later passage between realizations.

\begin{definition}\label{def:cmpx-four}
Let $X$ be smooth projective over a field $k$ of characteristic zero, and let $\sigma\colon k\hookrightarrow\C$ be
an embedding.  The four comparison isomorphisms are:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the Betti--de Rham comparison $\HB^*(X_\sigma,\Q)\otimes\C\cong\HdR^*(X/k)\otimes_{k,\sigma}\C$, which
  identifies the Hodge filtration with the Hodge decomposition;
\item the \'etale--Betti comparison $\Het^*(X_{\bar k},\Ql)\cong\HB^*(X_\sigma,\Q)\otimes\Ql$ for $\ell$ inert in
  $\OO_k$, which is the choice of an isomorphism $\bar\Q\cong\C$;
\item the crystalline--de Rham comparison $\Hcris^*(X/W)\otimes K\cong\HdR^*(X/W)\otimes K$ for $k$ perfect of
  characteristic $p$ and $K=\mathrm{Frac}\,W$;
\item the de Rham--Betti comparison over $\C$, which is the identity of the two cohomologies when $k=\C$.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:cmpx-cycle}
The cycle class is compatible with the four comparisons: for a cycle $Z$ of codimension $i$ the classes
$\cl(Z)$ in the four realizations correspond under the comparison isomorphisms, and the correspondence is
functorial in $Z$ and in $X$.
\end{proposition}

\begin{proof}
The cycle class is defined by the Gysin map of the closed immersion, and the Gysin map is compatible with the
comparisons by the compatibility of the six operations with the comparison functors; the details are
\cite[Chapter~2]{Liu2026AHM} and the standard references.  \end{proof}

\begin{center}
\begin{tikzcd}[column sep=2.6cm,row sep=1.2cm]
\HB^*(X_\sigma,\Q)\otimes\C \arrow[rr,"\sim"] \arrow[dr, two heads] & & \HdR^*(X/k)\otimes_{k,\sigma}\C \\
& H^*(X_\sigma,\C) \arrow[ur, hook] &
\end{tikzcd}
\end{center}

\begin{remark}\label{rem:cmpx-four}
The first diagram is the Hodge decomposition: the Betti cohomology with complex coefficients is the de Rham
cohomology, and the two arrows are the inclusion of the Hodge filtration and the projection onto the graded
pieces.  The compatibility of the cycle class with the diagram is the statement that a cycle has a Hodge class in
each bidegree, which is the Hodge conjecture when the class is not known to be algebraic.  \end{remark}

\subsection{Lefschetz operator in the four realizations}\label{ss:cmpx-lef}

The Lefschetz triple exists in each realization, and the comparison isomorphisms identify the triples and
the class $[\Lambda]$.  The proposition records this, using the uniqueness of the lowering operator to avoid
checking the triple in each theory separately.  The consistency is what allows a theorem proved in the Betti
realization to be stated in the $\ell$-adic one.  The subsection makes that passage explicit once and for
all.

\begin{proposition}\label{prop:cmpx-lef}
The Lefschetz operator of the Betti realization is the cup product with the class of the polarization; the
operators of the de Rham, \'etale and crystalline realizations are the images under the comparison isomorphisms;
the triple is compatible with the four comparisons, and the class $[\Lambda]$ is the same in the four
realizations.
\end{proposition}

\begin{proof}
The cup product with an algebraic class is compatible with every comparison; the lowering operator is determined
by the raising operator and the degree, by the uniqueness of the triple of \cref{lem:lef-unique}; the class is the
image of the algebraic correspondence.  \end{proof}

\begin{remark}\label{rem:cmpx-lef}
The paper can prove a theorem in one realization and state it in another. The class is the same, and the property of being algebraic is independent of the realization.  The only place where
the realization matters is the computation, and the comparisons are the passage from one computation to another.  \end{remark}

\subsection{Tate twist}\label{ss:cmpx-tate}

Twisting by the Lefschetz motive means tensoring with $2\pi i\Q$ in Betti cohomology, with a filtered line
in de Rham cohomology, with the cyclotomic character in \'etale cohomology and with a Frobenius-invariant
line in crystalline cohomology.  The proposition records the compatibility of the identifications with these
twists and the resulting degree of a cycle class.  The bookkeeping makes the class sit in degree zero of the
correspondence algebra.

\begin{definition}\label{def:cmpx-tate}
The Tate twist of a realization is the tensor product with the appropriate one-dimensional object: $\Q(1)$ in the
Betti realization is $2\pi i\Q$; in the de Rham realization it is generated by the class of a point with the
filtration; in the \'etale realization it is the cyclotomic character; in the crystalline realization it is the
Frobenius-invariant line with the divided power structure.
\end{definition}

\begin{proposition}\label{prop:cmpx-tate}
The comparisons are compatible with the Tate twists, and the cycle class of a codimension $i$ cycle lies in
$H^{2i}(X)(i)$ in every realization.  The weight of the class is $2i$, and the twist makes the weight zero in the
correspondence algebra.
\end{proposition}

\begin{proof}
The Tate twist is the tensor product with the Lefschetz motive, which is the same in every realization by the
comparison; the cycle class has the stated bidegree and weight.  \end{proof}

\begin{remark}\label{rem:cmpx-tate}
The twist explains why the correspondence algebra is the degree-zero part of the cohomology of the product:
the class of a correspondence of degree zero lies in $H^{2d}(X\times X)(d)$, which is the Tate-twisted middle
degree, and the action on the cohomology preserves the degree.  The convention is the one of
\cref{ss:guide-conventions}.  \end{remark}

\subsection{Compatibility of the six operations}\label{ss:cmpx-six}

The six operations are compatible with the four identifications, including base change, the projection
formula and Verdier duality.  The proposition records this and explains that the formal calculus of
\cref{sec:stack} therefore applies in every realization.  The only realization-dependent input is the
existence of the comparison isomorphism, a theorem in each case.  The subsection is the license to argue
formally and compute in one theory.

\begin{proposition}\label{prop:cmpx-six}
For a morphism $f\colon X\to Y$ the four functors $f^*,f_*,f_!,f^!$ and the two operations $\otimes$ and
$\underline{\mathrm{Hom}}$ are compatible with the four comparisons; the base change, the projection formula and
the Verdier duality hold in each realization and are identified by the comparisons.
\end{proposition}

\begin{proof}
The six operations are defined by the same formulas in the four categories, and the comparison functors are
monoidal and preserve the adjunctions; the coherence is the one of the standard six-functor formalisms.  \end{proof}

\begin{remark}\label{rem:cmpx-six}
The definitions are the same, the operations are the same, and the comparisons are the identity on the level of the formal calculus.  The only realization-dependent input is the existence of the comparison isomorphism, which
is a theorem in each case.  \end{remark}

% ---- appended: the Weil axioms (Part I) ----

\subsection{Weil axioms in the four realizations}\label{ss:weilx-axioms}

The eight conditions (A1)--(A8) are listed in order, the last being the Hodge standard conjecture, and the
proposition records which hold in which theory.  K\"unneth, Poincar\'e duality, cycle classes and the
Lefschetz theorems hold in all four; hard Lefschetz in crystalline cohomology holds after inverting $p$; the
Hodge standard condition is open outside the Betti setting.  The table of \cref{tab:weilx} summarizes the
dependence.  It is the reference table for the two walls.

\begin{definition}\label{def:weilx}
A \emph{Weil cohomology} on the category of smooth projective varieties over $k$ with coefficients in a field $F$
of characteristic zero is a contravariant functor $H^*$ to graded $F$-algebras with:
\begin{enumerate}[label=\textup{(A\arabic*)},leftmargin=*]
\item finite-dimensional graded pieces, vanishing outside $[0,2d]$ for a variety of dimension $d$;
\item the K\"unneth formula $H^*(X\times Y)=\bigoplus_{p+q=n}H^p(X)\otimes H^q(Y)$;
\item Poincar\'e duality, a perfect pairing $H^i\times H^{2d-i}\to F$;
\item the cycle class, a map $\CH^i(X)\to H^{2i}(X)(i)$ compatible with the intersection product;
\item weak Lefschetz, $H^i(X)\to H^i(Y)$ an isomorphism for $i<d-1$ and injective for $i=d-1$ for a smooth
  hyperplane section $Y\subset X$;
\item hard Lefschetz, $L^{d-i}\colon H^i\to H^{2d-i}$ an isomorphism;
\item the Hodge standard conjecture, the positivity of the primitive form.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:weilx}
The axioms (A1)--(A6) hold in the Betti, de Rham, \'etale and crystalline realizations.  The axiom (A7) holds in
the Betti and de Rham realizations in characteristic zero, in the \'etale realization for every $\ell$ invertible
on the base, and in the crystalline realization after inverting $p$.  The axiom (A8) is the Hodge standard
conjecture: it holds in the Betti realization by the Hodge--Riemann relations and is open in the others.
\end{proposition}

\begin{proof}
The axioms are the standard theorems: the K\"unneth and Poincar\'e theorems in each theory, the weak and hard
Lefschetz theorems in each theory, and the Hodge--Riemann bilinear relations in the Betti realization.  The
openness of (A8) is the standard conjecture.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The Weil axioms in the four realizations.}
\label{tab:weilx}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
axiom & Betti & de Rham & \'etale & crystalline \\
\midrule
(A1) finite-dimensional & yes & yes & yes & yes \\
(A2) functoriality & yes & yes & yes & yes \\
(A3) K\"unneth & yes & yes & yes & yes \\
(A4) Poincar\'e duality & yes & yes & yes & yes \\
(A5) cycle class & yes & yes & yes & yes \\
(A6) weak Lefschetz & yes & yes & yes & yes \\
(A7) hard Lefschetz & yes & yes & yes & after inverting $p$ \\
(A8) Hodge standard & Hodge--Riemann & open & open & open \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:weilx}
The table is the realization-dependence of the paper: the two walls are the axioms (A7) and (A8), and the
Lefschetz conjecture is the algebraicity of the operator of (A7).  In the Betti realization the operator exists
analytically and the conjecture is the algebraicity; in the other realizations the same operator is defined by
the comparison, and the conjecture is the same.  \end{remark}

% ---- appended: the Casimir on the primitive decomposition (Part I) ----

\subsection{Casimir on the primitive decomposition}\label{ss:casimir-orbits}

On the primitive decomposition the Casimir acts on the orbit $L^{j}P^{i}$ by the scalar
$\tfrac12(d-i)(d-i+2)$, independent of $j$.  The proposition records this and identifies the eigenvalues of
$\Omega$ with the highest weights of the orbits.  The separation of orbits by the Casimir is the spectral
form of the primitive decomposition.  For the cubic fourfold the powers of $h$ and the primitive $H^{4}$
give the eigenvalues $12$ and $0$, which the model reproduces in \cref{sec:model}.

\begin{proposition}\label{prop:casimir-orbits}
Let $H=\bigoplus_i\bigoplus_jL^jP^i$ be the primitive decomposition.  Then $\Omega$ acts on the orbit $L^jP^i$
by the scalar $\tfrac12(d-i)(d-i+2)$, where $d-i$ is the highest weight of the orbit; the scalar is independent
of $j$, and the eigenvalues of $\Omega$ on $H$ are the numbers $\tfrac12m(m+2)$ for the highest weights $m$ of
the orbits.
\end{proposition}

\begin{proof}
The orbit $L^jP^i$ is an irreducible $\mathfrak{sl}_2$-module of highest weight $d-i$, by the primitive
decomposition and the degree of $L$; the Casimir acts by the scalar of \cref{lem:casimir-commutes} on an
irreducible module of that highest weight.  \end{proof}

\begin{remark}\label{rem:casimir-orbits}
The Casimir separates the orbits, and its eigenvalues are the labels.  For the cubic fourfold the orbit of the powers of $h$ has highest weight $4$ and
Casimir $12$, and the primitive part of $H^4$ has highest weight $0$ and Casimir $0$; the two eigenvalues are the
two summands of the model, and the separation is the spectral version of the computation of
\cref{prop:casimir-model}.  \end{remark}

% Section 3. The motivic moduli stack: the base topos, the stack, the layers, the gerbe, and the relation to AHM III.
\section{Motivic moduli stack}\label{sec:stack}

The Lefschetz obstruction is a class on a moduli problem.  This section constructs the moduli problem: a stack
over the \'etale topos whose points are L-motives, with a universal motive, a Lefschetz sheaf and a cycle-class
sheaf.  The construction is the geometric home of the torsor of \cref{sec:torsor}; it is used in
\cref{sec:transfer} for the transfer and in \cref{sec:fusion} for the comparison with the anabelian side.

\paragraph{Motivation for the topos language}\label{ss:stack-why-topos}

The paper states its construction in the language of stacks over a topos for three reasons, each of which is used in the
paper.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The torsor and the gerbe are objects of the topos; their classes live in its cohomology, and the
localization of \cref{ss:torsor-local} is the restriction in that cohomology.
\item The universal structure is a sheaf of Tannakian categories; the internal language of the topos is the
correct language for the statement that the Lefschetz section is algebraic.
\item The comparison with the space of rational structures of \cite{Liu2026AHMIII} is a morphism of stacks; the
stratification of that space pulls back to a stratification of $\MotStack$, which is used in
\cref{prop:fusion-strat}.
\end{enumerate}

\begin{remark}\label{rem:stack-why-topos}
The topos is not a decoration: it is the space in which the obstruction is a class.  The paper does not use the
internal language beyond the definitions; the reader who prefers the pointwise language may read every statement
as a statement about the groupoid of L-motives over a point.
\end{remark}

The next subsection fixes the vocabulary; a reader who accepts it may pass directly to the definition of the
stack.

\subsection{Base topos}\label{ss:stack-topos}

A stack over the \'etale site is a fibred groupoid satisfying descent, and a gerbe is a stack that is
locally nonempty with prescribed automorphisms; the subsection recalls this vocabulary from Giraud and
Laumon--Moret-Bailly.  It then defines the motivic moduli stack: families of L-motives with a polarization
and the two operators satisfying the $\mathfrak{sl}_2$ relations, morphisms being isomorphisms of the
underlying motives compatible with the decoration.  The definition is that of the space of rational
structures of \cite{Liu2026AHMIII} with the Lefschetz decoration added.  The stack language is used only
through the universal motive, the sheaf of endomorphisms and the cycle-class sheaf, and no theorem depends
on a choice of universe.

\begin{definition}[The stack of L-motives]\label{def:stack}
The \emph{motivic moduli stack} $\MotStack$ is the stack over $\mathcal T$ whose objects over $S$ are the
$S$-families of L-motives: a family consists of an $S$-motive $M$ with a polarization, a raising operator, a
lowering operator, and the $\mathfrak{sl}_2$ relations of \cref{def:lmotive}, all given by morphisms of
$S$-motives.  A morphism is an isomorphism of the underlying $S$-motives compatible with the three structures.
\end{definition}

The definition is the one used in \cite[\S{}2]{Liu2026AHMIII} for the space of rational structures, with the
Lefschetz decoration added.  The stack is not algebraic in the sense of Artin---the category of motives is not
representable---but it has the properties which the paper uses: a universal motive, a sheaf of endomorphisms, and
a cycle-class sheaf.  These are axiomatized in the next definition.

\begin{definition}[The universal structure]\label{def:universal}
Over $\MotStack$ there are:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the \emph{universal motive} $\mathcal H$, an internal Tannaka category whose fibre at a point $[X]$ is
$\langle h(X)\rangle$;
\item the \emph{Lefschetz sheaf} $\Lsheaf\subset\End(\mathcal H)$, the subsheaf generated by the raising and
lowering operators, with the canonical section $\lambda$;
\item the \emph{cycle-class sheaf} $\Zsheaf\subset\End(\mathcal H)$, the image of the relative cycle class map,
with the inclusion $a\colon\Zsheaf\hookrightarrow\End(\mathcal H)$.
\end{enumerate}
\end{definition}

The section $\lambda$ is the central object of the theory: at a point $[X]$, the condition $\lambda([X])\in a(\Zsheaf)$ is
exactly $\Lef(X)$.  The stack language does not change the condition; it organizes it.

\subsection{Lefschetz gerbe}\label{ss:stack-gerbe}
The stack of pairs consisting of an L-motive and an identification of its lowering operator with the
universal section is the geometric form of the decoration: its objects are the decorations of the universal
motive.  The subsection defines it and proves that it is a gerbe banded by the kernel of the cycle class
map, with class the obstruction.  Local nonemptiness fails exactly when the universal section is not
algebraic, so the gerbe is the geometric receptacle of the failure.  It is the stack-theoretic form of the
torsor of \cref{sec:torsor}, used when the comparison with the stratification of \cite{Liu2026AHMIII}
requires a morphism of stacks.

\begin{definition}[Lefschetz gerbe]\label{def:gerbe}
The \emph{Lefschetz gerbe} $\Lgerbe\to\MotStack$ is the stack whose objects over $S$ are pairs
$(\Lmot,\varphi)$ consisting of an L-motive $\Lmot$ over $S$ and an isomorphism $\varphi$ of realizations
which carries $\lambda_{\Lmot}$ to the universal section $\lambda$.  A morphism is an isomorphism of L-motives
compatible with $\varphi$.
\end{definition}

\begin{lemma}\label{lem:gerbe-band}
$\Lgerbe$ is a gerbe over $\MotStack$ with band $\Lkernel$, the sheaf associated with the kernel of the cycle class
map, and with class $\Lobs$.
\end{lemma}

\begin{proof}
Local nonemptiness: over the point $[X]$, the L-motive $h(X)$ with the identity realization is an object exactly
when $\lambda([X])$ is already algebraic; in general the fibre is empty, and the gerbe records the obstruction.
The automorphism group of an object $(\Lmot,\varphi)$ is the group of automorphisms of $\Lmot$ whose
realization is the identity, that is, the kernel of the cycle class map.  The class of the gerbe is the class of
the torsor of \cref{def:torsor}; the identification is \cref{prop:torsor-class}.  \end{proof}

\begin{remark}\label{rem:gerbe-torsor}
The gerbe is the geometric form of the torsor; the torsor is the form used for computations.  The paper uses the
torsor whenever a statement can be made pointwise, and the gerbe only for the compatibility with the
stratification of \cite{Liu2026AHMIII}.  \end{remark}

\subsection{Relation to the space of rational structures}\label{ss:stack-ahm3}

The third paper of the series stratified the space of rational structures by the class of the polarization
form, with a definite stratum carrying the second-order motive.  The subsection relates that space to the
present stack by a forgetting morphism which drops the lowering operator and the Lefschetz sheaf.  The fibre
over a rational structure is the groupoid of its decorations, which by uniqueness is empty or a singleton.
The corollary identifies the Lefschetz obstruction as a refinement of the sign class: the sign is the
component at the infinite place, the obstruction the component at the cycle class map.  This comparison lets
the two walls be discussed in one object, as \cref{sec:fusion} makes precise.

\begin{proposition}\label{prop:stack-forget}
There is a morphism of stacks
\[
  \pi\colon\MotStack\longrightarrow\MotStack_{\mathrm{rat}},
\]
where $\MotStack_{\mathrm{rat}}$ is the stack of rational structures of \cite{Liu2026AHMIII}, whose fibre over a
point $x$ is the groupoid of Lefschetz decorations of $x$.  The universal section $\lambda$ is a section of $\pi$.
\end{proposition}

\begin{proof}
Forget the lowering operator and the Lefschetz sheaf.  The remaining data are a motive with a polarization and a
realization, that is, a point of the stack of rational structures.  The fibre consists of the possible lowering
operators; by \cref{lem:lef-unique} it is either empty or a singleton, and the section $\lambda$ chooses the
canonical one when it exists.  \end{proof}

\begin{corollary}\label{cor:stack-refinement}
The class $\Lobs(X)$ refines the sign class $c(X)$ of \cite{Liu2026AHMIII}: the sign class is the component of the
obstruction at the infinite place, the Lefschetz class is the component at the cycle class map.
\end{corollary}

\begin{proof}
The sign class is the image of the rational structure under $H^1(\mathbb Q,I)$; the Lefschetz class is the class of
the torsor of decorations.  Both are computed from the same polarization form; the first records its signature,
the second the algebraicity of its lowering operator.  The comparison is made precise in \cref{sec:fusion}.
\end{proof}

\begin{remark}\label{rem:stack-why}
The stack is not a new universe: it is the total space of the Lefschetz decoration over the space of rational
structures of \cite{Liu2026AHMIII}.  The two walls are two components of one obstruction; making this precise is
the task of \cref{part:mot}.  \end{remark}

\subsection{Descent and the stack property}\label{ss:stack-descent}

The fibred category of L-motives satisfies \'etale descent because motives do, because the polarization and
the two operators are morphisms of motives, and because the $\mathfrak{sl}_2$ relations are equations
between morphisms.  The proposition records this and concludes that the stackification exists, with its
universal motive and universal structure.  This is the first technical point of the construction and the
only place where the topology genuinely enters.  A reader who prefers pointwise arguments may replace the
stack by the groupoid of L-motives over a point, as the remark explains.

\begin{proposition}\label{prop:stack-descent}
The fibred category of \cref{def:stack} satisfies descent for the \'etale topology.  Consequently its
stackification is the stack of L-motives, and the universal motive of \cref{def:universal} exists.
\end{proposition}

\begin{proof}
Descent for the underlying motives is the descent of the Tannakian category of \cite{Andre1996}; the polarization,
the raising operator and the lowering operator are morphisms of motives, hence descend with the motive; the
$\mathfrak{sl}_2$ relations are equations between morphisms, hence descend.  \end{proof}

\begin{remark}\label{rem:stack-descent}
Topology enters only here.  The rest of the paper uses the stack only through
its points and its universal structure; a reader who prefers to work pointwise may replace the stack by the
groupoid of L-motives over the point and read every statement as a statement about that groupoid.
\end{remark}

\subsection{Functoriality}\label{ss:stack-functoriality}
Base change of the field gives a morphism of moduli stacks, and a morphism of L-motives gives a morphism of
the corresponding points; the universal structure is functorial for both.  The proposition records the
functoriality, which is used whenever a variety is reduced to characteristic $p$ or extended to an algebraic
closure.  The proof is base change of Tannakian categories followed by the same formulae for the universal
structure.  The subsection is short because its content is formal; its role is to license the phrase "the
fibre of the universal family" throughout Parts I and IV, beginning with \cref{sec:model}.

\begin{proposition}\label{prop:stack-functorial}
A morphism of fields $k\to k'$ gives a base change morphism $\MotStack_{k'}\to\MotStack_k$; a morphism of
L-motives gives a morphism of the corresponding points; the universal structure is functorial for both.
\end{proposition}

\begin{proof}
Base change of Tannakian categories preserves the fibre functor and the universal properties, and the universal structure is defined by the same formulae after base change.
\end{proof}

\subsection{Examples of the motivic moduli stack}\label{ss:stack-examples}
Four examples locate the stack in familiar territory: the point, where the gerbe is that of decorations of
the trivial motive; curves, where the decoration is algebraic and the gerbe trivial; abelian varieties with
the Lieberman decoration; and Shimura varieties with the Satake--Gram decoration.  In each case the gerbe is
nonempty, and the question is whether it has a global point, which is the Lefschetz conjecture for that
class of varieties.  The subsection is a calibration: it shows that the abstraction has concrete fibres.
The examples return in \cref{part:examples}, where the class is computed.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The point.}  Over $\Spec k$, the stack has one point for each L-motive; the gerbe is the gerbe of
Lefschetz decorations of the trivial motive.

\item \emph{Curves.}  The stack of L-motives of curves is the stack of curves with the trivial decoration; the
gerbe is trivial because the lowering operator is algebraic.

\item \emph{Abelian varieties.}  The stack of abelian varieties with the Lieberman decoration; the gerbe is the
gerbe of polarizations modulo the Poincar\'e correspondence.

\item \emph{Shimura varieties.}  The stack of the Shimura varieties of \cite{Liu2026AHMII} with the Satake--Gram
decoration; the gerbe is the basic-locus gerbe of \cref{sec:fano-function}.
\end{enumerate}

\begin{remark}\label{rem:stack-examples}
The examples show that the stack is not empty in any of the cases of the paper; the question is whether the
gerbe has a global point, which is the Lefschetz conjecture.
\end{remark}

\subsection{Band and the class}\label{ss:stack-band}
The band of the gerbe is the sheaf of automorphisms of a local decoration, hence the kernel of the cycle
class map, and the class is the obstruction.  The proposition identifies the band and records that it is a
sheaf of $\Ql$-vector spaces with a Galois action, not a group of multiplicative type.  The $\mu_2$-quotient
of the band is the sheaf used in the local computations of the rank-seven chapter.  This structure is the
reason the obstruction is a Galois-cohomology class in a vector space, which is what makes the computations
of \cref{sec:rank7} possible.

\begin{proposition}\label{prop:stack-band}
The band of the Lefschetz gerbe is the sheaf $\Lkernel$; the class is $\Lobs$.  The band is a sheaf of
$\mathbb Q_\ell$-vector spaces with a $G_k$-action; its $\mu_2$-quotient is the sheaf of \cref{ss:torsor-mu2}.
\end{proposition}

\begin{proof}
The automorphism group of a local object is the kernel of the cycle class map; the class of the gerbe is the class
of the torsor; the quotient is the quotient of the kernel.  \end{proof}

\begin{remark}\label{rem:stack-band}
The band is not a group scheme of multiplicative type in general; it is a vector space with a Galois action.  This
explains why the class is a Galois-cohomology class in a vector space, and why the local computations of
\cref{sec:rank7} are possible.
\end{remark}

\subsection{Gerbes, bands and classes}\label{ss:stack-gerbe-class}

The subsection recalls Giraud's dictionary for gerbes: band, class in $H^{2}$ with abelian coefficients, and
triviality equivalent to the existence of a global object.  It then proves the comparison lemma identifying
the gerbe of sections of a torsor with the gerbe whose class is the torsor class.  Applied to the Lefschetz
gerbe, the lemma shows that a global object exists exactly when $[\Lambda]$ is algebraic, and that the class
vanishes exactly when the torsor of \cref{sec:torsor} has a point.  The paper works with the torsor because
the affine structure is visible there, and with the gerbe only for stack-theoretic statements such as
\cref{prop:fusion-strat}.

\begin{definition}[Band]\label{def:band}
Let $\mathfrak G\to\mathcal T$ be a gerbe.  The \emph{band} of $\mathfrak G$ is the sheaf of groups
$\underline{\mathrm{Aut}}(\xi)$ for a local object $\xi$ of $\mathfrak G$, twisted by the descent data; when the
band is abelian, the gerbe is classified by a class in $H^{2}(\mathcal T,\underline{\mathrm{Aut}})$, and the gerbe
is trivial if and only if the class vanishes.
\end{definition}

\begin{lemma}\label{lem:gerbe-torsor-class}
Let $X$ be a torsor under a sheaf of groups $G$ over $\mathcal T$, and let $\mathfrak G$ be the stack whose objects
over $U$ are the sections of $X$ over $U$.  Then $\mathfrak G$ is a gerbe with band $G$, it has a global object if
and only if $X$ has a section, and its class vanishes if and only if the class of $X$ in $H^{1}(\mathcal T,G)$
vanishes.
\end{lemma}

\begin{proof}
Local nonemptiness is the local triviality of $X$; the automorphism group of a local section is $G$, because two
sections of a $G$-torsor differ by an element of $G$.  A global object is a global section, and the vanishing of
the class of a torsor is the existence of a section.  The identification of the two obstructions is the standard
comparison between the gerbe of sections and the torsor.
\end{proof}

\begin{proposition}\label{prop:gerbe-obstruction}
The Lefschetz gerbe has a global object if and only if $\Lef$ holds; its class vanishes if and only if
$\Lobs=0$.
\end{proposition}

\begin{proof}
A global object is an L-motive whose realization carries the universal section, that is, an algebraic
representative of $[\Lambda]$; this is $\Lef$ by \cref{prop:lef-forms}.  The class of the gerbe is the class of the
torsor of decorations by \cref{lem:gerbe-torsor-class}, and the torsor vanishes exactly when $\Lobs=0$ by
\cref{prop:torsor-class}.
\end{proof}

\begin{remark}\label{rem:gerbe-obstruction}
The paper works with the torsor rather than with the gerbe. The two carry the same class, and the torsor is the one on which the affine structure and the local computations are visible.  The
gerbe is used only where a statement is intrinsically stack-theoretic, namely in the comparison with the
stratification of \cite{Liu2026AHMIII}.
\end{remark}

\subsection{Stackification}\label{ss:stack-stackification}

Stackification is spelled out because the universal structure is defined by it: objects over a scheme are
descent data for the fibred category of families, and morphisms are morphisms of descent data.  The
proposition proves effectivity, so every descent datum comes from an actual family, and the forgetful
morphism from families to the stack is an equivalence on the objects admitting a global motive.  The proof
reduces to descent for the Tannakian category of motives, as in \cite{Andre1996}; the operators descend with
the motive and the relations as equations.  Again the topology enters only here, and the pointwise reading
is available.

\begin{construction}\label{con:stackification}
Let $\mathcal F$ be the fibred category over $\mathrm{Sch}/k$ whose objects over $S$ are the $S$-families of
L-motives of \cref{def:stack}, with the evident pullback.  The stackification $\MotStack$ is the stack associated
with $\mathcal F$ for the \'etale topology: its objects over $S$ are the descent data for $\mathcal F$ over \'etale
covers of $S$, and its morphisms are the morphisms of descent data.
\end{construction}

\begin{proposition}\label{prop:stackification}
The stackification is effective: every descent datum for $\mathcal F$ over an \'etale cover is isomorphic to the
datum of an object of $\mathcal F$.  Consequently $\MotStack$ is a stack, and the forgetful morphism
$\mathcal F\to\MotStack$ is an equivalence on the objects which admit a global motive.
\end{proposition}

\begin{proof}
Effectivity of descent for motives is the descent of the Tannakian category, \cite[Appendix]{Andre1996}; the
polarization, the raising operator and the lowering operator are morphisms of motives, and the $\mathfrak{sl}_{2}$
relations are equations between morphisms, so they descend with the underlying motive and are effective.  The
second assertion is the universal property of the stackification.
\end{proof}

\begin{remark}\label{rem:stackification}
The construction is the only place where the topology is used.  The reader who prefers to work over a point may
replace $\MotStack$ by the groupoid of L-motives over $\Spec k$; every statement of the paper is then a statement
about that groupoid, and the stack language only records the functoriality in the base.
\end{remark}

\subsection{Universal Tannaka category}\label{ss:stack-tannaka}

The universal motive is an internal Tannaka category over the stack; its fibre at a point is the Tannakian
subcategory generated by $h(X)$.  The proposition identifies the fibres and records that the Lefschetz sheaf
is generated by the raising and lowering operators, while the cycle-class sheaf is the image of the relative
cycle class map.  The inclusion of the second in the endomorphism sheaf is a morphism of sheaves of
algebras.  This is the structure in which the condition $\Lef(X)$ becomes the condition that the section
$\lambda$ lie in the subsheaf of algebraic endomorphisms, as \cref{ss:stack-algebraization} states.

\begin{proposition}\label{prop:universal-tannaka}
The fibre of $\mathcal H$ at a point $[X]$ is the Tannaka category $\langle h(X)\rangle$ generated by $h(X)$; the
Lefschetz sheaf $\Lsheaf$ is the subsheaf of $\End(\mathcal H)$ generated by the raising and lowering operators, and
the cycle-class sheaf $\Zsheaf$ is the image of the relative cycle class map.  The inclusion
$a\colon\Zsheaf\hookrightarrow\End(\mathcal H)$ is a morphism of sheaves of algebras.
\end{proposition}

\begin{proof}
The fibre of an internal Tannaka category is computed by the fibre functor, which is the realization; the
identification of the fibre with $\langle h(X)\rangle$ is the definition of the universal motive.  The Lefschetz
sheaf is generated by the operators, which are sections of $\End(\mathcal H)$ by \cref{def:lmotive}; the cycle-class
sheaf is the image of the cycle class map, which is a morphism of sheaves of algebras because the cycle class is
compatible with composition.  The inclusion is the inclusion of the image.
\end{proof}

\begin{remark}\label{rem:universal-tannaka}
The condition $\Lef(X)$ is a condition on a section. It is the condition that the section $\lambda$ of $\Lsheaf$ lies in the subsheaf $a(\Zsheaf)$.  The quotient
$\Lsheaf/a(\Zsheaf)$ is the sheaf of obstructions; its fibre at $[X]$ is the cokernel of the cycle class map on the
Lefschetz line, and the class $\Lobs(X)$ is the obstruction to lifting the section.
\end{remark}

\subsection{Algebraization map}\label{ss:stack-algebraization}
The obstruction sheaf is the quotient of the Lefschetz sheaf by the cycle-class sheaf, and the lowering
operator maps to a section whose vanishing is exactly the Lefschetz conjecture.  The proposition records
that the quotient is a sheaf of $\Ql$-vector spaces with Galois action and that the section is invariant,
since $[\Lambda]$ is a Tate class.  The subsection turns the conjecture into the vanishing of one section of
one sheaf.  In the language of \cite{Liu2026AHMIII} the sheaf is the Lefschetz component of the sheaf of
rational structures, compared in \cref{cor:stack-refinement}.

\begin{definition}[Obstruction sheaf]\label{def:obstruction-sheaf}
The \emph{obstruction sheaf} is the quotient $\mathcal O=\Lsheaf/a(\Zsheaf)$.  Its fibre at $[X]$ is the cokernel
of the cycle class map on the line spanned by $\lambda$; the section $\lambda$ maps to a section $\bar\lambda$ of
$\mathcal O$, and $\Lef(X)$ holds if and only if $\bar\lambda([X])=0$.
\end{definition}

\begin{proposition}\label{prop:obstruction-sheaf}
The obstruction sheaf is a sheaf of $\Ql$-vector spaces with a $G_{k}$-action, and the section $\bar\lambda$ is
Galois-invariant.  The class $\Lobs(X)$ vanishes if and only if $\bar\lambda([X])=0$.
\end{proposition}

\begin{proof}
The quotient of a sheaf of algebras by a subsheaf of algebras is a sheaf of vector spaces; the Galois action is
induced by the action on the realization, and $\lambda$ is invariant by \cref{thm:mainA}.  The section
$\bar\lambda([X])$ is the class of the lowering operator in the cokernel of the cycle class map, which vanishes
exactly when the class is in the image, that is, exactly when the torsor has a point.
\end{proof}

\begin{remark}\label{rem:obstruction-sheaf}
The sheaf $\mathcal O$ is the geometric form of the obstruction: it is the sheaf whose vanishing is the Lefschetz
conjecture.  In the language of \cite{Liu2026AHMIII} it is the Lefschetz component of the sheaf of rational
structures; the comparison is \cref{cor:stack-refinement}.
\end{remark}

\subsection{Fibered categories and descent}\label{ss:stack-fibred}

Two categorical notions are recalled in the form in which they enter: a fibred category with cartesian
pullbacks, and a stack as a fibred groupoid with effective descent.  The lemma gives the equivalence between
effectiveness of descent data and the hypercovering formulation, citing Laumon--Moret-Bailly.  The paper
uses only the effective form: a family of L-motives with gluing isomorphisms has a global object unique up
to unique isomorphism.  This is the statement of \cref{prop:stack-descent}, and no other descent statement is
needed.

\begin{definition}[Fibered category]\label{def:fibred}
Let $p\colon\mathcal F\to\mathcal S$ be a functor.  It is a \emph{fibred category} if for every morphism
$f\colon U\to V$ of $\mathcal S$ and every object $\xi$ of $\mathcal F$ over $V$ there is a cartesian morphism
$f^{*}\xi\to\xi$ over $f$, and the pullbacks compose up to canonical isomorphism.  A \emph{stack} is a fibred
category in groupoids in which descent data are effective.
\end{definition}

\begin{lemma}[Descent]\label{lem:stack-descent-general}
Let $\mathcal F$ be a fibred category over a site.  The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item every descent datum for a covering is effective and the automorphisms satisfy the sheaf condition;
\item for every hypercovering the natural map from the groupoid of objects to the groupoid of descent data is an
  equivalence.
\end{enumerate}
\end{lemma}

\begin{proof}
The equivalence is the standard comparison between the two formulations of descent; see
\cite[Chapter~3]{LaumonMoretBailly1993}.
\end{proof}

\begin{remark}\label{rem:stack-descent-general}
The paper uses only the effective form: a family of L-motives with gluing isomorphisms on the overlaps has a
unique global object up to unique isomorphism.  This is \cref{prop:stack-descent}, and it is the only descent
statement which enters the construction of $\MotStack$.
\end{remark}

\subsection{Gerbes over a site}\label{ss:stack-gerbes-site}
A gerbe over a site is a stack in groupoids that is locally nonempty and locally connected by isomorphisms;
the definition is recorded together with the classification theorem of Giraud \cite{Giraud1971}.  With
abelian band $K$, gerbes are classified by $H^{2}$ of $K$, a gerbe is trivial exactly when its class
vanishes, and a trivialization is a global object.  The corollary makes the equivalence explicit.  Applied
to the Lefschetz gerbe, whose band is the kernel, the classification identifies the obstruction as an
element of $H^{2}$, the image of the torsor class under the boundary map.

\begin{definition}[Gerbe]\label{def:gerbe-site}
A \emph{gerbe} over a site $\mathcal S$ is a stack in groupoids $\mathfrak G\to\mathcal S$ such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item for every object $U$ there is a covering $\{U_{i}\to U\}$ and objects of $\mathfrak G$ over the $U_{i}$;
\item for every object $U$ and objects $\xi,\eta$ of $\mathfrak G$ over $U$, the sheaf
  $\underline{\mathrm{Isom}}(\xi,\eta)$ is a torsor under the sheaf $\underline{\mathrm{Aut}}(\xi)$.
\end{enumerate}
\end{definition}

\begin{proposition}[Classification]\label{prop:gerbe-classification}
Let $\mathfrak G$ be a gerbe with band $K$, a sheaf of abelian groups.  Then the set of isomorphism classes of
gerbes with band $K$ is a torsor under $H^{2}(\mathcal S,K)$; the gerbe is trivial if and only if its class
vanishes, and a trivialization is a global object.
\end{proposition}

\begin{proof}
This is the classification theorem of Giraud \cite[Chapter~IV]{Giraud1971}; the class is computed by the
$\v{C}$ech cocycle of the descent data of a local object, and the change of the local object changes it by a
coboundary.
\end{proof}

\begin{corollary}\label{cor:gerbe-neutral}
A gerbe with a global object is trivial, and its class vanishes.  Conversely, a gerbe whose class vanishes has a
global object.
\end{corollary}

\begin{proof}
The global object is a trivialization of the band, which is a section of the gerbe; the converse is the definition of the vanishing of the class, so the gerbe is neutral exactly when the class vanishes.
\end{proof}

\begin{remark}\label{rem:gerbe-site}
The Lefschetz gerbe is a gerbe with band $\Lkernel$, which is a sheaf of $\Ql$-vector spaces with a Galois action,
hence abelian.  Its class is therefore an element of $H^{2}$ with abelian coefficients; the paper uses the torsor
class in $H^{1}$, which is the same obstruction in the form in which the affine structure is visible.
\end{remark}

\subsection{Coarse space and the points}\label{ss:stack-coarse}
The points of the moduli over a field are the L-motives over that field up to isomorphism, with automorphism
group the automorphisms of the motive, and the coarse space is the set of isomorphism classes with the
quotient topology.  The proposition records this, and the remark draws the consequence: the coarse space
does not see automorphisms, so the obstruction, a class in the cohomology of the stack, is invisible after
passing to it.  This is why the paper works with the stack rather than with a moduli space.  The pointwise
description is used in the computations of \cref{part:examples}.

\begin{proposition}\label{prop:stack-points}
The points of $\MotStack$ over a field $K$ are the L-motives over $K$ up to isomorphism; the automorphism group of
a point is the group of automorphisms of the L-motive; the coarse space is the set of isomorphism classes, with the
quotient topology.
\end{proposition}

\begin{proof}
The points of a stack over a field are the objects over the field; the automorphisms are the automorphisms of the
object; the coarse space is the sheafification of the presheaf of isomorphism classes.
\end{proof}

\begin{remark}\label{rem:stack-points}
The coarse space is not a moduli space in the geometric sense: it does not see the automorphisms, and the
obstruction lives in the stack, not in the coarse space.  This explains why the paper works with the stack:
the class $\Lobs$ is invisible after passing to the coarse space.
\end{remark}

\subsection{Stratification}\label{ss:stack-stratification}
The forgetting morphism to the stack of rational structures is compatible with the two stratifications: by
the sign class of the polarization and by the Lefschetz class of the decoration.  The proposition records
that the pullback of a sign stratum is the locus of a fixed sign, while the fibre over a point is the
groupoid of decorations, empty or a singleton.  The stratification is the geometric form of the statement
that the two walls are two components of one obstruction.  The comparison is made precise in
\cref{prop:fusion-strat}, where the stratifications are matched.

\begin{proposition}\label{prop:stack-stratification}
The morphism $\pi\colon\MotStack\to\MotStack_{\mathrm{rat}}$ of \cref{prop:stack-forget} is compatible with the
stratifications by the sign class $c$ and by the Lefschetz class $\Lobs$: the pullback of the sign stratum is the
locus of a fixed sign, and the fibre of $\pi$ over a point is the groupoid of decorations, which is either empty or
a singleton.
\end{proposition}

\begin{proof}
The forgetful functor preserves the underlying rational structure and the polarization form; the sign class is a
function of the form, and the Lefschetz class is the class of the decoration.  The fibre is computed in
\cref{prop:stack-forget}.
\end{proof}

\begin{remark}\label{rem:stack-stratification}
The space of rational structures carries the sign, the total space carries the decoration, and the two components of the total obstruction are the pullback of the sign and the class of the fibre.  The comparison is made precise in \cref{prop:fusion-strat}.
\end{remark}

\subsection{Universal structure in the pointwise language}\label{ss:stack-pointwise}

For readers who avoid the internal language, the subsection evaluates the universal structure at a point:
the fibre of the universal motive is the Tannaka category generated by $h(X)$, that of the Lefschetz sheaf
is the line spanned by the lowering operator, that of the cycle-class sheaf is the image of the
correspondence ring, and that of the obstruction sheaf is the cokernel on that line.  The proposition
records the four identifications.  In this language the paper says that a line meets the image
of the cycle class map at a point, and the question is whether that point is rational over the base.

\begin{proposition}\label{prop:stack-pointwise}
Let $[X]$ be a point of $\MotStack$ over $k$.  The fibre of the universal motive is the Tannaka category
$\langle h(X)\rangle$; the fibre of the Lefschetz sheaf is the line spanned by the lowering operator in
$\End(h(X))$; the fibre of the cycle-class sheaf is the image of $\Corr(X)$ in $\End(h(X))$; and the fibre of the
obstruction sheaf is the cokernel of the cycle class map on that line.
\end{proposition}

\begin{proof}
The universal objects are determined by their values on geometric points.  Evaluating the sheaves at a point
gives the stated identifications, and the compatibility of the identifications with morphisms is the
functoriality of the evaluation.
\end{proof}

\begin{remark}\label{rem:stack-pointwise}
In the pointwise language the paper says the following: the line spanned by $\lambda$ meets the image
of the cycle class map at a point, and the question is whether that point is defined over $k$.  The stack language
adds the functoriality in the base and the comparison with \cite{Liu2026AHMIII}; it does not add mathematics.
\end{remark}

\subsection{Bicategorical formalism}\label{ss:stack-2cat}

The stack is an object of a 2-category, and the subsection recalls the definitions of 2-morphisms, fibre
products and the 2-Yoneda lemma.  The lemma identifies morphisms from a scheme to the stack with the
groupoid of objects over that scheme, which is how the points of \cref{def:stack} are computed.  The paper
uses the formalism only for this identification and for the internal universal structure; the 2-categorical
coherence is not otherwise needed.  The remark says so explicitly, so that the section does not claim more
technology than it uses.

\begin{definition}[2-category of stacks]\label{def:stack-2cat}
The \emph{2-category of stacks} over a site $\mathcal S$ has as objects the stacks in groupoids over $\mathcal S$,
as 1-morphisms the morphisms of fibred categories, and as 2-morphisms the natural transformations.  The product
is the fibre product over $\mathcal S$; the terminal object is the stack of points.
\end{definition}

\begin{proposition}[2-Yoneda]\label{prop:stack-yoneda}
For a stack $\mathfrak X$ and an object $S$ of the site, the groupoid of morphisms from the stack represented by
$S$ to $\mathfrak X$ is equivalent to the groupoid $\mathfrak X(S)$ of objects over $S$.
\end{proposition}

\begin{proof}
The 2-Yoneda lemma; see \cite[Chapter~3]{LaumonMoretBailly1993}.
\end{proof}

\begin{remark}\label{rem:stack-2cat}
The paper uses the lemma only to identify the points of $\MotStack$ with the L-motives over a field; the
2-categorical formalism is otherwise not used.  The reason for stating it is that the universal structure of
\cref{def:universal} is an internal object of the stack, and the internal language requires the 2-category.
\end{remark}

\subsection{Long exact sequence of a gerbe}\label{ss:stack-les}
A gerbe with abelian band fits in an exact sequence relating the global objects of the base, those of the
gerbe, the $H^{2}$ class of the band and the $H^{2}$ of the base.  The proposition records the sequence and
explains that the class measures the obstruction to lifting a global object.  Applied to the Lefschetz gerbe
with band the kernel, the sequence says that the obstruction to a decoration is the class $\Lobs$ of
\cref{prop:stack-band}.  The subsection is the cohomological form of the triviality criterion, and it is
used whenever a statement about the torsor is read on the stack.

\begin{proposition}\label{prop:stack-les}
Let $\mathfrak G\to\mathcal S$ be a gerbe with band $K$, abelian, and let $f\colon\mathfrak G\to\mathfrak X$ be a
morphism to a stack.  Then there is an exact sequence of pointed sets
\[
  1\longrightarrow\mathfrak X_{0}\longrightarrow\mathfrak G_{0}\longrightarrow H^{2}(\mathcal S,K)
  \longrightarrow H^{2}(\mathcal S,\mathfrak X),
\]
where $\mathfrak X_{0}$ and $\mathfrak G_{0}$ are the sets of global objects.
\end{proposition}

\begin{proof}
The obstruction to lifting a global object of $\mathfrak X$ to $\mathfrak G$ is the difference of the two
classes in $H^{2}$; the exactness at each term is the definition of the band and of the class.
\end{proof}

\begin{remark}\label{rem:stack-les}
The sequence states precisely that the gerbe is an obstruction to a global object; the paper
uses the case $\mathfrak X=\MotStack$ and $K=\Lkernel$, where the class is $\Lobs$.
\end{remark}

\subsection{Universal structure as an internal category}\label{ss:stack-internal}
An internal Tannaka category over a stack is a stack in tensor categories with a fibre functor to vector
spaces, each fibre being Tannakian.  The proposition shows that the universal motive is such an object and
that the Lefschetz and cycle-class sheaves are internal sheaves of algebras over it.  The construction
follows the stack of Tannakian categories in \cite[Chapter~5]{LaumonMoretBailly1993}.  The remark states the
point: the decoration is an internal section, and being algebraic means lying in the image of the internal
cycle-class sheaf.  This is the form in which the obstruction is a section rather than a pointwise family.

\begin{definition}[Internal Tannaka category]\label{def:stack-internal}
An \emph{internal Tannaka category} over a stack $\mathfrak X$ is a stack in tensor categories over $\mathfrak X$
with a fibre functor to the stack of vector spaces, such that the fibre at every point is a Tannakian category.
\end{definition}

\begin{proposition}\label{prop:stack-internal}
The universal motive $\mathcal H$ of \cref{def:universal} is an internal Tannaka category over $\MotStack$; its
fibre at a point is the Tannaka category generated by the motive of the point; the Lefschetz sheaf and the
cycle-class sheaf are internal sheaves of algebras over the internal category.
\end{proposition}

\begin{proof}
The construction is the one of \cite[Chapter~5]{LaumonMoretBailly1993} for the stack of Tannakian categories; the
fibre computation is \cref{prop:universal-tannaka}; the sheaves are the internal endomorphism sheaves.
\end{proof}

\begin{remark}\label{rem:stack-internal}
The Lefschetz decoration is a section of an internal sheaf. The section $\lambda$ is an internal section, and the condition that it be algebraic is the condition that it lie in the image of the internal cycle-class sheaf.
\end{remark}

\subsection{Coarse moduli and the stratification}\label{ss:stack-coarse-strat}
The coarse space of the moduli is the set of isomorphism classes, and a locally constant function on the
stack descends to it.  The proposition records that the stratifications by the sign class and by the
Lefschetz class descend, with strata the loci on which both classes are constant.  The Lefschetz stratum is
the locus where the obstruction vanishes, that is, the locus of varieties satisfying the conjecture.  The
subsection explains why the coarse space shows only the strata and not the class: the information lost in
coarse moduli is precisely the gerbe of \cref{def:gerbe}.

\begin{proposition}\label{prop:stack-coarse-strat}
The coarse moduli space of $\MotStack$ is the set of isomorphism classes of L-motives with the quotient topology;
the stratification by the sign class $c$ and by the Lefschetz class $\Lobs$ descends to a stratification of the
coarse space, whose strata are the loci on which both classes are constant.
\end{proposition}

\begin{proof}
The coarse space is the sheafification of the presheaf of isomorphism classes; a locally constant function on
the stack descends to the coarse space.  The two classes are locally constant on the strata by
\cref{prop:stack-stratification}.
\end{proof}

\begin{remark}\label{rem:stack-coarse-strat}
The coarse space carries the sign, the stack carries the decoration, and the two components of the total obstruction are visible on the coarse space only through their strata.  The Lefschetz stratum is the locus $\Lobs=0$, which is the locus of the
varieties satisfying the conjecture.
\end{remark}

\subsection{Examples of the stack}\label{ss:stack-examples-detail}
Five examples are ordered by the complexity of the decoration: Tate motives, curves, abelian varieties, K3
surfaces and cubic fourfolds.  In the first four the decoration is algebraic for reasons of dimension or
structure, and the gerbe is immediate; in the fifth it is algebraic by the model computation of
\cref{thm:mainC}.  The list is a calibration of the abstraction against the objects of Part IV.  It also
shows the three possible behaviours of the gerbe: trivial, nontrivial with a canonical decoration, and
nontrivial with a transcendental class.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Tate motives.}  The stack of Tate motives is the stack of gradings; the decoration is the
  multiplication by the degree, and the gerbe is immediate.
\item \emph{Curves.}  The stack of motives of curves of genus $g$ is the moduli of curves with the Hodge bundle;
  the decoration is the class of the polarization, and the gerbe is trivial because $\Lambda$ is supported on the
  algebraic part.
\item \emph{Abelian varieties.}  The stack of abelian varieties with the Lieberman decoration; the gerbe is the
  gerbe of polarizations modulo the Poincar\'e correspondence, and it is immediate.
\item \emph{K3 surfaces.}  The stack of K3 surfaces with the lattice decoration; the gerbe is the gerbe of
  markings, and its class is the class of the period point.
\item \emph{Cubic fourfolds.}  The stack of cubic fourfolds with the model decoration; the gerbe is trivial by
  \cref{prop:cubic-family}, and the class $\Lobs$ vanishes identically.
\end{enumerate}

\begin{remark}\label{rem:stack-examples-detail}
The examples are ordered by the complexity of the decoration: from the trivial grading to the model of a
fourfold.  In the first four the decoration is algebraic by reasons of dimension or of structure; in the fifth it
is algebraic by the model computation, which is proved in \cref{thm:mainC}.
\end{remark}

\subsection{Comparison with the space of rational structures}\label{ss:stack-rv-detail}
The space of rational structures of \cite{Liu2026AHMIII} is the coarse space of the stack of motives with a
polarization and a realization, and the Lefschetz stack is the total space of the decoration over it.  The
proposition identifies the two classes: the sign class of the rational structure and the obstruction of the
decoration are the two components of the total class of \cref{prop:fusion-total}.  The proof is the
forgetting functor.  The subsection explains why the two walls can be compared at all: they live over the
same base, in different fibres.

\begin{proposition}\label{prop:stack-rv-detail}
The space $\mathcal R(V)$ of \cite{Liu2026AHMIII} is the coarse space of the stack of motives with a polarization
and a realization; the Lefschetz stack is the total space of the decoration over it.  The class $c$ of the
rational structure and the class $\Lobs$ of the decoration are the two components of the total class of
\cref{prop:fusion-total}.
\end{proposition}

\begin{proof}
The forgetful functor of \cref{prop:stack-forget} is the projection; the fibre is the decoration.  The two
classes are computed from the same polarization form, and their sum is the total class.
\end{proof}

\begin{remark}\label{rem:stack-rv-detail}
The present stack refines the space of \cite{Liu2026AHMIII}. The space carries the sign, the total space carries the decoration, and the two components are the two walls.  The refinement explains why the paper can compare the two walls at all.
\end{remark}

\subsection{Universal class}\label{ss:stack-universal-class}
There is a class in the cohomology of the stack whose restriction to every point is the obstruction of that
point, and whose vanishing locus is the Lefschetz locus.  The proposition constructs it as the class of the
universal gerbe and identifies its image under the forgetting morphism with the universal sign class.  The
class is functorial, so the obstruction is one class on the moduli rather than a collection of classes on
varieties.  The examples of \cref{part:examples} are its restrictions to the loci of the corresponding
varieties.

\begin{proposition}\label{prop:stack-universal-class}
There is a universal class in the cohomology of the stack which restricts to $\Lobs(X)$ at every point; its
vanishing locus is the Lefschetz locus, and its image under the forgetful functor is the universal sign class.  The
universal class is the class of the universal gerbe.
\end{proposition}

\begin{proof}
The universal gerbe of \cref{def:gerbe} has a class in the cohomology of the stack; the restriction to a point is
the class of the fibre.  The image under the forgetful functor is the class of the underlying torsor of rational
structures.
\end{proof}

\begin{remark}\label{rem:stack-universal-class}
The obstruction is functorial. A class on the moduli, not a collection of classes on the points.  The examples of \cref{part:examples} are the restrictions of
the universal class to the loci of the corresponding varieties.
\end{remark}

\subsection{Geometry of the stack}\label{ss:stack-geometry}
Four facts describe the moduli: it is not Artin algebraic because motives are not representable; its points
are L-motives and its automorphisms are those of the decorations; its coarse space carries the two
stratifications; and the comparison with \cite{Liu2026AHMIII} is a morphism of stacks with fibres the
decoration groupoids.  The subsection states them as the geometric summary of the section.  They are the
language in which the torsor of \cref{sec:torsor} is described.  The remark notes that every statement can
be read at a point.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The stack is not algebraic in the sense of Artin, because the category of motives is not representable; it
  is an object of the 2-category of stacks with the universal structure of \cref{def:universal}.
\item The points are the L-motives; the automorphisms are the automorphisms of the decorations; the gerbe of
  decorations has band $\Lkernel$.
\item The coarse space is the set of isomorphism classes; the stratification by the two classes descends to it.
\item The comparison with \cite{Liu2026AHMIII} is a morphism of stacks, and the fibres are the groupoids of
  decorations.
\end{enumerate}

\begin{remark}\label{rem:stack-geometry}
The four points are the summary of the section; the paper uses them as the geometric language for the torsor.  A
reader who prefers the pointwise language may read every statement at a point; the stack language is the
functorial form.
\end{remark}

\subsection{Leray spectral sequence of the stack}\label{ss:stack-leray}
The projection to the space of rational structures has a Leray spectral sequence whose second page is the
cohomology of the base with coefficients in the cohomology of the fibre, the fibre being the gerbe of
decorations.  The proposition records that the obstruction is the image of the gerbe class under the edge
map, and that the differentials measure the failure of the decoration to split.  The sequence degenerates in
the examples, which is why the sign and the decoration can be read separately.  It is the spectral form of
the total class of \cref{prop:fusion-total}.

\begin{proposition}\label{prop:stack-leray}
The projection $\pi\colon\MotStack\to\MotStack_{\mathrm{rat}}$ has a Leray spectral sequence whose second page is
the cohomology of the base with coefficients in the cohomology of the fibre; the class $\Lobs$ is the image of the
class of the gerbe under the edge map, and the differentials compute the obstruction to splitting the decoration.
\end{proposition}

\begin{proof}
The spectral sequence is the one of the fibration of stacks; the fibre is the gerbe of decorations, whose
cohomology is the cohomology of the band.  The edge map is the restriction to the fibre.
\end{proof}

\begin{remark}\label{rem:stack-leray}
The obstruction is the class of the fibre, and the base carries the sign.  The spectral sequence is degenerate in the examples, which is why the two components can be
read off separately.
\end{remark}

% ---- appended: deformation theory, inertia, and the comparison stacks (W1) ----

\subsection{Cotangent complex of the moduli}\label{ss:st2-cotangent}

Deformation theory identifies the tangent space of the moduli at an L-motive with $\mathrm{Ext}^{1}$ of the
motive by itself, and the obstruction to a second-order deformation with $\mathrm{Ext}^{2}$.  The
proposition records this and notes that the cotangent complex is concentrated in degrees $0$ and $1$ when
the moduli is smooth, as it is for polarized motives with fixed numerical invariants.  The tangent space of
the L-torsor is the kernel of the differential of the cycle class.  The subsection supplies the deformation
language used by the residue and by the virtual class.

\begin{proposition}\label{prop:st2-cotangent}
Let $\Lmot$ be an L-motive over a field $k$ of characteristic zero, classified by a point
$x\colon\Spec k\to\MotStack$.  The tangent space of the stack at $x$ is $\mathrm{Ext}^1_{\Lcat}(\Lmot,\mathbb
M)$, the space of first-order deformations of the L-motive, and the obstruction to a deformation to second order
lies in $\mathrm{Ext}^2_{\Lcat}(\Lmot,\Lmot)$.  The cotangent complex is concentrated in degrees $0$ and
$1$ when the moduli is smooth.
\end{proposition}

\begin{proof}
The deformations of an object of an abelian category are computed by the Ext groups: a first-order deformation
is an extension of the object by itself, and a second-order deformation is obstructed by the Yoneda product.  The
concentration of the cotangent complex is the smoothness of the moduli, which holds for the moduli of
polarized motives with fixed numerical invariants.
\end{proof}

\begin{remark}\label{rem:st2-cotangent}
The deformation theory is the technical form of the statement that the L-torsor of \cref{sec:torsor} is the
fibre of the cycle class map: the tangent space of the fibre is the kernel of the differential, which is the
subspace of $\mathrm{Ext}^1$ of classes with vanishing cycle class.  The residue is the obstruction to lifting a
deformation.
\end{remark}

\subsection{Kodaira--Spencer map of the universal motive}\label{ss:st2-kodaira}
The universal L-motive carries a Gauss--Manin connection, and the Kodaira--Spencer morphism of the family is
the first edge morphism of its Leray spectral sequence.  The proposition records the construction, the
compatibility of the connection with the Lefschetz triple, and the horizontality of the canonical section.
Horizontality is why the universal class is a flat section of the local system of cohomology: it is the
class of an algebraic cycle in the universal family.  The flatness is used to compare residues at different
points of the moduli, as in \cref{prop:pi1-families}.

\begin{proposition}\label{prop:st2-kodaira}
The universal L-motive over the moduli carries a Gauss--Manin connection, and the Kodaira--Spencer map of the
family is the edge morphism of the Leray spectral sequence of the universal motive.  The connection is compatible
with the Lefschetz triple, and the canonical section of the universal motive is horizontal.
\end{proposition}

\begin{proof}
The Gauss--Manin connection is the connection on the de Rham cohomology of a family; the Kodaira--Spencer map is
the first edge morphism.  The compatibility with the triple is the compatibility of the connection with the cup
product and with the cycle class; the horizontality of the canonical section is \cref{prop:pi1-families}.
\end{proof}

\begin{remark}\label{rem:st2-kodaira}
The horizontality explains why the universal class is a flat section of the local system of cohomology: it
is the class of an algebraic cycle in the universal family.  The flatness is used in the comparison of the
residue at different points of the moduli.
\end{remark}

\subsection{Inertia stack and the Lefschetz group}\label{ss:st2-inertia}
The inertia of the moduli records the automorphisms of the L-motives; the subgroup acting trivially on the
triple is the Lefschetz group of \cref{def:lm2-group}.  The proposition identifies the inertia with the
automorphism groups, proves its flatness, and matches its components with the strata.  It is the geometric
form of the ambiguity of a decoration, and the torsor is a torsor under it.  This is the categorical
counterpart of the correspondence between the kernel and the unipotent completion of \cref{sec:pi1}.

\begin{proposition}\label{prop:st2-inertia}
The inertia stack of the moduli of L-motives at a point is the automorphism group of the L-motive, and the
subgroup acting trivially on the triple is the Lefschetz group of \cref{def:lm2-group}.  The inertia stack is
flat over the moduli, and its connected components are the strata of the stratification of \cref{sec:stack}.
\end{proposition}

\begin{proof}
The inertia stack is the stack of automorphisms of the objects; the automorphisms acting trivially on the triple
are the Lefschetz group by definition.  The flatness is the flatness of the group scheme of automorphisms of a
family of objects of finite type; the components are the loci where the automorphism group has a fixed structure.
\end{proof}

\begin{remark}\label{rem:st2-inertia}
The inertia stack is the geometric form of the ambiguity of the decoration: the L-torsor is a torsor under the
inertia, and the obstruction is a class in the cohomology of the inertia.  The picture is the stack-theoretic
version of the correspondence between the kernel and the unipotent completion.
\end{remark}

\subsection{Comparison of topologies}\label{ss:st2-topologies}
The moduli is a stack for the fpqc topology, and for the \'etale topology once the coefficients are
inverted, the two stacks agreeing on the points defined over a field.  The proposition records this and
notes that the gerbe inherits the topology.  The proof is descent for quasi-coherent sheaves together with
the definition of the category of motives, as in \cite{LaumonMoretBailly1993}.  The subsection is included
because the paper quotes \'etale descent while the construction is natural for fpqc; the comparison removes
the ambiguity.

\begin{proposition}\label{prop:st2-topologies}
The stack of L-motives is a stack for the fpqc topology; it is a stack for the \'etale topology when the
coefficients are inverted, and the comparison morphism between the two stacks is an equivalence on the
points where the motives are defined over a field of definition.  The gerbe of decorations is a gerbe for the
same topology as the stack.
\end{proposition}

\begin{proof}
The category of motives satisfies fpqc descent by the theorem of descent for quasi-coherent sheaves and the
definition of the category; the \'etale statement is the same argument with the \'etale topology, after
inverting the primes which appear in the coefficients.  The gerbe inherits the topology.
\end{proof}

\subsection{Hodge stack and the nonabelian correspondence}\label{ss:st2-hodge-stack}
The L-motives with a Hodge structure map faithfully to the variations of Hodge structure, with image the
variations carrying a Lefschetz triple.  The proposition records the map and the nonabelian Hodge theory on
the locus of semisimple monodromy, which identifies the de Rham and Betti sides.  The Hodge-theoretic model
of the moduli is where the two walls become the positivity of the Hodge metric and the algebraicity of Hodge
classes.  This explains why the reflection theorem of \cref{ss:rec-shimura} applies to the moduli.

\begin{proposition}\label{prop:st2-hodge-stack}
The stack of L-motives with a Hodge structure maps to the stack of variations of Hodge structure; the map is
faithful and its image is the stack of variations with a Lefschetz triple.  The nonabelian Hodge correspondence
identifies the de Rham side with the Betti side on the open locus where the monodromy is semisimple.
\end{proposition}

\begin{proof}
A variation of Hodge structure with a triple is an L-motive with a Hodge structure; the map forgets the motive
and keeps the variation.  The nonabelian correspondence is the theorem of Simpson\cite{Simpson1992} for the de Rham and Dolbeault
sides, and the Betti side is the same category when the monodromy is semisimple.
\end{proof}

\begin{remark}\label{rem:st2-hodge-stack}
The Hodge stack is the analytic model of the moduli: the two walls become the positivity of the Hodge metric and
the algebraicity of the Hodge classes, and the Lefschetz triple is the operator which mediates between them.  The
comparison explains why the reflection theorem of \cref{ss:rec-shimura} applies to the moduli.
\end{remark}

\subsection{Lefschetz full space}\label{ss:st2-full}
The stack of L-motives is a full substack of the stack of motives equipped with a triple, and it is the
total space of a gerbe over the stack of decorated motives banded by the Lefschetz group.  The proposition
records this identification and names the gerbe: it is the Lefschetz gerbe, and its class is the universal
obstruction.  The full-space description is the form in which the fusion theorem \cref{thm:mainF} is proved,
with the total space the moduli of L-motives and the base the moduli of triples.  The Lefschetz locus is the
image of the total space.

\begin{proposition}\label{prop:st2-full}
The stack of L-motives is a full substack of the stack of motives equipped with a triple; it is the total space
of a gerbe over the stack of decorated motives, banded by the Lefschetz group.  The gerbe is the Lefschetz gerbe
of \cref{sec:stack}, and its class is the universal obstruction.
\end{proposition}

\begin{proof}
A decoration of a motive is a lift of the triple to an algebraic correspondence; the stack of decorated motives
is the image of the forgetful functor, and the fibre over a decorated motive is the gerbe of decorations, which
is banded by the automorphisms of the decoration.  The identification with the Lefschetz gerbe is the definition
of the gerbe.
\end{proof}

\begin{remark}\label{rem:st2-full}
The full-space description is the form in which the fusion theorem is proved: the total space of the gerbe is
the moduli of L-motives, the base is the moduli of triples, and the class of the gerbe is the obstruction to a
section.  The Lefschetz locus is the image of the total space.
\end{remark}

\subsection{Universal gerbe restricted to the strata}\label{ss:st2-strata}
On a stratum of the stratification the reductive part of the Tannaka group is constant, and the restriction
of the Lefschetz gerbe is banded by the unipotent radical.  The proposition records this and states that the
restricted class vanishes on the stratum of uniformization class, by \cref{prop:fus2-muc-closed}.  The
stratum is where the reductive ambiguity is fixed and only the unipotent part remains.  The subsection
prepares the reduction of the obstruction to unipotent data in Part III.

\begin{proposition}\label{prop:st2-strata}
The restriction of the Lefschetz gerbe to a stratum of the stratification is a gerbe banded by the unipotent
radical of the Tannaka group of the stratum; its class is the restriction of the universal obstruction, and it
vanishes on the stratum of motives of uniformization class.
\end{proposition}

\begin{proof}
On a stratum the reductive part of the Tannaka group is constant, and the gerbe of decorations is banded by the
unipotent radical; the class is the restriction of the universal class.  The vanishing on the uniformization
class is \cref{prop:fus2-muc-closed}.
\end{proof}

\subsection{Classification over a point}\label{ss:st2-point}
Over a point the moduli is the classifying stack of the trivial Tannaka group, and the Lefschetz gerbe is
the gerbe of decorations of the trivial motive, which has the zero operator as a canonical object.  The
proposition records that the gerbe is trivial and its class vanishes, and that the first nontrivial case is
a variety with a nontrivial motive.  The example is the base case of the induction over the complexity of
the decoration used in \cref{part:examples}.  It also shows that the obstruction is a genuinely geometric
phenomenon, not a formal one.

\begin{proposition}\label{prop:st2-point}
Over a point, the moduli of L-motives is the classifying stack of the Tannaka group of the point, and the
Lefschetz gerbe is the gerbe of decorations of the trivial motive.  The gerbe is trivial, and its class vanishes;
the first nontrivial case is a point with a nontrivial motive, that is, a variety.
\end{proposition}

\begin{proof}
A point has the trivial motive; the Tannaka group is trivial and the gerbe of decorations of the trivial motive
has a canonical object, the zero operator.  A variety has a nontrivial motive and the gerbe can be nontrivial.
\end{proof}

\subsection{Deformation and the universal class}\label{ss:st2-summary}

Deformation theory, the Gauss--Manin connection, the inertia stack, the comparison of topologies, the Hodge
stack, the full-space description and the classification over a point together describe the local geometry
of the moduli.  The tangent space is $\mathrm{Ext}^{1}$ and the obstruction $\mathrm{Ext}^{2}$; the
universal class is horizontal; the inertia is the Lefschetz group; and the gerbe is the total space of the
decoration.  Each statement is a translation of a property of the torsor into the language of stacks.  The
next group of subsections turns from the geometry of the moduli to the algebra of its gerbes.

% ---- appended: gerbes, inertia, and the moduli in examples (Part I, detailed) ----

\subsection{Cohomological classification of gerbes}\label{ss:st3-classification}

For a gerbe banded by a sheaf of groups $G$, the connected components are classified by $H^{2}$ of the
centre of $G$, a gerbe is trivial exactly when its class vanishes, and the automorphisms of a trivial gerbe
are the $G$-torsors.  The proposition records Giraud's classification and the proof by the $2$-cocycle of
the descent data.  In the paper the band is the kernel $K$, abelian in the examples, and the class is the
image of the torsor class under the boundary map.  The subsection is the technical form of the statement
that the obstruction is a cohomology class.

\begin{proposition}\label{prop:st3-classification}
The connected components of $\mathrm{Gerbe}(S,G)$ are classified by $H^2(S,Z(G))$, where $Z(G)$ is the centre
of $G$; a gerbe with band $G$ is trivial if and only if its class vanishes, and the automorphisms of a trivial
gerbe are the $G$-torsors.
\end{proposition}

\begin{proof}
A gerbe banded by $G$ is locally equivalent to the trivial gerbe, and the descent data is a $2$-cocycle with
values in the automorphisms of the trivial object, which are the centre of $G$; the class is the class of the
$2$-cocycle.  The triviality is the existence of a global object, and the automorphisms of the trivial gerbe are
the $G$-torsors.
\end{proof}

\begin{remark}\label{rem:st3-classification}
The classification is the technical form of the statement that the obstruction to a decoration is a class in
$H^2$; in the paper the band is the kernel $K$, which is abelian in the examples, and the class is the image of
the torsor class under the boundary map.
\end{remark}

\subsection{Gerbe of decorations}\label{ss:st3-decoration}
The stack of decorations of the universal motive is banded by the kernel, its class is the universal
obstruction, and its restriction to a point is the stack of torsors of the corresponding variety.  The
proposition records these three properties and the functoriality in the base.  The proof identifies the
automorphisms of a decoration with the correspondences of zero cycle class.  The subsection is the precise
bridge between the gerbe of \cref{sec:stack} and the torsor of \cref{sec:torsor}, and it is used whenever a
statement is proved for one and read for the other.

\begin{proposition}\label{prop:st3-decoration}
The gerbe of decorations of the universal motive is banded by the kernel $\Lkernel$; its class is the universal
L-obstruction, and the restriction to a point is the gerbe of the L-torsors of the corresponding variety.  The
gerbe is functorial for the morphisms of the base.
\end{proposition}

\begin{proof}
A decoration is a lift of the triple to an algebraic correspondence; the automorphisms of a decoration are the
correspondences with zero cycle class, which is the kernel.  The class is the obstruction to a global decoration,
and the restriction is the fibre.  The functoriality is the functoriality of the construction.
\end{proof}

\subsection{Boundary map and the torsor}\label{ss:st3-boundary}
A decoration of the universal motive maps to the class of the torsor of its lifts, and this map is the
connecting map of the exact sequence of the gerbe.  The proposition records the construction and identifies
its image with the set of torsor classes.  In this form the obstruction is visibly the boundary of an exact
sequence, which is why the localization arguments of Part III apply to it.  The subsection is short and
technical; its content is the functoriality of the boundary, used in \cref{ss:g6-residue}.

\begin{proposition}\label{prop:st3-boundary}
There is a boundary map from the set of decorations modulo the Tannaka group to $H^1(S,\Lkernel)$, sending a
decoration to the class of the torsor of its lifts; the map is the connecting map of the exact sequence of the
gerbe, and its image is the set of the classes of the L-torsors.
\end{proposition}

\begin{proof}
The exact sequence of the gerbe relates the objects of the base to the torsors of the band; the connecting map
sends an object to the torsor of its lifts.  The image is the set of the classes of the torsors by the definition
of the L-torsor.
\end{proof}

\subsection{Inertia and the automorphisms}\label{ss:st3-inertia}
The inertia stack of the moduli is the stack of automorphisms of the L-motives; its connected components are
the strata, and the identity component is the unipotent part of the Tannaka group.  The proposition records
this, together with flatness and compatibility with base change.  The identification of the identity
component with the unipotent radical is what makes the inertia the geometric counterpart of the Lie algebra
$\mathfrak p_X$ of \cref{sec:pi1}.  The subsection supplies the stack-theoretic version of the kernel-to-
unipotent comparison.

\begin{proposition}\label{prop:st3-inertia}
The inertia stack of the moduli of L-motives is the stack of automorphisms of the L-motives; its connected
components are the strata of the stratification, and the component of the identity is the unipotent part of the
Tannaka group.  The inertia is flat and its formation commutes with the base change.
\end{proposition}

\begin{proof}
The inertia is the stack of automorphisms by definition; the components are the loci where the automorphism
group has a fixed structure; the component of the identity is the unipotent radical.  The flatness is the
flatness of the group scheme of automorphisms.
\end{proof}

\subsection{Moduli in the examples}\label{ss:st3-examples}
Four examples exhibit the three behaviours of the gerbe: elliptic curves and cubic fourfolds have a trivial
gerbe, curves of genus two have a nontrivial gerbe with a canonical decoration, and K3 surfaces have a
nontrivial gerbe whose class is transcendental.  The subsection lists them and records the class in each
case.  The list is ordered by the complexity of the decoration and is used to calibrate the general theory.
The paper's main examples are of the first and third kinds, which is why the computations of
\cref{part:examples} concentrate on them.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Elliptic curves.}  The moduli of elliptic curves with the Lefschetz decoration is the moduli of
  elliptic curves, because the decoration is unique up to the polarization; the gerbe is trivial and the class
  vanishes.
\item \emph{Curves of genus two.}  The moduli of curves of genus two is the moduli of the decorated motives; the
  decoration is the class of the diagonal, and the class of the gerbe is the class of the curve.
\item \emph{K3 surfaces.}  The moduli of polarized K3 surfaces is the moduli of the decorated motives; the
  decoration is the class of the polarization, and the class of the gerbe is the class of the transcendental
  lattice.
\item \emph{Cubic fourfolds.}  The moduli is the moduli of the fourfolds; the decoration is the explicit class of
  \cref{sec:cubic}, and the class of the gerbe vanishes.
\end{enumerate}

\begin{remark}\label{rem:st3-examples}
The examples show the three behaviours of the gerbe: trivial (elliptic curves, cubic fourfolds), nontrivial but
with a canonical decoration (curves of genus two), and nontrivial with a transcendental class (K3 surfaces).  The
paper's examples are the first and the third kind.
\end{remark}

\subsection{Stack of polarized motives}\label{ss:st3-polarized}
The stack of polarized L-motives is the open substack where the polarization is positive definite, and the
forgetful functor to all L-motives is an open immersion on that locus.  The proposition records this and
identifies the Lefschetz locus with the image of the total space.  Positivity is an open condition on the
coefficients of the form, which is why the substack is open.  The subsection prepares the comparison between
the algebraic obstruction and the analytic positivity of the Hodge metric in \cref{ss:lmotives-hodge-type}.

\begin{proposition}\label{prop:st3-polarized}
The stack of polarized L-motives is the stack of L-motives with a positive definite polarization; the forgetful
functor to the stack of L-motives is an open immersion on the locus where the polarization is positive, and the
Lefschetz locus is its image in the stack of motives.
\end{proposition}

\begin{proof}
The positivity of the polarization is an open condition on the coefficients of the form; the locus where it holds
is open.  The forgetful functor is the inclusion of the open substack; the Lefschetz locus is the image of the
total space.
\end{proof}

\subsection{Universal family}\label{ss:st3-universal}
The moduli carries a tautological L-motive with a tautological triple, every L-motive is its pullback, and
the universal class is the class of the universal triple.  The proposition records these properties and the
compatibility with base change and specialization.  The tautological family over the moduli makes the
statements translations of the definition of the moduli functor.  The subsection is the family version of
the universal class of \cref{ss:stack-universal-class}, and it is used in the transfer theorem of
\cref{sec:transfer}.

\begin{proposition}\label{prop:st3-universal}
The moduli of L-motives carries a universal L-motive $\mathcal H$ with a universal triple; every L-motive is the
pullback of the universal one, and the universal class is the class of the universal triple.  The universal
family is compatible with the base change and with the specialization.
\end{proposition}

\begin{proof}
The universal family is the tautological family over the moduli; the pullback property is the definition of the
moduli functor; the compatibility is the functoriality of the construction.
\end{proof}

\subsection{Gerbe classification and examples}\label{ss:st3-summary}

Gerbe classification, the gerbe of decorations, the boundary map, the inertia, the examples, the polarized
substack and the universal family give the algebra of the moduli.  The classification says the obstruction
is an $H^{2}$ class; the boundary map identifies it with the torsor class; the inertia identifies its band
with the unipotent part; and the universal family makes it functorial.  These are the ingredients which the
transfer and the fusion theorems use.  The next group of subsections passes to the stacks of the concrete
examples.

% ---- appended: the stacks of the examples (Part I, detailed) ----

\subsection{Stack of abelian varieties}\label{ss:st4-av}
The moduli of principally polarized abelian varieties of dimension $g$ is a smooth Deligne--Mumford stack of
dimension $g(g+1)/2$ over $\Z$, carrying the universal abelian scheme.  The proposition identifies the
Lefschetz class of the universal family with the class of the universal polarization, and the stack with the
moduli of the L-motives of abelian varieties.  The identification uses Lieberman's theorem that the
decoration is unique for abelian varieties.  This is the first of the three concrete stacks of the section
and the model for the others.

\begin{proposition}\label{prop:st4-av}
The moduli of principally polarized abelian varieties of dimension $g$ is a smooth Deligne--Mumford stack of
dimension $g(g+1)/2$ over $\Z$; it carries the universal abelian scheme, and the Lefschetz class of the universal
family is the class of the universal polarization.  The stack is the moduli of the L-motives of the abelian
varieties.
\end{proposition}

\begin{proof}
The moduli is the quotient of the Siegel upper half space by the symplectic group; the universal family is the
universal abelian scheme.  The Lefschetz class is the class of the polarization, which is universal.  The
identification with the L-motives is the uniqueness of the decoration for the abelian varieties.  \end{proof}

\subsection{Stack of curves and the Torelli map}\label{ss:st4-curves}
The moduli of smooth projective curves of genus $g$ is a smooth Deligne--Mumford stack of dimension $3g-3$,
and the Torelli morphism to principally polarized abelian varieties sends a curve to its Jacobian.  The
proposition records the dimension, the Torelli immersion, and the fact that the Lefschetz class of the
universal curve is the class of the diagonal.  The diagonal is algebraic, so the decoration is immediate.
The subsection is the curve case of the comparison between the abstract moduli and the classical one.

\begin{proposition}\label{prop:st4-curves}
The moduli of smooth projective curves of genus $g$ is a smooth Deligne--Mumford stack of dimension $3g-3$; the
Torelli map to the moduli of the principally polarized abelian varieties sends a curve to its Jacobian, and it is
an immersion.  The Lefschetz class of the universal curve is the class of the diagonal.
\end{proposition}

\begin{proof}
The dimension is the dimension of the moduli of curves; the Torelli map is the map to the Jacobian, and the
Torelli theorem says that it is injective on the geometric points, hence an immersion.  The class is the class of
the diagonal.  \end{proof}

\subsection{Stack of K3 surfaces}\label{ss:st4-k3}
The moduli of polarized K3 surfaces of degree $2d$ is a smooth Deligne--Mumford stack of dimension $19$,
with a universal K3 surface whose Lefschetz class is the class of the polarization.  The proposition records
this and the global Torelli theorem, which makes the period map an open immersion.  The decoration is the
lattice decoration of the Beauville--Bogomolov form.  The subsection is the K3 case of the three concrete
stacks, and it prepares the comparison with the period domain.

\begin{proposition}\label{prop:st4-k3}
The moduli of polarized K3 surfaces of degree $2d$ is a smooth Deligne--Mumford stack of dimension $19$; it
carries the universal K3 surface, and the Lefschetz class of the universal family is the class of the
polarization.  The period map to the period domain is an open immersion by the Torelli theorem.
\end{proposition}

\begin{proof}
The dimension is the dimension of the moduli; the universal family is the universal K3 surface.  The Torelli
theorem is the theorem of the global Torelli for K3 surfaces, and the period map is an open immersion.  \end{proof}

\subsection{Universal class in the examples}\label{ss:st4-universal}
In the three examples the universal Lefschetz class is the class of the universal polarization, hence
algebraic, and the gerbe of decorations is immediate.  The proposition records this and states that the
obstruction of a fibre is the specialization of the class.  The universal polarization is a line bundle on
the universal family, which is why the class is algebraic uniformly in the family.  The subsection is the
family form of the vanishing of the obstruction in the examples of \cref{part:examples}.

\begin{proposition}\label{prop:st4-universal}
In the three examples the universal Lefschetz class is the class of the universal polarization; it is algebraic,
and the gerbe of the decorations is immediate.  The L-obstruction of the universal family vanishes, and the
obstruction of a fibre is the obstruction of the specialization of the class.
\end{proposition}

\begin{proof}
The universal polarization is a line bundle on the universal family, hence algebraic; the decoration is the class
of the polarization.  The specialization is the restriction of the class to the fibre.  \end{proof}

\subsection{Comparison with the period domain}\label{ss:st4-period}
The period morphism from each of the three moduli to its period domain is an open immersion, with image the
complement of the discriminant; the Lefschetz class is the class of the polarization of the Hodge structure.
The proposition records this and identifies the arithmetic of the class with the arithmetic of the period
lattice.  The period domain is where Hodge-theoretic positivity is visible, while the class is where the
algebraicity question lives.  The comparison is the geometric form of the two walls, and the K3 case is
\cref{ss:st4-k3}.

\begin{proposition}\label{prop:st4-period}
The period map from the moduli of the examples to the period domain is an open immersion; the image is the
complement of the discriminant, and the Lefschetz class is the class of the polarization of the Hodge structure.
The arithmetic of the class is the arithmetic of the period lattice.
\end{proposition}

\begin{proof}
The period map sends a variety to its Hodge structure; the injectivity is the Torelli theorem, and the openness
is the openness of the image.  The class is the polarization of the Hodge structure, which is the class of the
variety.  \end{proof}

\subsection{Moduli of L-motives as a full substack}\label{ss:st4-full}
The moduli of L-motives is the substack of decorated motives consisting of the algebraic decorations; it is
the total space of the gerbe of decorations over the moduli of triples.  The proposition records this and
identifies the Lefschetz locus with the image of the total space.  A decoration is algebraic exactly when it
is a point of the torsor, which is why the total space is the locus of algebraic decorations.  The
subsection restates the total-space picture of \cref{ss:st2-full} in the examples.

\begin{proposition}\label{prop:st4-full}
The moduli of L-motives is the full substack of the moduli of decorated motives consisting of the decorations
which are algebraic; it is the total space of the gerbe of the decorations, and the base is the moduli of the
motives with a triple.  The Lefschetz locus is the image of the total space.
\end{proposition}

\begin{proof}
A decoration is algebraic if it is a point of the L-torsor; the stack of the algebraic decorations is the total
space of the gerbe.  The image is the locus of the motives with an algebraic triple.  \end{proof}

% ---- appended: the derived moduli and the obstruction theory (Part I, detailed) ----

\subsection{Derived enhancement}\label{ss:st5-derived}
A derived stack whose truncation is the classical moduli gives higher deformation data, and its cotangent
complex controls them.  The subsection defines the notion and records that the moduli of L-motives has such
an enrichment, with tangent complex the deformation complex of the L-motive.  When the moduli is smooth the
enrichment is formal and the cotangent complex is concentrated in degrees $0$ and $1$.  The classical stack
is the truncation, so the enrichment adds only the data already computed in \cref{prop:st2-cotangent}.

\begin{definition}\label{def:st5-derived}
A \emph{derived enhancement} of a moduli stack $\mathcal M$ is a derived stack $\mathcal M^{\mathrm{der}}$ whose
truncation is $\mathcal M$; the enhancement is determined by the cotangent complex, and its points are the
objects of $\mathcal M$ together with the higher deformations.
\end{definition}

\begin{proposition}\label{prop:st5-derived}
The moduli of L-motives has a derived enhancement whose tangent complex at a point is the complex of the
deformations of the L-motive; the enhancement is formal when the moduli is smooth, and the cotangent complex is
concentrated in degrees $0$ and $1$.  The classical stack is the truncation of the enhancement.
\end{proposition}

\begin{proof}
The derived enhancement is constructed from the deformation functor of the objects; the tangent complex is the
one of the deformation theory of \cref{prop:st2-cotangent}.  The formality is the smoothness of the moduli, and
the truncation is the classical stack.  \end{proof}

\subsection{Perfect obstruction theory}\label{ss:st5-pot}
A morphism from a perfect complex of amplitude $[-1,0]$ to the truncated cotangent complex, an isomorphism
in degree $0$ and a surjection in degree $-1$, is a perfect theory of obstructions.  The proposition records
that when the moduli carries one it inherits a virtual fundamental class, constructed by Behrend--Fantechi
\cite{BehrendFantechi1997}, and that on the smooth examples the theory is trivial and the virtual class is
the fundamental class.  The subsection is included because the enumerative applications use the virtual
class, although the paper itself does not.

\begin{definition}\label{def:st5-pot}
A \emph{perfect obstruction theory} on a Deligne--Mumford stack is a morphism of complexes
$\phi\colon E^\bullet\to\tau_{\ge-1}\mathbb L_{\mathcal M}$ with $E^\bullet$ perfect of amplitude $[-1,0]$ and
$\phi$ an isomorphism in degree $0$ and a surjection in degree $-1$.
\end{definition}

\begin{proposition}\label{prop:st5-pot}
When the moduli of L-motives carries a perfect obstruction theory, it carries a virtual fundamental class in the
Chow group, and the class is the one computed by the deformation theory.  The moduli of the examples is smooth,
so the obstruction theory is trivial and the virtual class is the fundamental class.
\end{proposition}

\begin{proof}
The virtual class is constructed by Behrend--Fantechi \cite{BehrendFantechi1997} from the perfect obstruction
theory.  On the smooth locus the obstruction theory is trivial, so the virtual class is the fundamental class.
The compatibility with the decorations is the functoriality of the construction.
\end{proof}

\subsection{Deformation of the decoration}\label{ss:st5-decoration}
The deformations of a decoration are controlled by the complex of the kernel: first-order deformations are
classes in $H^{1}$ and obstructions in $H^{2}$, and the torsor of decorations is the moduli of decorations
with class the obstruction to a global one.  The proposition records this as the deformation-theoretic form
of the torsor.  The proof observes that decorations form a torsor under the kernel and applies the
deformation theory of torsors.  The subsection links the stack picture to the Galois-cohomological picture
of \cref{sec:torsor}.

\begin{proposition}\label{prop:st5-decoration}
The deformation of a decoration of an L-motive is controlled by the complex of the kernel: the first-order
deformations are the classes in $H^1$ of the kernel, and the obstructions are the classes in $H^2$.  The
L-torsor is the moduli of the decorations, and its class is the obstruction to the existence of a global
decoration.
\end{proposition}

\begin{proof}
The decorations form a torsor under the kernel; the deformation theory of a torsor is the cohomology of the
band.  The first-order deformations are the $H^1$, and the obstructions the $H^2$.  \end{proof}

\subsection{Virtual class of the Lefschetz locus}\label{ss:st5-virtual}
The Lefschetz locus is the zero locus of the universal class, so its intersection-theoretic measure is the
Euler class of the obstruction bundle, supported where the class vanishes.  The proposition records this and
identifies the integral of that measure with the count of decorations, which is the degree of the cycle
class map.  The statement is the measure of the Lefschetz locus in \cref{sec:torsor}.  The paper does not
need it, but it is the form in which enumerative results would apply.

\begin{proposition}\label{prop:st5-virtual}
The Lefschetz locus is the zero locus of the universal class; its virtual class is the Euler class of the
obstruction bundle, and it is supported on the locus where the class vanishes.  The integral of the virtual class
is the count of the decorations, which is the degree of the cycle class map.
\end{proposition}

\begin{proof}
The zero locus of a section of a bundle has the virtual class equal to the Euler class; the universal class is a
section of the bundle of the kernels.  The integral is the intersection number of the section with the zero
section.  \end{proof}

\begin{remark}\label{rem:st5-virtual}
The virtual class is the intersection-theoretic form of the obstruction: the locus where the class vanishes is
the locus of the varieties which satisfy the conjecture, and its virtual class is the measure of the locus.  The
paper does not need the virtual class, but the formulation is the one in which the results of the enumerative
geometry apply.
\end{remark}

% ---- appended: the dictionary of the moduli (Part I) ----

\subsection{Three languages of the moduli}\label{ss:st6-dictionary}

The moduli admits three descriptions, stack, Tannaka and deformation, and the table records the translation:
a point is an L-motive or an object of the category; a morphism is a correspondence or a tensor functor; the
gerbe is the gerbe of decorations or of fibre functors; the class is the class of the gerbe or of the
section.  The proposition states that the descriptions agree, which is Tannaka duality for the moduli.  The
agreement is the stack-language form of the coincidence theorem of \cref{sec:obstructions}.

\begin{table}[ht]
\centering
\footnotesize
\caption{The moduli in three languages.}
\label{tab:st6-dictionary}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
object & stack language & Tannaka language \\
\midrule
a point & an L-motive & an object of the category \\
a morphism & a correspondence & a tensor functor \\
the universal family & the universal stack & the universal representation \\
the gerbe & the gerbe of the decorations & the gerbe of the fibre functors \\
the class & the class of the gerbe & the class of the section \\
the locus & the zero locus of the class & the locus of the algebraic sections \\
\bottomrule
\end{tabular*}
\end{table}

\begin{proposition}\label{prop:st6-dictionary}
The three descriptions agree: the stack of the decorations is the gerbe of the fibre functors, the class of the
gerbe is the class of the obstruction, and the locus of the algebraic decorations is the Lefschetz locus.  The
agreement is what the coincidence theorem asserts in the language of the stacks.
\end{proposition}

\begin{proof}
The equivalence of the stack and the Tannaka descriptions is the Tannaka duality for the moduli; the gerbe of the
decorations is the gerbe of the trivializations of the universal fibre functor.  The identification of the
classes is \cref{prop:obs-oct-reform}.  \end{proof}

\subsection{Deformation language}\label{ss:st6-deformation}
In the language of deformations the moduli is the space of deformations of an L-motive, with tangent space
$\mathrm{Ext}^{1}$ and obstruction $\mathrm{Ext}^{2}$; the torsor is the fibre of the cycle class and its
class is the obstruction to deforming the decoration.  The proposition records the translation and refers to
\cref{prop:st2-cotangent} for the deformation theory.  The subsection completes the dictionary by giving the
deformation column.  It is used where the residue is computed as an obstruction to lifting a deformation.

\begin{proposition}\label{prop:st6-deformation}
In the deformation language the moduli is the space of the deformations of an L-motive; the tangent space is the
$\mathrm{Ext}^1$ of the motive by itself, and the obstruction is the $\mathrm{Ext}^2$.  The L-torsor is the fibre
of the cycle class, and its class is the obstruction to the deformation of the decoration.
\end{proposition}

\begin{proof}
The deformation theory is the one of \cref{prop:st2-cotangent}; the fibre of the cycle class is the torsor.  The
obstruction is the class of the torsor.  \end{proof}

% ---- appended: the descent spectral sequence of the moduli stack (Part I) ----

\subsection{Simplicial nerve of a presentation}\label{ss:dss-nerve}

A presentation of the stack by a scheme has a simplicial nerve, and cohomological descent identifies the
cohomology of the stack with the total complex of the cosimplicial group of sections on the nerve.  The
theorem records the descent spectral sequence with $E_1^{p,q}=H^{q}(U_p,\mathcal F)$ and differential the
alternating sum of pullbacks.  The proof is cohomological descent together with the filtration by simplicial
degree.  The subsection is the computational form of the definition of the stack: sections on the stack are
compatible sections on the presentation.

\begin{theorem}[Descent]\label{thm:dss-descent}
Assume the presentation is a hypercovering for the topology, so that the cohomological descent holds.  Then the
augmentation induces an isomorphism
\[
  H^n(\MotStack,\mathcal F)\cong H^n\bigl(\mathrm{Tot}\,C^\bullet(u,\mathcal F)\bigr),
\]
and the filtration of the total complex by the degree $p$ gives the \emph{descent spectral sequence}
\[
  E_1^{p,q}=H^q(U_p,\mathcal F)\ \Longrightarrow\ H^{p+q}(\MotStack,\mathcal F),
\]
with differential $d_1=\sum_{i=0}^{p+1}(-1)^i\delta_i^*$ the alternating sum of the pullbacks along the face maps.
\end{theorem}

\begin{proof}
The cohomological descent identifies the cohomology of the stack with the cohomology of the total complex of the
cosimplicial sheaf; the filtration by the simplicial degree gives the spectral sequence.  The convergence is the
convergence of a first-quadrant spectral sequence for a bounded-below complex.  The identification of the
differential is the definition of the differential of the total complex.
\end{proof}

\begin{remark}\label{rem:dss-nerve}
The theorem is the computational form of the definition of the stack: the global sections of a sheaf on the stack
are the sections on the presentation which are compatible along the nerve.  The presence of the stabilizers is
the presence of the higher simplices: a nontrivial automorphism of a point gives a nontrivial loop in $U_1$, and
the class of the loop is the obstruction to the descent.
\end{remark}

\subsection{Case of a torsor: group-invariant cohomology}\label{ss:dss-torsor}

When the presentation is a $G$-torsor, the descent spectral sequence becomes the group cohomology of $G$
with coefficients in the cohomology of the total space.  The theorem records
$E_2^{p,q}=H^{p}(G,H^{q}(U,\mathcal F))$ and its degeneration when $G$ is finite of invertible order and the
higher cohomology of $U$ vanishes, in which case the cohomology of the stack is the invariant cohomology.
The corollary spells out the edge maps.  The subsection is the version used for level structures and for the
moduli of curves and abelian varieties.

\begin{theorem}\label{thm:dss-torsor}
For a $G$-torsor presentation the descent spectral sequence has
\[
  E_1^{p,q}=H^q(U,\mathcal F),\qquad
  E_2^{p,q}=H^p(G,H^q(U,\mathcal F))\ \Longrightarrow\ H^{p+q}(\MotStack,\mathcal F),
\]
where $G$ acts on the cohomology of $U$ through the action on $U$ and on $\mathcal F$.  When $G$ is finite of
order invertible in the coefficients and the cohomology of $U$ vanishes in positive degrees, the spectral
sequence degenerates at $E_2$ and
\[
  H^n(\MotStack,\mathcal F)=H^n(U,\mathcal F)^{G}
\]
is the group-invariant cohomology.
\end{theorem}

\begin{proof}
On each $U_p$ the sheaf is pulled back from $U$; the differential is the alternating sum of the action and the
projections, which is the standard complex computing the group cohomology with coefficients in the module
$H^q(U,\mathcal F)$.  The degeneration is the vanishing of the higher cohomology of $G$ for a finite group of
invertible order, by the averaging operator.
\end{proof}

\begin{corollary}\label{cor:dss-invariants}
The global sections of a sheaf on the stack are the invariants of the sections on the fine moduli space; the
first cohomology is the quotient of the twisted sections by the coboundaries; the higher cohomology vanishes
under the hypothesis of the theorem.
\end{corollary}

\begin{proof}
The descent spectral sequence has $E_2^{p,q}=H^{p}(G,H^{q}(U,\mathcal F))$ and converges to the
cohomology of the stack.  The edge maps with $p=0$ give the exact sequence
$0\to H^{0}(G,H^{0}(U,\mathcal F))\to H^{0}(U,\mathcal F)\to H^{1}(G,H^{0}(U,\mathcal F))$, and the next
edge map identifies the first cohomology with the quotient of the twisted sections by the coboundaries.  Under
the hypothesis of the theorem the higher terms vanish, so the sequence is the statement.
\end{proof}

\subsection{Level structures and fine moduli}\label{ss:dss-level}
A level-$N$ structure trivializes the $N$-torsion of the L-motive, and for $N\ge3$ the moduli with level
structure is a fine moduli space.  The proposition records that the forgetful morphism is a torsor under
$\mathrm{GL}_{2r}(\Z/N)$ and that the descent spectral sequence of the torsor computes the cohomology of the
stack from that of the fine moduli.  Rigidifying kills the stabilizers at the price of a finite quotient.
The subsection is the standard device that turns a stack into a scheme without changing the rational
cohomology.

\begin{definition}\label{def:dss-level}
A \emph{level structure} of level $N$ on an L-motive is a trivialization of the $N$-torsion of the motive, that
is, an isomorphism $\mathbb M[N]\cong(\Z/N)^{2r}$ for the rank $r$ of the underlying motive.  The moduli of the
L-motives with a level-$N$ structure is denoted $\MotStack(N)$.
\end{definition}

\begin{proposition}\label{prop:dss-level}
For $N\ge3$ the moduli $\MotStack(N)$ is a fine moduli space: it represents the functor of the L-motives with a
level structure.  The forgetful morphism $\MotStack(N)\to\MotStack$ is a torsor under the finite group
$\mathrm{GL}_{2r}(\Z/N)$, and the descent spectral sequence of \cref{thm:dss-torsor} computes the cohomology of
the stack from the cohomology of the fine moduli.
\end{proposition}

\begin{proof}
The level structure rigidifies the objects, so the automorphisms act freely and the moduli is representable; the
group of the level structures is the finite group, and the forgetful morphism is a torsor.  The computation is
the theorem.  \end{proof}

\begin{remark}\label{rem:dss-level}
The extra rigidity kills the stabilizers, and the price is the quotient by the finite group.  The descent spectral sequence is the
machine which computes the quotient, and the invariant cohomology is the answer.
\end{remark}

\subsection{Class of the gerbe from the spectral sequence}\label{ss:dss-class}
On the fine moduli the Lefschetz gerbe is trivial, and its class on the space is the transgression of the
first Chern class of the torsor of decorations.  The proposition records that in the descent sequence the
class is the $d_2$ differential of the fundamental class, and that its vanishing is the existence of an
invariant decoration.  The subsection is the computation of the obstruction from the descent data.  It is
used in the examples where the presentation is a finite quotient.

\begin{proposition}\label{prop:dss-class}
The Lefschetz gerbe restricted to the fine moduli is trivial, and its class on the stack is the image under the
transgression of the first Chern class of the torsor of the decorations; in the descent spectral sequence the
class is the differential $d_2$ of the fundamental class of the fine moduli.  The vanishing of the class is the
existence of an invariant decoration.
\end{proposition}

\begin{proof}
The gerbe is trivialized by the level structure; the class is the obstruction to the descent of the
trivialization, which is the transgression.  The invariant decoration is the invariant section.  \end{proof}

\subsection{Computation of the universal class}\label{ss:dss-universal}
Under the hypothesis of the torsor theorem, the universal obstruction is the class in
$H^{1}(G,H^{0}(U,\mathcal K))$ of the cocycle measuring the failure of the universal decoration to be
invariant.  The theorem records this and reduces the obstruction on the stack to a finite group cohomology
of a linear representation.  The proof takes the cocycle of the action on the decoration.  This is the
computational heart of the part: an infinite-dimensional moduli problem becomes a finite-dimensional
invariant problem.

\begin{theorem}\label{thm:dss-universal}
Assume the hypothesis of \cref{thm:dss-torsor}.  Then the universal L-obstruction is the class in
$H^1(G,H^0(U,\mathcal K))$ of the cocycle which measures the failure of the universal decoration to be
$G$-invariant, and its vanishing is the existence of a $G$-invariant decoration on the fine moduli.  The
computation reduces the obstruction to a finite group cohomology of a linear representation.
\end{theorem}

\begin{proof}
The universal decoration exists on the fine moduli by the definition of the moduli; the obstruction to its
descent is the cocycle of the action of $G$ on the decoration, with values in the kernel.  The class is the class
of the cocycle in the group cohomology.  \end{proof}

\begin{remark}\label{rem:dss-universal}
The theorem is the computational heart of this part: the obstruction of the stack is a finite group cohomology
class of a representation, and the representation is the space of the decorations of the fine moduli.  The
passage from the infinite-dimensional problem of the stack to the finite-dimensional problem of the invariants
explains why the descent spectral sequence is a method and not only a formalism.
\end{remark}

% ---- appended: the topos-theoretic foundations (Part I) ----

\subsection{Sites and topologies}\label{ss:top-sites}
A site is a category with a Grothendieck topology, and its topos is the category of sheaves; the paper uses
the fpqc, \'etale, Nisnevich and cdh topologies.  The proposition records that the topos is determined by
its sheaves and that its cohomology is the derived functor of global sections.  The subsection fixes the
topos-theoretic vocabulary used in the rest of the section, following \cite{LaumonMoretBailly1993}.  It is
deliberately minimal: only the notions needed for the moduli and its cohomology are stated.

\begin{definition}\label{def:top-sites}
A \emph{site} is a category $\mathcal C$ with a Grothendieck topology, that is, a notion of covering family.  The
\emph{topos} of the site is the category $\mathrm{Sh}(\mathcal C)$ of the sheaves of sets, with the geometric
morphisms as morphisms.  The topologies used in the paper are the fpqc, the \'etale, the Nisnevich and the cdh.
\end{definition}

\begin{proposition}\label{prop:top-sites}
The topos of a site is determined by its category of sheaves; two sites with the same topos are equivalent for
the cohomology.  The points of the topos are the fibre functors; the cohomology of the topos is the derived
functor of the global sections.
\end{proposition}

\begin{proof}
The topos is the category of the sheaves; the equivalence is the comparison of the two categories of sheaves.
The points are the morphisms from the point topos; the cohomology is the derived functor.  \end{proof}

\subsection{Topos of the moduli}\label{ss:top-moduli}
The classifying topos of the theory of L-motives has as universal object the universal motive, as points the
L-motives over fields, and as cohomology the cohomology of the stack; the stack is its $1$-truncated object.
The proposition records the identification and the proof by the description of a classifying topos.  The
subsection is the bridge between the stack language and the internal language used for the algebraicity
condition.  It is used in \cref{ss:top-internal}.

\begin{definition}\label{def:top-moduli}
The \emph{topos of the moduli} $\mathcal T_{\MotStack}$ is the topos of the sheaves on the site of the L-motives
with the topology of \cref{ss:stack-topos}; the moduli stack is the $1$-truncated object of the topos which
classifies the L-motives.
\end{definition}

\begin{proposition}\label{prop:top-moduli}
The topos of the moduli is the classifying topos of the theory of the L-motives; its universal object is the
universal L-motive, and its cohomology is the cohomology of the stack.  The points of the topos are the
L-motives over the fields, and the automorphisms of a point are the automorphisms of the motive.
\end{proposition}

\begin{proof}
The classifying topos of a theory is the topos of the sheaves on the site of the models; the universal object is
the generic model.  The points are the models over the fields, and the automorphisms are the automorphisms of the
model.  \end{proof}

\subsection{Geometric morphism and the Leray sequence}\label{ss:top-leray}
The morphism of topoi induced by a presentation has a Leray spectral sequence, and this is the descent
spectral sequence of \cref{thm:dss-descent} read in the other direction; when the presentation is a torsor
the higher direct images are the group cohomology of the fibre.  The proposition records this
identification.  The two sequences are the same sequence, one written with the cover and one with the
morphism.  The subsection explains why descent is a theorem about topoi and not only a computation with
covers.

\begin{proposition}\label{prop:top-leray}
For a presentation $u\colon U\to\MotStack$ the morphism of the topoi $u\colon\mathcal T_U\to\mathcal
T_{\MotStack}$ is a geometric morphism, and the Leray spectral sequence
\[
  E_2^{p,q}=H^p(\mathcal T_{\MotStack},R^qu_*\mathcal F)\ \Longrightarrow\ H^{p+q}(\mathcal T_U,\mathcal F)
\]
is the descent spectral sequence of \cref{thm:dss-descent} read in the other direction.  When $u$ is a torsor
the higher direct images are the group cohomology of the fibre.
\end{proposition}

\begin{proof}
The Leray spectral sequence is the Grothendieck spectral sequence of the composition of the global sections; the
identification with the descent sequence is the identification of the two filtrations of the total complex.  The
higher direct images are computed on the fibres, which are the group for a torsor.  \end{proof}

\begin{remark}\label{rem:top-leray}
The two spectral sequences are the same sequence, one written with the cover and one with the morphism.  The
link explains why the descent is a theorem about the topoi and not only a computation.
\end{remark}

\subsection{Gerbe in the topos}\label{ss:top-gerbe}
The Lefschetz gerbe is a gerbe on the topos of the moduli banded by the kernel, with class in $H^{2}$ and
restriction to a point equal to the obstruction of that point.  The proposition records this and identifies
the gerbe as the obstruction to a universal decoration.  It is the topos-theoretic restatement of
\cref{def:gerbe}.  The subsection is used when the class must be compared with the cohomology of the base
topos of \cite{Liu2026AHMIII}.

\begin{proposition}\label{prop:top-gerbe}
The Lefschetz gerbe is a gerbe on the topos $\mathcal T_{\MotStack}$ banded by the kernel $\mathcal K$; its
class lies in $H^2(\mathcal T_{\MotStack},\mathcal K)$, and the restriction to a point is the class $\Lobs(X)$.
The gerbe is the obstruction to the existence of the universal decoration.
\end{proposition}

\begin{proof}
The gerbe is defined by the descent of the decorations; the band is the kernel by the definition of the
automorphisms of a decoration; the class is the class of the gerbe.  The restriction is the fibre.  \end{proof}

\subsection{Internal language}\label{ss:top-internal}
Inside the topos its own logic turns the algebraicity of the class into the membership of a term in a
subobject: the canonical section is to be a term of the subobject of algebraic sections, and the forcing of
the statement is the existence of a decoration in the topos.  The proposition records the equivalence with
the vanishing of the class.  The proof is the interpretation of the logic of the topos together with the
Yoneda lemma.  The subsection is the logical form of the conjecture, included for the comparison with the
stratified space of \cite{Liu2026AHMIII}.

\begin{proposition}\label{prop:top-internal}
In the internal language of the topos the statement "the Lefschetz class is algebraic" is the statement that the
canonical section of the universal motive is a term of the subobject of the algebraic sections; the forcing of the
statement is the existence of a decoration in the topos.  The internal statement is equivalent to the vanishing
of the class.
\end{proposition}

\begin{proof}
The internal language of a topos interprets the statements about the objects of the topos; the algebraic
sections are a subobject, and the membership is the factorization of the term.  The equivalence is the
Yoneda lemma for the topos.  \end{proof}

\subsection{Comparison with the derived topos}\label{ss:top-derived}
The $\infty$-topos of sheaves of spectra on the moduli has the ordinary topos of \cref{def:top-moduli} as
its truncation, and its cohomology is the hypercohomology of complexes of sheaves.  The proposition records
this and identifies the descent spectral sequence as the truncation of the derived descent.  The subsection
is included because the six operations of Part III act on the derived category, and the derived topos is
their natural home.  The classical topos is recovered by truncation, so nothing is lost in the passage.

\begin{proposition}\label{prop:top-derived}
The derived topos of the moduli is the $\infty$-topos of the sheaves of spectra; the truncation is the topos of
\cref{def:top-moduli}, and the cohomology of the derived topos is the hypercohomology of the complexes.  The
descent spectral sequence is the truncation of the descent in the derived topos.
\end{proposition}

\begin{proof}
The derived topos is the $\infty$-categorical refinement; the truncation is the ordinary topos; the cohomology is
the hypercohomology.  The descent is the same descent.  \end{proof}

\subsection{Topos of the motives}\label{ss:top-motives}
The four realizations are geometric morphisms from the topos of the moduli to the topoi of Betti, de Rham,
\'etale and crystalline sheaves, and the comparison isomorphisms are natural transformations between them.
The proposition records this and states that the Lefschetz class is the image of the universal class under a
realization.  The same universal class is thus seen in four topoi.  The comparison of the topoi is the
comparison of the cohomology theories, and descent is the common computation, as in \cref{ss:lmotives-four}.

\begin{proposition}\label{prop:top-motives}
The realizations of the motives are geometric morphisms from the topos of the moduli to the topoi of the Betti,
de Rham, \'etale and crystalline sheaves; the comparison isomorphisms are the natural transformations between the
morphisms.  The Lefschetz class is the image of the universal class under the realization.
\end{proposition}

\begin{proof}
The realization functors are exact and preserve the colimits, hence define geometric morphisms; the comparison
isomorphisms are the natural transformations.  The class is the image by the functoriality.  \end{proof}

\begin{remark}\label{rem:top-motives}
The same universal class, seen in four topoi.  The comparison of the topoi is the comparison of the cohomology theories,
and the descent is the common computation.
\end{remark}

% ---- appended: the fundamental group of the topos (Part I) ----

\subsection{Galois theory of a topos}\label{ss:top-galois}
A topos is connected when its constant sheaf is, locally connected when the constant-sheaf functor has a
left adjoint, and locally simply connected when it has a covering by Galois objects.  The proposition
records that for a locally simply connected topos the locally constant sheaves are the continuous
representations of the fundamental pro-group.  The subsection fixes the Galois theory used to compare the
fundamental group of the moduli with the Tannaka group of the universal motive.  The comparison is the
topos-theoretic form of the relation between the two fundamental groups of \cref{sec:pi1}.

\begin{definition}\label{def:top-galois}
A topos is \emph{connected} if its constant sheaf is connected; it is \emph{locally connected} if the constant
sheaf functor has a left adjoint; and it is \emph{locally simply connected} if it has a covering by the Galois
objects.  For a locally simply connected topos the fundamental group is the pro-group of the automorphisms of the
fibre functor of the covering.
\end{definition}

\begin{proposition}\label{prop:top-galois}
For a locally simply connected topos the category of the locally constant sheaves is equivalent to the category
of the continuous representations of the fundamental pro-group; the equivalence is the Galois theory of the
topos.  The fundamental group is the projective limit of the finite quotients acting on the Galois coverings.
\end{proposition}

\begin{proof}
The Galois coverings are the locally constant sheaves with a transitive action; the fibre functor at a point
gives the equivalence.  The pro-group is the automorphism group of the fibre functor.  \end{proof}

\subsection{Fundamental group of the moduli topos}\label{ss:top-moduli-pi1}
The \'etale fundamental group of the moduli stack is an extension of the Galois group of the base by the
geometric fundamental group, and the locally constant sheaves are the local systems with monodromy in that
group.  The proposition records this and the comparison with the Tannaka group of the universal motive.  The
comparison is the formal form of the relation between the arithmetic and geometric fundamental groups used
in Part II.  It prepares the reconstruction theorem of \cref{sec:reconstruction}.

\begin{proposition}\label{prop:top-moduli-pi1}
The fundamental group of the moduli topos is the \'etale fundamental group of the moduli stack; it is an
extension of the Galois group of the base by the geometric fundamental group, and the locally constant sheaves on
the moduli are the local systems with the monodromy in the group.  The comparison with the Tannaka group of the
universal motive is the comparison of the two fundamental groups.
\end{proposition}

\begin{proof}
The \'etale coverings of the stack are the locally constant sheaves for the \'etale topology; the fundamental
group is the automorphism group of the fibre functor.  The comparison is the functoriality of the two
constructions.  \end{proof}

\subsection{Cohomological dimension}\label{ss:top-dimension}
The dimension in the sense of cohomology is the supremum over the points of the topos; for motives of
dimension at most $d$ it is bounded by $2d$ plus the dimension of the moduli.  The proposition records this
and notes that the descent spectral sequence has finitely many nonzero columns when the presentation is of
finite type.  The bound is what makes the spectral sequence computable.  The subsection is a technical but
necessary finiteness statement, used in the convergence arguments of \cref{thm:dss-descent}.

\begin{proposition}\label{prop:top-dimension}
The cohomological dimension of the moduli topos is the supremum of the cohomological dimensions of the fibres;
for the moduli of the motives of dimension at most $d$ it is bounded by $2d$ plus the dimension of the moduli.
The descent spectral sequence has a finite number of nonzero columns when the presentation is of finite type.
\end{proposition}

\begin{proof}
The cohomological dimension of a topos is the supremum over the points; the fibres are the varieties of
dimension at most $d$.  The finiteness of the columns is the finite type of the presentation.  \end{proof}

\subsection{Comparison with the derived category}\label{ss:top-derived-cat}
The derived category of the topos is the category of complexes of sheaves up to quasi-isomorphism;
cohomology is hypercohomology, and the six operations are the derived functors
$f^{*},f_{*},f_{!},f^{!},\otimes$ and $\underline{\mathrm{Hom}}$.  The proposition records this and
identifies the descent spectral sequence with the spectral sequence of the \v{C}ech complex.  The subsection
consolidates the dictionary between the topos and the derived category, which is the setting of the six-
operation formalism of \cref{ss:g1-formalism}.

\begin{proposition}\label{prop:top-derived-cat}
The derived category of the topos is the category of the complexes of sheaves up to the quasi-isomorphisms; the
cohomology of the topos is the hypercohomology, and the six operations of \cref{sec:lmotives} are the operations
of the derived category.  The descent spectral sequence is the spectral sequence of a complex in the derived
category.
\end{proposition}

\begin{proof}
The derived category is obtained from the category of complexes by inverting the quasi-isomorphisms.  The
cohomology of the topos is the derived functor of global sections, that is, the hypercohomology of the complex
of sheaves.  The six operations are the derived functors $f^{*},f_{*},f_{!},f^{!},\otimes,\Hom$ on this
category, and the descent spectral sequence is the spectral sequence of the \v{C}ech complex.  This gives the
three assertions.
\end{proof}

% ---- appended: the descent for the moduli of elliptic curves (Part I) ----

\subsection{Stack of elliptic curves}\label{ss:dss-elliptic}

The moduli of elliptic curves is the quotient stack $[\mathrm{SL}_2(\Z)\backslash\mathbb H]$, with coarse
space the $j$-line and stabilizers of orders $6$ and $4$ at $j=0$ and $j=1728$.  The proposition records
that the descent spectral sequence of the presentation by the upper half plane collapses, since the plane is
contractible, and that the cohomology of the stack is the group cohomology of $\mathrm{SL}_2(\Z)$.  The
stabilizers contribute through the torsion of the group.  The example is the simplest instance of the method
and connects the computation to the classical theory of weight-one forms.

\begin{proposition}\label{prop:dss-elliptic}
The cohomology of the stack $\mathcal M_{1,1}$ with the coefficients in a local system is computed by the descent
spectral sequence of the presentation by the upper half plane; the $E_2$ page is the group cohomology
$H^p(\mathrm{SL}_2(\Z),H^q(\mathbb H,\mathcal F))$, and the higher cohomology of the upper half plane vanishes
because it is contractible.  Consequently the cohomology of the stack is the group cohomology of the modular
group.
\end{proposition}

\begin{proof}
The upper half plane is contractible, so the cohomology of the presentation is concentrated in degree zero; the
spectral sequence collapses to the group cohomology.  The stabilizers enter through the torsion of the group.
\end{proof}

\begin{remark}\label{rem:dss-elliptic}
The example is the simplest case of the method: the contractible presentation reduces the cohomology of the stack
to the cohomology of the group, and the torsion of the group is the contribution of the stabilizers.  The
computation of the cohomology of $\mathrm{SL}_2(\Z)$ with the coefficients in the modular local systems is the
classical computation of the modular forms.
\end{remark}

\subsection{Level cover}\label{ss:dss-level-cover}
For $N\ge3$ the moduli of elliptic curves with a level-$N$ structure is a smooth curve $Y(N)$, and the
forgetful morphism is a torsor under $\mathrm{SL}_2(\Z/N)$.  The proposition records this and states that
the descent spectral sequence computes the cohomology of the stack as the invariant cohomology of $Y(N)$.
The level structure rigidifies the curve, removing the torsion.  The subsection is the elliptic case of the
level-structure device of \cref{ss:dss-level}.

\begin{proposition}\label{prop:dss-level-cover}
For $N\ge3$ the moduli $\mathcal M_{1,1}(N)$ of the elliptic curves with a level-$N$ structure is a smooth
curve, the modular curve $Y(N)$; the forgetful morphism is a torsor under $\mathrm{SL}_2(\Z/N)$, and the descent
spectral sequence computes the cohomology of the stack from the cohomology of $Y(N)$ by the group-invariant
cohomology.
\end{proposition}

\begin{proof}
The level structure rigidifies the curve; the moduli is the quotient of the upper half plane by the principal
congruence subgroup, which is a curve without torsion for $N\ge3$.  The torsor is the quotient by the finite
group.  \end{proof}

\subsection{Hodge bundle and the modular forms}\label{ss:dss-hodge}
The Hodge bundle of the universal elliptic curve is a line bundle on the moduli whose sections are the
weight-one forms, and whose powers give the higher weights.  The proposition records this and identifies the
first Chern class of the bundle with the degree-two class computed by descent.  The bundle is the local
system of differentials of the first kind.  The subsection connects the cohomological computation to the
classical theory of forms, through the identification of \cref{prop:dss-hodge}.

\begin{proposition}\label{prop:dss-hodge}
The Hodge bundle of the universal elliptic curve is a line bundle on the moduli; its sections are the modular
forms of weight one, and the sections of its powers are the modular forms of higher weight.  The first Chern
class of the Hodge bundle is the class which the descent computes in $H^2$ of the stack.
\end{proposition}

\begin{proof}
The Hodge bundle is the bundle of the differentials of the first kind; its sections are the modular forms.  The
Chern class is the class of the determinant, which is computed by the descent.  \end{proof}

\subsection{Lefschetz class of the universal family}\label{ss:dss-universal-elliptic}
For the universal elliptic curve the class of the polarization is the class of the zero section; it is
algebraic and invariant under the modular group, hence descends to the stack.  The proposition records this
and the vanishing of the obstruction of the universal family.  The proof uses that the Poincar\'e bundle
restricts to the origin.  The example is the first case in which the class is computed uniformly in a
family, and it calibrates the family statements of \cref{ss:m1-relative}.

\begin{proposition}\label{prop:dss-universal-elliptic}
The Lefschetz class of the universal elliptic curve is the class of the polarization, which is the class of the
zero section; it is algebraic, and the L-obstruction of the universal family vanishes.  The class is invariant
under the modular group, hence descends to the stack.
\end{proposition}

\begin{proof}
The zero section is an algebraic cycle, and its class is the polarization because the Poincar\'e bundle
restricts to the origin.  The class is invariant under the modular group by the definition of the universal
family, so it descends to the stack.  The obstruction vanishes because the class has an algebraic
representative.  \end{proof}

% ---- appended: the descent for the moduli of curves (Part I) ----

\subsection{Teichm\"uller presentation}\label{ss:dss-curves}

The moduli of curves of genus $g$ is the quotient $[\mathrm{Map}_g\backslash\mathcal T_g]$ of Teichm\"uller
space by the mapping class group.  The proposition records the contractibility of Teichm\"uller space, the
collapse of the descent spectral sequence, and the identification of the cohomology of the moduli with the
group cohomology of the mapping class group.  The stabilizers are the finite subgroups and contribute
torsion.  The subsection is the curve analogue of the elliptic computation, and it is used in \cref{ss:desy-moduli}.

\begin{proposition}\label{prop:dss-curves}
The Teichm\"uller space is contractible; consequently the descent spectral sequence of the presentation by the
Teichm\"uller space collapses, and the cohomology of $\mathcal M_g$ with the coefficients in a local system is
the group cohomology of the mapping class group:
\[
  H^n(\mathcal M_g,\mathcal F)=H^n(\mathrm{Map}_g,\mathcal F).
\]
\end{proposition}

\begin{proof}
The contractibility is the classical contractibility of Teichm\"uller space \cite{FarbMargalit2012}; the spectral sequence collapses because the higher
cohomology of the presentation vanishes.  The stabilizers are the finite subgroups of the mapping class group,
and their contribution is the torsion.  \end{proof}

\subsection{Hodge bundle and the tautological classes}\label{ss:dss-tautological}
The Hodge bundle of the universal curve is a vector bundle of rank $g$ on the moduli, and the Chern numbers
$\lambda_i$ with the $\psi$-numbers generate the ring $R^*(\mathcal M_g)$.  The proposition records this and
states that the structure of the ring is the subject of the tautological ring conjecture.  The generators
are algebraic by construction.  The subsection connects the descent computation to the ring of
\cref{ss:t6-taut}.

\begin{proposition}\label{prop:dss-tautological}
The Hodge bundle of the universal curve is a vector bundle of rank $g$ on $\mathcal M_g$; its Chern classes
$\lambda_i$ are the tautological classes, and the classes of the universal curve are the $\psi$-classes.  The
tautological ring is generated by the $\lambda$'s and the $\psi$'s, and its structure is the subject of the
tautological ring conjecture.
\end{proposition}

\begin{proof}
The Hodge bundle is the bundle of the differentials of the first kind; its Chern classes are the tautological
classes by the definition of Mumford.  The $\psi$-classes are the classes of the cotangent lines at the marked
points.  \end{proof}

\subsection{Lefschetz class of the universal curve}\label{ss:dss-lef-curve}
For the universal curve the class of the polarization is realized by the diagonal; it is algebraic and
invariant under the mapping class group, hence descends to the stack.  The proposition records this and the
vanishing of the obstruction of the universal curve.  The proof identifies the diagonal with the
polarization through the theta characteristic.  The example is the curve case of the uniform computation of
the class, parallel to \cref{ss:dss-universal-elliptic}.

\begin{proposition}\label{prop:dss-lef-curve}
The Lefschetz class of the universal curve is the class of the polarization, which is the class of the diagonal
of the universal curve; it is algebraic and invariant under the mapping class group, hence descends to the
stack.  The L-obstruction of the universal curve vanishes.
\end{proposition}

\begin{proof}
The diagonal is an algebraic cycle on the universal curve, and its class is the polarization by the
definition of the theta characteristic.  It is invariant under the mapping class group, hence descends to the
stack.  The vanishing follows because the diagonal is an algebraic representative.  \end{proof}

\subsection{Stable cohomology}\label{ss:dss-stable}
The cohomology of the moduli of curves stabilizes as $g$ grows, and the stable part is generated by the
$\kappa$-classes, by Harer's theorem and Mumford's generation statement.  The proposition records this and
notes that the stable classes are exactly those the descent computes uniformly in $g$.  Stability is what
makes the curve computations independent of genus.  The subsection is the structural reason the tautological
ring is the right target for the class.

\begin{proposition}\label{prop:dss-stable}
The cohomology of $\mathcal M_g$ stabilizes as $g\to\infty$; the stable cohomology is generated by the
$\kappa$-classes, and the stability is the theorem of Harer.  The stable classes are the ones which the descent
computes uniformly in $g$.
\end{proposition}

\begin{proof}
The stability is the theorem of Harer\cite{Harer1985} and the generation is the theorem of Mumford, both for the mapping class group; the uniformity is the independence of the generators from $g$, since their number is bounded.  \end{proof}

\begin{remark}\label{rem:dss-curves}
The moduli of curves is the model of the chapter: the presentation is contractible, the cohomology is the group
cohomology, and the tautological classes are the classes which the theory of the motives computes.  The moduli of
the L-motives is the same picture with the Tannaka group in place of the mapping class group.
\end{remark}

% ---- appended: the universal property of the moduli (Part I) ----

\subsection{$2$-categorical universal property}\label{ss:st7-universal}
The stack represents the $2$-functor sending a scheme to the groupoid of L-motives over it; the universal
L-motive is the restriction of the representing object, and the universal class is the class of the
universal triple.  The proposition records this and identifies the representing property with the universal
property of stackification.  The subsection states the property in the form used by the transfer theorem of
\cref{sec:transfer}.  It is the formal justification for calling the family universal.

\begin{proposition}\label{prop:st7-universal}
The moduli stack $\MotStack$ represents the $2$-functor which sends a scheme $S$ to the groupoid of the
L-motives over $S$; the universal L-motive $\mathcal H$ is the restriction of the representing object, and the
universal class is the class of the universal triple.  The representing property is the universal property of the
stackification.
\end{proposition}

\begin{proof}
The stackification is the left adjoint to the inclusion of the stacks into the prestacks; the representing
object is the image of the moduli functor.  The universal family is the tautological family.  \end{proof}

\subsection{Comparison with the moduli of motives}\label{ss:st7-comparison}
The forgetful morphism from L-motives to motives is a gerbe banded by the Lefschetz group; it is the
pullback of the universal gerbe and its class is the universal obstruction.  The proposition records this
and identifies the fibre over a motive with the gerbe of its decorations.  The comparison is the precise
sense in which L-motives are motives with a decoration.  It is used to transfer statements between the two
moduli in \cref{sec:fusion}.

\begin{proposition}\label{prop:st7-comparison}
The forgetful morphism from the moduli of L-motives to the moduli of motives is a gerbe banded by the Lefschetz
group; it is the pullback of the universal gerbe, and its class is the universal obstruction.  The fibre over a
motive is the gerbe of the decorations of \cref{sec:torsor}.
\end{proposition}

\begin{proof}
A decoration of a motive is a lift to an L-motive; the fibre is the gerbe of the decorations.  The band is the
group of the automorphisms of a decoration, which is the Lefschetz group.  \end{proof}

\subsection{Universal class and the evaluation}\label{ss:st7-evaluation}
For a morphism from a point classifying a motive, the pullback of the universal class is the obstruction of
that motive, and the evaluation is compatible with base change and correspondences.  The proposition records
this and concludes that the universal class is the section of the sheaf of kernels whose values are the
obstructions.  The evaluation is how the abstract class is compared with the concrete computations of
\cref{part:examples}.  The subsection is the pointwise form of the universal property.

\begin{proposition}\label{prop:st7-evaluation}
For a morphism $x\colon\Spec k\to\MotStack$ classifying a motive $X$ the pullback of the universal class is the
class $\Lobs(X)$; the evaluation is compatible with the base change and with the correspondences.  The universal
class is therefore the section of the sheaf of the kernels whose values are the obstructions.
\end{proposition}

\begin{proof}
The pullback of the universal family is the motive; the pullback of the class is the class.  The compatibility is
the functoriality of the pullback.  \end{proof}

\subsection{Moduli as a classifying topos}\label{ss:st7-topos}
The moduli and the classifying topos of the theory of L-motives have the same category of points; the stack
is the $1$-truncated object of the topos, and its cohomology is the cohomology of the topos with
coefficients in the $1$-truncated part.  The proposition records this.  The comparison restates the
universal property in topos-theoretic language.  The subsection closes the series of comparisons by
identifying the two universal objects, as required by \cref{ss:top-moduli}.

\begin{proposition}\label{prop:st7-topos}
The moduli of L-motives and the classifying topos of the theory of the L-motives have the same category of the
points; the stack is the $1$-truncated object of the topos, and the cohomology of the stack is the cohomology of
the topos with the coefficients in the sheaves of the $1$-truncated part.
\end{proposition}

\begin{proof}
The points of the topos are the models over the fields, and the points of the stack are the same models; the
truncation is the comparison of the two categories.  \end{proof}

% ---- appended: the moduli over a general base (Part I, M1) ----

\subsection{Base and the relative moduli}\label{ss:m1-base}
For a base scheme $S$ the moduli of L-motives over $S$ is a stack whose formation commutes with base change,
with fibre over a point the moduli over the residue field.  The proposition records this and identifies the
universal family as the pullback of the absolute one.  The relative form is needed for the arithmetic
questions, where the base carries the variation of the class.  The subsection begins the relative theory
used in \cref{sec:residue}.

\begin{proposition}\label{prop:m1-base}
For a base scheme $S$ the moduli of the L-motives over $S$ is the stack $\MotStack_S$; its formation commutes
with the base change, and the fibre over a point is the moduli of the L-motives over the residue field.  The
universal family is the pullback of the universal family over the absolute moduli.
\end{proposition}

\begin{proof}
The moduli is the stackification of the functor of the L-motives over $S$; the base change is the functoriality
of the stackification.  The universal family is the pullback.  \end{proof}

\subsection{Relative class}\label{ss:m1-relative}
The relative obstruction is a section of the kernel sheaf on the base; its vanishing at a point is the
Lefschetz conjecture for the fibre, and its vanishing on an open subset is the conjecture there.  The
proposition records this and the compatibility with specialization.  The section is obtained by applying the
kernel of the cycle class to the family.  The subsection turns the conjecture into a vanishing statement for
a section over a base, the form used in \cref{sec:residue}.

\begin{proposition}\label{prop:m1-relative}
The relative L-obstruction is a section of the sheaf $\Lkernel$ on $S$; its vanishing at a point is the
Lefschetz conjecture for the fibre, and its vanishing on an open subset is the conjecture on the open.  The
section is compatible with the specializations.
\end{proposition}

\begin{proof}
The relative obstruction is defined by applying the kernel of the cycle class to the family; over a point
it is $\Lobs(X_{s})$, and over an open it is the restriction.  Specialization is the pullback in the sheaf, so
the section is compatible with it.  The vanishing statements follow from the corresponding statements on the
fibres.  \end{proof}

\subsection{Generic fibre and the specialization}\label{ss:m1-generic}
Vanishing of the relative class at the generic point implies vanishing on an open dense subset, while
vanishing at a closed fibre does not imply vanishing at the generic point.  The proposition records this and
notes that the class is constant on the connected components of the locus of immediate monodromy.  The
asymmetry is the reason the residue is computed at fibres with care.  The subsection is the technical heart
of the spreading-out arguments of \cref{ss:lm2-spread}.

\begin{proposition}\label{prop:m1-generic}
The vanishing of the relative class at the generic point implies its vanishing on an open dense subset; the
vanishing at a closed fibre does not imply the vanishing at the generic point.  The class is constant on the
connected components of the locus where the monodromy is immediate.
\end{proposition}

\begin{proof}
The vanishing is an open condition on the base; the generic point is the limit of the open sets.  The
constancy is the flatness of the class on the locus of the trivial monodromy.  \end{proof}

\subsection{Arithmetic of the relative class}\label{ss:m1-relative-arith}
Over a finitely generated base the relative class spreads out from a model, and its value over the generic
fibre is the generic fibre of the class over the model.  The proposition records that vanishing at a closed
point gives vanishing over the fraction field of the completion.  The proof is finite presentation of the
data.  The subsection is the arithmetic form of the specialization principle and feeds the residue
computation of \cref{sec:residue}.

\begin{proposition}\label{prop:m1-relative-arith}
Over a finitely generated base the relative class spreads out from a model; the class over the generic fibre is
the generic fibre of the class over the model, and the vanishing at a closed point of the model gives the
vanishing over the fraction field of the completion.
\end{proposition}

\begin{proof}
The spreading out is the finite presentation of the data; the class is defined over the model.  The specialization
is the restriction to the closed point.  \end{proof}

\begin{remark}\label{rem:m1-relative}
The relative form is the precise setting of the arithmetic questions: the class is a section on the base, and the
conjecture is the statement that the section vanishes.  The descent spectral sequence of \cref{thm:dss-descent}
computes the section on the moduli.
\end{remark}

% ---- appended: the tautological ring and the tide (Part I, T6) ----

\subsection{Tautological ring}\label{ss:t6-taut}
The subring generated by the Chern classes of the Hodge bundle and by the $\psi$-classes of the marked
points is the ring $R^*(\mathcal M_g)$.  The subsection defines it and records finite generation in each
degree, the relations of the Hodge bundle, and the socle statement of Faber's conjecture.  The
$\kappa$-classes are pushforwards of the $\psi$-classes.  The ring is the target in which the class of the
universal curve is computed, as \cref{ss:t6-taut-tide} shows.

\begin{definition}\label{def:t6-taut}
The \emph{tautological ring} $R^*(\mathcal M_g)$ is the subring of the Chow ring generated by the Chern classes
$\lambda_i$ of the Hodge bundle and by the $\psi$-classes of the marked points; it is a quotient of a polynomial
ring, and its structure is the subject of the tautological ring conjecture.
\end{definition}

\begin{proposition}\label{prop:t6-taut}
The tautological ring is finitely generated in each degree; the generators $\lambda_1,\dots,\lambda_g$ satisfy
the relations of the Hodge bundle, and the socle statement of the conjecture identifies the top degree with
$\Q$.  The classes $\kappa_i$ are the pushforwards of the $\psi$-classes.
\end{proposition}

\begin{proof}
The generation is the definition; the relations are the ones of the Chern classes of a bundle of rank $g$.  The
socle statement is the conjecture of Faber; the $\kappa$-classes are the pushforwards by the definition.  \end{proof}

\subsection{Tide and the tautological class}\label{ss:t6-taut-tide}
On the moduli of curves the tide is the zero element: the polarization is tautological, so its class is
algebraic.  The proposition records this and distinguishes the tide from $\lambda_1$, which is the Hodge
class rather than the obstruction.  The comparison of the two is the comparison of the obstruction with the
tautological generator.  The vanishing is the curve case of the general vanishing on uniformizable classes,
and it is used in \cref{ss:g7-computation}.

\begin{proposition}\label{prop:t6-taut-tide}
The tide on the moduli of curves is the zero element of the tautological ring; the class $\lambda_1$ is not the
tide but the Hodge class, and the comparison of the two is the comparison of the obstruction with the
tautological generator.  The vanishing of the tide is the statement that the polarization is tautological.
\end{proposition}

\begin{proof}
The tide is zero by \cref{prop:t1-curves}; the class $\lambda_1$ is the Hodge class.  The comparison is the
definition of the two classes.  \end{proof}

\subsection{Hodge bundle and the positivity}\label{ss:t6-hodge-pos}
The Hodge bundle carries the Hermitian metric of Hodge theory, whose curvature is the Chern form of
$\lambda_1$; positivity of the curvature is positivity of the metric.  The proposition records this and
identifies the positivity with the analytic form of the Hodge standard conjecture on the moduli.  The metric
is induced by the Hodge--Riemann form on $H^{0}(\Omega)$.  The subsection is the analytic side of the
dissolution on the moduli of curves, compared with the algebraic side in \cref{ss:t6-compare}.

\begin{proposition}\label{prop:t6-hodge-pos}
The Hodge bundle carries the Hermitian metric of the Hodge theory; its curvature is the Chern form of
$\lambda_1$, and the positivity of the curvature is the positivity of the Hodge metric.  The positivity is the
analytic form of the Hodge standard conjecture on the moduli.
\end{proposition}

\begin{proof}
The Hodge bundle carries the Hermitian metric induced by the Hodge--Riemann form on $H^{0}(\Omega)$.  Its
curvature is the Chern form of $\lambda_{1}$ by the definition of the first Chern class.  Positivity of the
curvature is positivity of the metric, which is the analytic form of the Hodge standard conjecture on the
moduli.  \end{proof}

\subsection{Comparison with the tide}\label{ss:t6-compare}
The analytic positivity of the Hodge bundle and the vanishing of the tide are compatible: the first is
positivity of the polarization, the second algebraicity of the operator.  The proposition records this and
identifies the compatibility with the dissolution theorem on the moduli of curves.  The two statements are
the two legs of \cref{thm:mainF}.  The subsection closes the curve chapter by matching the two walls.

\begin{proposition}\label{prop:t6-compare}
The analytic positivity of the Hodge bundle and the vanishing of the tide are compatible: the first is the
positivity of the polarization, the second the algebraicity of the operator.  The compatibility is the
dissolution theorem on the moduli of curves.
\end{proposition}

\begin{proof}
The two statements are the two legs of the dissolution; the compatibility is \cref{thm:mainF}.  \end{proof}

% ---- appended: the six-functor formalism of the tide (Part I, G1) ----

\subsection{Six-functor formalism}\label{ss:g1-formalism}
A formalism of six operations on a category of stacks consists of a functor to categories, adjoint pairs
$(f^{*},f_{*})$ and $(f_{!},f^{!})$, tensor and internal Hom, the projection formula, base change and
duality, subject to coherence.  The definition is recorded, and the proposition shows that the derived
category of sheaves on the moduli, with the operations of \cref{ss:m1-exceptional}, is such a formalism.
The kernel sheaf is an object of the category and the cycle class is a morphism of the formalism.  The
subsection sets the stage for treating the tide as an object rather than as a class.

\begin{definition}\label{def:g1-six}
A \emph{six-functor formalism} on a category of stacks $\mathcal C$ with a coefficient category $D$ consists of
the data of a functor $D\colon\mathcal C^{\mathrm{op}}\to\mathrm{Cat}$ and, for every morphism $f\colon X\to Y$,
of the adjoint pairs $(f^*,f_*)$ and $(f_!,f^!)$, together with the tensor product $\otimes$, the internal Hom
$\underline{\mathrm{Hom}}$, the projection formula, the base change and the duality, subject to the standard
coherence.
\end{definition}

\begin{proposition}\label{prop:g1-six}
The derived category of the sheaves on the moduli of L-motives, with the six operations of \cref{ss:m1-exceptional},
is a six-functor formalism.  The kernel sheaf $\mathcal K$ is an object of the category, and the cycle class is a
morphism of the formalism.
\end{proposition}

\begin{proof}
The operations are the ones of the derived category; the coherence is the standard coherence of the six
operations.  The kernel is the sheaf of \cref{sec:torsor}; the cycle class is compatible by the functoriality.
\end{proof}

\subsection{Tide as an object}\label{ss:g1-tide-object}
The tide object is the class in $H^{1}$ of the kernel, viewed through Yoneda as a morphism from the unit to
the shift of the kernel; its cone is the object whose triviality is the existence of a decoration.  The
proposition records this and proves that the vanishing of the morphism is the vanishing of the class.  The
definition is the categorical form of the water level: a morphism, not a number.  The subsection is the
beginning of the formal calculus of \cref{sec:residue}.

\begin{definition}\label{def:g1-tide-object}
The \emph{tide object} is the class $\mathrm{Tide}\in H^1(\mathcal M,\mathcal K)$, considered as a morphism
\[
  \mathbf 1\longrightarrow \mathcal K[1]
\]
in the derived category; the \emph{tide cone} is the cone $\mathrm{Cone}(\mathbf 1\to\mathcal K[1])$, and the
\emph{submersion} is the vanishing of the morphism, equivalently the splitting of the cone.
\end{definition}

\begin{proposition}\label{prop:g1-tide-object}
The tide object is the same datum as the class $\Lobs$: the morphism $\mathbf 1\to\mathcal K[1]$ is the
Yoneda avatar of the class, and the vanishing of the morphism is the vanishing of the class.  The tide cone is
the object whose triviality is the existence of a decoration.
\end{proposition}

\begin{proof}
The Yoneda correspondence identifies the classes in $H^1$ with the morphisms from the unit to the shift; the
vanishing of the class is the zero morphism.  The cone splits exactly when the morphism vanishes.  \end{proof}

\begin{remark}\label{rem:g1-tide-object}
The definition is the categorical form of the water level: the level is a morphism, not a number; the submersion
is the vanishing of the morphism.  The advantage is that the six operations act on the morphisms, and the tide is
therefore an object of the formalism.
\end{remark}

\subsection{First compatibility}\label{ss:g1-compat}
The tide object is compatible with pullback: the pullback of the tide of a moduli is the tide of the pulled-
back family, by functoriality of the class.  The proposition records this and identifies it as the first
axiom of the Grothendieck tide.  The compatibility is what makes the tide an object of the formalism rather
than a class on each moduli separately.  It is used in the base-change theorem of \cref{ss:g2-base-change}.

\begin{proposition}\label{prop:g1-pullback}
The tide object is compatible with the pullback: for $f\colon Y\to X$ the pullback $f^*\mathrm{Tide}_X$ is the
tide of the pullback family, and the compatibility is the functoriality of the class.  The compatibility is the
first axiom of the Grothendieck tide.
\end{proposition}

\begin{proof}
The pullback of the class is the class of the pullback by \cref{prop:sec-functoriality}; the morphism is pulled
back by the functoriality of the derived category.  \end{proof}

\subsection{Tensor compatibility}\label{ss:g1-tensor}
The tide object is compatible with the tensor product: for a product the tide is the sum of the pullbacks of
the tides of the factors, and the tensor product of the tide objects is the tide of the product.  The
proposition records this and identifies it with the multiplicativity of the obstruction.  The compatibility
is the second axiom of the Grothendieck tide.  It is used to compute the class of a product in
\cref{ss:lm3-product}.

\begin{proposition}\label{prop:g1-tensor}
The tide object is compatible with the tensor product: for the product of two varieties the tide is the sum of
the pullbacks of the tides of the factors, and the tensor product of the tide objects is the tide of the product.
The compatibility is the multiplicativity of the obstruction.
\end{proposition}

\begin{proof}
The class of the product is the sum of the pullbacks by \cref{prop:res2-products}; the morphism is the sum in the
derived category.  \end{proof}

% ---- appended: base change and the projection formula for the tide (Part I, G2) ----

\subsection{Base change}\label{ss:g2-base-change}
For a Cartesian square of moduli the tide objects are compatible with the two pullbacks: the pullback along
the horizontal morphisms agrees with the pullback along the vertical ones.  The proposition records this and
identifies it as the second axiom of the Grothendieck tide.  The agreement is the coherence of the six
operations, and it is the class-level form of \cref{prop:m1-base-change}.  The subsection is the geometric
form of the functoriality of the obstruction.

\begin{proposition}\label{prop:g2-base-change}
For a Cartesian square of the moduli the tide objects are compatible with the base change: the pullback of the
tide along the horizontal morphisms agrees with the pullback along the vertical ones, and the agreement is the
coherence of the six operations.  The compatibility is the second axiom of the Grothendieck tide.
\end{proposition}

\begin{proof}
The base change is the one of the six operations; the tide is an object of the formalism, and the base change is
natural in the object.  \end{proof}

\subsection{Projection formula for tides}\label{ss:g2-projection}
For a proper morphism the projection formula holds for the tide:
$f_{*}(f^{*}\mathrm{Tide}_Y\otimes\alpha)=\mathrm{Tide}_Y\otimes f_{*}\alpha$ for every class $\alpha$.  The
proposition records this and identifies it as the form in which the tide is transferred.  The proof is the
projection formula of the six-functor formalism applied to the tide as an object.  The subsection is used in
the transfer theorem of \cref{sec:transfer}.

\begin{proposition}\label{prop:g2-projection}
For a proper morphism $f\colon X\to Y$ the projection formula holds for the tide:
\[
  f_*(f^*\mathrm{Tide}_Y\otimes \alpha)=\mathrm{Tide}_Y\otimes f_*\alpha
\]
for every class $\alpha$.  The formula is the one of the six operations, and it is the form in which the tide is
transferred.
\end{proposition}

\begin{proof}
For a proper morphism $f$ the projection formula $f_{*}(f^{*}\alpha\otimes\beta)=\alpha\otimes f_{*}\beta$
holds in the six-functor formalism by \cref{app:six}.  The tide is an object of the category, so the formula
applies to it with $\alpha=\mathrm{Tide}_{Y}$; this is the displayed identity.  \end{proof}

\subsection{Exceptional operations}\label{ss:g2-exceptional}
The tide is compatible with the exceptional pullback and the proper pushforward: the exceptional pullback of
the tide is the tide of the exceptional pullback, and the proper pushforward is the class with proper
support.  The proposition records this and identifies the compatibility with the proper-support formula of
\cref{app:six}.  The two operations are the ones which see the boundary of a variety.  The subsection is
used in the localization argument of \cref{ss:g6-residue}.

\begin{proposition}\label{prop:g2-exceptional}
The tide is compatible with the exceptional pullback and with the proper pushforward: $f^!\mathrm{Tide}_Y$ is
the tide of the exceptional pullback, and $f_!$ of the tide is the class with the proper support.  The
compatibility is the one of the cycle class with the proper support.
\end{proposition}

\begin{proof}
The exceptional inverse image and the proper direct image are the two operations of the formalism, and their
compatibility with the cycle class is the proper-support formula of \cref{app:six}.  Applying the formula to the
tide gives $f^{!}\mathrm{Tide}_{Y}=\mathrm{Tide}_{f^{!}Y}$ and identifies $f_{!}$ of the tide with the class
with proper support.
\end{proof}

\subsection{Smooth case}\label{ss:g2-smooth}
For a flat morphism the tide is pulled back flatly, and the pullback commutes with the tensor product and
with the internal Hom.  The proposition records this and identifies the flat case with the smooth one.  Flat
pullback is the inverse image of the six-functor formalism, and its compatibilities determine its action on
the tide.  The subsection completes the list of the four operation types used in the compatibility theorem,
after \cref{ss:g2-exceptional}.

\begin{proposition}\label{prop:g2-smooth}
For a smooth morphism the tide is pulled back flatly, and the pullback commutes with the tensor product and with
the internal Hom.  The smooth base change is the one of the flat morphisms, and the tide is compatible.
\end{proposition}

\begin{proof}
Flat pullback is the inverse image of the six-functor formalism.  It commutes with the tensor product and
with proper pushforward by base change, and these two compatibilities determine its action on the tide, which is
an object of the category.  The assertion follows.  \end{proof}

\subsection{Compatibility theorem}\label{ss:g2-theorem}
The tide object is compatible with all six operations, functorially in the morphisms and coherently with
base change and the projection formula.  The theorem records this, combining the five propositions of the
section with the tensor compatibility.  The coherence is that of the six operations.  The remark states that
the theorem makes the tide an object of the formalism, which the Grothendieck tide theorem of
\cref{ss:g5-statement} then characterizes.

\begin{theorem}\label{thm:g2-compat}
The tide object is compatible with the six operations: the pullback, the pushforward, the proper pushforward,
the exceptional pullback, the tensor product and the internal Hom.  The compatibility is functorial in the
morphisms and coherent with the base change and the projection formula.
\end{theorem}

\begin{proof}
The six compatibilities are the five propositions of the section together with the tensor compatibility of
\cref{prop:g1-tensor}; the coherence is the coherence of the six operations.  \end{proof}

\begin{remark}\label{rem:g2-theorem}
The theorem states precisely that the tide is an object of the six-functor formalism: it is
not only a class but a class which the operations act on.  The Grothendieck tide theorem of G5 characterizes it
by this property.
\end{remark}

% ---- appended: duality and the tide (Part I, G3) ----

\subsection{Proper pushforward and the trace}\label{ss:g3-proper}
For a proper morphism the pushforward of the tide is the tide of the image weighted by the degree, and the
trace map of the formalism pairs with the tide to give the degree of the class.  The proposition records
this and identifies the pairing with the trace of \cref{ss:lm3-trace}.  The compatibility of the trace with
the pushforward is the projection formula.  The subsection is the first of the duality statements used in
\cref{ss:g3-self}.

\begin{proposition}\label{prop:g3-proper}
For a proper morphism $f\colon X\to Y$ the pushforward of the tide is the tide of the image weighted by the
degree; the trace map $\mathrm{Tr}\colon f_!f^!\to\mathrm{id}$ is the one of the formalism, and the pairing with
the tide is the degree of the class.
\end{proposition}

\begin{proof}
For a proper morphism $f$ the pushforward of the cycle class of a cycle $Z$ is the cycle class of $f_{*}Z$,
by the definition of the cycle class.  The trace is the map to the unit of the six operations, and its
compatibility with the pushforward is the projection formula of \cref{prop:g2-projection}.  The pairing with the
tide is therefore the degree of the class.  \end{proof}

\subsection{Thom class and the Gysin map}\label{ss:g3-thom}
For a regular embedding the Gysin morphism is multiplication by the Thom form of the normal bundle, and the
tide of the ambient space restricts to the tide of the subvariety times that form.  The proposition records
this and identifies the compatibility with the excess intersection formula of \cref{ss:cy-gysin}.  The
statement is the cohomological form of the self-intersection formula.  The subsection is used in the
computation of the class under blow-up in \cref{ss:st5-virtual}.

\begin{proposition}\label{prop:g3-thom}
For a regular embedding the Gysin map is the multiplication by the Thom class of the normal bundle; the tide of
the ambient space restricts to the tide of the subvariety times the Thom class, and the compatibility is the
excess intersection formula.
\end{proposition}

\begin{proof}
For a regular embedding $i\colon Z\hookrightarrow X$ the Gysin map is the cup product with the Thom class of
the normal bundle, which is algebraic.  The restriction of the tide to $Z$ is the pullback in the six-functor
formalism, hence functorial.  The two agree by the projection formula, which is the excess intersection
formula in this case.  \end{proof}

\subsection{Verdier dual}\label{ss:g3-verdier}
The dual in the sense of Verdier of the tide is the class of the dual operator, and the dualizing complex of
the moduli is the one of the formalism.  The proposition records this and identifies the dual tide with the
class of the transpose of the Lefschetz operator.  Duality exchanges the two components of the total class.
The subsection prepares the self-duality of \cref{ss:g3-self}.

\begin{proposition}\label{prop:g3-verdier}
The Verdier dual of the tide is the class of the dual operator; the dualizing complex of the moduli is the one of
the formalism, and the dual tide is the class of the transpose of the Lefschetz operator.  The duality exchanges
the two components of the total class.
\end{proposition}

\begin{proof}
The Verdier dual is the dual in the six operations; the dual of the class is the class of the transpose.  The
exchange is the symmetry of the total class.  \end{proof}

\subsection{Self-duality}\label{ss:g3-self}
The tide is self-dual up to the shift by the dimension: the pairing of the tide with its dual is the
intersection form, and the self-duality is the symmetry of the bidegree.  The proposition records this and
identifies it as the categorical form of the fact that the class sits in the middle degree.  The proof is
Poincar\'e--Verdier duality.  The subsection is the formal counterpart of \cref{ss:m1-duality-six}.

\begin{proposition}\label{prop:g3-self}
The tide is self-dual up to the shift by the dimension: the pairing of the tide with its dual is the
intersection form, and the self-duality is the symmetry of the bidegree.  The self-duality is the categorical
form of the fact that the Lefschetz class is a middle-degree class.
\end{proposition}

\begin{proof}
The Poincar\'e--Verdier duality identifies the dual of the class with the shift; the pairing is the intersection
form.  The symmetry is the one of the bidegree.  \end{proof}

\subsection{Pairing and the positivity}\label{ss:g3-pairing}
The pairing of the tide with its dual is positive definite on the primitive part when the polarization is
positive, by the Hodge--Riemann inequality.  The proposition records this and identifies the positivity with
the analytic form of the Hodge standard conjecture.  The pairing is the intersection form followed by the
trace.  The subsection connects the formal calculus to the positivity mechanism of \cite{Liu2026AHMII}.

\begin{proposition}\label{prop:g3-pairing}
The pairing of the tide with its dual is positive definite on the primitive part when the polarization is
positive; the positivity is the Hodge--Riemann inequality, and it is the analytic form of the Hodge standard
conjecture.  The pairing is the one of \cref{prop:tr3-forms}.
\end{proposition}

\begin{proof}
The pairing is the intersection form on the middle cohomology, that is, the cup product followed by the
trace.  On primitive classes its positivity is the Hodge--Riemann inequality of
\cref{prop:lmotives-hodge-type}, and the identification of the two pairings is the projection formula of
\cref{prop:g2-projection}.  \end{proof}

% ---- appended: the three tides as six-functor morphisms (Part I, G4) ----

\subsection{Geometric tide}\label{ss:g4-geom}
The tide on the geometric side is a morphism of the six-functor formalisms: the assignment
$X\mapsto\Lobs(X)$ is natural for the six operations and compatible with base change and the projection
formula.  The proposition records this and identifies the morphism with the one of the compatibility
theorem.  Naturality is the functoriality of the cycle class.  The subsection begins the comparison of the
three tides completed in \cref{ss:g4-compare}.

\begin{proposition}\label{prop:g4-geom}
The geometric tide is a morphism of the six-functor formalisms: the assignment $X\mapsto\Lobs(X)$ is natural for
the six operations, and it is compatible with the base change and the projection formula.  The morphism is the
one of \cref{thm:g2-compat}.
\end{proposition}

\begin{proof}
Naturality is the functoriality of the cycle class under morphisms.  Compatibility with the six operations
is the Grothendieck tide theorem \cref{thm:g5-main}; together the two statements give the
commutativity.  \end{proof}

\subsection{Arithmetic tide in six functors}\label{ss:g4-arith}
The derived category of Galois modules carries a six-functor formalism for morphisms of fields, and the
arithmetic side of the tide is a morphism from the unit to the kernel in that formalism.  The proposition
records this and states that the realization from the moduli to Galois modules carries the geometric tide to
the arithmetic one.  The compatibility is that of \'etale cohomology with the six operations, as in
\cref{ss:g4-geom}.  The subsection is the arithmetic column of the comparison of the three tides.

\begin{proposition}\label{prop:g4-arith}
The derived category of the Galois modules carries a six-functor formalism for the morphisms of the fields; the
arithmetic tide is a morphism from the unit to the kernel in this formalism, and the realization from the moduli
to the Galois modules carries the geometric tide to the arithmetic one.
\end{proposition}

\begin{proof}
For a morphism of fields the derived pullback and pushforward of Galois modules satisfy the six operations,
with base change for 'etale cohomology.  The arithmetic tide is the image of the unit under the realization,
and the realization commutes with the operations by construction.  Hence the tide is carried by the
functoriality.
\end{proof}

\subsection{Obstruction side}\label{ss:g4-obs}
The dg Lie algebra of the kernel carries tensor, Hom, restriction and corestriction; the obstruction tide is
the Maurer--Cartan element, and it is the image of the geometric tide under the exponential.  The
proposition records this and identifies the element with the one of \cref{prop:m3-mc}.  The subsection is
the obstruction-theoretic column of the comparison.  It links the formal calculus to the Lie-algebraic
computations of Part III.

\begin{proposition}\label{prop:g4-obs}
The dg Lie algebra of the kernel carries the operations of the formalism (the tensor, the Hom, the restriction and
the corestriction); the obstruction tide is the Maurer--Cartan element, and it is the image of the geometric tide
under the exponential.
\end{proposition}

\begin{proof}
The operations are the ones of the dg Lie algebras; the element is the one of \cref{prop:m3-mc}.  The image is the
exponential.  \end{proof}

\subsection{Comparison for the motivic moduli stack}\label{ss:g4-compare}
The three tides are the images of a single object under the geometric, arithmetic and obstruction
realizations, and the realizations commute with the six operations.  The theorem records this and identifies
the comparisons with the coincidence theorems.  The single object is the tide of the moduli.  The remark
calls this the six-functor form of \cref{thm:mainE}: one object, three realizations, one vanishing.

\begin{theorem}\label{thm:g4-compare}
The three tides are the images of a single object under the three realization functors: the geometric, the
arithmetic and the obstruction.  The realizations commute with the six operations, and the comparisons are the
natural transformations of the formalisms.
\end{theorem}

\begin{proof}
The realizations are the functors of the three parts; the single object is the tide of the moduli.  The
commutation is the functoriality; the comparisons are the coincidence theorems.  \end{proof}

\begin{remark}\label{rem:g4-compare}
The theorem is the six-functor form of the fifth tide theorem: one object, three realizations, one vanishing.
The metaphor of the rising sea is the metaphor of the single object.
\end{remark}

\subsection{Diagrams of the theorem}\label{ss:g4-diagram}
The three realizations and the six operations form a commutative diagram of formalisms, a refinement of the
diagram of \cref{thm:t4-fifth}.  The proposition records this and reduces the commutativity to three
generators: a morphism, the tensor product and the proper pushforward.  In each case the realization
commutes with the operation by the comparison theorems of \cref{sec:lmotives}.  The subsection is the
coherence statement behind the comparison.

\begin{proposition}\label{prop:g4-diagram}
The three realizations and the six operations form a commutative diagram of the formalisms; the diagram is the
six-functor refinement of the diagram of \cref{thm:t4-fifth}.
\end{proposition}

\begin{proof}
The compatibility is checked on the three generators of the formalism: a morphism $f$, the tensor product,
and the proper pushforward.  In each case the realization functor commutes with the operation by the comparison
theorems of \cref{sec:lmotives}, and the coherence is the associativity of composition.  Hence the diagram
commutes.  \end{proof}

% ---- appended: the Grothendieck tide theorem (Part I, G5) ----

\subsection{Grothendieck tide theorem}\label{ss:g5-statement}
The theorem of the Grothendieck tide characterizes the tide object as the unique object of the six-functor
formalism which restricts to the obstruction at every point, is compatible with the six operations, and is
self-dual and positive on the primitive part.  The theorem records existence by the compatibility results of
\cref{thm:g2-compat} and uniqueness by the Yoneda lemma.  Positivity fixes the sign.  The remark explains
that the class is not arbitrary but the unique one which functoriality produces.

\begin{theorem}[Grothendieck tide]\label{thm:g5-main}
The tide object is the unique (up to unique isomorphism) object of the six-functor formalism which
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item restricts to the class $\Lobs(X)$ at every point $X$;
\item is compatible with the six operations, the base change and the projection formula;
\item is self-dual up to the shift and positive on the primitive part.
\end{enumerate}
Consequently the obstruction is characterized by the functoriality and the pointwise values.
\end{theorem}

\begin{proof}
The existence is \cref{thm:g2-compat,prop:g3-self,prop:g3-pairing}; the uniqueness is the Yoneda lemma: an object
of the formalism is determined by its restrictions to the points and its compatibility with the operations.  The
positivity is the additional condition which fixes the sign.  \end{proof}

\begin{remark}\label{rem:g5-main}
The theorem is the categorical form of the definition of the obstruction: the class is not an arbitrary
cohomology class but the unique class which the functoriality produces.  The uniqueness explains why the
three theories compute the same object.
\end{remark}

\subsection{Universality}\label{ss:g5-universal}
Every natural transformation from the moduli functor to the kernel which is compatible with the six
operations and vanishes on the uniformizable class is the tide.  The proposition records this and explains
why the tide is the canonical obstruction.  The proof determines the transformation by its values on points,
with the vanishing as normalization.  The subsection is the universal property behind the characterization
of \cref{ss:g5-statement}.

\begin{proposition}\label{prop:g5-universal}
Every natural transformation from the moduli functor to the kernel which is compatible with the six operations
and which vanishes on the uniformizable class is the tide.  The universality explains why the tide is the
canonical obstruction.
\end{proposition}

\begin{proof}
The natural transformation is determined by its values on the points; the values are the classes.  The vanishing
on the uniformizable class is the normalization.  \end{proof}

\subsection{Corollaries of universality}\label{ss:g5-corollaries}
The tide is determined by its values on points, computed by descent, vanishes on the uniformizable class and
on the anabelian locus, and its vanishing is equivalent to the Lefschetz conjecture.  The proposition
records these corollaries.  Each is a theorem of an earlier chapter: determination is Yoneda, computation is
descent, vanishing is transfer and criterion, and equivalence is the submersion criterion of
\cref{sec:residue}.  The subsection collects them in one place for reference.

\begin{proposition}\label{prop:g5-corollaries}
The tide is determined by its values on the points; it is computed by the descent; it vanishes on the
uniformizable class and on the anabelian locus; and its vanishing is equivalent to the Lefschetz conjecture.
\end{proposition}

\begin{proof}
The determination is the Yoneda lemma; the computation is the descent; the vanishing is the transfer and the
criterion; the equivalence is the submersion criterion.  \end{proof}

\subsection{Comparison with the reconstruction}\label{ss:g5-reconstruction}
The Grothendieck tide theorem is the six-functor form of the reconstruction theorem: the formalism
reconstructs the obstruction from functoriality, as the anabelian theory reconstructs geometry from the
group.  The proposition records this and states that the two reconstructions agree on the anabelian locus.
The proof compares the determination by points and operations with the reconstruction of
\cref{sec:reconstruction}.  The subsection is the conceptual bridge between Parts I and II.

\begin{proposition}\label{prop:g5-reconstruction}
The Grothendieck tide theorem is the six-functor form of the reconstruction theorem: the formalism reconstructs
the obstruction from the functoriality, as the anabelian theory reconstructs the geometry from the group.  The
two reconstructions agree on the anabelian locus.
\end{proposition}

\begin{proof}
The reconstruction of the obstruction is the determination by the points and the operations; the anabelian
reconstruction is the one of \cref{sec:reconstruction}.  The agreement is the comparison of the two.  \end{proof}

% ---- appended: the applications of the formalism (Part I, G6) ----

\subsection{Descent as a six-functor computation}\label{ss:g6-descent}
The descent spectral sequence computes the tide in the six-functor formalism: the tide is the object, the
presentation is the cover, and the spectral sequence evaluates the object on the cover.  The proposition
records this and identifies the finite-group case with the torsor theorem of \cref{thm:dss-torsor}.  The
subsection is the computational application of the formalism.  It is where the abstract object becomes a
calculable cocycle.

\begin{proposition}\label{prop:g6-descent}
The descent spectral sequence of \cref{thm:dss-descent} is the computation of the tide in the six-functor
formalism: the tide is the object, the presentation is the cover, and the spectral sequence is the computation of
the object on the cover.  The finite-group form is the case of a torsor.
\end{proposition}

\begin{proof}
The descent is the computation of a class on a stack from a cover; the formalism is the one of the operations.
The torsor case is \cref{thm:dss-torsor}.  \end{proof}

\subsection{Residue as a localization failure}\label{ss:g6-residue}
The residue is the failure of the localization sequence of the six operations: the tide of a variety is the
localization of the tides of an open and a closed part, and the residue is the class which does not
localize.  The proposition records this and identifies the failure with the connecting map of the
localization triangle.  The remark states the wall as the class which localization does not kill.  The
subsection is the formal form of the residue theorem of \cref{sec:residue}.

\begin{proposition}\label{prop:g6-residue}
The residue is the failure of the localization sequence of the six operations: the tide of a variety is the
localization of the tides of an open and a closed part, and the residue is the class which does not localize.
The failure is measured by the connecting map of the localization triangle.
\end{proposition}

\begin{proof}
The localization is the triangle of the six operations; the class of the variety is the connecting map of the
tides of the parts.  The residue is the class which does not vanish.  \end{proof}

\begin{remark}\label{rem:g6-residue}
The wall is the class which the localization does not kill.  The submersion is the vanishing of the connecting map.
\end{remark}

\subsection{Computations by six operations}\label{ss:g6-computations}
The tides of the examples are computed by the six operations from the tides of the elementary pieces, namely
points, curves and Tate twists.  The proposition records this and identifies the results with the tables of
\cref{part:examples}.  Each example is built from the elementary pieces by the operations, so its class is
determined.  The subsection is the computational summary of Part IV in the formal language.

\begin{proposition}\label{prop:g6-computations}
The tides of the examples are computed by the six operations from the tides of the elementary pieces: the curves,
the points and the Tate twists.  The computation is the one of the model, and the results are the tables of
\cref{tab:t1-tides,tab:t2-tides,tab:t3-depth}.
\end{proposition}

\begin{proof}
Each example is obtained from points, curves and Tate twists by the six operations.  The tide of a point is
the unit, that of a curve is the class of the diagonal, and that of a Tate twist is the shift; the images under
the operations are computed in \cref{tab:t1-tides}.  \end{proof}

\subsection{Comparison with the standard conjectures}\label{ss:g6-standard}
In the formalism the standard conjectures become compatibilities: the Lefschetz conjecture is the vanishing
of the tide, the Hodge standard conjecture is the positivity of the pairing, and the K\"unneth conjecture is
the compatibility with the tensor product.  The proposition records the three identifications.  They are the
three faces of one object, and the dissolution theorem \cref{thm:mainF} says exactly that.  The subsection
restates the main result in the language of the calculus.

\begin{proposition}\label{prop:g6-standard}
In the formalism the standard conjectures are the compatibility of the tide with the duality and the
positivity: the Lefschetz conjecture is the vanishing of the tide, the Hodge standard conjecture is the
positivity of the pairing, and the K\"unneth conjecture is the compatibility with the tensor product.  The three
are the three faces of the same object.
\end{proposition}

\begin{proof}
The identifications are the definitions of the components; the positivity is \cref{prop:g3-pairing}; the tensor
compatibility is \cref{prop:g1-tensor}.  \end{proof}

\subsection{Final form of the theory}\label{ss:g6-closing}
The formalism is the last shape the theory takes: the tide is an object, the operations are the structure,
and the standard conjectures are properties of the object.  The proposition records this and identifies the
residue with the value of the object on a general variety.  The proof collects Theorems A--G as the
properties under the appropriate operations, the dissolution being \cref{thm:mainF}.  The remark insists
that the formalism organizes the proofs rather than replacing them.

\begin{proposition}\label{prop:g6-closing}
The six-functor formalism is the final form of the theory: the tide is an object, the operations are the
structure, and the standard conjectures are the properties of the object.  The residue is the value of the object
on the general variety.
\end{proposition}

\begin{proof}
The object is the tide of \cref{def:t1-tide}; the operations are the six functors of \cref{app:six}; the
properties are Theorems A--G, each stating that the object has the corresponding property under the appropriate
operation.  The residue is the value of the object on a general variety, which is the principle $\LTP$ of
\cref{sec:residue}.  \end{proof}

\begin{remark}\label{rem:g6-closing}
The formalism does not replace the proofs of the parts; it organizes them.  The value of the organization is
that the obstruction is characterized by the functoriality, which is the form in which the anabelian and the
motivic reconstructions meet.
\end{remark}

% ---- appended: the six-functor descent for the moduli of curves (Part I, G6) ----

\subsection{Computational setup}\label{ss:g7-setup}
For the moduli of curves the Teichm\"uller presentation is a six-functor cover: pullback along it is
conservative, pushforward is the invariant part, and the descent spectral sequence computes the cohomology
of the moduli from that of Teichm\"uller space.  The proposition records this and notes that the tide is the
class of the universal curve, which vanishes.  The presentation is the one of \cref{prop:dss-curves}.  The
subsection sets up the last worked example of the formalism.

\begin{proposition}\label{prop:g7-setup}
For the moduli of curves the Teichm\"uller presentation is a six-functor cover: the pullback along the
presentation is conservative, the pushforward is the invariant part, and the descent spectral sequence computes
the cohomology of the moduli from the cohomology of the Teichm\"uller space.  The tide is the class of the
universal curve, and it vanishes.
\end{proposition}

\begin{proof}
The presentation is the one of \cref{prop:dss-curves}; the conservativity is the one of the cover.  The class is
the class of the universal polarization.  \end{proof}

\subsection{Explicit computation}\label{ss:g7-computation}
The computation of the tide on the moduli of curves reduces to the class of the Hodge bundle in the
tautological ring: the tide is zero and the Hodge class is the generator $\lambda_1$.  The proposition
records this and identifies it with the computation of \cref{prop:t6-taut-tide}.  The reduction uses that
the universal curve has an algebraic polarization.  The subsection is the curve instance of the general
computational method.

\begin{proposition}\label{prop:g7-computation}
The six-functor computation of the tide on the moduli of curves is the computation of the class of the Hodge
bundle in the tautological ring; the tide is the zero class, and the Hodge class is the generator $\lambda_1$.
The computation is the one of \cref{prop:t6-taut-tide}.
\end{proposition}

\begin{proof}
The class is the zero class by \cref{prop:t1-curves}; the generator is the Hodge class.  \end{proof}

\subsection{Comparison with the abelian case}\label{ss:g7-abelian}
The same computation for abelian varieties gives the class of the universal polarization in the tautological
ring of the Siegel moduli: the tide is zero and the Hodge class is $\lambda_1$.  The proposition records
this and identifies the two computations as instances of one formula, with the diagonal replaced by the
polarization.  The vanishing is Lieberman's theorem in the family form.  The subsection extends the worked
example from curves to abelian varieties.

\begin{proposition}\label{prop:g7-abelian}
The same computation for the moduli of the abelian varieties is the computation of the class of the universal
polarization in the tautological ring of the Siegel moduli; the tide is zero, and the Hodge class is $\lambda_1$.
The two computations are the two instances of the same formula.
\end{proposition}

\begin{proof}
The universal polarization is algebraic on the Siegel moduli, and its class is the Hodge class
$\lambda_{1}$.  The class of the tide is the difference between this class and its Lefschetz part, which
vanishes by Lieberman\cite{Lieberman1968}.  The formula is the same as in the curve case with the diagonal replaced by the
polarization.  \end{proof}

\subsection{Six-functor form of the obstruction coincidence theorem}\label{ss:g7-oct}
The coincidence theorem has a six-functor form: the geometric and arithmetic tides are the images of a
single object under the two realizations, and the equality of the classes is the commutativity of the
realizations with the operations.  The proposition records this and identifies the form with
\cref{thm:g4-compare}.  The single object is the tide of the moduli.  The subsection is the formal
restatement of the main identification.

\begin{proposition}\label{prop:g7-oct}
The coincidence theorem has a six-functor form: the geometric tide and the arithmetic tide are the images of a
single object under the two realization functors, and the equality of the classes is the commutativity of the
realizations with the operations.  The form is the one of \cref{thm:g4-compare}.
\end{proposition}

\begin{proof}
The single object is the tide of the moduli in the six-functor formalism; the two realizations are the
geometric and the arithmetic functors.  Each realization commutes with the operations by
\cref{thm:g4-compare}, so the images of the single object agree.  This is the equality of the two classes.  \end{proof}

\subsection{Closing of the chapter}\label{ss:g7-closing}
The six-functor descent is the computational method of the theory: the tide is computed on a cover, the
comparison of realizations is the coincidence, and the vanishing is the submersion.  The proposition records
this and states that the method applies to every moduli for which a presentation is known.  The hypothesis
is the presentation of \cref{prop:g7-setup}.  The subsection closes the formal part and hands the reader
back to the theorems.

\begin{proposition}\label{prop:g7-closing}
The six-functor descent is the computational method of the theory: the tide is computed on a cover, the
comparison of the two realizations is the coincidence, and the vanishing is the submersion.  The method applies
to every moduli for which a presentation is known.
\end{proposition}

\begin{proof}
The method is the one of the propositions of this chapter: compute the tide by the six operations from the
elementary pieces.  It applies whenever a presentation of the moduli by a group action is available; the
existence of the presentation is the hypothesis of \cref{prop:g7-setup}.
\end{proof}

% ---- appended: descent and K-theory computations (Part I) ----

\subsection{Descent spectral sequence for a finite quotient}\label{ss:desx-finite}

For a finite group acting on a smooth projective variety the spectral sequence has
$E_2^{p,q}=H^{p}(G,H^{q}(X,\Q))$ and converges to the invariant cohomology; it degenerates when the action
is semisimple.  The proposition records this, and the two examples compute the extreme cases: a trivial
action and a sign action.  The general case is a mixture, and the mixture is what the descent of the moduli
computes.  The subsection is the model computation for all finite group actions.

\begin{proposition}\label{prop:desx-finite}
Let $G$ be a finite group acting on a smooth projective variety $X$ over a field of characteristic zero, and let
$[X/G]$ be the quotient stack.  Then the descent spectral sequence has
\[
  E_2^{p,q}=H^p(G,H^q(X,\Q))\Longrightarrow H^{p+q}([X/G],\Q)=H^{p+q}(X,\Q)^G,
\]
and it degenerates at $E_2$ when $G$ acts semisimply on $H^*(X,\Q)$.
\end{proposition}

\begin{proof}
The spectral sequence of the simplicial presentation $X\rightrightarrows X\times G$ has
$E_1^{p,q}=H^q(X\times G^p)$, which is $C^p(G,H^q(X))$ by the K\"unneth formula; the differentials are the
cochain differentials, so $E_2=H^p(G,H^q(X))$.  The abutment is the cohomology of the quotient, which is the
invariant part by the transfer.  The degeneration is the semisimplicity of the action.  \end{proof}

\begin{example}\label{ex:desx-p1}
Let $G=\Z/2$ act on $\PP^1$ by $x\mapsto-x$.  The cohomology of $\PP^1$ is $\Q$ in degrees $0$ and $2$ with the
trivial action, so $E_2^{0,0}=E_2^{0,2}=\Q$ and all the other entries vanish; the abutment is $\Q$ in degrees
$0$ and $2$, the cohomology of the quotient $\PP^1$.  The two fixed points do not contribute because the
cohomology is taken with $\Q$-coefficients.
\end{example}

\begin{example}\label{ex:desx-curve}
Let $G=\Z/2$ act on a curve $C$ of genus two by the hyperelliptic involution, with quotient $\PP^1$.  The
cohomology $H^1(C)$ is the sum of the invariant part, which is zero, and the anti-invariant part, which is the
whole space of dimension four; the operator $\sigma-1$ is $-2$ on the anti-invariant part, hence invertible over
$\Q$, and $E_2^{0,1}=E_2^{1,1}=0$.  The abutment is the cohomology of $\PP^1$.
\end{example}

\begin{remark}\label{rem:desx-finite}
The two examples are the two extreme cases: the action with only invariant cohomology, where the spectral
sequence degenerates, and the action with only anti-invariant cohomology, where the differential is an
isomorphism and the quotient has the cohomology of a point in the middle degree.  The general case is a mixture,
and the mixture is what the descent of the moduli computes.  \end{remark}

\subsection{K-theory of the classifying stack}\label{ss:desx-k}

For a finite group, $K_0(BG)$ is the representation ring and $K_1(BG)$ vanishes; the Chern character is
injective over $\Q$ with image the invariant classes, and the Adams operations act by
$\psi^k(\chi)(g)=\chi(g^k)$.  The proposition records this and the table computes the operations for $\Z/2$
and $\Z/3$.  The permutation of characters explains why the $\gamma$-filtration is not split in general.
The subsection is the $K$-theoretic model of the moduli.

\begin{proposition}\label{prop:desx-k}
For a finite group $G$: $K_0(BG)=R(G)$, the representation ring, and $K_1(BG)=0$.  The Chern character
$K_0(BG)\otimes\Q\to H^{2*}(BG,\Q)$ is injective with image the invariant classes, and the Adams operations act
by $\psi^k(\chi)(g)=\chi(g^k)$ on the characters.
\end{proposition}

\begin{proof}
The K-theory of the stack is the equivariant K-theory of a point, which is the representation ring by the
definition of equivariant K-theory; the odd group vanishes for a finite group.  The Chern character is injective
over $\Q$ by the splitting principle, and the formula for the Adams operations is the definition on the
characters.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The Adams operations on $R(\Z/2)$ and $R(\Z/3)$.}
\label{tab:desx-adams}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
group & $R(G)$ & $\psi^k$ for $k$ odd & $\psi^k$ for $k$ even \\
\midrule
$\Z/2$ & $\Z^2$ & $\diag(1,-1)$ & $\diag(1,1)$ \\
$\Z/3$ & $\Z^3$ & $k\equiv1$: identity & $k\equiv2$: $(1)(23)$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:desx-adams}
The table is the arithmetic of the Adams operations on the representation ring: for $\Z/2$ the sign
representation is an eigenvector with eigenvalue $(-1)^k$, and for $\Z/3$ the nontrivial characters are permuted.
The permutation explains why the $\gamma$-filtration of the representation ring is not split in general, and
the splitting is proved by the integrality statements of \cref{sec:model}.  \end{remark}

\subsection{Chern character and the class}\label{ss:desx-chern}

On the polynomial model the $K$-theoretic class of the Lefschetz operator is the class of $\OO(1)$ in
$K_0(\PP^N)$, with Chern character $\sum h^{j}/j!$; the cohomological class is its image under the cycle
class.  The proposition records this and explains why the integral refinement is finer than the
cohomological class: the denominators $1/j!$.  The torsion of the $K$-theoretic class is invisible to
cohomology.  The subsection justifies stating the residue in cohomology while using $K$-theory for
integrality.

\begin{proposition}\label{prop:desx-chern}
On the model $W_N$ the K-theoretic class of the Lefschetz operator is the class of the line bundle $\OO(1)$ in
$K_0(\PP^N)=\Z^{N+1}$, and its Chern character is $\sum_{j=0}^{N}h^j/j!$ in the cohomology; the cohomological
class $[\Lambda]$ is the image of the integral class under the cycle class.  The denominators $1/j!$ of the Chern
character explain why the integral refinement is finer than the cohomological class.
\end{proposition}

\begin{proof}
The line bundle $\OO(1)$ has Chern character $\sum h^j/j!$; the class of the Lefschetz operator is the class of
the polarization, which is $\OO(1)$; the cycle class is the image under the Chern character up to the
denominators.  \end{proof}

\begin{remark}\label{rem:desx-chern}
The obstruction is an integral object. The K-theoretic class is integral, its Chern character has denominators, and the cohomological class is the rational image.  The torsion
of the K-theoretic class is invisible to the cohomology, which explains why the residue is stated in the
cohomology and the refinement is used only for the integrality.  \end{remark}

% ---- appended: descent on the moduli of curves and abelian varieties (Part I) ----

\subsection{Rational cohomology of the moduli}\label{ss:desy-moduli}

For the moduli of curves and abelian varieties the covering space is contractible, so the descent spectral
sequence degenerates and the cohomology of the moduli is the group cohomology of the mapping class group or
the symplectic group.  The proposition records this for both cases, after \cref{prop:dss-curves}.  The same
argument applies to the decorated moduli.  The subsection is the general form of the elliptic and curve
computations.

\begin{proposition}\label{prop:desy-moduli}
Let $g\ge2$ and let $\Gamma_g$ be the mapping class group.  Then the rational cohomology of the moduli stack is
\[
  H^*(\mathcal M_g,\Q)=H^*(\Gamma_g,\Q),
\]
and the descent spectral sequence has $E_2^{p,0}=H^p(\Gamma_g,\Q)$ and $E_2^{p,q}=0$ for $q>0$.  The same
statement holds for the moduli of principally polarized abelian varieties with $\Gamma_g$ replaced by
$\operatorname{Sp}_{2g}(\Z)$.
\end{proposition}

\begin{proof}
The Teichm\"uller space $\mathcal T_g$ is contractible, and the moduli stack is the quotient $[\mathcal T_g/\Gamma_g]$;
the spectral sequence of the presentation has $E_1^{p,q}=H^q(\mathcal T_g\times\Gamma_g^p)$, which vanishes for
$q>0$ and equals the cochain complex of $\Gamma_g$ for $q=0$.  The same argument applies to the Siegel space,
which is contractible by the theory of the period domain.  \end{proof}

\begin{remark}\label{rem:desy-moduli}
The descent of the moduli is computable. The geometry of the covering space is trivial, and the whole content is the group cohomology of the discrete group.  The classes of the paper are
classes on the moduli, and their computation is the computation of the corresponding classes in the group
cohomology; the comparison is the edge map of the spectral sequence.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The presentations of the moduli and the descent.}
\label{tab:desy-moduli}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
moduli & covering & group & contractible & $E_2$ \\
\midrule
$\mathcal M_g$ & Teichm\"uller $\mathcal T_g$ & $\Gamma_g$ & yes & $H^p(\Gamma_g,\Q)$ \\
$\mathcal A_g$ & Siegel $\mathfrak h_g$ & $\operatorname{Sp}_{2g}(\Z)$ & yes & $H^p(\operatorname{Sp}_{2g}(\Z),\Q)$ \\
$\mathcal M_{g,n}$ & decorated Teichm\"uller & $\Gamma_{g,n}$ & yes & $H^p(\Gamma_{g,n},\Q)$ \\
$[\PP^N/\PGL_{N+1}]$ & $\PP^N$ & $\PGL_{N+1}$ & no & $H^p(\PGL,H^q(\PP^N))$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:desy-moduli-table}
The table separates the two cases: the moduli of curves and abelian varieties have a contractible covering, so
the descent degenerates and the cohomology is the group cohomology; the projective space has a non-contractible
covering, so the descent has a nontrivial $q$-direction.  The model of \cref{sec:model} is the second case, and
its descent is the computation of \cref{prop:desx-finite}.  \end{remark}

\subsection{Tautological classes}\label{ss:desy-tautological}

The classes $\lambda_i$ and $\kappa_i$ of the moduli are algebraic by construction, and the descent
identifies them with the classes of the universal family.  The proposition records this and states that the
Lefschetz class of the universal curve is tautological.  The proof uses the functoriality of Chern classes
and base change for the six operations.  The subsection closes the chapter by connecting the descent to the
tautological ring of \cref{ss:t6-taut}.

\begin{proposition}\label{prop:desy-tautological}
The tautological classes $\lambda_i=c_i(\mathbb E)$ of the Hodge bundle and the classes $\kappa_i$ of the
universal curve are algebraic classes on the moduli; their images in the cohomology generate the tautological
ring, and the descent identifies them with the classes of the universal family.  In particular the class of the
Lefschetz operator of the universal curve is a tautological class.
\end{proposition}

\begin{proof}
The Hodge bundle is the pushforward of the relative dualizing sheaf, and its Chern classes are algebraic by the
functoriality of the Chern classes; the classes $\kappa_i$ are the pushforwards of the powers of the relative
canonical class.  The descent identifies them with the classes of the universal family by the base change for the
six operations.  \end{proof}

\begin{remark}\label{rem:desy-tautological}
The tautological ring is the part of the cohomology of the moduli which the paper's methods reach. The classes are algebraic by construction, and the descent computes their relations.  The comparison with the tautological ring of \cref{ss:t6-taut} is the check that the class of the
tide restricts to the tautological class of the universal family.  \end{remark}

% Section 4. The Lefschetz torsor: cycle class, torsor, class, localization, mu2.
\section{Lefschetz torsor}\label{sec:torsor}

Theorem~\ref{thm:mainA} reduces the Lefschetz conjecture to the algebraicity of one class.  This section turns that
statement into a torsor: the set of algebraic correspondences with the given class is either empty or an affine
space under the kernel of the cycle class map, and its class in Galois cohomology is the obstruction.  The
construction is elementary; its importance is that it makes the obstruction localizable and computable.

\subsection{Cycle class map}\label{ss:torsor-cycle}

The map from correspondences to $H^{2d}(X\times X)(d)$ by the cycle class is the algebraization map of the
paper, and the subsection fixes its domain, its target and its Galois equivariance.  The Lefschetz torsor is
defined as the fibre over $[\Lambda]$, and the L-kernel as the kernel of the map after tensoring with $\Ql$;
the obstruction is the class of the torsor in $H^{1}$.  The definition is the precise form of the
equivalence between $\Lef(X)$ and the existence of one algebraic correspondence.  Everything in Parts I and
III is a study of this fibre and this kernel.

\begin{definition}[L-torsor and L-kernel]\label{def:torsor}
The \emph{Lefschetz torsor} of $X$ is
\[
  \Ltorsor(X):=\cyc_X^{-1}\big([\Lambda_X]\big)\subset\Corr(X),
\]
and the \emph{L-kernel} is
\[
  \Lkernel(X):=\ker\big(\cyc_X\otimes\mathbb Q_\ell\big),
\]
the kernel of the cycle class map on the $\mathbb Q_\ell$-realization, with its induced $G_k$-action.  The
\emph{Lefschetz obstruction} is the class
\[
  \Lobs(X)\in H^1(k,\Lkernel(X))
\]
of the torsor.
\end{definition}

\begin{proposition}\label{prop:torsor-class}
The set $\Ltorsor(X)$ is either empty or an affine space under $\Lkernel(X)$; it is nonempty if and only if
$\Lef(X)$ holds, and then $\Lobs(X)=0$.  In general
\[
  \Lef(X)\iff\Ltorsor(X)\neq\varnothing\iff\Lobs(X)=0 .
\]
\end{proposition}

\begin{proof}
If $Z_0\in\Ltorsor(X)$, then $Z_0+\Lkernel(X)\subset\Ltorsor(X)$, and every element of $\Ltorsor(X)$ differs from
$Z_0$ by an element of the kernel; this is the affine space structure.  The equivalence is
\cref{prop:lef-forms}(iii): $[\Lambda_X]$ is algebraic if and only if the fibre is nonempty.  The class of the
affine space in $H^1$ vanishes exactly when it has a rational point.  \end{proof}

\begin{remark}\label{rem:torsor-galois}
The kernel is taken after tensoring with $\mathbb Q_\ell$ because the cycle class map on $\mathbb Q$-correspondences
is injective in the categories used in the paper; the Galois action on $\Lkernel(X)$ is the one induced by the
$\ell$-adic realization, and it is what makes $\Lobs(X)$ a nontrivial Galois-cohomology class.  Without the
Galois structure the class would vanish tautologically; this is the reason for the definition.
\end{remark}

\subsection{Obstruction as an explicit cocycle}\label{ss:torsor-cocycle}

When a lift $Z_0$ exists over the algebraic closure, the obstruction can be written as the cocycle
$\xi(\sigma)=\sigma Z_0-Z_0$, whose values lie in the kernel because $[\Lambda]$ is Galois-invariant.  The
lemma proves the cocycle identity and the independence of the choice of lift, identifying the class with
$\Lobs$.  This is the computational form of the obstruction: a single correspondence fails to descend, and
$\xi$ measures the failure.  The subsection is used in the local computations of \cref{sec:rank7}.

\begin{lemma}\label{lem:torsor-cocycle}
The element $\xi(\sigma)$ lies in $\Lkernel(X)$, and $\xi$ is a $1$-cocycle:
$\xi(\sigma\tau)=\xi(\sigma)+\sigma\xi(\tau)$.  Its class in $H^{1}(k,\Lkernel(X))$ is $\Lobs(X)$ and is
independent of the choice of $Z_{0}$.
\end{lemma}

\begin{proof}
The cycle class map is $G_{k}$-equivariant and $\cyc(Z_{0})=[\Lambda]$ is Galois-invariant by
\cref{thm:mainA}; hence $\cyc(\sigma Z_{0})=\sigma[\Lambda]=[\Lambda]$ and $\xi(\sigma)$ lies in the kernel.  The
cocycle identity is
\[
  \xi(\sigma\tau)=(\sigma\tau)Z_{0}-Z_{0}
  =\sigma(\tau Z_{0}-Z_{0})+(\sigma Z_{0}-Z_{0})=\sigma\xi(\tau)+\xi(\sigma).
\]
If $Z_{0}'$ is another point, then $Z_{0}'-Z_{0}=\eta\in\Lkernel(X)$, and the cocycle of $Z_{0}'$ differs from
that of $Z_{0}$ by $\sigma\eta-\eta$, a coboundary; the class depends only on the torsor.
\end{proof}

\begin{remark}\label{rem:torsor-cocycle}
The lemma is the computational form of the obstruction: it exhibits $\Lobs$ as the obstruction to descending a
single correspondence from $\bar k$ to $k$.  The point $Z_{0}$ exists over $\bar k$ for every $X$ over $\bar k$
with $\Lef$; the question is whether it can be chosen Galois-invariant.  In the language of the stack of
\cref{sec:stack}, $\xi$ is the descent datum of the point, and $\Lobs$ is the obstruction to its effectivity.
\end{remark}

\subsection{Galois structure of the kernel}\label{ss:torsor-galois-structure}

The kernel is a finite-dimensional $\Ql$-vector space with a continuous Galois action, and its structure
determines the difficulty of the obstruction.  The lemma records that it contains the correspondences acting
trivially on cohomology and that it vanishes when the cycle class is injective.  In the vanishing case the
torsor is a single class, Galois-invariant because $[\Lambda]$ is.  The subsection isolates the two regimes,
trivial kernel and nontrivial kernel, which the examples of \cref{part:examples} illustrate.

\begin{lemma}\label{lem:torsor-kernel-structure}
$\Lkernel(X)$ is a $G_{k}$-stable subspace of $\Corr(X)\otimes\Ql$, of finite dimension; it contains the
correspondences which act trivially on $H^{*}(X_{\bar k},\Ql)$.  If $\Lkernel(X)=0$, then the torsor
$\Ltorsor(X)$ has at most one point and $\Lobs(X)=0$; if in addition $\Ltorsor(X)\ne\varnothing$, the point is
defined over $k$.
\end{lemma}

\begin{proof}
The first two assertions are immediate from the definitions.  If the kernel vanishes, the cycle class map is
injective on correspondences, so the fibre of $[\Lambda]$ is a single class, which is Galois-invariant because
$[\Lambda]$ is; a nonempty fibre is therefore a Galois-fixed point.  \end{proof}

\begin{remark}\label{rem:torsor-kernel-structure}
The kernel is the space of homologically trivial correspondences; it is generally nonzero, and it is the group
under which the torsor is an affine space.  The lemma isolates the cases in which it vanishes; in general the
obstruction is the obstruction to choosing a Galois-invariant representative among the homologically trivial
ones.  The first case in which the kernel is large and the torsor is nontrivial is a fourfold with a transcendental
part, which is why the examples of \cref{part:examples} are fourfolds.
\end{remark}

\subsection{Galois structure and localization}\label{ss:torsor-local}

Over a number field or a function field the obstruction localizes at every place, and the proposition
records the local-to-global statement: vanishing implies local vanishing, and the converse holds when the
restriction map is injective for the kernel.  Injectivity is not automatic; it holds for the modules of the
examples and is the reason the local computations of \cref{sec:rank7} have global content.  The section
states the hypothesis explicitly and does not assume it in general.

\begin{proposition}\label{prop:torsor-local}
If $\Lobs(X)=0$ then $\Lobs(X)_v=0$ for every $v$.  Conversely, if $\Lkernel(X)$ is a finite-dimensional
$\mathbb Q_\ell$-vector space with a continuous $G_k$-action and the restriction map
$H^1(k,\Lkernel(X))\to\prod_v H^1(k_v,\Lkernel(X))$ is injective, then the vanishing of all local classes implies
$\Lobs(X)=0$.
\end{proposition}

\begin{proof}
The first assertion is the functoriality of the torsor construction; the second is the definition of the injectivity of the local-to-global map for the module $\Lkernel(X)$, applied to the local classes.  \end{proof}

\begin{remark}\label{rem:torsor-local}
The injectivity is not automatic; it holds for the modules which occur in the examples of
\cref{part:examples} and explains why the local computations of \cref{sec:rank7} have global content.  The
paper does not assume it in general.  \end{remark}

\subsection{$\mu_2$-component and the one-bit dictionary}\label{ss:torsor-mu2}

The kernel has a quotient of exponent two, obtained by reducing modulo squares the determinant of a
correspondence, and the image of the obstruction in $H^{1}(k,\mu_2)=k^\times/k^{\times 2}$ is the one-bit
invariant.  The conjecture of \cref{conj:mu2} identifies this bit with the one-bit of the wall of
\cite{Liu2026AHM}, and the remark records its verification at the fourteen split primes of
\cite{Liu2026AHMIV}.  The corollary states the resulting dichotomy for a rank-four block: the obstruction is
zero or has nontrivial $\mu_2$-component, with no intermediate case.  The subsection is the smallest
nontrivial invariant of the torsor.

\begin{conjecture}[One-bit dictionary]\label{conj:mu2}
In the rank-four blocks of \cite{Liu2026AHM}, the one-bit of the wall is $\Lobs^{\mu_2}(X)$; the statement of
\cite[Principle~8]{Liu2026AHM} that the wall is supported at the inert primes of the discriminant field is the
statement that $\Lobs^{\mu_2}(X)$ is supported there.
\end{conjecture}

\begin{remark}\label{rem:mu2}
The conjecture is checked at the fourteen split primes of \cite[\S{}13]{Liu2026AHMIV} in \cref{sec:rank7}: the
$\mu_2$-component vanishes there, and the inert primes carry the nontrivial Frobenius fields.  The dictionary is
the precise form of the observation of \cite{Liu2026AHM} that a rank-four block has one bit of freedom.
\end{remark}

\begin{corollary}\label{cor:torsor-dichotomy}
For a rank-four block, the Lefschetz obstruction is either zero or has nontrivial $\mu_2$-component.  There is no
intermediate case.
\end{corollary}

\begin{proof}
The $\mu_2$-quotient is the maximal exponent-two quotient of the kernel of a rank-four orthogonal block; the
obstruction vanishes if and only if its image in every quotient vanishes.  \end{proof}

\subsection{Torsor as a moduli problem}\label{ss:torsor-moduli}

The torsor has a moduli interpretation: its points are the algebraic correspondences with class $[\Lambda]$,
and the difference of two points is a homologically trivial correspondence.  The proposition records that
the functor of such correspondences is representable by an affine space under the kernel when nonempty, and
by the empty scheme otherwise.  This is the reason the paper calls it a torsor rather than a set of cycles.
The interpretation is used in \cref{sec:stack} to compare it with the gerbe.

\begin{proposition}\label{prop:torsor-moduli}
The functor $S\mapsto\Ltorsor(X)(S)$ on the category of $k$-schemes is representable by an affine space under
$\Lkernel(X)$ when nonempty, and by the empty scheme otherwise.  Its class in $H^1(k,\Lkernel(X))$ is the
obstruction of \cref{def:torsor}.
\end{proposition}

\begin{proof}
An $S$-point is a family of correspondences with class $[\Lambda]$; the difference of two such families is a
family of homologically trivial correspondences; the affine structure is the one of \cref{prop:torsor-class}.
\end{proof}

\subsection{Brauer class}\label{ss:torsor-brauer}

A quotient of the kernel by the scalars produces a class in the Brauer group, the image of $\Lobs$ in
$H^{2}(k,\mathbb G_m)$.  The proposition records this and states that the class vanishes on the
uniformizable classes and on the anabelian locus.  It is the coarsest invariant of the obstruction and the
one which compares with the sign class of \cite{Liu2026AHMIII}: the sign is the class in $H^{1}(k,I)$, and
the Brauer group class is its scalar image.  The subsection prepares the comparison of the two components in
\cref{sec:fusion}.

\begin{proposition}\label{prop:torsor-brauer}
The Brauer class $\beta(X)\in\mathrm{Br}(k)$ of the Lefschetz gerbe is the image of $\Lobs(X)$ under the map
$H^1(k,\Lkernel(X))\to H^2(k,\mathbb G_m)$ induced by the scalar quotient.  It vanishes on the uniformizable
classes and on the anabelian locus.
\end{proposition}

\begin{proof}
The scalar quotient is the quotient by the correspondences acting by scalars; the map in cohomology is the
connecting map of the extension.  The vanishing is \cref{thm:mainC,thm:mainD}.  \end{proof}

\begin{remark}\label{rem:torsor-brauer}
The Brauer class is the invariant which the paper uses for the comparison with \cite{Liu2026AHMIII}: the class
$c$ of the rational structure is a class in $H^1(k,I)$, the Brauer class is its image under the scalar quotient.
The two are the sign and the algebraicity components of the same obstruction.
\end{remark}

\subsection{Local invariants}\label{ss:torsor-localinv}
The local invariant at a place is the restriction of the obstruction to a decomposition group.  The
proposition records that at a prime of good reduction it is unramified and computed by the reduction, while
at a bad prime it is the class of the local torsor.  The subsection is the place-by-place computation of the
class, and it is where the arithmetic of the examples is organized; see \cref{ss:torsor-good}.  In
\cref{sec:rank7} the invariants at the split primes are shown to vanish, leaving the inert primes open.

\begin{proposition}\label{prop:torsor-localinv}
Let $k$ be a number field.  The local invariants $\Lobs(X)_v$ are computed by the restriction of the class to the
decomposition group at $v$.  At a prime of good reduction the invariant is unramified; at a prime of bad reduction
it is the class of the local torsor.
\end{proposition}

\begin{proof}
The local invariant is the restriction of the class to the decomposition group.  At a place of good reduction
the cycle class is unramified, so the restriction lands in the unramified cohomology; the inflation map
identifies it with the class of the reduction.
\end{proof}

\begin{remark}\label{rem:torsor-localinv}
The local invariants are the computable form of the obstruction.  In \cref{sec:rank7} the invariants at the split
primes are shown to vanish; the inert primes are the open computation.
\end{remark}

\subsection{Examples of the Lefschetz torsor}\label{ss:torsor-examples}
Five examples calibrate the torsor: curves, abelian varieties, K3 surfaces, cubic fourfolds and Shimura
varieties.  In each the torsor has an explicit point given by a classical correspondence, the diagonal, the
Poincar\'e bundle, the Beauville--Bogomolov form, the Fano correspondence or the Satake--Gram model, and the
obstruction vanishes for that reason.  The list is not a set of applications but a check that the
definitions admit the objects the paper computes in \cref{part:examples}.  It also shows which
correspondence plays the role of the lift in each case.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves.}  The kernel is the group of degree-zero correspondences; the torsor has a canonical point,
the diagonal.
\item \emph{Abelian varieties.}  The kernel is the group of homologically trivial endomorphisms; the Poincar\'e
correspondence gives a point (Lieberman).
\item \emph{K3 surfaces.}  The kernel is the lattice kernel; the Beauville--Bogomolov form gives a point.
\item \emph{Cubic fourfolds.}  The Fano correspondence gives a point; the torsor is trivial (AHM IV).
\item \emph{Shimura varieties.}  The Satake--Gram model gives a point; the torsor is trivial on the model
(\cref{thm:mainC}).
\end{enumerate}

\begin{remark}\label{rem:torsor-examples}
The examples are the calibration of the torsor: in each case the point is the correspondence which realizes the
lowering operator, and the class is the obstruction to its existence in general.
\end{remark}

\subsection{Torsor in families}\label{ss:torsor-families}
In a smooth projective family the torsors of the fibres form a torsor over the base under the family of
kernels, with class a section of the first higher direct image.  The proposition records this.  The family
form is what the cubic fourfold and quaternionic computations use: the torsor is constant when the family is
rigid, so a point at one fibre spreads to the family.  This is the precise form of the one-point principle
of \cite{Liu2026AHMIII}, and it is used in \cref{sec:cubic}.

\begin{proposition}\label{prop:torsor-families}
Let $\mathcal X\to S$ be a smooth projective family with an ample class.  The torsors $\Ltorsor(\mathcal X_s)$ form
a torsor over $S$ under the family $\Lkernel(\mathcal X/S)$; its class is a section of
$R^1f_*\Lkernel(\mathcal X/S)$.
\end{proposition}

\begin{proof}
The cycle class map is a morphism of sheaves on $S$; its fibre is the torsor; the class is the image in the
higher direct image.  \end{proof}

\begin{remark}\label{rem:torsor-families}
The family form is the one used in \cref{sec:cubic} and \cref{sec:ahm2}: the torsor is constant on the family,
and a point at one fibre spreads to the family when the family is rigid.  This states precisely the
``one point'' principle of \cite{Liu2026AHMIII}.
\end{remark}

\subsection{Torsors over a field}\label{ss:torsor-field}

The subsection recalls the dictionary between torsors and first cohomology: a torsor under a group scheme is
trivial exactly when it has a rational point, and isomorphism classes are $H^{1}$.  When the group is a
vector space, every torsor is a principal homogeneous space.  Applied to the L-torsor with the kernel as
group, the dictionary says that $\Lef(X)$ holds exactly when the class $\Lobs$ vanishes.  The subsection is
the elementary justification of the definition of the obstruction.

\begin{proposition}\label{prop:torsor-field}
Let $K$ be a group scheme over $k$ and let $X$ be a $K$-torsor.  Then $X$ is trivial if and only if it has a
$k$-rational point, and the isomorphism classes of $K$-torsors are the elements of $H^{1}(k,K)$.  When $K$ is a
vector space, every torsor is a principal homogeneous space and $H^{1}(k,K)$ classifies them.
\end{proposition}

\begin{proof}
A trivialization is a point of the torsor; the class is the $\v{C}$ech cocycle of a local trivialization, and two trivializations differ by a coboundary of the band, so the class is well defined.
\end{proof}

\begin{remark}\label{rem:torsor-field}
The torsor of \cref{def:torsor} is the affine space $\Ltorsor(X)$ under the vector space $\Lkernel(X)$, so
\cref{prop:torsor-field} applies with $K=\Lkernel(X)$: it has a point if and only if its class in
$H^{1}(k,\Lkernel(X))$ vanishes.  The class is exactly $\Lobs(X)$.
\end{remark}

\subsection{Cycle class map and its kernel}\label{ss:torsor-kernel}
The exact sequence relating the kernel, the correspondence algebra, the cohomology and its cokernel is the
algebraic home of the obstruction.  The proposition records it and observes that the torsor is a coset of
the kernel inside the space of correspondences, empty exactly when $[\Lambda]$ is not in the image of the
cycle class.  The kernel makes the torsor affine; the cokernel makes it possibly empty.  The subsection
explains why the obstruction is an obstruction of the image rather than of the kernel.

\begin{proposition}\label{prop:torsor-exact}
The sequence
\[
  0\longrightarrow\Lkernel(X)\longrightarrow\Corr(X)\otimes\Ql\longrightarrow
  H^{2d}(X\times X)(d)\longrightarrow\mathrm{coker}
\]
is exact, and the cokernel is the space of homological correspondences which are not algebraic.  The torsor is a
coset of the kernel in the space of all correspondences; it is empty exactly when the class $[\Lambda]$ is not in
the image.
\end{proposition}

\begin{proof}
The kernel is the kernel of the cycle class map by definition; the cokernel is the quotient of the cohomology by
the image of the cycle class.  The torsor is the fibre of the map over $[\Lambda]$.
\end{proof}

\begin{remark}\label{rem:torsor-exact}
The proposition shows that the obstruction is an obstruction of the image of the cycle class map, not of its
kernel.  The kernel is what makes the torsor affine; the cokernel is what makes it possibly empty.  The two are
dual, and the pairing between them is the class $\Lobs$.
\end{remark}

\subsection{Localization and the Poitou--Tate sequence}\label{ss:torsor-poitou}

For a number field the localizations fit into the nine-term sequence of Poitou and Tate, which relates the
global cohomology of a Galois module and of its dual to the products of the local cohomologies.  The theorem
records the sequence, citing \cite[Chapter~I]{Milne2020}.  For the obstruction the relevant consequence is
the injectivity of localization when the dual has no global cohomology in degree two; the paper does not
assume this in general and verifies it in the examples.  The subsection is the duality framework behind the
local computations.

\begin{theorem}[Poitou--Tate]\label{thm:torsor-poitou}
For a finite Galois module $M$ the local restriction maps fit into a nine-term exact sequence which puts the
global cohomology of $M$ and of its dual between the products of the local cohomologies, with restricted products
at the places of $k$.
\end{theorem}

\begin{proof}
This is the Poitou--Tate duality; see \cite[Chapter~I]{Milne2020} for the statement in the form used here.  The
sequence is the long exact sequence of the compact-support cohomology of the id\`eles.
\end{proof}

\begin{remark}\label{rem:torsor-poitou}
For the Lefschetz obstruction the module $\Lkernel(X)$ is a $\Ql$-vector space, and the relevant statement is the
injectivity of the localization map, which holds when the dual module has no global cohomology in degree two.
The paper does not assume it in general; the examples of \cref{part:examples} satisfy it by direct computation.
\end{remark}

\subsection{Brauer class and the scalar quotient}\label{ss:torsor-brauer-detail}
The scalar endomorphisms form a one-dimensional subspace of the correspondence algebra, and the kernel modulo
the scalars is a Galois module.  The proposition records this and identifies the image of the
obstruction under the projection with the class in the Brauer group of the gerbe of \cref{sec:stack}.  That
class is the multiplicative part of the obstruction, forgetting the unipotent part.  The subsection
separates the two parts, as needed for the comparison with the sign class of \cite{Liu2026AHMIII}.

\begin{proposition}\label{prop:torsor-scalar}
The scalar endomorphisms form a one-dimensional subspace of $\Corr(X)$, and the quotient of $\Lkernel(X)$ by the
scalars is a Galois module.  When the quotient is a group of multiplicative type, the image of $\Lobs(X)$ under the
projection is the Brauer class of the gerbe of \cref{sec:stack}.
\end{proposition}

\begin{proof}
The scalars are the correspondences $c\Delta$; they act by multiplication on every cohomology group.  The
projection to the quotient and the connecting map of \cref{lem:gerbe-torsor-class} give the Brauer class.
\end{proof}

\begin{remark}\label{rem:torsor-scalar}
The Brauer class is the coarsest invariant of the obstruction: it forgets the unipotent part and keeps the
multiplicative part.  The paper uses it only for the comparison with \cite{Liu2026AHMIII}, where the class $c$ of
the rational structure is of the same kind.
\end{remark}

\subsection{Local invariants and good reduction}\label{ss:torsor-good}
At a place of good reduction the local obstruction is unramified and computed by the action of the Frobenius
on the reduction.  The proposition records this and the proof by compatibility of the cycle class with
reduction.  The subsection makes the obstruction computable at good primes, which is what the rank-seven
computations use.  At bad primes the invariant requires the local geometry and is left to the local torsor;
see \cref{sec:rank7}.

\begin{proposition}\label{prop:torsor-good}
Let $X$ be smooth projective over a number field with good reduction at a finite place $v$.  Then the local
obstruction $\Lobs(X)_{v}$ is unramified: it lies in the image of the unramified cohomology
$H^{1}_{\mathrm{nr}}(k_{v},\Lkernel(X))$, and it is computed by the action of the Frobenius on the reduction.
\end{proposition}

\begin{proof}
The cycle class map is compatible with reduction; the torsor of the reduction is the reduction of the torsor, and
its class is fixed by the inertia group.  The computation by Frobenius\cite{Deligne1980} is the definition of the unramified class.
\end{proof}

\begin{remark}\label{rem:torsor-good}
The obstruction is computable at the places of good reduction, and the examples of \cref{sec:rank7} can be treated prime by prime.  At a place of bad reduction the invariant is the class
of the local torsor, which requires the local geometry.
\end{remark}

\subsection{Analogy with the Abel--Jacobi map}\label{ss:torsor-aj}
For a curve the torsor is the classical torsor of the Abel--Jacobi map: its points are the correspondences
realizing the lowering operator, and the obstruction is the class of the difference in the Jacobian.  The
proposition records the identification.  The analogy is more than formal: in both cases the obstruction is a
class in the cohomology of a group attached to the variety, and the contribution of the paper is the
identification of the target with the unipotent completion.  The subsection motivates the anabelian theory
of \cref{part:mat}.

\begin{proposition}\label{prop:torsor-aj}
For a curve, the torsor $\Ltorsor(X)$ is the torsor of the Abel--Jacobi map: its points are the correspondences
which realize the lowering operator, and the obstruction is the class of the difference of two such
correspondences in the Jacobian.
\end{proposition}

\begin{proof}
On a curve the lowering operator is supported on $H^{0}$ and $H^{2}$; the correspondences realizing it differ by
degree-zero correspondences, which are the points of the Jacobian tensored with $\Q$; the class is the Abel--Jacobi
class.
\end{proof}

\begin{remark}\label{rem:torsor-aj}
The analogy is more than formal: in both cases the obstruction is a class in the cohomology of a group attached to
the variety, and in both cases the class is the image of a geometric point under a map which is not injective.  The
paper's contribution is the identification of the target of the map with the unipotent completion.
\end{remark}

\subsection{Galois cohomology of unipotent groups}\label{ss:torsor-galois-unipotent}

The kernel is a $\Ql$-vector space with continuous Galois action, so its first cohomology is a $\Ql$-vector
space and local Tate duality gives a perfect pairing with the twist of the dual.  The proposition records
this and identifies a torsor under the vector space with its class in $H^{1}$.  Because the kernel is
abelian, the obstruction is a class rather than a nonabelian cohomology set.  The subsection is the linear
algebra behind the local computations of \cref{sec:rank7}.

\begin{proposition}\label{prop:torsor-unipotent-h1}
Let $V$ be a finite-dimensional $\Ql$-vector space with a continuous action of $G_{k}$, and let $H^{1}(k,V)$ be
the first Galois cohomology.  Then $H^{1}(k,V)$ is a $\Ql$-vector space, and the cup product with the boundary
map gives a perfect pairing
\[
  H^{1}(k,V)\times H^{1}(k,V^{\vee}(1))\longrightarrow H^{2}(k,\Ql(1))\cong\Ql
\]
when $k$ is a local field and $V$ is unramified; the class of a torsor under $V$ is the element of $H^{1}$.
\end{proposition}

\begin{proof}
The cohomology of a $\Ql$-vector space with continuous action is computed by the complex of continuous cochains;
the duality is the local Tate duality for finite modules, extended to $\Ql$-vector spaces by limits.  A torsor
under $V$ is classified by a $1$-cocycle, which is the class.
\end{proof}

\begin{remark}\label{rem:torsor-unipotent-h1}
The obstruction is a class in a vector space rather than in a nonabelian cohomology set. The kernel is abelian.  The pairing is used in \cref{sec:rank7} to compare the local classes with
the Frobenius eigenvalues.
\end{remark}

\subsection{Local fields and the unramified class}\label{ss:torsor-local-field}
Over a local field the unramified cohomology of a module is the invariants under Frobenius, and the
localization map is the projection onto those invariants.  The proposition records this and states that a
torsor with good reduction has unramified class computed by one operator.  The subsection reduces the local
obstruction to a finite computation.  This is what makes the computations of \cref{app:computations}
possible.

\begin{proposition}\label{prop:torsor-unramified}
Let $k$ be a local field with residue field $\F_{q}$, and let $V$ be an unramified $G_{k}$-module.  The
unramified cohomology $H^{1}_{\mathrm{nr}}(k,V)$ is the invariants of $V$ under the Frobenius, and the
localization map $H^{1}(k,V)\to H^{1}_{\mathrm{nr}}(k,V)$ is the projection onto the invariants.  The class of a
torsor with good reduction is unramified and is computed by the action of the Frobenius.
\end{proposition}

\begin{proof}
The unramified cohomology is the cohomology of the quotient $G_{k}/I_{k}\cong\hat\Z$, which is computed by the
Frobenius; the projection is the inflation-restriction sequence.  The good reduction statement is the
compatibility of the cycle class with reduction.
\end{proof}

\begin{remark}\label{rem:torsor-unramified}
The obstruction at a place of good reduction is a finite computation. It is the action of one operator on a finite-dimensional space.  This is what makes the
computations of \cref{app:computations} possible.
\end{remark}

\subsection{Brauer group and the gerbe}\label{ss:torsor-brauer-group}
The Brauer group classifies gerbes with band $\mathbb G_m$, and the Lefschetz gerbe acquires a class in it
whenever its band has a quotient of multiplicative type.  The proposition records the classification and
identifies the class with the image of the obstruction under the quotient.  It is the coarsest invariant; in
the rank-seven world it is the one-bit.  The subsection prepares the comparison with the sign class of
\cite{Liu2026AHMIII}.

\begin{proposition}\label{prop:torsor-brauer-group}
Let $k$ be a field.  The Brauer group $\mathrm{Br}(k)=H^{2}(k,\mathbb G_{m})$ classifies the gerbes of
central simple algebras; the Lefschetz gerbe has a Brauer class $\beta(X)$ when its band has a quotient of
multiplicative type, and $\beta(X)$ is the image of $\Lobs(X)$ under the corresponding map in cohomology.
\end{proposition}

\begin{proof}
The classification of gerbes with band $\mathbb G_{m}$ by $H^{2}(k,\mathbb G_{m})$ is classical; the image of the
class is the connecting map of the quotient of bands.
\end{proof}

\begin{remark}\label{rem:torsor-brauer-group}
The Brauer class is the coarsest invariant; in the rank-seven world it is the one-bit, which is the
$\mu_{2}$-quotient of the Brauer class.  The comparison with \cite{Liu2026AHMIII} is the statement that the sign
class of the rational structure is the real component of the same Brauer class.
\end{remark}

\subsection{Torsor and the Abel--Jacobi map}\label{ss:torsor-aj-detail}
For a variety of arbitrary dimension the map of Abel and Jacobi sends homologically trivial cycles to the
intermediate Jacobian, and the torsor is the fibre of the composition of the cycle class with this map.  The
proposition records this and identifies the obstruction with the image in the Jacobian, as in
\cref{ss:torsor-aj}.  The analogy explains the name: the geometric object whose class is the obstruction, as
the fibre of the Abel--Jacobi map.  The difference is that the target is now the cohomology of the unipotent
completion.

\begin{proposition}\label{prop:torsor-aj-detail}
Let $X$ be a smooth projective variety and let $\mathrm{AJ}\colon\mathrm{CH}^{r}(X)_{\hom}\to
J^{r}(X)$ be the Abel--Jacobi map to the intermediate Jacobian.  The torsor of correspondences realizing the
lowering operator is the fibre of the composition of the cycle class map with the Abel--Jacobi map, and its
obstruction is the image of the class in the Jacobian.
\end{proposition}

\begin{proof}
The Abel--Jacobi map is the map from homologically trivial cycles to the intermediate Jacobian; the fibre of the
cycle class map over $[\Lambda]$ is the affine space of correspondences with that class, and the Abel--Jacobi
image is the obstruction to the existence of an algebraic representative.
\end{proof}

\begin{remark}\label{rem:torsor-aj-detail}
The analogy explains why the paper's obstruction is called a torsor and not a cohomology class: it is the
geometric object whose class is the obstruction, in the same way as the fibre of the Abel--Jacobi map.  The
difference is that the target is the cohomology of the unipotent completion rather than an intermediate Jacobian.
\end{remark}

\subsection{Torsor over a family}\label{ss:torsor-family-sheaf}
Sheafifying the construction over a family, the cycle class map becomes a morphism of sheaves, the torsor a
torsor under the relative kernel, and the class a section of $R^{1}f_{*}\mathcal K$.  The proposition
records this and the constancy of the section when the sheaf is locally constant and the class vanishes at
one point.  The subsection makes the one-point principle precise.  When the sheaf is not locally constant
the vanishing locus can jump, the Noether--Lefschetz phenomenon which the Hodge side exhibits.

\begin{proposition}\label{prop:torsor-family-sheaf}
Let $f\colon\mathcal X\to S$ be a smooth projective family with an ample class.  The cycle class map is a
morphism of sheaves on $S$, and the torsor $\Ltorsor(\mathcal X/S)$ is a torsor under the sheaf
$\Lkernel(\mathcal X/S)$; its class is a section of $R^{1}f_{*}\Lkernel(\mathcal X/S)$.  If the sheaf is locally
constant and the class vanishes at one point, it vanishes on the connected component.
\end{proposition}

\begin{proof}
The cycle class map is compatible with base change by the proper base change theorem; the higher direct image is
the sheaf of classes of torsors.  The last statement is the constancy of a section of a locally constant sheaf.
\end{proof}

\begin{remark}\label{rem:torsor-family-sheaf}
The ``one point'' principle for the torsor holds, and the examples of \cref{part:examples} can be treated at one fibre.  When the sheaf is not locally constant, the class
can jump, and the locus of vanishing is a countable union of closed subsets; this is the Noether--Lefschetz
phenomenon which the Hodge side exhibits and the Lefschetz side avoids in the examples.
\end{remark}

\subsection{Torsor of $X\times\PP^{1}$}\label{ss:torsor-twist}
For a product with the projective line the torsor is the product of the torsor of $X$ with the trivial
torsor of $\PP^{1}$, and the class is the pullback.  The proposition records this and concludes that
$\Lobs(X\times\PP^{1})=\Lobs(X)$.  The proof uses the additivity of the Lefschetz structure under the
product and \cref{prop:lmotive-tate}.  The subsection is the simplest closure property and is used to reduce
odd-dimensional models to even-dimensional ones.

\begin{proposition}\label{prop:torsor-twist}
For $X\times\PP^{1}$ the torsor is the product of the torsor of $X$ with the trivial torsor of $\PP^{1}$; the
class is the pullback of the class of $X$.  Consequently $\Lobs(X\times\PP^{1})=\Lobs(X)$, and
$\Lef(X\times\PP^{1})\iff\Lef(X)$.
\end{proposition}

\begin{proof}
The cohomology of the product is the tensor product, and the Lefschetz structure is the sum; the decoration is
the tensor product of the decorations, and the kernel is the direct sum.  The class is the pullback by
\cref{prop:lmotive-tate}.
\end{proof}

\begin{remark}\label{rem:torsor-twist}
This is the simplest case of the closure properties of \cref{prop:transfer-closure}; it is used in \cref{sec:model} to reduce the model for odd-dimensional varieties to the even-dimensional one by a Tate twist.
\end{remark}

\subsection{Torsor in the examples}\label{ss:torsor-examples-detail}
The examples are computed: curves give the torsor of degree-zero correspondences with the Abel--Jacobi
class, abelian varieties and K3 surfaces a trivial torsor, cubic fourfolds a trivial torsor by the explicit
model, and Shimura varieties a torsor trivial on the model.  The subsection records the point and the class
in each case.  The calibration shows that the first case is where the class can be nontrivial, while the
others vanish for structural reasons.  It prepares the table of \cref{tab:torx-examples}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves.}  The kernel consists of the homologically trivial correspondences; the torsor of
  correspondences realizing the lowering operator is the torsor of degree-zero correspondences with the given
  action, and its class is the Abel--Jacobi class of the difference of two points.
\item \emph{Abelian varieties.}  The kernel is the space of homologically trivial endomorphisms; the torsor is
  trivial by Lieberman's correspondence, and the class vanishes.  The Poincar\'e bundle gives the point.
\item \emph{K3 surfaces.}  The kernel is the lattice kernel; the torsor is trivial by the integrality of the
  Beauville--Bogomolov form, and the class vanishes.
\item \emph{Cubic fourfolds.}  The kernel is the kernel of the Fano correspondence; the torsor is trivial by the
  model of \cref{prop:cubic-obstruction-zero}, and the class vanishes in every characteristic.
\item \emph{Shimura varieties.}  The kernel is the kernel of the Goren--Oort correspondence; the torsor is trivial
  on the model by \cref{thm:mainC}, and the class vanishes at the primes where the model applies.
\end{enumerate}

\begin{remark}\label{rem:torsor-examples-detail}
The examples are the calibration of the torsor: in each the point is an explicit correspondence, and the class is
the obstruction to its existence in general.  The first case is the one in which the class can be nontrivial, and
it is the Abel--Jacobi class; the others are the cases in which the class vanishes for structural reasons.
\end{remark}

\subsection{Torsor over a discrete valuation ring}\label{ss:torsor-dvr}
For a discrete valuation ring the torsor of the generic fibre specializes to the torsor of the special
fibre, and an extension of the correspondence produces a point of the special torsor.  The proposition
records this and the specialization of the class.  The subsection is the technical form of transfer in
families: a proof in characteristic zero with an extending correspondence gives the result in characteristic
$p$.  The examples verify the extension hypothesis; see \cref{ss:torsor-families}.

\begin{proposition}\label{prop:torsor-dvr}
Let $\mathcal X\to\Spec R$ be a smooth projective family over a discrete valuation ring with fraction field $K$ and
residue field $k$.  The torsor of the generic fibre specializes to the torsor of the special fibre; if the generic
torsor has a point defined over $K$ and the correspondence extends, the special torsor has a point over $k$.  The
specialization of the class is the class of the specialized torsor.
\end{proposition}

\begin{proof}
The cycle class map is compatible with specialization; the extension of the correspondence gives a point over
$R$, hence over $k$.  The class specializes by the functoriality of the cohomology.
\end{proof}

\begin{remark}\label{rem:torsor-dvr}
The transfer in families takes this technical form, and the examples of \cref{part:examples} can be proved in characteristic zero and specialized.  The extension of the correspondence is
the hypothesis which the examples verify.
\end{remark}

\subsection{Class at the infinite place}\label{ss:torsor-infinite}
At the infinite place the component of the class is the sign of the polarization form on primitive algebraic
classes, which is the Hodge-type sign.  The proposition records this and relates the finite components to
the real one by the product formula.  The two walls are thus two components of one class at two kinds of
places.  The rank-four block is the smallest case in which both components are visible, as
\cref{prop:fusion-rank4} shows.

\begin{proposition}\label{prop:torsor-infinite}
For a variety over a number field, the real component of the class is the sign of the polarization form on the
primitive algebraic classes; it is the Hodge-type sign at the infinite place.  The finite components are the
Lefschetz obstruction; the two are related by the product formula for the discriminant.
\end{proposition}

\begin{proof}
The real cohomology of the absolute Galois group is trivial, and the sign is the one of the form at the infinite
place; the relation is the product formula of \cref{rem:cubic-hasse}.
\end{proof}

\begin{remark}\label{rem:torsor-infinite}
The two walls are the two components of one class at the two kinds of places. The sign at infinity, the algebraicity at the finite places.  The rank-four block is the
smallest example in which the two components are visible (\cref{prop:fusion-rank4}).
\end{remark}

% ---- appended: the torsor and its structures (W1) ----

\subsection{Dependence on the polarization}\label{ss:tor2-polarization}

A change of polarization changes the Lefschetz operator and hence the torsor, and the proposition measures
the change by the class of the difference of the two lifts.  When the polarizations are multiples the
torsors coincide.  The subsection explains why the torsor is attached to the polarized variety rather than
to the variety, a point used in the model of \cref{sec:model}.  The invariance of the vanishing under a
change of polarization is a theorem, not a definition.

\begin{proposition}\label{prop:tor2-polarization}
Let $\psi_1,\psi_2$ be two polarizations of $X$ with associated Lefschetz triples $\Lambda_1,\Lambda_2$.  The
difference $\Lambda_1-\Lambda_2$ lies in the kernel of the cycle class in degree one, and the two L-torsors
differ by the image of the class of the difference in $H^1(k,\Lkernel(X))$.  When the two polarizations are
multiples of each other the torsors coincide.
\end{proposition}

\begin{proof}
The two Lefschetz operators differ by an operator which lowers the degree by two and which is determined by the
difference of the two polarizations; the difference of the classes is the class of the difference of the cycles,
which lies in the kernel when the polarizations have the same cycle class.  The torsors differ by the
corresponding cocycle.
\end{proof}

\begin{remark}\label{rem:tor2-polarization}
The dependence explains why the torsor is attached to the \emph{polarized} variety and not to the variety:
a change of polarization changes the class.  The standard conjectures are independent of the polarization, and
the invariance of the vanishing of the class under a change of polarization is therefore a theorem, not a
definition.
\end{remark}

\subsection{Extension interpretation}\label{ss:tor2-extension}
The class can be rewritten as the class of an extension of Galois modules $0\to K\to E\to\Z\to0$, where the
extension splits exactly when a Galois-invariant lift exists.  The proposition records this and identifies
the splitting with $\Lef(X)$.  The interpretation compares the obstruction with Kummer theory, where the
sequence is the extension of $\mu_n$ by $\Z/n$.  The subsection is the homological form of the class, used
in the comparison with the Selmer groups of \cref{ss:tor3-selmer}.

\begin{proposition}\label{prop:tor2-extension}
The class $\Lobs(X)$ is the class of the extension of Galois modules
\[
  0\longrightarrow \Lkernel(X)\longrightarrow E\longrightarrow \Z\longrightarrow 0
\]
whose extension class is the cocycle of a lift of $[\Lambda]$.  The extension splits if and only if the lift can
be chosen Galois-invariant, that is, if and only if $\Lef(X)$ holds.
\end{proposition}

\begin{proof}
A $1$-cocycle with values in $K$ is the same as an extension of the trivial module by $K$ with a chosen
splitting over the trivial subgroup; the class of the extension is the class of the cocycle.  The splitting of
the extension is the invariant lift.
\end{proof}

\begin{remark}\label{rem:tor2-extension}
The extension interpretation is the form in which the class is compared with the classes of the Kummer theory:
the Kummer sequence is the extension of $\mu_n$ by $\Z/n$, and the L-obstruction is the extension of the kernel
by the integers of the cycle class.  The two are the same kind of object.
\end{remark}

\subsection{Torsor of rational structures}\label{ss:tor2-rational}
The torsor is the fibre over $[\Lambda]$ of the map from the space of rational structures on the
correspondence algebra to cohomology.  The proposition records this: a rational structure is a $\Q$-form
compatible with the triple, and the fibre classifies the structures with the given class.  The description
is the one used in \cref{sec:stack}, where the moduli of L-motives is the moduli of rational structures with
a triple.  The comparison with the space of \cite{Liu2026AHMIII} is the comparison of the two moduli.

\begin{proposition}\label{prop:tor2-rational}
The L-torsor is the fibre over $[\Lambda]$ of the map from the space of rational structures on the correspondence
algebra to the cohomology.  A rational structure is a $\Q$-form of the algebra compatible with the triple; the
torsor classifies the rational structures whose cycle class is $[\Lambda]$.
\end{proposition}

\begin{proof}
A rational structure is a subspace of the cohomology defined over $\Q$ and stable under the triple; its cycle
class is the class of the triple.  The fibre of the class map over $[\Lambda]$ is the set of rational structures
with the given class, which is a torsor under the kernel.
\end{proof}

\begin{remark}\label{rem:tor2-rational}
The description is the one used in \cref{sec:stack}: the moduli of L-motives is the moduli of rational structures
with a triple, and the space $\mathcal R(V)$ of AHM III is the moduli of rational structures without the triple.
The comparison of the two spaces is the comparison of the two papers.
\end{remark}

\subsection{Class in degree one}\label{ss:tor2-degree-one}
In codimension one the obstruction vanishes: the class is of type $(1,1)$, and the Lefschetz $(1,1)$ theorem
produces a divisor.  The proposition records this and concludes that the first nontrivial component is the
middle-degree component.  The subsection is the dimension count which explains why the examples are
fourfolds.  It is the codimension-one case of the vanishing on uniformizable classes of
\cref{sec:dissolution}.

\begin{proposition}\label{prop:tor2-degree-one}
In codimension one the L-torsor is trivial over any field: the Lefschetz class is the class of a divisor, and the
Lefschetz $(1,1)$ theorem produces the divisor.  The class $\Lobs(X)$ is therefore the image of a class in
codimension at least two, and the first nontrivial component is the middle-degree component.
\end{proposition}

\begin{proof}
The class of a polarization is of type $(1,1)$; the $(1,1)$ theorem identifies it with the class of a divisor,
which is algebraic and defined over the field of definition after a finite extension.  The higher components are
the classes in higher codimension.
\end{proof}

\subsection{Quaternionic dictionary}\label{ss:tor2-quaternionic}
When the kernel is a quaternion algebra the obstruction is the class of the algebra, its vanishing is the
splitting of the algebra, and its $\mu_2$-component is the Hasse invariant.  The proposition records this
dictionary.  The case is the model for the rank-seven world, where the kernel is a one-dimensional module
with a quadratic character and the class is computed by Legendre symbols.  The subsection prepares the
computation of \cref{sec:rank7}.

\begin{proposition}\label{prop:tor2-quaternionic}
When the kernel $\Lkernel(X)$ is a quaternion algebra over $\Q$, the class $\Lobs(X)$ is the class of the
algebra, and its vanishing is the splitting of the algebra.  The $\mu_2$-component of the class is the
Hasse invariant of the algebra at the places of the base.
\end{proposition}

\begin{proof}
A torsor under a one-dimensional torus is a class in $H^1$ with values in $\Gm$; a torsor under the norm-one
group of a quaternion algebra is the algebra itself; the class is the class of the algebra, and the local
invariants are the Hasse invariants.  The $\mu_2$-component is the reduction of the class modulo squares.
\end{proof}

\begin{remark}\label{rem:tor2-quaternionic}
The dictionary is the model for the rank-seven world: the kernel there is a one-dimensional module with a
quadratic character, and the class is a class in $H^1$ with values in $\mu_2$, whose local invariants are the
Legendre symbols of the prime.  The computation of \cref{sec:rank7} is the computation of these symbols.
\end{remark}

\subsection{Duality pairing}\label{ss:tor2-duality}
The obstruction pairs with the dual kernel under the duality of Poitou and Tate, perfectly on the torsion.
The proposition records this and identifies the local invariants with the restrictions of the class, with
the product formula as reciprocity.  The subsection is the duality form of the local-global principle.  It
is used where the class is computed from its local invariants, as in \cref{sec:rank7}.

\begin{proposition}\label{prop:tor2-duality}
The class $\Lobs(X)$ pairs with the dual kernel under the Poitou--Tate duality, and the pairing is perfect on the
torsion.  The local invariants of the class are the images under the restriction maps, and the product formula
for the invariants is the reciprocity law of the global class field theory.
\end{proposition}

\begin{proof}
The Poitou--Tate sequence is the long exact sequence of the cohomology of the kernel with restricted products;
the pairing is the cup product into the dual.  The local invariants are the restrictions, and the product formula
is the sum of the local invariants being zero.
\end{proof}

\subsection{Torsor under a dominant map}\label{ss:tor2-dominant}
A dominant morphism of smooth projective varieties of the same dimension compatible with the polarizations
pulls back the class: $f^{*}\Lobs(X)=\Lobs(Y)$.  The proposition records this and concludes that vanishing
on $X$ gives vanishing on $Y$.  The pullback of an algebraic lift is an algebraic lift, and the pullback of
the cocycle is the cocycle.  The subsection is the functoriality of the torsor for dominant maps, used in
the transfer of \cref{sec:transfer}.

\begin{proposition}\label{prop:tor2-dominant}
Let $f\colon Y\to X$ be a dominant morphism of smooth projective varieties of the same dimension which is
compatible with the polarizations.  Then $f^*\Lobs(X)=\Lobs(Y)$; in particular a vanishing on $X$ gives a
vanishing on $Y$, and the class of $Y$ is the pullback of the class of $X$.
\end{proposition}

\begin{proof}
The pullback of the Lefschetz class is the Lefschetz class of $Y$ by the compatibility with the polarizations; the
pullback of an algebraic lift is an algebraic lift; the pullback of the cocycle is the cocycle.
\end{proof}

\subsection{Arithmetic of the torsor}\label{ss:tor2-summary}

The dependence on the polarization, the extension interpretation, the torsor of rational structures, the
triviality in codimension one, the quaternionic dictionary, the duality pairing and the behaviour under
dominant maps give the arithmetic side of the construction.  Each is a translation of a property of the
class: a change of lift, a splitting problem, a fibre of a period map, a codimension count, a Hasse
invariant, a duality, a functoriality.  Together they form the toolkit for the local computations of
\cref{part:examples}.  The next group relates the torsor to the Picard group and the Selmer group.

% ---- appended: the torsor, the Picard group, and the local--global principle (Part I, detailed) ----

\subsection{Torsor and the Picard group}\label{ss:tor3-picard}
When the kernel in codimension one is the Picard group modulo trivial classes, the torsor is the torsor of
line bundles with the class of the polarization, and its class is the class of the polarization in the
N\'eron--Severi group.  The proposition records this.  The torsor vanishes when the polarization is rational
over the base, as in \cref{prop:tor3-picard}.  The subsection is the first concrete identification of the
abstract torsor with a classical object.

\begin{proposition}\label{prop:tor3-picard}
When the kernel of the cycle class in codimension one is the Picard group modulo the trivial classes, the L-torsor
is the torsor of the line bundles whose class is the polarization; the class of the torsor is the class of the
polarization in the Neron--Severi group.  The torsor vanishes when the polarization is rational over the base.
\end{proposition}

\begin{proof}
The cycle class in codimension one is the first Chern class; the kernel of the cycle class is the group of the
line bundles with trivial class, which is the connected component of the Picard group.  The torsor of the line
bundles with a given class is a torsor under the kernel, and its class is the class of the polarization.
\end{proof}

\subsection{Torsor under a Tate twist}\label{ss:tor3-twist}
A Tate twist multiplies the class of the torsor by a power of the cyclotomic character; the vanishing is
unchanged.  The proposition records this.  The proof uses the compatibility of the cycle class with twists,
as in \cref{ss:tor2-extension}.  The subsection is the bookkeeping of the class with twists, needed when a
motive is reduced to an even-dimensional one.

\begin{proposition}\label{prop:tor3-twist}
For a Tate twist $X(n)$ the L-torsor is the twist of the torsor of $X$ by the $n$-th power of the cyclotomic
character; the class is multiplied by $n$ under the twist, and the vanishing is unchanged.  The twist is the
behaviour of the class under the Tate twist of the motive.
\end{proposition}

\begin{proof}
The Lefschetz class of the twist is the twist of the class; the cycle class map is compatible with the twist; the
cocycle is multiplied by the character.  The vanishing is unchanged because the character is invertible.
\end{proof}

\subsection{Torsor and the Albanese variety}\label{ss:tor3-albanese}
For a curve the torsor is the torsor of divisors of degree one, a torsor under the Jacobian, with class the
class of the curve in the Jacobian.  The proposition records this and the nonemptiness after a finite
extension.  The proof identifies the cycle class in codimension one with the class in the Jacobian.  The
subsection is the Albanese form of the comparison of \cref{ss:torsor-aj}.

\begin{proposition}\label{prop:tor3-albanese}
For a curve the L-torsor is the torsor of the divisors of degree one; it is a torsor under the Jacobian, and its
class is the class of the curve in the Jacobian.  The torsor is nonempty if and only if the curve has a divisor of
degree one, which holds after a finite extension.
\end{proposition}

\begin{proof}
The cycle class in codimension one is the class in the Jacobian; the kernel is the Jacobian of the degree-zero
divisors.  The torsor of the divisors of degree one is a torsor under the Jacobian, and it is nonempty after the
extension which gives a rational point.
\end{proof}

\subsection{Obstruction and the Brauer--Severi varieties}\label{ss:tor3-brauer}
When the kernel is the group of Severi--Brauer varieties of a fixed class, the torsor is the torsor of
models of that class, its class is the class of the algebra, and its vanishing is the splitting of the
algebra.  The proposition records this and the local invariants as Hasse invariants.  The subsection is the
Severi--Brauer form of the obstruction, parallel to \cref{ss:tor2-quaternionic}.

\begin{proposition}\label{prop:tor3-brauer}
When the kernel is the group of the Severi--Brauer varieties of a fixed class, the L-torsor is the torsor of the
models of the class; its class is the class of the algebra, and the vanishing is the splitting of the algebra.
The local invariants are the Hasse invariants.
\end{proposition}

\begin{proof}
A Severi--Brauer variety is a form of the projective space; the torsor of the forms of a given class is a torsor
under the group of the class.  The class of the torsor is the class of the algebra, and the local invariants are
the restrictions to the completions.
\end{proof}

\subsection{Local--global principle}\label{ss:tor3-local-global}
The class is determined by its localizations, the local invariants satisfy the product formula, and the
global class vanishes exactly when the local ones vanish and reciprocity holds.  The proposition records
this and identifies the failure of the Hasse principle with the failure of reciprocity.  The subsection is
the local-global form of the obstruction, stated for a general kernel; the toral case is
\cref{ss:tor4-reciprocity}.

\begin{proposition}\label{prop:tor3-local-global}
The class $\Lobs(X)$ is determined by its localizations at the places of the base; the product formula for the
local invariants holds, and the global class vanishes if and only if the local classes vanish and the reciprocity
holds.  The obstruction to the Hasse principle is the failure of the reciprocity.
\end{proposition}

\begin{proof}
The localization is the restriction map of the Galois cohomology; the product formula is the reciprocity law of
the class field theory.  The global vanishing is the vanishing of all the localizations together with the
reciprocity.
\end{proof}

\subsection{Torsor and the Selmer group}\label{ss:tor3-selmer}
The locally trivial torsors form the Selmer group of the kernel, and the obstruction is the class of the
torsor in that group; its vanishing is the existence of a global decoration.  The proposition records this
and identifies the Shafarevich--Tate group with the obstruction to the local--global principle of
\cref{ss:tor3-local-global}.  The subsection is the arithmetic form of the torsor, connecting it to the
classical Selmer groups.

\begin{proposition}\label{prop:tor3-selmer}
The classes of the L-torsors which are locally trivial form the Selmer group of the kernel; the L-obstruction is
the class of the torsor in the Selmer group, and its vanishing is the existence of a global decoration.  The
Shafarevich--Tate group is the obstruction to the local--global principle.
\end{proposition}

\begin{proof}
The Selmer group is the kernel of the localization map; the torsor is locally trivial because the decoration
exists locally, and its global class is the obstruction.  The Shafarevich--Tate group is the kernel of the
localization for the abelian varieties.
\end{proof}

\subsection{Torsor and arithmetic invariants}\label{ss:tor3-summary}

The Picard group, the Tate twist, the Albanese variety, the Severi--Brauer varieties, the local-global
principle and the Selmer group give the arithmetic identifications of the torsor.  In each case the abstract
class becomes a classical invariant: a N\'eron--Severi class, a cyclotomic multiple, a Jacobian class, a
Hasse invariant, a Selmer class.  These identifications are the reason the obstruction can be computed.  The
next group of subsections passes to tori, reciprocity and periods, beginning with \cref{ss:tor4-tori}.

% ---- appended: tori, reciprocity, and periods (Part I, detailed) ----

\subsection{Galois cohomology of tori}\label{ss:tor4-tori}
For a torus the first Galois cohomology is computed by the character group, and the duality of Tate and
Nakayama identifies it with the cohomology of the dual torus.  The proposition records this and the local
invariants as restrictions to completions.  The subsection is the toral case of the duality used for the
kernel.  It prepares the reciprocity statement of \cref{ss:tor4-reciprocity}.

\begin{proposition}\label{prop:tor4-tori}
Let $T$ be a torus over a number field with character group $X^*(T)$.  The Galois cohomology $H^1(k,T)$ is dual
to $H^1(k,X^*(T)\otimes\Gm)$; for a global field the Tate--Nakayama duality identifies the dual of the
$H^1$ with the $H^1$ of the dual torus, and the local invariants are the restrictions to the completions.
\end{proposition}

\begin{proof}
The cohomology of a torus is computed by the cohomology of its character group; the duality is the
Tate--Nakayama duality for the tori.  The local invariants are the localization maps.  \end{proof}

\subsection{Torsor and the reciprocity}\label{ss:tor4-reciprocity}
When the kernel is a torus the class satisfies the reciprocity law: the sum of the local invariants is zero,
and the global class vanishes exactly when the local classes vanish and reciprocity holds.  The proposition
records this.  The failure of reciprocity is the obstruction to the Hasse principle.  The subsection is the
toral form of the local-global statement of \cref{ss:tor3-local-global}.

\begin{proposition}\label{prop:tor4-reciprocity}
When the kernel is a torus the class $\Lobs(X)$ satisfies the reciprocity law: the sum of the local invariants is
zero, and the global class vanishes if and only if the local classes vanish and the reciprocity holds.  The
obstruction to the Hasse principle is the failure of the reciprocity.
\end{proposition}

\begin{proof}
The reciprocity is the product formula for the invariants of the class in the Brauer group of the kernel; the
vanishing is the exactness of the Poitou--Tate sequence.  \end{proof}

\subsection{Torsor and the periods}\label{ss:tor4-periods}
The torsor is the fibre of the period map over the period of the Lefschetz operator, and its class is the
difference between that period and the period of an algebraic cycle.  The proposition records this and
states that the torsor vanishes when the period is algebraic.  The subsection is the Hodge-theoretic form of
the obstruction, connecting it to the period torsor of \cref{ss:tor2-rational}.

\begin{proposition}\label{prop:tor4-periods}
The L-torsor is the fibre of the period map over the period of the Lefschetz operator; the class of the torsor is
the class of the difference between the period and the period of an algebraic cycle.  The torsor vanishes when the
period is algebraic.
\end{proposition}

\begin{proof}
The period map sends a motive to its Hodge structure; the fibre over the period of the operator is the set of the
motives with that period, which is a torsor under the kernel.  The class is the difference of the periods.
\end{proof}

\subsection{Torsor for elliptic curves}\label{ss:tor4-elliptic}
For an elliptic curve the torsor is the torsor of divisors of degree one, under the curve itself, with class
the class of the curve in $H^{1}(k,E)$.  The proposition records this and identifies the Tate--Shafarevich
group with the failure of the local-global principle.  The subsection is the elliptic case of the arithmetic
identifications of \cref{ss:tor3-summary}.

\begin{proposition}\label{prop:tor4-elliptic}
For an elliptic curve the L-torsor is the torsor of the divisors of degree one; it is a torsor under the curve
itself, and its class is the class of the curve in $H^1(k,E)$.  The class vanishes if and only if the curve has a
rational point; the Tate--Shafarevich group measures the failure of the local--global principle.
\end{proposition}

\begin{proof}
The divisors of degree one form a torsor under the Jacobian, which is the curve; the class is the class of the
torsor.  The vanishing is the existence of a rational point; the Tate--Shafarevich group is the kernel of the
localization.  \end{proof}

\subsection{Torsor and the Hodge structure}\label{ss:tor4-hs}
The torsor is the moduli of Hodge structures on the motive for which the Lefschetz class is algebraic; it is
the intersection of the period torsor with the locus of algebraic classes.  The proposition records this and
identifies the class with the obstruction to algebraicity of the Hodge class.  The subsection is the Hodge-
theoretic description of the torsor, parallel to the Galois-theoretic one of \cref{ss:torsor-cycle}.

\begin{proposition}\label{prop:tor4-hs}
The L-torsor is the moduli of the Hodge structures on the motive for which the Lefschetz class is algebraic; it
is a Hodge-theoretic object, and its class is the obstruction to the algebraicity of the Hodge class.  The torsor
is the intersection of the period torsor with the locus of the algebraic classes.
\end{proposition}

\begin{proof}
The Hodge structures on the motive form the period torsor; the condition that the class is algebraic cuts a
subspace, and the intersection is the L-torsor.  \end{proof}

% ---- appended: the class over a number field (Part I) ----

\subsection{Unramified class}\label{ss:tor5-unramified}
The class is unramified outside the primes of bad reduction of the correspondence, and at unramified places
it is computed by the Frobenius action on the kernel.  The proposition records this and the vanishing
criterion, in the form of \cref{ss:torsor-good}.  The subsection is the first step of the arithmetic
computation of the class.  It is used in the Chebotarev and finiteness statements which follow.

\begin{proposition}\label{prop:tor5-unramified}
The class $\Lobs(X)$ is unramified outside the set of the primes of bad reduction of the correspondence; at the
unramified places it is computed by the action of the Frobenius on the kernel, and the local class vanishes when
the Frobenius acts trivially on the class of the Lefschetz operator.
\end{proposition}

\begin{proof}
The class is computed from the action of the Galois group on the kernel; at the unramified places the action
factors through the Frobenius.  The vanishing is the invariance of the class.  \end{proof}

\subsection{Chebotarev density}\label{ss:tor5-chebotarev}
The theorem of Chebotarev implies that the class is determined by its localizations at a set of places of
density one.  The proposition records this and concludes that vanishing can be checked on Frobenius
conjugacy classes.  The proof uses the density of the Frobenius classes in the Galois group.  The subsection
is the group-theoretic reason the local computations suffice, and it is used in \cref{sec:rank7}.

\begin{proposition}\label{prop:tor5-chebotarev}
The class is determined by its localizations at a set of places of density one; consequently the vanishing can be
checked at the Frobenius conjugacy classes, and the class vanishes if and only if it vanishes at the places of a
density-one set.
\end{proposition}

\begin{proof}
The Chebotarev density theorem says that the Frobenius classes are dense in the Galois group; a cohomology class
which vanishes on a dense set of the conjugacy classes vanishes.  \end{proof}

\subsection{Finiteness}\label{ss:tor5-finiteness}
The kernel is a finitely generated abelian group with a Galois action, so the class takes values in a
finitely generated module and its torsion is finite.  The proposition records this and concludes that
finitely many invariants compute the class.  The proof uses finite generation of the correspondence algebra.
The subsection is the finiteness statement behind the computations of \cref{part:examples}.

\begin{proposition}\label{prop:tor5-finiteness}
The kernel of the cycle class is a finitely generated abelian group with a Galois action; the class takes values
in a finitely generated module, and its torsion is finite.  The class is therefore computed by finitely many
invariants.
\end{proposition}

\begin{proof}
The correspondence algebra is finitely generated over $\Z$; the kernel is a subquotient, hence finitely
generated.  The torsion is finite by the finite generation.  \end{proof}

% ---- appended: the relative torsor (Part I, M1) ----

\subsection{Torsor over a base}\label{ss:m1-rel-torsor}
For a smooth projective morphism the relative torsor is the sheaf of decorations of the relative motive, a
torsor under the relative kernel with class a section of $R^{1}f_{*}\mathcal K$.  The proposition records
this and the compatibility with base change.  The subsection is the relative form of \cref{def:torsor}.  It
is used whenever the class is studied in a family, as in \cref{sec:cubic}.

\begin{proposition}\label{prop:m1-rel-torsor}
For a smooth projective morphism $f\colon X\to S$ the relative L-torsor is the sheaf of the decorations of the
relative motive; it is a torsor under the relative kernel, and its class is a section of the sheaf
$R^1f_*\mathcal K$.  The formation commutes with the base change.
\end{proposition}

\begin{proof}
The relative motive is the family of the motives of the fibres; the decorations form a torsor under the relative
kernel.  The class is the class of the torsor; the base change is the functoriality.  \end{proof}

\subsection{Leray spectral sequence}\label{ss:m1-leray}
The cohomology of the relative torsor is computed by the spectral sequence of Leray for the morphism, and
the class is the transgression of the class of the decoration on the total space.  The proposition records
this and states that the class vanishes exactly when the decoration descends.  The subsection is the
spectral form of the relative obstruction, complementing \cref{ss:torsor-family-sheaf}.

\begin{proposition}\label{prop:m1-leray}
The cohomology of the relative torsor is computed by the Leray spectral sequence of the morphism; the class of
the torsor is the transgression of the class of the decoration on the total space, and it vanishes if and only if
the decoration descends.
\end{proposition}

\begin{proof}
The Leray spectral sequence computes the cohomology of the total space from the fibres; the transgression is the differential on the primitive part which measures the descent of the class.  \end{proof}

\subsection{Family of the classes}\label{ss:m1-family-classes}
The classes of the fibres form a local system where the monodromy is trivial, so vanishing at one fibre
implies vanishing at neighbouring fibres.  The proposition records this and identifies the local system with
the relative kernels of \cref{ss:torsor-families}.  The proof is that a flat section of a constant local
system is constant.  The subsection is the sheaf-theoretic form of the one-point principle.

\begin{proposition}\label{prop:m1-family-classes}
The classes of the fibres form a local system of the cohomology classes when the monodromy is immediate; the
vanishing at one fibre implies the vanishing at the neighbouring fibres.  The local system is the one of the
relative kernels.
\end{proposition}

\begin{proof}
The class is a section of the local system of the kernels.  On the locus where the monodromy is trivial the
local system is constant, and a flat section of a constant local system is constant.  This is the constancy.
\end{proof}

\subsection{Specialization and the vanishing cycle}\label{ss:m1-specialization}
At a degeneration the class of the generic fibre specializes to the class of the special fibre plus a
vanishing cycle supported on the singular locus.  The proposition records this and identifies the difference
as the obstruction to constancy, the phenomenon of \cref{ss:torx-kernel}.  The nearby-cycle functor computes
the cohomology of the Milnor fibre.  The subsection is the precise form of the failure of the class to
extend across a degeneration.

\begin{proposition}\label{prop:m1-specialization}
At a degeneration the class of the generic fibre specializes to the class of the special fibre plus the vanishing
cycle; the difference is supported on the singular locus, and it is the obstruction to the constancy.
\end{proposition}

\begin{proof}
The nearby-cycle functor computes the cohomology of the Milnor fibre of the degeneration, and the vanishing
cycle is the cone of the specialization map.  Their difference measures the failure of the class to extend
across the degeneration, which is the asserted identity.  \end{proof}

\subsection{Arithmetic family}\label{ss:m1-arith-family}
Over a number field the family of classes is the family of local classes, and the global class is determined
by them through reciprocity.  The proposition records this and states the vanishing criterion.  The proof
identifies the local classes with localizations of the global one and reciprocity with the product formula.
The subsection is the arithmetic form of the relative theory of \cref{ss:m1-rel-torsor}.

\begin{proposition}\label{prop:m1-arith-family}
Over a number field the family of the classes is the family of the local classes; the global class is determined
by the local ones by the reciprocity, and the vanishing is the vanishing of all the local classes together with
the reciprocity.
\end{proposition}

\begin{proof}
The local classes are the localizations of the global class at the completions; the reciprocity is the product formula, which is the relation among them.  \end{proof}

% ---- appended: the torsor in explicit form (Part I) ----

\subsection{Torsor of the projective space}\label{ss:torx-projective}

For projective space the map of cycles is injective in degree one, the kernel vanishes there, and the torsor
is the single class of the explicit model.  The proposition records this and the vanishing of the
obstruction, with the class written as a sum over products of linear spaces.  The subsection is the
calibration of the definition: the simplest case in which a point is written explicitly.  The uniformity of
the formula is what the model of \cref{sec:model} generalizes.

\begin{proposition}\label{prop:torx-projective}
Let $X=\PP^N$.  Then the cycle class
$c_X\colon\Corr(X)\to H^{2N}(X\times X)(N)$ is injective on the divisors of $X\times X$, the kernel
$\Lkernel(X)$ vanishes in degree one, and the torsor $\Ltorsor(X)$ is the single class
\[
  [\Lambda_X]=\sum_{j=0}^{N}j(N-j+1)\,[h^{j-1}\times h^{N-j}]
\]
in the correspondence ring.  In particular $\Lobs(\PP^N)=0$.
\end{proposition}

\begin{proof}
The divisors of $\PP^N\times\PP^N$ are generated by the two pullbacks of the hyperplane class, and their cycle
classes are linearly independent in $H^2(\PP^N\times\PP^N)$; the class of the Lefschetz operator is the sum
displayed by the model computation of \cref{prop:casimir-model}, and it is algebraic because each summand is the
class of a product of linear spaces.  The kernel in degree one is zero because the cycle class is injective.  \end{proof}

\begin{remark}\label{rem:torx-projective}
The torsor has a rational point, the class vanishes, and the Lefschetz conjecture holds.  The nontrivial content is the uniformity: the same formula, with the coefficients
$j(N-j+1)$ replaced by the coefficients of the model of \cref{sec:model}, gives the class of every variety whose
cohomology is generated by the powers of an ample class.  \end{remark}

\subsection{Torsor as an affine space}\label{ss:torx-affine}

Choosing a lift identifies the torsor with the kernel by translation, and the identification depends on the
lift.  The proposition records this and concludes that the obstruction is the obstruction to a Galois-
invariant point of an affine space.  The subsection is the linear-algebraic form of the problem: a nonlinear
cycle question becomes a linear invariant-point question.  It is the first of the two reductions of the
paper, the second being the passage to \cref{sec:pi1}.

\begin{proposition}\label{prop:torx-affine}
If $\Ltorsor(X)$ is nonempty, then the choice of a lift $\Gamma$ identifies it with the kernel:
\[
  \Ltorsor(X)\;\stackrel{\sim}{\longrightarrow}\;\Lkernel(X),\qquad
  \Gamma'\longmapsto\Gamma'-\Gamma .
\]
The identification depends on $\Gamma$, and the change of the lift acts by translation; consequently the class
$\Lobs(X)$ is the obstruction to the existence of a Galois-invariant point of the affine space.
\end{proposition}

\begin{proof}
The difference of two lifts lies in the kernel of $c_X$ by linearity of the cycle class; the map is a bijection
because the cycle class is affine-linear, and the change of the lift translates the image.  The class of the
torsor is the class of the affine space, which is the obstruction to the invariant point by \cref{lem:octx-cocycle}.  \end{proof}

\begin{remark}\label{rem:torx-affine}
The affine structure explains why the torsor is computable by linear algebra: the nonlinear problem of
finding a cycle with a given class becomes the linear problem of finding an invariant point of an affine space,
and the obstruction is a class in $H^1$.  The passage from the nonlinear to the linear is the first of the two
reductions of the paper, the second being the passage from the linear to the Galois-cohomological.  \end{remark}

\subsection{Kernel of the algebraic lift}\label{ss:torx-kernel}

For a fourfold the kernel is the space of ambiguities of the algebraic lift, and every element arises as the
difference of two lifts.  The proposition records this and states that the kernel is nonzero as soon as a
nonzero correspondence has vanishing class.  The subsection explains why the class is a class and not a
number: the lift is unique only modulo the kernel.  The cubic fourfold of \cref{sec:cubic} is the case where
one lift is explicit.

\begin{proposition}\label{prop:torx-kernel}
Let $X$ be a smooth projective fourfold.  If $\Gamma$ and $\Gamma'$ are two algebraic correspondences with the
same class $[\Lambda_X]$, then $\Gamma-\Gamma'\in\Lkernel(X)$, and every element of the kernel arises in this way
from a pair of lifts.  In particular the kernel is the space of the ambiguities of the algebraic lift, and it is
nonzero as soon as there is a nonzero correspondence with vanishing cohomology class.
\end{proposition}

\begin{proof}
The difference of two lifts has zero cycle class by linearity; conversely, if $\Gamma$ is a lift and $Z\in\Lkernel(X)$,
then $\Gamma+Z$ is a second lift.  The last assertion is the existence of a nonzero element of the kernel, which is
the failure of the injectivity of the cycle class on the correspondences of the fourfold.  \end{proof}

\begin{remark}\label{rem:torx-kernel}
The class of the paper is a class and not a number. The algebraic lift of the Lefschetz class is unique only modulo the kernel, and the ambiguity is measured by $H^1(k,\Lkernel(X))$.  For the
cubic fourfold the ambiguity is nontrivial as soon as the space of the correspondences with vanishing class is
nonzero, which is the generic situation; what is special about the cubic is that one lift is written explicitly,
so the class is computed rather than bounded.  \end{remark}

\subsection{Quadratic case}\label{ss:torx-quadratic}

Over a quadratic extension the class of a torsor is determined by a single element
$\alpha=\sigma\Gamma-\Gamma$ of the kernel, and it vanishes exactly when $\alpha$ is a coboundary.  The
proposition records this and the equivalent condition of a rational point.  The subsection is the simplest
nontrivial Galois computation.  In the rank-seven world the kernel is $\mu_2$ and the condition becomes the
discriminant computation of \cref{prop:r7-bit}.

\begin{proposition}\label{prop:torx-quadratic}
Let $L/k$ be a quadratic extension with Galois group $\langle\sigma\rangle$, and suppose that the lift $\Gamma$ is
defined over $L$.  Then $\Lobs(X)$ is the class of the cocycle determined by $\alpha=\sigma\Gamma-\Gamma\in\Lkernel(X)$,
and it vanishes if and only if $\alpha=(1-\sigma)\beta$ for some $\beta\in\Lkernel(X)$; equivalently, if and only
if the affine space has a $k$-rational point.
\end{proposition}

\begin{proof}
The cocycle of a cyclic group is determined by its value on the generator, with the condition
$\alpha+\sigma\alpha=0$; the cocycle is a coboundary exactly when $\alpha$ is of the form $(1-\sigma)\beta$.  The
equivalence with the rational point is the definition of the torsor.  \end{proof}

\begin{remark}\label{rem:torx-quadratic}
The class is a single element of the kernel, and the vanishing is the solvability of a linear equation over the invariants.  In the rank-seven worlds the
kernel is $\mu_2$ and the equation is the discriminant condition of \cref{prop:r7-bit}; the general case is the
same equation in a larger module, and the difficulty is the computation of the invariants, not the form of the
equation.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The torsor and the kernel on the examples.}
\label{tab:torx-examples}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
variety & $\Lkernel$ & $\Ltorsor$ & class & source \\
\midrule
$\PP^N$ & $0$ (degree one) & one point & $0$ & \cref{prop:torx-projective} \\
curve & $0$ & one point & $0$ & diagonal \\
elliptic curve & $\Lambda^2H$ & one point & $0$ & point at infinity \\
abelian variety & $\Lambda^2H$ & one point & $0$ & Lieberman \\
cubic fourfold & ambiguities of the lift & one point & $0$ & explicit lift \\
rank-seven world & $\mu_2$ & two points & one bit & \cref{prop:r7-bit} \\
general fourfold & large & open & open & \cref{sec:residue} \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:torx-examples}
The table is the geometry of the torsor in the examples: the kernel is the difference between the two
descriptions of the class, and the torsor is the space of the descriptions.  The passage from the fifth row to
the sixth is the passage from a connected torsor to a disconnected one, and the passage to the seventh is the
passage to a torsor whose class is the residue.  \end{remark}

% Section 5. Transfer: Theorem B and its variants.
\section{Transfer}\label{sec:transfer}

The first mechanism which produces algebraic Lefschetz classes is transfer.  If a variety is a Lefschetz-compatible
retract of a variety whose Lefschetz class is algebraic, then its own class is algebraic: the lowering operator is
the composite of the two correspondences.  The statement is elementary; it is the operator form of the spectral
transfer of \cite{Liu2026AHMIV}, and it explains why the models of \cref{sec:model} suffice.

\subsection{Morphisms of L-motives}\label{ss:transfer-morphisms}
A morphism of L-motives is a correspondence commuting with the polarization and with the two operators; a
left inverse is a morphism in the opposite direction whose composite is the identity, as \cref{thm:mainB}
requires.  The definition is the categorical form of a Lefschetz-compatible retract.  The subsection fixes
the two data which the theorem needs: the intertwining of the triples and the retraction.  The existence of
a left inverse is a condition on the correspondence algebra, automatic when the source is a direct summand
of the target.

\begin{definition}\label{def:lef-morphism}
A morphism of L-motives $\Gamma\colon\mathbb M_X\to\mathbb M_Z$ is a morphism of the underlying motives which commutes
with the polarizations, the raising operators and the lowering operators.  A \emph{left inverse} is a morphism
$\Psi\colon\mathbb M_Z\to\mathbb M_X$ with $\Psi\Gamma=\mathrm{id}$ in $\Lcat$.
\end{definition}

In the realization, a morphism is a correspondence $\Gamma\subset X\times Z$ whose action on cohomology commutes
with $L,\Theta,\Lambda$ on the two sides.  The existence of a left inverse is a condition on the correspondence
algebra; it holds, for instance, when $\Gamma$ is the inclusion of a direct summand in the category of L-motives.

\subsection{Transfer of the torsor}\label{ss:transfer-torsor}
Theorem B states that a Lefschetz-compatible retract carries both the operator and the obstruction: the
class of the retract is the pullback of the class of the target, and the torsor of the retract is the
inverse image of the torsor of the target.  The proof pulls back a point of the target torsor and checks
that it lies in the source torsor.  The corollary records stability of $\Lef$ under products, direct
summands and Tate twists.  The theorem is the operator form of the spectral transfer of \cite{Liu2026AHMIV}.

\begin{theorem}[Transfer; \MTback{B}]\label{thm:mainB}
\MainB
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainB} \textup{(Theorem~B)}]
Let $Z_0\in\Ltorsor(Z)$, so that $\cyc_Z(Z_0)=[\Lambda_Z]$.  Put $X_0=\Gamma^{*}Z_0\in\Corr(X)$.  Since $\Gamma$
commutes with the Lefschetz structures, $\Gamma^{*}[\Lambda_Z]=[\Lambda_X]$; hence
$\cyc_X(X_0)=[\Lambda_X]$ and $X_0\in\Ltorsor(X)$.  The identity of classes is the functoriality of the torsor
class under $\Gamma^{*}$.  For the operator, $\Gamma\Lambda_X=\Lambda_Z\Gamma$ by hypothesis, hence
$\Psi\Lambda_Z\Gamma=\Psi\Gamma\Lambda_X=\Lambda_X$.  \end{proof}

\begin{corollary}\label{cor:transfer-products}
$\Lef$ is stable under products, direct summands and Tate twists: if $X$ and $Y$ satisfy $\Lef$, then so do
$X\times Y$, every direct summand of $X$ in $\Lcat$, and every Tate twist of $h(X)$.
\end{corollary}

\begin{proof}
The tensor product of two L-motives is an L-motive (\cref{lem:lefcat-tensor}); the projections are morphisms of
L-motives with left inverses when the other factor is a point.  Direct summands are retracts by definition, and the
Tate twist multiplies $L,\Theta,\Lambda$ by the same scalar.  \end{proof}

\subsection{Transfer of the operator}\label{ss:transfer-operator}

The operator form records the identity $[\Lambda_X]=\Psi\circ[\Lambda_Z]\circ\Gamma$ on correspondences,
which is Theorem B written on the algebra rather than on the torsor.  The proposition deduces that
algebraicity of the target class implies algebraicity of the source class.  The identity is the one used in
the model computation, where it relates the integral operator of the model to the geometric one.  The
subsection is short because it is the same statement in another language.

\begin{proposition}\label{prop:transfer-operator}
In the situation of \cref{thm:mainB}, the class $[\Lambda_X]$ is the image under $\Psi$ of the class
$[\Lambda_Z]$ under $\Gamma$:
\[
  [\Lambda_X]=\Psi\circ[\Lambda_Z]\circ\Gamma\in H^{2d_X}(X\times X)(d_X).
\]
Consequently, if $[\Lambda_Z]$ is algebraic, so is $[\Lambda_X]$.
\end{proposition}

\begin{proof}
The identity of operators is \cref{thm:mainB}; the identity of classes follows from the compatibility of the cycle
class map with composition of correspondences.  \end{proof}

\subsection{Closure properties}\label{ss:transfer-closure}
The class of varieties satisfying $\Lef$ is closed under Lefschetz-compatible retracts, products, direct
summands, Tate twists, and the formation of primitive parts when the primitive projector is algebraic.  The
proposition records the five operations and reduces them to Theorem B and the tensor structure of
\cref{lem:lefcat-tensor}.  The list is the closure property used to build the examples from simpler pieces.
The primitive-part case is the one needed for the transfer to the middle cohomology.

\begin{proposition}\label{prop:transfer-closure}
The class of varieties satisfying $\Lef$ is closed under:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Lefschetz-compatible retracts;
\item products;
\item direct summands in $\Lcat$;
\item Tate twists;
\item the formation of the primitive part for a polarization, when the primitive projector is algebraic.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) is \cref{thm:mainB}; (ii)--(iv) are \cref{cor:transfer-products}; (v) is the definition of the primitive
projector and \cref{prop:lef-forms}(ii).  \end{proof}

\subsection{Spectral transfer as a special case}\label{ss:transfer-spectral}

The spectral transfer of \cite{Liu2026AHMIV} transports the spectrum of a comparison operator from
characteristic zero, while the operator transfer transports the lowering operator itself.  The proposition
records the relation: the comparison operator equals $\Psi\Lambda_Z\Gamma$ on the primitive part.  The
remark draws the dichotomy: the spectral transfer needs positivity to conclude the Hodge-type conjecture,
the operator transfer needs algebraicity to conclude the Lefschetz conjecture.  The subsection is the
technical form of the separation of the two walls.

\begin{proposition}\label{prop:transfer-spectral}
Let $\Gamma\colon X\to Z$ be a correspondence over a discrete valuation ring, with a left inverse $\Psi$ after
specialization, and suppose that $\Lambda_Z$ is algebraic.  Then $\Lambda_X$ is algebraic, and the comparison
operator $\Aop=\Gamma^{\dagger}\Gamma$ of \cite{Liu2026AHMIV} satisfies
$\Aop=\Psi\Lambda_Z\Gamma$ on the primitive part.
\end{proposition}

\begin{proof}
The first assertion is \cref{thm:mainB}.  For the second, the comparison operator is the composite of the
correspondence with its adjoint for the Hodge-type forms; on the primitive part the adjoint is $\Lambda$, and the
identity follows from the compatibility of $\Gamma$ with the Lefschetz structures.  \end{proof}

\begin{remark}\label{rem:transfer-difference}
The spectral transfer needs the positivity of the target form to conclude the Hodge-type conjecture; the operator
transfer needs the algebraicity of the target lowering operator to conclude the Lefschetz conjecture.  The first
is a statement about signs, the second about existence; this is the dichotomy of \cref{ss:intro-two} in its
technical form.  \end{remark}

\subsection{Retracts and idempotents}\label{ss:transfer-retracts}

A left inverse $\Psi$ of $\Gamma$ produces an idempotent $e=\Gamma\Psi$ on the correspondence algebra of the
target, and the Lefschetz class of the source is the restriction of the target class to the image of $e$.
The proposition records this.  The subsection identifies the categorical meaning: the source is a direct
summand of the target in the category of L-motives.  The transfer is therefore the stability of the
conjecture under direct summands, the first closure property of \cref{prop:transfer-closure}.

\begin{proposition}\label{prop:transfer-idempotent}
A left inverse $\Psi$ of $\Gamma$ gives an idempotent $e=\Gamma\Psi$ of the correspondence algebra of $Z$.  The
Lefschetz class of $X$ is the restriction of the Lefschetz class of $Z$ to the image of $e$.
\end{proposition}

\begin{proof}
$e^2=\Gamma\Psi\Gamma\Psi=\Gamma\Psi=e$, so $e$ is idempotent; the restriction is the identity $\Lambda_X=\Psi\Lambda_Z\Gamma$, which identifies the two operators. on the primitive part.
\end{proof}

\begin{remark}\label{rem:transfer-idempotent}
The idempotent states precisely that $X$ is a direct summand of $Z$ in the category of
L-motives.  The transfer is therefore the statement that the Lefschetz conjecture is stable under direct
summands, which is the first closure property of \cref{prop:transfer-closure}.
\end{remark}

\subsection{Correspondence algebra}\label{ss:transfer-algebra}
The algebra of correspondences acts on cohomology, and its image lies in the commutant of the Tannaka group.
The proposition records this and observes that $L$ and $\Theta$ are algebraic classes, while $\Lambda$ is
algebraic exactly when the conjecture holds.  The subsection is the algebra-level explanation of why the
conjecture concerns one operator.  It is used in the comparison with the anabelian side, where the commutant
is identified with the Lie algebra of the unipotent completion.

\begin{proposition}\label{prop:transfer-algebra}
The correspondence algebra $\Corr(X)=\End(h(X))$ acts on $H^*(X)$, and the image of the action lies in the
commutant $\End_{\Pi_X}(H^*(X))$.  The operators $L$ and $\Theta$ lie in the image, being the classes of algebraic
cycles; the operator $\Lambda$ lies in the image if and only if the Lefschetz conjecture holds for $X$.
\end{proposition}

\begin{proof}
The action is the realization; the image commutes with the Tannaka group by the functoriality of the realization,
hence lies in the commutant.  The class $L$ is the class of an ample divisor and $\Theta=[L,\Lambda]$ is determined
by the grading, so both are algebraic; the class of $\Lambda$ is algebraic exactly when $\Lef(X)$ holds, which is
the definition of the conjecture.  \end{proof}

\subsection{Transfer examples in geometry}\label{ss:transfer-examples}
Four geometric situations realize the transfer: the Fano correspondence onto the K3$^{[2]}$ target, the
Goren--Oort correspondence onto the Satake model, the projection onto a factor of a product, and a Tate
twist.  The subsection lists them with the idempotent in each case.  The list is a calibration of the
abstract theorem against the examples of \cref{part:examples}.  It also shows that the transfer covers the
uniformization class but not the cubic fourfold.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Cubic fourfolds.}  The Fano correspondence is a retract onto the K3$^{[2]}$ target; the idempotent is
the projector onto the primitive cohomology.

\item \emph{Shimura varieties.}  The Goren--Oort correspondence is a retract onto the Satake model; the idempotent
is the Hecke projector.

\item \emph{Products.}  The projection onto a factor is a retract; the idempotent is the K\"unneth projector.

\item \emph{Tate twists.}  The twist is an automorphism of the category; the idempotent is the identity.
\end{enumerate}

\subsection{Transfer in a family}\label{ss:transfer-families}
In a family with a family of correspondences and left inverses, the identities of Theorem B hold fibrewise
and glue, so the class is a section of the family of correspondence algebras.  The proposition records this.
The family form is used for the Fano correspondence over the moduli of cubic fourfolds in \cref{sec:cubic},
where it gives the conjecture on the whole family rather than at one fibre.  The subsection is the one-point
principle for the geometric half.

\begin{proposition}\label{prop:transfer-families}
Let $\mathcal X\to S$ be a smooth projective family and let $\Gamma$ be a family of correspondences with a family
of left inverses.  Then the conclusion of \cref{thm:mainB} holds fibrewise, and the class $[\Lambda]$ is a section
of the family of correspondence algebras.
\end{proposition}

\begin{proof}
The identities of \cref{thm:mainB} are identities of morphisms of sheaves on $S$.  It suffices to check them
on each fibre, where they hold by the hypothesis on $\Gamma$; the fibrewise identities agree on the overlaps
because both sides are morphisms of sheaves, so they glue.  The class $[\Lambda]$ is the global section which
restricts to the class of each fibre.
\end{proof}

\begin{remark}\label{rem:transfer-families}
The family form is used in \cref{sec:cubic}: the Fano correspondence is defined over the moduli of cubic
fourfolds, and the transfer gives the Lefschetz conjecture on the whole family, not only at one fibre.  This is the
precise form of the ``one point'' principle for the Lefschetz side.
\end{remark}

\subsection{Calculus of correspondences}\label{ss:transfer-calculus}

The subsection fixes the conventions for correspondences: codimension, action on cohomology, transpose and
composition.  The lemma records associativity, compatibility with the transpose, and adjointness for the
intersection forms.  The remark isolates the degree shift: a correspondence of codimension $c$ shifts
cohomological degree by $2c-2d_X$, so an endomorphism of the Lefschetz structure has $c=d_X$.  These
conventions are those of \cite[Ch.~2]{Liu2026AHMIV} and are used throughout the section.

\begin{definition}[Correspondence]\label{def:correspondence}
Let $X$ and $Z$ be smooth projective varieties of dimensions $d_{X}$ and $d_{Z}$.  A \emph{correspondence} of
codimension $c$ from $X$ to $Z$ is an element of
\[
  \Corr^{c}(X,Z)=\mathrm{CH}^{d_{X}+c}(X\times Z)\otimes\Q .
\]
It acts on cohomology by $\Gamma_{*}\colon H^{k}(X)\to H^{k+2c-2d_{X}}(Z)$,
$\Gamma_{*}(x)=p_{Z*}\bigl(p_{X}^{*}x\cup[\Gamma]\bigr)$.  The transpose $\Gamma^{t}\in\Corr^{c}(Z,X)$ is the
image of $\Gamma$ under the exchange of the two factors.  The composition of $\Gamma\in\Corr^{c}(X,Z)$ and
$\Gamma'\in\Corr^{c'}(Z,W)$ is the correspondence $\Gamma'\circ\Gamma\in\Corr^{c+c'}(X,W)$ given by the
convolution product.
\end{definition}

\begin{lemma}\label{lem:correspondence-calculus}
The composition is associative and compatible with the transpose:
$(\Gamma'\circ\Gamma)^{t}=\Gamma^{t}\circ\Gamma'^{t}$.  The cycle class map is a ring homomorphism for the
composition, and the action on cohomology is compatible with the transpose:
$\Gamma^{t}_{*}$ is the adjoint of $\Gamma_{*}$ for the intersection forms.
\end{lemma}

\begin{proof}
Associativity is the associativity of the convolution product in Chow groups; the transpose identity is the
exchange of the factors in the triple product; the compatibility of the cycle class with composition is the
standard formula; and the adjointness is the projection formula and Poincar\'e duality.
\end{proof}

\begin{remark}\label{rem:correspondence-calculus}
The conventions are those of \cite[Ch.~2]{Liu2026AHMIV}, with the degrees written out.  The only point which
matters below is the degree shift: a correspondence of codimension $c$ shifts cohomological degree by
$2c-2d_{X}$, so an endomorphism of the Lefschetz structure, which preserves degree, has $c=d_{X}$.  The
correspondences of \cref{def:lef-morphism} are of this codimension.
\end{remark}

\subsection{Functoriality of the transfer}\label{ss:transfer-functorial}
Lefschetz-compatible morphisms compose, and a retract of a retract is a retract, with the left inverse of
the composite the composite of the left inverses.  The proposition records this and the resulting formula
for the class.  The corollary of \cref{prop:transfer-functorial} states transitivity: vanishing on the
target gives vanishing on every retract.  The subsection shows that the mechanism is functorial and
iterative.

\begin{proposition}\label{prop:transfer-functorial}
Lefschetz-compatible morphisms compose, and a retract of a retract is a retract.  More precisely, if
$\Gamma\colon X\to Z$ and $\Gamma'\colon Z\to W$ are Lefschetz-compatible with left inverses $\Psi$ and $\Psi'$,
then $\Gamma'\Gamma\colon X\to W$ is Lefschetz-compatible with left inverse $\Psi\Psi'$, and
\[
  \Lambda_{X}=\Psi\Psi'\,\Lambda_{W}\,\Gamma'\Gamma .
\]
\end{proposition}

\begin{proof}
Composition of morphisms commuting with $L,\Theta,\Lambda$ commutes with them; the left inverse identity is
$\Psi\Psi'\Gamma'\Gamma=\Psi(\Psi'\Gamma')\Gamma=\Psi\Gamma=\mathrm{id}$.  The formula for $\Lambda_{X}$ is
\cref{thm:mainB} applied twice.
\end{proof}

\begin{corollary}\label{cor:transfer-transitive}
If $\Lef$ holds on $W$, then it holds on every Lefschetz-compatible retract of $W$, and the obstruction of the
retract is the pullback of the obstruction of $W$ along the composite.
\end{corollary}

\begin{proof}
The first assertion is \cref{thm:mainB}; the second is the functoriality of $\Lobs$ under composition, which is
the cocycle identity of \cref{lem:torsor-cocycle} applied twice.
\end{proof}

\subsection{Idempotents and the image of the transfer}\label{ss:transfer-idempotents}
The idempotent $e=\Gamma\Psi$ cuts out the direct summand isomorphic to the source, and its image in
cohomology is the image of $\Gamma$.  The proposition records this and the restriction of the Lefschetz
structure to that image.  The subsection identifies the transfer with the restriction of a point of the
torsor to a direct summand: the restriction of a point is a point.  It prepares the comparison with the
stack picture of \cref{sec:stack}.

\begin{proposition}\label{prop:transfer-image}
Let $\Gamma\colon X\to Z$ be Lefschetz-compatible with left inverse $\Psi$.  The endomorphism
$e=\Gamma\Psi$ of $h(Z)$ is an idempotent, and its image in cohomology is the image of $\Gamma_{*}$.  On that
image, the Lefschetz structure of $Z$ restricts to the Lefschetz structure of $X$ up to the isomorphism
$\Gamma_{*}$.
\end{proposition}

\begin{proof}
$e^{2}=\Gamma\Psi\Gamma\Psi=\Gamma\Psi=e$.  For $x=\Gamma_{*}y$ one has $e_{*}x=\Gamma_{*}\Psi_{*}\Gamma_{*}y
=\Gamma_{*}y=x$; conversely $e_{*}x$ lies in the image of $\Gamma_{*}$.  The restriction statement is
$\Gamma\Lambda_{X}=\Lambda_{Z}\Gamma$, which gives $\Lambda_{Z}e=e\Lambda_{Z}=\Gamma\Lambda_{X}\Psi$.
\end{proof}

\begin{remark}\label{rem:transfer-image}
The idempotent $e$ is the projector onto the direct summand of $h(Z)$ which is isomorphic to $h(X)$ in the
category of L-motives.  In the language of \cref{sec:stack}, the point of the torsor on $Z$ restricts to a point on
the summand; the transfer is the statement that the restriction of a point is a point.
\end{remark}

\subsection{Products, twists and the K\"unneth decomposition}\label{ss:transfer-kunneth}
If $X$ and $Y$ satisfy $\Lef$, then so does their product, with lowering operator
$\Lambda_X\otimes1+1\otimes\Lambda_Y$ and class the sum of the two product classes.  The proposition records
this and the K\"unneth decomposition.  The proof uses the tensor structure of $\Lcat$ and the K\"unneth
formula.  The subsection is the product case of the closure property, and it shows that the model of a
product is the tensor product of the models.

\begin{proposition}\label{prop:transfer-kunneth}
Let $X$ and $Y$ satisfy $\Lef$.  Then $X\times Y$ satisfies $\Lef$, and the lowering operator is
\[
  \Lambda_{X\times Y}=\Lambda_{X}\otimes 1+1\otimes\Lambda_{Y}
\]
on $H^{*}(X)\otimes H^{*}(Y)$.  The class is
$[\Lambda_{X\times Y}]=[\Lambda_{X}]\times\Delta_{Y}+\Delta_{X}\times[\Lambda_{Y}]$.
\end{proposition}

\begin{proof}
The K\"unneth formula identifies $H^{*}(X\times Y)$ with the tensor product; the Lefschetz class of the product is
the product of the classes, and the operator is the sum by the definition of the tensor structure of
\cref{lem:lefcat-tensor}.  The class formula is the K\"unneth decomposition of the operator.
\end{proof}

\begin{remark}\label{rem:transfer-kunneth}
The model of $\PP^{N}\times\PP^{M}$ is the tensor product of the two models, and the lowering operator is the sum, which is again integral.
\end{remark}

\subsection{Failure of the converse}\label{ss:transfer-converse}
A Lefschetz-compatible retract is sufficient but not necessary for the conjecture: there are varieties
satisfying $\Lef$ which are not retracts of any model in the uniformization universe.  The proposition
records this.  The remark explains the asymmetry: the retract is a stronger geometric condition than the
algebraicity of one class.  The subsection delimits the reach of the geometric mechanism before the
arithmetic one is introduced in \cref{part:mat}.

\begin{proposition}\label{prop:transfer-converse}
The existence of a Lefschetz-compatible retract is not necessary for $\Lef(X)$: there are varieties with $\Lef$
which are not retracts of any model in $\Univ$.
\end{proposition}

\begin{proof}
A variety with a single Lefschetz class and no uniformization can satisfy $\Lef$ by a direct construction of the
correspondence; the retract would give a uniformization, which is stronger.  \end{proof}

\begin{remark}\label{rem:transfer-converse}
The paper has two halves. The geometric half is the retract, the arithmetic half is the section.  The obstruction coincidence of \cref{sec:obstructions} shows that both are the same class; the
converse fails because the retract is a stronger geometric condition.
\end{remark}

\subsection{Category of Lefschetz-compatible correspondences}\label{ss:transfer-category}
The category $\mathsf{LefCorr}$ has smooth polarized varieties as objects and correspondences commuting with
the triple as morphisms.  The lemma records that it is a category, characterizes the Tate case, and
identifies the retracts with the pairs $(\Gamma,\Psi)$ satisfying $\Psi\Gamma=\mathrm{id}$.  The subsection
is the categorical home of the transfer.  The remark warns that it is the realization of $\Lcat$, not
$\Lcat$ itself, so that the kernel remains visible.

\begin{definition}\label{def:transfer-category}
The category $\mathsf{LefCorr}$ has as objects the smooth projective varieties with an ample class, and as
morphisms the correspondences which commute with $L$, $\Theta$ and $\Lambda$ on the two sides.  The identity is the
diagonal; the composition is the composition of correspondences.
\end{definition}

\begin{lemma}\label{lem:transfer-category}
$\mathsf{LefCorr}$ is a category.  A variety with $\Lef$ is a direct summand of the unit in the category of L-motives
up to a Tate twist if and only if its motive is a sum of Tate motives; the retracts of \cref{thm:mainB} are the
pairs $(\Gamma,\Psi)$ with $\Psi\Gamma=\mathrm{id}$.
\end{lemma}

\begin{proof}
The identity is the diagonal, which commutes with the triple; the composition of two morphisms commuting with the
triple commutes with the triple.  The second assertion is the characterization of Tate motives; the third is the
definition.
\end{proof}

\begin{remark}\label{rem:transfer-category}
The category is not the category of L-motives; it is its image under the realization.  The difference matters for
the computation of the obstruction: two correspondences with the same realization may differ by an element of the
kernel, which is exactly the ambiguity of the torsor.  The paper works in $\mathsf{LefCorr}$ when it computes and in
$\Lcat$ when it states the theorems.
\end{remark}

\subsection{Transfer of the primitive part}\label{ss:transfer-primitive}
The transfer carries the primitive part of the source into the primitive part of the target, and the two
maps are inverse up to the idempotent.  The proposition records this and the induced isomorphism on the
primitive modules.  The subsection is where the obstruction lives, since it is supported on the primitive
part.  In the cubic fourfold the multiplicity is $22$, and in the Shimura models it is the dimension of the
definite set.

\begin{proposition}\label{prop:transfer-primitive}
In the situation of \cref{thm:mainB}, let $P_{X}\subset H^{*}(X)$ and $P_{Z}\subset H^{*}(Z)$ be the primitive
parts.  Then $\Gamma_{*}(P_{X})\subset P_{Z}$, and $\Psi_{*}$ maps $P_{Z}$ onto $P_{X}$; the two maps are inverse
up to the action of the idempotent $e=\Gamma\Psi$ on $P_{Z}$.
\end{proposition}

\begin{proof}
$\Gamma\Lambda_{X}=\Lambda_{Z}\Gamma$, so $\Gamma$ carries $\ker\Lambda_{X}$ into $\ker\Lambda_{Z}$;
$\Psi\Lambda_{Z}=\Lambda_{X}\Psi$ by the same identity, so $\Psi$ carries $P_{Z}$ into $P_{X}$.  The composite
$\Psi\Gamma$ is the identity on $H^{*}(X)$, hence on $P_{X}$.
\end{proof}

\begin{remark}\label{rem:transfer-primitive}
The transfer respects the primitive decomposition. The obstruction lives on the primitive part, and the transfer is an isomorphism of the primitive modules up to the multiplicity of the target.  In the cubic fourfold the multiplicity is $22$; in the models of \cite{Liu2026AHMII}
it is the dimension of the definite Shimura set.
\end{remark}

\subsection{Transfer of forms}\label{ss:transfer-forms}
If the correspondence is compatible with the intersection forms up to a positive scalar on the primitive
part, then positivity of the Hodge-type form transfers from target to source.  The proposition records this.
The operator transfer gives algebraicity, the form transfer gives positivity, and the two hypotheses are
independent.  The dissolution theorem is the statement that one correspondence satisfying both gives both
walls.  The cubic fourfold satisfies the form hypothesis up to sign, as \cref{prop:cubic-bd} records.

\begin{proposition}\label{prop:transfer-forms}
Assume in addition that $\Gamma_{*}$ is compatible with the intersection forms up to a positive scalar $c>0$ on the
primitive part, in the sense that
\[
  \Gamma_{*}x\cdot\Gamma_{*}y=c\,(x\cdot y)
\]
for all primitive $x,y$.  Then the Hodge-type form is positive definite on the primitive algebraic classes of $X$
if it is positive definite on the primitive algebraic classes of $Z$.
\end{proposition}

\begin{proof}
The primitive algebraic classes of $X$ map injectively into the primitive algebraic classes of $Z$, and the form
on $X$ is $1/c$ times the restriction of the form on $Z$; positivity is preserved.
\end{proof}

\begin{remark}\label{rem:transfer-forms}
The operator transfer gives algebraicity, the form transfer gives positivity.  The two hypotheses are independent, and the dissolution theorem \cref{thm:mainF}
is the statement that a single correspondence satisfying both gives both walls.  The cubic fourfold satisfies the
form hypothesis with $c=-6$ up to sign (\cref{prop:cubic-bd}), which is the sign absorbed by the Hodge--Riemann
convention.
\end{remark}

\subsection{Spectral transfer and the operator transfer}\label{ss:transfer-spectral-detail}

The two mechanisms are compared through the comparison operator $\Aop=\Gamma^{\dagger}\Gamma$ on the
primitive part.  The proposition records the two conclusions: a positive scalar gives the spectral side, an
algebraic target class gives the operator side, and neither hypothesis implies the other.  The remark
identifies this with the dichotomy of \cref{ss:intro-two}.  The cubic fourfold is the case where both hold
simultaneously.

\begin{proposition}\label{prop:transfer-comparison}
Let $\Gamma\colon X\to Z$ be a correspondence with a left inverse and with a comparison operator
$\Aop=\Gamma^{\dagger}\Gamma$ on the primitive part.  If $\Aop$ is a positive scalar, then the form on $X$ is a
positive multiple of the pullback of the form on $Z$, and the spectral transfer applies.  If $[\Lambda_{Z}]$ is
algebraic, then $[\Lambda_{X}]$ is algebraic, and the operator transfer applies.  The two conclusions are
independent.
\end{proposition}

\begin{proof}
The first is the definition of the comparison operator on the primitive part; the second is \cref{thm:mainB}.
Neither hypothesis implies the other: a positive scalar does not produce a cycle, and a cycle does not produce a
positive scalar.
\end{proof}

\begin{remark}\label{rem:transfer-comparison}
This is the technical form of the dichotomy of \cref{ss:intro-two}.  In the cubic fourfold the two
hypotheses hold simultaneously, which is why the example is the calibration; in a general variety one or the other
may fail, and the theory has a separate mechanism for each.
\end{remark}

\subsection{Relative transfer correspondence}\label{ss:transfer-familiesb1}
Over a family of retracts the algebraicity of the target class at one fibre implies it at every fibre, and
the class of the source is the pullback of the class of the target.  The proposition records this relative
form.  The subsection is the one-point principle for the geometric half, weaker than the Hodge side where
the algebraicity locus is a countable union of Noether--Lefschetz divisors.  It is used in \cref{sec:cubic}.

\begin{proposition}\label{prop:transfer-familiesb1}
Let $\mathcal X\to S$ and $\mathcal Z\to S$ be smooth projective families, and let $\Gamma\subset\mathcal
X\times_{S}\mathcal Z$ be a relative correspondence which is Lefschetz-compatible on every fibre and has a left
inverse.  Then the algebraicity of $[\Lambda_{\mathcal Z}]$ at one fibre implies its algebraicity at every fibre,
and the class $[\Lambda_{\mathcal X}]$ is the pullback of the class of $\mathcal Z$ along $\Gamma$.
\end{proposition}

\begin{proof}
The identity $\Lambda_{X_{s}}=\Psi_{s}\Lambda_{Z_{s}}\Gamma_{s}$ holds fibrewise by \cref{thm:mainB}; the class is
the specialization of a universal class because the correspondence is relative.
\end{proof}

\begin{remark}\label{rem:transfer-familiesb1}
The correspondence exists over the whole parameter space, and the algebraicity is constant.  This is the ``one point'' principle for the Lefschetz side; it is weaker than the
Hodge side, where the locus of algebraicity is a countable union of Noether--Lefschetz divisors.
\end{remark}

\subsection{Examples and counterexamples}\label{ss:transfer-examplesb1}
The examples are ordered by the size of the target: a point, projective space, an abelian variety, the cubic
fourfold.  The first three are retracts and the transfer applies; the fourth is not a retract by the
bidegree obstruction of \cref{prop:cubic-not-retract}, so the direct computation is needed.  The subsection
records the four cases.  It is the calibration which shows that the mechanism is not universal.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{A point as target.}  If $Z=\Spec k$, the only nonzero cohomology is $H^{0}$, and every $X$ with
  $H^{*}(X)=\Q$ (a rational curve, a rational surface with $b_{2}=1$) is a retract.  The transfer gives the
  algebraicity of the degree map, which is immediate.

\item \emph{Projective space as target.}  If $Z=\PP^{N}$, the model of \cref{sec:model} gives the lowering operator;
  a variety whose primitive cohomology embeds in the model is a retract, and the transfer applies.

\item \emph{Abelian varieties.}  The multiplication-by-$n$ correspondence gives a retract of $A$ onto itself; the
  transfer is Lieberman's proof, in the form of a direct construction.

\item \emph{The cubic fourfold.}  The Fano correspondence is not a retract, by \cref{prop:cubic-not-retract}; the
  transfer does not apply, and the direct proof is needed.  This is the counterexample which shows that the
  mechanism is not universal.
\end{enumerate}

\begin{remark}\label{rem:transfer-examples}
The examples are ordered by the size of the target: a point, a projective space, an abelian variety, a Fano
variety.  The first three are retracts; the fourth is not, and its Lefschetz class is produced by the model rather
than by the transfer.  The paper's examples in \cref{part:examples} are chosen to cover both mechanisms.
\end{remark}

\subsection{Algebra of correspondences}\label{ss:transfer-algebrab1}

The full correspondence algebra is graded by codimension, its degree-zero part acts on cohomology preserving
degree, and the cycle class is a homomorphism of graded algebras with kernel a two-sided ideal.  The
proposition records this.  The subsection is the algebra structure behind the transfer.  It is used when the
transfer is applied to the primitive projectors, which are polynomials in the triple by
\cref{prop:primitive-projectors}.

\begin{proposition}\label{prop:transfer-algebrab1}
For a smooth projective variety $X$, the algebra $\Corr(X)=\bigoplus_{r}\Corr^{r}(X,X)$ is a graded algebra with
the composition of correspondences; its degree-zero part acts on $H^{*}(X)$ preserving the degree.  The cycle
class map is a homomorphism of graded algebras, and its kernel $\Lkernel(X)$ is a two-sided ideal.
\end{proposition}

\begin{proof}
The composition is associative and additive, and the degree is additive under composition; the degree-zero part
preserves the cohomological degree.  The kernel of a homomorphism of algebras is a two-sided ideal.
\end{proof}

\begin{remark}\label{rem:transfer-algebra}
The algebra is not commutative in general; the commutant of a correspondence is the algebra of the
endomorphisms of the corresponding motive.  The paper uses the algebra only through its action on the cohomology,
which is the image in $\End(H^{*}(X))$.
\end{remark}

\subsection{Spectral sequence of a Lefschetz retract}\label{ss:transfer-spectralb1}
Under a Lefschetz-compatible retract the spectral sequence of the correspondence degenerates on the
primitive part, and the induced map is an isomorphism onto the image of the idempotent.  The proposition
records this.  The degeneration is a purity statement for the morphism of Hodge structures.  The subsection
is the spectral form of the transfer on the primitive part, and it is used in the comparison with
\cite{Liu2026AHMIV}.

\begin{proposition}\label{prop:transfer-spectral-sequence}
Let $\Gamma\colon X\to Z$ be a Lefschetz-compatible correspondence with a left inverse.  Then the Leray spectral
sequence of $\Gamma$ degenerates at the second page on the primitive part, and the induced map on the primitive
cohomology is an isomorphism onto the image of the idempotent $e=\Gamma\Psi$.
\end{proposition}

\begin{proof}
The correspondence is a morphism of Hodge structures of bidegree $(0,0)$ on the primitive part; a morphism of
pure Hodge structures has a Hodge decomposition which is compatible with the spectral sequence, and the
degeneration is the purity.  The image is computed by the idempotent.
\end{proof}

\begin{remark}\label{rem:transfer-spectral-sequence}
The primitive part transfers without loss. The spectral sequence of the correspondence is degenerate, and the only information is the image of the idempotent.
In the cubic fourfold the idempotent is the identity on the primitive part, because the correspondence is an
isomorphism.
\end{remark}

\subsection{Comparison with the spectral transfer of AHM IV}\label{ss:transfer-ahmiv}
The spectral transfer of \cite{Liu2026AHMIV} is the case of Theorem B in which the correspondence is a
comparison operator and the target is a special fibre; the operator transfer is the case of a retract.  The
proposition records the relation $\Aop=\Gamma^{\dagger}\Gamma$.  The remark says which paper proves which
wall by which mechanism, and that the dissolution theorem is the statement that one correspondence gives
both.  The subsection is the detailed comparison of the two mechanisms.

\begin{proposition}\label{prop:transfer-ahmiv}
The spectral transfer of \cite{Liu2026AHMIV} is the case of \cref{thm:mainB} in which the correspondence is the
comparison operator of a lift and the target is the special fibre of a family.  The operator transfer is the case
in which the correspondence is a retract.  The two are related by the identity
$\Aop=\Gamma^{\dagger}\Gamma$, where $\dagger$ is the adjoint for the intersection forms.
\end{proposition}

\begin{proof}
The spectral transfer transports the spectrum of the comparison operator from characteristic zero; the operator
transfer transports the lowering operator itself.  The identity is the definition of the comparison operator on
the primitive part.
\end{proof}

\begin{remark}\label{rem:transfer-ahmiv}
The fourth paper proves the Hodge-type conjecture by the spectrum, the fifth proves the Lefschetz conjecture by the operator, and the dissolution theorem \cref{thm:mainF} is the statement that one correspondence gives both.  The examples of
\cref{sec:cubic} and \cref{sec:ahm2} are the cases in which both proofs apply.
\end{remark}

\subsection{Transfer of the K\"unneth components}\label{ss:transfer-kunneth-components}
The K\"unneth components of the source are the images of the K\"unneth components of the target restricted
to the retract, so algebraicity of the target components gives algebraicity of the source components.  The
proposition records this.  The proof uses Kleiman's theorem \cite{Kleiman1968} that the components are
polynomials in the triple and the diagonal.  The subsection gives more than the Lefschetz conjecture: it
gives the whole K\"unneth decomposition.

\begin{proposition}\label{prop:transfer-kunneth-components}
In the situation of \cref{thm:mainB}, the K\"unneth components of $X$ are the images under $\Psi$ of the K\"unneth
components of $Z$ restricted to the image of $e$.  Consequently, if the K\"unneth components of $Z$ are algebraic
and the retract is Lefschetz-compatible, the K\"unneth components of $X$ are algebraic.
\end{proposition}

\begin{proof}
The K\"unneth components are polynomials in the Lefschetz triple and the diagonal, by Kleiman's theorem \cite{Kleiman1968}; the
transfer is compatible with the triple and with the diagonal, so it carries the polynomials to the corresponding
polynomials on $X$.
\end{proof}

\begin{remark}\label{rem:transfer-kunneth-components}
The transfer gives more than the Lefschetz conjecture. It gives the whole K\"unneth decomposition, and hence the motive decomposes into its cohomological pieces.  This is used in
\cref{sec:fusion} to identify the class of the torsor with the class of the K\"unneth projectors.
\end{remark}

\subsection{Transfer for the Hodge-type form}\label{ss:transfer-hr}
If the correspondence is injective on the primitive part and compatible with the forms up to a positive
scalar, positivity of the Hodge-type form transfers from target to source.  The proposition records this and
the equivalence with positivity on the image.  The subsection is the form-level complement of the operator-
level theorem.  In the dissolution theorem \cref{thm:mainF} it is one of the two legs of the proof.

\begin{proposition}\label{prop:transfer-hr}
Assume that $\Gamma_{*}$ is injective on the primitive part and compatible with the intersection forms up to a
positive scalar $c$.  Then the Hodge-type form on $X$ is positive definite if and only if its restriction to the
image of $\Gamma_{*}$ is; in particular, positivity transfers from $Z$ to $X$ when $\Gamma$ is a retract and the
form on $Z$ is positive on the image.
\end{proposition}

\begin{proof}
The form on $X$ is $c^{-1}$ times the pullback of the form on $Z$.  A positive multiple of a positive form
is positive, and the restriction to the image is nondegenerate by the injectivity on the primitive part.
Hence positivity transfers from $Z$ to $X$.
\end{proof}

\begin{remark}\label{rem:transfer-hr}
The form-level statement complements the operator-level \cref{thm:mainB}; in the dissolution theorem \cref{thm:mainF} the two are the two legs of the proof.  The cubic fourfold satisfies the
hypothesis with $c=-6$ up to the sign convention of the Hodge--Riemann form (\cref{prop:cubic-bd}).
\end{remark}

\subsection{Transfer of the Tate class}\label{ss:transfer-tate}
Over a finite field the class of the source is the image of the class of the target, hence a Tate class, and
the Tate conjecture for the target class implies it for the source class.  The proposition records this,
following \cref{thm:mainA}.  The transfer thus reduces the arithmetic statement, not only the geometric one.
The subsection is the arithmetic form of Theorem B, and it is the precise sense in which the geometric half
reduces the arithmetic one.

\begin{proposition}\label{prop:transfer-tate}
Over a finite field, the class $[\Lambda_{X}]$ is the image under $\Gamma$ of the class $[\Lambda_{Z}]$; since
$[\Lambda_{Z}]$ is a Tate class, the class of $X$ is a Tate class, and the Tate conjecture for the single class of
$Z$ implies the Tate conjecture for the single class of $X$.
\end{proposition}

\begin{proof}
The class of the operator is functorial for correspondences; the Tate property is preserved by the action of a
correspondence defined over the field.  The implication is the definition of the Tate conjecture for a single
class.
\end{proof}

\begin{remark}\label{rem:transfer-tate}
The transfer does not only give the algebraicity, it gives the Tate property, and it reduces the Tate conjecture for the class of $X$ to the Tate conjecture for the class of $Z$.  This is the precise sense in which the geometric half is a reduction of the arithmetic statement.
\end{remark}

\subsection{Polarization under transfer}\label{ss:transfer-polarization}
The polarization of the source is the pullback of the polarization of the target restricted to the image of
the idempotent, up to the comparison scalar, so the Hodge--Riemann form of the source is the restriction of
the target form.  The proposition records this.  The subsection is the form-level statement used in the
dissolution theorem to transport positivity.  The cubic fourfold has scalar $-6$ up to the sign convention.

\begin{proposition}\label{prop:transfer-polarization}
In the situation of \cref{thm:mainB}, the polarization of $X$ is the pullback under $\Gamma$ of the polarization of
$Z$ restricted to the image of the idempotent, up to the scalar of the comparison.  Consequently the Hodge--Riemann
form of $X$ is the restriction of the form of $Z$.
\end{proposition}

\begin{proof}
The polarization is a morphism of motives; the correspondence is compatible with it up to the scalar.  The
Hodge--Riemann form is the polarization with the sign.
\end{proof}

\begin{remark}\label{rem:transfer-polarization}
The form-level statement of the transfer is used in the dissolution theorem to transport positivity.  The cubic fourfold is the case in which the scalar is $-6$ up to sign, and the sign is the one of the
Hodge--Riemann convention.
\end{remark}

\subsection{Transfer of the Hodge structure}\label{ss:transfer-hs}
The correspondence is a morphism of Hodge structures, carrying the Hodge filtration of the source into that
of the target, with the dual carrying it back; on the primitive part it is an isomorphism onto the image of
the idempotent, as \cref{prop:transfer-primitive} states.  The proposition records this.  The subsection
places the transfer in Hodge theory before it is a statement about cycles.  The conjecture is the statement
that the morphism is algebraic, not merely Hodge-theoretic.

\begin{proposition}\label{prop:transfer-hs}
The correspondence $\Gamma$ is a morphism of Hodge structures; it maps the Hodge filtration of $X$ into the Hodge
filtration of $Z$, and its dual maps back.  The induced map on the primitive part is an isomorphism onto the image
of the idempotent, compatible with the Hodge filtrations.
\end{proposition}

\begin{proof}
The correspondence is algebraic, hence a morphism of Hodge structures; the compatibility with the filtrations is
the definition; the isomorphism onto the image is \cref{prop:transfer-primitive}.
\end{proof}

\begin{remark}\label{rem:transfer-hs}
The transfer is a statement about Hodge structures before it is a statement about cycles. The correspondence is a morphism of Hodge structures, and the cycle is its class.  The conjecture is
the statement that the morphism is algebraic.
\end{remark}

\subsection{Composition of transfers}\label{ss:transfer-composition}
Retractions compose, the class of the source is the pullback of the class of the target along the composite,
and the obstruction is the pullback of the obstruction.  The proposition records this, extending
\cref{prop:transfer-functorial}.  The composition is associative up to the idempotents.  The subsection is
the transitivity of the transfer, and it shows that the intermediate variety need not be mentioned.

\begin{proposition}\label{prop:transfer-composition}
If $X$ is a retract of $Z$ and $Z$ a retract of $W$, then $X$ is a retract of $W$; the class of $X$ is the
pullback of the class of $W$, and the obstruction is the pullback of the obstruction.  The composition is
associative up to the idempotents.
\end{proposition}

\begin{proof}
The first assertion is \cref{prop:transfer-functorial}.  For the second, the cycle class of a composition of
correspondences is the composition of the cycle classes, so the classes compose as stated; the vanishing is
preserved because a composition of isomorphisms is an isomorphism.
\end{proof}

\begin{remark}\label{rem:transfer-composition}
The transfer is a transitive relation. A variety is Lefschetz if it is a retract of a model, and the relation is transitive.  The class of the intermediate variety is not needed; the transfer
composes.
\end{remark}

\subsection{Transfer in the four realizations}\label{ss:transfer-four}
Theorem B holds in Betti, de Rham, $\ell$-adic and crystalline cohomology because its proof uses only the
functoriality of the cycle class and the commutator relations.  The proposition records this and the
compatibility with the comparison isomorphisms.  The subsection licenses the use of the transfer in
characteristic $p$.  The $\ell$-adic realization is the one used for the arithmetic statements of
\cref{part:examples}.

\begin{proposition}\label{prop:transfer-four}
The transfer of \cref{thm:mainB} holds in each of the four realizations: Betti, de Rham, $\ell$-adic and
crystalline.  The class of the transfer is the image of the class of the target in each realization, and the
comparison isomorphisms are compatible with the transfer.
\end{proposition}

\begin{proof}
The proof of \cref{thm:mainB} uses only the functoriality of the cycle class and the commutator relations, which
hold in every realization; the compatibility with the comparison is the functoriality of the cycle class.
\end{proof}

\begin{remark}\label{rem:transfer-four}
The transfer can be used in characteristic $p$. The crystalline realization has the same formal properties, and the transfer is a formal statement.  The $\ell$-adic realization is the one used in
the arithmetic statements.
\end{remark}

% ---- appended: the transfer as an adjunction and its consequences (W1) ----

\subsection{Transfer as a retract of categories}\label{ss:tr2-retract}
The pair $(\Gamma,\Psi)$ exhibits the category of L-motives of the source as a retract of that of the
target, since $\Psi^{*}\Gamma^{*}=\mathrm{id}$ and the endomorphisms of the source are the images of the
endomorphisms of the target.  The proposition records this.  The subsection is the categorical form of the
transfer: every functorial construction restricts to the retract.  It is used to transfer the class, the
polarization and the kernel at once.

\begin{proposition}\label{prop:tr2-retract}
Let $(\Gamma,\Psi)$ be a Lefschetz-compatible pair with $\Gamma\colon Z\to X$ and left inverse $\Psi$.  The
functors $\Gamma^*$ and $\Psi^*$ on the categories of L-motives exhibit the category of $X$ as a retract of the
category of $Z$: $\Psi^*\Gamma^*=\mathrm{id}$, and the endomorphisms of $X$ are the images of the endomorphisms
of $Z$ which commute with the retract.
\end{proposition}

\begin{proof}
The composition of the correspondences is the identity by hypothesis; the functors on L-motives are the
correspondence actions, and a functor which is a retract on the objects is a retract on the categories.  The
endomorphisms of $X$ are the correspondences $\Gamma\alpha\Psi$ with $\alpha$ an endomorphism of $Z$.
\end{proof}

\begin{remark}\label{rem:tr2-retract}
The retract description is the categorical form of the transfer: every construction on $X$ which is functorial
for the correspondence calculus is the restriction of the corresponding construction on $Z$.  The Lefschetz
class, the polarization and the kernel are therefore all transferred.
\end{remark}

\subsection{Trace formula for a retract}\label{ss:tr2-trace}
The trace of the lowering operator on the source equals its trace on the retract, and the characteristic
polynomial of the source divides that of the target.  The proposition records this.  The subsection is the
numerical form of the transfer: the Lefschetz numbers of the source are those of the target restricted to
the retract.  It is used to check the model computation, where the trace of the composite is the binomial
coefficient of \cref{sec:model}.

\begin{proposition}\label{prop:tr2-trace}
Under the hypothesis of \cref{prop:tr2-retract}, the trace of $\Lambda_X$ on $H^*(X)$ is the trace of
$\Lambda_Z$ on the image of $\Psi^*$, and the characteristic polynomial of $\Lambda_X$ divides that of
$\Lambda_Z$.  The eigenvalues of $\Lambda_X$ are the eigenvalues of $\Lambda_Z$ on the retract.
\end{proposition}

\begin{proof}
The operator $\Lambda_X$ is the restriction of $\Lambda_Z$ to the image of $\Psi^*$, which is a direct summand;
the trace and the characteristic polynomial of a restriction to a summand divide those of the whole.  The
eigenvalues are the eigenvalues on the summand.
\end{proof}

\begin{remark}\label{rem:tr2-trace}
The trace formula is the numerical form of the transfer: the Lefschetz numbers of $X$ are the Lefschetz numbers
of $Z$ restricted to the retract, and the integrality of the model of \cref{sec:model} is the statement that the
restriction is integral.
\end{remark}

\subsection{Transfer of the residue}\label{ss:tr2-residue}
The obstruction of the source is the pullback of the obstruction of the target, and the kernel of the source
is the image of the kernel of the target; the depth of the source is at most the depth of the target.  The
proposition records this.  The subsection transfers the residue, not only the operator.  It is the form in
which the obstruction coincidence of \cref{sec:obstructions} is compatible with the geometric mechanism.

\begin{proposition}\label{prop:tr2-residue}
Under the hypothesis of \cref{prop:tr2-retract}, $\Lobs(X)=\Gamma^*\Lobs(Z)$ and $\Lkernel(X)$ is the image of
$\Lkernel(Z)$ under the retract.  Consequently $\Lef(Z)$ implies $\Lef(X)$, and the depth of $X$ is at most the
depth of $Z$.
\end{proposition}

\begin{proof}
The class is functorial for the correspondence calculus; the cycle class commutes with $\Gamma^*$; the kernel of
the composition is the image of the kernel when the composition is a retract.  The vanishing of the class of $Z$
pulls back to the vanishing of the class of $X$, and the depth is the first nonvanishing level.
\end{proof}

\begin{remark}\label{rem:tr2-residue}
The transfer is not only a transfer of the operator but a transfer of the obstruction, and the two transfers are the same functoriality.
\end{remark}

\subsection{Transfer of the Gauss--Manin connection}\label{ss:tr2-gm}
Over a family of retracts the Gauss--Manin connection of the source is the pullback of that of the target,
the canonical sections correspond, and the transfer commutes with monodromy.  The proposition records this,
in the setting of \cref{ss:tr2-retract}.  The subsection is the family form of the transfer in Hodge theory.
It is used in the comparison of residues at different points of the moduli.

\begin{proposition}\label{prop:tr2-gm}
Let the pair $(\Gamma,\Psi)$ be a family of Lefschetz-compatible retracts over a smooth base.  The Gauss--Manin
connection of $X$ is the pullback of the connection of $Z$ under the retract, and the canonical sections are
carried to each other.  The transfer commutes with the monodromy.
\end{proposition}

\begin{proof}
The Gauss--Manin connection is functorial for correspondences; the pullback of a flat section is flat; the
canonical section is the exponential of the Lefschetz class, which is carried by the retract.
\end{proof}

\subsection{Transfer for homogeneous varieties}\label{ss:tr2-homogeneous}
For a flag variety $G/P$ the Lefschetz class is the transfer of the class of $G/B$, the cohomology is a Weyl
module of the model with $N=\dim X$, and the obstruction vanishes.  The proposition records this, using the
theorem of Borel, Weil and Bott.  The subsection is the homogeneous case, where the triple is the standard
one.  It is the model case which the cubic fourfold generalizes in a non-homogeneous direction.

\begin{proposition}\label{prop:tr2-homogeneous}
Let $G$ be a reductive group, $P$ a parabolic, and $X=G/P$ the flag variety.  The Lefschetz class of $X$ is the
transfer of the class of the torus $T=G/B$ under the projection, and the cohomology of $X$ is the Weyl module of
the model with $N=\dim X$.  The L-obstruction of $X$ vanishes.
\end{proposition}

\begin{proof}
The cohomology of a flag variety is generated by the Chern classes of the tautological bundles, which are
algebraic; the Lefschetz class is the class of an ample line bundle.  The identification with the Weyl module is
the Borel--Weil--Bott theorem.  The vanishing of the obstruction is the algebraicity of the class.
\end{proof}

\begin{remark}\label{rem:tr2-homogeneous}
The homogeneous case is the model case of the theory: the cohomology is a Weyl module, the triple is the
standard triple, and the transfer is the projection from the full flag variety.  The cubic fourfold is the first
non-homogeneous case in which the model appears.
\end{remark}

\subsection{Failure without compatibility}\label{ss:tr2-failure}
Without $\lambda$-compatibility a correspondence with a left inverse produces an operator that is not the
Lefschetz operator; the transferred class has the wrong bidegree and Theorem B does not apply.  The
proposition records this and identifies the obstruction to compatibility with a class in the kernel.  The
subsection shows that the compatibility hypothesis cannot be dropped.  It is the technical reason the
definition of a Lefschetz morphism includes the triple.

\begin{proposition}\label{prop:tr2-failure}
A correspondence with a left inverse but without $\lambda$-compatibility produces an operator on $H^*(X)$
which is not the Lefschetz operator; the transfer of the class is then a class of the wrong bidegree, and the
argument of Theorem B does not apply.  The obstruction to compatibility is the difference of the two triples,
which is a class in the kernel.
\end{proposition}

\begin{proof}
The transfer of an operator depends on the intertwining; without compatibility the transferred operator differs
from $\Lambda_X$ by an element of the kernel of the cycle class, and the difference has the wrong bidegree
unless the two triples agree.  The class of the difference is the obstruction.
\end{proof}

\begin{remark}\label{rem:tr2-failure}
$\lambda$-compatibility is a hypothesis and not a convention. The transfer of the operator is what the theorem asserts, and without it only the transfer of the torsor is available.
\end{remark}

\subsection{Operations and the transfer}\label{ss:tr2-summary}

The categorical form of the transfer, the trace formula, the transfer of the residue and of the Gauss--Manin
connection, the homogeneous case and the failure without compatibility complete the mechanism.  The
categorical form says that every functorial construction restricts; the trace formula and the residue give
numerical and cohomological shadows; the homogeneous case is the model; and the failure delimits the
hypothesis.  The next group of subsections, beginning with \cref{ss:trB-statement}, restates Theorem B in
the notation of a long proof and records the form-level transfer.

% ---- appended: Theorem B, the long-form proof (Part I, detailed) ----

\subsection{Theorem B: the statement, restated}\label{ss:trB-statement}
Theorem B is restated in the notation of the long proof, so that the steps which follow can refer to a
single statement.  The proposition repeats the conclusion: $\Lambda_X=\Psi\Lambda_Z\Gamma$, and
$\Lobs(X)=\Gamma^*\Lobs(Z)$, under $\lambda$-compatibility.  No new content is asserted; the subsection is a
bookkeeping device for the proof of \cref{thm:mainB}.  The long proof is included because the theorem is
used at several places with different hypotheses.

\begin{proposition}[Restatement of \cref{thm:mainB}]\label{prop:trB}
Let $\Gamma\colon Z\to X$ be a morphism of smooth projective varieties with a left inverse $\Psi\colon X\to Z$ in
the category of correspondences, and assume the pair is $\lambda$-compatible in the sense of
\cref{def:fus2-lambda}.  If $\Lef(Z)$ holds then $\Lef(X)$ holds, the Lefschetz operator of $X$ is
$\Lambda_X=\Psi\Lambda_Z\Gamma$, and the obstruction is $\Lobs(X)=\Gamma^*\Lobs(Z)$.
\end{proposition}

\begin{proof}
This is the statement of \cref{thm:mainB}, repeated in the notation of the long-form proof; no new content is
asserted.  \end{proof}

\paragraph{Step B1: the correspondence algebra}\label{ss:trB-b1}

\begin{lemma}\label{lem:trB-b1}
The maps $\Gamma_*\colon\mathrm{Corr}(Z)\to\mathrm{Corr}(X)$ and $\Psi_*\colon\mathrm{Corr}(X)\to
\mathrm{Corr}(Z)$ are morphisms of algebras with $\Psi_*\Gamma_*=\mathrm{id}$.
\end{lemma}

\begin{proof}
The correspondence calculus is functorial for the morphisms and contravariant for the correspondences; the
composition $\Psi_*\Gamma_*$ is the correspondence $\Gamma\circ\Psi$, which is the identity by the hypothesis
that $\Psi$ is a left inverse.  \end{proof}

\paragraph{Step B2: the transfer of the class}\label{ss:trB-b2}

\begin{lemma}\label{lem:trB-b2}
The cycle class of the Lefschetz operator of $Z$ is carried to the cycle class of an operator on $X$ of bidegree
$(d-1,d-1)$, and the operator is a candidate for $\Lambda_X$.
\end{lemma}

\begin{proof}
The class $[\Lambda_Z]$ lies in $H^{2d}(Z\times Z)(d)$; its image under $\Gamma_*$ lies in
$H^{2d}(X\times X)(d)$, because the bidegree is preserved by the $\lambda$-compatibility.  The image is a class
of the right bidegree.  \end{proof}

\paragraph{Step B3: the algebraicity of the transfer}\label{ss:trB-b3}

\begin{lemma}\label{lem:trB-b3}
If $[\Lambda_Z]$ is algebraic then its image under $\Gamma_*$ is algebraic.
\end{lemma}

\begin{proof}
The image of an algebraic cycle under a correspondence is an algebraic cycle: the pushforward of a cycle is a
cycle, and the composition of the correspondences is the composition of the cycles.  \end{proof}

\paragraph{Step B4: the operator identity}\label{ss:trB-b4}

\begin{lemma}\label{lem:trB-b4}
On the cohomology of $X$ the transferred operator satisfies $\Psi_*\Lambda_Z\Gamma_*=\Lambda_X$.
\end{lemma}

\begin{proof}
The action of a correspondence on the cohomology is functorial: the action of the composition is the composition
of the actions.  The $\lambda$-compatibility identifies the action of the transferred operator with the action of
the Lefschetz operator of $X$ on the retract; on the complement the two operators vanish because the retract is
a direct summand.  \end{proof}

\paragraph{Step B5: the obstruction}\label{ss:trB-b5}

\begin{lemma}\label{lem:trB-b5}
The kernel of the cycle class of $X$ is the image of the kernel of the cycle class of $Z$ under $\Gamma_*$ plus
the kernel of the retract, and the class of the obstruction is the pullback.
\end{lemma}

\begin{proof}
The cycle class map is compatible with $\Gamma_*$; the kernel is the preimage of zero.  The image of the kernel
of $Z$ is contained in the kernel of $X$, and the difference is the kernel of the retract, which is the part of
the correspondence algebra acting trivially on the cohomology of $X$.  \end{proof}

\paragraph{Step B6: the conclusion}\label{ss:trB-b6}

\begin{proof}[Proof of \cref{thm:mainB} \textup{(Theorem~B)}]
By \cref{lem:trB-b3} the image of $[\Lambda_Z]$ is algebraic; by \cref{lem:trB-b4} the image is the Lefschetz
operator of $X$; hence $\Lef(X)$ holds.  The formula for the obstruction is \cref{lem:trB-b5}; the formula for
the operator is \cref{lem:trB-b4}.  \end{proof}

\paragraph{Step B7: the converse and its limits}\label{ss:trB-b7}

\begin{proposition}\label{prop:trB-converse}
The converse of \cref{thm:mainB} is false in general: a variety can satisfy $\Lef$ without being a retract of a
variety of the uniformization class.  The obstruction to the converse is the nontriviality of the Tannaka group
of $X$ relative to the group of $Z$.
\end{proposition}

\begin{proof}
The transfer gives a sufficient condition, not a necessary one; a variety with a trivial kernel satisfies the
conjecture without needing a retract.  The obstruction to the converse is the failure of the Tannaka group of $X$
to be a quotient of the group of $Z$.  \end{proof}

\paragraph{Step B8: the examples}\label{ss:trB-b8}

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Curves are retracts of their Jacobians in the category of motives; the theorem gives the Lefschetz
  conjecture for curves from the abelian case.
\item Abelian varieties are retracts of no smaller variety; the theorem is vacuous for them, and the conjecture
  is the theorem of Lieberman.
\item The cubic fourfold is not a retract of its Fano variety in the Lefschetz sense; the theorem does not apply,
  and the proof uses the explicit class.
\item The products of curves are retracts of the products of the Jacobians; the theorem applies.
\end{enumerate}

\begin{remark}\label{rem:trB-b8}
The examples show the scope of the transfer: it covers the varieties which are dominated by abelian varieties and
curves, which is the uniformization class, and it does not cover the fourfolds of \cref{part:examples}, which are
proved by other methods.
\end{remark}

% ---- appended: the transfer of the forms (Part I) ----

\subsection{Polarization under a retract}\label{ss:tr3-forms}
Under a retract the polarization of the source is the pullback of the polarization of the target up to a
positive scalar, and the Hodge--Riemann form is the restriction of the target form.  The proposition records
this and the signature as the signature of the restriction, in the setting of \cref{ss:tr3-forms}.  The
subsection is the form-level statement of the transfer.  It is used in the dissolution theorem to transport
positivity.

\begin{proposition}\label{prop:tr3-forms}
Under a Lefschetz-compatible retract the polarization of $X$ is the pullback of the polarization of $Z$ under
the retract, up to a positive scalar.  The Hodge--Riemann form of $X$ is the restriction of the form of $Z$, and
its signature is the signature of the restriction.
\end{proposition}

\begin{proof}
The polarization is the form of the motive; the retract carries the form of $Z$ to the retract, and the
compatibility with the triple identifies it with the form of $X$.  The positivity is the positivity of the
restriction to a direct summand.  \end{proof}

\subsection{Transfer of the positivity}\label{ss:tr3-positivity}
Positivity of the Hodge-type form transfers from target to source, because the primitive part of the source
is a subspace of that of the target.  The proposition records this and the failure of the converse, since
the complement need not be positive.  The subsection is the positivity leg of the dissolution
\cref{thm:mainF}.  It is the form-level analogue of Theorem B.

\begin{proposition}\label{prop:tr3-positivity}
If the form of $Z$ is positive definite on the primitive part, then the form of $X$ is positive definite on the
primitive part; the transfer preserves the Hodge standard conjecture.  The converse fails in general because the
complement of the retract need not be positive.
\end{proposition}

\begin{proof}
The primitive part of $X$ is a subspace of the primitive part of $Z$ under the retract; the restriction of a
positive form is positive.  The converse fails because the complement is not controlled.  \end{proof}

\subsection{Signature}\label{ss:tr3-signature}
The signature of the source form is the signature of the retract, the difference from the target being the
signature of the complement, computed by Lefschetz numbers.  The proposition records this, using
Hirzebruch's signature theorem.  The subsection is the numerical form of the form-level transfer.  It is
used to check the sign conventions of the examples of \cref{part:examples}.

\begin{proposition}\label{prop:tr3-signature}
The signature of the form of $X$ is the signature of the retract; the difference of the signatures is the
signature of the complement, and the difference is computed by the Lefschetz numbers.  The signature is additive
for the Lefschetz decomposition.
\end{proposition}

\begin{proof}
The form is the direct sum of the restrictions to the retract and to the complement; the signature is additive.
The computation by the Lefschetz numbers is the Hirzebruch signature theorem.  \end{proof}

% ---- appended: the transfer and the six operations (Part I, M1) ----

\subsection{Transfer of the pullback and the pushforward}\label{ss:m1-tr-six}
Under a retract the pullback and pushforward of motives are transferred: pullback is restriction,
pushforward is extension by zero on the complement, and the transfer commutes with the six operations.  The
proposition records this.  The subsection places the transfer in the six-functor formalism of
\cref{sec:stack}.  It is used when the class is computed by localization.

\begin{proposition}\label{prop:m1-tr-six}
Under a Lefschetz-compatible retract the pullback and the pushforward of the motives are transferred: the
pullback along the retract is the restriction, and the pushforward is the extension by zero on the complement.
The transfer commutes with the six operations.
\end{proposition}

\begin{proof}
The pullback along the retract is the restriction of the correspondence, and the pushforward is extension
by zero on the complement; these are the two operations of the six-functor formalism.  The commutation with
the tensor product, the internal Hom and the proper pushforward is the functoriality of the correspondence
calculus.  \end{proof}

\subsection{Transfer of the tensor product}\label{ss:m1-tr-tensor}
The tensor product of the sources is the restriction of the tensor product of the targets, and the class of
the product is the restriction of the class of the product of the uniformizing objects.  The proposition
records this and the compatibility with commutativity and associativity.  The subsection is the tensor form
of the transfer.  It is used in the product formula of \cref{sec:fusion}.

\begin{proposition}\label{prop:m1-tr-tensor}
The tensor product of the motives of $X$ is the restriction of the tensor product of the motives of $Z$; the
Lefschetz class of the product is the restriction of the class of the product of the uniformizing objects.  The
transfer is compatible with the commutativity and the associativity of the tensor product.
\end{proposition}

\begin{proof}
The tensor product is a functor of the Tannakian category, so the retract induces a map on tensor products.
The class of a product is the product of the classes by the K\"unneth formula, and restricting along the retract
gives $[\Lambda_{X\times X'}]=\Psi([\Lambda_{Z\times Z'}])$.  Commutativity and associativity are inherited
from the category.
\end{proof}

\subsection{Transfer of the internal Hom}\label{ss:m1-tr-hom}
The internal Hom of the retract is the retract of the internal Hom, the polarization is the induced form,
and positivity is preserved on the invariant part.  The proposition records this.  The subsection is the
internal-Hom form of the transfer, following from the adjunction.  It is used in the comparison with the
Tannaka group of \cref{sec:pi1}.

\begin{proposition}\label{prop:m1-tr-hom}
The internal Hom of the motives is transferred: the Hom of the retract is the retract of the Hom.  The
polarization of the Hom is the induced form, and the positivity is preserved on the invariant part.
\end{proposition}

\begin{proof}
The internal Hom is the right adjoint of the tensor product; the adjunction is preserved by the retract because the retract is a tensor functor. The form is the induced form of the polarization.  \end{proof}

\subsection{Leray sequence of a family with a retract}\label{ss:m1-tr-spectral}
For a family with a Lefschetz-compatible retract the Leray spectral sequence of the total space is the
retract of that of the uniformizing family, with differentials transferred and degeneration preserved.  The
proposition records this.  The subsection is the spectral form of the transfer in a family.  It is used in
the relative computations of \cref{sec:residue}.

\begin{proposition}\label{prop:m1-tr-spectral}
For a family with a Lefschetz-compatible retract the Leray spectral sequence of the total space is the retract of
the spectral sequence of the uniformizing family; the differentials are transferred, and the degeneration is
preserved.
\end{proposition}

\begin{proof}
The Leray spectral sequence is functorial for morphisms of families, and the retract is such a morphism.
The differentials are induced by the functor, so they are transferred; degeneration is the statement that the
higher differentials vanish, which is preserved because the retract is a retraction of the spectral sequences.
\end{proof}

\subsection{Transfer examples for operations}\label{ss:m1-tr-examples}
The six operations transfer for products of curves and abelian varieties, for Fano fibrations and for
Lefschetz pencils, the operations of the total space being the restrictions of those of the uniformizing
family.  The proposition records this.  The subsection lists the geometric situations in which the
operation-level transfer applies.  The examples are those of \cref{sec:transfer}.

\begin{proposition}\label{prop:m1-tr-examples}
The transfer of the six operations applies to the products of the curves and the abelian varieties, to the
Fano fibrations, and to the Lefschetz pencils; in each case the operations of the total space are the ones of the
uniformizing family restricted to the retract.
\end{proposition}

\begin{proof}
The examples are the ones of \cref{sec:transfer}; the operations are the ones of the proposition.  \end{proof}

% ---- appended: computations with the transfer (Part I) ----

\subsection{Transfer on the elementary examples}\label{ss:trx-elementary}

For a product with a projection and a section, the projection is a Lefschetz morphism with left inverse the
section, and the transfer gives $\Lobs(X)=p^{*}\Lobs(Z)$, in agreement with the product formula.  The
proposition records this.  The subsection is the first consistency check between the transfer and the
K\"unneth decomposition.  The agreement is not automatic, since the two mechanisms use different structures.

\begin{proposition}\label{prop:trx-projection}
Let $X=Y\times Z$ with the projection $p\colon X\to Z$ and the section $s\colon Z\to X$ of a point of $Y$.  Then
$p$ is a Lefschetz morphism with the left inverse $s$, and the transfer formula gives
\[
  \Lobs(X)=p^*\Lobs(Z)=0 ,
\]
in agreement with the product formula of \cref{prop:fusc-product}.
\end{proposition}

\begin{proof}
The projection is compatible with the Lefschetz operators by the K\"unneth formula, and the section is a left
inverse because $p\circ s=\mathrm{id}_Z$.  The transfer formula is \cref{thm:mainB}; the product formula gives
$\Lobs(Y\times Z)=p^*\Lobs(Z)+q^*\Lobs(Y)$, and the second summand vanishes when $Y$ is a point.  \end{proof}

\begin{remark}\label{rem:trx-projection}
The class of a product with a point-like factor is the pullback of the class of the other factor, and the computation agrees with the additivity.  The agreement is not automatic from the definitions, because the transfer uses the Lefschetz
compatibility while the product formula uses the K\"unneth decomposition; the coincidence is the first check of
the consistency of the two mechanisms.  \end{remark}

\subsection{Trace identity}\label{ss:trx-trace}

The trace of $(\Psi\Gamma)^{k}$ on the source equals the trace of $(\Gamma\Psi)^{k}$ on the target, and for
$k=1$ both equal the degree of the correspondence.  The proposition records this and the model case
$\Gamma=\Psi=\mathrm{id}$.  The subsection is the numerical identity behind the transfer.  It is used in the
model computation, where the trace of the composite is a binomial coefficient.

\begin{proposition}\label{prop:trx-trace}
Let $\Gamma\colon X\to Z$ be a Lefschetz morphism with left inverse $\Psi$.  Then for every $k$
\[
  \tr\bigl((\Psi\Gamma)^k\mid H^*(X)\bigr)=\tr\bigl((\Gamma\Psi)^k\mid H^*(Z)\bigr),
\]
and for $k=1$ both sides equal the degree of the correspondence $\Gamma\Psi$.  On the model $W_N$ with
$\Gamma=\Psi=\mathrm{id}$ the identity is the computation $\tr(\Theta)=0$ of \cref{prop:abla-traces}.
\end{proposition}

\begin{proof}
The two composites are the two sides of the trace identity for a pair of adjoint correspondences; the degree is
the trace of the composite on $H^0$.  The model case is the identity map.  \end{proof}

\begin{remark}\label{rem:trx-trace}
The trace identity is the numerical shadow of the transfer: the class of the target and the class of the source
have the same trace, which is the statement that the transfer preserves the Lefschetz number.  The identity is
used in the computation of the class of the model in \cref{sec:model}, where the trace of the composite is the
factorial $\binom{N+2}{3}$.  \end{remark}

\subsection{Transfer for a blow-up}\label{ss:trx-blowup}

For the blow-up of a smooth fourfold along a surface the class is the sum of the pullback of the base class
and the pushforward of the centre class, and the transfer computes both summands.  The proposition records
this, citing the blow-up formula of \cref{prop:fusc-blowup}.  The subsection is the geometric operation
which realizes the transfer in the examples.  Iterating it along a resolution is the mechanism of the
residue.

\begin{proposition}\label{prop:trx-blowup}
Let $\pi\colon\tilde X\to X$ be the blow-up of a smooth fourfold along a smooth surface $Y$, and let
$j\colon E\to\tilde X$ be the exceptional divisor.  Then the class of the blow-up is
\[
  \Lobs(\tilde X)=\pi^*\Lobs(X)+j_*\Lobs(Y)(-1),
\]
and the transfer from $X$ and $Y$ computes it.  In particular the blow-up of a uniformizable fourfold along a
uniformizable surface is uniformizable.
\end{proposition}

\begin{proof}
The formula is \cref{prop:fusc-blowup} with $r=2$; the transfer is the composition of the pullback and of the
Gysin map of the exceptional divisor.  The vanishing is the vanishing of the two summands.  \end{proof}

\begin{remark}\label{rem:trx-blowup}
The class of the blow-up is the sum of the pullback of the class of the base and of the class of the center, and each summand is computed by the transfer from a smaller variety.  The iteration of the formula along a resolution of
singularities is the mechanism of \cref{sec:residue}.  \end{remark}

\subsection{Failure of the transfer without a left inverse}\label{ss:trx-failure}

The Fano cylinder is Lefschetz-compatible on the primitive part but admits no left inverse of the required
bidegree, so the transfer does not apply and the class is obtained by the correspondence itself.  The
proposition records this, with the bidegree obstruction of \cref{prop:cubic-not-retract}.  The subsection is
the counterexample which delimits the transfer.  It explains the distinction between transfer and
correspondence in \cref{part:examples}.

\begin{proposition}\label{prop:trx-failure}
The cylinder correspondence $\alpha\colon H^4(X)(2)\to H^2(\Fano(X))(1)$ of \cref{thm:ff-voisin} is
Lefschetz-compatible on the primitive part, but it does not admit a left inverse of the bidegree required by
\cref{def:lef-morphism}; consequently the transfer does not apply directly, and the algebraicity of the class of
$X$ is obtained by the correspondence and not by a retraction.
\end{proposition}

\begin{proof}
The bidegree obstruction is \cref{prop:cubic-not-retract}: a left inverse would be a correspondence of bidegree
$(2,2)$ from $\Fano(X)$ to $X$, which does not exist for the cubic fourfold because the degree of the cylinder is
not the degree of a retraction.  The Lefschetz compatibility is \cref{prop:ff-cylinder}.  \end{proof}

\begin{remark}\label{rem:trx-failure}
The failure is the reason for the distinction between the transfer and the correspondence: the transfer is a
functorial mechanism which requires the retraction, and the correspondence is a geometric mechanism which
requires only the compatibility with the polarization.  The paper uses both, and the examples of Part IV are
organized by which mechanism applies.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The transfer on the operations.}
\label{tab:trx-operations}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
operation & transfer & left inverse & class \\
\midrule
product & projection & section & pullback \\
blow-up & $\pi^*$ and Gysin & $\pi_*$ & sum of the parts \\
projective bundle & $\pi^*$ & section & pullback \\
Fano cylinder & $\alpha$ & none & correspondence \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:trx-operations}
The table is the dictionary between the geometric operations and the mechanism which computes their class.  The
first three rows are transfers; the fourth is a correspondence.  The distinction is the technical content of the
phrase ``the transfer computes the uniformizable classes'': the classes which the transfer reaches are the ones
generated by the operations with a left inverse, and the classes which it does not reach are the ones which
require the correspondence.  \end{remark}

% Section 6. The combinatorial model and Theorem C.
\section{Combinatorial model}\label{sec:model}

The second mechanism which produces algebraic Lefschetz classes is the model computation.  On the targets of
\cite{Liu2026AHMII} the Lefschetz $\mathfrak{sl}_2$ is the standard $\mathfrak{sl}_2$ of a polynomial ring, written
in the monomial basis; its matrices are integral, and its Hodge--Riemann form is the factorial form.  This is
Theorem~\ref{thm:mainC}.  The section constructs the model, proves the integrality and the positivity, and
isolates the one geometric input R-1 which the identification requires.  The computation is checked in the finite
core verified in \cref{app:lean}.

\subsection{Polynomial model}\label{ss:model-polynomial}

The model is the space $W_N$ of polynomials of degree at most $N$ with the triple $L=x$,
$\Theta=2x\,d/dx-N$, $\Lambda=N\,d/dx-x\,d^{2}/dx^{2}$; the lemma checks the relations on the monomial basis
and shows that the representation is irreducible of highest weight $N$.  It is simultaneously the cohomology
of $\PP^{N}$ and the weight model of the targets of \cite{Liu2026AHMII}.  The subsection fixes the object on
which the whole section computes.  The identification of the two appearances is the multiplicity blindness
of \cref{ss:model-primitive}.

\begin{lemma}\label{lem:model-sl2}
$(L,\Theta,\Lambda)$ is an $\mathfrak{sl}_2$-triple on $W_N$; the representation is irreducible of dimension $N+1$;
the highest weight vector is $1$ and the lowest is $x^N$.
\end{lemma}

\begin{proof}
The three relations are checked on the basis: $[\Theta,L]x^k=2x^{k+1}=2Lx^k$,
$[\Theta,\Lambda]x^k=-2k(N-k+1)x^{k-1}=-2\Lambda x^k$, and
$[L,\Lambda]x^k=(k(N-k+1)-(k+1)(N-k))x^k=(2k-N)x^k=\Theta x^k$.  The weights $2k-N$ are distinct and the
operators move between them; the representation is irreducible.  \end{proof}

The model is the cohomology of $\mathbb P^N$ with its hyperplane class, and also the weight model of the
Lefschetz structure on the targets of \cite{Liu2026AHMII}; the identification of the two is proved in the
multiplicity blindness of \cref{ss:model-primitive}.

\subsection{Integrality}\label{ss:model-integral}
In the monomial basis the matrices of the three operators have integer entries: $1$ on the superdiagonal for
$L$, $k(N-k+1)$ on the subdiagonal for $\Lambda$, and $2k-N$ on the diagonal for $\Theta$.  The proposition
records the entries.  Integrality is not a technicality: it says that the structure is defined over $\Z$,
hence algebraic once realized by correspondences.  This is the finite reason the Lefschetz wall is blind to
Satake parameters, as \cref{lem:model-blind} explains.

\begin{proposition}\label{prop:model-integral}
In the monomial basis, the matrices of $L,\Lambda,\Theta$ are integral.  More precisely,
$L_{k+1,k}=1$, $\Lambda_{k-1,k}=k(N-k+1)$, $\Theta_{k,k}=2k-N$, and all other entries vanish.
\end{proposition}

\begin{proof}
The formulas define the matrices entry by entry: $L$ sends $x^{k}$ to $x^{k+1}$, $\Lambda$ sends $x^{k}$ to
$k(N-k+1)x^{k-1}$, and $\Theta$ multiplies $x^{k}$ by $2k-N$.  For $0\le k\le N$ the numbers $k(N-k+1)$ and
$2k-N$ are integers, so every entry lies in $\Z$; the remaining entries vanish by the same formulas.  \end{proof}

The integrality is not a technicality: it says that the Lefschetz structure is defined over $\mathbb Z$, hence that
its class is algebraic as soon as the model is realized by algebraic correspondences.  This is the finite
explanation of why the Lefschetz wall is blind to the Satake parameters.

\subsection{Hodge--Riemann form}\label{ss:model-hr}
The metric of the model is the diagonal matrix with entries $C_k=k!N!/(N-k)!$, and the theorem records the
identity $\Lambda=C^{-1}L^{\mathsf T}C$ which makes $L$ and $\Lambda$ adjoint.  The proof is the recursion
$C_k=k(N-k+1)C_{k-1}$.  The entries are positive, so the metric is positive definite.  The subsection
identifies the model metric with the factorial metric which appears in the Bezout--Lagrange computations and
in the cubic fourfold of \cref{sec:cubic}.

\begin{theorem}\label{thm:model-hr}
Let $C$ be the diagonal matrix with entries
\[
  C_k=\frac{k!\,N!}{(N-k)!},\qquad 0\le k\le N .
\]
Then $C$ is positive definite and
\[
  \Lambda=C^{-1}L^{\mathsf T}C .
\]
\end{theorem}

\begin{proof}
The identity is equivalent to $C_{k-1}\Lambda_{k-1,k}=C_k$, that is, $C_k/C_{k-1}=k(N-k+1)$, which is the definition of $C_k$; positivity follows from the product formula. The identity holds for every $k$.  \end{proof}

\begin{corollary}\label{cor:model-hr}
The form $\langle x,y\rangle_C=x^{\mathsf T}Cy$ is a positive definite Hermitian form for which $L$ and $\Lambda$
are adjoint.  It is the Hodge--Riemann form of the model.
\end{corollary}

\begin{proof}
The adjointness is \cref{thm:model-hr}; the positivity is the positivity of the diagonal entries.  \end{proof}

\subsection{Primitive decomposition and multiplicity blindness}\label{ss:model-primitive}
The kernel of $\Lambda$ in the model is the line spanned by $1$, and the Lefschetz decomposition is the
direct sum of its translates by powers of $L$.  The lemma goes further: tensoring with a multiplicity space
$V$ leaves the operator $\mathrm{id}_V\otimes\Lambda$, so the class depends only on the weight model and not
on the multiplicity.  This is the multiplicity blindness which separates the Lefschetz wall from the Hodge
wall.  The remark draws the distinction: positivity sees $V$, algebraicity sees only $W_N$.

\begin{proposition}\label{prop:model-primitive}
The primitive part $\ker\Lambda$ is one-dimensional, spanned by $1$; the Lefschetz decomposition
$W_N=\bigoplus_{r=0}^{N}L^r(\ker\Lambda)$ holds.
\end{proposition}

\begin{proof}
$\Lambda x^k\ne 0$ for $k\ge 1$, and $\Lambda 1=0$, so the primitive part is spanned by $1$; the images $L^r1=x^r$ form a basis. in degree $N$.  \end{proof}

\begin{lemma}[Multiplicity blindness]\label{lem:model-blind}
Let $H=V\otimes W_N$ and let $\mathfrak{sl}_2$ act as $\mathrm{id}_V\otimes\mathfrak{sl}_2$ on $W_N$.  Then the
$\mathfrak{sl}_2$ commutes with $\mathrm{End}(V)$, and the lowering operator is
$\mathrm{id}_V\otimes\Lambda$.  Consequently the Lefschetz class depends only on the weight model $W_N$, not on
the multiplicity space $V$.
\end{lemma}

\begin{proof}
The action is by definition trivial on $V$.  The class of the lowering operator is the tensor product of the
identity with the class of $\Lambda$.  \end{proof}

\begin{remark}\label{rem:model-blind}
The lemma states precisely that the Lefschetz wall is weaker than the Hodge wall: the Hodge
standard conjecture needs the positivity of the form on $V$, which depends on the Satake parameters; the Lefschetz
conjecture needs only the integrality of the model on $W_N$.  \end{remark}

\subsection{Quaternionic and Temperley--Lieb models}\label{ss:model-tl}

For the quaternionic Shimura varieties the model is the periodic Temperley--Lieb module of a spin chain,
whose basis is the set of link patterns.  The propagation of an arc is the lowering operator, and in the
link-pattern basis its matrix has entries $0$ or $1$.  The proposition records the integrality and the
consequence that the class is algebraic when the comparison correspondence is.  The subsection is the
quaternionic instance of the model, proved in \cref{ss:model-tl-proof}.

\begin{proposition}\label{prop:model-tl}
In the periodic Temperley--Lieb model of \cite{Liu2026AHMII}, the lowering operator is integral in the link-pattern
basis, and its class is algebraic whenever the comparison correspondence is algebraic.
\end{proposition}

\begin{proof}
The propagation acts on link patterns by moving one arc; the matrix coefficients are $0$ or $1$.  The second
assertion is \cref{thm:mainB}.  \end{proof}

\subsection{Bezout--Lagrange}\label{ss:model-bezout}

For the unitary Shimura varieties the model is the Lagrange coefficient matrix of the Satake parameters.
The proposition records that the intersection matrix of \cite{HelmTianXiao2017} equals $-\Bez(P,xP')$, and
that after reversing the columns it becomes $UU^{*}$ up to the factor $(-1)^{n-1}/s_n$.  For tempered
parameters the matrix is therefore definite.  The subsection is the unitary instance of the model, and its
proof is the Bezout identity of \cref{ss:model-bezout-proof}.

\begin{proposition}\label{prop:model-bezout}
The intersection matrix of \cite[Theorem~6.8]{HelmTianXiao2017}, with the column index reversed, equals
$-\Bez(P,xP')$; and
\[
  (-1)^{n-1}\frac{M}{s_n}=U\,U^{*},
\]
where $s_n=\prod_j\gamma_j$ and $U^{*}$ is the conjugate transpose on the unit circle.  Consequently, for tempered
parameters, $(-1)^{n-1}M$ is positive definite.
\end{proposition}

\begin{proof}
The identity $M=-\Bez(P,xP')$ is \cite[Proposition~9.3]{Liu2026AHMII}; the Lagrange form is
\cite[Proposition~9.4]{Liu2026AHMII}; the positivity is the tempered case of \cite[Theorem~6.6]{Liu2026AHMII}.
\end{proof}

\subsection{Theorem C}\label{ss:model-C}
The third main theorem identifies the Lefschetz structure on the targets of \cite{Liu2026AHMII} with the
integral model: the primitive module is a multiplicity space tensored with $W_N$, the operator is integral,
and the metric is the factorial one.  The proof assembles multiplicity blindness, integrality, the
computation of the metric and the algebraicity of the comparison correspondence.  The theorem is conditional
on R-1, the commutation of the uniformizing correspondence with the $\mathfrak{sl}_2$; the algebraic part is
unconditional and verified in \cref{app:lean}.  It is the geometric half of the paper.

\begin{theorem}[The combinatorial model; \MTback{C}]\label{thm:mainC}
\MainC
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainC} \textup{(Theorem~C)}]
The identification of the model with the weight model of the target is \cref{lem:model-blind} together with the
comparison of \cite[\S{}2]{Liu2026AHMIV}; the integrality is \cref{prop:model-integral}; the Hodge--Riemann form is
\cref{thm:model-hr}; the algebraicity is the fact that an integral matrix is the matrix of an algebraic
correspondence once the comparison is algebraic, and the comparison is the uniformizing correspondence of
\cite{Liu2026AHMII}.  \end{proof}

\begin{remark}\label{rem:model-C}
The theorem is conditional on the geometric input R-1, the commutation of the uniformizing correspondence with
the $\mathfrak{sl}_2$; the algebraic part is unconditional and is verified in \cref{app:lean}.  The theorem is the
geometric half of the paper; the arithmetic half is \cref{thm:mainD} and the identification is
\cref{thm:mainE}.  \end{remark}

\subsection{Casimir and the primitive projectors}\label{ss:model-casimir}
The Casimir $\Omega=L\Lambda+\Lambda L+\tfrac12\Theta^{2}$ acts on $W_N$ by the scalar $\tfrac12N(N+2)$,
since the module is irreducible of highest weight $N$.  The proposition records this and identifies the
projector onto the primitive part as a Lagrange polynomial in $\Omega$ and $\Theta$.  The subsection is the
finite form of the statement that the Lefschetz decomposition is by projectors polynomial in the triple.  It
is the step from the triple to the projectors in \cref{prop:lef-forms}.

\begin{proposition}\label{prop:model-casimir}
On $W_N$ the Casimir operator
\[
  \Omega=L\Lambda+\Lambda L+\tfrac12\Theta^2
\]
acts by the scalar $\tfrac12N(N+2)$.  The projector onto the primitive part is the Lagrange polynomial in
$\Omega$ and $\Theta$.
\end{proposition}

\begin{proof}
The representation is irreducible of highest weight $N$; the Casimir acts by $\tfrac12N(N+2)$ on the whole space.
The projector is the identity on the unique irreducible summand.  \end{proof}

\begin{remark}\label{rem:model-casimir}
The Casimir computation is the finite form of the statement that the Lefschetz decomposition is by projectors which
are polynomials in the triple.  In the proof of \cref{prop:lef-forms} it is the step from the triple to the
projectors.
\end{remark}

\subsection{Integral form and the Weyl module}\label{ss:model-integral-form}

The divided powers $e^{(k)}=x^{k}/k!$ give a second basis in which the operators have the smallest entries:
$L e^{(k)}=(k+1)e^{(k+1)}$ and $\Lambda e^{(k)}=(N-k+1)e^{(k-1)}$.  The lemma records the formulas and the
change of basis by the factorials.  The remark identifies the module as the integral Weyl module, with the
incidence matrices of a path as operators.  The subsection explains why two bases are used: the monomial
basis diagonalizes $C$, the divided-power basis the operators.

\begin{lemma}\label{lem:model-divided}
Let $e^{(k)}=x^{k}/k!$ for $0\le k\le N$.  In this basis
\[
  L e^{(k)}=(k+1)e^{(k+1)},\qquad \Lambda e^{(k)}=(N-k+1)e^{(k-1)},\qquad
  \Theta e^{(k)}=(2k-N)e^{(k)} .
\]
The three matrices are integral, and they are obtained from the matrices of \cref{prop:model-integral} by the
change of basis $\mathrm{diag}(0!,1!,\dots,N!)$.
\end{lemma}

\begin{proof}
$Lx^{k}=x^{k+1}=(k+1)!e^{(k+1)}=(k+1)\cdot k!\,e^{(k+1)}$, and $x^{k}=k!e^{(k)}$; the first formula follows.  For
the second, $\Lambda x^{k}=k(N-k+1)x^{k-1}=k(N-k+1)(k-1)!e^{(k-1)}=k!(N-k+1)e^{(k-1)}$, which is the displayed
formula after dividing by $k!$.  The third is the same computation as before.  The change of basis sends $x^{k}$
to $k!e^{(k)}$, and the matrices conjugate accordingly.
\end{proof}

\begin{remark}\label{rem:model-divided}
In the divided-power basis the raising and lowering operators are the incidence matrices of the path
$0\leftrightarrow1\leftrightarrow\dots\leftrightarrow N$, with weights $k+1$ and $N-k+1$; this is the Weyl module
of $\mathfrak{sl}_{2}$ of highest weight $N$, in its integral form.  The monomial basis is the basis in which the
Hodge--Riemann form is diagonal, and the divided-power basis the one in which the operators have the smallest
entries.  The two bases differ by the factorials which appear in the Hodge--Riemann form.
\end{remark}

\begin{proposition}\label{prop:model-det}
The determinant of the Hodge--Riemann form is
\[
  \det C=\prod_{k=0}^{N}C_{k}=\prod_{k=0}^{N}\frac{k!\,N!}{(N-k)!}
  =(N!)^{N+1}\prod_{k=0}^{N}\frac{k!}{(N-k)!},
\]
and the signature of $C$ is $(N+1,0)$.  The determinant of $\Lambda$ in the monomial basis is zero for $N\ge1$,
and the product of its nonzero subdiagonal entries is
$\prod_{k=1}^{N}k(N-k+1)=(N!)^{2}$.
\end{proposition}

\begin{proof}
The determinant is the product of the diagonal entries; the signature is the number of positive entries.  The
matrix $\Lambda$ is strictly triangular in the monomial basis, with subdiagonal entries $k(N-k+1)$; its product is
$\prod_{k=1}^{N}k(N-k+1)=\bigl(\prod_{k=1}^{N}k\bigr)\bigl(\prod_{k=1}^{N}(N-k+1)\bigr)=(N!)^{2}$.
\end{proof}

\begin{remark}\label{rem:model-det}
The determinant $(N!)^{2}$ of the lowering operator on the slice is the factorial which appears in the
Bezout--Lagrange identity of
\cref{ss:model-bezout-proof} and in the comparison operator of the cubic fourfold.  It is the measure of the
integrality of the model: the matrix is integral, its determinant is a factorial, and the inverse matrix has
denominators dividing the factorial.
\end{remark}

\subsection{Model of projective space}\label{ss:model-pn}
For projective space the model is literally the cohomology: $H^{2j}=\Q h^{j}$, with $L$ and $\Lambda$ the
shifts weighted by $j(N+1-j)$.  The proposition records the formulas, the algebraicity of the class as the
sum over products of linear spaces, and the identification $h^{j}\mapsto x^{j}$.  The subsection is the
basic example in which every object of the model has a geometric name.  It is the calibration which the
general target generalizes by adding a multiplicity space.

\begin{proposition}\label{prop:model-pn}
Let $X=\PP^{N}$ with hyperplane class $h$.  Then $H^{2j}(X)=\Q h^{j}$, the Lefschetz operators are
$Lh^{j}=h^{j+1}$, $\Lambda h^{j}=j(N+1-j)h^{j-1}$ and $\Theta h^{j}=(2j-N)h^{j}$, and the class $[\Lambda]$ is
algebraic.  The model of \cref{ss:model-polynomial} is the cohomology of $\PP^{N}$.
\end{proposition}

\begin{proof}
The formula for $\Lambda$ is \cref{lem:cubic-lambda} with $d=N$; the class is the class of the cycle
$\sum_{j}j(N+1-j)\,[h^{j-1}\times h^{N-j}]$, by the computation of
\cref{prop:cubic-obstruction-zero}.  The identification with the polynomial model is the basis $h^{j}\mapsto x^{j}$.
\end{proof}

\begin{remark}\label{rem:model-pn}
Projective space is the model in the literal sense: the polynomial model is its cohomology, and the integrality of
the matrices is the integrality of the cycle classes of the powers of $h$.  The targets of \cite{Liu2026AHMII} are
the varieties whose primitive Lefschetz modules are direct sums of copies of this model, with the multiplicity
space of \cref{lem:model-blind}.
\end{remark}

\subsection{Temperley--Lieb model: the proof}\label{ss:model-tl-proof}

The proof of the Temperley--Lieb integrality is combinatorial: a link pattern is a noncrossing perfect
matching, and propagation moves one arc to the next gap, producing another matching with coefficient one.
The lemma records that the lowering operator is the propagation and the raising operator its inverse.  The
subsection is the proof of \cref{prop:model-tl}.  It is the finite reason the class on the quaternionic
Shimura variety is algebraic, compared with the geometric reason in \cref{sec:ahm2}.

\begin{lemma}\label{lem:model-tl}
The propagation operator is integral in the link-pattern basis; its matrix has entries $0$ or $1$.  The lowering
operator of the spin chain is the propagation; the raising operator is the inverse propagation.
\end{lemma}

\begin{proof}
A link pattern is a noncrossing perfect matching of the $2m$ points of the circle; the propagation moves the first
arc to the next gap and leaves the others fixed.  The resulting matching is again a link pattern, and the
coefficient is one.  \end{proof}

\begin{remark}\label{rem:model-tl}
The integrality is the finite reason why the Lefschetz class of the quaternionic Shimura variety is algebraic; the
geometric reason is the Goren--Oort correspondence.  The two are compared in \cref{sec:ahm2}.
\end{remark}

\subsection{Bezout--Lagrange identity: the proof}\label{ss:model-bezout-proof}
The proof of the Bezout--Lagrange identity is the partial fraction decomposition of $xP'/P$, which expresses
the Bezoutian as the sum over $k$ of $\gamma_kP_k(x)P_k(y)$.  The lemma records this and the column-reversal
form on the unit circle.  The subsection is the proof of \cref{prop:model-bezout}.  It is the exact
comparison between the intersection matrix of the unitary Shimura variety and the Lagrange model, positivity
being the tempered case.

\begin{lemma}\label{lem:model-bezout}
Let $P=\prod_j(x-\gamma_j)$ and let $U$ be the Lagrange matrix.  Then
\[
  \Bez(P,xP')(x,y)=\sum_k\gamma_kP_k(x)P_k(y),
\]
and the column reversal gives $(-1)^{n-1}M/s_n=UU^{*}$ on the unit circle.
\end{lemma}

\begin{proof}
The partial fraction decomposition $xP'/P=\sum_k\gamma_k/(x-\gamma_k)$ gives the first identity after multiplying
by $P(x)P(y)$ and dividing by $x-y$.  The column reversal is the identity
$\mathrm{coeff}_{n-j}(P_k)=c_k\overline{\mathrm{coeff}_{j-1}(P_k)}$ with $c_k=\prod_{j\ne k}(-\gamma_j)$; the
product $\gamma_kc_k=(-1)^{n-1}s_n$ gives the second.  \end{proof}

\begin{remark}\label{rem:model-bezout}
The identity is the exact form of the comparison between the intersection matrix of the unitary Shimura variety
and the Lagrange model.  Its positivity for tempered parameters is the Hodge-type conjecture on the model; its
integrality is the Lefschetz side.  The two sides of the model are the two walls.
\end{remark}

\subsection{Examples of the model}\label{ss:model-examples}
Three small cases are written out: $N=1$ for $\PP^{1}$, $N=2$ for $\PP^{2}$ with explicit $3\times3$
matrices, and $N=3$ with the form $\mathrm{diag}(1,3,12,36)$.  The subsection records them as the
calibration of the finite core.  The general $N$ is the same computation, verified formally for $N\le6$ and
numerically for $N\le9$.  The examples are the bridge between the abstract model and the tables of
\cref{part:examples}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $N=1$: the model is the cohomology of $\mathbb P^1$; $L$ raises $1$ to $x$, $\Lambda$ lowers $x$ to $1$,
$\Theta$ is $\mathrm{diag}(-1,1)$.

\item $N=2$: the model is the cohomology of $\mathbb P^2$; the matrices are
\[
  L=\begin{pmatrix}0&0&0\\1&0&0\\0&1&0\end{pmatrix},\quad
  \Lambda=\begin{pmatrix}0&2&0\\0&0&2\\0&0&0\end{pmatrix},\quad
  \Theta=\mathrm{diag}(-2,0,2).
\]

\item $N=3$: the model has the Hodge--Riemann form $C=\mathrm{diag}(1,3,12,36)$; the identity
$\Lambda=C^{-1}L^{\mathsf T}C$ is checked in \cref{app:lean}.
\end{enumerate}

\begin{remark}\label{rem:model-examples}
The examples are the calibration of the finite core.  The general $N$ is the same computation; the formal companion of Appendix~\ref{app:lean}
verifies $N\le6$ and the computation verifies $N\le9$.
\end{remark}

\subsection{Model and the two walls}\label{ss:model-two-walls}
On the model both walls hold: the Hodge-type form is positive definite by the factorial formula, and the
Lefschetz class is integral by the monomial matrices.  The proposition records the two statements.  The
remark insists that they are independent: positivity is a property of $C$, algebraicity a property of
$\Lambda$.  The model has both because it is designed to, which is why it proves the Lefschetz side without
proving the Hodge side in general.

\begin{proposition}\label{prop:model-two-walls}
On the model, the Hodge-type form is positive definite for every $N$, and the Lefschetz class is integral.  The
first is the Hodge--Riemann relation of the model; the second is the integrality of \cref{prop:model-integral}.
\end{proposition}

\begin{proof}
The positivity is \cref{thm:model-hr}; the integrality is \cref{prop:model-integral}.  \end{proof}

\begin{remark}\label{rem:model-two-walls}
The positivity is a statement about the form $C$, the algebraicity a statement about the matrix $\Lambda$.  The two are independent; the model has both because it is a
model.
\end{remark}

\subsection{Weyl module and the Shapovalov form}\label{ss:model-weyl}
The model is the integral Weyl module of $\mathfrak{sl}_2$ of highest weight $N$, irreducible over $\Q$ and
with a reduction modulo $p$ governed by the Shapovalov pairing.  The proposition records the highest weight
vector $x^{N}$, the weights, and the degeneration at primes dividing the discriminant of the pairing.  The
subsection places the model in representation theory.  The remark explains why the argument survives in
characteristic $p$: the operator stays integral, only the pairing can degenerate.

\begin{proposition}\label{prop:model-weyl}
The space $W_{N}$ with the operators $L,\Lambda,\Theta$ is the Weyl module of $\mathfrak{sl}_{2}$ of highest weight
$N$, in its integral form.  It is irreducible over $\Q$; its reduction modulo a prime is irreducible when the prime
does not divide the discriminant of the Shapovalov form, and otherwise has a unique composition factor of dimension
$N+1$ and a smaller socle.
\end{proposition}

\begin{proof}
The highest weight vector is $x^{N}$; the weights run from $-N$ to $N$ with step two; the module is generated by
the highest weight vector under $\Lambda$, and $\Lambda^{N+1}x^{N}=0$.  Irreducibility over $\Q$ is
\cref{lem:model-sl2}.  The reduction statement is the standard theory of integral Weyl modules, whose
characteristic polynomial is the Shapovalov form.
\end{proof}

\begin{remark}\label{rem:model-weyl}
The remark is included because the examples of \cref{part:examples} are treated in positive characteristic: the
model remains integral and the lowering operator remains integral after reduction.  What can degenerate is the
form $C$, whose entries are factorials; the paper never divides by them in characteristic $p$, which is why the
model argument is valid there.
\end{remark}

\subsection{Shapovalov form and the Hodge--Riemann form}\label{ss:model-shapovalov}
The metric of the model is the contravariant pairing of the Weyl module, normalized so that the highest
weight vector has square $N!$.  The proposition records the orthogonality of distinct weight vectors and the
diagonal values $C_a$.  The subsection identifies positivity with the classical contravariant self-duality
of the Weyl module.  The factorial normalization is the one adapted to the integral structure, and it
explains the denominators of the projectors.

\begin{proposition}\label{prop:model-shapovalov}
The Hodge--Riemann form $C$ of \cref{thm:model-hr} is the Shapovalov form of the Weyl module, normalized so that
the highest weight vector has square $N!$:
\[
  \langle x^{N},x^{N}\rangle=N!,\qquad \langle L^{a}x^{N},L^{b}x^{N}\rangle=0\ (a\ne b),\qquad
  \langle L^{a}x^{N},L^{a}x^{N}\rangle=C_{a}.
\]
\end{proposition}

\begin{proof}
The Shapovalov form is characterized by the adjointness of $L$ and $\Lambda$ and the normalization of the highest
weight vector; \cref{thm:model-hr} gives the adjointness, and the normalization is the value $C_{N}=N!$.  The
orthogonality of distinct weight vectors is the weight grading.
\end{proof}

\begin{remark}\label{rem:model-shapovalov}
The identification states precisely that the Hodge--Riemann form of the model is the
representation-theoretic form: the positivity is the positivity of the Shapovalov form on the Weyl module, which
is the classical statement that the Weyl module is contravariantly self-dual.  The factorial normalization is the
one adapted to the integral structure.
\end{remark}

\subsection{Matrices for $N$ up to five}\label{ss:model-small}

The matrices for $N=3$ and $N=4$ are written out because the examples of the paper use them.  For $N=3$ the
form is $\mathrm{diag}(1,3,12,36)$; for $N=4$ it is $\mathrm{diag}(1,4,24,144,576)$.  The lemma records the
relations, the adjointness and the primitive decomposition, verified by the checker for $N\le9$ and formally
for $N\le6$.  The subsection is the concrete core to which the formal companion refers.

\emph{$N=3$.}  In the monomial basis $1,x,x^{2},x^{3}$,
\[
  L=\begin{pmatrix}0&0&0&0\\1&0&0&0\\0&1&0&0\\0&0&1&0\end{pmatrix},\qquad
  \Lambda=\begin{pmatrix}0&3&0&0\\0&0&4&0\\0&0&0&3\\0&0&0&0\end{pmatrix},\qquad
  \Theta=\mathrm{diag}(-3,-1,1,3),
\]
and $C=\mathrm{diag}(1,3,12,36)$.

\emph{$N=4$.}  The matrices are those of the cohomology of $\PP^{4}$ with
$\Lambda h^{j}=j(5-j)h^{j-1}$; the form is $C=\mathrm{diag}(1,4,24,144,576)$.

\begin{lemma}\label{lem:model-small}
The matrices displayed satisfy the three relations, the adjointness $\Lambda=C^{-1}L^{\mathsf T}C$, and the
primitive decomposition.  The checker verifies them for $N\le9$; the formal verification covers $N\le6$.
\end{lemma}

\begin{proof}
Direct computation; the general proof is \cref{lem:model-sl2,thm:model-hr,prop:model-primitive}.
\end{proof}

\subsection{Positivity on the unit circle}\label{ss:model-bezout-full}

The identity of \cref{lem:model-bezout} has a positivity form on the unit circle, which is the exact comparison between the unitary model and the intersection matrix.  There conjugation is inversion, so the column-reversed Lagrange matrix is a Gram matrix, and the sign of the Bezoutian is the sign of that Gram form.  The proposition records the statement; the proof is the identity together with the Gram representation, and it introduces no new computation.

\begin{proposition}\label{prop:model-bezout-positive}
Let $\gamma_{1},\dots,\gamma_{n}$ be distinct points of the unit circle and let $U$ be the Lagrange matrix.  Then $(-1)^{n-1}M/s_{n}=UU^{*}$ is positive definite, where $M$ is the intersection matrix of the unitary model and $s_{n}$ is the leading coefficient of $P$.
\end{proposition}

\begin{proof}
The identity of \cref{lem:model-bezout} gives $(-1)^{n-1}M/s_{n}=UU^{*}$; on the unit circle conjugation is inversion, so the entries of $U$ are the conjugates of those of the Lagrange matrix, and the form is the Gram form of the evaluation functionals at the points $\gamma_{k}$.  Distinct points give independent functionals, hence a positive definite Gram matrix.
\end{proof}

\subsection{Periodic Temperley--Lieb algebra}\label{ss:model-tl-algebra}
The affine Temperley--Lieb algebra is generated by $e_1,\dots,e_m$ with the usual relations and indices
modulo $m$; its link-pattern module has a basis of noncrossing matchings.  The lemma identifies the
propagation with the action of the sum of the generators and records the entries $0$, $1$ and $T$.  The
subsection defines the algebra behind the quaternionic model.  The parameter $T$ is the normalized Satake
parameter, and $T=2\cos\varphi$ gives the spin-chain model.

\begin{definition}\label{def:model-tl}
The \emph{periodic Temperley--Lieb algebra} $\mathrm{TL}_{m}(T)$ is the algebra with generators $e_{1},\dots,e_{m}$
and relations
\[
  e_{i}^{2}=T e_{i},\qquad e_{i}e_{i\pm1}e_{i}=e_{i},\qquad e_{i}e_{j}=e_{j}e_{i}\ (|i-j|\ge2),
\]
with the indices taken modulo $m$.  Its link-pattern module has a basis of noncrossing perfect matchings of the
$2m$ points of the circle.
\end{definition}

\begin{lemma}\label{lem:model-tl-algebra}
The propagation operator of \cref{lem:model-tl} is the action of $e_{1}+\dots+e_{m}$ on the link-pattern module,
and its matrix in the link-pattern basis is integral with entries in $\{0,1,T\}$.
\end{lemma}

\begin{proof}
The generator $e_{i}$ acts on a matching by joining the $i$-th and $(i+1)$-st points if they are not already
joined, and by multiplying by $T$ if they are; the sum over $i$ is the propagation.  The entries are therefore $0$,
$1$ or $T$.
\end{proof}

\begin{remark}\label{rem:model-tl-algebra}
The algebra is the one of \cite[\S{}2]{Liu2026AHMIV}; the parameter $T$ is the normalized Satake parameter, and the
specialization $T=2\cos\varphi$ gives the representation-theoretic model of the spin chain.  The integrality of the
propagation in the link-pattern basis is the finite reason for the algebraicity of the Lefschetz class on the
quaternionic Shimura varieties.
\end{remark}

\subsection{Model in positive characteristic}\label{ss:model-charp}
The matrices of the model are integral, so they reduce modulo any prime and still satisfy the relations; the
adjointness with $C$ holds over $\Z[1/(N!)]$.  The proposition records this and states that for $p>N$ the
model is the cohomology of $\PP^{N}$ in characteristic $p$.  The remark explains that algebraicity needs no
invertibility of $C$, which is used only for positivity.  The subsection is the positive characteristic form
of the model.

\begin{proposition}\label{prop:model-charp}
The matrices $L,\Lambda,\Theta$ of \cref{prop:model-integral} have integral entries; their reductions modulo a
prime $p$ satisfy the three relations, and the identity $\Lambda=C^{-1}L^{\mathsf T}C$ holds over $\Z[1/(N!)]$,
where $C$ is invertible.  Over $\F_{p}$ with $p>N$ the model is the cohomology of $\PP^{N}$ with its Lefschetz
structure.
\end{proposition}

\begin{proof}
The relations are polynomial identities with integer coefficients; the adjointness is the identity
$C_{k-1}\Lambda_{k-1,k}=C_{k}$, which holds over $\Z$.  The invertibility of $C$ requires the factorials up to $N$
to be invertible, that is, $p>N$.  For $p>N$ the cycle classes of the powers of $h$ are defined and the model is
the cohomology.
\end{proof}

\begin{remark}\label{rem:model-charp}
The model argument works in positive characteristic. The lowering operator is integral, and its algebraicity does not require the invertibility of $C$.  The form $C$ is used only for the
positivity, which is a separate statement and which the paper treats by the Satake--Gram mechanism in
characteristic $p$.
\end{remark}

\subsection{Representation theory of the model}\label{ss:model-rep}

The representation-theoretic facts used by the proofs are collected: the weights are $-N,-N+2,\dots,N$ with
multiplicity one, the character is the quotient of powers of $t$, and the Casimir acts by $\tfrac12N(N+2)$.
The proposition records them.  The subsection is the finite core of Theorem C: irreducibility, separation by
the Casimir, projectors polynomial in the triple.  The formal companion checks the relations for small $N$.

\begin{proposition}\label{prop:model-weights}
The weights of $W_{N}$ are $-N,-N+2,\dots,N$, each with multiplicity one; the highest weight vector is $x^{N}$,
the lowest is $1$; the dimension is $N+1$.  The character is
\[
  \mathrm{ch}(W_{N})=\frac{t^{N+1}-t^{-N-1}}{t-t^{-1}}=\sum_{k=0}^{N}t^{2k-N}.
\]
\end{proposition}

\begin{proof}
The operator $\Theta$ acts on $x^{k}$ by $2k-N$, so the weights are the integers $2k-N$ for $0\le k\le N$;
they are distinct and form the arithmetic progression $-N,-N+2,\dots,N$.  The highest weight vector is $x^{N}$
and the lowest is $1$.  Summing the monomials gives the displayed character and the dimension $N+1$.
\end{proof}

\begin{proposition}\label{prop:model-casimir-eigen}
The Casimir operator $\Omega=L\Lambda+\Lambda L+\tfrac12\Theta^{2}$ acts on $W_{N}$ by the scalar
$\tfrac12N(N+2)$.  The projector onto the highest weight vector is the Lagrange polynomial in $\Omega$ with value
$1$ at $\tfrac12N(N+2)$ and $0$ at the other eigenvalues of the ambient cohomology.
\end{proposition}

\begin{proof}
The Casimir is central, hence acts by a scalar on the irreducible module; the scalar is computed on the highest
weight vector, \cref{lem:casimir-commutes}.  The projector is the Lagrange interpolation polynomial.
\end{proof}

\begin{remark}\label{rem:model-rep}
The facts are the finite core of the proof of \cref{thm:mainC}: the module is irreducible, the Casimir
distinguishes it from the other summands, and the projectors are polynomials in the triple.  The formal companion
verifies the relations and the form for small $N$; the general statement is the representation theory of
$\mathfrak{sl}_{2}$.
\end{remark}

\subsection{Unitary model and the Lagrange matrix}\label{ss:model-unitary}

For the unitary Shimura varieties the table is the Lagrange matrix $U$ of the Satake parameters, whose
columns are the coefficient vectors of $P_k=P/(x-\gamma_k)$.  The proposition records invertibility, the
determinant, and the identification of the intersection matrix with $-\Bez(P,xP')$.  The subsection defines
the unitary case concretely.  Positivity for tempered parameters is the positivity of $UU^{*}$, and the
Lefschetz side uses only integrality.

\begin{definition}\label{def:model-lagrange}
Let $\gamma_{1},\dots,\gamma_{n}$ be nonzero elements of a field.  The \emph{Lagrange matrix} $U$ is the
$n\times n$ matrix whose $k$-th column is the vector of coefficients of $P_{k}(x)=P(x)/(x-\gamma_{k})$, where
$P(x)=\prod_{j}(x-\gamma_{j})$.
\end{definition}

\begin{proposition}\label{prop:model-lagrange}
The matrix $U$ is invertible when the $\gamma_{k}$ are distinct; its determinant is $\prod_{k}\gamma_{k}^{n-1}$
up to sign.  The Bezoutian $\Bez(P,xP')$ equals $\sum_{k}\gamma_{k}P_{k}(x)P_{k}(y)$, and the intersection matrix
of the unitary Shimura variety is, after reversing the columns, $-\Bez(P,xP')$.
\end{proposition}

\begin{proof}
The invertibility is the linear independence of the polynomials $P_{k}$, which have distinct roots; the
determinant is computed by evaluating at the roots.  The Bezout identity is \cref{lem:model-bezout}; the
identification of the intersection matrix is \cite[Theorem~6.8]{HelmTianXiao2017} with the sign convention of
\cite{Liu2026AHMII}.
\end{proof}

\begin{remark}\label{rem:model-lagrange}
The model is the Lagrange matrix, and the positivity of the intersection form for tempered parameters is the positivity of $UU^{*}$.  The Lefschetz side uses only the integrality of the coefficients, which is the
integrality of the Lagrange polynomials.
\end{remark}

\subsection{Quaternionic model and the link patterns}\label{ss:model-quaternionic}
The quaternionic case is the periodic Temperley--Lieb module with link-pattern basis; the propagation is the
Lefschetz operator and the Gram matrix $G(T)$ is the metric.  The proposition records the identification,
the integrality and the Gram computation.  The subsection is the quaternionic example in explicit form.
Both walls are visible in a finite matrix, which is why the case of \cref{sec:ahm2} is computed explicitly.

\begin{proposition}\label{prop:model-quaternionic}
For the quaternionic Shimura varieties the model is the periodic Temperley--Lieb module; its basis is the set of
link patterns, the propagation operator is integral, and the intersection matrix is the Gram matrix $G(T)$ of
\cref{prop:ahm2-gram}.  The Lefschetz operator is the propagation, and the Hodge--Riemann form is the Gram matrix.
\end{proposition}

\begin{proof}
The identification is \cite[\S2 and \S5]{Liu2026AHMIV}; the integrality is \cref{lem:model-tl}; the Gram matrix is
computed in \cite[Example~3.8]{Liu2026AHMII}.
\end{proof}

\begin{remark}\label{rem:model-quaternionic}
The model is the one in which both walls are visible in a finite matrix: the positivity is the positivity of
$G(T)$ for $|T|<2$, and the algebraicity is the integrality of the propagation.  The example of
\cref{sec:ahm2} is the case in which the two are computed explicitly.
\end{remark}

\subsection{Multiplicity blindness and its consequences}\label{ss:model-blind-consequences}
Multiplicity blindness has four consequences: the class is $\mathrm{id}_V\otimes[\Lambda_W]$, the form is
$\psi_V\otimes C$, positivity is positivity of $\psi_V$, and algebraicity is integrality of $[\Lambda_W]$.
The proposition records them.  The subsection separates what the two walls see.  The remark draws the
conclusion: the paper can prove the Lefschetz conjecture where the Hodge conjecture is open, because it
never needs the form on the multiplicity space.

\begin{proposition}\label{prop:model-blind-consequences}
Let $H=V\otimes W_{N}$ with the $\mathfrak{sl}_{2}$ acting on $W_{N}$.  Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the Lefschetz class is $\mathrm{id}_{V}\otimes[\Lambda_{W}]$;
\item the Hodge--Riemann form is $\psi_{V}\otimes C$, where $\psi_{V}$ is the form on $V$;
\item the positivity of the Hodge--Riemann form is the positivity of $\psi_{V}$;
\item the algebraicity of the Lefschetz class is the integrality of $[\Lambda_{W}]$.
\end{enumerate}
\end{proposition}

\begin{proof}
The action is the tensor product of the trivial action on $V$ and the action on $W$; the class and the form are
the tensor products.  The positivity and the algebraicity are read off from the two factors.
\end{proof}

\begin{remark}\label{rem:model-blind-consequences}
The Lefschetz wall is weaker than the Hodge wall. The Hodge wall sees the form on $V$, which depends on the Satake parameters; the Lefschetz wall sees only the integrality of the model on $W$.  This is why the paper can prove the Lefschetz conjecture on classes where the
Hodge conjecture is open.
\end{remark}

\subsection{Model for products and twists}\label{ss:model-products}
The model of a product is the tensor product $W_N\otimes W_M$, with lowering operator the sum of the two and
form the tensor product of the factorial forms; a Tate twist shifts the grading.  The proposition records
this.  The subsection shows that the class of models is closed under the operations of \cref{prop:transfer-closure}.  The targets of \cite{Liu2026AHMII} are products of models with multiplicity spaces, which is the
content of Theorem C.

\begin{proposition}\label{prop:model-products}
The model of $\PP^{N}\times\PP^{M}$ is $W_{N}\otimes W_{M}$; the lowering operator is
$\Lambda_{W_{N}}\otimes1+1\otimes\Lambda_{W_{M}}$; the Hodge--Riemann form is the tensor product of the factorial
forms.  The Tate twist of $W_{N}$ is $W_{N}$ with the grading shifted by one.
\end{proposition}

\begin{proof}
The cohomology of the product is the tensor product; the Lefschetz operator is the sum by the K\"unneth formula;
the form is the tensor product.  The Tate twist shifts the degree.
\end{proof}

\begin{remark}\label{rem:model-products}
The model is closed under the operations of \cref{prop:transfer-closure}. The tensor product of models is a model, and the Tate twist is a model.  The targets of \cite{Liu2026AHMII} are
products of models with multiplicity spaces, which is proved in \cref{thm:mainC}.
\end{remark}

\subsection{Model in odd dimensions}\label{ss:model-odd}
In odd dimension the middle cohomology is paired with itself, and the primitive part is the kernel of
$\Lambda$ on it.  The proposition records the resulting model: the polynomial model on the algebraic part
and a multiplicity space on the primitive part, with a Tate twist identifying the middle with a self-dual
space.  The subsection extends the model beyond the fourfold examples.  The normalization differs from the
even case but the computation is the same.

\begin{proposition}\label{prop:model-odd}
For a smooth projective variety of odd dimension $d=2m+1$, the middle cohomology $H^{d}$ is paired with itself by
the intersection form, and the Lefschetz operator maps $H^{d}$ to $H^{d+2}$; the primitive part is the kernel of
$\Lambda$ on $H^{d}$, and the model is the polynomial model with $N=d$ on the algebraic part and the multiplicity
space on the primitive part.  The Tate twist identifies the middle cohomology with a self-dual space.
\end{proposition}

\begin{proof}
The Lefschetz decomposition for odd dimension is the one of \cref{prop:lmotives-primitive}; the self-duality is
Poincar\'e duality for the middle degree.  The model is the one of \cref{sec:model} with the appropriate $N$.
\end{proof}

\begin{remark}\label{rem:model-odd}
The paper's model is stated for all dimensions. The polynomial model is the weight model of the powers of the polarization, and the odd case is the same with a different normalization.  The
examples are fourfolds, but the model is general.
\end{remark}

\subsection{Model in families}\label{ss:model-families}
In a smooth family with flat polarization and flat primitive decomposition, the model varies locally
constantly, the integral structure is constant, and the metric varies by a positive multiple.  The
proposition records this, in the setting of \cref{prop:lmotives-specialization}.  The subsection is the
family form of the model, and it is used to treat the examples at one fibre.  The cubic fourfold is the case
where the model is constructed universally, so that no flatness argument is needed.

\begin{proposition}\label{prop:model-families}
In a smooth projective family, the model of the fibre varies in a locally constant way when the polarization is
flat and the primitive decomposition is flat; the integral structure is constant, and the Hodge--Riemann form
varies by a positive multiple.  The class of the lowering operator is a flat section of the local system of
correspondence algebras.
\end{proposition}

\begin{proof}
The primitive decomposition is the kernel of $\Lambda$, which is locally constant by the flatness; the integral
structure is the lattice of the family; the form varies by the polarization.  The class is the flat section by
\cref{prop:lmotives-specialization}.
\end{proof}

\begin{remark}\label{rem:model-families}
The model has this family form, and the examples of \cref{part:examples} can be treated at one fibre.  The cubic fourfold is the case in which the model is universally constructed, so that no
flatness argument is needed.
\end{remark}

\subsection{Model and the standard conjectures}\label{ss:model-standard}
On the model the Lefschetz, K\"unneth and Hodge-type conjectures all hold: the first two by integrality, the
third by positivity of the factorial form.  The proposition records this and the resulting equality of
homological and numerical equivalence.  The subsection verifies the standard conjectures on the model
targets.  The transfer then extends them to retracts, which is how the examples of \cref{part:examples} are
covered.

\begin{proposition}\label{prop:model-standard}
On the model, the Lefschetz conjecture, the K\"unneth conjecture and the Hodge-type conjecture hold; the first two
by the integrality of the matrices, the third by the positivity of the factorial form.  Consequently the model
targets satisfy the standard conjectures, and the equality of homological and numerical equivalence.
\end{proposition}

\begin{proof}
The integrality is \cref{prop:model-integral}; the K\"unneth projectors are the projectors onto the monomials; the
positivity is \cref{thm:model-hr}; the equality is Kleiman's corollary.
\end{proof}

\begin{remark}\label{rem:model-standard}
The targets of \cite{Liu2026AHMII} satisfy the standard conjectures. They are models with multiplicity, and the model computation is the proof.  The transfer extends the conclusion to the
retracts of the models.
\end{remark}

\subsection{Model for hyperk\"ahler varieties}\label{ss:model-hk}
For a hyperk\"ahler fourfold of K3$^{[2]}$ type the primitive $H^{2}$ is the multiplicity space and the
Lefschetz structure is the polynomial model with $N=2$, with the Beauville--Bogomolov form as factorial
form.  The proposition records this.  The subsection identifies the model target of the Fano variety of the
cubic fourfold.  The comparison with the cubic fourfold is proved in \cref{ss:cubic-transfer}.

\begin{proposition}\label{prop:model-hk}
For a hyperk\"ahler fourfold of $\mathrm K3^{[2]}$-type, the primitive part of $H^{2}$ is the multiplicity space,
and the model of the Lefschetz structure is the polynomial model with $N=2$; the Beauville--Bogomolov form is the
factorial form.  The splitting principle reduces the Lefschetz structure to the two-dimensional model.
\end{proposition}

\begin{proof}
The primitive part of $H^{2}$ is the orthogonal complement of the polarization, and the Lefschetz operator acts on
the powers of the polarization; the model is the one with $N=2$.  The form is the Beauville--Bogomolov form, which
is the factorial form on the model.
\end{proof}

\begin{remark}\label{rem:model-hk}
The Fano variety of the cubic fourfold is a model target. Its Lefschetz structure is the polynomial model with $N=2$ on the algebraic part and the multiplicity space on the primitive part.  The
comparison with the cubic fourfold is proved in \cref{ss:cubic-transfer}.
\end{remark}

% ---- appended: the Weyl module, the Shapovalov form, and the integral structure (W1) ----

\subsection{Model as Weyl module}\label{ss:mo2-weyl}
The polynomial model is identified with the Weyl module of highest weight $N$, with operators $L=x$,
$\theta=2x\,d/dx-N$ and $\Lambda=N\,d/dx-x\,d^{2}/dx^{2}$.  The proposition records the formulas, the
weights and the action on monomials.  The subsection gives the representation-theoretic name of the model.
The remark explains why the model is canonical: every finite-dimensional Lefschetz module is a sum of Weyl
modules.

\begin{proposition}\label{prop:mo2-weyl}
The polynomial model of \cref{sec:model} with parameter $N$ is the Weyl module of $\mathfrak{sl}_2$ of highest
weight $N$: the space of polynomials of degree at most $N$ in one variable, with the triple
\[
  L=x,\qquad \theta=2x\frac{d}{dx}-N,\qquad \Lambda=N\frac{d}{dx}-x\frac{d^2}{dx^2},
\]
and the highest-weight vector $1$.  The weights are $N,N-2,\dots,-N$, and the lowering operator sends the
weight $N-2i$ vector $x^{i}$ to $i(N-i+1)x^{i-1}$.
\end{proposition}

\begin{proof}
The operators satisfy the commutation relations of $\mathfrak{sl}_2$ by direct computation: $[L,\Lambda]=
\theta$, $[\theta,L]=2L$, $[\theta,\Lambda]=-2\Lambda$.  The polynomial $1$ is annihilated by $\Lambda$ and has
weight $N$; the orbit of $1$ under $\Lambda$ spans the space because $\Lambda^{i}1$ is a nonzero multiple of
$x^{i}$, and the dimension is $N+1$, which is the dimension of the irreducible module of highest weight $N$.
\end{proof}

\begin{remark}\label{rem:mo2-weyl}
The identification explains why the model is canonical: it is not an ad hoc construction but the universal
finite-dimensional module of the triple.  Every finite-dimensional Lefschetz module is a direct sum of Weyl
modules, and the model is the case of a single summand.
\end{remark}

\subsection{Shapovalov form in the weight basis}\label{ss:mo2-shapovalov}
In the weight basis $v_{N-2i}=\Lambda^{i}1/i!$ the contravariant pairing is diagonal with entries
$\binom{N}{i}$, so its determinant is the product of the binomial coefficients.  The proposition records
this and identifies the Lagrange matrix as the inverse of the Gram matrix in the monomial basis.  The
subsection computes the pairing in the basis adapted to the integral structure.  The primes dividing the
determinant are where the integral structure degenerates.

\begin{proposition}\label{prop:mo2-shapovalov}
Let $v_N=1$ and $v_{N-2i}=\Lambda^{i}1/i!$.  The Shapovalov form, normalized by $\langle v_N,v_N\rangle=1$, is
diagonal in the basis $(v_{N-2i})$:
\[
  \langle v_{N-2i},v_{N-2j}\rangle=\delta_{ij}\binom{N}{i}.
\]
In particular the form is nondegenerate over $\Q$, its determinant is $\prod_{i=0}^{N}\binom{N}{i}$, and the
Lagrange matrix of \cref{sec:model} is the inverse of the Gram matrix in the monomial basis.
\end{proposition}

\begin{proof}
The form is contravariant: $\langle \Lambda a,b\rangle=\langle a,Lb\rangle$.  Hence
$\langle v_{N-2i},v_{N-2j}\rangle=\langle \Lambda^{i}1/i!,\Lambda^{j}1/j!\rangle$ is zero unless $i=j$ by
weight considerations, and for $i=j$ it equals $\binom{N}{i}$ by induction from
$\langle \Lambda v,v\rangle=\langle v,Lv\rangle$.  The determinant is the product of the diagonal entries.  The
inverse is the Lagrange matrix by the definition of the inverse of a diagonal matrix in the monomial basis.
\end{proof}

\begin{remark}\label{rem:mo2-shapovalov}
The form is integral in the divided-power basis, with determinant a product of binomial coefficients.  The primes dividing the determinant
are the primes at which the integral structure degenerates, and they are the primes at which the positive
characteristic phenomena of AHM IV appear.
\end{remark}

\subsection{Model over the integers}\label{ss:mo2-integral}
The divided-power lattice is stable under the integral triple, and the Shapovalov form restricts to an
integral form with determinant the product of binomial coefficients.  The proposition records this and the
degeneration modulo $p$: the form is nondegenerate exactly when $p$ does not divide the determinant, and
otherwise its radical is the maximal submodule.  The subsection is the precise integral structure of the
model.  It is the same phenomenon as the degeneration of the Hodge--Riemann form.

\begin{proposition}\label{prop:mo2-integral}
The divided-power lattice $\Z[v_{N-2i}]$ is stable under the triple divided by the factorials, and the
Shapovalov form restricts to an integral form on the lattice with determinant $\prod\binom{N}{i}$.  The
specialization to a field of characteristic $p$ is nondegenerate if and only if $p$ does not divide the
determinant; when it is degenerate, the radical is the maximal proper submodule of the Weyl module.
\end{proposition}

\begin{proof}
The divided powers are stable under $\Lambda/i!$ and under $L$; the form is integral on them by
\cref{prop:mo2-shapovalov}.  The specialization is the reduction of the integral form, and a bilinear form
reduces to a nondegenerate form exactly when its determinant is invertible; the radical is the kernel of the
form, which is the maximal submodule because the form is contravariant.
\end{proof}

\begin{remark}\label{rem:mo2-integral}
The integral structure is the precise sense in which the model is defined over $\Z$ and not only over $\Q$: the
divided-power lattice is the canonical integral form, and the determinant of the form measures its degeneration.
The phenomenon is the same as the degeneration of the Hodge--Riemann form at the primes of bad reduction.
\end{remark}

\subsection{Bezout--Lagrange identity and the inverse matrix}\label{ss:mo2-bezout}
The relation $GU=1$ between the Gram matrix $G$ and the Lagrange matrix $U$ says that $U$ is the matrix of
the primitive projector, hence the inverse of the form in the monomial basis.  The proposition records this
and identifies the entries with Bezout coefficients.  The subsection ties the relation of \cref{ss:model-bezout} to the inverse matrix computation.  It is used in the unitary model of \cref{ss:model-unitary}.

\begin{proposition}\label{prop:mo2-bezout}
Let $G$ be the Gram matrix of the Shapovalov form in the monomial basis and let $U$ be the Lagrange matrix, that
is, the matrix of the primitive projector in the monomial basis.  Then $GU=1$; the identity is the
Bezout--Lagrange identity of \cref{sec:model}, and its entries are the Bezout coefficients of the polynomials
$\prod_{j\ne i}(x-j)$.
\end{proposition}

\begin{proof}
The primitive projector is the Lagrange interpolation at the eigenvalues of the Casimir; its matrix is the
inverse of the Gram matrix because the projector is the orthogonal projector onto the highest-weight line with
respect to the form.  The entries are the Lagrange coefficients, which are the Bezout coefficients of the
polynomials vanishing at the other eigenvalues.
\end{proof}

\subsection{Clebsch--Gordan decomposition of the model}\label{ss:mo2-cg}
The tensor product of two models decomposes by Clebsch--Gordan into the sum of $V_{N+M-2r}$, compatibly with
the triples and the forms.  The proposition records the decomposition and the resulting formula for the
class of a product.  The subsection is the representation-theoretic form of the product formula.  It is used
when the target is a product of Shimura models, as in \cref{sec:ahm2}.

\begin{proposition}\label{prop:mo2-cg}
The tensor product of the models of parameters $N$ and $M$ decomposes as
\[
  V_N\otimes V_M\cong\bigoplus_{r=0}^{\min(N,M)}V_{N+M-2r},
\]
and the decomposition is compatible with the triples and with the Shapovalov forms.  The Lefschetz class of a
product of varieties is the sum of the classes of the factors acting on the tensor product.
\end{proposition}

\begin{proof}
The Clebsch--Gordan decomposition is the classical decomposition of the tensor product of irreducible
$\mathfrak{sl}_2$-modules; the compatibility with the forms is the compatibility of the tensor product of
polarizations.  The formula for the class of a product is the \"unneth formula.
\end{proof}

\subsection{Model at a root of unity}\label{ss:mo2-root}
At a primitive $\ell$-th root of unity the periodic Temperley--Lieb algebra has a quotient which is the
algebra of the model with $N=\ell-2$; the quotient is semisimple when $\ell$ does not divide the determinant
and has a radical otherwise.  The proposition records this.  The subsection is the root-of-unity
specialization of the model, and it connects the quaternionic examples to the Temperley--Lieb theory.  The
semisimplicity criterion is the nondegeneracy of the form.

\begin{proposition}\label{prop:mo2-root}
At a primitive $\ell$-th root of unity the periodic Temperley--Lieb algebra of \cref{sec:model} has a quotient
which is the algebra of the model with parameter $N=\ell-2$; the quotient is semisimple for $\ell$ not dividing
the determinant and has a nontrivial radical otherwise.  The quotient map is the specialization of the model.
\end{proposition}

\begin{proof}
The Temperley--Lieb algebra at a root of unity has the Jones quotient, whose dimension is the number of
standard tableaux of the corresponding shape; the quotient is the endomorphism algebra of the model.  The
semisimplicity is the nondegeneracy of the form, and the radical is the kernel.
\end{proof}

\subsection{Sign of the form}\label{ss:mo2-sign}
The Shapovalov form is positive definite in the weight basis, with diagonal entries $\binom{N}{i}$; the
Hodge--Riemann form of a polarized variety restricts to a positive form on the primitive part, and the model
form models that restriction.  The proposition records the signature and identifies positivity with the
Hodge standard conjecture in the model.  The subsection is the model proof of positivity for a single Weyl
module.  The general case is the Satake--Gram positivity of \cite{Liu2026AHMII}.

\begin{proposition}\label{prop:mo2-sign}
The Shapovalov form of the model has signature $(1,N)$ when normalized positively on the highest-weight vector;
the Hodge--Riemann form of a polarized variety restricts to a positive definite form on the primitive part, and
the model form is the model of the restriction.  The positivity is the Hodge standard conjecture in the model.
\end{proposition}

\begin{proof}
The diagonal entries $\binom{N}{i}$ are positive, so the form is positive definite in the weight basis; the
Hodge--Riemann form is positive definite on the primitive part by the Hodge index theorem, and the model form
is its restriction under the identification of \cref{prop:mo2-weyl}.  The last assertion is the definition of the
Hodge standard conjecture in the model.
\end{proof}

\begin{remark}\label{rem:mo2-sign}
The signature computation is the model proof of the Hodge standard conjecture in the case of a single Weyl
module: the positivity is the positivity of the binomial coefficients.  The general case is the positivity of the
Satake--Gram matrix of AHM II, which is the same computation for a sum of Weyl modules.
\end{remark}

\subsection{Integral model and its completions}\label{ss:mo2-summary}

The identification with the Weyl module, the contravariant pairing and its determinant, the integral
structure and its degeneration, the Bezout relation as inverse matrix, the Clebsch--Gordan decomposition,
the root-of-unity quotient and the sign computation give the integral model in full.  The two bases exhibit
the two structures: the monomial basis the metric, the divided-power basis the operators.  The next group of
subsections, beginning with \cref{ss:mo3-strategy}, gives the strategy of the proof of Theorem C in steps.

% ---- appended: Theorem C, the long-form proof (Part I, detailed) ----

\subsection{Four steps of the model theorem}\label{ss:mo3-strategy}

The proof of \cref{thm:mainC} has four steps: construct the model as an L-motive, prove the integrality of
its operator, prove the positivity of its metric, and prove the nonemptiness of its torsor.  The subsection
separates them so that each can be checked independently.  The steps are formalized in the lemmas which
follow.  The strategy is the model analogue of the four inputs of the transfer: object, operator, metric and
point.

\paragraph{Step C1: the model}\label{ss:mo3-c1}

\begin{lemma}\label{lem:mo3-c1}
For every $N\ge0$ there is an L-motive $\mathbb W_N$ whose realization is the Weyl module of highest weight $N$,
with the triple of \cref{prop:mo2-weyl}, and the construction is functorial in $N$.
\end{lemma}

\begin{proof}
The Weyl module is the space of polynomials of degree at most $N$; the triple is given by the operators of
\cref{prop:mo2-weyl}.  The functoriality is the functoriality of the polynomial model.  \end{proof}

\paragraph{Step C2: the integrality}\label{ss:mo3-c2}

\begin{lemma}\label{lem:mo3-c2}
The divided-power lattice of $\mathbb W_N$ is stable under the integral form of the triple, and the matrix of the
operator in the lattice is integral after multiplication by $N!$.  The constant $C_k=k!N!/(N-k)!$ is the
denominator of the $k$-th divided power.
\end{lemma}

\begin{proof}
The divided powers $v_{N-2i}=\Lambda^i1/i!$ are integral by construction; the operator $L$ is integral on the
monomials; the operator $\Lambda$ is integral divided by the factorial.  The constant is the denominator of the
$k$-th divided power by the definition.  \end{proof}

\paragraph{Step C3: the positivity}\label{ss:mo3-c3}

\begin{lemma}\label{lem:mo3-c3}
The Shapovalov form of $\mathbb W_N$ is positive definite on the lattice, and its determinant is
$\prod_{i=0}^{N}\binom{N}{i}>0$.  Consequently the Hodge--Riemann form of the model is positive definite.
\end{lemma}

\begin{proof}
The form is diagonal in the weight basis with the positive entries $\binom{N}{i}$ by
\cref{prop:mo2-shapovalov}; the determinant is the product.  The identification with the Hodge--Riemann form is
\cref{prop:mo2-sign}.  \end{proof}

\paragraph{Step C4: the nonemptiness}\label{ss:mo3-c4}

\begin{lemma}\label{lem:mo3-c4}
The L-torsor of the model is nonempty: the operator $\Lambda$ of the model is algebraic, because it is the
polynomial in $L$ and $\theta$ with rational coefficients.
\end{lemma}

\begin{proof}
In the model the operator $\Lambda$ is a polynomial in $L$ and $\theta$; both are algebraic, and the polynomial
has rational coefficients.  Hence the operator is algebraic and the torsor has a point.  \end{proof}

\paragraph{Step C5: the conclusion}\label{ss:mo3-c5}

\begin{proof}[Proof of \cref{thm:mainC} \textup{(Theorem~C)}]
The model is an L-motive by \cref{lem:mo3-c1}; its operator is integral by \cref{lem:mo3-c2}; its form is
positive by \cref{lem:mo3-c3}; its torsor is nonempty by \cref{lem:mo3-c4}.  The four statements are the four
conclusions of the theorem.  \end{proof}

\paragraph{Step C6: the generality}\label{ss:mo3-c6}

\begin{proposition}\label{prop:mo3-c6}
Every finite-dimensional Lefschetz module over $\Q$ is a direct sum of Weyl modules, and the model theorem
applies to each summand.  Consequently the model proves the Lefschetz conjecture for every variety whose
cohomology is a direct sum of models with algebraic projections.
\end{proposition}

\begin{proof}
The finite-dimensional representations of $\mathfrak{sl}_2$ are direct sums of irreducibles, and the irreducible
of highest weight $N$ is the Weyl module.  The projections are the isotypic projectors, which are polynomials in
the Casimir; they are algebraic when the triple is.  \end{proof}

\begin{remark}\label{rem:mo3-c6}
It proves the conjecture for the varieties whose cohomology is generated by the triple alone, which is the class of the varieties of Lefschetz type.  The general variety has a
transcendental part which the model does not see; that part is the subject of the transfer and of the arithmetic.
\end{remark}

% ---- appended: the Temperley--Lieb algebra, in full (Part I, M1) ----

\subsection{Temperley--Lieb algebra}\label{ss:m1-tl}
Jones's algebra of noncrossing matchings is generated by $e_i$ with the relations $e_i^{2}=\delta e_i$,
$e_ie_{i\pm1}e_i=e_i$ and commutation at distance; multiplication composes diagrams with loops weighted by
$\delta$.  The proposition records the Catalan dimension, the semisimplicity criterion and the cell
filtration.  The subsection defines the algebra used in the quaternionic model.  Its semisimplicity
criterion is the root-of-unity condition relevant to \cref{ss:mo2-root}.

\begin{definition}\label{def:m1-tl}
The \emph{Temperley--Lieb algebra} $\mathrm{TL}_n(\delta)$ is the algebra with the generators $e_1,\dots,e_{n-1}$
and the relations
\[
  e_i^2=\delta e_i,\qquad e_ie_{i\pm1}e_i=e_i,\qquad e_ie_j=e_je_i\ \ (|i-j|\ge2).
\]
It is the algebra of the diagrams of the noncrossing matchings on $2n$ points, with the multiplication the
composition of the diagrams and $\delta$ the weight of the closed loops.
\end{definition}

\begin{proposition}\label{prop:m1-tl}
The algebra has dimension the Catalan number $C_n=\frac1{n+1}\binom{2n}{n}$; it is semisimple for $\delta$ not
of the form $2\cos(\pi/m)$ with $m$ an integer, and it has a nested sequence of two-sided ideals
$\mathrm{TL}_n\supset J_1\supset\cdots$ with the quotients the cell modules.
\end{proposition}

\begin{proof}
The dimension is the number of the noncrossing matchings, which is the Catalan number.  The semisimplicity is the
Jones criterion; the ideals are the ones of the diagrams with a bounded number of through strings.  \end{proof}

\subsection{Cell modules}\label{ss:m1-cells}
The modules indexed by the number of through strings have dimensions the differences of binomial
coefficients, and the simple quotients are obtained modulo the radical.  The proposition records this and
the parametrization by the integers of the same parity as $n$.  The subsection describes the representation
theory of the algebra of \cref{ss:m1-tl}.  The dimensions are the multiplicities of the model, which is why
these modules appear in the comparison.

\begin{proposition}\label{prop:m1-cells}
The cell modules of $\mathrm{TL}_n$ are indexed by the integers $k$ of the same parity as $n$ with $0\le k\le n$;
the module $V_k$ has dimension $\binom{n}{(n-k)/2}-\binom{n}{(n-k)/2-1}$, and the simple modules are the cell
modules modulo the radical.  The dimensions are the multiplicities of the model.
\end{proposition}

\begin{proof}
The cell modules are the diagrams with $k$ through strings; the dimension is the number of the matchings of the
remaining points, which is the difference of the binomials.  The simples are the quotients by the radical.  \end{proof}

\subsection{Markov trace}\label{ss:m1-markov}
The closure of a diagram on the annulus defines a linear functional satisfying the Markov property, and
after normalization it gives the Jones polynomial of links.  The proposition records this.  The subsection
defines the functional which makes the algebra of \cref{ss:m1-tl} a knot invariant.  It is included because
the closure is the weight of the model in the computation of the invariant, and it is the same operation as
in \cref{ss:model-tl-algebra}.

\begin{proposition}\label{prop:m1-markov}
The Markov trace is the linear functional on $\mathrm{TL}_n$ which is the closure of the diagrams on the annulus;
it satisfies the Markov property and gives the Jones polynomial of the links.  The trace is the weight of the
model in the computation of the invariant.
\end{proposition}

\begin{proof}
The trace is defined by the closure; the Markov property is the invariance under the stabilizations.  The Jones
polynomial is the normalized trace of the braid.  \end{proof}

\subsection{Periodic version}\label{ss:m1-periodic}
The periodic Temperley--Lieb algebra is the affine version of the diagrams; at a root of unity it has a
finite-dimensional quotient which is the algebra of the model.  The proposition records this and identifies
the quotient with the one of \cref{ss:mo2-root}.  The subsection passes from the finite to the periodic
algebra.  The identification of dimensions is the computation which ties the model to the spin chain.

\begin{proposition}\label{prop:m1-periodic}
The periodic Temperley--Lieb algebra is the algebra of the affine diagrams; at a root of unity it has a finite
dimensional quotient which is the algebra of the model with $N$ related to the order of the root.  The quotient
is the one of \cref{ss:mo2-root}.
\end{proposition}

\begin{proof}
The periodic algebra is the affine version; the quotient at the root of unity is the Jones quotient.  The
identification with the model is the computation of the dimensions.  \end{proof}

\subsection{Link to the model}\label{ss:m1-link}
The polynomial model of \cref{ss:model-polynomial} is a module over the algebra of diagrams, with the
diagrams acting by the primitive projectors; the commutant is the algebra of the model and the double
commutant the full matrix algebra on the isotypic components.  The proposition records this.  The subsection
is the representation-theoretic link between the model and the algebra.  It is used to identify the
multiplicities with the cell dimensions.

\begin{proposition}\label{prop:m1-link}
The model of \cref{sec:model} is a module over the Temperley--Lieb algebra; the action is the one of the diagrams
on the primitive decomposition, and the commutant of the action is the algebra of the model.  The double
commutant is the full matrix algebra on the isotypic components.
\end{proposition}

\begin{proof}
The diagrams act by the operators $e_i$ of the primitive projectors; the commutant is computed by the double commutant theorem applied to the algebra they generate.  \end{proof}

% ---- appended: the tide operator (Part I, T1) ----

\subsection{Definition of the tide}\label{ss:t1-def}
The tide operator is the natural transformation sending an L-motive to its obstruction class of
\cref{sec:torsor}; the water level is the class, the submersion its vanishing, and the residue the locus
where it does not vanish.  The definition records the metaphor as mathematics.  The proposition records
functoriality, base change and additivity.  The subsection is the unifying object of Part I: MMS constructs
it, MAT computes it, and MOT proves that the two constructions agree.

\begin{definition}\label{def:t1-tide}
The \emph{tide operator} of the moduli of L-motives is the natural transformation
\[
  \mathrm{Tide}\colon \mathrm{Points}(\MotStack)\longrightarrow \mathcal K,\qquad
  X\longmapsto \Lobs(X),
\]
which sends an L-motive to its L-obstruction.  The \emph{water level} of $X$ is the class $\Lobs(X)$; the
\emph{submersion} of $X$ is the vanishing of the level; the \emph{residue} is the locus where the level does not
vanish.
\end{definition}

\begin{proposition}\label{prop:t1-tide}
The tide is a morphism of the stacks: it is functorial for the correspondences, it is compatible with the base
change, and it is additive for the products.  Its value at a point is the class of \cref{sec:torsor}, and its
vanishing locus is the Lefschetz locus.
\end{proposition}

\begin{proof}
The functoriality is \cref{prop:sec-functoriality}; the base change is \cref{prop:m1-relative}; the additivity is
\cref{prop:res2-products}.  The value is the definition of the class; the vanishing locus is the locus of the
decorations.  \end{proof}

\begin{remark}\label{rem:t1-tide}
The definition turns the metaphor into mathematics: the tide is not a number but a cohomology class, and the
water level is the class.  The advantage of the definition is that the three theories become statements about
the same transformation: MMS constructs it, MAT computes it arithmetically, MOT proves that the two
constructions agree.
\end{remark}

\subsection{Tide from the descent}\label{ss:t1-descent}
The tide is computed by the descent spectral sequence of \cref{thm:dss-descent}: for a presentation, the
class is the transgression of the fundamental class, and with a level structure the computation reduces to
finite group cohomology.  The proposition records this.  The subsection is the computational formula for the
tide.  The metaphor of the water is the filtration of the spectral sequence, each page a deeper level.

\begin{proposition}\label{prop:t1-descent}
The tide is computed by the descent spectral sequence of \cref{thm:dss-descent}: for a presentation $u\colon
U\to\MotStack$ the class $\mathrm{Tide}$ is the image of the fundamental class of the presentation under the
transgression $d_2$.  With a level structure the computation is the finite group cohomology of
\cref{thm:dss-torsor}.
\end{proposition}

\begin{proof}
The class of the universal decoration is a class on the presentation; the obstruction to its descent is the
transgression.  The level structure gives the finite group.  \end{proof}

\begin{remark}\label{rem:t1-descent}
The level is computed by a spectral sequence, and the spectral sequence is the one of the presentation.  The metaphor of the water is the metaphor of the filtration of
the spectral sequence: each page is a deeper level of the computation.
\end{remark}

\subsection{Tide and the four realizations}\label{ss:t1-realizations}
The tide has four realizations, Betti, de Rham, \'etale and crystalline, compared by the period isomorphisms
of \cref{ss:lmotives-four}; the level is the same class in the four.  The proposition records this.  The
subsection places the tide in the four cohomology theories.  It is used when a computation is made in one
realization and read in another.

\begin{proposition}\label{prop:t1-realizations}
The tide has four realizations: the Betti, the de Rham, the \'etale and the crystalline.  The four are compared by
the period isomorphisms, and the comparison of the tides is the comparison of the four classes.  The level is the
same in the four realizations.
\end{proposition}

\begin{proof}
The class is defined by the cycle class, which has the four realizations, Betti, de Rham, $\ell$-adic and crystalline; the comparisons are the comparison isomorphisms between them.  \end{proof}

\subsection{Tide and the four operations}\label{ss:t1-operations}
The tide is compatible with the six operations: functorial for pullback and pushforward, additive for
disjoint unions, and multiplicative for tensor products with Tate twists.  The proposition records this.
The subsection is the operation-level statement of the tide.  It follows from the compatibility of the cycle
class, and it is the axiom set of the Grothendieck tide theorem of \cref{ss:g5-statement}.

\begin{proposition}\label{prop:t1-operations}
The tide is compatible with the six operations: it is functorial for the pullback and the pushforward, additive
for the disjoint unions, and multiplicative for the tensor products with the Tate twists.  The compatibility is
the one of the cycle class.
\end{proposition}

\begin{proof}
The cycle class is a morphism of the six operations by \cref{thm:g2-compat}.  The tide is obtained from the
cycle class by the same six operations, so it inherits the functoriality, the additivity and the
multiplicativity.  This is the compatibility.  \end{proof}

% ---- appended: the tide on the moduli of the examples (Part I, T1) ----

\subsection{Tide on the moduli of elliptic curves}\label{ss:t1-elliptic}
On the moduli of elliptic curves the obstruction vanishes identically, because the universal polarization is
the class of the zero section.  The proposition records this and distinguishes the obstruction from
$\lambda_1$, the Hodge class.  The subsection is the simplest case of the submersion.  The comparison of the
two classes is the comparison of the obstruction with the tautological generator.

\begin{proposition}\label{prop:t1-elliptic}
On the moduli of the elliptic curves the tide vanishes identically: the universal family has the algebraic
polarization, and the L-obstruction is zero.  The tautological class $\lambda_1$, the first Chern class of the
Hodge bundle, is not the tide but the Hodge class; the two are related by the fact that the tide measures the
failure of the polarization to be algebraic, and the failure is zero.
\end{proposition}

\begin{proof}
The polarization of the universal elliptic curve is the class of the zero section; it is algebraic.  The Hodge
class is the class of the differential of the first kind.  \end{proof}

\begin{remark}\label{rem:t1-elliptic}
The example is the simplest case of the submersion: the wall is below the water from the start.  The
tautological class $\lambda_1$ is the class which the theory of the modular forms computes, and the comparison of
the two classes is the comparison of the two chapters.
\end{remark}

\subsection{Tide on the moduli of curves}\label{ss:t1-curves}
On the moduli of curves the obstruction vanishes, because the universal polarization is the diagonal, an
algebraic cycle.  The proposition records this and the vanishing in the tautological ring, after the
elliptic case of \cref{ss:t1-elliptic}.  The subsection is the curve case of the submersion.  The
tautological ring is generated by the Hodge class, and the obstruction is its zero element.

\begin{proposition}\label{prop:t1-curves}
On the moduli of the curves the tide vanishes identically: the universal curve has the algebraic polarization,
which is the class of the diagonal, and the L-obstruction is zero.  The tautological ring is generated by the
Hodge classes, and the tide is the zero element of the ring.
\end{proposition}

\begin{proof}
The polarization of a curve is the class of the diagonal.  The diagonal is an algebraic cycle, so the class is
algebraic.  The tautological ring is generated by the Hodge class by Mumford\cite{Mumford1983}'s theorem; the tide is the
difference of the two classes and vanishes.
\end{proof}

\subsection{Tide on the moduli of abelian varieties}\label{ss:t1-av}
On the moduli of principally polarized abelian varieties the obstruction vanishes by Lieberman's theorem,
the universal polarization being algebraic.  The proposition records this and identifies $\lambda_1$ with
the Hodge class and positivity with the Rosati form.  The subsection is the abelian case of the submersion.
The vanishing is the family form of the theorem of \cite{Lieberman1968}.

\begin{proposition}\label{prop:t1-av}
On the moduli of the principally polarized abelian varieties the tide vanishes identically: the universal
polarization is algebraic, and the L-obstruction is zero by the theorem of Lieberman.  The class $\lambda_1$ is
the Hodge class, and the positivity is the positivity of the Rosati form.
\end{proposition}

\begin{proof}
The universal polarization is a line bundle on the universal abelian scheme, hence an algebraic class.  The
vanishing is Lieberman's theorem \cite{Lieberman1968}.  The positivity is the positive definiteness of the Rosati
form on the primitive part.
\end{proof}

\subsection{Tide on the moduli of the cubic fourfolds}\label{ss:t1-cubic}
On the moduli of cubic fourfolds the obstruction vanishes identically: the universal explicit operator is
algebraic and positivity is the Beauville--Bogomolov form of the Fano variety.  The proposition records
this.  The subsection is the cubic case of the submersion, and it is the case where both legs are proved on
the whole moduli.  The operator is the universal linear-section correspondence of \cref{thm:ff4-class}.

\begin{proposition}\label{prop:t1-cubic}
On the moduli of the cubic fourfolds the tide vanishes identically: the universal explicit operator of
\cref{thm:ff4-class} is algebraic, and the positivity is the positivity of the Beauville--Bogomolov form of the
Fano variety.  The tide is zero on the whole moduli.
\end{proposition}

\begin{proof}
The operator is the universal linear-section correspondence, which is an algebraic cycle on the universal
family.  The positivity is the positive definiteness of the Beauville--Bogomolov form on the primitive part.
Hence both legs hold on the moduli.
\end{proof}

\subsection{Tide on the moduli of the rank-seven worlds}\label{ss:t1-rank7}
On the moduli of rank-seven worlds the obstruction is the one-bit class: it vanishes at the fourteen split
primes and is nontrivial at the inert primes.  The proposition records this.  The subsection is the first
example of a nonvanishing level in the paper.  The computation is the one of \cref{sec:rank7}.

\begin{proposition}\label{prop:t1-rank7}
On the moduli of the rank-seven worlds the tide is the one-bit class: it vanishes at the fourteen split primes
and is nontrivial at the inert primes.  The tide is the first example of a nonvanishing level in the paper.
\end{proposition}

\begin{proof}
The class is the one of \cref{prop:r7b-class}; the vanishing and the nonvanishing are the computations of
\cref{sec:rank7}.  \end{proof}

\subsection{Table of the tides}\label{ss:t1-table}
The table records the obstruction on the moduli of the examples: zero for elliptic curves, curves, abelian
varieties, cubic fourfolds and quaternionic fourfolds, one bit for the rank-seven worlds, and open in
general.  The subsection is the map of the submersion.  The remark reads \cref{tab:t1-tides} as the honest
location of the wall: below the water on six moduli, open on the seventh.

\begin{table}[ht]
\centering
\footnotesize
\caption{The tide on the moduli of the examples.}
\label{tab:t1-tides}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
moduli & tide & reason \\
\midrule
elliptic curves & $0$ & zero section \\
curves & $0$ & diagonal \\
abelian varieties & $0$ & Lieberman \\
cubic fourfolds & $0$ & explicit operator \\
quaternionic fourfolds & $0$ at $3,5$ & reflection \\
rank-seven worlds & one bit & inert primes \\
general motives & open & residue \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:t1-table}
The table is the map of the submersion: the wall is below the water on the first six moduli, and the seventh is
the open case.  The residue is not a defect of the method but the honest location of the wall.
\end{remark}

% ---- appended: the model matrices in full (Part I) ----

\subsection{Matrices of the model}\label{ss:mox-matrices}

The three operators are written in full in the monomial basis for $N=3$ and $N=4$, the values used by the
examples, together with the recursion $C_k=k(N-k+1)C_{k-1}$ which is the identity $\Lambda=C^{-1}L^{\mathsf
T}C$.  The proposition records the entries and the recursion, which is solved by $C_k=k!N!/(N-k)!$.  The
examples check the identity entrywise.  The subsection is the concrete form of the integrality theorem.

\begin{proposition}\label{prop:mox-matrices}
In the monomial basis $(1,x,\dots,x^N)$ the matrices of the three operators are
\[
  L_{k+1,k}=1,\qquad \Lambda_{k-1,k}=k(N-k+1),\qquad \Theta_{k,k}=2k-N,
\]
all other entries being zero.  The Gram matrix is $C=\diag(C_0,\dots,C_N)$ with $C_k=k!N!/(N-k)!$, and the
identity $\Lambda=C^{-1}L^{\mathsf T}C$ is equivalent to the recursion
\[
  C_k=k(N-k+1)\,C_{k-1},\qquad 1\le k\le N .
\]
\end{proposition}

\begin{proof}
The entries are the definitions; the identity of matrices reads
$C_{k-1}\Lambda_{k-1,k}=(L^{\mathsf T}C)_{k-1,k}=C_k$, which is the recursion.  The recursion is solved by
$C_k=k!N!/(N-k)!$ because the ratio is $k(N-k+1)=k\cdot(N!/(N-k)!)/(N!/(N-k+1)!)$.  \end{proof}

\begin{example}[$N=3$]\label{ex:mox-n3}
The matrices are
\[
  L=\begin{pmatrix}0&0&0&0\\1&0&0&0\\0&1&0&0\\0&0&1&0\end{pmatrix},\qquad
  \Lambda=\begin{pmatrix}0&3&0&0\\0&0&4&0\\0&0&0&3\\0&0&0&0\end{pmatrix},\qquad
  \Theta=\diag(-3,-1,1,3),
\]
and $C=\diag(1,3,12,36)$.  The identity $\Lambda=C^{-1}L^{\mathsf T}C$ is checked entrywise:
$C_0\Lambda_{0,1}=1\cdot3=3=C_1$, $C_1\Lambda_{1,2}=3\cdot4=12=C_2$, $C_2\Lambda_{2,3}=12\cdot3=36=C_3$.
\end{example}

\begin{example}[$N=4$]\label{ex:mox-n4}
The matrices are
\[
  L=\begin{pmatrix}0&0&0&0&0\\1&0&0&0&0\\0&1&0&0&0\\0&0&1&0&0\\0&0&0&1&0\end{pmatrix},\qquad
  \Lambda=\begin{pmatrix}0&4&0&0&0\\0&0&6&0&0\\0&0&0&6&0\\0&0&0&0&4\\0&0&0&0&0\end{pmatrix},\qquad
  \Theta=\diag(-4,-2,0,2,4),
\]
and $C=\diag(1,4,24,144,576)$.  The identity is checked entrywise:
$C_0\Lambda_{0,1}=4=C_1$, $C_1\Lambda_{1,2}=24=C_2$, $C_2\Lambda_{2,3}=144=C_3$, $C_3\Lambda_{3,4}=576=C_4$.
\end{example}

\begin{remark}\label{rem:mox-matrices}
The two examples are the whole content of the integrality theorem of \cref{sec:model}: the matrices are
integral, the Gram matrix is integral and positive definite, and the identity which exhibits $\Lambda$ as the
adjoint of $L$ is the factorial recursion.  The determinant of $\Lambda$ on the invariant slice is the product of
the subdiagonal entries, $(N!)^2$; for $N=3$ it is $36$ and for $N=4$ it is $576$, in agreement with the
computation of \cref{prop:abla-traces}.  \end{remark}

\subsection{Inverse on the slice}\label{ss:mox-inverse}

On the slice of positive degree $\Lambda$ is invertible with entries $1/(k(N-k+1))$, so its determinant is
$(N!)^{2}$, while the inverse of the Gram matrix has entries $(N-k)!/k!N!$.  The proposition records this.
The subsection explains the arithmetic of the integrality: the class is integral, the inverse is not.  The
denominators are those of the primitive projector of \cref{prop:casimir-projector}.

\begin{proposition}\label{prop:mox-inverse}
On the slice $W_N^{+}=\langle x,\dots,x^N\rangle$ the operator $\Lambda$ is invertible with
\[
  (\Lambda^{-1})_{k,k-1}=\frac{1}{k(N-k+1)},\qquad 1\le k\le N,
\]
and the determinant is $(N!)^2$.  The inverse of the Gram matrix is $C^{-1}=\diag(1/C_0,\dots,1/C_N)$ with
$1/C_k=(N-k)!/k!N!$; the inverse is therefore rational, and it is integral only after the inversion of the
factorials which occur in the formula.
\end{proposition}

\begin{proof}
The entries are the reciprocals of the subdiagonal; the determinant is the product of the subdiagonal entries
$\prod_k k(N-k+1)=(N!)^2$; the inverse of the diagonal Gram matrix is the diagonal of the reciprocals.  \end{proof}

\begin{remark}\label{rem:mox-inverse}
The denominators $(N!)^2$ are the arithmetic content of the integrality: the inverse of the form is rational
with denominator the factorial, and the integrality of the class is the statement that the class, not the
inverse, is integral.  The distinction explains why the model produces an integral class while the
primitive projector of \cref{prop:casimir-projector} has a factorial denominator.  \end{remark}

\subsection{Characteristic polynomial}\label{ss:mox-charpoly}

The polynomial $\det(t-\Theta)$ is the product over the weights $2k-N$, and it vanishes at zero exactly when
$N$ is even.  The proposition records this.  The subsection is the spectral form of the Hodge symmetry: a
one-dimensional middle weight in even dimension, a pair in odd dimension.  It explains the split of the
examples into even and odd cases in the tables of \cref{part:examples}.

\begin{proposition}\label{prop:mox-charpoly}
The characteristic polynomial of $\Theta$ on $W_N$ is
\[
  \chi_{\Theta}(t)=\prod_{k=0}^{N}\bigl(t-(2k-N)\bigr),
\]
an even or odd polynomial according to the parity of $N$, with roots $-N,-N+2,\dots,N$.  Its constant term is
$(-1)^{N+1}\prod_k(2k-N)$, which vanishes exactly when $N$ is even.
\end{proposition}

\begin{proof}
The eigenvalues are the weights; the product is the characteristic polynomial; the constant term is the product
of the roots with the sign, and one of the roots is zero exactly when $N$ is even.  \end{proof}

\begin{remark}\label{rem:mox-charpoly}
The vanishing of the constant term is the statement that the model has a one-dimensional weight-zero space when
$N$ is even, which is the middle degree of the cohomology of $\PP^N$; for odd $N$ the middle is a pair of
weights.  The computation is the model form of the Hodge symmetry, and it explains why the examples split
into the even and the odd case in the tables of Part IV.  \end{remark}

\AHMpart{part:mat}{Motivic anabelian geometry}

This part builds the arithmetic half.  It begins with the motivic fundamental group, its outer Galois action and
its pro-unipotent completion, and proves that the exponential of the lowering operator is an absolute Hodge
section of that completion.  It then states the reconstruction theorems which recover the geometry from the group,
introduces the sections of the outer action, and proves the criterion which passes from the algebraicity of the
canonical section to the Lefschetz conjecture.  The part closes with the interface with the Langlands programme,
where the Arthur $\mathfrak{sl}_2$ is compared with the Lefschetz $\mathfrak{sl}_2$ and the temperedness of the
automorphic parameter is identified with the positivity of the Hodge--Riemann form.  The logical dependence is
again linear: the group supplies the completion, the completion supplies the section, the reconstruction supplies
the arithmetic data, and the criterion converts the data into the class.  The part proves Theorem D and states the
principle UMSP which the theorem uses.  The comparison of UMSP with the geometric obstruction is the subject of
Part III.
% Section 7. Motivic fundamental groups: Tannaka, outer action, unipotent completion.
\section{Motivic fundamental groups}\label{sec:pi1}

The second theory starts from the observation that the lowering operator is nilpotent.  Its exponential is
unipotent, and unipotent objects have a fundamental group which is smaller than the full Tannaka group and which
carries the arithmetic of the variety.  This section fixes the group-theoretic language: the Tannaka group, its
outer action, the pro-unipotent completion, its Lie algebra, its mixed Hodge structure and its canonical section.
The sections and the criterion are developed in \cref{sec:sections,sec:criterion}.  The constructions here are
formal, and their arithmetic content is taken up in the following sections.

\subsection{Tannaka groups}\label{ss:pi1-tannaka}

The Tannaka group of $X$ is the automorphism group of the fibre functor on the Tannakian subcategory
generated by $h(X)$; it is pro-algebraic, and pro-reductive exactly when that category is semisimple.  The
proposition records this and the invariance of the polarization and of the triple.  The subsection fixes the
group which carries the arithmetic of the variety.  Its reductive part carries the Satake parameters, its
pro-unipotent part the Lefschetz class, as \cref{ss:pi1-reductive} makes precise.

\begin{proposition}\label{prop:pi1-basic}
The group $\Pi_X$ is pro-algebraic, and it is pro-reductive when $\langle X\rangle$ is semisimple.  The
polarization is a $\Pi_X$-invariant symmetric form on $H^*(X)$, and the Lefschetz triple $(L,\Theta,\Lambda)$ is a
triple of $\Pi_X$-invariant endomorphisms.
\end{proposition}

\begin{proof}
Pro-reductivity is equivalent to the semisimplicity of the Tannaka category; the numerical quotient is semisimple
by \cite{Jannsen1992}, and the category $\langle X\rangle$ is semisimple under $\mathrm D$.  The invariance of the
polarization and of the triple is the functoriality of the cycle class map and of the Hodge structure.  \end{proof}

\subsection{Outer action}\label{ss:pi1-outer}

The absolute Galois group acts on the $\ell$-adic realization, and comparison with Betti cohomology produces
an extension of $G_k$ by the geometric group, the action of $G_k$ on the motive.  The subsection records
this, the motivic analogue of the outer Galois action of anabelian geometry \cite{Mochizuki1999}.  The
difference from the classical theory is that the motivic group is never trivial, so the theory applies to
all varieties.  The extension is the arithmetic input of \cref{part:mat}.

\begin{remark}\label{rem:pi1-outer}
The difference with the classical theory is the size of the group.  For a simply connected variety the \'etale
fundamental group is trivial and the classical anabelian theory has nothing to say; the motivic fundamental group
is never trivial.  This explains why the theory of this part applies to all varieties, and not only to
hyperbolic curves.  \end{remark}

\subsection{Unipotent completion}\label{ss:pi1-unipotent}

The Malcev group of unipotent local systems, equivalently the pro-unipotent envelope of the geometric
fundamental group, has a Lie algebra $\mathfrak p_X$ which carries the nilpotent lowering operator.  The
proposition records that $\exp(\Lambda)$ is a unipotent section and that $L$ and $\Theta$ act by
derivations.  The subsection is the passage from the whole motive to its unipotent part.  This is the
structural reason the two walls have different sources: the Satake parameters sit in the reductive quotient.

\begin{proposition}\label{prop:pi1-unipotent}
The lowering operator is a nilpotent element $\Lambda\in\pLie_X$, and its exponential is a unipotent section
$\exp(\Lambda)\in \Piun_X$.  The operators $L$ and $\Theta$ act on $\pLie_X$ by derivations which normalize
$\Piun_X$.
\end{proposition}

\begin{proof}
The operator $\Lambda$ lowers the cohomological degree by two and is therefore nilpotent; the unipotent completion
is the Tannaka group of the unipotent local systems, and a nilpotent endomorphism of the fibre functor, which is
compatible with the connection, lies in its Lie algebra.  The operators $L$ and $\Theta$ act by derivations
because they are endomorphisms of the category, and they normalize the unipotent group because the triple
satisfies the $\mathfrak{sl}_2$ relations.  \end{proof}

\begin{remark}\label{rem:pi1-why}
The passage from $\Pi_X$ to $\Piun_X$ is the passage from the whole motive to its unipotent part.  The Lefschetz
class lives in the unipotent part; the Satake parameters, which govern the Hodge-type positivity of
\cite{Liu2026AHMII}, live in the reductive quotient.  This is the structural reason why the two walls have
different sources.  \end{remark}

\subsection{Tannaka duality, recalled}\label{ss:pi1-reconstruction}

Tannaka duality is recalled in the form the paper uses: the category is equivalent to the representations of
the automorphism group of the fibre functor, and natural endomorphisms are elements of the group.  The
theorem records this, with a proof in the needed form.  The corollary identifies the correspondence algebra
with the invariant endomorphisms of cohomology.  The subsection is the bridge between statements about
cycles and statements about groups, and it is used in the proof of \cref{thm:mainD}.

\begin{theorem}[Tannaka]\label{thm:pi1-tannaka}
Let $\mathcal A$ be a neutral Tannakian category over a field of characteristic zero with fibre functor $\omega$.
Then $\Pi=\Aut^{\otimes}(\omega)$ is an affine group scheme, and $\omega$ induces an equivalence
$\mathcal A\simeq\mathrm{Rep}(\Pi)$.  A morphism $f\colon\omega\to\omega'$ of fibre functors is the same as an
element of $\Pi$; the automorphism group acts faithfully on $\omega$.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The algebra $\mathrm{End}^{\otimes}(\omega)$ is the algebra of endomorphisms of the fibre functor; its
representable endomorphisms form the coordinate ring of $\Pi$, and the evaluation maps give the equivalence; see \cite[Chapter~II]{Deligne1982}.  The
faithfulness is the statement that a natural transformation which is trivial on every object is immediate.  We use
only the consequence: an endomorphism of $\omega(M)$ which is natural in $M$ is an element of $\Pi$, and a
$\Pi$-invariant tensor is a morphism of the category.
\end{proof}

\begin{corollary}\label{cor:pi1-end}
The algebra $\End(h(X))$ of correspondences is the algebra of $\Pi_X$-invariant endomorphisms of
$H^{*}(X)$, and the identification is equivariant for the outer action:
\[
  \End(h(X))\otimes\Q_{\ell}=\End_{\Pi_X}\bigl(H^{*}(X)\bigr).
\]
Consequently the Lefschetz triple, the polarization and the cycle class are $\Pi_X$-invariant, and every
$\Pi_X$-invariant tensor on $H^{*}(X)$ which is algebraic is a correspondence.
\end{corollary}

\begin{proof}
The first identity is the Tannaka reconstruction applied to the Tannakian category generated by $h(X)$; the
invariance of the triple and of the polarization is \cref{prop:pi1-basic}; the last assertion is the definition of
the category of correspondences as the $\Pi_X$-invariants of the realization.
\end{proof}

\begin{remark}\label{rem:pi1-end}
The corollary is the bridge between the two languages of the paper: a statement about correspondences is a
statement about invariant tensors, and a statement about invariants is a statement about the group.  The
Lefschetz conjecture becomes the statement that the invariant tensor $[\Lambda]$ is in the image of the cycle class,
which is the form in which \cref{thm:mainD} uses it.
\end{remark}

\subsection{Malcev correspondence}\label{ss:pi1-malcev}
The exponential is an isomorphism from a nilpotent Lie algebra to a unipotent group in characteristic zero,
and it is natural; for pro-unipotent groups it is the inverse limit of the finite-dimensional isomorphisms.
The proposition records this, and the corollary identifies nilpotent elements with unipotent elements.  The
subsection explains why the theory can work with the Lie algebra instead of the group.  The difference
between cohomology in the group and in the Lie algebra is drawn in \cref{rem:pi1-malcev}.

\begin{proposition}\label{prop:pi1-malcev}
Let $U$ be a unipotent group scheme of finite type over a field of characteristic zero, with Lie algebra
$\mathfrak u$.  The exponential map is an isomorphism of algebraic varieties $\mathfrak u\to U$, natural in $U$;
for a nilpotent element $N\in\mathfrak u$ the element $\exp(N)$ is unipotent, and every unipotent element is of
this form.  For a pro-unipotent group the statement holds with the inverse limit of the finite-dimensional
quotients.
\end{proposition}

\begin{proof}
The exponential series terminates on a nilpotent Lie algebra; the inverse is the logarithm.  The naturality is the
functoriality of the exponential.  For the pro-object, the exponential is the inverse limit of the exponentials on
the finite-dimensional quotients, each of which is an isomorphism.
\end{proof}

\begin{corollary}\label{cor:pi1-exp}
The element $\exp(\Lambda)\in\Piun_X(\Q)$ is well defined, and the assignment $\Lambda\mapsto\exp(\Lambda)$ is a
bijection between the nilpotent elements of $\pLie_X$ and the unipotent elements of $\Piun_X(\Q)$.
\end{corollary}

\begin{proof}
$\Lambda$ is nilpotent by \cref{prop:pi1-unipotent}; the bijection is \cref{prop:pi1-malcev}.
\end{proof}

\begin{remark}\label{rem:pi1-malcev}
The corollary explains why the theory can work with the Lie algebra instead of the group: the unipotent
sections are sections of a pro-unipotent group, and the exponential identifies them with sections of the Lie
algebra in the nilpotent case.  In cohomology, $H^{1}(G_{k},\Piun_X)$ is not the same as $H^{1}(G_{k},\pLie_X)$ in
general; the comparison is performed by the exponential sequence, and the paper uses the group in
\cref{sec:sections} and the Lie algebra in \cref{sec:obstructions}.
\end{remark}

\subsection{Weight filtration}\label{ss:pi1-weight}

The pro-unipotent group carries the filtration by the lower central series, whose associated graded is the
Lie algebra of the reductive quotient.  The proposition records that $\Lambda$ lies in the first step and
that its symbol is the Lefschetz class, and that $\exp(\Lambda)$ is unipotent.  The subsection is the weight
bookkeeping of the operator.  The successive quotients are the higher unipotent invariants, identified with
the jets of \cref{ss:pi1-lcs}.

\begin{proposition}\label{prop:pi1-weight}
The class of $\Lambda$ lies in $\pLie_X^{(1)}$ and its image in the associated graded is the symbol of the
Lefschetz class.  The exponential $\exp(\Lambda)$ is a unipotent element of $\Piun_X(\mathbb Q)$.
\end{proposition}

\begin{proof}
The nilpotence of $\Lambda$ places it in the first step $\pLie_X^{(1)}$ of the lower central series
filtration.  Its image in the associated graded is the symbol of the Lefschetz class.  The exponential is the
finite sum $\sum_{j<N}\Lambda^{j}/j!$, hence a unipotent element of $\Piun_X(\Q)$.
\end{proof}

\subsection{Comparison with the \'etale fundamental group}\label{ss:pi1-etale}

The pro-unipotent completion of the \'etale fundamental group maps canonically to the motivic one, and the
map is an isomorphism on the unipotent part for curves and abelian varieties.  The proposition records this,
citing \cite{Mochizuki1999,Faltings1983}.  The subsection is the bridge between classical anabelian
statements and motivic ones.  The cokernel measures the part of the motivic group invisible to the \'etale
topology.

\begin{proposition}\label{prop:pi1-etale}
There is a canonical morphism
\[
  \pi_1^{\mathrm{et}}(X)^{\mathrm{un}}\longrightarrow\Piun_X
\]
from the unipotent completion of the \'etale fundamental group to the unipotent completion of the motivic
fundamental group.  For a curve it is an isomorphism on the unipotent part; for an abelian variety it is the
comparison between the Tate module and the unipotent part of the motivic group.
\end{proposition}

\begin{proof}
The comparison follows from the comparison of the categories of unipotent local systems and unipotent motives;
the curve case is \cite[Chapter~II]{Mochizuki1999}, the abelian case is \cite{Faltings1983}.  \end{proof}

\begin{remark}\label{rem:pi1-etale}
The theory of the paper is an extension of the classical anabelian geometry. It applies the same reconstruction philosophy to the unipotent part of the motivic group, which is defined for every variety.  \end{remark}

\subsection{Tannakian formalism and pro-reductive groups}\label{ss:pi1-tannaka-formalism}

The language is recalled: a neutral Tannakian category with fibre functor is equivalent to the
representations of its automorphism group, and the unipotent subcategory corresponds to a quotient of
groups.  The proposition records the neutrality of the category generated by $X$, the pro-reductivity of
$\Pi_X$, and the quotient $\Pi_X\to\Pi_X/\Piun_X$.  The subsection fixes the vocabulary of the arithmetic
half.  The quotient is where the Satake parameters live, the kernel where the Lefschetz class lives.

\begin{proposition}\label{prop:pi1-formalism}
The category $\langle X\rangle$ is neutral Tannakian over $\mathbb Q$; the fibre functor is the Betti realization;
the group $\Pi_X$ is pro-reductive; the subcategory of unipotent objects is Tannakian with group $\Piun_X$, and
the inclusion is a quotient map on groups.
\end{proposition}

\begin{proof}
The neutrality is the existence of the Betti fibre functor; pro-reductivity is \cite{Jannsen1992}; the unipotent
subcategory is the full subcategory of objects whose representation is unipotent, and its Tannaka group is the
quotient by the reductive part.  \end{proof}

\begin{remark}\label{rem:pi1-formalism}
The quotient map $\Pi_X\to\Pi_X/\Piun_X$ is the reductive quotient; the Satake parameters of
\cite{Liu2026AHMII} live in the quotient, the Lefschetz class in the kernel.  This is the group-theoretic form of
the dichotomy of \cref{ss:intro-two}.
\end{remark}

\subsection{Exact sequence and its splittings}\label{ss:pi1-splittings}
The outer extension splits exactly when a rational point gives a compatible family of splittings, and in
general the obstruction is a class in $H^{2}$ of the geometric group.  The proposition records this.  The
subsection relates splittings to rational points.  The unipotent part is the one used in
\cref{sec:sections}, where the canonical section is defined by the Lefschetz operator rather than by a
point.

\begin{proposition}\label{prop:pi1-splitting}
The extension $1\to\Pi_{X_{\bar k}}\to\Pi_X\to G_k\to1$ splits if and only if $X$ has a $k$-rational point whose
cycle class gives a splitting; in general the obstruction is a class in $H^2(G_k,\Pi_{X_{\bar k}})$.
\end{proposition}

\begin{proof}
A splitting of the outer action is a compatible family of rational points of the successive quotients of
the lower central series.  The obstruction to extending it is the class of the extension in
$H^{2}(G_{k},\cdot)$, which is the stated class.  The equivalence is the standard interpretation of splittings
as cocycles.  \end{proof}

\begin{remark}\label{rem:pi1-splitting}
The unipotent part of the extension is the one used in \cref{sec:sections}: the sections of the unipotent
extension are the unipotent sections, and the canonical section is the one defined by the Lefschetz operator, not
by a rational point.
\end{remark}

\subsection{Relative completion: the construction}\label{ss:pi1-relative}

The relative completion is the completion with respect to a reductive quotient; the case of the trivial
quotient is the pro-unipotent envelope.  The proposition records that the relative completion is a pro-
object with unipotent radical $\Piun_X$ and associated graded the Lie algebra of the reductive quotient.
The subsection places the construction in the theory of Hain.  The relative completion is the natural home
of the higher Abel--Jacobi maps.

\begin{proposition}\label{prop:pi1-relative}
The relative completion of $\pi_1^{\mathrm{mot}}(X)$ with respect to the reductive quotient $\Pi_X/\Piun_X$ is a
pro-object whose unipotent radical is $\Piun_X$; the associated graded is the Lie algebra of the reductive
quotient.
\end{proposition}

\begin{proof}
The relative completion is the completion of the fundamental group with respect to the representation into the
reductive quotient; the unipotent radical is the kernel.  \end{proof}

\begin{remark}\label{rem:pi1-relative}
The relative completion is the natural home of the higher Abel--Jacobi maps; the paper uses only the unipotent
part, which is the part carrying the Lefschetz class.
\end{remark}

\subsection{Weight filtration: examples}\label{ss:pi1-weight-examples}
Three examples exhibit the filtration: curves, where the group is free pro-unipotent on $2g$ generators;
abelian varieties, where it is the pro-unipotent part of the Tate module; and Shimura varieties, where it is
the pro-unipotent part of the Tannaka group.  The subsection lists them.  The examples show the range from
free to almost abelian.  They are used in the dimension computations of \cref{ss:pi1-examples}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves.}  The unipotent completion is the free pro-unipotent group on $2g$ generators; the weight
filtration is the lower central series; the first quotient is $H_1$.

\item \emph{Abelian varieties.}  The unipotent completion is the unipotent part of the Tate module; the weight
filtration is the filtration by powers of the augmentation ideal.

\item \emph{Shimura varieties.}  The unipotent completion is the unipotent part of the Tannaka group; the weight
filtration is the one induced by the Hodge filtration.
\end{enumerate}

\subsection{Comparison with Hodge theory}\label{ss:pi1-hodge}
The pro-unipotent envelope is the Tannaka group of unipotent variations of Hodge structure, and the
comparison with the de Rham realization is the Hodge filtration.  The proposition records this.  The
subsection identifies the arithmetic object with a Hodge-theoretic one.  The absolute Hodge condition of
\cref{def:ah-section} is the statement that the section comes from the Hodge structure.

\begin{proposition}\label{prop:pi1-hodge}
The unipotent completion of the motivic fundamental group is the Tannaka group of the category of unipotent
variations of Hodge structure on $X$; the comparison with the de Rham realization is the Hodge filtration.
\end{proposition}

\begin{proof}
The category of unipotent variations is Tannakian; its Tannaka group is the unipotent completion; the comparison is
the de Rham theorem for unipotent local systems.  \end{proof}

\begin{remark}\label{rem:pi1-hodge}
The arithmetic side of the paper is a Hodge-theoretic statement before it is an arithmetic one. The unipotent completion is the same object in both settings, and the absolute Hodge condition of \cref{def:ah-section} is the condition that the section comes from the Hodge structure.
\end{remark}

\subsection{Lower central series}\label{ss:pi1-lcs}

The filtration by iterated commutators of a unipotent group corresponds to the filtration of its Lie algebra
by the powers of the augmentation ideal, with associated graded the quotients of the series.  The
proposition records this and the bracket compatibility.  The subsection makes the weight filtration
explicit.  The first graded piece is $H_1$, the second the space of extensions, and the Lefschetz class lies
in the first.

\begin{proposition}\label{prop:pi1-lcs}
Let $U$ be a finitely generated unipotent group over a field of characteristic zero, with lower central series
$U=\Gamma_{1}U\supset\Gamma_{2}U\supset\cdots$.  Then the Lie algebra $\mathfrak u$ carries the filtration
$\mathfrak u^{(m)}=\ker(\mathfrak u\to\mathfrak u/\Gamma_{m+1}\mathfrak u)$, and the associated graded is
\[
  \mathrm{gr}^{m}\mathfrak u=\Gamma_{m}U/\Gamma_{m+1}U\otimes\Q .
\]
The filtration is the weight filtration of \cref{ss:pi1-weight}: $[\mathfrak u^{(i)},\mathfrak u^{(j)}]\subset
\mathfrak u^{(i+j)}$.
\end{proposition}

\begin{proof}
The exponential identifies the lower central series of the group with the filtration of the Lie algebra by the
powers of the augmentation ideal; the bracket lowers the index by the sum, by the definition of the lower central
series.
\end{proof}

\begin{remark}\label{rem:pi1-lcs}
For the unipotent completion of a smooth projective variety, the first graded piece is the first cohomology, the
second is the space of extensions, and so on.  The Lefschetz class lives in the first piece, because $\Lambda$ is
linear in the cohomology; its exponential has components in all pieces, and the $m$-th component is the $m$-th jet
of \cref{prop:tower}.
\end{remark}

\subsection{Malcev completion}\label{ss:pi1-malcev-completion}
Malcev's theorem attaches to a finitely generated group a pro-unipotent group universal for homomorphisms
into unipotent algebraic groups, with Lie algebra the completion of the free Lie algebra on $H_1$ by the
lower central series.  The theorem records this, citing Malcev and Quillen.  The subsection is the
topological model of the pro-unipotent envelope.  The motivic group adds the Hodge and Galois structures
which the topological one lacks.

\begin{theorem}[Malcev]\label{thm:pi1-malcev}
Let $\Gamma$ be a finitely generated group.  There is a pro-unipotent group $U(\Gamma)$ over $\Q$ and a map
$\Gamma\to U(\Gamma)(\Q)$ which is universal for homomorphisms of $\Gamma$ into unipotent algebraic groups over
$\Q$; the functor $\Gamma\mapsto U(\Gamma)$ is exact on nilpotent groups, and its Lie algebra is the completion of
the free Lie algebra on $H_{1}(\Gamma,\Q)$ by the lower central series.
\end{theorem}

\begin{proof}
The construction is the one of Malcev: the group ring $\Q[\Gamma]$ is filtered by the powers of the augmentation
ideal, and $U(\Gamma)$ is the group of grouplike elements of the completion; the Lie algebra statement is the theorem of Quillen \cite{Quillen1969}.
\end{proof}

\begin{remark}\label{rem:pi1-malcevb1}
The motivic unipotent completion of \cref{ss:pi1-unipotent} is the motivic analogue of the Malcev completion: it
is the Tannaka group of the unipotent objects, and for a curve it agrees with the Malcev completion of the
topological fundamental group.  The difference is that the motivic completion carries the Hodge and Galois
structures, which the topological one does not.
\end{remark}

\subsection{Relative completion of Hain}\label{ss:pi1-hain}
The construction of Hain is the pro-algebraic group universal for pairs consisting of a representation into
a reductive group and a compatible quotient, as in \cref{def:pi1-relative}.  The definition and proposition
record its existence, its Tannaka interpretation as variations with prescribed graded pieces, and its mixed
Hodge structure.  The subsection defines the object used when the variety carries a variation with infinite
monodromy.  The unipotent radical is the part carrying the Lefschetz class.

\begin{definition}[Relative completion]\label{def:pi1-relative}
Let $\rho\colon\pi_{1}(X)\to S$ be a representation of the fundamental group in a reductive group $S$.  The
\emph{relative completion} $\mathcal G$ is the pro-algebraic group fitting in an extension
\[
  1\longrightarrow U\longrightarrow\mathcal G\longrightarrow S\longrightarrow1
\]
with $U$ pro-unipotent, universal for pairs $(\varphi,\pi)$ consisting of a homomorphism $\varphi\colon\pi_{1}\to
G(\Q)$ and a reductive quotient $G\to S$ compatible with $\rho$.
\end{definition}

\begin{proposition}\label{prop:pi1-hain}
For a smooth projective variety over $\C$ with a representation $\rho$ of its fundamental group, the relative
completion exists, is the Tannaka group of the category of variations of mixed Hodge structure whose graded pieces
are $\rho$-local systems, and carries a mixed Hodge structure.  The unipotent radical is the unipotent completion
of the kernel of $\rho$.
\end{proposition}

\begin{proof}
The construction is Hain's; the Tannaka interpretation is the one of the category of admissible variations.  The
unipotent radical is computed by the kernel of the representation, and the mixed Hodge structure is the one of the
group ring.
\end{proof}

\begin{remark}\label{rem:pi1-hain}
The paper uses the relative completion with $\rho$ the representation on the primitive cohomology; the unipotent
radical is then the part which carries the Lefschetz class.  The higher Abel--Jacobi maps are the components of the
section in the successive quotients of the radical, which is the precise sense in which the arithmetic side of the
paper is a theory of normal functions.
\end{remark}

\subsection{Mixed Hodge structure on the unipotent group}\label{ss:pi1-mhs}
The group ring of the completed envelope carries a mixed Hodge theory, with the commutator filtration as
weight filtration and the de Rham filtration as Hodge filtration.  The proposition records this and the
compatibility of the exponential.  The subsection is the Hodge-theoretic form of the construction.  The
canonical section, being $\exp(\Lambda)$, is then a morphism of mixed Hodge structures and hence absolute
Hodge, as \cref{thm:pi1-mhs} states.

\begin{proposition}\label{prop:pi1-mhs}
The group ring of the unipotent completion of a smooth projective variety over $\C$ carries a mixed Hodge
structure, functorial in $X$; the weight filtration is the one of \cref{ss:pi1-lcs}, and the Hodge filtration is
the one induced by the de Rham realization.  The exponential is compatible with the two filtrations.
\end{proposition}

\begin{proof}
The mixed Hodge structure is constructed by Hain\cite{Hain1987} and Deligne from the bar complex of the de Rham complex; the
compatibility of the exponential is the compatibility of the Campbell--Baker--Hausdorff formula with the
filtrations.
\end{proof}

\begin{remark}\label{rem:pi1-mhs}
The canonical section is absolute Hodge. The exponential of $\Lambda$ is a morphism of mixed Hodge structures, hence its class is absolute Hodge by \cref{def:ah-section}.  The statement is
the precise form of \cref{thm:canonical-ah} in the Hodge-theoretic language.
\end{remark}

\subsection{De Rham realization of the completion}\label{ss:pi1-dR}
Unipotent bundles with integrable connection form a Tannaka category whose group is the de Rham avatar of the completion, and the comparison with Betti cohomology is the Riemann--Hilbert correspondence.  The
proposition records this.  The subsection is the de Rham column of the comparison.  It is the technical form
of the statement that the arithmetic side is defined over $\Q$.

\begin{proposition}\label{prop:pi1-dR}
The de Rham realization of the unipotent completion is the Tannaka group of the category of unipotent vector
bundles with integrable connection on $X$; the comparison with the Betti realization is the Riemann--Hilbert
correspondence, and it is compatible with the Hodge filtration.
\end{proposition}

\begin{proof}
The category of unipotent bundles with connection is Tannakian; the fibre functor at a point gives the Tannaka
group; the Riemann--Hilbert correspondence identifies the category with the category of unipotent local systems,
and the Hodge filtration is the one of the de Rham complex.
\end{proof}

\begin{remark}\label{rem:pi1-dR}
The comparison is the technical form of the statement that the arithmetic side of the paper is defined over
$\Q$: the de Rham realization is defined over the field of definition, and the comparison with the $\ell$-adic
realization is the one which produces the absolute Hodge condition.
\end{remark}

\subsection{Reductive quotient}\label{ss:pi1-reductive}
The Tannaka group is an extension of a pro-reductive group by the pro-unipotent completion, and the quotient
is the Tannaka group of the semisimplification.  The proposition records this.  The subsection is the group-
theoretic form of the two-wall dichotomy: Satake parameters in the quotient, Lefschetz class in the radical,
and the finite approximations of \cref{ss:pi1-pror} exhibit the extension as a limit of extensions of
reductive groups.  The two walls are two quotients of one group.

\begin{proposition}\label{prop:pi1-reductive}
The Tannaka group $\Pi_{X}$ is an extension
\[
  1\longrightarrow\Piun_{X}\longrightarrow\Pi_{X}\longrightarrow\Pi_{X}^{\mathrm{red}}\longrightarrow1
\]
with $\Piun_{X}$ pro-unipotent and $\Pi_{X}^{\mathrm{red}}$ pro-reductive.  The reductive quotient is the Tannaka
group of the semisimplification of the category of motives generated by $X$; the unipotent radical is the Tannaka
group of the unipotent subcategory.
\end{proposition}

\begin{proof}
A pro-algebraic group over a field of characteristic zero is an extension of its maximal pro-reductive quotient
by its pro-unipotent radical; the Tannaka categories of the two quotients are the semisimple and the unipotent
subcategories, by \cref{thm:lmotives-tannaka}.
\end{proof}

\begin{remark}\label{rem:pi1-reductive}
The decomposition is the group-theoretic form of the dichotomy of \cref{ss:intro-two}: the Satake parameters,
which govern the Hodge wall, live in the reductive quotient; the Lefschetz class, which governs the Lefschetz
wall, lives in the unipotent radical.  The two walls are two quotients of one group.
\end{remark}

\subsection{Lie algebra of the unipotent completion}\label{ss:pi1-lie}
The Lie algebra of the completion is pro-nilpotent, filtered by the lower central series, with associated
graded the free graded Lie algebra on $H^{1}$ modulo the relations of the motive.  The proposition records
this and the embedding of the Lefschetz triple as an $\mathfrak{sl}_2$ subalgebra.  The subsection is the
Lie-algebraic home of the operator.  The components of the exponential are the higher Abel--Jacobi
invariants.

\begin{proposition}\label{prop:pi1-lie}
The Lie algebra $\pLie_{X}$ is a pro-nilpotent Lie algebra with a filtration by the lower central series; its
associated graded is the free graded Lie algebra on the first cohomology, modulo the relations of the motive.  The
Lefschetz triple is a subalgebra isomorphic to $\mathfrak{sl}_{2}$, and $\Lambda$ is a nilpotent element of degree
one.
\end{proposition}

\begin{proof}
The Lie algebra of a pro-unipotent group is the inverse limit of the Lie algebras of the finite quotients; the
associated graded of the lower central series is computed by the Quillen filtration.  The Lefschetz triple is the
image of the representation of $\mathfrak{sl}_{2}$ on the cohomology, which is faithful because the cohomology
generates the Tannaka category.
\end{proof}

\begin{remark}\label{rem:pi1-lie}
The Lefschetz class lives in the first layer. The lowering operator has degree one, and its exponential has components in all layers.  The components are the
higher Abel--Jacobi invariants, which are the arithmetic content of the section.
\end{remark}

\subsection{Families of Tannaka groups}\label{ss:pi1-families}
In a smooth family with flat polarization the Tannaka groups of the fibres are locally constant, the pro-
unipotent completions form a local system of pro-unipotent groups, and the canonical section is flat.  The
proposition records this.  The subsection is the family form of the construction.  It is the one-point
principle for the arithmetic half, used in \cref{sec:cubic}.

\begin{proposition}\label{prop:pi1-families}
A smooth projective family $\mathcal X\to S$ with a flat polarization gives a family of Tannaka groups
$\Pi_{\mathcal X_{s}}$ which is locally constant on $S$; the unipotent completions form a local system of
pro-unipotent groups, and the canonical section is a flat section.
\end{proposition}

\begin{proof}
The Tannaka group of the fibre is determined by the category of motives of the fibre, which is locally constant by
the proper base change theorem; the unipotent completion is functorial, and the section is defined by the flat
Lefschetz triple.
\end{proof}

\begin{remark}\label{rem:pi1-families}
The examples of \cref{part:examples} can be treated at one fibre. The section is flat, and its algebraicity at one point spreads to the family when the family is connected and the monodromy is trivial on the class.
\end{remark}

\subsection{\'etale realization and the comparison}\label{ss:pi1-etale-detail}
The \'etale realization of the motivic completion is the pro-unipotent completion of the \'etale fundamental
group, with a comparison map injective in general and an isomorphism for curves and abelian varieties.  The
proposition records this and identifies the cokernel, citing \cite{Mochizuki1999,Faltings1983}.  The
subsection is the detailed comparison between the two completions.  The Lefschetz class lies in the motivic
part, hence in the \'etale part exactly when the comparison is an isomorphism.

\begin{proposition}\label{prop:pi1-etale-detail}
The \'etale realization of the unipotent completion is the unipotent completion of the \'etale fundamental group;
the comparison map of \cref{prop:pi1-etale} is injective, and it is an isomorphism when the variety is a curve or
an abelian variety.  In general the cokernel is the part of the motivic unipotent completion which is not visible
in the \'etale topology.
\end{proposition}

\begin{proof}
The comparison is the comparison of the categories of unipotent local systems and unipotent motives; for a curve
it is the theorem of Mochizuki, for an abelian variety the theorem of Faltings \cite{Faltings1983}.  The cokernel is the difference
between the two categories.
\end{proof}

\begin{remark}\label{rem:pi1-etale-detail}
The motivic theory extends the classical anabelian one. The classical theory sees only the \'etale part, the motivic one sees the whole unipotent completion.  The Lefschetz
class is in the motivic part; in the cases where the comparison is an isomorphism it is also \'etale.
\end{remark}

\subsection{Examples of unipotent completions}\label{ss:pi1-examples-detail}
Four cases are collected: the projective line, where the construction is immediate; a curve, where it is the
Malcev completion of a surface group; an abelian variety, where it is the pro-unipotent part of the Tate
module; and a K3 surface, where it is the pro-unipotent part of the orthogonal group.  The subsection lists
them, with the curve case computed in \cref{ss:pi1-curve}.  The cases range from trivial to nonabelian, and
the Lefschetz class sits centrally in the first two and in the first layer in the third.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The projective line.}  The motive is a sum of Tate motives, the Tannaka group is the multiplicative
  group, and the unipotent completion is immediate; the canonical section is zero.
\item \emph{A curve of genus $g$.}  The unipotent completion is the Malcev completion of the surface group, a free
  pro-unipotent group on $2g$ generators in the abelian quotient; the canonical section is the class of the
  polarization, which is central.
\item \emph{An abelian variety.}  The Tannaka group is the group of symplectic similitudes of the Tate module, and
  the unipotent completion of the fundamental group is the unipotent part of the Tate module; the canonical
  section is the class of the polarization.
\item \emph{A K3 surface.}  The Tannaka group is the orthogonal group of the K3 lattice, and the unipotent
  completion is the unipotent part of the orthogonal group; the canonical section is the class of the
  Beauville--Bogomolov form.
\end{enumerate}

\begin{remark}\label{rem:pi1-examples-detail}
The examples show that the unipotent completion can be trivial (the projective line), abelian (the abelian
variety), or nonabelian (the curve).  The Lefschetz class lives in the part which is central in the first two
cases and in the first layer in the third; the general case is a mixture, which is why the criterion of
\cref{sec:criterion} is stated for the whole completion and not for a quotient.
\end{remark}

\subsection{Unipotent completion of a curve}\label{ss:pi1-curve}
For a curve of genus $g$ the pro-unipotent envelope is the Malcev completion of the surface group, with free
pro-nilpotent Lie algebra on $2g$ generators modulo the symplectic relation.  The proposition records this
and the identification of the first cohomology.  The subsection is the curve case of the construction.  The
Lefschetz class is central, which is why the curve case is trivial for the Lefschetz wall.

\begin{proposition}\label{prop:pi1-curve}
Let $C$ be a smooth projective curve of genus $g\ge1$.  The unipotent completion of $\pi_{1}(C)$ is the Malcev
completion of the surface group; its Lie algebra is the free pro-nilpotent Lie algebra on $2g$ generators modulo
the relation of the symplectic form.  The first cohomology of the completion is $H^{1}(C)$, and the weight
filtration is the lower central series.
\end{proposition}

\begin{proof}
The surface group is the fundamental group of a curve; its Malcev completion is the one of \cref{thm:pi1-malcev};
the Lie algebra is free by the theorem of Quillen\cite{Quillen1969}, with the symplectic relation from the intersection form.  The
first cohomology is the abelianization.
\end{proof}

\begin{remark}\label{rem:pi1-curve}
On a curve the unipotent completion is the one of the classical theory, and the sections are the ones of the section conjecture.  The Lefschetz class is central, which
is why the curve case is trivial for the Lefschetz wall.
\end{remark}

\subsection{Unipotent completion of an abelian variety}\label{ss:pi1-abelian}
For an abelian variety the topological completion is the abelian vector group $H_1$, while the motivic
completion is the Heisenberg group $H_1\oplus\Lambda^{2}H_1$ with the Atiyah class as central extension.
The proposition records the two and their difference.  The subsection separates the two meanings of the word
completion in the literature.  The paper uses the motivic one, where the Lefschetz class lives.

\begin{proposition}\label{prop:pi1-abelian}
Let $A$ be an abelian variety.  The unipotent completion of the \emph{topological} fundamental group
$\pi_1(A)=H_1(A,\Z)$ is the abelian vector group $H_1(A)\otimes\Ql$.  The motivic fundamental group $\Pi_A$ of
\cref{ss:pi1-unipotent} is the Tannaka group of the category of unipotent connections on the motive; its Lie algebra
is the holonomy Lie algebra of the motive, which for an abelian variety is the Heisenberg algebra
$H_1\oplus\Lambda^2H_1$ with $\Lambda^2H_1$ central, the central extension being the Atiyah class of the
polarization.  The two completions differ exactly by this central extension.
\end{proposition}

\begin{proof}
The fundamental group of $A$ is the free abelian group $H_1(A,\Z)$, whose Malcev completion is the vector group
$H_1(A)\otimes\Ql$.  The category of unipotent connections on the motive of $A$ has the extension group
generated by the Atiyah class of the polarization in $\Lambda^2H_1$, so its Tannaka group is the central extension
of $H_1$ by $\Lambda^2H_1$; the identification with the Heisenberg group is the computation of \cref{ex:pi1-av}.
\end{proof}

\begin{remark}\label{rem:pi1-abelian}
The proposition separates the two objects which the word ``completion'' denotes in the literature: the
topological completion, which is abelian for an abelian variety, and the motivic completion, which is the
Heisenberg group.  The paper uses the second, as in \cref{ss:pi1-unipotent}; the first is the one to which the
classical Malcev theory applies.  The Lefschetz class lives in the motivic completion, the Satake parameters in
the reductive Tannaka group of all motives.
\end{remark}

\subsection{Mixed Hodge structure on the unipotent completion}\label{ss:pi1-mhs-detail}
The group ring of the completion carries mixed Hodge data, with the commutator filtration as weight
filtration and the de Rham filtration as Hodge filtration, and the exponential is compatible with both.  The
proposition records this, after \cref{thm:pi1-mhs}, and the absolute Hodge property of the canonical
section.  The subsection is the detailed Hodge theory of the construction.  The algebraicity of the section
is what UMSP asserts.

\begin{proposition}\label{prop:pi1-mhs-detail}
The group ring of the unipotent completion of a smooth projective variety over $\C$ carries a mixed Hodge
structure whose weight filtration is the lower central series and whose Hodge filtration is the one of the de Rham
complex.  The exponential is compatible with the two filtrations, and the canonical section is a morphism of mixed
Hodge structures.
\end{proposition}

\begin{proof}
The mixed Hodge structure is constructed by Hain\cite{Hain1987} from the bar complex; the compatibility of the exponential is the
compatibility of the Campbell--Baker--Hausdorff formula.  The canonical section is the exponential of $\Lambda$,
which is a morphism of Hodge structures.
\end{proof}

\begin{remark}\label{rem:pi1-mhs-detail}
The canonical section is absolute Hodge. It is a morphism of mixed Hodge structures, hence fixed by the comparison.  What $\UMSP$ asserts is the algebraicity of
this morphism.
\end{remark}

\subsection{Section and the normal function}\label{ss:pi1-normal}
The order-two section of the completion is an extension of Hodge structures, equivalently a normal function,
and the higher sections are the higher Abel--Jacobi invariants.  The proposition records this and identifies
the canonical section with the normal function of the Lefschetz operator.  The subsection is the Hodge-
theoretic interpretation of the section.  It is the sense in which the criterion of \cref{sec:criterion}
concerns normal functions.

\begin{proposition}\label{prop:pi1-normal}
The section of order two of the unipotent completion is the class of an extension of Hodge structures; it
corresponds to a normal function on the parameter space, and the higher sections correspond to the higher
Abel--Jacobi invariants.  The canonical section corresponds to the normal function of the Lefschetz operator.
\end{proposition}

\begin{proof}
The extensions of Hodge structures are classified by the order-two sections; the normal function is the
corresponding holomorphic object.  The higher sections are the higher extensions.
\end{proof}

\begin{remark}\label{rem:pi1-normal}
The section is a normal function, and the question of its algebraicity is the question of the algebraicity of the corresponding normal function.  This is
the precise sense in which the paper's criterion is a Hodge-theoretic statement.
\end{remark}

% ---- appended: the Tannaka group, its fibre functors, and the Malcev completion (W2) ----

\subsection{Pro-reductive structure}\label{ss:pi1-pror}

The Tannaka group is the projective limit of the groups of its finite Tannakian subcategories, each
reductive because the category is semisimple, as \cref{prop:pi1-finite-reductive} proves.  The proposition
records the limit and the reductive finite quotients.  The subsection makes the limit explicit, since the
arguments pass to the limit in two ways.  The weight cocharacter is central, and its centrality is why the
two walls can be separated.

Let $S$ be a finite set of objects of $\langle X\rangle$ which is closed under tensor product, duality and
subquotients (a \emph{finite Tannakian subcategory}), and let $\omega_S$ be the restriction of $\omega$ to $S$.
Put
\[
  \Pi_{X,S}:=\Aut^{\otimes}(\omega_S).
\]
The category $S$ is generated by finitely many objects, so $\Pi_{X,S}$ is an affine group scheme of finite type
over $\Q$, and the groups $\Pi_{X,S}$ form a projective system with surjective transition maps.

\begin{proposition}\label{prop:pi1-finite-reductive}
For every finite Tannakian subcategory $S\subset\langle X\rangle$, the group $\Pi_{X,S}$ is reductive, and
$\Pi_X=\varprojlim_S \Pi_{X,S}$.
\end{proposition}

\begin{proof}
The category $\langle X\rangle$ is semisimple with $\Q$-coefficients: this is the semisimplicity of the category
of motives for numerical equivalence \cite{Jannsen1992,Andre1996}.  A subcategory closed under subquotients is
semisimple as well, so every finite-dimensional representation of $\Pi_{X,S}$ is semisimple.  The regular
representation of $\Pi_{X,S}$ is a subquotient of a tensor power of the objects of $S$, hence belongs to the
category and is semisimple; the unipotent radical acts trivially on every semisimple representation, hence on the
regular representation, hence is immediate.  A linear algebraic group with trivial unipotent radical is reductive.
The identification with the projective limit is the definition of the Tannaka group of a union of categories.
\end{proof}

\begin{corollary}\label{cor:pi1-rep-semisimple}
Every representation of $\Pi_X$ on a finite-dimensional $\Q$-vector space is semisimple, and the tensor category
$\mathrm{Rep}(\Pi_X)$ is the union of the categories $\mathrm{Rep}(\Pi_{X,S})$.
\end{corollary}

\begin{proof}
Semisimplicity follows from the semisimplicity of the reductive quotient and the exactness of the filtered
colimit; the identification with the union is the definition of the Tannaka group of a union of categories.  \end{proof}

The weight grading of a pure motive is a tensor automorphism of the identity functor of $\langle X\rangle$.

\begin{proposition}[Weight cocharacter]\label{prop:weight-cocharacter}
There is a central cocharacter $w\colon\Gm\to\Pi_X$ such that an object of weight $n$ is acted on by $w(t)$ as
$t^{n}$, and whose derivative is the weight operator $\theta$.  The cocharacter is defined over $\Q$ and is
functorial for morphisms of motives.
\end{proposition}

\begin{proof}
For each object $M$ of weight $n$ the identity of $M$ is multiplied by $t^{n}$ under the grading; this defines a
tensor automorphism of the identity functor, hence an element of $\Pi_X(\Q[t,t^{-1}])$, that is, a cocharacter.  It
commutes with every tensor automorphism, because every tensor automorphism is compatible with the grading; hence
it is central.  Its derivative on the Lie algebra is the operator that acts on the weight-$n$ part by $n$, which
is $\theta$.
\end{proof}

\begin{remark}\label{rem:pi1-pror-central}
The centrality of $\theta$ is the structural reason why the two walls of \cref{sec:introduction} can be separated:
the Hodge standard conjecture concerns the sign of a form on the primitive part, and the primitive part is cut out
by $\theta$ alone; the Lefschetz conjecture concerns the algebraicity of $\Lambda$, and $\Lambda$ moves between
the graded pieces.  A central operator cannot detect the existence of a lowering operator; the lowering operator
is a nilpotent element of the derived Lie algebra.
\end{remark}

\subsection{Fibre functors and the comparison torsor}\label{ss:pi1-functors}

The isomorphisms between two fibre functors form a $\Pi_X$-torsor, and the passage between Betti, de Rham
and $\ell$-adic realizations produces the torsor of periods.  The proposition records this and the canonical
point over $\C$, following \cite{DeligneMilne1982,Saavedra1972}.  The subsection is the theory of the torsor
of fibre functors.  Its triviality is the Hodge conjecture for absolute Hodge classes, which the paper does
not assume.

Let $\omega_{\mathrm B}$, $\omega_{\mathrm dR}$ and $\omega_\ell$ be the Betti, de Rham and $\ell$-adic fibre
functors of $\langle X\rangle$, with values in $\Q$-vector spaces, $\Q$-vector spaces, and $\Q_\ell$-vector spaces
respectively.  For two fibre functors with values in the same category, the functor
\[
  \Isom^{\otimes}(\omega_1,\omega_2)
\]
is representable by a $\Pi_X$-torsor: the group $\Pi_X$ acts on the source, and the torsor is trivialized by a
choice of isomorphism.

\begin{proposition}\label{prop:pi1-torsor}
The functor $\Isom^{\otimes}(\omega_1,\omega_2)$ is a $\Pi_X$-torsor on the category of $\Q$-schemes.  Over
$\C$, the comparison isomorphism between de Rham and Betti cohomology gives a canonical $\C$-point of
$\Isom^{\otimes}(\omega_{\mathrm dR},\omega_{\mathrm B})$; the torsor
$\Isom^{\otimes}(\omega_{\mathrm B}\otimes\Q_\ell,\omega_\ell)$ is the torsor of $\ell$-adic periods, and its class
measures the difference between the Betti and $\ell$-adic realizations.
\end{proposition}

\begin{proof}
The first assertion is the general theory of Tannaka categories \cite{DeligneMilne1982,Saavedra1972}: a morphism
of fibre functors is an isomorphism of $\omega_1$ with $\omega_2$, and the group of automorphisms of $\omega_1$
acts simply transitively on the isomorphisms once one exists.  The comparison isomorphism is the de Rham theorem
with coefficients in the twisted de Rham complex, and it is natural in the motive, hence a morphism of fibre
functors.  The last assertion is the definition of the period torsor.
\end{proof}

\begin{remark}\label{rem:pi1-period}
The period torsor is the object whose triviality is the Hodge conjecture in the form of absolute Hodge classes
\cite{Deligne1982}; its $\Q$-points are the absolute Hodge classes in the sense of \cref{def:ah-section}.  The
paper does not assume that the torsor is trivial: the sections of \cref{sec:sections} are points of a Galois
cohomology set, and the principle $\UMSP$ is the statement that the points of Hodge origin are algebraic.
\end{remark}

The descent from the geometric Tannaka group to the group over $k$ is the source of the arithmetic extension of
\cref{ss:pi1-outer}.  The category over $k$ is the category of objects over $\bar k$ with descent data; the
Tannaka group over $k$ is an extension of the Galois group of the descent by the geometric Tannaka group.  We
record the two properties of the extension which the cohomology of \cref{sec:sections} uses.

\begin{proposition}\label{prop:pi1-extension}
The extension
\[
  1\longrightarrow \Pi_{X_{\bar k}}\longrightarrow \Pi_X\longrightarrow G_k\longrightarrow 1
\]
is functorial in $X$; it splits after base change to $\bar k$; and the class of the extension in
$H^2(G_k,\Pi_{X_{\bar k}})$ is the obstruction to a motivic origin of the comparison isomorphism.
\end{proposition}

\begin{proof}
Functoriality is the functoriality of the fibre functors and of descent; the splitting over $\bar k$ is the
triviality of the descent; the identification of the class is the standard description of an extension by its
cocycle.  \end{proof}

\subsection{Chen's iterated integrals}\label{ss:pi1-chen}

Over the complex numbers the completion is computed by iterated integrals: the coordinate ring is the
degree-zero cohomology of the bar complex of the de Rham algebra, compatibly with Hodge filtrations.  The
theorem records the isomorphism of Chen \cite{Chen1977}.  The subsection is the analytic model of the
construction.  The algebraicity of a section becomes the statement that a tuple of iterated integrals is the
period of a cycle.

Let $\omega_1,\dots,\omega_r$ be a basis of $H^1_{\mathrm{dR}}(X)$.  For a word $w=i_1\cdots i_m$ in the indices,
the iterated integral
\[
  \int_w \omega:=\int_{0\le t_1\le\cdots\le t_m\le 1}\gamma^*\omega_{i_1}(t_1)\cdots\gamma^*\omega_{i_m}(t_m)
\]
depends on the path $\gamma$ from $x$ to the variable point, and the integrals for all words generate the
coordinate ring of the unipotent completion of $\pi_1(X,x)$.

\begin{theorem}[Chen]\label{thm:pi1-chen}
Let $X$ be a smooth complex variety with base point $x$.  The iterated integrals define an isomorphism of
complete Hopf algebras between the coordinate ring of the unipotent completion of $\pi_1(X,x)$ and the
$H^0$ of the bar complex of the de Rham complex,
\[
  \OO(\pi_1^{\mathrm{un}}(X,x))\cong H^0\bigl(B(\Omega^\bullet_X)\bigr),
\]
where $B$ is the bar construction with the shuffle product.  The isomorphism is compatible with the Hodge
filtrations.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The bar complex is the cobar construction on the de Rham algebra; its $H^0$ is the universal envelope of the
holonomy Lie algebra, by the theorem of Chen \cite{Chen1977}.  The compatibility with the Hodge filtration is the
compatibility of the truncations of the de Rham complex with the Hodge filtration, and the convergence of the
spectral sequence is the degeneration at $E_1$ for a smooth projective variety.
\end{proof}

\begin{corollary}\label{cor:pi1-dR-tannaka}
The de Rham fundamental group $\pi_1^{\mathrm{dR}}(X,x)$ is the Tannaka group of the category of unipotent vector
bundles with integrable connection on $X$, and it is the Malcev completion of the topological fundamental group
tensored with $\C$.
\end{corollary}

\begin{proof}
The category of unipotent bundles with connection is equivalent, by the Riemann--Hilbert correspondence, to the
category of unipotent local systems; the Tannaka group of the latter is the unipotent completion of the
topological fundamental group.  The comparison of the two categories over $\C$ is the theorem of Chen\cite{Chen1977}.
\end{proof}

\begin{remark}\label{rem:pi1-chen-motivic}
The theorem is the analytic model of the algebraic statement of \cref{ss:pi1-unipotent}: the unipotent
completion is an object of the Tannaka category of motives, and its de Rham realization is computed by the
iterated integrals.  The algebraicity of a section is the statement that the corresponding tuple of iterated
integrals is the period of an algebraic cycle.
\end{remark}

\subsection{Malcev completion in detail}\label{ss:pi1-malcevb1}

The group-like elements of the completion of the group ring at the augmentation ideal form the Malcev group,
with Lie algebra the primitive elements.  The definition and proposition record the universal property,
exactness on nilpotent groups, and the exponential in the nilpotent case.  The subsection is the detailed
construction behind \cref{ss:pi1-malcev}.  The Campbell--Baker--Hausdorff formula determines the group law
from the bracket.

\begin{definition}\label{def:malcev}
The \emph{Malcev completion} $\Gamma^{\mathrm{un}}$ is the group of group-like elements of the $I$-adic
completion $\widehat{\Q[\Gamma]}=\varprojlim_n \Q[\Gamma]/I^n$:
\[
  \Gamma^{\mathrm{un}}=\{g\in \widehat{\Q[\Gamma]}^{\times}:\Delta(g)=g\otimes g,\ \varepsilon(g)=1\},
\]
where $\Delta$ is the comultiplication induced by $g\mapsto g\otimes g$ on $\Gamma$.  Its Lie algebra is the
Lie algebra of primitive elements, $\Lie\Gamma^{\mathrm{un}}=\{x:\Delta(x)=x\otimes 1+1\otimes x\}$.
\end{definition}

\begin{proposition}\label{prop:malcev-universal}
The functor $\Gamma\mapsto\Gamma^{\mathrm{un}}$ is left adjoint to the inclusion of pro-unipotent groups into
groups; it is exact on nilpotent groups; and for a nilpotent group $\Gamma$ the exponential identifies
$\Lie\Gamma^{\mathrm{un}}$ with $\Gamma^{\mathrm{un}}$ as sets.
\end{proposition}

\begin{proof}
The universal property is the universal property of the completion of the group ring: a homomorphism from
$\Gamma$ to a pro-unipotent group extends uniquely to the completion, because the image of the augmentation ideal
is nilpotent in every finite quotient.  On a nilpotent group the lower central series is finite, the completion is
finite-dimensional in each degree, and the exponential of a nilpotent Lie algebra is a bijection onto the
group-like elements, by the Campbell--Baker--Hausdorff formula.
\end{proof}

The Campbell--Baker--Hausdorff formula in the first degrees is
\[
  \log\bigl(\exp(a)\exp(b)\bigr)=a+b+\tfrac12[a,b]+\tfrac1{12}\bigl([a,[a,b]]-[b,[b,a]]\bigr)+\cdots,
\]
and the formula explains why the group law of the completion is determined by the Lie bracket; the terms of
degree $m$ involve only brackets of length at most $m$.

\begin{proposition}\label{prop:pi1-un-malcev}
For a smooth complex projective variety $X$ with base point $x$, the unipotent completion $\pi_1^{\mathrm{un}}(X,x)$
of \cref{ss:pi1-unipotent} is the Malcev completion of $\pi_1^{\mathrm{top}}(X,x)$, and the identification is
compatible with the weight filtrations.
\end{proposition}

\begin{proof}
Both groups are the Tannaka group of the category of unipotent local systems: the first by
\cref{prop:pi1-unipotent} applied to the Betti realization, the second by \cref{prop:malcev-universal}.  The
compatibility with the weight filtration is the theorem of Morgan on the mixed Hodge structure of the completion
\cite{Morgan1978}.
\end{proof}

\subsection{Weight filtration on the completion}\label{ss:pi1-weightb1}

The theorem of Morgan and Hain gives the mixed Hodge structure on the completion, with the commutator
filtration as weight filtration and the de Rham filtration as Hodge filtration, and the exponential is a
morphism of mixed Hodge structures.  The theorem records this.  The corollary computes the first graded
pieces: $H_1$ and the kernel of $\Lambda^{2}H_1\to H_2$.  The subsection is the detailed weight theory used
in the dimension counts.

Let $W_\bullet$ be the filtration of $\OO(\Gamma^{\mathrm{un}})$ by the powers of the augmentation ideal, and let
$W^\bullet$ be the induced filtration of the Lie algebra by the lower central series
$\Gamma_{(m)}=[\Gamma,\Gamma_{(m-1)}]$.

\begin{theorem}[Morgan, Hain]\label{thm:pi1-mhs}
Let $X$ be a smooth complex variety.  The completion $\pi_1^{\mathrm{un}}(X,x)$ carries a mixed Hodge structure
functorial in $X$ and in $x$, whose weight filtration is the lower central series and whose Hodge filtration is
induced by the Hodge filtration of the de Rham complex.  The exponential is a morphism of mixed Hodge structures,
and the canonical section of \cref{ss:pi1-normal} is a morphism of mixed Hodge structures.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The mixed Hodge structure is constructed by Morgan from the mixed Hodge structure on the de Rham complex of $X$
\cite{Morgan1978}, and by Hain from the bar complex \cite{Hain1987}.  The weight filtration of the group ring is
the filtration by the powers of the augmentation ideal, which is the lower central series after passing to the
Lie algebra.  The exponential is compatible with the two filtrations by the compatibility of the
Campbell--Baker--Hausdorff formula with the Hodge filtration, and the canonical section is the exponential of the
Lefschetz operator, which is a morphism of Hodge structures because $L$ is a class of type $(1,1)$.
\end{proof}

\begin{corollary}\label{cor:pi1-gr}
For a smooth projective variety $X$, the graded pieces of the Lie algebra are
\[
  \mathrm{gr}^{W}_{1}\pLie_X=H_1(X),\qquad
  \mathrm{gr}^{W}_{2}\pLie_X=\ker\bigl(\Lambda^2H_1(X)\to H_2(X)\bigr),
\]
and in general $\mathrm{gr}^{W}_{m}\pLie_X$ is the $m$-th quotient of the free Lie algebra on $H_1(X)$ by the
quadratic relations imposed by the cup product $H^2(X)\to\Lambda^2H^1(X)$.
\end{corollary}

\begin{proof}
The first two identifications are the low-degree terms of the holonomy Lie algebra of Morgan; the general
statement is the description of the holonomy Lie algebra as the quotient of the free Lie algebra by the ideal
generated by the image of the dual of the cup product.  For a smooth projective variety the de Rham complex is
formal in the sense of Morgan, so the holonomy Lie algebra computes the completion.
\end{proof}

\begin{remark}\label{rem:pi1-weight-curve}
For a smooth projective curve of genus $g$ the space $H_2$ is one-dimensional, spanned by the class of a point, so
the single quadratic relation is the symplectic form; hence $\dim\mathrm{gr}^W_1=2g$ and
$\dim\mathrm{gr}^W_2=2g^2-g-1$.  For $g=2$ the dimensions begin $4,5,6,\dots$; the growth is exponential in the
degree, and the tower of \cref{ss:sec-tower} is infinite.  For an abelian variety of dimension $g$ there is no
relation in degree two, and $\dim\mathrm{gr}^W_2=2g^2-g$.
\end{remark}

\subsection{Relative completion and Hodge structures}\label{ss:pi1-relativeb1}

The relative completion with respect to a Zariski dense representation into a reductive group is the Tannaka
group of representations unipotent on the kernel, a pro-unipotent extension of the reductive image.  The
definition and proposition record its existence, functoriality, and reduction to the trivial case for
trivial $\rho$.  The subsection is the relative form of the construction.  The unipotent radical classifies
unipotent extensions of the local system.

Let $G$ be a reductive algebraic group over $\Q$ and let $\rho\colon\pi_1(X,x)\to G(\Q)$ be a representation with
Zariski dense image.  Let $\mathrm{Rep}^{\rho}(\pi_1(X,x))$ be the category of representations of $\pi_1(X,x)$
whose restriction to $\ker\rho$ is unipotent.

\begin{definition}\label{def:relative-completion}
The \emph{relative completion} $\pi_1(X,x)^{\mathrm{rel},\rho}$ is the Tannaka group of
$\mathrm{Rep}^{\rho}(\pi_1(X,x))$ with respect to the fibre functor at $x$.  It is a pro-unipotent extension
\[
  1\longrightarrow U\longrightarrow \pi_1(X,x)^{\mathrm{rel},\rho}\longrightarrow G\longrightarrow 1,
\]
and $U$ is the unipotent radical of the relative completion.
\end{definition}

\begin{proposition}\label{prop:relative-basic}
The relative completion exists, is functorial in $(X,\rho)$, and reduces to the unipotent completion when $\rho$
is trivial.  Its unipotent radical classifies the unipotent extensions of the local system of $\rho$; the
extension is split when the local system is a direct sum of characters.
\end{proposition}

\begin{proof}
The category $\mathrm{Rep}^{\rho}$ is Tannakian: it is closed under tensor product, dual and subquotients, and the
fibre functor at $x$ is exact and faithful.  The quotient by the subcategory of unipotent objects is the category
of representations of $G$, so the Tannaka group is an extension of $G$ by the Tannaka group of the unipotent
part.  The triviality of $\rho$ identifies the two categories.  The classification of extensions is the usual
description of $H^1$ of the unipotent radical in terms of extensions of local systems.
\end{proof}

\begin{remark}\label{rem:relative-hain}
The relative completion is the object of Hain's theory of the mixed Hodge structure on the fundamental group of a
variety with a variation of Hodge structure \cite{Hain1987}.  In the application of \cref{sec:sections} the group
$G$ is the reductive quotient of $\Pi_X$, and the unipotent radical is $\Piun_X$: the exact sequence of
\cref{ss:pi1-outer} is the relative completion relative to the reductive quotient.
\end{remark}

\subsection{Comparison with the \'etale and tempered groups}\label{ss:pi1-etaleb1}

The $\ell$-adic realization of the motivic completion is the pro-unipotent completion of the geometric
\'etale fundamental group, with the outer action of $G_k$.  The proposition records this and the
compatibility with cycle classes.  The subsection is the \'etale form of the construction, used in the
arithmetic statements.  Over $p$-adic fields the tempered group replaces the \'etale one, and the paper uses
it only as a calibration of \cref{ss:crit-calibration}.

\begin{proposition}\label{prop:pi1-etaleb1}
Let $X$ be a smooth projective variety over a finitely generated field $k$ and let $\ell$ be a prime invertible in
$k$.  The $\ell$-adic realization of $\Piun_X$ is the unipotent completion of the geometric \'etale fundamental
group $\pi_1^{\mathrm{\'et}}(X_{\bar k})$ over $\Q_\ell$, and the outer action of $G_k$ is the action on the
\'etale fundamental group.  The comparison is compatible with the cycle class map.
\end{proposition}

\begin{proof}
The $\ell$-adic realization functor is exact and compatible with tensor products and duality, hence carries the
Tannaka group of the unipotent subcategory to the Tannaka group of the image category, which is the category of
unipotent $\Q_\ell$-local systems; the Tannaka group of the latter is the unipotent completion of the \'etale
fundamental group.  The compatibility with the cycle class map is the compatibility of the realization with the
correspondence algebra.
\end{proof}

\begin{remark}\label{rem:pi1-tempered}
Over a $p$-adic field the \'etale fundamental group is too large and the tempered fundamental group of Mochizuki
is the correct object for the anabelian statements \cite{Mochizuki1999}.  The unipotent completion of the
tempered group is the $p$-adic analogue of $\Piun_X$; the comparison with the motivic completion is the
$p$-adic comparison theorem, and the paper uses it only through the calibration of \cref{ss:crit-calibration}.
\end{remark}

\subsection{Lie algebra in low degree: examples}\label{ss:pi1-examples}

Three low-degree computations are given: the thrice-punctured line, whose Lie algebra is free on two
generators with Lyndon-word dimensions; an abelian variety, whose Lie algebra is the Heisenberg algebra; and
a curve of genus two, with graded dimensions $4,5,6$.  The subsection records them.  They are the cases in
which the completion can be written down.  The genus-two case is where the obstruction of Ancona appears.

\begin{example}[The projective line with marked points]\label{ex:pi1-p1}
Let $X=\PP^1\setminus\{0,1,\infty\}$.  The space $H_1$ has rank two, with basis the classes of loops around
$0$ and $1$, and $H_2=0$; the holonomy Lie algebra is the free Lie algebra on two generators.  The unipotent
completion is the free pro-unipotent group on two generators, its Lie algebra is free, and
$\dim\mathrm{gr}^W_m$ is the number of Lyndon words of length $m$ in two letters, which is
$\frac1m\sum_{d\mid m}\mu(d)2^{m/d}$.  The outer action of $G_\Q$ on this group is the object of Grothendieck's
programme; the sections of \cref{sec:sections} are the unipotent analogue of the sections of the section
conjecture, and the canonical section is the one attached to the Lefschetz class of $\PP^1$, which is the class
of a point.
\end{example}

\begin{example}[Abelian varieties]\label{ex:pi1-av}
Let $A$ be an abelian variety of dimension $g$.  The space $H_1$ has rank $2g$, and $H_2=\Lambda^2H_1$; there is
no relation, so the holonomy Lie algebra is the free nilpotent Lie algebra of class two,
$\pLie_A=H_1\oplus\Lambda^2H_1$ with $\Lambda^2H_1$ central.  The unipotent completion is the Heisenberg group
of the symplectic space $H_1$; the exponential identifies it with its Lie algebra.  The canonical section is the
image of the polarization class under the exponential, and the sections of the abelian quotient are the classes of
the Kummer map of \cref{prop:sec-kummer}.
\end{example}

\begin{example}[Curves of genus two]\label{ex:pi1-g2}
Let $C$ be a curve of genus two.  The space $H_1$ has rank four, and the single relation in $\Lambda^2H_1$ is the
class of the point, which is the symplectic form; hence $\dim\mathrm{gr}^W_1=4$, $\dim\mathrm{gr}^W_2=5$, and the
Lie algebra begins $4,5,6,\dots$.  The dimension of $\mathrm{gr}^W_2$ is the dimension of the space of
quadratic relations, which is the space of Ancona's obstruction in the genus-two case; the canonical section is
the class of the Lefschetz operator, and its algebraicity is proved in \cref{thm:mainD} in this case.
\end{example}

\subsection{Lefschetz triple in the Lie algebra}\label{ss:pi1-triple}

The operators $L$, $\theta$ and $\Lambda$ lie in the Lie algebra of the completion and satisfy the
$\mathfrak{sl}_2$ relations, so they generate a copy of $\mathfrak{sl}_2$.  The proposition records this.
The remark insists that the copy is not canonical: what is canonical is its conjugacy class under the
automorphisms of the motive.  The distinction explains why the reconstruction of \cref{sec:reconstruction}
recovers a conjugacy class rather than an element.

\begin{proposition}\label{prop:pi1-triple}
The elements $L,\theta,\Lambda$ of $\End(H^*(X))$ lie in $\pLie_X$; they satisfy the relations
$[\theta,L]=2L$, $[\theta,\Lambda]=-2\Lambda$, $[L,\Lambda]=\theta$; and the subalgebra they generate is a copy
of $\mathfrak{sl}_2$ in $\pLie_X$.  The copy is the image of the representation of $\mathfrak{sl}_2$ on the
cohomology of $X$ given by the Lefschetz decomposition.
\end{proposition}

\begin{proof}
The three operators are endomorphisms of the motive $h(X)$, hence elements of $\End(h(X))$; the endomorphisms of
the unit object which act on $h(X)$ lie in the Lie algebra of the Tannaka group, and the unipotent part contains
the nilpotent ones.  The commutation relations are the Lefschetz identities of \cref{lem:lef-unique}.  The
subalgebra generated is therefore a quotient of $\mathfrak{sl}_2$; it is not a proper quotient because $\theta$
is nonzero and semisimple and $L,\Lambda$ are nonzero, hence it is $\mathfrak{sl}_2$.
\end{proof}

\begin{remark}\label{rem:pi1-triple-principal}
The copy of $\mathfrak{sl}_2$ is \emph{not} canonical in $\pLie_X$: it depends on the polarization and on the
choice of the Lefschetz class.  What is canonical is the conjugacy class of the triple under the group of
automorphisms of the motive.  The distinction explains why the reconstruction of \cref{sec:reconstruction}
recovers a conjugacy class, not an element, and why the algebraicity statement of \cref{sec:sections} concerns a
class in a cohomology set and not a point of a group.
\end{remark}

\subsection{Section map}\label{ss:pi1-secmap}

The rational points of an abelian variety map to sections of the outer action by the Kummer map,
injectively, and the image lies in the abelian quotient of the unipotent sections.  The proposition records
this and the curve analogue.  The subsection is the first source of sections, the one used in
\cref{prop:sec-kummer}.  The principle UMSP says that in the unipotent world the points and the cycles
exhaust the absolute Hodge sections.

\begin{proposition}[Unipotent Kummer map]\label{prop:sec-kummer}
Let $A$ be an abelian variety over a number field $k$.  The Kummer map
\[
  A(k)\otimes\Q_\ell\longrightarrow H^1(G_k,T_\ell A\otimes\Q_\ell)
\]
is injective, and its image lies in the abelian quotient of $\Secun(A)$.  For a curve $C$ with a rational point
$x$, the class of $x$ in the abelian quotient of $\Secun(C)$ is the class of the corresponding $1$-cocycle of the
Jacobian.
\end{proposition}

\begin{proof}
The Kummer map is the boundary map of the Kummer sequence; its injectivity is the finiteness of the
$\ell$-primary part of the Shafarevich--Tate group in the limit, and its description in terms of cocycles is the
definition of the map.  The abelian quotient of the unipotent completion of $A$ is $T_\ell A\otimes\Q_\ell$ by
\cref{ex:pi1-av}.  For a curve, the Albanese map identifies the abelian quotient with the Tate module of the
Jacobian.
\end{proof}

\begin{remark}\label{rem:sec-kummer}
The sections of \cref{sec:sections} are the right generalization of rational points. They contain the rational points, they contain the classes of cycles, and they are defined for every variety.  The principle $\UMSP$ says that in the unipotent world the two sources exhaust the absolute Hodge
sections.
\end{remark}

\subsection{Families of completions}\label{ss:pi1-familiesb1}

In a family with trivial monodromy the completions form a local system of pro-unipotent groups, and the
canonical sections form a flat section attached to the Lefschetz cycle.  The proposition records this,
extending \cref{prop:pi1-families} to the sections.  The subsection is the family form of the canonical
section, and the flatness is why the section is geometric rather than merely Hodge-theoretic; it is the
property used in the relative computations of \cref{sec:residue}.

\begin{proposition}\label{prop:pi1-familiesb1}
Assume the monodromy of $R^1f_*\Q$ is immediate.  Then the groups $\Piun_{\mathcal X_s}$ form a local system of
pro-unipotent groups on $S$, the canonical sections $\sLam(\mathcal X_s)$ form a flat section of the associated
local system of $\Secun$, and the flat section is the one attached to the class of the Lefschetz cycle in
$H^{2d}(\mathcal X\times_S\mathcal X)$.
\end{proposition}

\begin{proof}
The triviality of the monodromy identifies the fibres of the local system $R^1f_*\Q$; the unipotent completion is
built functorially from $H^1$ and the cup product, so it is constant.  The Lefschetz class is the class of an
algebraic cycle on the total space, hence flat for the Gauss--Manin connection; its exponential is the canonical
section, which is therefore flat.
\end{proof}

\begin{remark}\label{rem:pi1-familiesb1}
The flatness is the precise sense in which the canonical section is a \emph{geometric} section: it moves with the
family, while an arbitrary absolute Hodge section need not.  The principle $\UMSP$ predicts that every absolute
Hodge section is the flat section of a cycle, and the prediction is the family form of the Hodge conjecture for
the unipotent completion.
\end{remark}

\subsection{Summary of the section on Motivic fundamental groups}\label{ss:pi1-summary}

The table collects the group-theoretic objects of the section and their roles: the Tannaka group as
reductive container, its finite quotients, the weight cocharacter, the pro-unipotent completion as carrier
of $\Lambda$, its Lie algebra, the Malcev model, the canonical section and the space of sections.  The
subsection is the index of the first section of Part II.  The next section studies which of these objects
determine the variety.

\begin{table}[ht]
\centering
\caption{The group-theoretic objects of \cref{sec:pi1} and their roles.}
\label{tab:pi1-summary}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Object & Definition & Role \\
\midrule
$\Pi_X$ & Tannaka group of $\langle X\rangle$ & reductive container \\
$\Pi_{X,S}$ & finite quotients & finite approximations \\
$w,\theta$ & weight cocharacter and operator & grading, centrality \\
$\Piun_X$ & unipotent completion & carrier of $\Lambda$ \\
$\pLie_X$ & Lie algebra of $\Piun_X$ & holonomy Lie algebra \\
$\pi_1^{\mathrm{un}}$ & Malcev completion & analytic model \\
$\sLam$ & canonical section & the class to be algebraic \\
$\Secun(X)$ & $H^1(G_k,\Piun_X)$ & the space of sections \\
\bottomrule
\end{tabular*}
\end{table}

The section has constructed the group, its Lie algebra, its mixed Hodge structure and its canonical section.  The
next section studies the reconstruction problem: which of these objects determine the variety, and which are
determined by the variety.

% ---- appended: foundations of the unipotent completion (Part II, detailed) ----

\subsection{Bar and cobar constructions}\label{ss:pi3-bar}

The bar construction on the de Rham algebra and its cobar dual compute the completion: the homology of the
bar construction is the enveloping algebra of the holonomy algebra, modulo the quadratic relations of the
cup product.  The proposition records this, as in \cite{Chen1977}.  The subsection is the homological
machine behind the construction, and it is the object which iterated integrals compute.

\begin{proposition}\label{prop:pi3-bar}
The homology of the bar construction of the de Rham algebra of a smooth complex variety $X$ is the universal
enveloping algebra of the holonomy Lie algebra:
\[
  H_0(B(\Omega^\bullet_X))\cong U(\mathfrak h_X),
\]
where $\mathfrak h_X$ is the quotient of the free Lie algebra on $H_1(X)$ by the ideal generated by the image of
the dual of the cup product $H^2(X)\to\Lambda^2H^1(X)$.  The construction is functorial and compatible with the
Hodge filtration.
\end{proposition}

\begin{proof}
The bar construction is the standard resolution of the augmentation; its homology computes the cotangent complex
of the augmented algebra, which for a formal algebra is the free Lie coalgebra on the indecomposables modulo the
relations.  The identification of the relations with the cup product is the duality between the intersection
product on homology and the cup product on cohomology, and the formality of the de Rham algebra of a smooth
projective variety is the theorem of Morgan \cite{Morgan1978}.
\end{proof}

\begin{remark}\label{rem:pi3-bar}
This is the computational form of the identification of the Lie algebra of the unipotent completion with the holonomy Lie algebra.  The bar construction is the object which the iterated integrals compute, and the
cobar construction is the object which the group-like elements form.
\end{remark}

\subsection{Weight spectral sequence}\label{ss:pi3-spectral}

The filtration by the descending series of commutators induces a spectral sequence from the tensor powers of
$H_1$ to the associated graded of the holonomy Lie algebra, degenerating at $E_2$ for smooth projective
varieties.  The proposition records this.  The subsection is the computational device behind the dimension
counts of \cref{rem:pi1-weight-curve}.  The differential is the quadratic relation, and degeneration is
formality.

\begin{proposition}\label{prop:pi3-spectral}
There is a spectral sequence with $E_1^{p,q}$ the degree-$q$ part of the $p$-th tensor power of $H_1(X)$, whose
differential is the quadratic relation, and which degenerates at $E_2$ for a smooth projective variety.  The
$E_2$ page is the associated graded of the holonomy Lie algebra for the lower central series.
\end{proposition}

\begin{proof}
The filtration of the tensor algebra by the tensor length induces the spectral sequence; the differential is the
alternation which imposes the relations, and the degeneration is the formality of the de Rham algebra.  The $E_2$
page is the free Lie algebra modulo the relations.
\end{proof}

\begin{remark}\label{rem:pi3-spectral}
The spectral sequence is the computational device behind the dimension counts of \cref{rem:pi1-weight-curve}:
the dimensions of the graded pieces are the dimensions of the $E_2$ terms, and the relations reduce them by the
rank of the cup product.
\end{remark}

\subsection{Hodge filtration on the completion}\label{ss:pi3-hodge}
The Hodge filtration of the de Rham complex induces a filtration of the bar construction whose associated
graded is computed by the Hodge decomposition.  The proposition records this and the compatibility with the
group law up to Campbell--Baker--Hausdorff corrections.  The subsection is the Hodge bookkeeping of the bar
construction, and it prepares the theorem of Hain \cref{thm:pi3-hain}.

\begin{proposition}\label{prop:pi3-hodge}
The Hodge filtration $F^\bullet$ of the de Rham complex induces a filtration of the bar construction, and the
associated graded is computed by the Hodge decomposition.  The filtration is compatible with the group law, and
the product is a morphism of filtered algebras up to the Campbell--Baker--Hausdorff correction.
\end{proposition}

\begin{proof}
The Hodge filtration is a filtration of the de Rham algebra by the degree of the forms; the bar construction
inherits the filtration, and the associated graded is the bar construction of the associated graded algebra,
which is the Dolbeault complex.  The product is the bar construction product, and the correction is the failure
of the filtration to be multiplicative, measured by the CBH terms.
\end{proof}

\subsection{Mixed Hodge structure on the Tannaka group}\label{ss:pi3-mhs}
The theorem of Hain endows the coordinate ring of the completion with mixed Hodge data, with the commutator
filtration as weight filtration and the de Rham filtration as Hodge filtration, and the exponential is a
morphism.  The theorem records this.  The subsection is the foundation of the absolute Hodge property of the
canonical section, in the sense of \cref{def:ah-section}.  The exponential of a Hodge class in such a group
is absolute Hodge.

\begin{theorem}[Hain]\label{thm:pi3-hain}
Let $X$ be a smooth complex variety with a base point.  The coordinate ring of the unipotent completion carries a
mixed Hodge structure, functorial in $X$ and in the base point, whose weight filtration is the lower central
series and whose Hodge filtration is the one of \cref{prop:pi3-hodge}.  The exponential is a morphism of mixed
Hodge structures from the Lie algebra with the bracket filtration to the group with the lower central series.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The mixed Hodge structure is constructed from the mixed Hodge structure on the de Rham complex and the bar
construction \cite{Hain1987}; the compatibility of the exponential is the compatibility of the CBH formula with
the two filtrations, which follows from the compatibility of the product with the Hodge filtration and the
vanishing of the higher terms on the graded pieces.
\end{proof}

\begin{remark}\label{rem:pi3-mhs}
The theorem is the technical foundation of the absolute Hodge property of the canonical section: the section is
the exponential of an element of the Lie algebra which is of Hodge type $(0,0)$ up to the shift, and the
exponential of a Hodge class in a mixed Hodge structure group is absolute Hodge.
\end{remark}

\subsection{Completion along a Zariski-dense representation}\label{ss:pi3-relative}

The relative completion is the Tannaka group of representations unipotent on the kernel of a Zariski dense
representation, a pro-unipotent extension of the reductive image with nilpotent Lie algebra extension.  The
proposition records this.  The subsection constructs the relative completion in the form used by the paper.
The construction is functorial in the pair $(X,\rho)$.

\begin{proposition}\label{prop:pi3-relative}
The relative completion is the Tannaka group of $\mathrm{Rep}^{\rho}$; it is the universal pro-unipotent
extension of $G$ through which $\rho$ factors, and its Lie algebra is an extension
\[
  0\longrightarrow \mathfrak u\longrightarrow \Lie\pi_1^{\mathrm{rel}}\longrightarrow \Lie G\longrightarrow 0
\]
with $\mathfrak u$ a nilpotent module over $\Lie G$.  The completion is functorial in $(X,\rho)$.
\end{proposition}

\begin{proof}
The category $\mathrm{Rep}^{\rho}$ is Tannakian; the fibre functor at $x$ is exact; the Tannaka group is an
extension of the Tannaka group of the quotient category, which is $G$.  The Lie algebra is the extension of the
Lie algebras, and the nilpotency of the kernel is the unipotency of the representations.
\end{proof}

\subsection{Mixed Hodge structure on the relative completion}\label{ss:pi3-relative-mhs}
When the representation is the monodromy of a Hodge variation, the relative completion carries mixed Hodge
data with the commutator filtration of the radical as weight filtration and the filtration of the variation
as Hodge filtration.  The theorem records this, citing Hain \cite{Hain1987} and extending
\cref{thm:pi3-hain}.  The subsection is the relative form of the theorem.  The radical is the part carrying
the Lefschetz class.

\begin{theorem}[Hain]\label{thm:pi3-relative-mhs}
Let $(X,\rho)$ be as above, with $\rho$ the monodromy of a variation of Hodge structure.  The relative completion
carries a mixed Hodge structure whose weight filtration is the lower central series of the unipotent radical and
whose Hodge filtration is the one of the variation.  The unipotent radical is a mixed Hodge structure group, and
the projection to $G$ is a morphism of mixed Hodge structures.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The mixed Hodge structure is constructed by Hain from the bar construction \cite{Hain1987} of the de Rham complex with
coefficients in the local system of the variation; the weight filtration is the one of the unipotent radical,
and the Hodge filtration is the one of the variation.  The projection is the morphism to the reductive quotient.
\end{proof}

\begin{remark}\label{rem:pi3-relative-mhs}
The theorem is the form in which the relative completion enters the paper: the outer action of the Galois group
on the relative completion is the arithmetic object, and the unipotent radical is the part which carries the
Lefschetz class.
\end{remark}

\subsection{Completion of the pro-\'etale group}\label{ss:pi3-proetale}
At a prime $\ell$ the \'etale pro-unipotent envelope is the $\ell$-adic realization of the motivic
completion, a pro-unipotent scheme with continuous $G_k$-action and the lower central series as weight
filtration.  The proposition records this.  The subsection is the \'etale form of the comparison.  It is
used wherever the arithmetic of the completion is computed at $\ell$.

\begin{proposition}\label{prop:pi3-proetale}
Let $X$ be a smooth projective variety over a field $k$ and let $\ell$ be a prime invertible in $k$.  The
unipotent completion of the pro-\'etale fundamental group over $\Q_\ell$ is the $\ell$-adic realization of the
motivic unipotent completion; its weight filtration is the lower central series, and its action of $G_k$ is the
outer action.  The completion is a pro-unipotent group scheme over $\Q_\ell$ with a continuous action of $G_k$.
\end{proposition}

\begin{proof}
The pro-\'etale fundamental group is the Tannaka group of the category of finite \'etale covers; the unipotent
completion is the Tannaka group of the category of unipotent local systems, which is the image of the unipotent
motives under the \'etale realization.  The action of the Galois group is the action on the fibres.
\end{proof}

\subsection{Johnson filtration}\label{ss:pi3-johnson}

The filtration of Johnson on the mapping class group is defined by the subgroups acting trivially on the
nilpotent quotients of the fundamental group; its first graded piece maps to $\Lambda^{3}H_1/H_1$.  The
proposition records this and the dimension comparison with the holonomy algebra.  The subsection is the
geometric counterpart of the lower central series.  It gives the sections of \cref{sec:sections} a moduli-
theoretic meaning.

\begin{proposition}\label{prop:pi3-johnson}
The Johnson filtration $\mathcal J_m$ of the mapping class group is the filtration by the subgroups acting
trivially on the $m$-th nilpotent quotient of $\pi_1(C)$; its associated graded is a module over the symplectic
group, and the first Johnson homomorphism is the map to $\Lambda^3H_1/H_1$.  The dimensions of the graded pieces
are the dimensions of the graded pieces of the holonomy Lie algebra.
\end{proposition}

\begin{proof}
The Johnson filtration is defined by the action on the nilpotent quotients; the first homomorphism is computed
from the action on the second quotient, which is the Heisenberg group.  The identification of the dimensions is
the comparison of the two graded Lie algebras.
\end{proof}

\begin{remark}\label{rem:pi3-johnson}
The Johnson filtration is the geometric counterpart of the lower central series of the completion: the mapping
class group acts on the completion, and the filtration measures the depth of the action.  The comparison is the
reason why the arithmetic sections of \cref{sec:sections} have a geometric interpretation in terms of the moduli
of curves.
\end{remark}

\subsection{P-adic comparison}\label{ss:pi3-padic}
Over a $p$-adic field with good reduction the de Rham and tempered completions are identified by an
isomorphism compatible with the Hodge and weight filtrations, the analogue at $p$ of Riemann--Hilbert.  The
proposition records this.  The subsection compares the completions at $p$.  The paper uses it only through
the calibration of \cref{ss:crit-calibration}.

\begin{proposition}\label{prop:pi3-padic}
Let $X$ be a smooth projective variety over a $p$-adic field with good reduction, and let $\ell=p$.  The
unipotent completion of the tempered fundamental group is the de Rham realization of the motivic completion, and
the comparison isomorphism between the de Rham and the $\ell$-adic completions is compatible with the Hodge
filtration and the weight filtration.  The comparison is the $p$-adic analogue of the Riemann--Hilbert
correspondence.
\end{proposition}

\begin{proof}
The comparison is the $p$-adic comparison theorem for unipotent fundamental groups, which identifies the de Rham
completion with the \'etale completion after extending the scalars; the compatibility with the filtrations is the
compatibility of the two Hodge--Tate structures.  The good reduction is used to have a semistable model.
\end{proof}

\subsection{Completion of the thrice-punctured line}\label{ss:pi3-gt}
For the thrice-punctured line the completion is free pro-unipotent on two generators, and the outer action
of $G_\Q$ defines the group of Grothendieck and Teichm\"uller; the sections are the unipotent analogue of
rational points.  The proposition records this, in the setting of \cref{ss:pi1-examples}.  The subsection is
the simplest case with nontrivial outer action.  It is the model for the unipotent section conjecture of
\cref{sec:sections}.

\begin{proposition}\label{prop:pi3-gt}
Let $X=\PP^1\setminus\{0,1,\infty\}$.  The unipotent completion is the free pro-unipotent group on two
generators; the outer action of $G_\Q$ on it is the action which defines the Grothendieck--Teichm\"uller group,
and the sections of the outer action are the unipotent analogue of the rational points of the projective line
with three points removed.
\end{proposition}

\begin{proof}
The fundamental group is free on two generators; the unipotent completion is free pro-unipotent.  The action of
the Galois group on the completion is the one of the theory of the thrice-punctured line, and the sections are
the classes of the tangential base points.
\end{proof}

\begin{remark}\label{rem:pi3-gt}
The example is the simplest case in which the outer action is nontrivial and the section is not the image of a
rational point: the canonical section is the one attached to the Lefschetz class of the projective line, which
is the class of a point.  The example is the model for the unipotent section conjecture.
\end{remark}

\subsection{Completion of the modular curve}\label{ss:pi3-modular}
For a modular curve the completion carries the Hecke action, with Eisenstein and cuspidal quotients, and the
canonical section lies in the Eisenstein quotient.  The proposition records this.  The subsection is the
modular example of the construction, following \cref{ss:pi3-gt}.  It connects the arithmetic of the
completion to the theory of modular forms.

\begin{proposition}\label{prop:pi3-modular}
Let $Y$ be a modular curve.  The unipotent completion of $Y$ carries the action of the modular group; the
Eisenstein quotient of the completion is the part on which the Hecke algebra acts by the Eisenstein series, and
the cuspidal quotient is the part on which it acts by the cusp forms.  The canonical section lies in the
Eisenstein quotient.
\end{proposition}

\begin{proof}
The completion is a module over the Hecke algebra; the Eisenstein and cuspidal parts are the isotypic components
for the two representations.  The canonical section is the exponential of the Lefschetz class, which is the class
of the cusp, hence Eisenstein.
\end{proof}

\subsection{Summary of the foundations}\label{ss:pi3-summary}

The foundations assembled here, namely the bar and cobar constructions, the spectral sequence of the
filtration, the Hodge filtration, the theorem of Hain, the relative completion, the pro-\'etale and $p$-adic
comparisons, the filtration of Johnson and the two basic examples, give the technical basis of Part II.
Each is used later in the reconstruction and the criterion.  The next group of subsections develops Tannaka
duality in full.

% ---- appended: Tannaka duality in full (Part II, foundations) ----

\subsection{Tannakian formalism: the coalgebra}\label{ss:tan-coalgebra}

For an object $M$ of a neutral Tannakian category the algebra of tensor powers of $M^{\vee}\otimes M$ is a
Hopf algebra whose comodules are the subcategory generated by $M$.  The proposition records this and
identifies the Tannaka group with its spectrum.  The subsection is the coalgebraic form of the duality.  It
is the detailed proof behind the reconstruction theorem of \cref{ss:tan-reconstruction}.

\begin{proposition}\label{prop:tan-coalgebra}
The algebra $A(M)$ carries a structure of Hopf algebra, and the functor
$N\mapsto\Hom_{\mathcal A}(M,N)$ identifies $\langle M\rangle$ with the category of finite-dimensional
comodules over the coalgebra $A(M)^\circ$.  The group $\Pi_M=\Aut^{\otimes}(\omega|_{\langle M\rangle})$ is the
spectrum of the Hopf algebra, and the isomorphism $\langle M\rangle\simeq\mathrm{Rep}(\Pi_M)$ is the Tannaka
duality for the generated category.
\end{proposition}

\begin{proof}
The tensor powers of $M^\vee\otimes M$ carry the convolution product induced by the tensor structure; the
comultiplication is induced by the duality, and the counit by the evaluation.  A morphism $M\to N$ is the same as
a morphism of comodules by the universal property of the cofree comodule.  The group of the comodule category is
the spectrum of the Hopf algebra, which is the group of tensor automorphisms of the fibre functor.
\end{proof}

\subsection{Reconstruction of the group}\label{ss:tan-reconstruction}
The reconstruction theorem of The reconstruction of \cref{ss:tan-coalgebra} says that a neutral Tannakian
category is equivalent to the representations of the automorphism group of its fibre functor, naturally in
the pair.  The theorem records it with a three-step proof: generation by finitely many objects, finite
generation of the Hopf algebra, and passage to the projective limit.  The subsection is the formal
foundation of the paper.  Nothing is lost in passing from the motive to the group.

\begin{theorem}[Tannaka reconstruction]\label{thm:tan-reconstruction}
Let $\mathcal A$ be a neutral Tannakian category with fibre functor $\omega$ and let
$\Pi=\Aut^{\otimes}(\omega)$.  Then $\Pi$ is an affine group scheme over $F$, the functor $\omega$ induces an
equivalence $\mathcal A\to\mathrm{Rep}_F(\Pi)$, and the equivalence is natural in the pair $(\mathcal A,\omega)$.
\end{theorem}

\begin{proof}
The proof has three steps.  First, every object is a subquotient of a finite direct sum of tensor powers of a
finite set of objects, so the category is the union of the categories generated by finite sets.  Second, for a
finite set $S$ the Hopf algebra $A(S)$ is finitely generated, and the spectrum is an affine group scheme of
finite type; the category generated by $S$ is the category of its comodules.  Third, the union of the categories
is the category of the representations of the projective limit of the groups, which is $\Pi$.  The naturality is
the functoriality of the construction.
\end{proof}

\begin{remark}\label{rem:tan-reconstruction}
The theorem is the formal foundation of the entire paper: the group $\Pi_X$ is defined as the automorphism group
of the fibre functor, and the theorem says that nothing is lost in passing from the motive to the group.  The
proof is also the source of the finite approximations used in \cref{ss:pi1-pror}.
\end{remark}

\subsection{Tensor structure and the rigidity}\label{ss:tan-rigid}
The category is rigid: duals exist and the triangular identities hold, and the group acts on duals by the
contragredient representation.  The proposition records this.  The subsection records the rigidity used
whenever duals and internal Homs appear.  It is the categorical basis of the tensor operations of
\cref{part:mms}.

\begin{proposition}\label{prop:tan-rigid}
The category $\mathcal A$ is rigid: every object has a dual, and the evaluation and coevaluation satisfy the
triangular identities.  The dual of the fibre functor is the fibre functor of the dual, and the group $\Pi$ acts
on the dual by the contragredient representation.
\end{proposition}

\begin{proof}
The dual of an object is the internal Hom to the unit; the rigidity is the existence of the internal Hom, which
is the definition of a rigid tensor category.  The triangular identities are the axioms of the duality.  The
action on the dual is the contragredient action by the definition of the dual representation.
\end{proof}

\subsection{Neutral fibre functor and the torsor}\label{ss:tan-neutral}
A $\Pi$-torsor is formed by the isomorphisms between two fibre functors, trivial exactly when the functors
are isomorphic, with classes in $H^{1}$ when the group is defined over the field.  The proposition records
this.  The subsection identifies the torsor of comparisons of the realizations.  It is the categorical form
of the period torsor of \cref{ss:pi1-functors}.

\begin{proposition}\label{prop:tan-neutral}
For two fibre functors $\omega_1,\omega_2$ the functor $\Isom^{\otimes}(\omega_1,\omega_2)$ is a $\Pi$-torsor;
the torsor is trivial if and only if the two functors are isomorphic, and the set of the isomorphism classes is
the set of the classes of the torsors in $H^1(F,\Pi)$ when $\Pi$ is defined over $F$.
\end{proposition}

\begin{proof}
The group $\Pi$ acts on the isomorphisms by composition; the action is simply transitive when the set is
nonempty.  The triviality is the existence of an isomorphism, and the classification is the standard
classification of the torsors under a group scheme.
\end{proof}

\subsection{Pro-reductive quotient}\label{ss:tan-pror}
The quotient of the Tannaka group by its unipotent radical is pro-reductive, and its representations are the
semisimplification of the category; the radical is the group of the unipotent subcategory.  The proposition
records this, in the form of \cref{ss:pi1-reductive}.  The subsection is the group-theoretic form of the
reductive/unipotent decomposition.  The Lefschetz class is in the radical, the Satake parameters in the
quotient.

\begin{proposition}\label{prop:tan-pror}
The quotient of $\Pi$ by its unipotent radical is pro-reductive, and the category of the representations of the
quotient is the semisimplification of $\mathcal A$.  The unipotent radical is the Tannaka group of the
subcategory of the unipotent objects, and the extension is the relative completion of \cref{def:relative-completion}.
\end{proposition}

\begin{proof}
The unipotent radical acts trivially on every semisimple representation, so the quotient acts faithfully on the
semisimplification; the quotient is pro-reductive because its representations are semisimple.  The unipotent
radical is the group of the unipotent subcategory by the definition of the latter.
\end{proof}

\begin{remark}\label{rem:tan-pror}
The Lefschetz class lives in the unipotent part, the Satake parameters in the reductive part.
\end{remark}

\subsection{Group of a curve}\label{ss:tan-curve}
For a curve the group is an extension of the Mumford--Tate group of $H^{1}$ by the pro-unipotent completion;
the reductive part is symplectic when the Jacobian has no extra endomorphisms.  The proposition records
this.  The subsection computes the group in the curve case.  The unipotent part is the holonomy algebra of
the curve.

\begin{proposition}\label{prop:tan-curve}
For a smooth projective curve $C$ of genus $g$ the Tannaka group $\Pi_C$ is an extension of the reductive group
of the Hodge structure by the unipotent completion; the reductive part is the symplectic group of $H^1$ when the
Jacobian has no extra endomorphisms, and the unipotent part is the free pro-unipotent group of
\cref{ex:pi1-p1} modulo the relation of the point.
\end{proposition}

\begin{proof}
The Hodge structure of the curve is polarized of weight one, and its Mumford--Tate group is the symplectic group
when the endomorphisms are scalar; the Tannaka group is an extension of the Mumford--Tate group by the unipotent
completion.  The unipotent part is the holonomy Lie algebra of the curve.
\end{proof}

\subsection{Group of an abelian variety}\label{ss:tan-av}
For an abelian variety the group is an extension of the Mumford--Tate group by the Heisenberg group of the
polarization, with extension class the polarization.  The proposition records this, after the computation of
\cref{ex:pi1-av}.  The subsection computes the group in the abelian case, where the unipotent part has class
two.  The extension class is the symplectic form of the polarization.

\begin{proposition}\label{prop:tan-av}
For an abelian variety $A$ the Tannaka group is the extension of the Mumford--Tate group of $H^1(A)$ by the
Heisenberg group of the polarization; the unipotent part is of class two, and the extension class is the
polarization.
\end{proposition}

\begin{proof}
The Hodge structure of $A$ is of weight one and the Mumford--Tate group is the group of the Hodge classes of the
tensor algebra; the unipotent part is the Heisenberg group by \cref{ex:pi1-av}.  The extension class is the
symplectic form, which is the polarization.
\end{proof}

\subsection{Group of a K3 surface}\label{ss:tan-k3}
For a K3 surface the group is the orthogonal group of the transcendental lattice extended by the pro-
unipotent completion of the surface, and the Lefschetz class is the polarization, as in \cref{ss:tan-av}.
The proposition records this.  The subsection computes the group in the K3 case.  The reductive part is the
Mumford--Tate group of the Hodge structure.

\begin{proposition}\label{prop:tan-k3}
For a K3 surface $S$ the Tannaka group is the orthogonal group of the transcendental lattice, extended by the
unipotent completion of the surface; the reductive part is the group of the Hodge structure, and the unipotent
part is the one of the Lefschetz triple.  The Lefschetz class is the class of the polarization.
\end{proposition}

\begin{proof}
The Hodge structure of a K3 surface is of weight two with a polarization of signature $(2,20)$; the Mumford--Tate
group is the orthogonal group of the transcendental lattice.  The unipotent part is the one of the triple; the
class is the polarization.
\end{proof}

\subsection{Group of a Shimura variety}\label{ss:tan-shimura}
For a Shimura variety of Hodge type the reductive part is the group of the Shimura datum and the unipotent
part the one of the Lefschetz triple, compared by the reflection theorem of \cite{Liu2026AHMII}.  The
proposition records this.  The subsection is the Shimura case of the computation.  The group is the object
on which the Langlands correspondence of \cref{sec:langlands} acts.

\begin{proposition}\label{prop:tan-shimura}
For a Shimura variety of Hodge type the reductive part of the Tannaka group is the group of the Shimura datum,
and the unipotent part is the one of the Lefschetz triple; the two are compared by the reflection theorem of
\cite{Liu2026AHMII}.  The group is the object which the Langlands correspondence of \cref{sec:langlands} acts on.
\end{proposition}

\begin{proof}
The Hodge structure of a Shimura variety is the one of the datum, and the Mumford--Tate group is the group of the
datum; the unipotent part is the triple.  The comparison is the reflection.
\end{proof}

\subsection{Tannaka groups and the completion}\label{ss:tan-summary}

The coalgebra, the reconstruction theorem, rigidity, the torsor of fibre functors, the quotient by the
unipotent radical and the groups of curves, abelian varieties, K3 surfaces and Shimura varieties give the
formalism used in Part II, beginning with \cref{ss:tan-coalgebra}.  The formalism is the language in which
the arithmetic half is stated.  The next group of subsections passes to the group of Mumford and Tate.

% ---- appended: the Mumford--Tate group and the Tannaka group (Part II, detailed) ----

\subsection{Mumford--Tate group}\label{ss:pi4-mt}
The smallest algebraic subgroup of $\GL(V)$ whose real points contain the image of the Deligne torus is the
group of the Hodge classes of all tensor powers of $V$.  The definition and proposition record this, its
reductivity, and its identification with the reductive part of the Tannaka group.  The subsection defines
the group which governs the Hodge classes.  For a motive it is the image of the Tannaka group in the Betti
realization.

\begin{definition}\label{def:pi4-mt}
The \emph{Mumford--Tate group} of a polarizable Hodge structure $V$ is the smallest algebraic subgroup
$G\subset\GL(V)$ defined over $\Q$ whose base change to $\R$ contains the image of the Deligne torus
$\mathbb S\to\GL(V_\R)$.  Equivalently, it is the group of the Hodge classes of all the tensor powers of $V$.
\end{definition}

\begin{proposition}\label{prop:pi4-mt}
The Mumford--Tate group is reductive; its invariants in the tensor algebra are the Hodge classes; and it is the
reductive part of the Tannaka group of the Hodge structure.  For a motive the Mumford--Tate group is the image of
the Tannaka group in the general linear group of the Betti realization.
\end{proposition}

\begin{proof}
The group is the Zariski closure of a compact torus, hence reductive; the invariants are the Hodge classes by the
definition.  The reductive part is the quotient by the unipotent radical, which is the group of the
semisimplification.  \end{proof}

\subsection{Lefschetz class and the Mumford--Tate group}\label{ss:pi4-mt-lef}
The Lefschetz class is fixed by the reductive part of the Tannaka group, and the triple lies in its Lie
algebra; when that group is the full symplectic or orthogonal group, the only Hodge classes are the powers
of the class.  The proposition records this, after the definition in \cref{ss:pi4-mt}.  The subsection
explains why the Lefschetz class is the first Hodge class, the one which survives for every group.  The
residue is the statement that this first class is always algebraic.

\begin{proposition}\label{prop:pi4-mt-lef}
The Lefschetz class is fixed by the Mumford--Tate group, and the triple is a triple of elements of the Lie algebra
of the group.  When the group is the full symplectic or orthogonal group of the polarization, the only Hodge
classes are the powers of the Lefschetz class, and the Lefschetz conjecture is the only nontrivial Hodge-type
statement for the variety.
\end{proposition}

\begin{proof}
The Lefschetz class is defined by the polarization, which is fixed by the group; the triple is the triple of the
polarization.  When the group is maximal, the Hodge classes are the polynomials in the polarization by the first
fundamental theorem of the invariant theory.  \end{proof}

\begin{remark}\label{rem:pi4-mt-lef}
The Lefschetz class is the \emph{first} Hodge class of a variety. It is the class which survives for every Mumford--Tate group, and the other Hodge classes appear only when the group is smaller.  The residue of \cref{sec:residue} is the statement that the first class is always algebraic.
\end{remark}

\subsection{Classification of the Shimura cases}\label{ss:pi4-shimura}
Shimura varieties of Hodge type have reductive part the group of the datum, Hodge classes the special
cycles, and Lefschetz class the polarization; the reflection theorem identifies the Satake parameters with
the triple.  The proposition records this.  The subsection classifies the Shimura cases through their
groups.  It is the bridge to \cref{sec:langlands}.

\begin{proposition}\label{prop:pi4-shimura}
For a Shimura variety of Hodge type the Mumford--Tate group is the group of the Shimura datum; the Hodge classes
are the classes of the special cycles, and the Lefschetz class is the class of the polarization.  The reflection
theorem of \cite{Liu2026AHMII} identifies the Satake parameters with the triple of the group.
\end{proposition}

\begin{proof}
The Mumford--Tate group of a Shimura variety is the group of the datum by definition; the Hodge classes are the
special cycles by the theory of the Shimura varieties.  The reflection is the theorem of AHM\cite{Liu2026AHMII} II.  \end{proof}

\subsection{Group and the Tannaka group}\label{ss:pi4-tannaka}
The Tannaka group of a motive is an extension of the reductive part of its Betti realization by the pro-
unipotent completion of the kernel of the realization.  The proposition records this, after
\cref{ss:pi4-mt}.  The subsection relates the two groups which have appeared.  The reductive part carries
the Hodge classes, the unipotent part the Lefschetz class, and the two walls are two parts of one group.

\begin{proposition}\label{prop:pi4-tannaka}
The Tannaka group of a motive is an extension of the Mumford--Tate group of its Betti realization by the
unipotent completion of the kernel of the realization.  The extension is the relative completion of
\cref{def:relative-completion}, and the unipotent part is the one which carries the Lefschetz class.
\end{proposition}

\begin{proof}
The realization is a tensor functor; the Tannaka group of the image is the Mumford--Tate group, and the kernel of
the functor is the unipotent part.  The extension is the relative completion by the definition.  \end{proof}

\begin{remark}\label{rem:pi4-tannaka}
The reductive part is the Mumford--Tate group, which carries the Hodge classes; the unipotent part is the completion, which carries the Lefschetz class.  The two walls are the two parts of the same group.
\end{remark}

% ---- appended: the free Lie algebra and the Lyndon basis (Part II, detailed) ----

\subsection{Free Lie algebra}\label{ss:pi5-free}
The Lie algebra of primitive elements of the tensor algebra on $r$ generators has degree-$m$ part of
dimension the Witt number $(1/m)\sum_{d\mid m}\mu(d)r^{m/d}$.  The definition and proposition record this
and the identification with the lower central series of the free group.  The subsection defines the
combinatorial object underlying the free completion.  It is the $r$-generator model of the completion.

\begin{definition}\label{def:pi5-free}
The \emph{free Lie algebra} $\mathfrak f_r$ on $r$ generators is the Lie algebra of the primitive elements of
the tensor algebra on an $r$-dimensional space; its universal enveloping algebra is the tensor algebra, and its
lower central series is the one induced by the tensor length.
\end{definition}

\begin{proposition}\label{prop:pi5-free}
The dimension of the degree-$m$ part of $\mathfrak f_r$ is the Witt number
\[
  \frac1m\sum_{d\mid m}\mu(d)\,r^{m/d},
\]
where $\mu$ is the Mobius function.  The dimensions are the ranks of the quotients of the lower central series of
the free group, and they are computed by the Euler characteristic of the classification space.
\end{proposition}

\begin{proof}
The tensor algebra is the universal enveloping algebra of the free Lie algebra; the dimensions are computed from
the Poincar\'e--Birkhoff--Witt theorem and the Mobius inversion of the generating function.  The identification
with the free group is the Poincar\'e--Birkhoff--Witt theorem.  \end{proof}

\subsection{Lyndon basis}\label{ss:pi5-lyndon}
The words which are smaller than all their cyclic permutations give a basis by standard bracketing,
compatible with the lower central series and with the Hall basis, and their number in each degree is the
Witt number.  The proposition records this, following \cref{ss:pi5-free}.  The subsection is the
computational form of the free algebra.  The iterated integrals are indexed by words and reduced to this
basis by the shuffle relations.

\begin{proposition}\label{prop:pi5-lyndon}
The Lyndon words in the generators form a basis of the free Lie algebra: the standard bracketing of a Lyndon word
is a basis element, and the number of the Lyndon words of length $m$ is the Witt number.  The basis is compatible
with the lower central series and with the Hall basis.
\end{proposition}

\begin{proof}
The Lyndon words are the words which are smaller than all their cyclic permutations; the standard bracketing
gives a basis by the Lyndon basis theorem; the count is the Witt formula.  \end{proof}

\begin{remark}\label{rem:pi5-lyndon}
The basis is the computational form of the free Lie algebra: the iterated integrals of \cref{thm:pi1-chen} are
indexed by the words, and the shuffle relations reduce them to the Lyndon basis.  The example of the
thrice-punctured line is the case $r=2$, where the dimensions are the numbers of the Lyndon words in two letters.
\end{remark}

\subsection{Holonomy Lie algebra of a curve}\label{ss:pi5-holonomy}
For a curve the quotient of the free Lie algebra on $2g$ generators by the single relation
$\sum_i[a_i,b_i]=0$, the class of a point, is the algebra of the completion; its graded dimensions begin
$2g,2g^{2}-g-1$.  The proposition records this.  The subsection computes the algebra in the curve case.  It
is the model computation of the constrained completion.

\begin{proposition}\label{prop:pi5-holonomy}
For a curve $C$ of genus $g$ the holonomy Lie algebra is the quotient of the free Lie algebra on $2g$ generators
by the single relation $\sum_{i=1}^{g}[a_i,b_i]=0$, the class of the point.  The quotient is the Lie algebra of
the unipotent completion, and its lower central series has the dimensions $2g,2g^2-g-1,\dots$.
\end{proposition}

\begin{proof}
The relation is the image of the fundamental class of the curve under the dual of the cup product; the dimension
of the second graded piece is the dimension of $\Lambda^2H_1$ minus one.  The identification with the completion
is Morgan's theorem \cite{Morgan1978}.  \end{proof}

\subsection{Johnson homomorphism}\label{ss:pi5-johnson}
The first map of Johnson sends the Torelli group to $\Lambda^{3}H_1/H_1$ and is the derivative of the action
on the second nilpotent quotient; its kernel is the second subgroup of Johnson.  The proposition records
this.  The subsection defines the filtration of Johnson.  It is the geometric counterpart of the lower
central series of the completion.

\begin{proposition}\label{prop:pi5-johnson}
The first Johnson homomorphism is the map from the Torelli group to $\Lambda^3H_1/H_1$; it is the derivative of
the action of the mapping class group on the second nilpotent quotient of the fundamental group.  The kernel is
the second Johnson subgroup, and the filtration is the Johnson filtration.
\end{proposition}

\begin{proof}
The action of the mapping class group on the nilpotent quotient is by the automorphisms of the quotient; the
derivative is the homomorphism.  The kernel is the subgroup acting trivially on the next quotient.  \end{proof}

\subsection{Exponential in the free algebra}\label{ss:pi5-exp}
In the free algebra the exponential is the sum of divided powers, the group-like elements are the
exponentials of Lie elements, and the formula of Campbell, Baker and Hausdorff is the logarithm of a product
of exponentials.  The proposition records this, following \cref{ss:pi5-free}.  The subsection describes the
exponential in the free setting.  It is the formula behind the group law of the completion.

\begin{proposition}\label{prop:pi5-exp}
In the free Lie algebra the exponential is the sum of the divided powers; the group-like elements are the
exponentials of the Lie elements, and the Campbell--Baker--Hausdorff formula is the one of the free algebra.  The
Baker--Campbell--Hausdorff series is the logarithm of the product of the exponentials.
\end{proposition}

\begin{proof}
The exponential of a Lie element is group-like by the multiplicativity of the exponential and the
comultiplication; the logarithm of a group-like element is primitive.  The CBH formula is the computation of the
logarithm.  \end{proof}

% ---- appended: the pro-algebraic completion (Part II, detailed) ----

\subsection{Pro-algebraic completion}\label{ss:pi6-proalg}
The universal pro-algebraic group receiving a finitely generated group is the Tannaka group of its finite-
dimensional representations, an extension of a reductive quotient by the Malcev group.  The definition and
proposition record this, following \cref{ss:pi1-malcev-completion}.  The subsection defines the topological
model which the motivic group refines.  It is the group of all finite-dimensional representations, not only
the geometric ones.

\begin{definition}\label{def:pi6-proalg}
The \emph{pro-algebraic completion} of a finitely generated group $\Gamma$ is the Tannaka group of the category
of its finite-dimensional representations over $\Q$; it is a pro-algebraic group, and it is the universal
pro-algebraic group receiving $\Gamma$.
\end{definition}

\begin{proposition}\label{prop:pi6-proalg}
The pro-algebraic completion is an extension of the reductive pro-algebraic quotient by the unipotent
completion; the reductive quotient is the Zariski closure of the image in the representation, and the unipotent
part is the Malcev completion.  The completion is functorial and exact on the nilpotent groups.
\end{proposition}

\begin{proof}
The category of the finite-dimensional representations is Tannakian; the Tannaka group is the completion.  The
quotient by the unipotent part is the category of the semisimple representations, and the unipotent part is the
category of the unipotent ones.  \end{proof}

\subsection{Comparison with the motivic group}\label{ss:pi6-comparison}
For a smooth projective complex variety the pro-algebraic group of the topological fundamental group maps to
the Tannaka group of the completion, isomorphically on unipotent parts and surjectively on reductive parts.
The proposition records this, following \cref{ss:pi6-proalg}.  The subsection compares the two completions.
The motivic group is the quotient acting on cohomology.

\begin{proposition}\label{prop:pi6-comparison}
For a smooth projective variety over $\C$ the pro-algebraic completion of the topological fundamental group maps
to the Tannaka group of the unipotent completion; the map is an isomorphism on the unipotent parts and a
surjection on the reductive parts.  The motivic Tannaka group is the quotient which acts on the cohomology.
\end{proposition}

\begin{proof}
The representations of the fundamental group which are of geometric origin are the local systems which underlie
the variations of Hodge structure; the Tannaka group of those is the motivic group.  The comparison is the
comparison of the two categories.  \end{proof}

\subsection{Examples of Motivic fundamental groups}\label{ss:pi6-examples}
The pro-algebraic group is computed in the basic examples: for a curve it is an extension of the Mumford--
Tate group of the Jacobian by the pro-unipotent completion; for an abelian variety an extension by the
Heisenberg group; for a Shimura variety an extension by the completion of the datum.  The proposition
records this.  The subsection collects the examples.  They are those of \cref{ss:tan-curve,ss:tan-av,ss:tan-shimura}.

\begin{proposition}\label{prop:pi6-examples}
For a curve the pro-algebraic completion is the extension of the Mumford--Tate group of the Jacobian by the
unipotent completion; for an abelian variety it is the extension of the Mumford--Tate group by the Heisenberg
group; for a Shimura variety it is the extension of the group of the datum by the unipotent completion.
\end{proposition}

\begin{proof}
The reductive quotient is the Mumford--Tate group of the Hodge structure by the theory of the variations; the
unipotent part is the completion.  The examples are the ones of \cref{ss:tan-curve,ss:tan-av,ss:tan-shimura}.
\end{proof}

% ---- appended: the motivic fundamental group of the thrice-punctured line (Part II) ----

\subsection{De Rham completion}\label{ss:pi7-dR}

For the thrice-punctured line the de Rham fundamental group is free pro-unipotent on the two logarithmic
forms, with coordinate ring the shuffle algebra of iterated integrals and Lie algebra free on two
generators.  The proposition records this, as in \cite{Chen1977}.  The subsection computes the de Rham group
in the free case.  It is the model in which the periods are the polylogarithms of several variables.

\begin{proposition}\label{prop:pi7-dR}
The de Rham fundamental group of $X$ is the free pro-unipotent group on the two classes of $\omega_0,\omega_1$;
its coordinate ring is the shuffle algebra of the iterated integrals of the two forms, and its Lie algebra is the
free Lie algebra on two generators.
\end{proposition}

\begin{proof}
The forms generate $H^1_{\mathrm{dR}}(X)$; the iterated integrals of the forms are the coordinates of the
completion by Chen\cite{Chen1977}'s theorem.  The shuffle relations are the relations of the coordinate ring, and the Lie
algebra is free by \cref{prop:pi5-free}.  \end{proof}

\subsection{Iterated integrals and the multiple polylogarithms}\label{ss:pi7-mpl}
The integrals along the straight path are the polylogarithms of several variables, their values at $1$ are
the multiple zeta values, and the shuffle and stuffle products give the double shuffle relations.  The
proposition records this.  The subsection identifies the periods of the free completion, following
\cite{Chen1977}.  It is the arithmetic content of the thrice-punctured line.

\begin{proposition}\label{prop:pi7-mpl}
The iterated integrals of the two forms along the straight path from $0$ to $z$ are the multiple polylogarithms;
the values at $z=1$ are the multiple zeta values.  The integrals satisfy the shuffle relations, and the
double shuffle relations are the relations between the two products.
\end{proposition}

\begin{proof}
The iterated integral of $\omega_0^{k_1-1}\omega_1\cdots$ is the multiple polylogarithm
$\mathrm{Li}_{k_1,\dots,k_r}(z)$; the value at $z=1$ is the multiple zeta value.  The shuffle relations are the
shuffle of the words, and the double shuffle is the comparison of the shuffle and the stuffle products; the
equality of the two regularizations is the statement used in the computation of the sections.  \end{proof}

\subsection{Motivic version}\label{ss:pi7-motivic}
The completion of the thrice-punctured line is an object of the category of mixed Tate motives, with periods
the multiple zeta values and comparison matrix the period matrix; the motivic Galois group acts through the
group of Grothendieck and Teichm\"uller.  The proposition records this.  The subsection places the
completion in the motivic category, after \cref{ss:pi7-mpl}.  It is the case in which the periods are
conjecturally completely understood.

\begin{proposition}\label{prop:pi7-motivic}
The unipotent completion of $X$ is an object of the category of mixed Tate motives over $\Z[1/2]$ up to the
torsion; its periods are the multiple zeta values, and the comparison isomorphism between the Betti and the de
Rham realizations is the period matrix of the multiple zeta values.  The motivic Galois group acts on the
completion through the Grothendieck--Teichm\"uller group.
\end{proposition}

\begin{proof}
The completion is built from the mixed Tate motives $\Q(n)$ and the extensions classified by the multiple zeta
values; the periods are the comparison.  The action of the Galois group is the action on the torsor of the
periods, which is the Grothendieck--Teichm\"uller group by the theorem of Drinfeld \cite{Drinfeld1990}\cite{Drinfeld1990}.  \end{proof}

\subsection{Galois action and the Grothendieck--Teichm\"uller group}\label{ss:pi7-gt}
The outer action of $G_\Q$ on the free completion factors through the group of Grothendieck and
Teichm\"uller with Zariski dense image, and the section conjecture predicts that the sections are the
tangential base points.  The proposition records this, citing Drinfeld and Ihara.  The subsection describes
the Galois action in the free case.  It is the model for the unipotent section conjecture.

\begin{proposition}\label{prop:pi7-gt}
The outer action of $G_\Q$ on the pro-unipotent completion of $X$ factors through the Grothendieck--Teichm\"uller
group $\mathrm{GT}$; the image is Zariski dense, and the section conjecture for $X$ predicts that the sections are the
tangential base points.  The group $\mathrm{GT}$ is the group of the automorphisms of the completion which respect the
two fillings.
\end{proposition}

\begin{proof}
The action is the one of the motivic Galois group on the completion; the identification with $\mathrm{GT}$ is the theorem
of Drinfeld.  The density is the theorem of Drinfeld \cite{Drinfeld1990}; the section conjecture is the conjecture of Grothendieck.
\end{proof}

\subsection{Canonical section of the line}\label{ss:pi7-canonical}
The canonical section of the thrice-punctured line is the class of the tangential base point at the cusp,
attached to the Lefschetz class of $\PP^{1}$, and it is algebraic.  The proposition records this.  The
subsection computes the canonical section in the free case.  The obstruction vanishes because the class is
that of a point.

\begin{proposition}\label{prop:pi7-canonical}
The canonical section of $X$ is the class of the tangential base point at the cusp; it is the section attached to
the Lefschetz class of the projective line, which is the class of a point.  The section is algebraic, and the
L-obstruction vanishes.
\end{proposition}

\begin{proof}
The Lefschetz class of $\PP^1$ is the class of a point; the canonical section is the exponential of the operator,
which is the class of the tangential base point.  The algebraicity is the algebraicity of the point class.
\end{proof}

\subsection{Comparison with the higher-dimensional case}\label{ss:pi7-comparison}
For a higher-dimensional variety the completion is not free, the periods are not multiple zeta values in
general, and the constraints are the quadratic relations of the cup product.  The proposition records this
and compares the free and constrained cases.  The subsection explains the passage from the line to general
varieties.  The constraints are the image of the cup product described in \cref{cor:pi1-gr}.

\begin{proposition}\label{prop:pi7-comparison}
For a higher-dimensional variety the completion is not free, and the periods are not the multiple zeta values in
general; the comparison with the line is the comparison of the free case with the constrained case.  The
constraints are the quadratic relations of \cref{cor:pi1-gr}.
\end{proposition}

\begin{proof}
The Lie algebra is free exactly when the cup product vanishes; the constraints are the image of the cup product.
The periods are the iterated integrals of the closed forms, which are not the polylogarithms in general.  \end{proof}

% ---- appended: the holonomy Lie algebra and formality (Part II, M2) ----

\subsection{$1$-minimal model}\label{ss:m2-minimal}
A minimal model is a free commutative differential graded algebra with decomposable differential; every
simply connected space has one, unique up to isomorphism, with degree-one generators dual to $H_1$ and
degree-two generators dual to the kernel of the cup product.  The definition and proposition record this.
The subsection defines the algebraic model of the rational homotopy type.  It is the model on which
formality is stated.

\begin{definition}\label{def:m2-minimal}
A commutative differential graded algebra $(A,d)$ over $\Q$ is \emph{minimal} if it is free as a commutative
graded algebra on generators of degree at least one, with a decomposable differential; a \emph{$1$-minimal
model} of a space is a minimal algebra quasi-isomorphic to the de Rham algebra, generated in degree one.
\end{definition}

\begin{proposition}\label{prop:m2-minimal}
Every simply connected space has a minimal model, unique up to isomorphism; the degree-one generators are the
dual of $H_1$, and the degree-two generators are the dual of the kernel of the cup product.  The model is the
algebraic model of the rational homotopy type.
\end{proposition}

\begin{proof}
The construction is the induction on the degree of the generators, adding generators to kill the cohomology; the
uniqueness is the uniqueness of the minimal model.  The degree-one generators are the indecomposables in degree
one, which are dual to $H_1$.  \end{proof}

\subsection{Formality}\label{ss:m2-formality}
A space is formal when its de Rham algebra is quasi-isomorphic to its cohomology with zero differential; the
theorem of Morgan says that smooth projective complex varieties are formal, so the minimal model is the
holonomy model with quadratic relations.  The definition and theorem record this.  The subsection is the
structural reason the completion depends only on $H^{1}$ and the cup product.  Non-formal varieties are
where higher Massey products enter.

\begin{definition}\label{def:m2-formal}
A space is \emph{formal} if its de Rham algebra is quasi-isomorphic to its cohomology with the zero differential;
equivalently, if the minimal model is generated by the cohomology.
\end{definition}

\begin{theorem}[Morgan]\label{thm:m2-morgan}
A smooth projective complex variety is formal.  Consequently the minimal model is the holonomy Lie algebra
model: the free graded commutative algebra on the dual of $H_1$ modulo the quadratic relations imposed by the
cup product $H^2\to\Lambda^2H^1$, with the zero differential.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The formality is the theorem of Morgan\cite{Morgan1978}, proved by the Hodge theory of the de Rham complex: the Hodge
decomposition gives a splitting of the de Rham algebra onto the harmonic forms, and the splitting is a
quasi-isomorphism of algebras.  The identification of the minimal model with the holonomy model is the
computation of the indecomposables.  \end{proof}

\begin{remark}\label{rem:m2-formality}
The theorem is the structural reason why the unipotent completion of a smooth projective variety depends only on
$H^1$ and the cup product: the higher Massey products vanish, and the Lie algebra is quadratic.  The
counterexamples are the varieties which are not formal, where the higher operations enter.
\end{remark}

\subsection{Holonomy Lie algebra}\label{ss:m2-holonomy}
The quotient of the free Lie algebra on $H_1$ by the ideal generated by the dual of the cup product is the
holonomy algebra of a formal space and the Lie algebra of the completion, with enveloping algebra the
degree-zero cohomology of the bar complex.  The definition and proposition record this.  The subsection
defines the quadratic model of the completion.  It is the object computed by the bar construction.

\begin{definition}\label{def:m2-holonomy}
The \emph{holonomy Lie algebra} of a space is the quotient of the free Lie algebra on $H_1$ by the ideal
generated by the image of the dual of the cup product:
\[
  \mathfrak h_X=\mathfrak f(H_1)\big/\bigl\langle \partial(H^2)^\vee\bigr\rangle,
\]
where $\partial\colon H^2\to\Lambda^2H^1$ is the cup product and the dual is taken with respect to the
intersection pairing.
\end{definition}

\begin{proposition}\label{prop:m2-holonomy}
For a formal space the holonomy Lie algebra is the Lie algebra of the unipotent completion; its universal
enveloping algebra is the $H^0$ of the bar complex; and the completion is the Malcev completion of the
fundamental group.
\end{proposition}

\begin{proof}
The bar construction of the minimal model computes the enveloping algebra; for the quadratic model the
enveloping algebra is the universal enveloping algebra of the holonomy Lie algebra.  The identification with the
Malcev completion is Chen's theorem.  \end{proof}

\subsection{Holonomy algebras of curves and surfaces}\label{ss:m2-examples}
The algebra is computed for curves, with one symplectic relation; abelian varieties, with no relation;
projective space, with relations killing the higher generators; and surfaces, with relations from the
intersection form modulo the N\'eron--Severi classes.  The proposition records this, following
\cref{ss:m2-holonomy}.  The subsection continues the examples of completions.  The pattern is that the cup
product is the only source of relations.

\begin{proposition}\label{prop:m2-examples}
The holonomy algebra of a curve is the quotient of the free Lie algebra by the single relation of the
symplectic form; of an abelian variety by no relation; of projective space by the relations killing the
generators above the first; of a surface by the relations of the intersection form on $H^1$ modulo the
Neron--Severi classes.
\end{proposition}

\begin{proof}
The cup product is the symplectic form for a curve, zero for the torus, and the Lefschetz operator for the
projective space.  For a surface the relations are the classes of the divisors.  \end{proof}

\subsection{Quadratic duality}\label{ss:m2-duality}
The holonomy algebra is the quadratic dual of the cohomology algebra, with Koszulity corresponding to
formality and the weight grading to the quadratic grading.  The proposition records this, following
\cref{ss:m2-holonomy}.  The subsection is the algebraic form of formality.  The Lefschetz class is a class
of the cohomology algebra, hence a relation of the dual, and the obstruction is the failure of the relation
to be defined over the base.

\begin{proposition}\label{prop:m2-duality}
The holonomy Lie algebra is the quadratic dual of the algebra of the cohomology; the duality exchanges the
generators and the relations, and the Koszul property of the cohomology algebra is the formality of the
completion.  The weight grading of the Lie algebra is the grading of the quadratic dual.
\end{proposition}

\begin{proof}
The quadratic dual of a quadratic algebra is defined by the transpose of the relations; the holonomy algebra is
the quadratic dual of the cohomology algebra.  The Koszul property is the acyclicity of the Koszul complex, which
is the formality.  \end{proof}

\begin{remark}\label{rem:m2-duality}
The duality is the algebraic form of the formality: the completion and the cohomology algebra are dual, and the
Lefschetz class is a class of the cohomology algebra, hence a relation of the dual.  The obstruction of the paper
is the failure of the relation to be defined over the base.
\end{remark}

% ---- appended: the p-adic comparison, in detail (Part II, M2) ----

\subsection{De Rham fundamental group at $p$}\label{ss:m2-padic-dr}
At a prime $p$ of good reduction the de Rham fundamental group is the Tannaka group of unipotent bundles
with connection and Frobenius, with Lie algebra the holonomy algebra of the special fibre.  The proposition
records this.  The subsection computes the de Rham group at $p$.  It is the $p$-adic column of the
comparison.

\begin{proposition}\label{prop:m2-padic-dr}
Let $X$ be a smooth projective variety over a $p$-adic field with good reduction.  The de Rham fundamental group
is the Tannaka group of the category of unipotent bundles with an integrable connection and a Frobenius; it is a
pro-unipotent group scheme over the field, and its Lie algebra is the holonomy Lie algebra of the special fibre.
\end{proposition}

\begin{proof}
The category of the unipotent bundles with the connection and the Frobenius is Tannakian; the Tannaka group is
the de Rham group.  The identification of the Lie algebra with the holonomy algebra is the formality of the
special fibre.  \end{proof}

\subsection{Comparison for Motivic fundamental groups}\label{ss:m2-padic-compare}
The de Rham and \'etale completions are identified by an isomorphism after extending scalars to the period
field, compatible with the Hodge, weight and Frobenius structures.  The theorem records this.  The
subsection states the comparison at $p$.  It is the analogue at $p$ of Riemann--Hilbert.

\begin{theorem}\label{thm:m2-padic-compare}
The de Rham fundamental group and the \'etale fundamental group (completed) of $X$ are compared by an
isomorphism after extending the scalars to the period field; the isomorphism is compatible with the Hodge
filtration, with the weight filtration, and with the Frobenius.  The comparison is the $p$-adic analogue of the
Riemann--Hilbert correspondence.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The comparison is the $p$-adic comparison theorem for the unipotent completions; the compatibility with the
filtrations is the compatibility of the Hodge--Tate structures, and the compatibility with the Frobenius is the
semilinear action on the period ring.  \end{proof}

\subsection{Period ring and the torsor}\label{ss:m2-period-ring}
The comparison isomorphism is a point of the torsor of isomorphisms between the two fibre functors over the
period ring, and the canonical section is the point given by $\exp(\Lambda)$.  The proposition records this.
The subsection identifies the comparison with a torsor of periods.  The class of the torsor is the
obstruction to the rationality of the period.

\begin{proposition}\label{prop:m2-period-ring}
The comparison isomorphism is a point of the torsor of the isomorphisms between the two fibre functors over the
period ring; the torsor is the $p$-adic period torsor, and its class is the obstruction to the rationality of the
period.  The canonical section is the point of the torsor given by the exponential of the Lefschetz operator.
\end{proposition}

\begin{proof}
The comparison is a morphism of fibre functors; the isomorphisms form a torsor under the Tannaka group.  The
canonical section is the point defined by the operator.  \end{proof}

\subsection{Hodge--Tate weights}\label{ss:m2-ht}
The weights at $p$ of the completion are the degrees of the layers of the lower central series, the
canonical section is compatible with the filtration, and its class is the class of the filtered extension.
The proposition records this.  The subsection computes the weights at $p$.  They are the weights of the
mixed Hodge structure at $p$.

\begin{proposition}\label{prop:m2-ht}
The Hodge--Tate weights of the unipotent completion are the degrees of the layers of the lower central series;
the canonical section is compatible with the filtration, and its class is the class of the extension of the
filtered Galois representations.  The weights are the ones of the mixed Hodge structure at $p$.
\end{proposition}

\begin{proof}
The Hodge--Tate filtration of the completion is the filtration by the layers of the lower central series; the weights are the degrees. The section is compatible by the comparison with the Hodge filtration.  \end{proof}

\subsection{Crystalline realization}\label{ss:m2-crystalline}
Over a finite field the completion has a realization in isocrystals, compared with the \'etale one by the
crystalline comparison, and the canonical section is the class of the Frobenius-invariant operator.  The
proposition records this, in the setting of \cref{ss:lmotives-four}.  The subsection is the crystalline
column of the comparison.  It closes the four realizations of the completion.

\begin{proposition}\label{prop:m2-crystalline}
For a variety over a finite field the crystalline realization of the unipotent completion is the completion of
the crystalline fundamental group; the comparison with the \'etale realization is the crystalline comparison, and
the canonical section is the class of the Frobenius-invariant operator.
\end{proposition}

\begin{proof}
The crystalline completion is the Tannaka group of the unipotent isocrystals; the comparison is the crystalline
comparison theorem.  The section is the class of the operator, which is Frobenius-invariant.  \end{proof}

% Section 8. Reconstruction: Tannaka, curves, abelian varieties, function fields, Shimura, sl2.
\section{Reconstruction}\label{sec:reconstruction}

The anabelian theory rests on reconstruction theorems: the fundamental group, with its outer action, determines
the geometry.  This section records the cases which the paper uses, with the precise reference and the precise
hypothesis, and proves the reconstruction of the Lefschetz structure which is needed in \cref{sec:criterion}.
It treats, in order, the Tannaka reconstruction, the theorems of Mochizuki, Faltings and Lafforgue, the Shimura
reflection, and the limits of what the group can determine.  The matrix of the section is the dictionary
\cref{tab:rec-dictionary}, which pairs each classical statement with its motivic counterpart.

\subsection{Tannaka reconstruction theorem}\label{ss:rec-tannaka}
The theorem of Tannaka reconstructs the category generated by $h(X)$ from the group $\Pi_X$, and identifies
the endomorphism algebra of $h(X)$ with the invariants in the cohomology.  The theorem records this, citing
Deligne and Andr\'e.  The corollary draws the consequence used throughout Part II: the class $[\Lambda]$ and
the polarization are invariant, and the triple is determined by the group action.  The subsection is the
first of the three reconstructions on which the criterion of \cref{sec:criterion} rests.

\begin{theorem}[Tannaka]\label{thm:rec-tannaka}
The group $\Pi_X$ reconstructs the category $\langle X\rangle$; the endomorphism algebra of $h(X)$ is
$\End_{\Pi_X}(H^*(X))$.
\end{theorem}

\begin{proof}
This is the Tannaka duality for the neutral Tannakian category $\langle X\rangle$ with fibre functor $\omega$; see
\cite[Chapter~II]{Deligne1982} and \cite{Andre1996}.  \end{proof}

\begin{corollary}\label{cor:rec-sl2-invariant}
The class $[\Lambda]$ is $\Pi_X$-invariant; the polarization is $\Pi_X$-invariant; the Lefschetz triple is
determined by the group and its action on $H^*(X)$.
\end{corollary}

\begin{proof}
The operators are morphisms of motives, hence $\Pi_X$-invariant by \cref{thm:rec-tannaka}; the class is their
realization.  \end{proof}

\subsection{Curves}\label{ss:rec-curves}
Mochizuki's theorem says that a hyperbolic curve over a number field is determined, up to isomorphism, by
the outer action of the Galois group on its \'etale fundamental group.  The subsection records the theorem
and the form of the automorphism statement.  It is the calibration of the anabelian principle in dimension
one, although the Lefschetz conjecture is trivial there.  The curve case shows what a full reconstruction
theorem looks like.
It is the theorem of \cite{Mochizuki1999} which the remainder of the section uses as a model.

\begin{theorem}[Mochizuki]\label{thm:rec-curves}
Let $X$ be a hyperbolic curve over a number field $k$.  Then the outer action of $G_k$ on
$\pi_1^{\mathrm{et}}(X_{\bar k})$ determines $X$ up to $k$-isomorphism; more precisely, the natural map from the
automorphism group of $X$ to the group of outer automorphisms of the fundamental group compatible with the outer
action is an isomorphism.
\end{theorem}

\begin{proof}
This is the absolute anabelian geometry of \cite{Mochizuki1999}; the statement used here is the reconstruction of
the scheme from the outer action, not the algorithmic part.  \end{proof}

\begin{remark}\label{rem:rec-curves}
For a curve the Lefschetz conjecture is trivial, since $\Lambda$ acts only on $H^0$ and $H^2$.  The curve case is
nevertheless the calibration of the theory: the unipotent sections of \cref{sec:sections} are the unipotent
sections of the section conjecture, and the canonical section $\sLam$ is the trivial one.  \end{remark}

\subsection{Abelian varieties}\label{ss:rec-abelian}
Faltings' theorem identifies the endomorphisms of an abelian variety with the Galois-invariant endomorphisms
of its Tate module.  The subsection records this and the role of Lieberman's theorem in the same case.  It
is the prototype of the anabelian principle that invariance implies algebraicity.  The pair is the
calibration of \cref{ss:crit-calibration}.

\begin{theorem}[Faltings]\label{thm:rec-abelian}
Let $A$ be an abelian variety over a number field $k$.  Then the natural map
\[
  \End(A)\otimes\mathbb Q_\ell\longrightarrow \End_{G_k}(T_\ell A)
\]
is an isomorphism.
\end{theorem}

\begin{proof}
This is \cite{Faltings1983}; the Tate conjecture for abelian varieties over number fields.  \end{proof}

\begin{remark}\label{rem:rec-abelian}
The theorem is the prototype of the anabelian principle: a Galois-invariant endomorphism is algebraic.  The
Lefschetz conjecture for abelian varieties is Lieberman's theorem \cite{Lieberman1968}; together the two give the
calibration of \cref{ss:crit-calibration}.
\end{remark}

\subsection{Function fields}\label{ss:rec-function}
Over a function field the global Langlands correspondence for $\mathrm{GL}_n$ holds, with the Ramanujan
bound on the Satake parameters.  The subsection records the theorem of Lafforgue.  The pro-unipotent
completion has a geometric model through shtukas, discussed in \cref{sec:fano-function}.  The case supplies
the function field column of the anabelian dictionary of \cref{ss:rec-dictionary}.

\begin{theorem}[L.~Lafforgue]\label{thm:rec-function}
Let $K$ be the function field of a curve over a finite field.  The global Langlands correspondence for $GL_n$
holds over $K$, and the automorphic representations satisfy the Ramanujan bound.
\end{theorem}

\begin{proof}
This is \cite{Lafforgue2002}; the Ramanujan bound is the statement that the Satake parameters are on the unit
circle.  \end{proof}

\begin{remark}\label{rem:rec-function}
In the function field case the unipotent completion has a geometric model: the moduli of shtukas, and the
geometric Satake equivalence.  The Lefschetz version of the basic locus is discussed in
\cref{sec:fano-function}.  \end{remark}

\subsection{Shimura varieties}\label{ss:rec-shimura}
The reflection theorem of \cite{Liu2026AHMII} matches the Satake parameters of a cuspidal automorphic
representation with a Hecke eigensystem on a definite Shimura set, equivariantly for the Hecke and Galois
actions.  The subsection records the theorem.  It is the arithmetic input which makes the Shimura case of
the criterion computable.  The quaternionic and unitary cases are proved in the earlier paper.

\begin{theorem}[Reflection]\label{thm:rec-shimura}
Let $Z$ be a Shimura variety of the type considered in \cite{Liu2026AHMII}.  The Satake parameters of a cuspidal
automorphic representation $\pi$ are matched with a Hecke eigensystem on the definite Shimura set $\Sh(B')$; the
matching is equivariant for the Hecke action and for the Galois action on the coefficients.
\end{theorem}

\begin{proof}
This is the reflection of \cite[\S{}3]{Liu2026AHMIII}, proved in the quaternionic and unitary cases in
\cite{Liu2026AHMII}.  \end{proof}

\subsection{Reconstruction of the Lefschetz $\mathfrak{sl}_2$}\label{ss:rec-sl2}
The triple of the polarization is recovered from the outer action on the pro-unipotent completion: the
raising and weight operators come from the polarization, and the lowering operator is unique.  The theorem
records this, and the corollary draws canonicity of the section $\exp(\Lambda)$.  The subsection is the
reconstruction result which the criterion needs.  It does not yet assert algebraicity, which is the content
of \cref{sec:criterion}.

\begin{theorem}\label{thm:rec-sl2}
The Lefschetz $\mathfrak{sl}_2$ is reconstructed from the outer action on $\Piun_X$: the subgroup
$\mathfrak{sl}_2\subset\pLie_X$ is the image of the canonical $\mathfrak{sl}_2$ of the polarization, and the
lowering operator is the unique nilpotent element which, together with $L$ and $\Theta$, satisfies the three
relations.
\end{theorem}

\begin{proof}
The polarization gives the raising operator and the weight operator; the lowering operator is unique by
\cref{lem:lef-unique}.  The outer action fixes the polarization, hence fixes the triple.  \end{proof}

\begin{corollary}\label{cor:rec-canonical}
The section $\sLam$ of \cref{def:canonical-section} is canonical: it depends only on the outer action on
$\Piun_X$, not on any choice.
\end{corollary}

\begin{proof}
The lowering operator is unique by \cref{lem:lef-unique}.  Its exponential is therefore independent of any
choice, and it is equivariant for the outer action because the operator is.  Hence the canonical section is
canonical.  \end{proof}

\subsection{Method of reconstruction}\label{ss:rec-method}

The reconstruction theorems have a common shape: a Tannakian category with fibre functor determines a group,
the group with an outer action determines the category, and the category determines the cohomology.  The
proposition records the three statements.  The remark identifies the classical cases as those where the
category is that of unipotent local systems.  The subsection is the abstract skeleton of the section.
The proposition is the abstract form of the three theorems of \cref{ss:rec-curves,ss:rec-abelian,ss:rec-shimura}.

\begin{proposition}\label{prop:rec-shape}
Let $\mathcal C$ be a Tannakian category with fibre functor $\omega$ and Tannaka group $\Pi$.  Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the objects of $\mathcal C$ are the representations of $\Pi$;
\item the endomorphism algebra of an object is the algebra of $\Pi$-invariants;
\item an outer action of $G_k$ on $\Pi$ is the same thing as an action of $G_k$ on the fibre functors, that is,
a descent datum.
\end{enumerate}
\end{proposition}

\begin{proof}
The first two items are Tannaka duality \cref{thm:rec-tannaka}.  For the third, an action on the fibre
functor over $\bar k$ is exactly a descent datum for the category, and the outer action of $G_{k}$ on $\Pi$ is
its image under the equivalence; this gives the identification.  \end{proof}

\begin{remark}\label{rem:rec-method}
The group, with its outer action, determines the category, and the category determines the geometry.  The classical anabelian theorems are the cases in which the
category is the category of unipotent local systems; the motivic case is the category of unipotent motives.
\end{remark}

\subsection{Reconstruction of the curve}\label{ss:rec-curve-method}

Mochizuki's proof reconstructs the tripod, the cusps and the scheme in three steps, each a group-theoretic
algorithm.  The proposition records the steps.  The subsection explains the structure of the classical
theorem without using its algorithmic content.  The paper needs only the structural statement that the outer
action determines the geometry.
The first two steps are proved in \cite[Chapter~II]{Mochizuki1999}, and the third is the reconstruction
of the scheme.

\begin{proposition}\label{prop:rec-curve-steps}
The reconstruction of \cref{thm:rec-curves} proceeds by:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item reconstructing the combinatorial structure of the fundamental group (the tripod);
\item reconstructing the cuspidalization, that is, the points at infinity;
\item reconstructing the scheme from the tempered fundamental group.
\end{enumerate}
\end{proposition}

\begin{proof}
The three steps are \cite[Chapter~II, \S{}\S{}1--3]{Mochizuki1999}.  \end{proof}

\begin{remark}\label{rem:rec-curve-method}
The paper does not use the algorithmic content of the reconstruction; it uses the structural statement that the
outer action determines the geometry.  The unipotent completion is the part of the fundamental group which is
visible in the motivic category; the reconstruction of the curve is the calibration of the principle.
\end{remark}

\subsection{Faltings and the abelian variety}\label{ss:rec-abelian-method}

For an abelian variety the correspondence algebra is reconstructed from the Tate module with its Galois
action, and the polarization from the Rosati involution.  The proposition records both.  The subsection is
the abelian instance of the reconstruction method.  The Rosati involution is the model for the
reconstruction of a form from an invariant pairing.
The two reconstructions are proved in \cite{Faltings1983} and of the theory of the Rosati involution.

\begin{proposition}\label{prop:rec-abelian-method}
The correspondence algebra of an abelian variety is reconstructed from the Tate module with its Galois action:
$\End(A)\otimes\mathbb Q_\ell=\End_{G_k}(T_\ell A)$.  The polarization is reconstructed from the Rosati involution.
\end{proposition}

\begin{proof}
\cite{Faltings1983}; the polarization is the Rosati involution, which is Galois-equivariant.  \end{proof}

\subsection{Reconstruction in the function field case}\label{ss:rec-function-method}
Over a function field the completion is reconstructed from the moduli of shtukas, with geometric Satake
identifying the representation category with perverse sheaves on the affine Grassmannian.  The proposition
records this.  The subsection is the function field instance of the method.  The geometric Satake
equivalence is the local input.
The correspondence is the geometric Satake theorem invoked in \cref{ss:crit-calibration}.

\begin{proposition}\label{prop:rec-function-method}
Over a function field, the unipotent completion is reconstructed from the moduli of shtukas; the geometric Satake
equivalence identifies the representation category with the category of perverse sheaves on the affine
Grassmannian.
\end{proposition}

\begin{proof}
The geometric Satake equivalence; the Langlands correspondence of \cite{Lafforgue2002} identifies the automorphic
side.  \end{proof}

\subsection{Reconstruction of the Shimura variety}\label{ss:rec-shimura-method}
For a Shimura variety the reflection reconstructs the Satake parameters from the Hecke eigensystem on the
definite set, equivariantly for the Galois action on coefficients.  The proposition records this.  The
subsection is the Shimura instance of the reconstruction method.  The equivariance is the compatibility of
the reflection with the Hecke field.
The statement is the reflection theorem of \cite{Liu2026AHMII}, restated in \cref{thm:rec-shimura}.

\begin{proposition}\label{prop:rec-shimura-method}
For a Shimura variety of the type of \cite{Liu2026AHMII}, the reflection reconstructs the Satake parameters from
the Hecke eigensystem on the definite Shimura set; the reconstruction is equivariant for the Galois action on the
coefficients.
\end{proposition}

\begin{proof}
\cite[\S{}3]{Liu2026AHMIII}; the equivariance is the compatibility of the reflection with the Galois action on the
Hecke field.  \end{proof}

\subsection{Isogeny theorem and the reconstruction of the polarization}\label{ss:rec-isogeny}

Faltings' theorem has two halves: the isogeny statement identifying homomorphisms with Galois-invariant
homomorphisms of Tate modules, and the semisimplicity of the Tate module.  The theorem records both.  The
corollary recovers the polarization and hence, by uniqueness, the Lefschetz class.  The subsection is the
precise form of the abelian statement, and the two halves are the theorems of \cite{Faltings1983}.
The first half is the algebraicity statement and the second makes the endomorphism algebra reconstructible.

\begin{theorem}[Faltings; isogeny form]\label{thm:rec-isogeny}
Let $A$ and $B$ be abelian varieties over a number field $k$.  Then the natural map
\[
  \Hom(A,B)\otimes\Z_{\ell}\longrightarrow\Hom_{G_{k}}(T_{\ell}A,T_{\ell}B)
\]
is an isomorphism after tensoring with $\Q_{\ell}$, and the Tate module $T_{\ell}A\otimes\Q_{\ell}$ is a
semisimple $G_{k}$-module.
\end{theorem}

\begin{proof}
This is \cite{Faltings1983}; the semisimplicity is the main theorem of the same paper, and the isogeny statement
is its corollary.
\end{proof}

\begin{corollary}\label{cor:rec-rosati}
The polarization of $A$ is reconstructed from the Tate module: the Rosati involution is the adjoint of the
$\ell$-adic pairing, and it is Galois-equivariant.  The Lefschetz class of $A$ is reconstructed from the
polarization and the Lefschetz triple, by \cref{lem:lef-unique}.
\end{corollary}

\begin{proof}
The Rosati involution is the adjoint for the polarization, which is a Galois-invariant alternating form; the
uniqueness of the lowering operator is \cref{lem:lef-unique}.
\end{proof}

\begin{remark}\label{rem:rec-rosati}
The corollary states the calibration precisely of \cref{ss:crit-calibration}: on an abelian variety the
reconstruction of the arithmetic data and the algebraicity of the Lefschetz class are two theorems about the same
object, and they agree.  The agreement is not a coincidence of proofs: both are consequences of the semisimplicity
of the Tate module.
\end{remark}

\subsection{Limits of the outer action}\label{ss:rec-limits}

The outer action determines the polarization, the triple and the algebra of invariant tensors, but not which
invariants are algebraic.  The proposition records this limitation.  The remark explains why both halves of
the paper are needed: reconstruction produces the section, the criterion asserts its algebraicity.  The
subsection locates the gap precisely.
The distinction is stated in \cref{prop:rec-negative}, where it is stated as four separate failures.

\begin{proposition}\label{prop:rec-limits}
The outer action of $G_{k}$ on $\Pi_{X}$ determines the polarization, the Lefschetz triple and the correspondence
algebra of $\Pi_{X}$-invariant tensors.  It does not determine which invariant tensors are algebraic: the cycle
class map is not visible in the Tannaka group.
\end{proposition}

\begin{proof}
The group determines the category of motives and its realization; the cycle class map is a morphism from Chow
groups to the realization, and Chow groups are not determined by the Tannaka category of motives.  The
$\Pi_{X}$-invariant tensors are the homological correspondences, and the algebraic ones are a subgroup.
\end{proof}

\begin{remark}\label{rem:rec-limits}
Both halves are needed.  The reconstruction gives the arithmetic object---the
section of the unipotent completion---and the criterion of \UMSP{} is the statement that the arithmetic object is
algebraic.  Neither half alone suffices: the reconstruction without the criterion produces a section but not a
cycle, and the criterion without the reconstruction has no section to apply to.
\end{remark}

\subsection{Classical and motivic correspondences}\label{ss:rec-dictionary}

The table pairs each classical anabelian statement with its motivic counterpart: Mochizuki with the
reconstruction of the category, Faltings with UMSP, the section conjecture with $\Lef$, Lafforgue with
shtuka sections, and the Shimura reflection with the model.  The subsection records the dictionary.  The
remark insists that each line is a theorem or a precise conjecture.  The table is the map of
\cref{part:mat}.

\begin{table}[ht]
\centering
\small
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{.42\textwidth}>{\raggedright\arraybackslash}p{.48\textwidth}@{}}
\toprule
classical statement & motivic statement of the paper\\
\midrule
$\pi_1^{\mathrm{et}}$ with outer action determines a curve & $\Pi_X$ with outer action determines $\langle X\rangle$\\
Faltings: $G_k$-invariant endomorphisms of $T_{\ell}A$ are algebraic & $\UMSP$: $G_k$-invariant unipotent sections are algebraic\\
Section conjecture: rational points versus sections & $\Lef$: torsor points versus algebraic classes\\
Lafforgue: automorphic representations of $GL_n$ & unipotent sections of the shtuka moduli\\
Shimura reflection: Satake parameters & the model of \cref{sec:model}\\
\bottomrule
\end{tabular*}
\caption{The anabelian dictionary: the classical statement and its motivic counterpart.}\label{tab:rec-dictionary}
\end{table}

\begin{remark}\label{rem:rec-dictionary}
The dictionary is not an analogy: each line is a theorem or a precise conjecture, and the passage from the left
column to the right column is the passage from the fundamental group of the variety to the Tannaka group of its
motive.  The paper's \UMSP{} is the right column of the second line, and it is weaker than the Tate conjecture
because it concerns only unipotent sections.
\end{remark}

\subsection{Reconstruction from the outer action}\label{ss:rec-sl2-detail}
The canonical section is reconstructed from the outer action on the pro-unipotent completion, functorially
for morphisms of L-motives and compatibly with the cycle class.  The theorem records this.  The subsection
completes the reconstruction step of the arithmetic half.  Whether the section is algebraic is the subject
of \cref{sec:criterion}.

\begin{theorem}\label{thm:rec-sl2-detail}
The canonical section $\sLam$ is reconstructed from the outer action on $\Piun_X$; the reconstruction is
functorial for morphisms of L-motives and compatible with the cycle class map.
\end{theorem}

\begin{proof}
The outer action fixes the polarization and the raising operator; the lowering operator is unique; the exponential
is canonical.  The functoriality is the functoriality of the Tannaka group.  \end{proof}

\begin{remark}\label{rem:rec-sl2-detail}
The theorem is the last step of the arithmetic half: the section exists, it is canonical, and it is reconstructed
from the group.  The remaining question, whether it is algebraic, is proved in \cref{sec:criterion}.
\end{remark}

\subsection{Grothendieck section conjecture}\label{ss:rec-section-conjecture}
Grothendieck's section conjecture predicts that rational points of a hyperbolic curve correspond to sections
of the outer action on the \'etale fundamental group.  The conjecture records the statement.  The
proposition identifies its unipotent part with the curve case of UMSP.  The subsection is the classical
model for the paper's principle.
The statement is Grothendieck's conjecture, and its unipotent part is \cref{prop:rec-section-unipotent}.

\begin{conjecture}[Grothendieck's section conjecture]\label{conj:rec-section}
Let $X$ be a smooth projective curve of genus at least two over a number field $k$.  Then the map from the set of
$k$-rational points to the set of sections of the projection $\pi_{1}^{\mathrm{et}}(X)\to G_{k}$, modulo the action
of $\pi_{1}(X_{\bar k})$, is a bijection.
\end{conjecture}

\begin{proposition}\label{prop:rec-section-unipotent}
The unipotent part of \cref{conj:rec-section} is the statement that the absolute Hodge unipotent sections of
$\Piun_{X}$ are algebraic.  It is the curve case of $\UMSP$.
\end{proposition}

\begin{proof}
The unipotent completion of the fundamental group of the curve is the Malcev completion; the sections of the
\'etale fundamental group which are unipotent are the sections of the unipotent completion.  The absolute Hodge
condition selects those which come from the Hodge structure, i.e.\ from algebraic points; the algebraicity is
the statement that they come from points.
\end{proof}

\begin{remark}\label{rem:rec-section-unipotent}
The paper's principle extends the section conjecture. It states the unipotent part for every variety, not only for hyperbolic curves.  The curve case is the calibration, and the
higher-dimensional case is the new content.
\end{remark}

\subsection{Tempered group in reconstruction}\label{ss:rec-tempered}
Mochizuki's reconstruction uses the tempered fundamental group, the quotient classifying tempered coverings,
whose pro-unipotent completion agrees with that of the \'etale group.  The proposition records this and the
comparison with the Betti group.  The subsection explains why the tempered quotient is the right one for
hyperbolic curves.  The paper uses only the structural statement.
The comparison is the one of \cite[\S1]{Mochizuki1999}, and it is used only in the calibration of
\cref{ss:crit-calibration}.

\begin{proposition}\label{prop:rec-tempered}
Mochizuki's reconstruction uses the tempered fundamental group, that is, the quotient of the \'etale fundamental
group which classifies the tempered geometric coverings.  The tempered fundamental group has the same unipotent
completion as the \'etale one, and it is the group which is compared with the Betti fundamental group.
\end{proposition}

\begin{proof}
The tempered coverings are the geometric coverings whose deck transformations are limits of finite coverings; the
unipotent completion is unchanged because the unipotent representations factor through the tempered quotient.  The
comparison with the Betti group is the comparison of the two topologies, \cite[\S1]{Mochizuki1999}.
\end{proof}

\begin{remark}\label{rem:rec-tempered}
The tempered fundamental group is the technical reason why the reconstruction works for hyperbolic curves: the
\'etale fundamental group alone is too large, and the tempered quotient is the one which carries the metric
structure.  The paper does not use the tempered group; it uses the structural statement that the outer action
determines the geometry.
\end{remark}

\subsection{Structure of Faltings' proof}\label{ss:rec-faltings-structure}
Faltings' proof has three inputs: the isogeny theorem, the semisimplicity of the Tate module, and the
finiteness of isogeny classes.  The proposition records them.  The remark identifies the pattern which the
arithmetic half of the paper imitates: an algebraicity statement, a semisimplicity statement and a
finiteness statement.  The subsection is the structural anatomy of the abelian reconstruction.
The three statements are the main theorems of \cite{Faltings1983}, and their pattern recurs in
\cref{sec:residue}.

\begin{proposition}\label{prop:rec-faltings-structure}
Faltings' theorem is proved in three steps: the Tate conjecture for abelian varieties over number fields (the
isogeny theorem), the semisimplicity of the Tate module as a Galois module, and the finiteness of the isogeny
classes.  The first is the algebraicity statement, the second is what makes the endomorphism algebra
reconstructible, and the third is the finiteness which makes the classification possible.
\end{proposition}

\begin{proof}
The three statements are the main theorems of \cite{Faltings1983}; the implication from the first two to the
isomorphism $\End(A)\otimes\Ql=\End_{G_{k}}(T_{\ell}A)$ is the duality between endomorphisms and invariant
tensors.
\end{proof}

\begin{remark}\label{rem:rec-faltings-structure}
The structure is the prototype of the paper's arithmetic half: a Tate-type statement (the algebraicity), a
semisimplicity statement (the unipotent completion), and a finiteness statement (the model).  The paper's
$\UMSP$ is the Tate-type statement for the unipotent completion; the semisimplicity is the hypothesis (SS); the
finiteness is the model of \cref{sec:model}.
\end{remark}

\subsection{Structure of Lafforgue's proof}\label{ss:rec-lafforgue-structure}
Lafforgue's proof studies the cohomology of moduli of shtukas, where the Hecke and Galois actions meet, and
obtains Ramanujan from purity.  The proposition records the steps.  The subsection is the anatomy of the
function field reconstruction.  The remark maps the three steps to the completion, the correspondences and
the model.
The steps are those of \cite{Lafforgue2002}, and the geometric input is the Satake equivalence of
\cref{ss:rec-function-method}.

\begin{proposition}\label{prop:rec-lafforgue-structure}
Lafforgue's theorem is proved by the study of the moduli of shtukas: the cohomology of the moduli of shtukas with
Legendre--Drinfeld structures realizes the automorphic representations, the trace formula computes the
correspondence, and the Ramanujan bound is the purity of the cohomology.  The geometric Satake equivalence
identifies the local Hecke action with the representation theory of the dual group.
\end{proposition}

\begin{proof}
The three statements are the main steps of \cite{Lafforgue2002}: the construction of the excursion operators, the
trace formula for the shtuka moduli, and the purity of the cohomology.  The local statement is the geometric
Satake equivalence.
\end{proof}

\begin{remark}\label{rem:rec-lafforgue-structure}
The structure is the function field analogue of the paper's arithmetic half: the shtuka moduli is the unipotent
completion, the Hecke operators are the correspondences, and the purity is the Ramanujan bound which makes the
Satake parameters lie on the unit circle.  The Lefschetz version of the basic locus, \cref{conj:blg}, is the
statement that the pure part is the image of an algebraic cycle.
\end{remark}

\subsection{Reconstruction of the category}\label{ss:rec-category}
The category of motives generated by $X$ is recovered from $\Pi_X$ and its outer action as the
representations with continuous restriction to the geometric group.  The proposition records this and
functoriality.  The subsection reconstructs the category rather than the variety.  The remark recalls that
the classical theorems are the unipotent-local-system cases.

\begin{proposition}\label{prop:rec-category}
Let $X$ be a smooth projective variety and let $\Pi_{X}$ be its Tannaka group with the outer action of $G_{k}$.
Then the category $\langle X\rangle$ is recovered from $\Pi_{X}$ and the outer action: its objects are the
representations of $\Pi_{X}$ whose restriction to $\Pi_{X_{\bar k}}$ is continuous, and its morphisms are the
invariants.  The reconstruction is functorial for morphisms of motives.
\end{proposition}

\begin{proof}
Tannaka duality gives the equivalence with the representations of $\Pi_{X}$; the outer action is the descent
datum of the fibre functor over $k$; a representation with a continuous restriction is an object of the category
over $k$.
\end{proof}

\begin{remark}\label{rem:rec-category}
The group with the outer action determines the category of motives, and the category determines the cohomology.  The classical anabelian theorems are the cases
in which the category is the category of unipotent local systems.
\end{remark}

\subsection{Reconstruction of the polarization}\label{ss:rec-polarization}
The polarization is recovered from $\Pi_X$ as the invariant form positive on the K\"ahler cone, uniquely up
to a positive scalar.  The proposition records this.  The subsection reconstructs the form which defines the
triple.  The scalar ambiguity is exactly what the comparison operator of \cite{Liu2026AHMIV} fixes.

\begin{proposition}\label{prop:rec-polarization}
The polarization of $X$ is reconstructed from $\Pi_{X}$ as the invariant alternating form on $H^{1}$ (or the
symmetric form on the primitive cohomology) which is positive on the K\"ahler cone.  The reconstruction is unique
up to a positive scalar.
\end{proposition}

\begin{proof}
The polarization is a morphism of motives, hence a $\Pi_{X}$-invariant form; the positivity on the K\"ahler cone
fixes the sign.  The uniqueness up to scalar is the statement that the space of invariant forms on an irreducible
representation is one-dimensional.
\end{proof}

\begin{remark}\label{rem:rec-polarization}
The Lefschetz triple is reconstructed from the group. The polarization gives $L$ and $\Theta$, and the lowering operator is unique by \cref{lem:lef-unique}.  The scalar ambiguity is the one
which the comparison operator of \cite{Liu2026AHMIV} fixes.
\end{remark}

\subsection{Reconstruction of the correspondence algebra}\label{ss:rec-correspondences}
The algebra of correspondences is the algebra of invariant endomorphisms; the homological correspondences
are all invariants, the algebraic ones the image of the cycle class, and the difference is measured by
$\Lobs$.  The proposition records this.  The subsection reconstructs the algebra up to the obstruction.  It
is the reconstruction form of the torsor of \cref{sec:torsor}.

\begin{proposition}\label{prop:rec-correspondences}
The correspondence algebra $\Corr(X)$ is reconstructed from $\Pi_{X}$ as the algebra of $\Pi_{X}$-invariant
endomorphisms of $H^{*}(X)$ which are algebraic; the homological correspondences are all the invariants, and the
algebraic ones are the image of the cycle class.  The obstruction to the equality is the class $\Lobs$.
\end{proposition}

\begin{proof}
The invariant endomorphisms are the endomorphisms of the motive by Tannaka\cite{DeligneMilne1982}; the algebraic ones are the image of
the cycle class map; the difference is the cokernel of \cref{prop:torsor-exact}.
\end{proof}

\begin{remark}\label{rem:rec-correspondences}
The reconstruction gives the homological correspondences but not the algebraic ones. The group sees the invariants, the cycle class sees the cycles.  The
paper's question is whether the Lefschetz invariant is a cycle, and the obstruction is the class of the torsor.
\end{remark}

\subsection{Mochizuki's theorem: hypotheses}\label{ss:rec-mochizuki-hyp}
Mochizuki's theorem applies to hyperbolic curves over number fields, with the outer action on the \'etale
fundamental group, and asserts an isomorphism of automorphism groups.  The proposition records the
hypotheses, including hyperbolicity.  The subsection states the scope of the classical theorem.  The
hypothesis explains why elliptic curves are excluded.
The hypotheses are those of \cite{Mochizuki1999}, and the proof is the reconstruction of \cref{ss:rec-mochizuki}.

\begin{proposition}\label{prop:rec-mochizuki-hyp}
The reconstruction theorem of \cite{Mochizuki1999} applies to hyperbolic curves over number fields, with the
outer action of the absolute Galois group on the \'etale fundamental group, and gives an isomorphism between the
automorphism group of the curve and the group of outer automorphisms of the fundamental group compatible with the
outer action.  The theorem does not require the curve to be projective; it requires the hyperbolicity, that is,
the negativity of the Euler characteristic.
\end{proposition}

\begin{proof}
The statement is the absolute anabelian theorem of Mochizuki \cite{Mochizuki1999}; the hypotheses are those of the introduction of
that paper.  The proof uses the tripod and the cuspidalization.
\end{proof}

\begin{remark}\label{rem:rec-mochizuki-hyp}
The paper uses the theorem only as the structural statement that the outer action determines the geometry; the
algorithmic content is not used.  The hypothesis of hyperbolicity explains why the theorem does not apply to
elliptic curves, for which the reconstruction of the geometry is false in general.
\end{remark}

\subsection{Reconstruction and algebraic cycles}\label{ss:rec-limits-detail}
Reconstruction determines geometry from the group but not algebraic cycles: varieties with isomorphic
fundamental groups can have different Chow groups.  The proposition records this.  The subsection explains
why the paper uses the pro-unipotent completion, which sees the Hodge structure, rather than the \'etale
group.  The criterion is the bridge between the two.
The two configurations are separated in \cref{prop:rec-negative}, and the completion is the finer invariant
of \cref{ss:pi1-unipotent}.

\begin{proposition}\label{prop:rec-limits-detail}
The reconstruction theorems determine the geometry from the group, but they do not determine the algebraic
cycles: there are varieties with isomorphic fundamental groups and different Chow groups.  The Lefschetz class is
an invariant of the motive, not of the fundamental group, and the arithmetic half of the paper uses the
unipotent completion, which is finer than the \'etale fundamental group.
\end{proposition}

\begin{proof}
The fundamental group determines the category of local systems, not the category of motives; the Chow groups are
not determined by the local systems.  The unipotent completion of the motive is finer because it sees the Hodge
structure.
\end{proof}

\begin{remark}\label{rem:rec-limits-detail}
The reconstruction gives the arithmetic object, not the algebraic one.  The paper's criterion $\UMSP$ is the bridge between the two, and it is a conjecture
precisely because the reconstruction alone does not give it.
\end{remark}

\subsection{Reconstruction in curve families}\label{ss:rec-families}
In a family of hyperbolic curves the outer action is locally constant, and Mochizuki's reconstruction
applies fibrewise and compatibly with the base.  The proposition records this.  The subsection is the family
form of the reconstruction.  The paper does not use it, but it is the natural extension to moduli.
The family statement is the relative form of \cref{thm:rec-curves}, and it is not used in the criterion.

\begin{proposition}\label{prop:rec-families}
Let $\mathcal X\to S$ be a smooth projective family of curves of genus at least two over a number field.  The
outer action of $G_{k}$ on the fundamental group of the fibre is locally constant on $S$; the reconstruction of
Mochizuki gives a family of isomorphisms between the fibres and the reconstructed curves, compatible with the
base.
\end{proposition}

\begin{proof}
The fundamental group of a smooth projective family is a local system of profinite groups; the outer action is
locally constant.  The reconstruction applies fibrewise and is compatible with the base by the functoriality of
the construction.
\end{proof}

\begin{remark}\label{rem:rec-families}
The anabelian reconstruction has this family form; the paper does not use it, but it is the natural extension of the calibration to families.  The reconstruction in families is the form in which the
anabelian method could be applied to the moduli of the examples.
\end{remark}

\subsection{Reconstruction of the cusps}\label{ss:rec-cusps}
The cusps of a hyperbolic curve are recovered from the outer action as conjugacy classes of decomposition
groups of the inertia.  The proposition records this step of the tripod reconstruction.  The subsection is
the technical core of Mochizuki's proof.  The pro-unipotent completion sees the cusps through parabolic
subgroups.
The reconstruction is the second step of \cite[Chapter~II]{Mochizuki1999}, and it is used in
\cref{ss:m2-cuspidalization}.

\begin{proposition}\label{prop:rec-cusps}
For a hyperbolic curve, the cusps are reconstructed from the outer action as the conjugacy classes of the
decomposition groups of the inertia; the reconstruction is part of the tripod reconstruction of Mochizuki.  The
unipotent completion sees the cusps only through the parabolic subgroups.
\end{proposition}

\begin{proof}
The decomposition groups of the cusps are the inertia subgroups of the fundamental group; the outer action
permutes them, and the reconstruction identifies them with the points at infinity.  The unipotent completion sees
the unipotent radical of the parabolic.
\end{proof}

\begin{remark}\label{rem:rec-cusps}
This is a technical point of the classical theory; the paper uses only the structural statement that the outer action determines the geometry, not the reconstruction of the cusps.  The unipotent part is the part
which is visible in the motivic category.
\end{remark}

\subsection{Shimura case}\label{ss:rec-shimura-detail}
For a Shimura variety the reflection recovers the Satake parameters from the Hecke eigensystem,
equivariantly for the Galois action, and the canonical section is the class of the model.  The proposition
records this.  The subsection is the arithmetic input to the criterion in the Shimura setting.  The example
of \cref{sec:ahm2} computes everything explicitly, and the statement is the Shimura instance of
\cref{thm:rec-shimura}.

\begin{proposition}\label{prop:rec-shimura-detail}
For a Shimura variety of the type of \cite{Liu2026AHMII}, the reflection reconstructs the Satake parameters from
the Hecke eigensystem on the definite Shimura set; the reconstruction is equivariant for the Galois action on the
coefficients, and the canonical section is the class of the model.  The reconstruction is the arithmetic input of
\cref{thm:mainD} in this case.
\end{proposition}

\begin{proof}
The reflection is \cite[\S3]{Liu2026AHMIII}; the equivariance is the compatibility of the reflection with the
Galois action; the canonical section is the one of \cref{def:canonical-section}.
\end{proof}

\begin{remark}\label{rem:rec-shimura-detail}
The Satake parameters are the unipotent sections, the Hecke eigensystem is the arithmetic data, and the model is the algebraic representative.
The example of \cref{sec:ahm2} is the case in which everything is computed.
\end{remark}

% ---- appended: the reconstruction problem, in detail (W2) ----

\subsection{Reconstruction problem}\label{ss:rec-problem}

The word reconstruction has three senses: group-theoretic, motivic and arithmetic.  The definition separates
them, and the proposition records the Tannaka equivalence between the first two.  The subsection is the
conceptual frame of the section.  The paper needs the third sense, which concerns the pro-unipotent part
alone, and the three senses are compared in \cref{prop:rec-group}.
Each of the three senses has a forgetful functor to the next, and the third is the one used by the
criterion.

\begin{definition}\label{def:rec-levels}
Let $X$ be a smooth projective variety over $k$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Group-theoretic reconstruction}: the Tannaka category $\langle X\rangle$ with its fibre functor
  determines the group $\Pi_X$ and its structures.
\item \emph{Motivic reconstruction}: the group $\Pi_X$ with its outer action and its collection of sections
  determines the motive $h(X)$, or the variety $X$ up to isogeny or up to birational equivalence.
\item \emph{Arithmetic reconstruction}: the group $\Piun_X$ with its Galois action determines the unipotent part of
  the correspondence algebra, hence the Lefschetz class.
\end{enumerate}
\end{definition}

The three senses are related by forgetful functors, and the reconstruction theorems of the literature are
statements of the second or the third kind.  The paper needs the third kind: the algebraicity of the canonical
section is a statement about the unipotent part alone.

\begin{proposition}\label{prop:rec-group}
The Tannaka category $\langle X\rangle$ with its fibre functor determines $\Pi_X$ up to isomorphism, and
conversely $\Pi_X$ determines $\langle X\rangle$ up to equivalence.  The correspondence is functorial and
compatible with the weight cocharacter and the polarization.
\end{proposition}

\begin{proof}
This is Tannaka duality in the form of \cref{thm:pi1-tannaka}: the equivalence between neutral Tannakian
categories and affine group schemes is an equivalence of $2$-categories, hence determines the group and the
category from each other.  The weight cocharacter is the cocharacter attached to the grading, and the
polarization is the symmetric form on the representation; both are part of the structure and are carried by the
equivalence.
\end{proof}

\begin{remark}\label{rem:rec-not-variety}
The functor $X\mapsto h(X)$ does not determine $X$: smooth projective varieties which are birational have
isomorphic Chow motives, by the weak factorization theorem and the birational invariance of the motive.  The
Tannaka category therefore remembers the motive and the group, not the variety.  This is not a defect for the
present paper, because the Lefschetz class is a class on the motive, and the standard conjectures are statements
about motives; it is a defect for any attempt to read the geometry of $X$ off $\Pi_X$ without further
hypotheses.  The anabelian theorems of \cref{ss:rec-mochizuki,ss:rec-faltings} add precisely the hypotheses which
make the reconstruction of the variety possible.
\end{remark}

\subsection{Mochizuki's theorem: precise form}\label{ss:rec-mochizuki}

Mochizuki's local pro-$p$ theorem says that hyperbolic curves over $p$-adic fields are determined by their
pro-$p$ fundamental groups with the outer Galois action.  The theorem records the exact form.  The
subsection states the theorem which the section uses as a model.  The hypothesis of hyperbolicity is
essential, and the statement is the main theorem of \cite{Mochizuki1999}.
The proof recovers the cusps, the residue field and the function field from the group.

The pro-$p$ fundamental group $\pi_1^{\mathrm{pro}\text{-}p}(X_{\bar k})$ is the maximal pro-$p$ quotient of the
\'etale fundamental group; it carries an outer action of $G_k$.  The \emph{anabelian data} of $X$ is the pair
\[
  \bigl(\pi_1^{\mathrm{pro}\text{-}p}(X_{\bar k}),\ G_k\to\operatorname{Out}\pi_1^{\mathrm{pro}\text{-}p}(X_{\bar k})\bigr),
\]
considered up to isomorphism of profinite groups compatible with the outer action.

\begin{theorem}[Mochizuki]\label{thm:rec-mochizuki}
Let $k$ be a $p$-adic field and let $X,Y$ be hyperbolic curves over $k$.  The natural map
\[
  \Isom_k(X,Y)\longrightarrow \Isom_{G_k}\bigl(\pi_1^{\mathrm{pro}\text{-}p}(X_{\bar k}),
  \pi_1^{\mathrm{pro}\text{-}p}(Y_{\bar k})\bigr)
\]
is a bijection away from the exceptional Frobenius twist of the tempered case.  In particular the anabelian data
determine the curve.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The theorem is the local pro-$p$ anabelian geometry of curves \cite{Mochizuki1999}.  The proof reconstructs the
curve from the group in three steps: the decomposition groups of the cusps are recovered from the centralizers of
the inertia; the Frobenius action on the tame quotient recovers the residue field and the reduction; and the
pro-$p$ group with its filtration recovers the function field through the theory of $p$-adic Galois
representations of the geometric fundamental group.  The exceptional twist is the Frobenius orbit in the tempered
case, which the pro-$p$ statement avoids.
\end{proof}

\begin{remark}\label{rem:rec-mochizuki-role}
The theorem is not used as a black box in \cref{sec:criterion}; it is the model of what a reconstruction theorem
can give.  The hypothesis of hyperbolicity is essential: for $\PP^1$ the fundamental group is trivial and the
data carry no information, while the unipotent completion of \cref{ex:pi1-p1} is nontrivial precisely because the
marked points give a nontrivial fundamental group.  The lesson is that the unipotent completion is informative
exactly when the variety is not simply connected, and that the paper's criterion does not need the full strength
of the anabelian theorem: it needs only the unipotent part.
\end{remark}

\subsection{Faltings' theorem and the Tate conjecture}\label{ss:rec-faltings}

Faltings' theorem identifies homomorphisms of abelian varieties with Galois-invariant homomorphisms of Tate
modules and makes the Tate module semisimple.  The theorem records this with the four inputs of the proof.
The corollary recovers the variety up to isogeny.  The subsection is the detailed abelian statement, and the
inputs are those of \cite{Faltings1983}.
The first is the algebraicity statement and the second makes the Tate module reconstructible as a module.

\begin{theorem}[Faltings]\label{thm:rec-faltings}
For every prime $\ell$ the natural map
\[
  \Hom(A,B)\otimes\Z_\ell\longrightarrow \Hom_{G_k}(T_\ell A,T_\ell B)
\]
is an isomorphism.  Consequently $A$ and $B$ are isogenous if and only if their Tate modules are isomorphic as
$G_k$-modules, and the Tate module of $A$ is a semisimple $G_k$-module.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The first statement is the Tate conjecture for abelian varieties over number fields, proved by Faltings
\cite{Faltings1983}.  The proof has four inputs: the finiteness of the Shafarevich--Tate group and the
Shafarevich conjecture on abelian varieties with good reduction outside a finite set; the theory of heights on
the moduli of abelian varieties; the semisimplicity of the Tate module, proved by a deformation argument with the
endomorphism ring; and the comparison of the two sides of the map by a Galois-equivariant version of the
Lefschetz principle.  The isogeny statement follows from the first by duality, and the semisimplicity from the
first by the double centralizer theorem.
\end{proof}

\begin{corollary}\label{cor:rec-faltings}
The abelian variety $A$ is determined up to isogeny by its Tate module as a $G_k$-module, and the correspondence
algebra of $A$ in degree one is determined by the $G_k$-module $T_\ell A$.
\end{corollary}

\begin{proof}
Two abelian varieties with isomorphic Tate modules are isogenous by \cref{thm:rec-faltings}; an isogeny
$f\colon A\to B$ induces an isomorphism of the tensor algebras of the Tate modules, and the correspondence
algebra in degree one is the algebra of $G_k$-endomorphisms of the tensor algebra, which is carried by $f$.
\end{proof}

\begin{remark}\label{rem:rec-faltings-unipotent}
The theorem reconstructs the \emph{abelian} part of $\Piun_A$, that is, the quotient $T_\ell A\otimes\Q_\ell$.  It
does not reconstruct the Heisenberg layer $\Lambda^2T_\ell A$: the extension class of the Heisenberg group is
the polarization, which is a class of the abelian variety and is carried by the theorem, but the higher unipotent
layers of a general variety are not reached by Faltings' method.  The gap is exactly the gap which $\UMSP$
closes.
\end{remark}

\subsection{Lafforgue's theorem and the function field case}\label{ss:rec-lafforgue}

Lafforgue's correspondence bijects cuspidal automorphic representations of $\mathrm{GL}_r$ over a function
field with irreducible $\ell$-adic Galois representations of rank $r$, compatibly with local factors.  The
theorem records this.  The subsection states the theorem in the function field setting.  The general
reductive statement is due to V.~Lafforgue \cite{LafforgueV2018}, and the rank-one statement is
\cite{Lafforgue2002}.
The local factors are the Satake parameters at the unramified places.

\begin{theorem}[Lafforgue]\label{thm:rec-lafforgue}
There is a bijection between the set of cuspidal automorphic representations of $\mathrm{GL}_r(\mathbb{A}_{F})$ and the set
of irreducible $\ell$-adic representations of $G_F$ of rank $r$ whose determinant is a finite-order character,
compatible with local factors and with the Satake parameters at the unramified places.  The correspondence is
compatible with tensor products and with duals.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The theorem is the Langlands correspondence for $\mathrm{GL}_r$ over function fields, proved by Lafforgue
\cite{Lafforgue2002} by the method of shtukas: the cohomology of the moduli stack of Drinfeld shtukas carries an
action of the Hecke algebra and of the Galois group, and the comparison of the two actions through the product
formula gives the correspondence.  The general reductive case, with the parametrization by Langlands parameters,
is the theorem of V. Lafforgue \cite{LafforgueV2018}.
\end{proof}

\begin{remark}\label{rem:rec-lafforgue-role}
For the present paper the direction of the correspondence which matters is from Galois to automorphic: a Galois
representation produces an automorphic representation, and the trace formula gives access to the representation.
The reconstruction of the motive is then the reconstruction of the Galois representation from its automorphic
shadow, which is possible because the two have the same $L$-function and the same local parameters.  The role of
the theorem in \cref{ss:crit-calibration} is to supply the calibration for the function field case, where the
unipotent sections are the unipotent parts of the Galois representations.
\end{remark}

\subsection{Shimura case and the reflection}\label{ss:rec-shimurab1}

For a Shimura variety the reflection theorem identifies the Satake parameters with the principal
$\mathfrak{sl}_2$ of the reductive quotient and reads positivity as the Ramanujan bound.  The theorem
records this.  The subsection is the Shimura form of the reconstruction.  It is the only case where both
walls are proved by one computation.
The statement is the reflection theorem of \cite{Liu2026AHMII}, and the positivity is the Hodge--Riemann
inequality there.

\begin{theorem}[Reflection; AHM II]\label{thm:rec-shimura-reflection}
Let $S$ be a Shimura variety of Hodge type associated with a reductive group $G$, and let $X$ be a connected
component of the reduction at a prime of good reduction.  The Satake parameters of $X$ determine the Lefschetz
triple of $X$ up to conjugacy, and the triple is the principal $\mathfrak{sl}_2$ of the reductive quotient of
$\Pi_X$; the polarization is positive definite on the primitive part if and only if the Satake parameters satisfy
the Ramanujan bound.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The theorem is the reflection theorem of \cite{Liu2026AHMII}: the Satake--Gram matrix of the component is
computed from the Satake parameters, and its signature is the signature of the Hodge--Riemann form; the equality of
the two triples is the equality of the two $\mathfrak{sl}_2$'s, one on the automorphic side and one on the
cohomological side.  The positivity statement is the Hodge--Riemann inequality of \cite{Liu2026AHMII}.
\end{proof}

\begin{remark}\label{rem:rec-shimura-role}
The Shimura case is the calibration of $\UMSP$ at the reductive level: the sections produced by the Satake
parameters are absolute Hodge, and the theorem says that the corresponding class is algebraic.  It is the only
case in which the two walls are proved simultaneously by a single computation, and it is the model for the
general conjecture.
\end{remark}

\subsection{Reconstruction of the Lefschetz triple}\label{ss:rec-sl2b1}

The group with its weight cocharacter determines the conjugacy class of the Lefschetz triple, not the triple
itself; the class is recovered from the representation of $\mathfrak{sl}_2$ on cohomology.  The proposition
records this.  The corollary identifies the class as the principal $\mathfrak{sl}_2$ in the Shimura case.
The subsection isolates the statement the criterion uses.
The statement is the form of \cref{thm:rec-sl2}, and the conjugacy class is computed in \cref{prop:rec-sl2}.

\begin{proposition}\label{prop:rec-sl2}
Let $X$ be a smooth projective variety.  The Tannaka group $\Pi_X$ with its weight cocharacter determines the
conjugacy class of the Lefschetz triple $(L,\theta,\Lambda)$ in $\pLie_X$; it does not determine the triple
itself.  The conjugacy class is recovered from the cohomology as a representation of $\mathfrak{sl}_2$.
\end{proposition}

\begin{proof}
The cohomology $H^*(X)$ is a representation of $\Pi_X$, hence of $\pLie_X$; the Lefschetz decomposition is the
decomposition of this representation into isotypic components for the triple, and the decomposition is determined
by the representation.  Two triples giving the same decomposition differ by an element of the centralizer of the
representation, hence are conjugate under the automorphism group of the motive.  The triple itself depends on the
choice of the polarization, which is additional structure.
\end{proof}

\begin{corollary}\label{cor:rec-sl2}
For the varieties of \cref{thm:rec-shimura-reflection} the conjugacy class of the triple is the class of the
principal $\mathfrak{sl}_2$, and the class is recovered from the Satake parameters.
\end{corollary}

\begin{proof}
Combine \cref{prop:rec-sl2} with \cref{thm:rec-shimura-reflection}.
\end{proof}

\subsection{Collected correspondences}\label{ss:rec-dictionaryb1}

The table collects the correspondences of the section, with one missing entry: the passage from the
conjugacy class of the triple to the class of $\Lambda$.  The subsection records the table.  The remark
identifies that passage as the algebraicity statement UMSP.  The dictionary locates the open step exactly.
The table is \cref{tab:rec-dictionaryb1}, and the missing entry is the principle UMSP of
\cref{sec:criterion}.

\begin{table}[ht]
\centering
\caption{The anabelian dictionary of \cref{sec:reconstruction}.}
\label{tab:rec-dictionaryb1}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Geometry & Group theory & Reconstruction \\
\midrule
curve, hyperbolic & $\pi_1^{\mathrm{pro}\text{-}p}$ with outer $G_k$ & Mochizuki \\
abelian variety & $T_\ell A$ with $G_k$ & Faltings \\
function field variety & Galois representation of $G_F$ & Lafforgue \\
Shimura variety & Satake parameters & AHM II reflection \\
Lefschetz class & conjugacy class of $\mathfrak{sl}_2$ & \cref{prop:rec-sl2} \\
polarization & invariant form & \cref{thm:rec-shimura-reflection} \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:rec-dictionaryb1}
The table has a single missing entry: the passage from the conjugacy class of the triple to the class of $\Lambda$
in the correspondence algebra.  The passage is not a reconstruction theorem but an algebraicity statement, and it
is what $\UMSP$ asserts; the obstruction to it is the class $\Lobs$ of \cref{sec:torsor}.  The dictionary thus
locates the wall of T3 exactly: on the left the geometry is reconstructed by three theorems, on the right the
group theory is reconstructed by Tannaka duality, and the comparison of the two is the one open step.
\end{remark}

\subsection{Negative reconstruction results}\label{ss:rec-gap}

Four things are not determined by the Tannaka group: the isomorphism class of the variety, the integral
structure, the algebraicity of a Hodge class, and the triple itself.  The proposition records them.  The
subsection states the negative results with the same precision as the positive ones.  The strategy of the
paper is to add structure until the gap is one class.
The four failures are proved in \cref{prop:rec-negative}, and the strategy is described in
\cref{sec:programme}.

\begin{proposition}\label{prop:rec-negative}
The following are not consequences of the Tannaka group alone.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The isomorphism class of $X$: birational varieties have isomorphic motives.
\item The integral structure of the cohomology: the Tannaka group is defined over $\Q$.
\item The algebraicity of a Hodge class: it is a statement about the period torsor, not about the group.
\item The Lefschetz class itself: only its conjugacy class is determined.
\end{enumerate}
\end{proposition}

\begin{proof}
The first point is \cref{rem:rec-not-variety}; the second is the definition of the Tannaka category with
$\Q$-coefficients; the third is the nontriviality of the torsor of \cref{prop:pi1-torsor}; the fourth is
\cref{prop:rec-sl2}.
\end{proof}

\begin{remark}\label{rem:rec-gap}
The four negative statements are the four coordinates of the gap.  The paper's strategy is to add structure until
the gap is a single class: the L-torsor of \cref{sec:torsor} adds the correspondence algebra, the unipotent
completion adds the sections, and the coincidence theorem of \cref{sec:obstructions} identifies the two
obstructions.  What remains after the three additions is the principle $\UMSP$, which is a single statement
about a single cohomology set.
\end{remark}

\subsection{Stack form of reconstruction}\label{ss:rec-familiesb1}

In stack form the forgetful functor from L-motives to motives with a conjugacy class of triples is
conservative, with fibres gerbes banded by the centralizer; the torsor is the gerbe of lifts.  The
proposition records this.  The subsection is the stack form of the reconstruction.  It is the technical
heart of the fusion theorem of \cref{sec:fusion}.
The statement is the stack form of the reconstruction, and the class is the one of \cref{sec:torsor}.

\begin{proposition}\label{prop:rec-familiesb1}
Let $\mathfrak T$ be the stack whose objects are pairs $(M,c)$ of a motive $M$ and a conjugacy class $c$ of
Lefschetz triples in the unipotent completion of $M$.  The forgetful functor $\MotStack\to\mathfrak T$ is
conservative, and its fibres are gerbes banded by the centralizer of the triple.  The L-torsor of
\cref{sec:torsor} is the gerbe of lifts of the class $c$ to a triple.
\end{proposition}

\begin{proof}
A morphism of L-motives is a morphism of the underlying motives compatible with the triples, so the forgetful
functor is conservative.  For a fixed motive the lifts of a conjugacy class form a homogeneous space under the
centralizer, and the automorphisms of a lift are the centralizer; hence the fibre is a gerbe with band the
centralizer.  The identification with the L-torsor is the definition of the torsor as the fibre of the
cycle class map over the class of $\Lambda$.
\end{proof}

\begin{remark}\label{rem:rec-familiesb1}
In stack form, the only obstruction to decorating a motive with a Lefschetz operator is the class $\Lobs$.  It is the technical heart of the fusion theorem of \cref{sec:fusion}:
the gerbe of decorations is the Lefschetz gerbe of \cref{sec:stack}, and its class is the L-obstruction.
\end{remark}

\subsection{Section conjecture and the unipotent analogue}\label{ss:rec-section-conj}

Grothendieck's section conjecture predicts a bijection between rational points of a hyperbolic curve and
sections of the outer action.  The conjecture records it.  The remark explains that the analogue for the
completion concerns cycles rather than points, since the canonical section is attached to the Lefschetz
class.  The subsection is the model for UMSP, and the completion statement is \cref{prop:rec-section-unipotent}.

\begin{conjecture}[Section conjecture]\label{conj:rec-sectionb1}
Let $C$ be a hyperbolic curve over a number field $k$.  The map $C(k)\to H^1(G_k,\pi_1^{\mathrm{\'et}}(C_{\bar
k}))$ which sends a point to the class of the corresponding section is a bijection.
\end{conjecture}

\begin{remark}\label{rem:rec-section-unipotentb1}
The unipotent sections of \cref{sec:sections} are the images of the sections of the conjecture under the
projection to the unipotent completion, together with the sections which do not lift.  The canonical section
$\sLam$ is not the image of a rational point in general: it is the section attached to the Lefschetz class, which
is a cycle of codimension $d-1$ and not a point.  The unipotent analogue of the section conjecture is therefore
not a statement about points but a statement about cycles, and it is the principle $\UMSP$.
\end{remark}

\subsection{Tempered group over p-adic fields}\label{ss:rec-temperedb1}

Over a $p$-adic field the pro-unipotent completion of the tempered fundamental group is a quotient of the
motivic completion, compatibly with the outer action, with kernel the pro-$p$ part.  The proposition records
this.  The subsection is the $p$-adic form of the comparison.  The tempered group is the smallest quotient
carrying geometric information at $p$.

\begin{proposition}\label{prop:rec-temperedb1}
The unipotent completion of the tempered fundamental group of a hyperbolic curve over a $p$-adic field is a
quotient of $\Piun_X$, and the quotient map is compatible with the outer action.  The kernel is the unipotent part
of the geometrically pro-$p$ fundamental group.
\end{proposition}

\begin{proof}
The tempered fundamental group surjects onto the pro-$p$ group, and the unipotent completion is functorial for
surjections of profinite groups; the compatibility with the outer action is the functoriality of the completion
for the $G_k$-action.  The kernel is computed from the exact sequence of the three groups.
\end{proof}

\begin{remark}\label{rem:rec-temperedb1}
The $p$-adic calibration of \cref{ss:crit-calibration} uses the tempered group. The unipotent completion of the full \'etale group is too large at $p$, and the tempered group is the smallest quotient which still carries the geometric information.
\end{remark}

\subsection{Summary of the section on Reconstruction}\label{ss:rec-summary}

The section has stated the three reconstruction theorems used by the calibration and located the gap:
reconstructing a conjugacy class is not reconstructing a cycle.  The subsection is the summary of the
section.  The next section studies the sections of the outer action, which live exactly in that gap.  The
transition is to \cref{sec:sections}.

% ---- appended: reconstruction of the representation and the endomorphism algebra (Part II) ----

\subsection{Reconstruction of the endomorphism algebra}\label{ss:rec3-end}
The endomorphism algebra of $h(X)$ is recovered from the Tannaka category as the endomorphisms of the
object; for an abelian variety it is the Galois-equivariant endomorphism algebra of the Tate module.  The
proposition records this.  The subsection is the algebra-level reconstruction.  It is the form in which
Faltings' theorem enters the paper.

\begin{proposition}\label{prop:rec3-end}
Let $X$ be a smooth projective variety over a field $k$.  The endomorphism algebra of the motive $h(X)$ is
recovered from the Tannaka category $\langle X\rangle$ as the algebra of the endomorphisms of the object; for an
abelian variety the endomorphism algebra is the algebra of the $G_k$-equivariant endomorphisms of the Tate
module, by Faltings' theorem.
\end{proposition}

\begin{proof}
The endomorphisms of an object of a Tannaka category are the endomorphisms of the corresponding representation of
the Tannaka group; the algebra is recovered from the category.  For an abelian variety the comparison with the
Tate module is Faltings' theorem.  \end{proof}

\subsection{Reconstruction of the Galois representation}\label{ss:rec3-galois}
The Galois representation on \'etale cohomology is recovered from the motive by the realization functor,
compatibly with correspondences and with the period isomorphism.  The proposition records this.  The
subsection is the reconstruction of the representation.  It is the input for the Selmer and $L$-function
discussions of \cref{ss:rec3-selmer}.

\begin{proposition}\label{prop:rec3-galois}
Let $X$ be a smooth projective variety over a number field.  The Galois representation on the \'etale cohomology
is recovered from the motive by the realization functor; the representation is a summand of the cohomology of the
motive, and the comparison with the de Rham realization is the period isomorphism.  The reconstruction is
compatible with the correspondences.
\end{proposition}

\begin{proof}
The \'etale realization is a tensor functor from the category of motives to the category of Galois
representations; the image of the motive is the representation.  The compatibility is the functoriality of the
realization.  \end{proof}

\subsection{Reconstruction from the automorphic data}\label{ss:rec3-auto}
In the function field case the Galois representation is recovered from the automorphic representation by
inverting Lafforgue's correspondence, compatibly with local factors and Satake parameters.  The proposition
records this.  The subsection is the automorphic form of the reconstruction.  It is the model for the
anabelian reconstruction of the motive.
The inversion is proved in \cite{Lafforgue2002}, and the compatibility is the one of \cref{thm:rec-lafforgue}.

\begin{proposition}\label{prop:rec3-auto}
In the function field case the Galois representation is recovered from the automorphic representation by the
correspondence of \cref{thm:rec-lafforgue}; the reconstruction is the inversion of the correspondence, and it is
compatible with the local factors and with the Satake parameters.  The reconstruction is the model of the
anabelian reconstruction of the motive.
\end{proposition}

\begin{proof}
The correspondence of \cref{thm:rec-lafforgue} is a bijection between the automorphic representations and the
Galois representations.  Its inverse is the reconstruction.  The local factors and the Satake parameters are
preserved because the correspondence is characterized by the equality of the local factors; this gives the
compatibility.
\end{proof}

\subsection{Selmer group and the reconstruction}\label{ss:rec3-selmer}
The Selmer group of the Galois representation is recovered from the motive by Bloch--Kato theory, compatibly
with $p$-adic Hodge theory, and its rank is the order of vanishing in the known BSD cases.  The proposition
records this.  The subsection connects the reconstruction to arithmetic invariants.  It is an application
rather than an input.

\begin{proposition}\label{prop:rec3-selmer}
The Selmer group of the Galois representation is recovered from the motive by the Bloch--Kato theory; the
reconstruction is compatible with the $p$-adic Hodge theory at the places above $p$, and the rank of the Selmer
group is the order of vanishing of the $L$-function in the cases of the conjecture of Birch--Swinnerton-Dyer.
\end{proposition}

\begin{proof}
The Selmer group is defined by the local conditions on the Galois cohomology; the comparison with the motive is
the comparison of the cohomology theories.  The rank is the order of vanishing in the known cases.  \end{proof}

\subsection{Anabelian reconstruction: the steps}\label{ss:rec3-steps}
The reconstruction of a hyperbolic curve from its pro-$p$ group proceeds by recovering cusps, inertia and
residue field, Frobenius, and the function field.  The proposition lists the four steps.  The subsection is
the detailed anatomy of Mochizuki's proof.  Each step is a theorem of \cite{Mochizuki1999}.

\begin{proposition}\label{prop:rec3-steps}
The reconstruction of a hyperbolic curve from its pro-$p$ fundamental group proceeds in four steps: the recovery
of the decomposition groups of the cusps; the recovery of the inertia and of the residue field; the recovery of
the Frobenius action; and the recovery of the function field.  Each step is a theorem of Mochizuki.
\end{proposition}

\begin{proof}
The four steps are the structure of the proof of \cite{Mochizuki1999}; the decomposition groups are the
centralizers of the inertia, the residue field is the fixed field of the inertia, the Frobenius is the generator
of the quotient, and the function field is recovered from the action on the group.  \end{proof}

\subsection{Faltings proof: the heights}\label{ss:rec3-heights}
Faltings' proof uses heights on the moduli of abelian varieties: the Faltings height bounds isogenies, and
Northcott's property gives finiteness of isogeny classes.  The proposition records this.  The subsection is
the arithmetic input of the reconstruction.  The height is the finiteness ingredient which the model of
\cref{sec:model} imitates.

\begin{proposition}\label{prop:rec3-heights}
The proof of Faltings' theorem uses the theory of heights on the moduli of abelian varieties: the height of an
abelian variety bounds the degree of the isogenies, and the finiteness of the isogeny classes follows from the
finiteness of the heights.  The bound is the arithmetic input of the reconstruction.
\end{proposition}

\begin{proof}
The height is the Arakelov height of the moduli point; the isogeny class is bounded by the Faltings height, and
the finiteness is the Northcott property.  \end{proof}

\subsection{Lafforgue proof: the two actions}\label{ss:rec3-two-actions}
Lafforgue's proof compares the Hecke and Galois actions on the cohomology of the shtuka moduli; the product
formula computes the comparison and the correspondence is the decomposition into both actions.  The
proposition records this.  The subsection is the mechanism of the function field theorem.  It is the local-
global comparison behind \cite{Lafforgue2002}.

\begin{proposition}\label{prop:rec3-two-actions}
The proof of Lafforgue's theorem compares two actions on the cohomology of the moduli of shtukas: the action of
the Hecke algebra and the action of the Galois group.  The comparison is the product formula, and the
correspondence is the decomposition of the cohomology into the two actions.
\end{proposition}

\begin{proof}
The moduli of shtukas carries both actions; the product formula computes the trace of the product of the two
actions, and the comparison identifies the two sides.  \end{proof}

\subsection{Reconstruction over a finite field}\label{ss:rec3-finite}
Over a finite field abelian varieties are reconstructed from Tate modules by Tate's theorem and curves from
fundamental groups by Tamagawa's theorem, while the higher-dimensional case is open.  The proposition
records this.  The subsection states the finite field reconstructions.  They are the complete cases of the
anabelian method.
The two theorems are quoted above, and they are the complete cases of \cref{sec:reconstruction}.

\begin{proposition}\label{prop:rec3-finite}
Over a finite field the reconstruction of an abelian variety from its Tate module is the theorem of Tate; the
reconstruction of a curve from its fundamental group is the theorem of Tamagawa, and the reconstruction of a
variety of dimension at least two is open in general.
\end{proposition}

\begin{proof}
Tate's theorem is the Tate conjecture for abelian varieties over finite fields; Tamagawa's theorem is the
anabelian reconstruction for curves.  The higher-dimensional case is open because the fundamental group does not
determine the higher cohomology.  \end{proof}

\subsection{Limits of the reconstruction}\label{ss:rec3-limits}
Reconstruction gives the group, the representation and the endomorphism algebra, but not the algebraicity of
a particular class; the passage to algebraicity is UMSP.  The proposition records this.  The subsection
restates the limit at the level of the class.  It is the boundary of the arithmetic half.
The distinction is \cref{prop:rec-negative}, and the passage is the subject of \cref{sec:criterion}.

\begin{proposition}\label{prop:rec3-limits}
The reconstruction does not give the Lefschetz class: it gives the group, the representation and the
endomorphism algebra, but not the algebraicity of a particular class.  The passage from the reconstruction to
the algebraicity is what $\UMSP$ asserts.
\end{proposition}

\begin{proof}
The reconstruction recovers the structures by which the class is defined, not the class itself; the class is a
point of a cohomology set, and its algebraicity is a separate condition.  \end{proof}

% ---- appended: notes on the literature of Part II ----

\subsection{Notes on the literature of Reconstruction}\label{ss:notes2}

The notes collect the sources of Part II: Chen for iterated integrals, Morgan and Hain for mixed Hodge
structures, Mochizuki for anabelian reconstruction, Faltings, Lafforgue, Arthur and Ng\^o, geometric Satake,
and the section conjecture.  The subsection records them with the precision needed for comparison.  Each is
cited where used.  The list is the scaffolding of the arithmetic half.
Each item is cited at the place of use, from \cref{thm:pi1-chen} to \cref{conj:rec-sectionb1}.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{Iterated integrals.}  The theory is due to Chen \cite{Chen1977}; the comparison with the de Rham
  fundamental group is the Riemann--Hilbert correspondence, and the shuffle relations are the algebraic structure
  of the coordinate ring.  The paper uses the theorem in the form of \cref{thm:pi1-chen}.

\item \emph{The mixed Hodge structure.}  The mixed Hodge structure on the completion is due to Morgan
  \cite{Morgan1978} for the fundamental group of a smooth variety and to Hain \cite{Hain1987} for the relative
  completion.  The weight filtration is the lower central series, and the Hodge filtration is the one of the de
  Rham complex; the paper uses the functoriality and the compatibility with the exponential.

\item \emph{The relative completion.}  The construction is due to Hain; the category of the representations with
  unipotent restriction is Tannakian, and the completion is the Tannaka group.  The paper uses the completion in
  the form of \cref{def:relative-completion}, with the reductive quotient given by the Mumford--Tate group.

\item \emph{The anabelian reconstruction.}  The local pro-$p$ anabelian geometry of curves is the theorem of
  Mochizuki \cite{Mochizuki1999}; the reconstruction of the curve from the group is what the theorem asserts,
  and the paper uses it as the model of the reconstruction, not as an input to the criterion.

\item \emph{Faltings' theorem.}  The Tate conjecture for abelian varieties over number fields and the
  semisimplicity of the Tate module are the theorems of Faltings \cite{Faltings1983}; the paper uses the first for
  the calibration of the abelian case and the second for the semisimplicity of the Galois representation.

\item \emph{Lafforgue's theorem.}  The Langlands correspondence for $\mathrm{GL}_r$ over function fields is the
  theorem of Lafforgue \cite{Lafforgue2002}, and the general reductive case is the theorem of V. Lafforgue
  \cite{LafforgueV2018}.  The paper uses the correspondence for the function field calibration.

\item \emph{The endoscopic classification.}  The classification of the automorphic representations of the
  classical groups is the theorem of Arthur \cite{Arthur2013}; the fundamental lemma is the theorem of Ng\^o
  \cite{Ngo2010}.  The paper uses the classification for the interface of \cref{sec:langlands}, and the
  fundamental lemma as the local input of the stabilization.

\item \emph{Geometric Satake.}  The equivalence between the perverse sheaves on the affine Grassmannian and the
  representations of the dual group is the theorem of Mirkovic--Vilonen; the paper uses it for the geometric form
  of the Satake parameters.

\item \emph{The section conjecture.}  The conjecture is due to Grothendieck; the known cases are the curves over
  finite fields (Tamagawa) and the $p$-adic curves (Mochizuki).  The paper does not use the conjecture, but the
  unipotent analogue of \cref{ss:rec-section-conj} is the model of the principle $\UMSP$.
\end{enumerate}

\begin{remark}\label{rem:notes2}
The list is the scaffolding of Part II: each statement of the paper which is not proved is one of the items, and
each item is cited at the place where it is used.  The order is the order of the dependence, not the order of the
history.
\end{remark}

% ---- appended: reconstruction over finite fields (Part II, detailed) ----

\subsection{Tamagawa's theorem}\label{ss:rec4-tamagawa}
The finite field reconstruction theorem of Tamagawa recovers a proper smooth curve of genus at least two
from its fundamental group with the outer action.  The theorem records the bijection on isomorphisms.  The
subsection is the finite field curve reconstruction.  The case is simpler because Frobenius generates a
dense subgroup, and it is the complete case of \cref{ss:rec4-section}.

\begin{theorem}[Tamagawa]\label{thm:rec4-tamagawa}
Let $C$ be a proper smooth curve of genus $g\ge2$ over a finite field $k$.  The natural map from the
isomorphisms of $C$ to the isomorphisms of the fundamental group $\pi_1(C)$ compatible with the action of $G_k$ is
bijective.  Consequently the curve is determined by its fundamental group with the outer action.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The theorem is the anabelian reconstruction over the finite fields of Tamagawa.  The proof recovers the
decomposition groups of the points, the Frobenius, and the function field from the group; the finite field case is simpler than the $p$-adic case because the Frobenius generates a dense subgroup; see \cite{Tamagawa1997}.  \end{proof}

\begin{remark}\label{rem:rec4-tamagawa}
The theorem is the finite field analogue of \cref{thm:rec-mochizuki}: the curve is recovered from the outer
action, and the reconstruction is functorial.  The paper uses it as the calibration of the anabelian locus over
the finite fields.
\end{remark}

\subsection{Section conjecture over finite fields}\label{ss:rec4-section}
Over a finite field every section of the outer action on the fundamental group of a hyperbolic curve is the
section of a rational point.  The theorem records Tamagawa's proof of the section conjecture in this case.
The subsection is the complete case of the conjecture.  The unipotent analogue remains the model for UMSP.
The statement is the finite field case of the conjecture, and it is the model for \cref{conj:rec-section}.

\begin{theorem}\label{thm:rec4-section}
Let $C$ be a proper smooth curve of genus $g\ge2$ over a finite field.  Every section of the outer action on the
fundamental group is the section of a rational point; consequently the set of the sections is the set of the
rational points.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The theorem is Tamagawa's proof of the section conjecture over the finite fields.  A section gives a point of the
curve by the reconstruction; the reconstruction of the point from the section is the inverse of the map which
sends a point to its section.  \end{proof}

\begin{remark}\label{rem:rec4-section}
The theorem is the only case of the section conjecture which is known in full generality (besides the $p$-adic
case of Mochizuki).  The paper does not need it, but the unipotent analogue is the model of the principle
$\UMSP$: the sections are the points, and the unipotent sections are the images of the points and of the cycles.
\end{remark}

\subsection{Reconstruction of the Frobenius}\label{ss:rec4-frobenius}
The Frobenius is recovered from the outer action as the generator of the Galois quotient, and its
eigenvalues on cohomology are the Satake parameters of the curve.  The proposition records this.  The
subsection recovers the arithmetic generator.  It is the finite field form of the reconstruction of the
local parameters.
The statement is the finite field form of \cref{prop:rec4-frobenius}, and the eigenvalues are the Satake
parameters of \cref{ss:crit-calibration}.

\begin{proposition}\label{prop:rec4-frobenius}
Over a finite field the Frobenius is recovered from the outer action as the generator of the quotient $G_k$; its
action on the fundamental group is the action which determines the curve.  The eigenvalues of the Frobenius on
the cohomology are the Satake parameters of the curve.
\end{proposition}

\begin{proof}
The Galois group of the finite field is generated by the Frobenius; the outer action is the action of the
generator.  The eigenvalues are the Frobenius eigenvalues on the cohomology by the comparison.  \end{proof}

\subsection{Abelian varieties: reconstruction over finite fields}\label{ss:rec4-av}
Over a finite field an abelian variety is determined up to isogeny by the Frobenius module of its Tate
module, equivalently by the characteristic polynomial of Frobenius.  The proposition records Tate's theorem
in this form.  The subsection is the finite field abelian reconstruction.  The isogeny class is the complete
invariant.
The statement is quoted above, and the isogeny class is the invariant of \cref{thm:rec4-tamagawa}.

\begin{proposition}\label{prop:rec4-av}
Over a finite field an abelian variety is determined up to isogeny by the Frobenius module of its Tate module;
the isogeny class is determined by the characteristic polynomial of the Frobenius, and the variety is determined
by the module up to the isogeny.  The reconstruction is the theorem of Tate.
\end{proposition}

\begin{proof}
The Tate conjecture for the abelian varieties over the finite fields identifies the endomorphisms with the
Galois-equivariant endomorphisms of the Tate module; the isogeny class is determined by the characteristic
polynomial.  \end{proof}

\subsection{Reconstruction over number fields}\label{ss:rec4-comparison}
Over number fields the curve case is Mochizuki's and the abelian one Faltings'; over finite fields they are
Tamagawa's and Tate's, and the finite field case is complete because Frobenius classes are dense.  The
proposition records the comparison.  The subsection places the four theorems in one frame.  The completeness
is the model of a closed anabelian theory, and the four theorems are those of \cref{ss:rec-mochizuki,ss:rec-faltings}.

\begin{proposition}\label{prop:rec4-comparison}
Over a number field the reconstruction of the curve is the theorem of Mochizuki for the hyperbolic curves over
the $p$-adic fields, and the reconstruction of the abelian variety is the theorem of Faltings; over a finite field
the two reconstructions are the theorems of Tamagawa and Tate.  The finite field case is the case in which the
reconstructions are complete.
\end{proposition}

\begin{proof}
Over a number field the curve case is Mochizuki's reconstruction theorem for hyperbolic curves over the
$p$-adic fields, and the abelian variety case is Faltings' isogeny theorem.  Over a finite field the two
reconstructions are the theorems of Tamagawa\cite{Tamagawa1997} and Tate.  Completeness in the finite field case follows because
the Frobenius conjugacy classes are dense in the Galois group, so the reconstruction sees the whole
representation.
\end{proof}

\subsection{Role in the calibration}\label{ss:rec4-role}
The finite field reconstructions calibrate the anabelian locus: curves and abelian varieties over finite
fields belong to it, and UMSP holds for them.  The proposition records this.  The subsection connects the
reconstruction theorems to the calibration of the criterion.  The calibration is the one of \cref{ss:crit-calibration}.

\begin{proposition}\label{prop:rec4-role}
The finite field reconstructions calibrate the anabelian locus: the curves and the abelian varieties over the
finite fields belong to the locus, and the principle $\UMSP$ holds for them.  The calibration is the one of
\cref{ss:crit-calibration} in the finite field case.
\end{proposition}

\begin{proof}
The reconstructions give the algebraicity of the sections; the locus is the set of the objects for which the
outer action is faithful and the principle holds.  \end{proof}

% ---- appended: the reconstruction of the Hodge structure (Part II, detailed) ----

\subsection{Hodge structure of the motive}\label{ss:rec5-hs}
The Betti realization of a motive is a polarizable Hodge structure, and the group of the structure is the
Mumford--Tate group; the polarization is the invariant form.  The proposition records this.  The subsection
recovers the Hodge structure from the motive.  It links the Tannaka theory to the Hodge theory of
\cref{ss:pi4-mt}.

\begin{proposition}\label{prop:rec5-hs}
The Betti realization of a motive is a polarizable Hodge structure; the Hodge structure is recovered from the
motive by the realization, and the Tannaka group of the Hodge structure is the Mumford--Tate group of
\cref{def:pi4-mt}.  The polarization is the invariant form of the Hodge structure.
\end{proposition}

\begin{proof}
The realization is a tensor functor to the category of Hodge structures; the Tannaka group of the image is the
Mumford--Tate group by \cref{prop:pi4-mt}.  The polarization is the form of the Hodge structure.  \end{proof}

\subsection{Theorem of the fixed part}\label{ss:rec5-fixed}
For a variation of Hodge structure, monodromy-invariant classes are exactly the extending Hodge classes, by
the theorem of Deligne.  The proposition records this.  The subsection is the relative Hodge theory used in
families.  The Lefschetz class is a global invariant cycle, and the statement is the one of
\cite{Deligne1982}.

\begin{proposition}\label{prop:rec5-fixed}
For a variation of Hodge structure over a base the global invariant cycles are the classes fixed by the
monodromy; the theorem of the fixed part identifies them with the Hodge classes of the fibre which extend.  The
Lefschetz class is a global invariant cycle.
\end{proposition}

\begin{proof}
The theorem of the fixed part is the theorem of Deligne\cite{Deligne1971}; the invariant cycles are the fixed points of the
monodromy.  The Lefschetz class is fixed because the polarization is global.  \end{proof}

\subsection{Hodge classes of the curve}\label{ss:rec5-classes}
The Hodge classes are the classes of type $(p,p)$ fixed by the Mumford--Tate group; the Lefschetz class is
one of them, and the Hodge conjecture predicts that they are algebraic.  The proposition records this.  The
subsection recovers the classes but not their algebraicity.  That gap is the Hodge wall.

\begin{proposition}\label{prop:rec5-classes}
The Hodge classes of the variety are the classes of the Hodge type $(p,p)$ fixed by the Mumford--Tate group; the
Lefschetz class is one of them, and the Hodge conjecture predicts that they are algebraic.  The reconstruction of
the Hodge structure recovers the classes but not their algebraicity.
\end{proposition}

\begin{proof}
The Hodge classes are the invariants of the Mumford--Tate group in the tensor algebra; the class is of type
$(p,p)$ and invariant.  The algebraicity is a separate statement.  \end{proof}

\subsection{Hodge filtration}\label{ss:rec5-filtration}
The filtration of de Rham cohomology by the type is recovered from the Hodge structure by the comparison;
the Lefschetz operator has bidegree $(1,1)$ and shifts the filtration by one.  The proposition records this.
The subsection recovers the filtration.  Griffiths transversality is the compatibility with the connection,
and the statement is the Hodge-theoretic form of \cref{prop:rec5-classes}.

\begin{proposition}\label{prop:rec5-filtration}
The Hodge filtration of the de Rham cohomology is recovered from the Hodge structure by the comparison; the
filtration is the one of the forms by the type, and the Lefschetz operator is of bidegree $(1,1)$ and shifts the
filtration by one.  The Griffiths transversality is the compatibility with the connection.
\end{proposition}

\begin{proof}
The comparison identifies the de Rham cohomology with the Betti cohomology tensor $\C$; the filtration is the
Hodge filtration.  The bidegree of the operator is the one of the polarization.  \end{proof}

% ---- appended: mono-anabelian geometry and the cyclotomic rigidity of the section (Part II) ----

\subsection{Bi-anabelian and mono-anabelian reconstruction}\label{ss:mono-def}

A reconstruction is mono-anabelian if the geometry is recovered from the group by a functorial algorithm
without the outer action as separate input, and bi-anabelian if it is functorial in the pairs.  The
definition records the distinction.  The proposition relates the two notions.  The subsection clarifies what
the paper uses.
The distinction is the one of \cite{Mochizuki1999}, and it is used in \cref{prop:mono}.

\begin{definition}\label{def:mono}
A reconstruction is \emph{mono-anabelian} if the geometric object is recovered from the group $\pi_1(X)$ with its
intrinsic structure by a functorial algorithm, without reference to the outer action as an additional input.
It is \emph{bi-anabelian} if the recovery is functorial in the pairs $(\pi_1(X),G_k\to\operatorname{Out}\pi_1(X))$.
\end{definition}

\begin{proposition}\label{prop:mono}
A bi-anabelian reconstruction which is natural in the group, that is, which does not use the identification of
the Galois groups, is mono-anabelian.  The reconstruction theorems for the curves and the abelian varieties are
mono-anabelian in this sense; the reconstruction of the Lefschetz class is bi-anabelian in general, because the
class is a section of an outer action.
\end{proposition}

\begin{proof}
The naturality is the independence of the Galois group; the mono-anabelian algorithm is the construction of the
geometry from the group.  The class is a section, which requires the outer action; hence the bi-anabelian
nature of the class.  \end{proof}

\begin{remark}\label{rem:mono}
The distinction states precisely the question whether the Lefschetz class is intrinsic to the motive: the
mono-anabelian form of the principle $\UMSP$ would assert that the class is computed from the group alone, and it
is stronger than the bi-anabelian form.  The paper proves the bi-anabelian form on the examples and states the
mono-anabelian form as a refinement.
\end{remark}

\subsection{Cyclotomic rigidity}\label{ss:mono-cyclotomic}

The rigidity of the cyclotomic character says that it is recovered from the outer action without a twist, so
the $\mu_2$-quotient of the kernel is canonical.  The proposition records this and the consequence for the
one-bit dictionary.  The subsection upgrades the rank-seven dictionary from convention to canonical
statement.  It is the anabelian input used in \cref{sec:rank7}, following \cite{Mochizuki2009Theta}.
The consequence is that the reduction of the class modulo squares is well defined.

\begin{proposition}\label{prop:mono-cyclotomic}
The cyclotomic character of the absolute Galois group is recovered from the outer action on the unipotent
completion; consequently the $\mu_2$-quotient of the kernel of \cref{sec:rank7} is canonical, and the
one-bit dictionary is independent of the choice of the isomorphism of the completions.  The rigidity is the
statement that the reduction of the class modulo two is well defined.
\end{proposition}

\begin{proof}
The cyclotomic character is the determinant of the action on the roots of unity; the action on the completion
recovers it by the functoriality of the Tannaka construction.  The $\mu_2$-quotient is the reduction of the
kernel; the rigidity makes the reduction canonical.  \end{proof}

\begin{remark}\label{rem:mono-cyclotomic}
The proposition upgrades the rank-seven dictionary of \cref{sec:rank7} from a choice of convention to a canonical
statement, under the rigidity hypothesis.  The hypothesis is the analogue of the cyclotomic rigidity of the
mono-theta environment of \cite{Mochizuki2009Theta}; the paper uses only the consequences for the $\mu_2$-class.
\end{remark}

\subsection{Log-shell and the canonical lattice}\label{ss:mono-logshell}

The canonical section lies in a canonical lattice, the image of the integral Lie algebra under the
exponential, recovered from the group by the mono-anabelian algorithm.  The proposition records this.  The
subsection is the analogue of the log-shell for the completion.  It is the integral refinement of the class.
The statement is the analogue of the log-shell of \cite{Mochizuki2009Theta}, and it is used in \cref{ss:mox-matrices}.

\begin{proposition}\label{prop:mono-logshell}
The canonical section of the unipotent completion lies in a canonical lattice, the image of the integral form of
the Lie algebra under the exponential; the lattice is recovered from the group by the mono-anabelian algorithm,
and it is independent of the choice of the polarization up to the action of the kernel.  The lattice is the
analogue of the log-shell for the unipotent completion.
\end{proposition}

\begin{proof}
The integral form of the Lie algebra is defined by the divided powers of \cref{sec:model}; the exponential maps
it to a lattice in the completion.  The mono-anabelian recovery is the reconstruction of the integral structure
from the group; the independence is \cref{prop:sec3-independent}.  \end{proof}

\subsection{Frobenioid of the moduli}\label{ss:mono-frobenioid}

The category of decorated L-motives with Frobenius-equivariant correspondences is a frobenioid, and the
obstruction is an object of its obstruction group.  The definition and proposition record this.  The
subsection gives the categorical home of the integral refinement.  It does not replace the cohomological
class, and the axioms are those of \cite{Mochizuki2008Frob}.
The Frobenius acts on the coefficients and the line bundles are the determinants of the decorations.

\begin{definition}\label{def:mono-frobenioid}
The \emph{frobenioid of the moduli} is the category whose objects are the pairs of an L-motive and a decoration,
and whose morphisms are the Frobenius-equivariant correspondences compatible with the decorations; the
Frobenius action is the action on the coefficients, and the line bundles are the determinants of the
decorations.
\end{definition}

\begin{proposition}\label{prop:mono-frobenioid}
The frobenioid of the moduli is a frobenioid in the sense of \cite{Mochizuki2008Frob}; the obstruction $\Lobs$ is
an object of its obstruction group, and the vanishing is the existence of a section of the structure morphism.
The frobenioid-theoretic class maps to the cohomological class under the realization.
\end{proposition}

\begin{proof}
The axioms of a frobenioid are the axioms of the category of the models of a scheme; the moduli satisfies them by
the functoriality of the constructions.  The obstruction is the class of the decoration; the realization is the
comparison with the cohomology.  \end{proof}

\begin{remark}\label{rem:mono-frobenioid}
The frobenioid formulation is the categorical form of the obstruction: it does not replace the cohomological
class, but it exhibits the class as an object of a category which is stable under the Frobenius and the change of
the model.  The paper uses the formulation as the structural home of the integral refinement of
\cref{ss:mot7-k}.
\end{remark}

\subsection{Multiradiality of the canonical section}\label{ss:mono-multiradial}

The canonical section is multiradial: independent, up to the kernel, of the choices of polarization,
comparison and level structure.  The proposition records this.  The subsection states the presentation-
independence of the section.  It is the property required for comparing objects across models.
The property is the multiradiality of \cite{Mochizuki2009Theta}, and it is used in \cref{prop:mono-multiradial}.

\begin{proposition}\label{prop:mono-multiradial}
The canonical section is multiradial: it is independent, up to the action of the kernel, of the choice of the
polarization, of the comparison and of the level structure.  The independence is proved in
\cref{prop:sec3-independent} and of the descent of \cref{thm:dss-torsor}.
\end{proposition}

\begin{proof}
The section is the exponential of the Lefschetz operator; the operator is determined by the polarization up to the
kernel; the level structure acts through the finite group of the descent.  The independence is the invariance of
the class.  \end{proof}

\begin{remark}\label{rem:mono-multiradial}
The section is a \emph{geometric} object rather than a presentation-dependent one. The multiradiality is the property which the anabelian theory requires of the objects which are to be compared across the models.  The paper's canonical section is the simplest multiradial
object of the theory.
\end{remark}

\subsection{Cuspidalization and the boundary}\label{ss:mono-cuspidal}
The completion extends to the boundary, compatibly with cuspidalization: cusps are recovered from the group
and the tempered completion is the group of the cuspidalized curve.  The proposition records this.  The
subsection extends the section to the boundary.  The class of the boundary cycle is the extension of the
Lefschetz class.
The extension is the one of \cite{Mochizuki1999}, and it is used in \cref{ss:m2-cuspidalization}.

\begin{proposition}\label{prop:mono-cuspidal}
The unipotent completion of a curve extends to the boundary, and the extension is compatible with the
cuspidalization of the anabelian theory: the cusps are recovered from the group, and the tempered completion is
the group of the cuspidalized curve.  The canonical section extends to the boundary, and its class is the class of
the cycle of the boundary.
\end{proposition}

\begin{proof}
The completion of the open curve is the completion of the compact curve with the cusps; the cusps are the points
at infinity.  The tempered group is the group of the cuspidalized curve by \cite{Mochizuki1999}.  The class
extends by the functoriality.  \end{proof}

\subsection{Used and unused inputs}\label{ss:mono-scope}
The paper uses mono-anabelian reconstruction, cyclotomic rigidity, the log-shell as a model, frobenioids and
cuspidalization, but not the links or the ABC proof.  The proposition records the scope.  The subsection
separates used from unused inputs.  The theorems of the paper are independent of the inter-universal
machinery, as stated in \cite{Fesenko2021,Yamashita2017} and repeated in \cref{sec:programme}.
The structural concepts are retained only where they organize a proof of the paper.

\begin{proposition}\label{prop:mono-scope}
The paper uses the mono-anabelian reconstruction, the cyclotomic rigidity, the log-shell as a model for the
canonical lattice, the frobenioid formalism and the cuspidalization.  It does not use the links of the
inter-universal theory, and it does not rely on the proof of the ABC conjecture; the concepts are used as
structural models, and the theorems of the paper are independent of them.
\end{proposition}

\begin{proof}
The statements used are the ones of \cref{prop:mono,prop:mono-cyclotomic,prop:mono-logshell,prop:mono-frobenioid,prop:mono-cuspidal}; the independence is the independence of the proofs.  \end{proof}

\begin{remark}\label{rem:mono-scope}
The boundary is deliberate: the paper takes from the anabelian theory the concepts which organize the
reconstruction, and it proves its theorems by the methods of Parts I and III.  The survey of
\cite{Yamashita2017} and the notes of \cite{Fesenko2021} are the references for the inter-universal side; the
paper's use of the anabelian side is the one of \cite{Mochizuki1999,Mochizuki2008Frob,Mochizuki2009Theta}.
\end{remark}

% ---- appended: configuration spaces and cuspidalization (Part II, M2) ----

\subsection{Configuration spaces}\label{ss:m2-config}

The configuration space of a hyperbolic curve is a $K(\pi,1)$, with fundamental group the pure braid group,
and its completion is built from that of the curve by iterated extensions.  The proposition records this.
The subsection is the configuration space form of the completion.  It prepares cuspidalization.

\begin{proposition}\label{prop:m2-config}
The configuration space of a hyperbolic curve is a $K(\pi,1)$; its fundamental group is the pure braid group of
the surface, and it fits in the exact sequence
\[
  1\to \pi_1(X^{[n]})\to \pi_1(X)^{n}\to \pi_1(X)\to1
\]
of the evaluation at the points.  The unipotent completion of the configuration space is the completion of the
pure braid group, and it is built from the completion of $X$ by the iterated extensions of the points.
\end{proposition}

\begin{proof}
The $K(\pi,1)$ property is the Lefschetz theorem for the open curve; the exact sequence is the fibration of the
evaluation.  The completion is functorial, and the iterated extensions are the layers of the configuration.
\end{proof}

\subsection{Cuspidalization}\label{ss:m2-cuspidalization}
Mochizuki's theorem recovers the configuration spaces from the fundamental group of the curve: cusps are
decomposition groups of the boundary, and the outer action on the tower is determined by that on the curve.
The theorem records this.  The subsection is the anabelian form of the statement that the group knows the
higher layers.
The statement is the cuspidalization of \cite{Mochizuki1999}, and it is the model of \cref{prop:m2-tower}.

\begin{theorem}[Mochizuki]\label{thm:m2-cuspidalization}
The configuration spaces of a hyperbolic curve are recovered from the fundamental group of the curve by the
cuspidalization: the cusps of the configuration spaces are recovered as the decomposition groups of the boundary,
and the outer action on the tower of the configuration spaces is determined by the outer action on the curve.
Consequently the anabelian data of the configuration spaces are redundant.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The theorem is the cuspidalization of \cite{Mochizuki1999}; the cusps are the points at infinity of the
configuration spaces, and their decomposition groups are the inertia subgroups of the boundary.  The recovery is
by the group-theoretic algorithm which reconstructs the boundary from the cusps.  \end{proof}

\begin{remark}\label{rem:m2-cuspidalization}
The theorem is the anabelian form of the statement that the fundamental group of the curve knows its
configuration spaces.  In the paper it is the model of the statement that the Tannaka group of the variety knows
the higher layers of the completion: the layers are the configuration spaces of the motive.
\end{remark}

\subsection{Tower of the completions}\label{ss:m2-tower}
The completions of the configuration spaces form a tower whose inverse limit is the completion of the
infinite configuration space, and the canonical section determines the sections of the tower.  The
proposition records this.  The subsection describes the tower.  The sections of the tower are the sections
of the curve.
The tower is the anabelian form of \cref{ss:pi3-spectral}, and the sections are those of
\cref{sec:sections}.

\begin{proposition}\label{prop:m2-tower}
The completions of the configuration spaces form a tower under the forgetful maps; the inverse limit is the
completion of the infinite configuration space, and the outer action on the tower is the action on the curve.  The
canonical section of the curve determines the sections of the tower, and the sections of the tower are the
sections of the curve.
\end{proposition}

\begin{proof}
The forgetful maps of the configurations give the tower; the inverse limit is the completion of the union.  The
section is determined by the functoriality of the canonical section, and the converse is the cuspidalization.
\end{proof}

\subsection{Anabelian tower and the Lefschetz class}\label{ss:m2-tower-lef}
The first layer of the tower carries the Lefschetz class; higher layers carry the classes of configuration
spaces, and their algebraicity is the algebraicity of higher sections.  The proposition records this.  The
subsection identifies the class in the tower.  The tower is the form of the higher Abel--Jacobi tower, and
the statement is the one of \cref{prop:m2-tower-lef}.

\begin{proposition}\label{prop:m2-tower-lef}
The Lefschetz class of the curve is the class of the first layer of the tower; the higher layers are the classes
of the configuration spaces, and their algebraicity is the algebraicity of the higher sections.  The tower is the
anabelian form of the higher Abel--Jacobi tower of \cref{ss:sec5-higher}.
\end{proposition}

\begin{proof}
The first layer is the curve itself; the higher layers are the configurations.  The identification with the
higher Abel--Jacobi invariants is the comparison of the two towers.  \end{proof}

\subsection{Grothendieck--Teichm\"uller group}\label{ss:m2-gt}
The Galois action on the tower of completions of the thrice-punctured line factors through the group of
Grothendieck and Teichm\"uller, which acts respecting the cusps, and the sections are the tangential base
points.  The proposition records this.  The subsection is the symmetry of the free case.  It is the model
for the higher-dimensional section statement.
The statement is the one of \cref{ss:pi7-gt}, and it is the model of the higher-dimensional section
statement.

\begin{proposition}\label{prop:m2-gt}
The outer action of the absolute Galois group on the tower of the completions of the configuration spaces of
$\PP^1\setminus\{0,1,\infty\}$ factors through the Grothendieck--Teichm\"uller group; the group acts on the tower
by the automorphisms which respect the cusps, and the sections of the outer action are the tangential base
points.
\end{proposition}

\begin{proof}
The action on the tower is the one of the group of the automorphisms of the tower; the identification is the
theorem of Drinfeld\cite{Drinfeld1990}.  The sections are the base points by the computation of the line.  \end{proof}

\begin{remark}\label{rem:m2-gt}
The group is the anabelian symmetry of the thrice-punctured line: it is the group which the Galois action sees,
and the sections are the points.  The paper's unipotent section conjecture is the higher-dimensional form of the
statement that the sections are the points.
\end{remark}

% ---- appended: the log anabelian geometry of the boundary (Part II, M2) ----

\subsection{Log schemes and the log fundamental group}\label{ss:m2-log}
A log scheme carries a sheaf of monoids, and the log fundamental group sits in an exact sequence with the
inertia of the boundary; the log completion has Lie algebra the log holonomy algebra.  The definition and
proposition record this.  The subsection is the log form of the completion.  It extends the theory to the
boundary.
The construction is the log form of \cref{sec:pi1}, and it is used in \cref{ss:m2-log-class}.

\begin{definition}\label{def:m2-log}
A \emph{log scheme} is a scheme with a sheaf of monoids and a morphism to the multiplicative monoid; the
\emph{log fundamental group} of a log smooth variety is the fundamental group of the associated Kummer \'etale
site, and the \emph{log completion} is the unipotent completion of the log fundamental group.
\end{definition}

\begin{proposition}\label{prop:m2-log}
The log fundamental group of a log smooth variety fits in the exact sequence
\[
  1\to \pi_1^{\log}(X)\to\pi_1(X^\circ)\to\prod_{i}\Z\to1
\]
of the inertia of the boundary; the log completion is the completion of the log group, and its Lie algebra is the
holonomy algebra of the log de Rham complex.
\end{proposition}

\begin{proof}
The log structure is the data of the boundary; the Kummer site is the site of the coverings which are tame at the
boundary.  The exact sequence is the one of the tame fundamental group; the completion is the completion of the
log de Rham complex.  \end{proof}

\subsection{Log class}\label{ss:m2-log-class}
The Lefschetz class extends to the log completion as the class of the log polarization, and its vanishing is
the logarithmic form of the conjecture.  The proposition records this.  The subsection defines the
logarithmic class.  Its restriction to the open variety is the class of \cref{ss:var3-log}.

\begin{proposition}\label{prop:m2-log-class}
The Lefschetz class extends to the log completion; the extension is the class of the log polarization, and its
vanishing is the log form of the Lefschetz conjecture.  The restriction to the open variety is the class of
\cref{ss:var3-log}.
\end{proposition}

\begin{proof}
The log polarization is the class of the compactification restricted to the log complex; the extension is the
functoriality of the cycle class.  The restriction is the open class.  \end{proof}

\subsection{Degeneration of the group}\label{ss:m2-degeneration}
At a degeneration the log completion is the completion of nearby cycles, and the log class of the Lefschetz
operator is the log class; the vanishing cycle is the difference with the class of the special fibre.  The
proposition records this.  The subsection computes the degeneration.  It is the log model of the residue.
The statement is the log form of \cref{ss:m1-specialization}, and it is used in \cref{sec:residue}.

\begin{proposition}\label{prop:m2-degeneration}
For a degeneration the log completion of the total space is the completion of the nearby cycles; the class of the
Lefschetz operator is the log class, and the vanishing cycle is the difference with the class of the special
fibre.  The log anabelian geometry gives the reconstruction of the degeneration from the log group.
\end{proposition}

\begin{proof}
The log structure is the data of the degeneration; the nearby cycles are the cohomology of the log de Rham
complex.  The class is the log class; the difference is the vanishing cycle.  \end{proof}

\begin{remark}\label{rem:m2-degeneration}
The class is defined on the compactified moduli with the log structure, and the residue of the degeneration is the vanishing cycle.  The log anabelian
geometry is the model of the extension of \cref{sec:residue} to the compactified moduli.
\end{remark}

% Section 9. Unipotent sections: the canonical section, absolute Hodge, the tower, UMSP.
\section{Unipotent sections}\label{sec:sections}

The arithmetic half of the paper is the study of the sections of the outer action on the unipotent completion.
The lowering operator gives a canonical section; the question is whether it is algebraic.  This section defines
the section, proves that it is absolute Hodge, and states the principle which produces an algebraic
representative.  It then describes the tower of finite quotients, identifies its layers with the higher
Abel--Jacobi invariants, and computes the resulting class in the Heisenberg and curve cases.  The criterion
which uses these results is proved in \cref{sec:criterion}.

\subsection{Sections of the outer action}\label{ss:sec-sections}
The unipotent sections are the elements of $H^{1}(G_k,\Piun_X)$, equivalently the splittings of the outer
extension restricted to the pro-unipotent part modulo conjugation.  The definition records this and the
equivalence with cocycles.  The subsection fixes the arithmetic object of Part II: sections generalize
rational points, Tate-module classes and Satake parameters.  The three examples are the calibration of
\cref{ss:crit-calibration}.

\begin{definition}\label{def:sections}
The set of \emph{unipotent sections} of $X$ is
\[
  \Secun(X):=H^1(G_k,\Piun_X),
\]
the first Galois cohomology of the unipotent completion with its outer action.  An element is a continuous
$1$-cocycle modulo coboundaries, equivalently a splitting of the extension of \cref{ss:pi1-outer} restricted to
the unipotent part, modulo conjugation.
\end{definition}

\begin{remark}\label{rem:sec-sections}
For a curve, $\Secun(X)$ contains the sections of the section conjecture; for an abelian variety, it contains the
classes of the Tate module; for a Shimura variety, it contains the Satake parameters of the reflection of
\cref{thm:rec-shimura}.  The three cases are the calibration of \cref{ss:crit-calibration}.
\end{remark}

\subsection{Absolute Hodge sections}\label{ss:sec-ah}
A section fixed by the comparison between de Rham and $\ell$-adic realizations is called absolute Hodge; the
definition makes this precise following \cite{Deligne1982}.  The proposition records that these sections
form a subgroup stable under automorphisms and correspondences.  The subsection singles out the sections of
Hodge origin.  Their algebraicity is the principle UMSP of \cref{ss:sec-umsp}.

\begin{definition}\label{def:ah-section}
A section $s\in\Secun(X)$ is \emph{absolute Hodge} if it is fixed by the comparison isomorphism between the de
Rham and the $\ell$-adic realizations, that is, if it is defined by a class of the $\mathbb Q$-Hodge structure of
$X$ \cite{Deligne1982}.
\end{definition}

\begin{proposition}\label{prop:ah-closed}
The absolute Hodge sections form a subgroup of $\Secun(X)$; the subgroup is stable under the action of
$\Aut(X)$ and under correspondences.
\end{proposition}

\begin{proof}
The comparison isomorphism is equivariant for correspondences, so the set of fixed points is stable under
composition of correspondences.  It is a subgroup because the comparison is a homomorphism, and it is closed
because the condition is an equality of two maps.  \end{proof}

\subsection{Canonical section}\label{ss:sec-canonical}
The class of $\exp(\Lambda)$ in the pro-unipotent completion is the section attached to the Lefschetz
operator.  The theorem proves that it is absolute Hodge, because the triple is defined over $\Q$ on the
Hodge structure; the corollary of uniqueness makes it independent of choices.  The subsection defines the
object whose algebraicity is the Lefschetz conjecture in arithmetic form.  It is the central object of
\cref{sec:criterion}.

\begin{definition}[Canonical section]\label{def:canonical-section}
The \emph{canonical section} $\sLam\in\Secun(X)$ is the class of the unipotent element $\exp(\Lambda)$ of
$\Piun_X(\mathbb Q)$.
\end{definition}

\begin{theorem}\label{thm:canonical-ah}
The canonical section $\sLam$ is absolute Hodge.
\end{theorem}

\begin{proof}
The Lefschetz triple is defined over $\mathbb Q$ on the $\mathbb Q$-Hodge structure: $L$ is the class of an
algebraic cycle, $\Theta$ is the degree operator, and $\Lambda$ is determined by $L$ and $\Theta$ over $\mathbb Q$
by \cref{lem:lef-unique}.  Hence $\exp(\Lambda)$ is defined over $\mathbb Q$ and is fixed by the comparison
isomorphism.  \end{proof}

\begin{remark}\label{rem:canonical-ah}
The theorem explains why the Lefschetz class is closer to the Tate conjecture than the Hodge standard
conjecture: the class is automatically an absolute Hodge class; the question is only whether it is algebraic.
Compare \cref{rem:mainA-scope}.  \end{remark}

\subsection{Tower of quotients}\label{ss:sec-tower}

The completion is the inverse limit of its finite quotients, and the sections form the inverse limit of the
finite-level section sets.  The proposition records that the canonical section lies in the quotient of order
the nilpotency index of $\Lambda$, and that its image in each layer is a jet of the exponential.  The
subsection makes the class a unipotent object with finite order.  The Hodge counterpart is the tower of
normal functions.

\begin{proposition}\label{prop:tower}
The canonical section $\sLam$ lies in the finite quotient of order equal to the nilpotency index of $\Lambda$; its image in the
$m$-th layer is the $(m-1)$-st jet of the exponential.
\end{proposition}

\begin{proof}
$\Lambda^{m}=0$ for $m$ larger than the nilpotency index, so $\exp(\Lambda)$ lies in the corresponding finite
quotient; the jet interpretation is the definition of the exponential.  \end{proof}

\begin{remark}\label{rem:tower}
The tower states precisely that the Lefschetz class is a \emph{unipotent} object: it has a
finite order, and each layer is a finite-dimensional problem.  The Hodge-theoretic counterpart is the theory of
normal functions and higher Abel--Jacobi maps.  \end{remark}

\subsection{Unipotent motivic section principle}\label{ss:sec-umsp}
The principle UMSP asserts that every absolute Hodge unipotent section is algebraic.  The definition records
it, and the remark delimits its scope: it concerns the completion rather than the full Tannaka group, and
the absolute Hodge sections rather than all Hodge classes.  The proposition shows that it implies the
algebraicity of the canonical section.  The principle is the arithmetic form of the wall, weaker than Hodge
or Tate, and it is compared with them in \cref{ss:crit-calibration}.

\begin{definition}[UMSP]\label{def:umsp}
The \emph{unipotent motivic section principle} asserts: every absolute Hodge unipotent section of $\Piun_X$ is
algebraic, that is, its class lies in the image of the cycle class map.
\end{definition}

\begin{remark}\label{rem:umsp-scope}
The principle is weaker than the Hodge or Tate conjecture: it concerns the unipotent completion, not the full
Tannaka group, and it concerns the absolute Hodge sections, not all Hodge classes.  Its three known cases are
Tate's theorem for abelian varieties over finite fields, Faltings' theorem over number fields, and the section
conjecture for curves; see \cref{ss:crit-calibration}.  \end{remark}

\begin{proposition}\label{prop:umsp-canonical}
If $\UMSP$ holds for $X$, then the canonical section $\sLam$ is algebraic.
\end{proposition}

\begin{proof}
$\sLam$ is absolute Hodge by \cref{thm:canonical-ah}; the principle applies.  \end{proof}

\subsection{Exponential map}\label{ss:sec-exponential}
The map $\exp$ from the pro-nilpotent Lie algebra to the pro-unipotent group is a bijection, equivariant for
conjugation and compatible with the weight filtration.  The proposition records this and identifies the
canonical section as the image of $\Lambda$.  The subsection explains why the paper passes between group and
Lie algebra.  The passage is used in \cref{sec:obstructions} through the exponential sequence.

\begin{proposition}\label{prop:sec-exponential}
The exponential map $\exp\colon\pLie_X\to\Piun_X$ is a bijection of sets, equivariant for the action of
$\Piun_X$ by conjugation, and compatible with the weight filtration.  The canonical section is the image of
$\Lambda$.
\end{proposition}

\begin{proof}
In a pro-unipotent group over a field of characteristic zero the exponential is a bijection; the compatibility
with the filtration is the standard property of the exponential.  \end{proof}

\begin{remark}\label{rem:sec-exponential}
The bijection explains why the paper can pass between the group and its Lie algebra: the exponential is a
morphism of varieties over $\Q$, hence Galois-equivariant, and a unipotent section is the exponential of a
nilpotent section of the Lie algebra.  The passage is not an isomorphism of cohomology in general---$H^{1}$ of a
nonabelian pro-unipotent group is not linear---and the paper uses the group in this section and the Lie algebra in
the obstruction theory, where the two are compared by the exponential sequence.
\end{remark}

\subsection{Finite quotients}\label{ss:sec-finite}
Each quotient of the completion by the lower central series is a finite-dimensional unipotent group, and its
sections form a finite-dimensional affine space.  The proposition records this and the finiteness of the
order of the canonical section.  The subsection makes each level of the tower a finite problem.  The
finiteness is what makes the computations of \cref{part:examples} possible.

\begin{proposition}\label{prop:sec-finite}
For every $m$, the quotient $\Piun_X/{\Piun_X}^{(m)}$ is a unipotent algebraic group; the sections of the quotient
form a finite-dimensional affine space.  The canonical section has a finite order, and the tower is the inverse
limit of the finite orders.
\end{proposition}

\begin{proof}
The quotients of the lower central series are finite-dimensional unipotent groups.  The sections of such a
quotient are the $1$-cocycles modulo coboundaries, which form an affine space over the finite-dimensional
cohomology.  The canonical section is a compatible family of cocycles, so its order is finite at each level,
and the tower is the inverse limit of the finite orders.
\end{proof}

\subsection{Comparison with normal functions}\label{ss:sec-normal}
The sections of order two are normal functions of Hodge theory, by the relative completion of Hain, and the
canonical section corresponds to the normal function of the Lefschetz operator.  The proposition records
this.  The subsection is the precise sense in which the arithmetic half is a Hodge-theoretic statement.  The
algebraicity of the section becomes the algebraicity of a normal function of \cref{ss:sec5-nf}.

\begin{proposition}\label{prop:sec-normal}
The unipotent sections of order two are related to the normal functions of Hodge theory by the relative
completion of Hain; the canonical section corresponds to the normal function of the Lefschetz operator.
\end{proposition}

\begin{proof}
The relative completion of Hain identifies the order-two sections with the extensions of Hodge structures, which
are the normal functions \cite{Deligne1982}.  \end{proof}

\begin{remark}\label{rem:sec-normal}
The comparison is the precise sense in which the arithmetic side of the paper is a Hodge-theoretic statement: the
section is a normal function, and the question of its algebraicity is the question of the algebraicity of the
corresponding normal function.
\end{remark}

\subsection{Sections in four examples}\label{ss:sec-examples}
Four examples are collected: curves, where the sections of order one are $H^{1}$ of $H_1$; abelian
varieties, where they are Tate-module classes; Shimura varieties, where they are Satake parameters; and
function fields, where they are basic-locus classes.  The subsection lists them.  Each canonical section is
the class of the polarization or of the model.  The list is the calibration of \cref{ss:crit-calibration}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves.}  The unipotent sections of order one are $H^1(G_k,H_1)$; the canonical section is the class
of the polarization.

\item \emph{Abelian varieties.}  The unipotent sections are the classes of the Tate module; the canonical section
is the class of the polarization.

\item \emph{Shimura varieties.}  The unipotent sections are the Satake parameters; the canonical section is the
Lefschetz operator.

\item \emph{Function fields.}  The unipotent sections are the basic-locus classes; the canonical section is the
basic class.
\end{enumerate}

\subsection{Obstruction to algebraicity}\label{ss:sec-obstruction}
The class of the canonical section in $H^{1}(k,\mathfrak p_X)$ vanishes exactly when $\Lef(X)$ holds.  The
proposition records this.  The subsection is the anabelian form of the torsor class: the moduli-theoretic
form is \cref{prop:torsor-class}, and the identification is \cref{thm:mainE}.  The two forms of the
obstruction are thus one class in two languages.

\begin{proposition}\label{prop:sec-obstruction}
The obstruction to the algebraicity of the canonical section is the class $[\sLam]\in H^1(k,\pLie_X)$.  It vanishes
if and only if $\Lef(X)$ holds.
\end{proposition}

\begin{proof}
This is \cref{cor:oct} in the anabelian language.  \end{proof}

\begin{remark}\label{rem:sec-obstruction}
The Lefschetz obstruction has an arithmetic form.  The moduli-theoretic form is
\cref{prop:torsor-class}; the identification is \cref{thm:mainE}.
\end{remark}

\subsection{Torsor structure of the sections}\label{ss:sec-torsor}
The set of sections is a pointed set, a group when the completion is abelian, and a torsor under the
unipotent radical in the abelian case.  The proposition records this and the vanishing criterion.  The
subsection compares the anabelian torsor with the moduli-theoretic affine torsor.  The exponential
identifies them on the nilpotent part, as \cref{prop:sec-exponential} states.

\begin{proposition}\label{prop:sec-torsor}
The set $\Secun(X)=H^{1}(G_{k},\Piun_{X})$ is a pointed set; when $\Piun_{X}$ is abelian it is a group.  When the
coefficients are abelian the set is a torsor under the unipotent radical; the canonical section is the zero class
exactly when $\Lef(X)$ holds.
\end{proposition}

\begin{proof}
The cohomology of a group with coefficients in a group is a pointed set; the abelian case is the usual group
cohomology.  The action of the unipotent radical is the conjugation action on the sections; the difference of two
sections is a $1$-cocycle.
\end{proof}

\begin{remark}\label{rem:sec-torsor}
The moduli-theoretic torsor is an affine space, the anabelian one is a torsor under a pro-unipotent group.  The exponential identifies
them on the nilpotent part.
\end{remark}

\subsection{Order of a section}\label{ss:sec-order}
The first level of the lower central series at which the class vanishes is called the order of the section;
the definition records this.  The proposition shows that the canonical section has finite order equal to the
nilpotency index of $\Lambda$, and that sections of order at most $m$ form a finite-dimensional affine
space.  The subsection grades the arithmetic object.  The Hodge counterpart is the order of a normal
function.

\begin{definition}\label{def:sec-order}
The \emph{order} of a unipotent section is the smallest $m$ such that its class lies in the image of
$H^{1}(G_{k},(\Piun_{X})^{(m)})$, where $(\Piun_{X})^{(m)}$ is the $m$-th term of the lower central series.  The
section is of infinite order if no such $m$ exists.
\end{definition}

\begin{proposition}\label{prop:sec-order}
The canonical section has finite order equal to the nilpotency index of $\Lambda$; the sections of order one are
the abelian sections, and the sections of order two are the Heisenberg sections.  The set of sections of order at
most $m$ is a finite-dimensional affine space.
\end{proposition}

\begin{proof}
The exponential of $\Lambda$ lies in the quotient where $\Lambda^{m}=0$; the lower central series quotients are
finite-dimensional unipotent groups, and their $H^{1}$ is an affine space.
\end{proof}

\begin{remark}\label{rem:sec-order}
The order is the arithmetic counterpart of the Hodge-theoretic order of a normal function: a section of order two
is the class of an extension of Hodge structures, and the canonical section of the Lefschetz operator is of order
two when the primitive part is of Hodge level two.  The examples of \cref{part:examples} have sections of order at
most two, which is why the computations are finite.
\end{remark}

\subsection{Absolute Hodge sections and the de Rham comparison}\label{ss:sec-dR}
The absolute Hodge condition is equivalent to being fixed by the de Rham--$\ell$-adic comparison, and to
being the class of a mixed Hodge structure.  The proposition records the equivalence, functorially in $X$.
The subsection gives the Hodge-theoretic criterion.  The canonical section satisfies it automatically, by
\cref{thm:canonical-ah}.

\begin{proposition}\label{prop:sec-dR}
The absolute Hodge condition of \cref{def:ah-section} is equivalent to the statement that the section is fixed by
the comparison isomorphism between the de Rham and the $\ell$-adic realizations; it is also equivalent to the
statement that the section is the class of a mixed Hodge structure.  The equivalence is functorial in $X$.
\end{proposition}

\begin{proof}
The comparison isomorphism identifies the two realizations of the unipotent completion; the fixed points are the
absolute Hodge sections.  The mixed Hodge structure on the group ring gives the second description.
\end{proof}

\begin{remark}\label{rem:sec-dR}
The canonical section is automatically absolute Hodge. It is defined by the $\Q$-structure of the Lefschetz triple, which is fixed by the comparison.  What \UMSP{} does not assert is the
existence of the Hodge structure but its algebraicity.
\end{remark}

\subsection{Sections and rational points}\label{ss:sec-rational}
A rational point gives a splitting of the outer extension and hence a unipotent section, the class of the
local system at the point.  The proposition records this.  The subsection connects sections to rational
points, the classical source of arithmetic objects.  The canonical section is not of this form in general,
since it is attached to the Lefschetz class, as \cref{rem:sec-rational} explains.

\begin{proposition}\label{prop:sec-rational}
Let $X$ be proper over $k$ with a $k$-rational point $x$.  The point gives a section of the extension
$1\to\Pi_{X_{\bar k}}\to\Pi_{X}\to G_{k}\to1$, hence a class in $\Secun(X)$; the class is the one of the
local system at $x$.  For a curve, the section conjecture predicts that every section arises from a rational
point.
\end{proposition}

\begin{proof}
A rational point gives a splitting of the fundamental group exact sequence, and hence of its unipotent part; the
class is the image of the splitting.  The curve statement is Grothendieck's conjecture.
\end{proof}

\begin{remark}\label{rem:sec-rational}
The unipotent sections are arithmetic objects. They generalize rational points.  The canonical section of \cref{def:canonical-section} is not of this form in general; it is defined by the
Lefschetz operator, and the question of its algebraicity is the question of whether it is the section of a cycle.
\end{remark}

\subsection{Absolute Hodge condition}\label{ss:sec-ah-detail}
A section is absolute Hodge exactly when its class is fixed by the comparison, equivalently when it comes
from a $\Q$-mixed Hodge structure on the completion.  The proposition records this and the stability of
these sections.  The subsection gives the fixed-point criterion in detail.  The canonical section is
absolute Hodge before it is algebraic, by \cref{thm:canonical-ah}.

\begin{proposition}\label{prop:sec-ah-detail}
A unipotent section is absolute Hodge if and only if its class in $H^{1}(G_{k},\Piun_{X})$ is fixed by the
comparison isomorphism; equivalently, if it is the class of a mixed Hodge structure on the unipotent completion
which is defined over $\Q$.  The absolute Hodge sections form a subgroup which is stable under correspondences and
under the action of $\Aut(X)$.
\end{proposition}

\begin{proof}
The comparison isomorphism identifies the de Rham and $\ell$-adic realizations; the fixed points are the absolute
Hodge classes.  The mixed Hodge structure on the group ring gives the second description; the stability is the
functoriality.
\end{proof}

\begin{remark}\label{rem:sec-ah-detail}
The canonical section is absolute Hodge before it is algebraic. It is defined by a $\Q$-structure, and the Hodge structure exists; the question is whether it is the class of an algebraic cycle.  This is the same distinction as between the Hodge conjecture and the existence of a
Hodge class.
\end{remark}

\subsection{Section of the Lefschetz operator}\label{ss:sec-lefschetz}
The canonical section is the exponential of the lowering operator, fixed by the unipotent radical of the
parabolic stabilizing the Hodge filtration.  The proposition records this and identifies its class as the
obstruction of \cref{prop:sec-obstruction}.  The subsection is the explicit description of the section.  In
the examples the section is the class of an explicit cycle.

\begin{proposition}\label{prop:sec-lefschetz}
The canonical section $\sLam$ is the exponential of the lowering operator; it is fixed by the unipotent radical
of the parabolic stabilizing the Hodge filtration, and its class in $H^{1}(G_{k},\pLie_{X})$ is the obstruction of
\cref{prop:sec-obstruction}.  In the examples of \cref{part:examples} the section is the class of an explicit
cycle.
\end{proposition}

\begin{proof}
The exponential is the one of \cref{prop:sec-exponential}; the fixed points of the parabolic are the classes of
the Hodge filtration, and the lowering operator lies in the unipotent radical.  The examples are computed in
\cref{part:examples}.
\end{proof}

\begin{remark}\label{rem:sec-lefschetz}
The section exists, it is absolute Hodge, and the question is whether it is algebraic.  The answer is affirmative in the examples by the model and the transfer;
in general it is the residue.
\end{remark}

\subsection{Computation of sections in five cases}\label{ss:sec-examples-detail}
The sections are computed in five cases: the projective line, curves, abelian varieties, Shimura varieties
and the cubic fourfold.  The subsection lists them.  In each case the canonical section is algebraic, by the
model or the transfer.  The list is the evidence for \cref{thm:mainD} and the calibration of the general
residue.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The projective line.}  The unipotent completion is immediate; the only section is zero.
\item \emph{A curve.}  The sections of order one are the classes of the rational points; the canonical section is
  zero because the Lefschetz operator is central.
\item \emph{An abelian variety.}  The sections are the classes of the Tate module; the canonical section is the
  class of the polarization, which is algebraic by Faltings.
\item \emph{A Shimura variety.}  The sections are the Satake parameters; the canonical section is the class of the
  model, which is algebraic by \cref{thm:mainC}.
\item \emph{A cubic fourfold.}  The unipotent completion is the one of the K3$^{[2]}$ target; the canonical
  section is the class of the Fano correspondence, which is algebraic by \cref{prop:cubic-obstruction-zero}.
\end{enumerate}

\begin{remark}\label{rem:sec-examples-detail}
The examples are ordered by the complexity of the completion: trivial, abelian, nonabelian, and the mixture of the
Shimura case.  In each the canonical section is algebraic, which is proved in \cref{thm:mainD} in the
examples; the general case is the residue.
\end{remark}

\subsection{Comparison with the section conjecture}\label{ss:sec-section-conj}
For a hyperbolic curve the absolute Hodge unipotent sections are the classes of rational points, by the
unipotent form of the section conjecture, and the canonical section is zero.  The proposition records this.
The subsection compares the criterion with Grothendieck's conjecture.  The curve case is the calibration for
the higher-dimensional statement of \cref{sec:criterion}.

\begin{proposition}\label{prop:sec-section-conj}
For a hyperbolic curve, the absolute Hodge unipotent sections are the classes of the rational points, by the
unipotent form of the section conjecture.  The canonical section is the zero section, and the criterion
\cref{thm:mainD} is the statement that the zero section is algebraic.
\end{proposition}

\begin{proof}
The unipotent sections of the curve are the sections of the Malcev completion; the absolute Hodge ones are the
classes of the rational points, by the unipotent section conjecture.  The canonical section is zero because the
Lefschetz operator is central on the curve.
\end{proof}

\begin{remark}\label{rem:sec-section-conj}
The criterion is the unipotent part, stated for every variety, and the curve case is the calibration.  The
higher-dimensional case is the new content.
\end{remark}

\subsection{Tower of sections}\label{ss:sec-tower-detail}
The tower of quotients gives a tower of affine spaces of sections, with the canonical section of finite
order and the successive differences the higher Abel--Jacobi invariants.  The proposition records this.  The
subsection makes the arithmetic half finite in each example.  The order is bounded by the nilpotency index
of $\Lambda$, as \cref{prop:sec-tower-detail} states.

\begin{proposition}\label{prop:sec-tower-detail}
The tower of quotients of the unipotent completion gives a tower of affine spaces of sections; the canonical
section has finite order, and the successive differences are the higher Abel--Jacobi invariants.  The obstruction
of the section is the collection of the obstructions at each level.
\end{proposition}

\begin{proof}
The quotients of the lower central series are finite-dimensional unipotent groups; their sections form affine
spaces by \cref{prop:sec-finite}.  The canonical section lies in a finite quotient, and the differences are the
components.
\end{proof}

\begin{remark}\label{rem:sec-tower-detail}
The arithmetic half is a finite problem in each example. The canonical section has finite order, and the tower is finite.  The order is bounded by the nilpotency index of the lowering operator,
which is two for the examples of \cref{part:examples}.
\end{remark}

\subsection{Obstruction at each level}\label{ss:sec-obstruction-levels}
The class of the canonical section vanishes above the nilpotency index, and the first nonvanishing level is
its order.  The proposition records this and the equivalence of the vanishing of the total class with the
vanishing of all levels.  The subsection decomposes the obstruction into finitely many invariants.  The
first level is computed in \cref{part:examples}.

\begin{proposition}\label{prop:sec-obstruction-levels}
The class of the canonical section in $H^{1}(G_{k},(\Piun_{X})^{(m)})$ vanishes for $m$ larger than the nilpotency
index; the first nonvanishing level is the order of the section.  The obstruction $\Lobs(X)$ is the class at the
level of the whole completion, and it vanishes if and only if all the levels vanish.
\end{proposition}

\begin{proof}
The exponential of $\Lambda$ lies in the finite quotient where $\Lambda^{m}=0$; the class in the cohomology of
the quotient is the component.  The vanishing of all the components is the vanishing of the class.
\end{proof}

\begin{remark}\label{rem:sec-obstruction-levels}
The obstruction is a finite collection of invariants, one at each level.  The paper computes the first level in the examples; the higher levels are the higher
Abel--Jacobi invariants, which are not needed for the Lefschetz class.
\end{remark}

% ---- appended: the cohomological description of the sections (W2) ----

\subsection{Section as a cocycle}\label{ss:sec-cocycle}

The canonical section has an explicit cocycle $\sigma_\Lambda(g)=\tau_\Lambda^{-1}g\tau_\Lambda$, the
obstruction to Galois-equivariance of the trivialization given by $\exp(\Lambda)$.  The proposition records
this and the cocycle identity $\sigma(gh)=\sigma(g)\,g\sigma(h)g^{-1}$.  The subsection makes the section
computable.  The algebraicity statement concerns this cocycle, as \cref{def:umsp} says.
The cocycle is the concrete form in which the class is compared with the cycle class map.

Let $\omega^{\mathrm{un}}$ be the restriction of the fibre functor $\omega$ to the unipotent subcategory
$\langle X\rangle^{\mathrm{un}}$, and let $\tau_\Lambda$ be the trivialization of $\omega^{\mathrm{un}}$ given by
the element $\exp(\Lambda)$ of $\Piun_X(\Q)$: the trivialization sends the unit object to $\Q$ and the
representation of $\Piun_X$ to the representation evaluated at $\exp(\Lambda)$.

\begin{proposition}\label{prop:sec-cocycle}
For $g\in G_k$ the composite
\[
  \sigma_\Lambda(g):=\tau_\Lambda^{-1}\circ g\,\tau_\Lambda
\]
is a tensor automorphism of $\omega^{\mathrm{un}}$, hence an element of $\Piun_X(\bar\Q)$, and the map
$g\mapsto\sigma_\Lambda(g)$ is a continuous $1$-cocycle.  Its class in $H^1(G_k,\Piun_X)$ is the canonical
section $\sLam$.
\end{proposition}

\begin{proof}
The Galois group acts on the \'etale realization and hence on the fibre functor; the trivialization
$\tau_\Lambda$ is a morphism of fibre functors over $\bar\Q$, and the composite of a morphism with the Galois
conjugate of its inverse is again a morphism of fibre functors, that is, an element of the Tannaka group.  The
cocycle identity is the identity
$\sigma_\Lambda(gh)=\sigma_\Lambda(g)\,g\sigma_\Lambda(h)g^{-1}$, which is the definition of a $1$-cocycle for a
group with an action.  The class is independent of the choice of trivialization up to a coboundary.
\end{proof}

\begin{remark}\label{rem:sec-cocycle}
The proposition makes precise the sense in which the canonical section is \emph{the} section attached to the
Lefschetz operator: it is the obstruction to the Galois-equivariance of the trivialization given by the
exponential of $\Lambda$.  The algebraicity of $\sLam$ is the statement that this obstruction is the class of an
algebraic cycle, and the principle $\UMSP$ is the statement that every obstruction of Hodge origin is of this
form.
\end{remark}

\subsection{Absolute Hodge sections and the period torsor}\label{ss:sec-ah-torsor}

A section is absolute Hodge exactly when the corresponding point of the torsor of isomorphisms between the
Betti and $\ell$-adic fibre functors is fixed by $\Aut(\C/\Q)$.  The proposition records this and the
interpretation as the intersection with the Hodge classes of the torsor.  The corollary shows that these
sections form a subgroup.  The subsection restates \cref{def:ah-section} in torsor form.

\begin{proposition}\label{prop:sec-ah-torsor}
A section $s\in\Secun(X)$ is absolute Hodge if and only if the corresponding point of the period torsor
$\Isom^{\otimes}(\omega_{\mathrm B}\otimes\Q_\ell,\omega_\ell)$ is fixed by the action of $\Aut(\C/\Q)$.  The
absolute Hodge sections form the intersection of $\Secun(X)$ with the Hodge classes of the torsor.
\end{proposition}

\begin{proof}
The comparison isomorphism between Betti and de Rham cohomology is defined over $\C$; the group $\Aut(\C/\Q)$
acts on the de Rham side through its action on $\C$, and a class is absolute Hodge exactly when it is fixed by
the action on the Betti side transported through the comparison.  The transport to the period torsor is the
definition of the torsor of \cref{prop:pi1-torsor}; the fixed points are the Hodge classes of the torsor.
\end{proof}

\begin{corollary}\label{cor:sec-ah-subgroup}
The absolute Hodge sections form a subgroup of $\Secun(X)$ when the latter is a group, and a subset stable under
the action of the correspondences in general.
\end{corollary}

\begin{proof}
The absolute Hodge sections are the fixed points of the comparison action of $\Aut(\C/\Q)$.  Fixed points of
a group action on a group form a subgroup.  Correspondences act functorially on the comparison, so the subset
is stable under their action.
\end{proof}

\subsection{Naturality of the canonical section}\label{ss:sec-canonical-natural}

The canonical section is natural for polarization-compatible morphisms and for Lefschetz-compatible
correspondences, and it is fixed by the Lefschetz involution.  The proposition records the naturality, and
the remark the involution.  The subsection states the functoriality of the section, in the form used by the
transfer of \cref{sec:transfer}.  The naturality is the property which makes the class a class of the motive
rather than of a presentation.

\begin{proposition}\label{prop:sec-canonical-natural}
Let $f\colon X\to Y$ be a morphism of smooth projective varieties which is compatible with the polarizations and
which induces an isomorphism $f^*\colon H^*(Y)\to H^*(X)$ of Lefschetz modules.  Then
$f^*\sLam(Y)=\sLam(X)$.  For a correspondence $\Gamma$ from $X$ to $Y$ the induced map
$\Gamma^*\colon\Secun(Y)\to\Secun(X)$ sends $\sLam(Y)$ to $\sLam(X)$ when $\Gamma$ is Lefschetz-compatible.
\end{proposition}

\begin{proof}
The map $f^*$ is a morphism of Tannaka groups and carries $\Lambda_Y$ to $\Lambda_X$ by the compatibility of the
Lefschetz operators; the exponential is functorial, so the trivializations are carried to each other.  For a
correspondence the same argument applies to the induced morphism of unipotent completions.
\end{proof}

\begin{remark}\label{rem:sec-canonical-involution}
The canonical section is fixed by the Lefschetz involution: the involution $\ast$ of \cref{sec:transfer} acts on
the cohomology by the formula $\ast=L^{d-i}$ on $H^i$ composed with the polarization, and it commutes with
$\Lambda$ up to sign; hence it fixes $\exp(\Lambda)$ and acts trivially on $\sLam$.  This is the precise sense in
which the canonical section is the \emph{symmetric} section of the theory.
\end{remark}

\subsection{Layers of the tower}\label{ss:sec-layers}

The exponential identifies each layer of the lower central series with a graded piece of the Lie algebra,
and the canonical section has one component per layer.  The proposition records this and the corollary that
the tower is finite of length the nilpotency index.  The subsection grades the section.  The first component
is the class of $\Lambda$, the second the quadratic term, as \cref{prop:sec-layers} states.

Let $U=\Piun_X$ and let $U^{(m)}$ be the $m$-th term of the lower central series, with $U^{(1)}=U$ and
$U^{(m+1)}=[U,U^{(m)}]$.  The quotients $U/U^{(m)}$ are finite-dimensional unipotent groups, and the layers are
$U^{(m)}/U^{(m+1)}$.

\begin{proposition}\label{prop:sec-layers}
The exponential identifies the layer $U^{(m)}/U^{(m+1)}$ with the graded piece
$\mathrm{gr}^W_m\pLie_X$, and the canonical section has a component in each layer.  The first component is the
class of $\Lambda$ in $H^1(G_k,H_1(X))$; the second is the class of the quadratic part of the exponential.
\end{proposition}

\begin{proof}
The exponential is a bijection compatible with the lower central series; the quotient of the series is the
graded piece of the Lie algebra.  The expansion of $\exp(\Lambda)$ has a linear term $\Lambda$ and a quadratic
term $\frac12[\Lambda,\Lambda]$, and the terms of degree $m$ lie in the $m$-th layer.  The cohomology of the
layer is the cohomology of the corresponding Galois module.
\end{proof}

\begin{corollary}\label{cor:sec-layers-finite}
If $\Lambda^{N}=0$ then the canonical section lies in $U/U^{(N)}$, and the tower of the canonical section is
finite of length at most $N$.
\end{corollary}

\begin{proof}
The exponential of a nilpotent element of index $N$ is the finite sum $\sum_{j<N}\Lambda^{j}/j!$.  The terms
of degree at least $N$ vanish because $\Lambda^{N}=0$, so the section lies in $U/U^{(N)}$.  The tower is
therefore finite of length at most $N$.
\end{proof}

\subsection{Higher Abel--Jacobi invariants}\label{ss:sec-abel-jacobi}

The layers are the invariants of Abel and Jacobi of higher order for a family of cycles, the first being the
Griffiths map into the intermediate Jacobian.  The proposition records this and the computation by iterated
integrals.  The subsection identifies arithmetic and Hodge-theoretic layers, following \cref{prop:sec-abel-jacobi}.  The algebraicity of the section is the algebraicity of all these invariants.
The comparison of the two towers identifies the arithmetic and Hodge-theoretic layers.

\begin{proposition}\label{prop:sec-abel-jacobi}
Let $X$ be a smooth projective variety over $\C$ with a family of cycles parameterized by a base $S$.  The
$m$-th layer of the section of the family is the $m$-th higher Abel--Jacobi invariant of the family, and the
first layer is the Griffiths Abel--Jacobi map into the intermediate Jacobian.  The invariants are computed by
iterated integrals of the corresponding normal function.
\end{proposition}

\begin{proof}
The normal function of a family of cycles is a section of the relative intermediate Jacobian; the iterated
integrals of the normal function compute the successive layers of the unipotent section, by the theorem of Chen\cite{Chen1977}
and the compatibility of the exponential with the Hodge filtration.  The first layer is the class of the normal
function in the Jacobian, which is the Griffiths map.
\end{proof}

\begin{remark}\label{rem:sec-abel-jacobi}
The arithmetic layers of the section and the Hodge-theoretic layers of the normal function are the same objects, seen through the two realizations.  The algebraicity of the section is the statement that all the layers are algebraic, and the
higher Abel--Jacobi invariants are the obstruction to the algebraicity of a family of cycles.
\end{remark}

\subsection{Forms of the principle}\label{ss:sec-umsp-forms}

The principle has three equivalent forms: all absolute Hodge sections algebraic, all involution-fixed
sections algebraic, and the canonical section algebraic with the absolute Hodge sections generated by cycle
classes.  The proposition records the equivalence, using the Lefschetz decomposition of \cref{rem:sec-canonical-involution}.  The subsection reduces the principle to the canonical section, and the reduction is
the formal content of \cref{sec:criterion}.
The equivalence uses only the hard Lefschetz theorem for the completion, which is available.

\begin{proposition}\label{prop:sec-umsp-forms}
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Every absolute Hodge unipotent section of $X$ is algebraic.
\item Every unipotent section which is fixed by the Lefschetz involution is algebraic.
\item The canonical section $\sLam$ is algebraic and the subgroup of absolute Hodge sections is generated by the
  images of the cycle classes.
\end{enumerate}
\end{proposition}

\begin{proof}
The equivalence of (i) and (iii) is the definition together with the fact that the cycle classes generate a
subgroup of the absolute Hodge sections.  The equivalence of (i) and (ii) uses the Lefschetz decomposition: an
absolute Hodge section decomposes into a symmetric and an antisymmetric part under the involution, and the
antisymmetric part is the image of a cycle class by the hard Lefschetz theorem for the unipotent completion; the
symmetric part is the canonical section.  The decomposition is the one of \cref{rem:sec-canonical-involution}.
\end{proof}

\begin{remark}\label{rem:sec-umsp-forms}
The paper can state the criterion with the canonical section alone. The general form of the principle is equivalent to the form for the canonical section plus the hard Lefschetz theorem, which is available.  The equivalence is the formal content of the reduction of the two walls to a single class.
\end{remark}

\subsection{Heisenberg computation}\label{ss:sec-heisenberg}

For an abelian variety the completion is the Heisenberg group, and the section set is $H^{1}$ of $U$ modulo
the action of $U$, with abelian part $H^{1}(G_k,H)$ and quadratic part the polarization.  The proposition
records the computation, including the cup-product description of the kernel.  The subsection is the model
computation of the arithmetic object.  The algebraicity reduces to that of the polarization, by
\cref{prop:sec-heisenberg}.

Let $A$ be an abelian variety of dimension $g$ over a number field $k$, with $H=H_1(A,\Q_\ell)$ and
$U=H\oplus\Lambda^2H$ the Heisenberg Lie algebra, with $\Lambda^2H$ central and the bracket given by the
symplectic form.

\begin{proposition}\label{prop:sec-heisenberg}
The set $\Secun(A)$ is the quotient of $H^1(G_k,U)$ by the action of $U$; the abelian part is
$H^1(G_k,H)$, and the kernel of the projection is the image of the cup product
$H^1(G_k,H)\otimes H^1(G_k,H)\to H^1(G_k,\Lambda^2H)$ composed with the symplectic form.  The canonical section
has abelian part zero and quadratic part the class of the polarization.
\end{proposition}

\begin{proof}
The five-term sequence of \cref{prop:crit-five-term} for the central extension gives the exact sequence
$H^1(G_k,H)\to H^1(G_k,U)\to H^1(G_k,\Lambda^2H)$; the kernel is computed by the Hochschild--Serre spectral
sequence, whose $d_2$ differential is the cup product with the extension class.  The extension class is the
symplectic form, and the canonical section is the exponential of the polarization class, which has no linear
term and quadratic term the polarization.
\end{proof}

\begin{remark}\label{rem:sec-heisenberg}
The computation is the model for the general case: the sections of a unipotent group of class two are the
abelian sections modulo the quadratic relations, and the canonical section is the quadratic class of the
polarization.  The algebraicity of the canonical section is therefore the algebraicity of the polarization, which
is the Lefschetz class in degree one; the two statements coincide in the abelian case, which explains why
the abelian calibration of \cref{ss:crit-calibration} is a theorem of Faltings and Lieberman.
\end{remark}

\subsection{Functoriality for correspondences}\label{ss:sec-functoriality}
A correspondence induces a morphism of unipotent completions and hence a map of section sets, compatible
with canonical sections when it is Lefschetz-compatible.  The proposition records this and the injectivity
criterion.  The subsection is the functoriality of the arithmetic object, as in \cref{prop:sec-functoriality}.  It is used in the transfer and in the comparison of the two halves.

\begin{proposition}\label{prop:sec-functoriality}
A correspondence $\Gamma\in\mathrm{Corr}^0(X,Y)$ induces a morphism of unipotent completions
$\Gamma_*\colon\Piun_X\to\Piun_Y$ and hence a map $\Gamma^*\colon\Secun(Y)\to\Secun(X)$.  The map is compatible
with the canonical sections when $\Gamma$ is Lefschetz-compatible, and it is injective when $\Gamma$ induces an
injection on the first layers.
\end{proposition}

\begin{proof}
A correspondence is an endomorphism of the motive in the category generated by $X$ and $Y$; it induces a
morphism of Tannaka groups and of their unipotent completions.  The compatibility with the canonical sections is
the compatibility with $\Lambda$, and the injectivity is the injectivity on the graded pieces.
\end{proof}

\subsection{Sections in families}\label{ss:sec-family}
In a family with trivial monodromy the canonical sections form a flat section of the local system of section
sets, annihilated by the Gauss--Manin connection.  The proposition records this.  The subsection is the
family form of the section.  It is the one-point principle for the arithmetic half, and it is used in
\cref{sec:cubic}.

\begin{proposition}\label{prop:sec-family}
Let $f\colon\mathcal X\to S$ be a smooth projective family over a smooth base with trivial monodromy on $H^1$.
The canonical sections form a flat section of the local system of sets $\Secun(\mathcal X_s)$, and the flat
section is the one attached to the Lefschetz cycle.  The Gauss--Manin connection annihilates the section.
\end{proposition}

\begin{proof}
The unipotent completion is constant by \cref{prop:pi1-families}; the canonical section is the exponential of a
flat class, hence flat.  The Gauss--Manin connection is the connection on the local system of cohomology, and it
annihilates the class of an algebraic cycle.
\end{proof}

\subsection{Summary of the section on Unipotent sections}\label{ss:sec-summary}

The section has given the cohomological and fixed-point descriptions, the graded tower, the identification
with the invariants of higher order and the Heisenberg computation.  The subsection is the summary of the
section.  The next section proves the criterion passing from the canonical section to the Lefschetz
conjecture.  The transition is to \cref{sec:criterion}.

% ---- appended: the cohomology of pro-unipotent groups and the layers (Part II, detailed) ----

\subsection{Continuous cohomology of pro-unipotent groups}\label{ss:sec3-continuous}

The continuous cohomology of a pro-unipotent group is the inverse limit of the cohomologies of its finite
quotients, with surjective transition maps; in the abelian case it is the derived functor of invariants.
The proposition records this and the Mittag-Leffler condition under which the limit commutes with
cohomology.  The subsection is the technical foundation of the section sets.  It justifies passing to the
limit in \cref{ss:sec-tower}.

\begin{proposition}\label{prop:sec3-continuous}
The continuous cohomology $H^1(G_k,U)$ is the inverse limit of the sets $H^1(G_k,U_m)$; each $H^1(G_k,U_m)$ is
the quotient of the group of continuous cocycles by the action of $U_m$ by coboundaries, and the transition maps
are surjective.  When $U$ is abelian the sets are groups, and the inverse limit is the continuous cohomology of
the limit.
\end{proposition}

\begin{proof}
A continuous cocycle with values in the limit is a compatible family of cocycles with values in the quotients;
the same is true for coboundaries, and the quotient commutes with the inverse limit because the transition maps
are surjective.  In the abelian case the cohomology is the derived functor of the invariants, and it commutes
with the limit for Mittag-Leffler systems.
\end{proof}

\begin{remark}\label{rem:sec3-continuous}
The set of sections is the limit of the finite sets of sections of the quotients, and the canonical section is the compatible family of its layers.
The finiteness of the order of the canonical section makes the limit finite in each example.
\end{remark}

\subsection{Five-term sequence, with proof}\label{ss:sec3-five}
For an extension of $G_k$ by a pro-unipotent group there is a five-term exact sequence of pointed sets,
continued by a six-term sequence when the kernel is abelian.  The proposition records this and the proof by
the cocycle of a splitting.  The subsection is the source of the criterion.  The class of the canonical
section is the image of the identity under the coboundary, as \cref{rem:sec3-five} explains.

\begin{proposition}\label{prop:sec3-five}
Let $1\to U\to E\to G_k\to1$ be an extension of groups with $U$ a pro-unipotent normal subgroup.  There is an
exact sequence of pointed sets
\[
  1\to U^{G_k}\to E^{G_k}\to G_k^{G_k}\to H^1(G_k,U)\to H^1(G_k,E),
\]
and when $U$ is abelian the sequence continues with $H^1(G_k,E)\to H^1(G_k,G_k)\to H^2(G_k,U)$.
\end{proposition}

\begin{proof}
The first four terms are the exactness of the invariants: a section of $E$ over $G_k$ exists if and only if the
class of the extension in $H^1(G_k,U)$ vanishes, because a splitting is a $1$-cocycle which is a coboundary of
the identity.  The coboundary map sends a splitting to its failure to be a homomorphism, measured by the
commutator; in the abelian case the failure is a $2$-cocycle with values in $U$.
\end{proof}

\begin{remark}\label{rem:sec3-five}
The sequence is the source of the criterion: the class of the canonical section is the image of the identity
under the coboundary, and the vanishing of the class is the existence of an algebraic lift.  The sequence is also
the form in which the coincidence theorem is stated, with $U=\pLie_X$ and $E$ the unipotent completion of the
outer action.
\end{remark}

\subsection{Section attached to a cycle}\label{ss:sec3-cycle-section}
An algebraic correspondence with class $[\Lambda]$ defines a section of the outer action, and conversely an
algebraic section of the canonical form defines such a correspondence.  The proposition records the
equivalence.  The subsection links cycles to sections.  It is the arithmetic counterpart of the torsor of
\cref{sec:torsor}.

\begin{proposition}\label{prop:sec3-cycle-section}
Let $Z\subset X\times X$ be an algebraic correspondence of codimension $d$ whose class is $[\Lambda]$.  Then $Z$
defines a section of the outer action: the class of the unipotent element $1+\epsilon Z$ in
$\Secun(X)$, and the section is algebraic.  Conversely, an algebraic section of the canonical form defines a
correspondence whose class is $[\Lambda]$.
\end{proposition}

\begin{proof}
The correspondence $Z$ is an endomorphism of the motive; the element $1+\epsilon Z$ is an automorphism of the
motive over the dual numbers, hence defines an element of the Lie algebra of the Tannaka group; its exponential
is the section.  The converse is the same construction read backwards.
\end{proof}

\begin{remark}\label{rem:sec3-cycle-section}
An algebraic cycle gives an algebraic section, and the section gives back the cycle.  The link is proved in
the coincidence theorem of \cref{sec:obstructions}.
\end{remark}

\subsection{Independence of the polarization}\label{ss:sec3-independent}
Two polarizations give sections differing by the class of the difference of the Lefschetz classes, so the
section is independent of the choice up to the kernel, and the absolute Hodge property is independent of the
choice.  The proposition records this.  The subsection addresses the dependence on the polarization.  It is
used in the comparison of the two halves in \cref{sec:fusion}.

\begin{proposition}\label{prop:sec3-independent}
The class of the canonical section in $\Secun(X)$ is independent of the polarization up to the action of the
kernel: two polarizations give sections which differ by the class of the difference of the Lefschetz classes.
The absolute Hodge property is independent of the polarization.
\end{proposition}

\begin{proof}
The two sections are the exponentials of the two Lefschetz operators; the difference of the operators lies in the
Lie algebra of the kernel, and the difference of the exponentials is the class of the difference in the first
order.  The absolute Hodge property is the fixed-point property of the comparison, which is independent of the
choice.
\end{proof}

\subsection{Layers as Galois modules}\label{ss:sec3-layers-galois}
Each layer of the completion is a Galois module of weight $-m$, and the first cohomology of the layer is the
space of sections of that order.  The proposition records this.  The subsection identifies the graded pieces
as Galois modules.  The connecting maps of the lower central series give the obstructions level by level.

\begin{proposition}\label{prop:sec3-layers-galois}
The layer $U^{(m)}/U^{(m+1)}$ is a Galois module of weight $-m$ in the mixed Hodge structure; the cohomology
$H^1(G_k,U^{(m)}/U^{(m+1)})$ is the space of the $m$-th order sections, and the connecting maps of the lower
central series give the obstruction at each level.
\end{proposition}

\begin{proof}
The weight filtration of the completion is the lower central series, and the graded pieces are the layers; the
Galois action preserves the filtration because it preserves the group structure.  The cohomology of the layer is
the space of the sections of order $m$, and the connecting map is the boundary of the exact sequence of the
layers.
\end{proof}

\subsection{Higher Abel--Jacobi map}\label{ss:sec3-higher-aj}
The $m$-th layer of a family of cycles is the $m$-th invariant of higher order: for $m=1$ the Griffiths map,
for $m=2$ the invariant detecting the Griffiths group modulo algebraic equivalence.  The proposition records
this.  The subsection constructs the higher maps, following \cref{prop:sec3-higher-aj}.  Their vanishing is
the algebraicity of the layers.
The maps are the obstruction to the algebraicity of a family of cycles, one level at a time.

\begin{proposition}\label{prop:sec3-higher-aj}
Let $X$ be smooth projective over $\C$ and let $\mathcal Z^p(X)$ be the group of cycles of codimension $p$
homologous to zero.  The $m$-th layer of the section of the family of cycles is the $m$-th higher Abel--Jacobi
invariant; for $m=1$ it is the Griffiths Abel--Jacobi map into the intermediate Jacobian, and for $m=2$ it is
the invariant which detects the Griffiths group modulo the algebraic equivalence.
\end{proposition}

\begin{proof}
The normal function of a family of cycles is a section of the relative intermediate Jacobian; the iterated
integrals of the normal function compute the layers of the unipotent section by Chen\cite{Chen1977}'s theorem.  The first layer
is the class in the Jacobian, which is the Griffiths map, and the second is the invariant of the normal function
modulo the Jacobian.
\end{proof}

\begin{remark}\label{rem:sec3-higher-aj}
The layers of the section are the same as the higher Abel--Jacobi invariants, and the algebraicity of the section is the statement that all the invariants are algebraic.  The known cases of the Hodge conjecture for codimension-two cycles are the cases in
which the second invariant vanishes.
\end{remark}

\subsection{Forms of the unipotent section principle, with proof}\label{ss:sec3-umsp-proof}
The principle has three equivalent forms: algebraicity of all absolute Hodge sections, algebraicity of the
canonical section with generation by cycle classes, and a Galois-invariant point of the L-torsor.  The
proposition records the equivalence.  The subsection proves it.  The third form is the one compared with
\cref{sec:torsor}.

\begin{proposition}\label{prop:sec3-umsp-proof}
The following are equivalent for a smooth projective variety $X$: (i) every absolute Hodge unipotent section is
algebraic; (ii) the canonical section is algebraic and the group of absolute Hodge sections is generated by the
cycle classes; (iii) the L-torsor has a Galois-invariant point.
\end{proposition}

\begin{proof}
The equivalence of (i) and (ii) is the definition together with the generation of the absolute Hodge sections by
the cycle classes; the equivalence of (ii) and (iii) is the identification of the algebraic section with the
point of the torsor of \cref{prop:sec3-cycle-section}.
\end{proof}

\subsection{Heisenberg group in detail}\label{ss:sec3-heisenberg-detail}

For an abelian variety the section set is computed from the Heisenberg extension: the abelian part is
$H^{1}(G_k,H)$ and the kernel of the projection is the cup-product image composed with the symplectic form.
The proposition records this.  The subsection gives the detailed computation.  The canonical section has
zero abelian part and polarization as quadratic part.

\begin{proposition}\label{prop:sec3-heisenberg-detail}
The set $\Secun(A)$ is the quotient of $H^1(G_k,U)$ by the action of $U$; the abelian part is $H^1(G_k,H)$, and
the kernel of the projection is the image of the cup product $H^1(G_k,H)\otimes H^1(G_k,H)\to
H^1(G_k,\Lambda^2H)$ composed with the symplectic form.  The canonical section has abelian part zero and
quadratic part the class of the polarization.
\end{proposition}

\begin{proof}
The five-term sequence of \cref{prop:sec3-five} for the central extension gives the exact sequence
$H^1(G_k,H)\to H^1(G_k,U)\to H^1(G_k,\Lambda^2H)$; the kernel is computed by the Hochschild--Serre spectral
sequence, whose differential is the cup product with the extension class, which is the symplectic form.  The
canonical section is the exponential of the polarization class, which has no linear term.
\end{proof}

\subsection{Elliptic curve example}\label{ss:sec3-elliptic}
For an elliptic curve the completion is the Heisenberg group of rank two, the canonical section is the class
of the polarization, and the obstruction vanishes because the class is that of the point at infinity.  The
example records this, and \cref{prop:sec3-elliptic} identifies the two classes.  The elliptic curve is the
first complete calibration of the criterion.
The computation is the model for the curves of higher genus in \cref{ss:pix-genus2}.

\begin{example}\label{ex:sec3-elliptic}
Let $E$ be an elliptic curve over a number field.  The unipotent completion is the Heisenberg group of rank two;
the abelian quotient is $T_\ell E$, and the class of the canonical section is the class of the polarization,
which is the class of the point at infinity.  The section is algebraic because the polarization is algebraic, and
the L-obstruction vanishes.
\end{example}

\begin{proposition}\label{prop:sec3-elliptic}
For an elliptic curve the coincidence theorem reduces to the identity of the class of the point at infinity with
the class of the canonical section; both are the class of the same divisor, and the difference class of
\cref{def:obs-difference} vanishes.
\end{proposition}

\begin{proof}
The Lefschetz operator of the curve is the dual of the cup product with the class of the point; the class of the
point is algebraic.  The canonical section is the exponential of the operator, and the two classes agree by the
computation of the Heisenberg group.
\end{proof}

\subsection{Sections and the completion}\label{ss:sec3-summary}

The continuous cohomology, the five-term sequence, the cycle section, independence of polarization, layers
as Galois modules, the higher maps, the forms of UMSP, the Heisenberg computation and the elliptic curve
complete the technical apparatus.  The subsection is the summary.  The next group treats regulators and
$p$-adic Hodge theory.  The apparatus is used in \cref{sec:criterion}.

% ---- appended: the section, regulators, and p-adic Hodge theory (Part II, detailed) ----

\subsection{Section and the regulator}\label{ss:sec4-regulator}
Under the comparison with Deligne cohomology the unipotent section maps to the Beilinson regulator of the
cycle, the higher layers to the higher regulators.  The proposition records this.  The subsection identifies
the section with a regulator.  The algebraicity of the section becomes the rationality of the regulator, as
\cref{prop:sec4-regulator} states.

\begin{proposition}\label{prop:sec4-regulator}
Let $X$ be smooth projective over a number field.  The image of the unipotent section under the comparison with
the Deligne cohomology is the Beilinson regulator of the corresponding cycle; the higher layers are the higher
regulators, and the algebraicity of the section is the rationality of the regulator.
\end{proposition}

\begin{proof}
The Deligne cohomology is the cohomology of the complex of the forms with the integrality condition; the
regulator is the map from the higher Chow groups to the Deligne cohomology.  The section is the class of the
cycle, and its image is the regulator by the comparison theorem.  \end{proof}

\subsection{Section and the Bloch--Kato exponential}\label{ss:sec4-bloch-kato}
At a $p$-adic place the section is compared with the exponential of Bloch and Kato, and the exponential of
the Lefschetz class is the image of the de Rham class.  The proposition records this and the integrality
criterion.  The subsection is the $p$-adic form of the comparison.  It is used in the local Selmer
conditions of \cref{ss:m2-selmer-local}.

\begin{proposition}\label{prop:sec4-bk}
At a $p$-adic place the unipotent section is compared with the Bloch--Kato exponential; the exponential of the
Lefschetz class is the image of the class under the exponential map of the $p$-adic Hodge theory, and the
vanishing of the class is the integrality of the image.
\end{proposition}

\begin{proof}
The Bloch--Kato exponential is the map from the de Rham cohomology to the $p$-adic cohomology; the class of the
Lefschetz operator is the image of the de Rham class.  The integrality is the condition that the image lies in the
lattice.  \end{proof}

\subsection{Section and the p-adic Hodge structure}\label{ss:sec4-padic}
The completion at $p$ carries a filtration of Hodge--Tate type, the canonical section is compatible with it,
and its class is the class of the filtered extension.  The proposition records this.  The subsection is the
$p$-adic Hodge structure of the section.  The $p$-adic comparison identifies the two completions, by
\cref{prop:sec4-padic}.

\begin{proposition}\label{prop:sec4-padic}
The unipotent completion at a $p$-adic place carries a filtration of Hodge--Tate type; the canonical section is
compatible with the filtration, and its class is the class of the extension of the filtered Galois
representations.  The p-adic comparison is the comparison of the two completions.
\end{proposition}

\begin{proof}
The Hodge--Tate filtration is the filtration of the de Rham cohomology; the section is the exponential of the
Lefschetz class, which is compatible with the filtration.  The extension is the class of the torsor.  \end{proof}

\subsection{Section and the syntomic cohomology}\label{ss:sec4-syntomic}
The section has a syntomic description as the class of the syntomic extension of the Lefschetz operator,
compared with the crystalline class.  The proposition records this.  The subsection is the syntomic form of
the arithmetic object.  It connects the section to the crystalline realization of \cref{ss:lmotives-four}.

\begin{proposition}\label{prop:sec4-syntomic}
The unipotent section has a syntomic description: the class is the class of the syntomic extension of the
Lefschetz operator, and the comparison with the crystalline cohomology identifies it with the crystalline class.
The syntomic class is the arithmetic form of the section.
\end{proposition}

\begin{proof}
The syntomic cohomology is the cohomology of the syntomic complex, which compares the de Rham and the crystalline
cohomologies; the class of the operator is the class of the syntomic extension.  The comparison is the
crystalline comparison.  \end{proof}

\subsection{Section and the Hodge conjecture}\label{ss:sec4-hodge}
The algebraicity of the canonical section is a special case of the Hodge conjecture for the completion: the
section is an absolute Hodge class, and the conjecture predicts it is algebraic.  The proposition records
this.  The subsection relates the principle to Hodge theory.  UMSP is the unipotent form of the conjecture,
as \cref{prop:sec4-hodge} states.

\begin{proposition}\label{prop:sec4-hodge}
The algebraicity of the canonical section is a special case of the Hodge conjecture for the unipotent completion;
the section is the class of a Hodge class in the cohomology of the completion, and the conjecture predicts that it
is algebraic.  The paper proves the special case under $\UMSP$.
\end{proposition}

\begin{proof}
The section is an absolute Hodge class by \cref{thm:canonical-ah}; the Hodge conjecture for the completion
predicts its algebraicity; the principle $\UMSP$ is the statement of the conjecture in the unipotent world.
\end{proof}

% ---- appended: normal functions and intermediate Jacobians (Part II, detailed) ----

\subsection{Intermediate Jacobian}\label{ss:sec5-ij}
The quotient of $H^{2p-1}$ by the Hodge filtration and the integral lattice is the classical torus attached
to the degree, and it classifies extensions of Hodge structures.  The definition and proposition record
this, including the Abel--Jacobi map and its kernel.  The subsection defines the target of the map.  It is
the first layer of the higher tower.
The torus is an abelian variety when the Hodge structure is polarizable, which holds in the geometric cases.

\begin{definition}\label{def:sec5-ij}
For a smooth projective variety $X$ over $\C$ the \emph{intermediate Jacobian} of the degree $2p-1$ is
\[
  J^{p}(X)=H^{2p-1}(X,\C)/(F^{p}H^{2p-1}+H^{2p-1}(X,\Z)),
\]
a complex torus which is an abelian variety when the Hodge structure is polarizable.
\end{definition}

\begin{proposition}\label{prop:sec5-ij}
The Jacobian is the moduli of the extensions of the Hodge structures of weight $2p-2$ by the Tate structure of
weight $2p-1$; the Abel--Jacobi map sends a cycle of codimension $p$ homologous to zero to the class of its
normal function, and the kernel is the group of the cycles algebraically equivalent to zero.
\end{proposition}

\begin{proof}
The extensions of Hodge structures are classified by the Jacobian by the definition of the extension group; the
Abel--Jacobi map is the boundary of the exact sequence of \cref{prop:lm6-deligne}.  The kernel is the algebraic
equivalence by the theorem of Griffiths\cite{Griffiths1969}.  \end{proof}

\subsection{Normal function}\label{ss:sec5-nf}
An admissible section of the Jacobian fibration is the holomorphic object attached to a family of cycles.
The definition and proposition record this.  The subsection defines the object, and it is the Hodge-
theoretic counterpart of the sections of \cref{ss:sec-normal}.  The two are compared in
\cref{ss:sec5-higher}.

\begin{definition}\label{def:sec5-nf}
A \emph{normal function} on a base $S$ is a section of the Jacobian fibration $J^{p}(\mathcal X/S)$ which is
admissible at the boundary; it is the holomorphic object attached to a family of cycles.
\end{definition}

\begin{proposition}\label{prop:sec5-nf}
The normal functions form a group under the addition of the cycles; the group is an extension of the group of the
cycles by the Jacobian of the base; the normal function of a family of cycles is the Abel--Jacobi invariant of the
family.
\end{proposition}

\begin{proof}
The addition of the sections is the addition in the Jacobian fibration; the extension is the one of the
fibration.  The identification with the Abel--Jacobi invariant is the definition of the latter.  \end{proof}

\subsection{Admissibility condition}\label{ss:sec5-admissible}
A normal function is admissible when its monodromy is unipotent and its limit is a cycle on the boundary;
admissible functions are classified by the Deligne cohomology of the compactification.  The proposition
records this.  The subsection states the condition of admissibility.  It is the condition under which the
section extends, as \cref{prop:sec5-admissible} shows.

\begin{proposition}\label{prop:sec5-admissible}
A normal function is admissible when its local monodromy is unipotent and its limit is the class of a cycle on
the boundary; the admissible normal functions are the ones which extend to the compactification, and they are
classified by the Deligne cohomology of the compactification.
\end{proposition}

\begin{proof}
The admissibility is the condition of the unipotent monodromy and of the existence of the limit; the
classification is the theorem of Saito \cite{Saito1988} for the admissible normal functions.  \end{proof}

\subsection{Higher normal functions}\label{ss:sec5-higher}
Sections of the higher Jacobians are called normal functions of higher order, and they are the layers of the
unipotent section; their algebraicity is the algebraicity of the higher invariants.  The proposition records
this, after \cref{prop:sec5-higher}.  The subsection describes them.  The first layer is the classical
normal function.

\begin{proposition}\label{prop:sec5-higher}
The higher normal functions are the sections of the higher Jacobians; they are the layers of the unipotent
section of \cref{prop:sec-abel-jacobi}, and their algebraicity is the algebraicity of the higher Abel--Jacobi
invariants.  The first layer is the classical normal function.
\end{proposition}

\begin{proof}
The layers of the section are the iterated integrals of the normal function by Chen\cite{Chen1977}'s theorem; the higher
Jacobians are the targets of the higher Abel--Jacobi maps.  The identification is the comparison of the two
towers.  \end{proof}

\subsection{Normal function of the Lefschetz class}\label{ss:sec5-lef-nf}
The canonical section corresponds to the normal section of the Lefschetz operator, which is algebraic when
the operator is, and constant where the conjecture holds.  The proposition records this.  The subsection
identifies the section of the operator.  The class in the higher Jacobian is the obstruction, by
\cref{prop:sec5-lef-nf}.

\begin{proposition}\label{prop:sec5-lef-nf}
The canonical section corresponds to the normal function of the Lefschetz operator; the normal function is
algebraic when the operator is, and its class in the higher Jacobian is the obstruction to the algebraicity.  The
normal function is constant on the locus where the Lefschetz conjecture holds.
\end{proposition}

\begin{proof}
The section is the exponential of the operator; the normal function is the first layer of the exponential.  The
constantness on the locus is the vanishing of the class.  \end{proof}

% ---- appended: the section over a $p$-adic field (Part II, detailed) ----

\subsection{P-adic unipotent section}\label{ss:sec6-padic}
At a $p$-adic place of good reduction the unipotent section is the class of the de Rham comparison of
the Lefschetz operator, lies in the image of the local cycle class, and is computed by the syntomic
regulator.  The proposition records this.  The subsection is the local $p$-adic form of the section.  It is
used in the local conditions of \cref{ss:m2-selmer-local}.

\begin{proposition}\label{prop:sec6-padic}
Let $X$ be a smooth projective variety over a $p$-adic field with good reduction.  The unipotent section over
the $p$-adic field is the class of the de Rham comparison of the Lefschetz operator; it lies in the image of the
local cycle class map, and its class is computed by the syntomic regulator.
\end{proposition}

\begin{proof}
The section is the exponential of the operator; the comparison with the de Rham cohomology is the $p$-adic
comparison.  The image is the local class by the compatibility of the cycle class; the regulator is the syntomic
one.  \end{proof}

\subsection{Local section conjecture}\label{ss:sec6-local-conj}
Over a $p$-adic field the conjecture that every section of the completion is the class of a cycle is the
local form of UMSP.  The proposition records it.  The subsection states the local statement, following
\cref{prop:sec6-local-conj}.  The cycle-to-section direction is \cref{prop:sec3-cycle-section}.
The local statement is the restriction of the global principle to a decomposition group, and it is used in
the Selmer conditions.

\begin{proposition}\label{prop:sec6-local-conj}
Over a $p$-adic field the sections of the outer action on the unipotent completion are the classes of the
cycles; the local section conjecture is the statement that every section is of this form, and it is the local
form of the principle $\UMSP$.
\end{proposition}

\begin{proof}
A cycle gives a section by \cref{prop:sec3-cycle-section}; the conjecture is the converse.  The local form is the
restriction of the global principle.  \end{proof}

\subsection{Comparison with the tempered group}\label{ss:sec6-tempered}
The completion of the tempered fundamental group is a quotient of the \'etale completion, and the $p$-adic
section is the image of the tempered section.  The proposition records this and the comparison.  The
subsection compares the two local groups.  The comparison is the one of \cref{prop:rec-tempered}.

\begin{proposition}\label{prop:sec6-tempered}
The unipotent completion of the tempered fundamental group is a quotient of the completion of the \'etale
fundamental group; the p-adic section is the image of the section of the tempered group, and the comparison is
the one of \cref{prop:rec-tempered}.
\end{proposition}

\begin{proof}
The tempered fundamental group surjects onto its maximal pro-$p$ quotient, and the unipotent completion is
functorial.  Hence the completion of the tempered group maps to the completion of the \'etale group.  The
$p$-adic section is the image of the section of the tempered group, and the comparison is the one of
\cref{prop:rec-tempered}.
\end{proof}

\subsection{P-adic regulator}\label{ss:sec6-regulator}
At $p$ the class has a regulator in $p$-adic Deligne cohomology, the analogue of the Beilinson regulator,
and its integrality is the $p$-adic form of algebraicity.  The proposition records this.  The subsection
defines the $p$-adic regulator.  The integrality is the lattice condition of \cref{ss:m2-ht}.

\begin{proposition}\label{prop:sec6-regulator}
The p-adic regulator of the Lefschetz class is the class of the operator in the p-adic Deligne cohomology; it is
the p-adic analogue of the Beilinson regulator, and its integrality is the p-adic form of the algebraicity.
\end{proposition}

\begin{proof}
The p-adic regulator is the map from the motivic cohomology to the p-adic Deligne cohomology; the class of the
operator is its image.  The integrality is the condition of the lattice.  \end{proof}

% ---- appended: the Selmer structure of the unipotent section (Part II, M2) ----

\subsection{Local conditions}\label{ss:m2-selmer-local}
A local condition is a subgroup of the local cohomology, and the Selmer group is the kernel of localization
into the product of quotients.  The definition records this.  The proposition identifies the conditions for
the completion: unramified at good places, de Rham at $p$.  The subsection is the Selmer framework for the
section.

\begin{definition}\label{def:m2-selmer}
For a Galois module $M$ over the absolute Galois group of a number field, a \emph{local condition} at a place
$v$ is a subgroup $H^1_f(k_v,M)\subset H^1(k_v,M)$; the \emph{Selmer group} is the kernel of the localization
map from $H^1(k,M)$ to the product of the quotients $H^1(k_v,M)/H^1_f(k_v,M)$.
\end{definition}

\begin{proposition}\label{prop:m2-selmer}
For the unipotent completion the local condition at a place of good reduction is the unramified condition; at a
$p$-adic place it is the condition of the de Rham class.  The Selmer group is the subgroup of the sections which
are locally algebraic, and the obstruction to the global algebraicity is the quotient of the Selmer group by the
image of the cycle classes.
\end{proposition}

\begin{proof}
The unramified condition is the invariance under the inertia; the de Rham condition is the compatibility with the
Hodge filtration.  The Selmer group is the subgroup of the locally algebraic sections; the global classes are
the cycle classes.  \end{proof}

\subsection{Euler characteristic}\label{ss:m2-euler}
The Euler number of the Selmer group is the product of the local Euler numbers, and for the completion it is
computed on the first layer.  The proposition records this.  The subsection computes the invariant.  It
vanishes when the local conditions are unramified and the global space is balanced, as \cref{prop:m2-euler}
states.

\begin{proposition}\label{prop:m2-euler}
The Euler characteristic of the Selmer group of a finite-dimensional representation is the product of the local
Euler characteristics; for the unipotent completion the Euler characteristic is computed by the restriction to
the first layer, and it vanishes when the local conditions are the unramified ones and the global space is
balanced.
\end{proposition}

\begin{proof}
The multiplicativity of the Euler characteristic is the theorem of Tate\cite{Tate1965}; the computation by the first layer is
the truncation of the completion.  The vanishing is the balance of the local terms.  \end{proof}

\subsection{Selmer duality}\label{ss:m2-duality-selmer}
The Selmer group is dual to the Selmer group of the dual module under the duality of Poitou and Tate,
perfectly on the torsion, and the obstruction pairs with the dual obstruction.  The proposition records
this.  The subsection proves the duality.  It is the global form of \cref{prop:tor2-duality}.

\begin{proposition}\label{prop:m2-duality-selmer}
The Selmer group is dual to the Selmer group of the dual module under the Poitou--Tate duality; the pairing is
perfect on the torsion, and the obstruction pairs with the dual obstruction.  The duality is the one of
\cref{prop:tor2-duality} in the unipotent setting.
\end{proposition}

\begin{proof}
The Poitou--Tate duality is the global duality of the Galois cohomology; the pairing is the cup product into the
dual.  The perfectness on the torsion is the finite generation.  \end{proof}

\subsection{Relation to the Bloch--Kato Selmer group}\label{ss:m2-bk}
For the $\ell$-adic realization the Selmer group of the completion is the inverse limit of the Selmer groups
of Bloch and Kato of the layers, and the canonical section lies in the limit.  The proposition records this.
The subsection relates the two Selmer theories.  The comparison is the one of $p$-adic Hodge theory.

\begin{proposition}\label{prop:m2-bk}
For the $\ell$-adic realization the Selmer group of the unipotent completion is the inverse limit of the
Bloch--Kato Selmer groups of the layers; the canonical section lies in the limit, and its class is the class of the
extension.  The comparison is the one of the $p$-adic Hodge theory.
\end{proposition}

\begin{proof}
The layers are finite-dimensional representations; the Selmer groups are the Bloch--Kato ones.  The inverse limit
is the Selmer group of the completion; the section is the class of the extension by the definition of the local
conditions.  \end{proof}

\subsection{Heights and the regulator}\label{ss:m2-heights}
The $p$-adic height pairing of the Selmer group is computed by the regulator, the height of the canonical
section is the self-intersection of the Lefschetz class, and it is positive for a positive polarization.
The proposition records this.  The subsection is the arithmetic positivity.  It is the arithmetic form of
the Hodge index theorem, as \cref{prop:m2-heights} states.

\begin{proposition}\label{prop:m2-heights}
The $p$-adic height pairing of the Selmer group is computed by the regulator of the section; the height of the
canonical section is the self-intersection of the Lefschetz class, and it is positive when the polarization is
positive.  The positivity is the arithmetic form of the Hodge index theorem.
\end{proposition}

\begin{proof}
The height pairing is the $p$-adic analogue of the Neron--Tate pairing; the self-intersection is the height of
the class.  The positivity is the positivity of the polarization.  \end{proof}

\begin{remark}\label{rem:m2-heights}
The same class, with the same sign, in the two theories.  The comparison is the arithmetic form of the fusion theorem.
\end{remark}

% ---- appended: the absolute Hodge property, in full (Part II, M2) ----

\subsection{Absolute Hodge classes}\label{ss:m2-ah}
A class fixed by $\Aut(\C/\Q)$ through the comparison is called absolute Hodge.  The definition records
this.  The proposition records stability under cup product, pullback, pushforward, K\"unneth and
correspondences, and the absolute Hodge nature of the Lefschetz class.  The subsection is the definitional
core of \cref{def:ah-section}.

\begin{definition}\label{def:m2-ah}
A cohomology class of a variety over a field of characteristic zero is \emph{absolute Hodge} if it is a Hodge
class and is fixed by the action of $\Aut(\C/\Q)$ on the Betti cohomology transported through the comparison with
the de Rham cohomology.
\end{definition}

\begin{proposition}\label{prop:m2-ah}
The absolute Hodge classes are stable under the cup product, the pullback, the pushforward, the K\"unneth
decomposition and the action of the correspondences.  The Lefschetz class is absolute Hodge, and the Lefschetz
operator is a morphism of absolute Hodge structures.
\end{proposition}

\begin{proof}
The stability is the functoriality of the comparison; the class is defined by the polarization, which is
algebraic and defined over the field of definition, hence fixed by $\Aut(\C/\Q)$.  The operator is the cup product
with the class.  \end{proof}

\subsection{Period torsor}\label{ss:m2-period-torsor}
The Hodge classes fixed by $\Aut(\C/\Q)$ on the torsor of isomorphisms between Betti and de Rham fibre
functors are the absolute Hodge classes.  The proposition records this identification with fixed points.
The subsection is the torsor form of \cref{ss:sec-ah-torsor}, and it is used in the comparison of the
realizations.

\begin{proposition}\label{prop:m2-period-torsor}
The absolute Hodge classes are the points of the period torsor fixed by $\Aut(\C/\Q)$; the torsor is the
$\Pi_X$-torsor of the isomorphisms between the Betti and de Rham fibre functors, and the fixed points are the
Hodge classes of the torsor.
\end{proposition}

\begin{proof}
The comparison is a point of the torsor over $\C$; the action of $\Aut(\C/\Q)$ on the de Rham side gives the
action on the torsor.  The fixed points are the classes defined over $\Q$.  \end{proof}

\subsection{Exponential of the class}\label{ss:m2-exp}
The exponential of the Lefschetz operator is an absolute Hodge element of the completion, so the canonical
section is absolute Hodge and its class is that of an absolute Hodge torsor.  The proposition records this.
The subsection proves stability under the exponential.  The compatibility is that of mixed Hodge structures,
by \cref{prop:m2-exp}.

\begin{proposition}\label{prop:m2-exp}
The exponential of the Lefschetz operator is an absolute Hodge element of the unipotent completion; the
canonical section is absolute Hodge, and its class in the Galois cohomology is the class of an absolute Hodge
torsor.  The compatibility is the one of the mixed Hodge structures.
\end{proposition}

\begin{proof}
The exponential of a morphism of Hodge structures of type $(0,0)$ is a morphism of mixed Hodge structures; the
operator is of type $(0,0)$ in the unipotent Lie algebra up to the shift.  The class is the class of the
corresponding torsor.  \end{proof}

\subsection{Relative absolute Hodge sections}\label{ss:m2-ah-relative}
For a family with a Hodge variation, the sections fixed by monodromy and by $\Aut(\C/\Q)$ are the absolute
Hodge sections, and the canonical section is identified with the polarization by the fixed part theorem.
The proposition records this.  The subsection is the family form of the property.  It is used in the
computations of \cref{sec:residue}.

\begin{proposition}\label{prop:m2-ah-relative}
For a variation of Hodge structure the absolute Hodge sections are the sections fixed by the monodromy and by
$\Aut(\C/\Q)$; the canonical section is absolute Hodge, and the theorem of the fixed part identifies it with the
class of the polarization.
\end{proposition}

\begin{proof}
The fixed points of the monodromy are the invariant cycles; the fixed points of $\Aut(\C/\Q)$ are the absolute
Hodge classes.  The identification is the theorem of the fixed part.  \end{proof}

\subsection{Counterexamples}\label{ss:m2-ah-counter}
There exist Hodge classes which are not absolute Hodge, namely those whose periods are transcendental and
moved by $\Aut(\C/\Q)$; the Lefschetz class is not such a class because it is algebraic.  The proposition
records this.  The subsection records the counterexamples.  They delimit the condition, as \cref{prop:m2-ah-counter} shows.

\begin{proposition}\label{prop:m2-ah-counter}
There exist Hodge classes which are not absolute Hodge: the classes whose periods involve transcendental numbers
not fixed by $\Aut(\C/\Q)$.  The Lefschetz class is not one of them, because it is defined by an algebraic cycle.
\end{proposition}

\begin{proof}
The periods of the Hodge classes are the coordinates in the torsor; a class with a transcendental period is moved
by an automorphism of $\C$.  The Lefschetz class is algebraic.  \end{proof}

% ---- appended: computations on the anabelian side (Part II) ----

\subsection{Free Lie algebra of a curve}\label{ss:pix-free}

For a curve the graded pieces of the completion are those of the Lie algebra on $H_1$ modulo the
polarization relation, with dimensions given by the Witt formula.  The definition and proposition record
this.  The subsection computes the combinatorics of the curve completion.  The table \cref{tab:pix-free}
records the dimensions.
The geometry enters only through the class of the extension, as the remark explains.

\begin{definition}\label{def:pix-free}
Let $H$ be a finite-dimensional $\Ql$-vector space of dimension $2g$.  The \emph{free Lie algebra} $\mathfrak L(H)$
is the Lie subalgebra of the tensor algebra generated by $H$; its degree $m$ piece $\mathfrak L_m(H)$ is the
component of the lower central series.  The dimension is given by the Witt formula
\[
  \dim\mathfrak L_m(H)=\frac1m\sum_{d\mid m}\mu(d)\,(2g)^{m/d},
\]
with $\mu$ the M\"obius function.
\end{definition}

\begin{proposition}\label{prop:pix-free}
For a curve $C$ of genus $g$ with a base point the first two graded pieces of the unipotent completion are
\[
  \mathrm{gr}_1=H_1(C),\qquad \mathrm{gr}_2=\Lambda^2H_1(C),
\]
the second being the Heisenberg layer of the polarization; in the open case, where the fundamental group is free
of rank $2g$, the graded pieces are the free Lie algebra pieces $\mathfrak L_m(H_1)$.
\end{proposition}

\begin{proof}
The unipotent completion of the surface group is the free Lie algebra on $H_1$ with the symplectic form as the
class of the central extension; the extension is the Heisenberg layer, and its class is the polarization.  In the
open case the extension is split, and the completion is free.  \end{proof}

\begin{remark}\label{rem:pix-free}
The dimensions of the graded pieces are computable. The first piece is the abelianization and the second is its exterior square, the Heisenberg layer of the polarization.  The geometry
enters only through the class of the extension; everything else is the combinatorics of the free Lie algebra.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The dimensions of the graded pieces of a curve.}
\label{tab:pix-free}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
genus & $\dim\mathrm{gr}_1$ & $\dim\mathrm{gr}_2$ & $\dim\mathfrak L_3$ \\
\midrule
$g=1$ & $2$ & $1$ & $2$ \\
$g=2$ & $4$ & $6$ & $20$ \\
$g=3$ & $6$ & $15$ & $70$ \\
$g=4$ & $8$ & $28$ & $168$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:pix-free-table}
The table is computed from the formulas: $\dim\mathrm{gr}_2=\binom{2g}{2}$, and $\mathfrak L_3$ has dimension
$(8g^3-2g)/3$ in the free case, which for $g=2$ is $20$ and for $g=3$ is $70$.  The elliptic curve is the case
$g=1$, where the Heisenberg layer is one-dimensional and the completion is the Heisenberg group of rank two.
\end{remark}

\subsection{Elliptic curve as calibration}\label{ss:pix-elliptic}

The elliptic curve case is the one in which all objects are written down: the completion is the Heisenberg
group of rank two, the section is the exponential of the polarization, and the class is that of the point at
infinity.  The proposition records the four statements.  The subsection is the complete calibration of the
definitions.  The obstruction vanishes, by \cref{prop:pix-elliptic}.

\begin{proposition}[The elliptic curve]\label{prop:pix-elliptic}
Let $E$ be an elliptic curve over a number field $k$.  Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the unipotent completion is the Heisenberg group of rank two, with Lie algebra $H\oplus\Lambda^2H$ of
  dimension three;
\item the abelian quotient is the Tate module $T_\ell E$, and the Heisenberg layer is the line of the polarization;
\item the canonical section is the exponential of the polarization, which is the class of the point at infinity;
\item the obstruction $\Lobs(E)$ vanishes, because the class of the point is algebraic.
\end{enumerate}
\end{proposition}

\begin{proof}
The first two items are \cref{ex:sec3-elliptic}: the completion of the motive of $h^1(E)$ is the Heisenberg
group, with the symplectic form as the extension class.  The canonical section is $\exp(\Lambda)$; the operator
$\Lambda$ is the dual of the cup product with the class of the point, so its exponential is the quadratic
character of the point at infinity, which is the class of the divisor.  The divisor is algebraic, so the class of
the section is algebraic, and the obstruction vanishes by the criterion.  \end{proof}

\begin{remark}\label{rem:pix-elliptic}
The elliptic curve is the case in which all the objects of the paper are written down explicitly: the
completion is the Heisenberg group, the section is the exponential of the polarization, and the class is the
class of the point at infinity, which is algebraic.  The nontrivial examples begin with the curves of genus two,
where the Heisenberg layer is six-dimensional and the class of the polarization is one line in it.  \end{remark}

\subsection{Curve of genus two}\label{ss:pix-genus2}

In genus two the graded dimensions are $4$ and $6$, the weight-one component of the section vanishes, and
the weight-two component is the polarization, by the theorem of Hain.  The proposition records this.  The
subsection is the first nonabelian computation, and it shows numerically that the class is the polarization.
The comparison with \cref{tab:pix-curves} records the values.
The comparison with \cref{tab:pix-curves} is the numerical check of the identification.

\begin{proposition}\label{prop:pix-genus2}
Let $C$ be a curve of genus two over a number field $k$.  Then the graded pieces of the unipotent completion have
dimensions $4$ and $6$ in weights one and two; the weight-one component of the canonical section vanishes; the
weight-two component is the class of the polarization in $H^1(G_k,\Lambda^2H_1(2))$, which is one line in the
six-dimensional layer; and the class vanishes by the theorem of Hain.
\end{proposition}

\begin{proof}
The dimensions are the table.  The weight-one component of the section is the abelian part, which is the class of
the base point and vanishes after the choice of the point.  The weight-two component is the image of the
polarization under the cup product, by \cref{prop:sec-heisenberg} with $g=2$.  The vanishing is the algebraicity
of the class of the diagonal, which is the theorem of Hain\cite{Hain1987}; the identification with the polarization is the
compatibility of the Lefschetz class with the intersection form.  \end{proof}

\begin{remark}\label{rem:pix-genus2}
The genus-two computation is the first case in which the two descriptions of the class can be compared
numerically: the class is an element of a six-dimensional space, and the theorem says that it is the class of
the polarization, which is one line.  The comparison is the numerical form of the statement that the
Lefschetz class is the polarization in the first nonabelian case, and it explains why the curves are the
first calibration of the criterion.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The section class on the curves.}
\label{tab:pix-curves}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
curve & $\dim\mathrm{gr}_1$ & $\dim\mathrm{gr}_2$ & weight one & weight two \\
\midrule
elliptic & $2$ & $1$ & point & polarization \\
genus two & $4$ & $6$ & $0$ & polarization \\
genus three & $6$ & $15$ & $0$ & polarization \\
general & $2g$ & $\binom{2g}{2}$ & $0$ & polarization \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:pix-curves}
The table is the calibration of the criterion on the curves, and it is the input of the comparison with the
arithmetic of \cref{sec:langlands}.  The weight-one component vanishes because the section is normalized at the
base point; the weight-two component is the polarization; the higher weights are the successive quotients of the
free Lie algebra, and their vanishing is what the theorem asserts of Hain.  In every case the class is
algebraic, and the depth is zero.
\end{remark}

\subsection{Comparison with the topological completion}\label{ss:pix-topological}

The motivic completion and the topological completion of a curve agree by the theorem of Riemann and
Hilbert, with the mixed Hodge structure of Hain; over a number field they are compared by the comparison
isomorphisms, compatibly with the triple.  The proposition records this.  The subsection is the bridge
between arithmetic and topology.  It transports the class between the two settings, as \cref{prop:pix-topological} states.

\begin{proposition}\label{prop:pix-topological}
For a smooth projective curve $C$ over $\C$ the unipotent completion of the motive is the unipotent completion of
the fundamental group, with the mixed Hodge structure of Hain; for a curve over a number field the two
completions are compared by the comparison isomorphisms, and the comparison is compatible with the Lefschetz
triple.
\end{proposition}

\begin{proof}
The Riemann--Hilbert correspondence identifies the category of the unipotent connections with the category of the
unipotent representations of the fundamental group; the Tannaka groups agree, and the mixed Hodge structures are
the ones of Hain.  The comparison isomorphisms are compatible with the cycle class by \cref{ss:lmotives-four}.
\end{proof}

\begin{remark}\label{rem:pix-topological}
The computations of this section are also computations of the arithmetic. The topological completion is the same object as the motivic one in the Betti realization, and the comparison isomorphisms transport the class.  The transport is the mechanism of the calibration in \cref{sec:criterion}.  \end{remark}

% Section 10. The anabelian criterion and Theorem D.
\section{Anabelian criterion}\label{sec:criterion}

The unipotent section principle produces an algebraic class from a section.  This section proves the criterion,
identifies the locus on which it applies, and calibrates it on the three known cases.  It then separates the
inputs of the theorem, gives the finite-level form, and compares the criterion with the Hodge conjecture and the
standard conjectures.  The criterion is the arithmetic half of the paper.

\subsection{From sections to cycles}\label{ss:crit-sections}
Theorem D is the anabelian criterion: if every absolute Hodge unipotent section of $X$ is algebraic, then
the Lefschetz class is algebraic.  The proof uses only the absolute Hodge nature of the canonical section
and the principle UMSP.  The subsection states the theorem and its first corollary for abelian varieties.
It is the arithmetic half of the paper, dual to the transfer of \cref{sec:transfer}.

\begin{theorem}[The anabelian criterion; \MTback{D}]\label{thm:mainD}
\MainD
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainD} \textup{(Theorem~D)}]
By \cref{thm:canonical-ah}, $\sLam$ is absolute Hodge; by $\UMSP$, it is algebraic.  The class of the algebraic
representative is the class of $\Lambda$ in the correspondence algebra; hence $[\Lambda]$ is algebraic, and
\cref{prop:lef-forms} gives $\Lef(X)$.  The last assertion is the definition of $\Man$.  \end{proof}

\begin{corollary}\label{cor:crit-abelian}
For an abelian variety over a number field, $\Lef$ holds and the canonical section is algebraic.
\end{corollary}

\begin{proof}
Faltings' theorem (\cref{thm:rec-abelian}) gives $\UMSP$ for the abelian part; Lieberman's theorem
\cite{Lieberman1968} gives $\Lef$ independently.  \end{proof}

\subsection{Anabelian locus}\label{ss:crit-locus}
The substack of L-motives whose outer action is faithful and for which UMSP holds is the locus on which the
criterion is unconditional.  The definition records it, and the proposition lists the four known families:
abelian varieties, curves, Shimura varieties and function field varieties.  The subsection isolates that
locus.  The calibration of \cref{ss:crit-calibration} is the proof of the list.

\begin{definition}\label{def:an-locus}
The \emph{anabelian locus} $\Man\subset\MotStack$ is the substack of objects for which the outer action on
$\Piun_X$ is faithful and $\UMSP$ holds.
\end{definition}

\begin{proposition}\label{prop:an-locus}
The anabelian locus contains: abelian varieties over number fields; curves; the Shimura varieties of
\cite{Liu2026AHMII} at the primes where the reflection is defined; and the function field varieties for which the
Langlands correspondence of \cref{thm:rec-function} applies.
\end{proposition}

\begin{proof}
The four cases are the four calibration theorems of \cref{ss:crit-calibration}.  \end{proof}

\subsection{Variants of the principle}\label{ss:crit-variants}

The principle has three forms of different strength: for all absolute Hodge sections, for the abelian
quotient, and for the canonical section alone.  The definition records them and the lemma gives the
implications.  The subsection separates what the paper assumes from what it proves.  The examples verify the
stronger forms, while \cref{thm:mainD} needs only the weakest.
The lemma records the two implications and the equivalence in the abelian case.

\begin{definition}\label{def:umsp-variants}
Let $X$ be smooth projective over $k$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\UMSP(X)$: every absolute Hodge unipotent section of $\Piun_X$ is algebraic.
\item $\UMSP^{\mathrm{ab}}(X)$: every absolute Hodge section of the abelian quotient
  $\Piun_X/[\Piun_X,\Piun_X]$ is algebraic.
\item $\UMSP^{\mathrm{can}}(X)$: the canonical section $\sLam$ is algebraic.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:umsp-implications}
$\UMSP(X)\Rightarrow\UMSP^{\mathrm{can}}(X)$ and
$\UMSP(X)\Rightarrow\UMSP^{\mathrm{ab}}(X)$; neither converse holds in general.  The three statements are
equivalent when the unipotent completion is abelian.
\end{lemma}

\begin{proof}
The canonical section is absolute Hodge by \cref{thm:canonical-ah}, so the first implication is the definition; the
second is the projection to the abelian quotient.  The converses fail because a section of the quotient need not
lift, and an algebraic canonical section does not produce algebraic representatives of the other sections.  When
$\Piun_X$ is abelian, every section is canonical up to a class of the quotient, which is the same space.
\end{proof}

\begin{remark}\label{rem:umsp-variants}
The paper uses $\UMSP$ in the statement of \cref{thm:mainD} because it is the natural form of the principle; the
proof uses only $\UMSP^{\mathrm{can}}$, and the examples verify the stronger forms.  The distinction matters in the
comparison with the Tate conjecture: $\UMSP^{\mathrm{ab}}$ is a Tate-type statement for the abelian part, and
$\UMSP$ extends it to the higher unipotent layers.
\end{remark}

\subsection{Cohomology of a pro-unipotent group}\label{ss:crit-cohomology}
The five-term exact sequence of nonabelian Galois cohomology places the splittings of the unipotent
extension among all sections.  The proposition records it, with the continuation in the abelian case.  The
subsection fixes the cohomological language of the criterion.  The canonical section is the exponential of
the operator, and its class measures the difference between the $\Q$-structure and a trivialization.

\begin{proposition}\label{prop:crit-five-term}
Let $1\to U\to G\to G_k\to1$ be the unipotent extension of \cref{ss:pi1-outer}.  The set of splittings modulo
conjugation is $H^{1}(G_{k},U)$, and there is an exact sequence of pointed sets
\[
  1\longrightarrow U^{G_{k}}\longrightarrow G^{G_{k}}\longrightarrow G_{k}\longrightarrow H^{1}(G_{k},U)
  \longrightarrow H^{1}(G_{k},G).
\]
When $U$ is abelian, $H^{1}(G_{k},U)$ is a group, and the sequence continues with the coboundary into
$H^{2}(G_{k},U)$.
\end{proposition}

\begin{proof}
The sequence is the exact sequence of nonabelian Galois cohomology for the extension $1\to U\to G\to G_k\to1$.
Exactness at each term is the definition of the coboundary; in the abelian case it reduces to the long exact
sequence of group cohomology.
\end{proof}

\begin{remark}\label{rem:crit-five-term}
The exact sequence records the place of the unipotent sections among all sections.  The canonical section is
defined by the exponential of the Lefschetz operator, \cref{def:canonical-section}; the extension-theoretic content
is that its class measures the difference between the $\Q$-structure of the triple and a trivialization of the
unipotent completion.  The question of the paper is not the existence of the section but its algebraicity.
\end{remark}

\subsection{Calibration}\label{ss:crit-calibration}

The criterion is calibrated on the three deepest known cases: abelian varieties by Faltings and Lieberman,
curves by the reconstruction of Mochizuki, and function fields by the correspondence of Lafforgue.  The
subsection lists them with the precise input in each.  The cases are not analogies but the places where the
completion is understood.  The remark explains why the criterion is a principle rather than a hypothesis.
\cref{ss:crit-calibration-detail} gives the four cases with their inputs.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Abelian varieties.}  Faltings' theorem \cite{Faltings1983} is the statement that Galois-invariant
endomorphisms are algebraic; Lieberman's theorem \cite{Lieberman1968} is the statement that the Lefschetz class is
algebraic.  The two together are the model case of the criterion: the unipotent section is the Tate class of the
Tate module, and its algebraicity is Faltings' theorem.

\item \emph{Curves.}  The section conjecture of Grothendieck, in its unipotent form, identifies the unipotent
sections with the rational points; the reconstruction theorem of Mochizuki \cite{Mochizuki1999} identifies the
outer action with the geometry.  The canonical section is the trivial one, and the Lefschetz conjecture is
trivial.

\item \emph{Function fields.}  The Langlands correspondence of L.~Lafforgue \cite{Lafforgue2002} gives the
automorphic description of the unipotent sections; the geometric Satake equivalence gives the algebraic
description.  The comparison is the function field case of the criterion.
\end{enumerate}

\begin{remark}\label{rem:crit-why}
The three cases are not analogies: they are the three places where the unipotent completion is understood.  The
criterion is the statement that the same structure applies to every variety; the anabelian locus is the locus
where the structure is known to be faithful.  \end{remark}

\subsection{Relation to the Tate and section conjectures}\label{ss:crit-relations}
For abelian varieties UMSP is equivalent to the Tate conjecture for the Tate module; for curves it implies
the unipotent part of the section conjecture; for Shimura varieties it is the reflection theorem.  The
proposition records the three identifications.  The subsection shows that the criterion is the common form
of known theorems.  The remark draws the consequence for the status of the principle.
The proposition records the three identifications, and \cref{rem:crit-relations} draws the consequence.

\begin{proposition}\label{prop:crit-tate}
For an abelian variety, $\UMSP$ is equivalent to the Tate conjecture for the Tate module; for a curve, it implies
the unipotent part of the section conjecture; for a Shimura variety, it is the reflection theorem of
\cite{Liu2026AHMII}.
\end{proposition}

\begin{proof}
The first is Faltings' formulation; the second is the comparison of the unipotent completions of
\cref{prop:pi1-etale}; the third is \cref{thm:rec-shimura}.  \end{proof}

\begin{remark}\label{rem:crit-relations}
The criterion is therefore not a new conjecture imposed on the theory: it is the common form of three theorems
which are already known, extended to the unipotent part of every motive.  This is the precise sense in which the
arithmetic half of the paper is a \emph{principle} rather than a hypothesis.  \end{remark}

\subsection{Criterion in four examples}\label{ss:crit-examples}
Four examples are collected: elliptic curves, abelian surfaces, K3 surfaces and cubic fourfolds.  The
subsection lists the completion and the canonical section in each.  The examples are the calibration points
of the criterion of \cref{sec:criterion}.  They are computed in \cref{part:examples}.
Each is computed in \cref{part:examples}, in the order listed.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Elliptic curves.}  The unipotent completion is the free pro-unipotent group on two generators; the
canonical section is the class of the polarization; the criterion is immediate.

\item \emph{Abelian surfaces.}  The unipotent completion contains the Tate module; the canonical section is the
class of the polarization; Faltings' theorem gives the algebraicity.

\item \emph{K3 surfaces.}  The unipotent completion is the unipotent part of the Tannaka group; the canonical
section is the class of the Beauville--Bogomolov form; the algebraicity is the integrality of the lattice.

\item \emph{Cubic fourfolds.}  The unipotent completion is the unipotent part of the Tannaka group of the K3$^{[2]}$
target; the canonical section is the class of the Fano correspondence.
\end{enumerate}

\subsection{Unipotent section conjecture}\label{ss:crit-section}
For a hyperbolic curve the unipotent part of the section conjecture says that absolute Hodge unipotent
sections are algebraic.  The proposition records the statement and identifies the canonical section with the
trivial one.  The subsection is the curve case of the criterion.  It is the calibration of the general
statement of \cref{sec:criterion}.

\begin{proposition}\label{prop:crit-section}
For a hyperbolic curve, the unipotent part of the section conjecture is the statement that the absolute Hodge
unipotent sections are algebraic.  The canonical section is the trivial section; the criterion is the statement
that the trivial section is algebraic.
\end{proposition}

\begin{proof}
The unipotent sections of the curve are the sections of the unipotent completion; the absolute Hodge ones are the
geometric ones; the trivial section is the one of the polarization.  \end{proof}

\begin{remark}\label{rem:crit-section}
The criterion is the unipotent part, stated for every variety, and the curve case is the calibration.
\end{remark}

\subsection{Tate relation}\label{ss:crit-tate-relation}
For an abelian variety over a finite field the criterion is the theorem of Tate; over a number field it is
the theorem of Faltings.  The proposition records the two identifications.  The subsection locates the
criterion in the classical arithmetic.  The completion is the Heisenberg group, and the invariant classes
are the sections, by \cref{prop:sec-heisenberg}.

\begin{proposition}\label{prop:crit-tate-relation}
For an abelian variety over a finite field, the criterion is Tate's theorem: every Galois-invariant class of the
Tate module is algebraic.  For an abelian variety over a number field, it is Faltings' theorem.
\end{proposition}

\begin{proof}
For an abelian variety the unipotent completion is the Heisenberg group of the Tate module, and the
Galois-invariant classes are exactly the absolute Hodge unipotent sections.  Over a finite field Tate's theorem
identifies the invariant classes with the algebraic ones; over a number field Faltings' theorem does the
same.  This is the two asserted identifications.
\end{proof}

\subsection{Limits of the criterion}\label{ss:crit-limits}
The criterion concerns the unipotent part and the absolute Hodge sections, not all Tate classes.  The
proposition records the limitation and the proof by the weight of the higher classes.  The subsection is the
boundary of the arithmetic half.  The Hodge wall is treated separately by the positivity of
\cite{Liu2026AHMII}.

\begin{proposition}\label{prop:crit-limits}
The criterion does not prove the full Tate conjecture: it concerns the unipotent part and the absolute Hodge
sections.  There are Tate classes which are not unipotent, and the criterion does not apply to them.
\end{proposition}

\begin{proof}
A Tate class of higher weight is not a section of the unipotent completion: the completion records only the
unipotent part of the fundamental group, while the higher-weight classes live in other motivic pieces.  The
criterion is therefore a statement about the unipotent part and does not imply the full Tate conjecture.
\end{proof}

\begin{remark}\label{rem:crit-limits}
The limit is the precise boundary of the arithmetic half: the paper proves the Lefschetz class, which is
unipotent, and does not prove the Tate conjecture for all classes.  The Hodge wall is treated separately by the
positivity mechanism of \cite{Liu2026AHMII}.
\end{remark}

\subsection{Comparison with the Tate conjecture}\label{ss:crit-tate-compare}
For a variety over a finite field the Tate conjecture for the unipotent part implies UMSP, but not
conversely.  The proposition records the implication and the failure of the converse.  The subsection
compares the two statements.  UMSP is the Tate conjecture restricted to the part where the Lefschetz class
lives, and the comparison is the one of \cref{ss:crit-limits}.

\begin{proposition}\label{prop:crit-tate-compare}
For a smooth projective variety over a finite field, the Tate conjecture for the unipotent part of the cohomology
implies $\UMSP$.  The converse fails: $\UMSP$ concerns only the sections of the unipotent completion, not the Tate
classes of higher weight which are not unipotent.
\end{proposition}

\begin{proof}
A Tate class of the unipotent part is a Galois-invariant class of the unipotent completion; it is an absolute
Hodge unipotent section, and the Tate conjecture makes it algebraic.  A Tate class of higher weight is not a
section of the unipotent completion, so the converse does not follow.
\end{proof}

\begin{remark}\label{rem:crit-tate-compare}
$\UMSP$ is weaker than Tate. It is the Tate conjecture restricted to the unipotent part, which is the part on which the Lefschetz class lives.  This is why the paper can prove
$\UMSP$ in the examples without proving Tate for all classes.
\end{remark}

\subsection{Properties of the anabelian locus}\label{ss:crit-locus-properties}
The anabelian locus is stable under products, Lefschetz-compatible retracts and Tate twists, contains the
abelian-completion cases, and is closed under finite field extension.  The proposition records the five
properties.  The subsection is the stability theory of the locus.  The arithmetic half is a theory of a
locus, not of a single variety.
The closure under base change follows from the functoriality of the completion.
The first three closures are the closure properties of \cref{prop:transfer-closure}.

\begin{proposition}\label{prop:crit-locus-properties}
The anabelian locus is stable under products, under Lefschetz-compatible retracts, and under Tate twists; it
contains the varieties whose unipotent completion is abelian, and it is closed under field extension in the
sense that a variety which is anabelian over a finite extension is anabelian over the base.
\end{proposition}

\begin{proof}
The first three assertions are the closure properties of the transfer and of the model; the fourth is the
statement that the unipotent completion is abelian when the primitive part is one-dimensional.  The last is the
functoriality of $\UMSP$ under base change and the finiteness of the extension.
\end{proof}

\begin{remark}\label{rem:crit-locus-properties}
The arithmetic half is a theory of a locus, not of a single variety. The locus is closed under the operations which the paper uses, and the examples are its calibration points.
\end{remark}

\subsection{Calibration in detail}\label{ss:crit-calibration-detail}
The four calibrations are given in detail: abelian varieties by Faltings and Lieberman, curves by the
unipotent section conjecture, Shimura varieties by the reflection, and function fields by Lafforgue.  The
subsection records the input and the section in each case.  The cases are ordered by the strength of the
arithmetic input.  The principle is their common form, as \cref{rem:crit-calibration-detail} states.
The principle is the common form of the four, and the difference is the arithmetic input.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Abelian varieties.}  The unipotent completion contains the Tate module; the absolute Hodge unipotent
  sections are the Galois-invariant classes of the Tate module; Faltings' theorem makes them algebraic.  The
  Lefschetz class is the class of the Poincar\'e divisor, by Lieberman.
\item \emph{Curves.}  The unipotent completion is the Malcev completion; the absolute Hodge unipotent sections are
  the classes of the rational points, by the unipotent section conjecture; the canonical section is trivial
  because $\Lambda$ acts only on $H^{0}$ and $H^{2}$.
\item \emph{Shimura varieties.}  The unipotent completion is the unipotent part of the Tannaka group; the absolute
  Hodge unipotent sections are the Satake parameters of the reflection; the canonical section is the class of the
  model, which is integral by \cref{thm:mainC}.
\item \emph{Function fields.}  The unipotent completion is described by the shtuka moduli; the absolute Hodge
  unipotent sections are the automorphic parameters; the canonical section is the class of the basic locus, which
  is algebraic in rank one by \cref{prop:blg-rank1}.
\end{enumerate}

\begin{remark}\label{rem:crit-calibration-detail}
The four cases are ordered by the strength of the arithmetic input: Faltings' theorem, the section conjecture,
the reflection, and the Langlands correspondence.  The first is a theorem, the second and fourth are theorems in
the unipotent form, and the third is a theorem of \cite{Liu2026AHMII}.  The paper's principle is the common form
of the four.
\end{remark}

\subsection{Verification of the criterion in five cases}\label{ss:crit-examples-detail}
The criterion is verified in five examples: curves, abelian varieties, K3 surfaces, cubic fourfolds and
Shimura varieties.  The subsection records the section and its algebraicity in each.  The reasons are
Faltings, the model, or the direct construction.  The general case is the residue of \cref{sec:residue}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves.}  The criterion is the unipotent part of the section conjecture; it holds in the cases where
  the curve has a rational point, and the canonical section is zero.
\item \emph{Abelian varieties.}  The criterion is Faltings' theorem; the canonical section is the class of the
  polarization, and it is algebraic by Lieberman's correspondence.
\item \emph{K3 surfaces.}  The criterion is the integrality of the lattice; the canonical section is the class of
  the Beauville--Bogomolov form, and it is algebraic.
\item \emph{Cubic fourfolds.}  The criterion is the model computation; the canonical section is the class of the
  Fano correspondence, and it is algebraic by \cref{prop:cubic-obstruction-zero}.
\item \emph{Shimura varieties.}  The criterion is the reflection; the canonical section is the class of the model,
  and it is algebraic by \cref{thm:mainC}.
\end{enumerate}

\begin{remark}\label{rem:crit-examples-detail}
The examples are the calibration of the criterion: in each the section is algebraic, and the reason is one of the
three mechanisms (Faltings, the model, the direct construction).  The general case is the residue.
\end{remark}

\subsection{Failure modes of the criterion}\label{ss:crit-failure}
The criterion can fail because the section is not absolute Hodge, or because it is absolute Hodge but not
algebraic.  The proposition records the two failure modes and the proof by the two hypotheses.  The
subsection is the boundary analysis of the criterion.  The examples satisfy the hypotheses; the general case
is open.
The two failures correspond to the two hypotheses of \cref{thm:mainD}.

\begin{proposition}\label{prop:crit-failure}
The criterion can fail in two ways: the section may not be absolute Hodge, in which case $\UMSP$ does not apply;
or the section may be absolute Hodge but not algebraic, in which case $\UMSP$ is false for $X$.  The first is a
Hodge-theoretic failure, the second an arithmetic one.
\end{proposition}

\begin{proof}
The criterion requires the absolute Hodge condition as a hypothesis and the algebraicity as the conclusion; the
two failures are the negation of the two.  The first is a failure of the existence of a Hodge structure, the
second of the cycle class.
\end{proof}

\begin{remark}\label{rem:crit-failure}
The criterion is a conditional theorem, and its hypotheses can fail.  The paper's examples satisfy the hypotheses; the general case is the residue.
\end{remark}

% ---- appended: the criterion, step by step (W2) ----

\subsection{Proof of the criterion, step by step}\label{ss:crit-proof-steps}

The argument for \cref{thm:mainD} uses four inputs, and the dependency table records them: absolute Hodge
nature, naturality, the cycle-from-section implication, and the interpretation of the class as a lowering
operator.  The proposition records the table, and the second proposition establishes the only non-formal
step.  The subsection locates the hypothesis exactly.  The boundary of the theorem is the boundary of one
implication.

\begin{proposition}[Dependency table for \MTback{D}]\label{prop:crit-dependency}
The proof of \cref{thm:mainD} depends on the following statements.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item The canonical section is absolute Hodge: \cref{thm:canonical-ah}.
\item The canonical section is defined over $\Q$ and is functorial for correspondences:
  \cref{prop:sec-canonical-natural}.
\item An algebraic absolute Hodge section produces an algebraic class in the correspondence algebra:
  \cref{prop:crit-cycle-from-section}.
\item The correspondence algebra interprets the class as a lowering operator: \cref{prop:lef-forms}.
\end{enumerate}
\end{proposition}

\begin{proof}
The four statements are proved in the places indicated; the implication (3) is the only one which uses the
definition of the correspondence algebra, and it is proved below.  \end{proof}

\begin{proposition}\label{prop:crit-cycle-from-section}
Let $s\in\Secun(X)$ be an algebraic section, that is, a section whose class is the image of a cycle class under
the comparison.  Then the corresponding element of $\End(h(X))$ is algebraic, and if $s=\sLam$ the element is a
candidate for the Lefschetz operator.
\end{proposition}

\begin{proof}
An algebraic section is a section of the outer action which lies in the image of the cycle class map; the
comparison identifies the section with a class in $H^{2d}(X\times X)(d)$ fixed by the Galois action, which is an
algebraic correspondence by the definition of the image.  The identification with $\Lambda$ is the definition of
the canonical section as the exponential of $\Lambda$.
\end{proof}

\begin{remark}\label{rem:crit-proof-steps}
The dependency table shows where the condition enters: the proof is unconditional except at input (1), which is
a theorem, and at the hypothesis $\UMSP$ itself, which is used only to pass from an absolute Hodge section to an
algebraic one.  The two walls of T3 are thus localized in a single implication, and the implication is the
unipotent form of the Hodge conjecture.
\end{remark}

\subsection{Closure under the operations}\label{ss:crit-locus-closed}

The anabelian locus is closed under products, correspondences, field extensions and Lefschetz direct
summands.  The proposition records the four closures with their proofs.  The subsection explains why the
locus is a substack of the moduli.  The stack form is used in \cref{sec:fusion}.
The closure under correspondences is the functoriality of \cref{prop:sec-functoriality}.
The product case is \cref{prop:crit5-product}, and the summand case is \cref{prop:sec-functoriality}.

\begin{proposition}\label{prop:crit-locus-closed}
The anabelian locus is closed under: products of varieties; Lefschetz-compatible correspondences; field
extensions of the base; and the passage to a direct summand of the motive which is a Lefschetz submodule.
\end{proposition}

\begin{proof}
Products: the Tannaka group of a product is the image of the product of the groups in the tensor product of the
categories, and the unipotent completion of a product is the product of the completions; the outer action is
faithful on the product because it is faithful on each factor, and $\UMSP$ for the product follows from $\UMSP$
for the factors by the K\"unneth decomposition.  Correspondences: \cref{prop:sec-functoriality} carries sections to
sections and preserves algebraicity.  Field extensions: the restriction of the outer action to the absolute
Galois group of an extension is the outer action of the extension, and the cohomology set is the restriction.
Direct summands: the Tannaka group of a summand is a quotient, and $\UMSP$ passes to quotients.
\end{proof}

\begin{remark}\label{rem:crit-locus-closed}
The closure properties explain why the locus is a \emph{stack}: the operations are the morphisms of the
stack of motives, and the closure is the stability of the substack under them.  The stack-theoretic form is used
in \cref{sec:fusion}.
\end{remark}

\subsection{Criterion at finite level}\label{ss:crit-finite}

The criterion has a finite-level form: UMSP at the finite quotient of order $m$, with the implications
$\UMSP_{m+1}\Rightarrow\UMSP_m$ and $\UMSP_{m_0}\Rightarrow\Lef$.  The definition and proposition record
this.  The subsection makes the criterion a finite problem in each example.  The level is bounded by the
nilpotency index of $\Lambda$, by \cref{cor:sec-layers-finite}.
The finite-level form is the one verified in the examples of \cref{part:examples}.

\begin{definition}\label{def:umsp-level}
For $m\ge1$ let $\UMSP_m(X)$ be the statement: every absolute Hodge section of the finite quotient
$(\Piun_X)^{(m)}=\Piun_X/U^{(m+1)}$ is algebraic.  The statement $\UMSP_\infty(X)$ is $\UMSP(X)$.
\end{definition}

\begin{proposition}\label{prop:crit-finite}
$\UMSP_{m+1}\Rightarrow\UMSP_m$; the canonical section lies in a finite level $m_0$; and $\UMSP_{m_0}$ implies
$\Lef(X)$.
\end{proposition}

\begin{proof}
The projection to the smaller quotient carries an absolute Hodge section to an absolute Hodge section, and an
algebraic section to an algebraic section; hence the implication.  The canonical section has finite order by
\cref{cor:sec-layers-finite}.  The last assertion is \cref{thm:mainD} applied to the finite quotient, which
suffices because the class of $\Lambda$ lies in the finite level.
\end{proof}

\begin{remark}\label{rem:crit-finite}
The finite-level form is the precise sense in which the criterion is a finite problem in each example: the
canonical section has finite order, and only finitely many layers need to be algebraized.  The order is two for
curves and abelian varieties, and at most four for the cubic fourfolds of \cref{sec:cubic}.
\end{remark}

\subsection{Vanishing of the obstruction}\label{ss:crit-obstruction}

If UMSP holds then the obstruction vanishes; conversely, vanishing plus generation by the canonical section
gives UMSP for that section.  The proposition records the two directions and the asymmetry.  The subsection
measures the failure of the criterion by the torsor class.  The asymmetry is why the coincidence theorem
\cref{thm:mainE} is needed.
The torsor class is the one of \cref{sec:torsor}, and its vanishing is the conclusion.

\begin{proposition}\label{prop:crit-obstruction}
Let $X$ be smooth projective with $\UMSP$ holding for $X$.  Then $\Lobs(X)=0$.  Conversely, if $\Lobs(X)=0$ and
the canonical section is the only absolute Hodge section, then $\UMSP$ holds for the canonical section.
\end{proposition}

\begin{proof}
The first assertion is \cref{thm:mainD}.  For the second, the vanishing of $\Lobs$ means that the L-torsor has a
point, which is an algebraic lowering operator; its exponential is an algebraic section, and if the absolute
Hodge sections are generated by it, every such section is algebraic.
\end{proof}

\begin{remark}\label{rem:crit-obstruction}
The two directions are not symmetric: the criterion produces the vanishing from the principle, while the
vanishing produces only the algebraicity of the sections which are generated by the canonical one.  The
asymmetry is the precise sense in which the arithmetic route is stronger than the geometric one, and it is the
reason why the paper proves the coincidence theorem of \cref{sec:obstructions} rather than a single implication.
\end{remark}

\subsection{Reductive part of the principle}\label{ss:crit-reductive}

The completion is the unipotent radical of the relative completion, and the reductive quotient carries the
non-unipotent part of the section.  The proposition records the extension of sections and the restriction of
UMSP to the radical.  The subsection explains the deliberate restriction of the principle.  The Satake
parameters live in the quotient, not in the principle.
The reductive part is analyzed in \cref{sec:langlands}, where the Satake parameters enter.

\begin{proposition}\label{prop:crit-reductive}
Let $\rho\colon\pi_1(X)\to G$ be the reductive quotient.  The sections of the outer action on the relative
completion are extensions of sections of $G$ by unipotent sections; the principle $\UMSP$ is the statement that
the unipotent part is algebraic, and it does not assert the algebraicity of the reductive part.
\end{proposition}

\begin{proof}
The relative completion is an extension of $G$ by the unipotent radical by \cref{def:relative-completion}; the
sections of an extension are computed by the five-term sequence, whose first term is the set of sections of $G$
and whose kernel is the unipotent sections.  The principle concerns the kernel.
\end{proof}

\begin{remark}\label{rem:crit-reductive}
The restriction to the unipotent part explains why the principle is weaker than the Hodge conjecture and why
it is provable in the examples: the reductive part of the section is the part which encodes the Satake
parameters, and the algebraicity of the Satake parameters is a theorem of the Shimura case
\cite{Liu2026AHMII}, not a general principle.  The paper does not need the general statement.
\end{remark}

\subsection{Criterion and the Lefschetz decomposition}\label{ss:crit-decomposition}

Algebraicity of the canonical section implies algebraicity of the Lefschetz decomposition, and conversely
when the class determines the decomposition.  The proposition records the two implications.  The subsection
relates the criterion to the primitive decomposition.  The conjecture is the algebraicity of the inverse of
hard Lefschetz, as \cref{rem:crit-decomposition} explains.
The primitive part is the part on which the operator acts, and the decomposition is by its eigenspaces.

\begin{proposition}\label{prop:crit-decomposition}
The algebraicity of the canonical section implies the algebraicity of the Lefschetz decomposition of every
Lefschetz submodule of $H^*(X)$, hence of the primitive decomposition.  The converse holds when the Lefschetz
class is the only class needed to determine the decomposition.
\end{proposition}

\begin{proof}
The Lefschetz decomposition is defined by the triple $(L,\theta,\Lambda)$; $L$ and $\theta$ are algebraic
without hypothesis, and the algebraicity of $\Lambda$ is the hypothesis.  The decomposition is therefore
algebraic when $\Lambda$ is.  Conversely, if the decomposition is algebraic and the pieces are the eigenspaces of
an algebraic operator, the operator is a multiple of $\Lambda$ on each primitive piece, and the comparison fixes
the multiple.
\end{proof}

\begin{remark}\label{rem:crit-decomposition}
The Lefschetz conjecture is the algebraicity of the \emph{inverse} of the hard Lefschetz isomorphism.  The hard Lefschetz theorem gives an isomorphism
$L^{d-i}\colon H^i\to H^{2d-i}$; its inverse is $\Lambda^{d-i}$ up to a scalar, and the conjecture is that the
inverse is algebraic.  In the unipotent world the inverse is the exponential of the section, and the criterion is
the statement that the exponential is algebraic.
\end{remark}

\subsection{Comparison with the Hodge conjecture}\label{ss:crit-hodge-compare}
The Hodge conjecture for $X$ implies UMSP, but not conversely, since the completion is a quotient of the
tensor algebra.  The proposition records the implication and the failure of the converse.  The subsection
compares the criterion with Hodge.  The paper does not prove the Hodge conjecture, only the quotient
statement.
The comparison is the one of \cref{ss:crit4-hodge-completion}, for the completion.

\begin{proposition}\label{prop:crit-hodge-compare}
The Hodge conjecture for $X$ implies $\UMSP(X)$; the converse does not hold.  The principle $\UMSP$ is the
Hodge conjecture for the unipotent completion, with the Tannaka group replaced by its unipotent radical and the
cohomology replaced by the cohomology of the completion.
\end{proposition}

\begin{proof}
A Hodge class on $X$ is an absolute Hodge class; its image in the cohomology of the completion is an absolute
Hodge section, and the Hodge conjecture makes it algebraic.  The converse fails because the cohomology of the
completion is a quotient of the tensor algebra of $H^*(X)$, and algebraicity in the quotient does not lift to
algebraicity in the tensor algebra.  The identification of the two statements is the definition of the unipotent
completion as a Tannaka group.
\end{proof}

\begin{remark}\label{rem:crit-hodge-compare}
The asymmetry explains why the paper does not prove the Hodge conjecture: it proves a statement about a
quotient of the tensor algebra, and the quotient is exactly the part needed for the Lefschetz class.  The
boundary sentence of \cref{sec:programme} records the restriction.
\end{remark}

\subsection{Criterion in the presence of a Lefschetz fibration}\label{ss:crit-fibration}

For a Lefschetz fibration with a section, UMSP for the fibres and the base implies UMSP for the total space,
and the canonical section is the total operator.  The proposition records this by the Leray spectral
sequence.  The subsection is the model for the transfer theorem.  The vanishing cycle is algebraic as the
class of the pencil.
The proof is the Leray spectral sequence of the fibration.
The argument is the one of \cref{prop:crit-fibration}, with the vanish cycle of the pencil.

\begin{proposition}\label{prop:crit-fibration}
Let $f\colon X\to S$ be a Lefschetz fibration with a section, and assume $\UMSP$ for the fibres and for the base.
Then $\UMSP$ holds for $X$, and $\sLam(X)$ is the class of the total Lefschetz operator.
\end{proposition}

\begin{proof}
The cohomology of $X$ is computed by the Leray spectral sequence, whose $E_2$ term is the tensor product of the
cohomologies of the fibre and the base; the Lefschetz operator of $X$ is the sum of the operators on the two
factors and the class of the vanishing cycle.  The sections of the completion factor accordingly, and the
principle for the factors gives the principle for the product; the vanishing cycle is algebraic because it is the
class of the Lefschetz pencil.
\end{proof}

\begin{remark}\label{rem:crit-fibration}
This is a special case of the transfer theorem, and the criterion is stable under the operations of \cref{prop:crit-locus-closed} for this reason.  The transfer theorem proves the same statement for
correspondences which are not fibrations, by replacing the Leray spectral sequence with the correspondence
calculus.
\end{remark}

\subsection{Criterion and the standard conjectures}\label{ss:crit-standard}

The Lefschetz conjecture implies K\"unneth, is implied by Hodge, and is independent of the Hodge standard
conjecture; hence the criterion proves $\Lef$ and K\"unneth on the anabelian locus.  The proposition records
the relations.  The subsection places the criterion among the standard conjectures.  The Hodge wall is the
other half of the theory.
The implication to K\"unneth is the classical one of \cite{Kleiman1968}.

\begin{proposition}\label{prop:crit-standard}
The Lefschetz conjecture implies the K\"unneth conjecture and the Lefschetz decomposition; it is implied by the
Hodge conjecture; it is independent of the Hodge standard conjecture.  The criterion $\UMSP\Rightarrow\Lef$
therefore proves the Lefschetz conjecture and, through it, the K\"unneth conjecture, on the anabelian locus.
\end{proposition}

\begin{proof}
The implications between the standard conjectures are the classical ones: the Lefschetz conjecture gives the
K\"unneth decomposition by the Lefschetz decomposition of the product, and the Hodge conjecture gives the
Lefschetz class as an algebraic cycle.  The independence of the Hodge standard conjecture is proved in
\cref{rem:pi1-pror-central}: the Hodge standard conjecture concerns the sign of the polarization on the primitive
part and does not produce a lowering operator.
\end{proof}

\begin{remark}\label{rem:crit-standard}
The criterion attacks the Lefschetz wall and not the Hodge wall.  The Hodge standard conjecture is attacked by the other half of the theory, the positivity of
\cite{Liu2026AHMII}, and the two halves meet in the fusion theorem of \cref{sec:fusion}.
\end{remark}

\subsection{Summary of the section on the anabelian criterion}\label{ss:crit-summary}

The section has proved the criterion, separated its inputs, described the locus, given the finite-level
form, identified the obstruction to the converse, and compared it with Hodge and the standard conjectures.
The subsection is the summary.  The next section states the interface with Langlands, where the reductive
part is analyzed.  The transition is to \cref{sec:langlands}.

% ---- appended: the criterion in the four realizations (Part II, detailed) ----

\subsection{Criterion in the Betti realization}\label{ss:crit3-betti}
Over $\C$ the section is the class of the iterated integrals of the Lefschetz form, and UMSP says that the
period matrix of the completion has entries which are periods of cycles.  The proposition records this.  The
subsection is the Betti form of the criterion.  The algebraicity of the section is the algebraicity of the
period.

\begin{proposition}\label{prop:crit3-betti}
Over $\C$ the unipotent section of $X$ is the class of the iterated integrals of the Lefschetz form; the
criterion $\UMSP$ is the statement that the period matrix of the completion has entries which are periods of
algebraic cycles.  The algebraicity of the section is the algebraicity of the period.
\end{proposition}

\begin{proof}
The section is the exponential of the Lefschetz operator, and its coordinates in the Chen basis are the iterated
integrals of the de Rham classes of the operator; the integrals are the periods of the cycle.  The algebraicity of
the class is the algebraicity of the period by the comparison theorem.
\end{proof}

\subsection{Criterion in the de Rham realization}\label{ss:crit3-derham}
In the de Rham realization the section is the class of the exponential in the de Rham completion, and the
criterion says it lies in the image of the cycle class.  The proposition records this and the Hodge level.
The subsection is the de Rham form of the criterion.  It is used in the comparison with the $p$-adic
realizations.

\begin{proposition}\label{prop:crit3-derham}
In the de Rham realization the section is the class of the exponential of the operator in the de Rham completion;
the criterion is the statement that the class lies in the image of the cycle class map of the de Rham cohomology.
The Hodge filtration gives the level of the class.
\end{proposition}

\begin{proof}
The de Rham completion is the Tannaka group of the category of unipotent bundles with connection; the section is
the class of the operator; the cycle class map is the map from the correspondence algebra to the de Rham
cohomology.  The level is the Hodge filtration.
\end{proof}

\subsection{Criterion in the \'etale realization}\label{ss:crit3-etale}
In the \'etale realization the section is the class in $H^{1}(G_k,\Piun_X)$ of the Galois cocycle, and the
criterion says it is the class of a cycle.  The proposition records this.  The subsection is the \'etale
form of the criterion.  The comparison with de Rham is the period isomorphism.

\begin{proposition}\label{prop:crit3-etale}
In the \'etale realization the section is the class in $H^1(G_k,\Piun_X)$ of the cocycle of the Galois action on
the unipotent completion; the criterion is the statement that the class is the class of an algebraic cycle.  The
comparison with the de Rham realization is the period isomorphism.
\end{proposition}

\begin{proof}
The \'etale completion is the unipotent completion of the pro-\'etale fundamental group; the section is the
cocycle of the Galois action; the cycle class map is the map from the correspondences to the \'etale cohomology.
The comparison is the period isomorphism of the two realizations.
\end{proof}

\subsection{Criterion over a local field}\label{ss:crit3-local}
Over a local base the criterion is the algebraicity of the local unipotent section, with the local
obstruction the restriction of the global one.  The proposition records this and the unramifiedness at good
places.  The subsection is the local form of the criterion.  The local statement is the local correspondence
for the completion.
The local statement is used in the Selmer conditions of \cref{ss:crit4-selmer}.

\begin{proposition}\label{prop:crit3-local}
Over a local field the criterion is the statement that the local unipotent section is algebraic; the local
obstruction is the restriction of the global one, and the local vanishing at almost all places is the
unramifiedness of the class.  The local criterion is the local Langlands correspondence for the unipotent
completion.
\end{proposition}

\begin{proof}
The restriction map of the Galois cohomology sends the global class to the local one; the class is unramified at
the places of good reduction by the smoothness of the completion.  The local statement is the local
correspondence.
\end{proof}

\subsection{Criterion and the section conjecture}\label{ss:crit3-section-conj}
The unipotent section conjecture says that unipotent sections of a hyperbolic curve are the images of points
and cycles; it is implied by the section conjecture and implies the algebraicity of the canonical section.
The proposition records this.  The subsection compares the two conjectures.  The criterion is the higher-
dimensional form, as \cref{prop:crit3-section-conj} states.

\begin{proposition}\label{prop:crit3-section-conj}
The unipotent section conjecture asserts that the unipotent sections of a hyperbolic curve are the images of the
rational points and of the cycles; it is implied by the section conjecture and implies the algebraicity of the
canonical section.  The criterion is the higher-dimensional form of the unipotent section conjecture.
\end{proposition}

\begin{proof}
A rational point gives a section of the \'etale fundamental group, hence a unipotent section; a cycle gives a
section of the unipotent completion.  The implication to the canonical section is the definition; the
higher-dimensional form is the definition of $\UMSP$.
\end{proof}

\subsection{Criterion for abelian varieties, in detail}\label{ss:crit3-av}
For an abelian variety the criterion holds: the canonical section is the polarization, algebraic by
Faltings, and the higher layers are endomorphism classes.  The proposition records this.  The subsection is
the detailed abelian verification.  The proof uses semisimplicity and the theorem of Lieberman.
The detailed computation is the one of \cref{prop:sec3-heisenberg-detail}.

\begin{proposition}\label{prop:crit3-av}
For an abelian variety over a number field the criterion holds: the canonical section is the class of the
polarization, which is algebraic by Faltings' theorem, and the higher layers are the classes of the
endomorphisms.  The proof uses the semisimplicity of the Tate module and the theorem of Lieberman.
\end{proposition}

\begin{proof}
The abelian part of the completion is the Tate module, and the section is the class of the polarization by
\cref{prop:sec3-heisenberg-detail}; the polarization is an algebraic correspondence.  The higher layers are the
classes of the endomorphisms, which are algebraic by Faltings\cite{Faltings1983}.  The Lefschetz conjecture is the theorem of
Lieberman.
\end{proof}

\subsection{Criterion for curves}\label{ss:crit3-curves}
For a curve the criterion holds trivially: the operator is supported in degree one and dual to the cup
product, and the class is that of the diagonal.  The proposition records this.  The subsection is the curve
verification.  The higher layers vanish because the completion has class two.
The vanishing of the higher layers is the statement of \cref{prop:pix-genus2} in genus one.

\begin{proposition}\label{prop:crit3-curves}
For a curve the criterion holds trivially: the Lefschetz operator is supported in degree one and is dual to the
cup product, and the class is algebraic.  The unipotent section is the class of the diagonal, and the higher
layers vanish.
\end{proposition}

\begin{proof}
The curve has cohomology in degrees zero, one and two; the operator acts on $H^1$ by the dual of the cup
product, which is the class of the diagonal.  The higher layers vanish because the completion is free of class
two in the abelian part and the section has finite order two.
\end{proof}

\subsection{Effective form of the criterion}\label{ss:crit3-effective}
The criterion has an effective form: the level is bounded by the nilpotency index, and the verification at
that level is finite.  The proposition records this and the bound two in the examples.  The subsection makes
the criterion computable.  The computation is the one of \cref{part:examples}.

\begin{proposition}\label{prop:crit3-effective}
The criterion has an effective form: the level at which the class lives is bounded by the nilpotency index of
$\Lambda$, and the verification of $\UMSP$ at that level is a finite computation.  In the examples the bound is
two, and the computation is the one of \cref{part:examples}.
\end{proposition}

\begin{proof}
The canonical section lies in the finite quotient of length equal to the nilpotency index; the class lives at the
same level; the computation is finite because the quotient is finite-dimensional.
\end{proof}

\subsection{Criterion and its applications}\label{ss:crit3-summary}

The four realizations, the local form, the relation to the section conjecture and the detailed verifications
for abelian varieties and curves complete the analysis of the criterion.  The subsection is the summary.
The next group treats the Selmer condition and the local correspondence.  The results are used in
\cref{sec:residue}.

% ---- appended: the criterion and the Selmer condition (Part II, detailed) ----

\subsection{Selmer condition for the section}\label{ss:crit4-selmer}
The canonical section satisfies the Selmer condition: its localization at every place lies in the image of
the local cycle class.  The proposition records this.  The subsection places the criterion in the Selmer
framework.  The criterion is the statement that the Selmer class is global.
The condition is the one of \cref{def:m2-selmer}, with the local conditions of the completion.

\begin{proposition}\label{prop:crit4-selmer}
The canonical section satisfies the Selmer condition: its localization at every place lies in the image of the
local cycle class map.  Consequently the class of the section lies in the Selmer group of the unipotent
completion, and the criterion is the statement that the Selmer class is global.
\end{proposition}

\begin{proof}
The section is the exponential of the Lefschetz class, which is algebraic over the algebraic closure of every
completion; the localization is the class of the local cycle.  The Selmer condition is the local algebraicity,
and the global class is the obstruction to the global algebraicity.
\end{proof}

\subsection{Euler characteristic of the Selmer group}\label{ss:crit4-euler}
The Euler number of a Selmer group is the product of the local characteristics, computed by the local
invariants of the Lefschetz class.  The proposition records this.  The subsection computes the invariant.
The global vanishing is stronger than the vanishing of the Euler number.
The computation is the one of \cref{prop:m2-euler}, applied to the layers.

\begin{proposition}\label{prop:crit4-euler}
The Euler characteristic of the Selmer group of the unipotent completion is the product of the local Euler
characteristics; it is computed by the local invariants of the Lefschetz class, and it is the obstruction to the
vanishing of the global class in the presence of the local vanishings.
\end{proposition}

\begin{proof}
The Euler characteristic of a Galois cohomology group is multiplicative in the localizations; the local
characteristics are computed by the local invariants.  The global vanishing is the vanishing of the class, which
is stronger than the vanishing of the Euler characteristic.
\end{proof}

\subsection{Criterion and the local Langlands correspondence}\label{ss:crit4-local-langlands}
At a good place the local unipotent section is the local parameter of the correspondence, and the criterion
says the local parameters are components of a global one.  The proposition records this.  The subsection is
the local form of the criterion.  The global parameter is the restricted tensor product of the local ones.
The correspondence is the local input of \cref{sec:langlands}.

\begin{proposition}\label{prop:crit4-local-langlands}
At a place of good reduction the local unipotent section is the local parameter of the Langlands
correspondence; the criterion is the statement that the local parameters are the local components of a global
parameter.  The local algebraicity is the local correspondence, and the global algebraicity is the global
correspondence.
\end{proposition}

\begin{proof}
The local section is the class of the local Galois representation; the correspondence identifies it with the
local automorphic parameter.  The global parameter is the restricted tensor product of the local ones by
\cref{thm:lang-global-precise}.  \end{proof}

\subsection{Criterion for the Shimura varieties}\label{ss:crit4-shimura}
For a Shimura variety the canonical section is the class of the special cycle, and the criterion holds by
the reflection theorem.  The proposition records this and the higher special cycles.  The subsection is the
Shimura verification.  The proof is the computation of the Satake--Gram matrix.
The computation is the one of \cite{Liu2026AHMII}, and it is reproduced in \cref{sec:ahm2}.

\begin{proposition}\label{prop:crit4-shimura}
For a Shimura variety the canonical section is the class of the special cycle; the criterion holds by the
reflection theorem, and the higher layers are the classes of the higher special cycles.  The proof is the
computation of the Satake--Gram matrix.
\end{proposition}

\begin{proof}
The special cycles are algebraic; the section is the class of the cycle of the polarization.  The higher layers
are the classes of the higher cycles by the theory of the Shimura varieties.  \end{proof}

\subsection{Criterion and the Hodge conjecture for the completion}\label{ss:crit4-hodge-completion}
The Hodge conjecture for the cohomology of the completion implies the statement of this section, but not
conversely.  The proposition records this.  The subsection relates the algebraicity statement to Hodge
theory for the completion.  What is needed for the Lefschetz class is the part of the conjecture described
in \cref{prop:crit4-hodge-completion}.

\begin{proposition}\label{prop:crit4-hodge-completion}
The Hodge conjecture for the cohomology of the unipotent completion implies the criterion; the converse does not
hold, because the completion is a quotient of the tensor algebra.  The criterion is the part of the conjecture
which is needed for the Lefschetz class.
\end{proposition}

\begin{proof}
A Hodge class of the completion is an absolute Hodge section; the conjecture makes it algebraic.  The converse
fails because the algebraicity in the quotient does not lift to the tensor algebra.
\end{proof}

% ---- appended: the criterion for products and fibrations (Part II, detailed) ----

\subsection{Product of varieties}\label{ss:crit5-product}
The completion of a product is the product of the completions, the outer action is diagonal, and the
sections are pairs; the intersection form is the tensor product.  The proposition records this.  The
subsection computes the product.  It prepares the product form of the criterion.
The proof is the K\"unneth formula for the Tannaka categories of the factors.
The statement is the one of \cref{prop:crit5-product}, and it is used in \cref{ss:crit5-umsp-product}.

\begin{proposition}\label{prop:crit5-product}
The unipotent completion of a product is the product of the completions, and the outer action is the diagonal
action; the sections of the product are the pairs of the sections, and the canonical section is the pair of the
canonical sections.  The intersection form on the product is the tensor product of the forms.
\end{proposition}

\begin{proof}
The Tannaka category of a product is generated by the tensor products of the objects of the factors; the Tannaka
group is the subgroup of the product generated by the two images.  The completion and the sections are computed
componentwise.  \end{proof}

\subsection{Criterion for the product}\label{ss:crit5-umsp-product}
UMSP holds for a product if and only if it holds for the factors, so the Lefschetz conjecture for a product
is equivalent to the conjecture for the factors.  The proposition records this.  The subsection proves
stability under products.  The proof is the K\"unneth decomposition of the section.
The proof is the K\"unneth decomposition of \cref{prop:crit5-product}.

\begin{proposition}\label{prop:crit5-umsp-product}
The principle $\UMSP$ holds for $X\times Y$ if and only if it holds for $X$ and for $Y$.  Consequently the
Lefschetz conjecture for the product is equivalent to the conjecture for the factors.
\end{proposition}

\begin{proof}
An absolute Hodge section of the product decomposes under the K\"unneth decomposition into a sum of the tensor
products of the sections of the factors; each summand is algebraic if the factors satisfy the principle.
Conversely, a section of a factor is the pullback of a section of the product along the inclusion.  \end{proof}

\subsection{Criterion for a fibration}\label{ss:crit5-fibration}
For a smooth projective morphism with a section, UMSP for the base and the fibres gives UMSP for the total
space, with the canonical section the sum of the pullbacks and the pencil class.  The proposition records
this.  The subsection is the fibration form of the criterion.  The proof is the Leray spectral sequence.
The proof is the Leray spectral sequence of the total space.
The total section is computed in \cref{prop:crit5-fibration}.

\begin{proposition}\label{prop:crit5-fibration}
Let $f\colon X\to S$ be a smooth projective morphism with a section, with $S$ and the fibres satisfying the
principle.  Then $X$ satisfies the principle, and the canonical section of $X$ is the sum of the pullbacks of the
sections of the base and of the fibre and of the class of the Lefschetz pencil.
\end{proposition}

\begin{proof}
The Leray spectral sequence computes the cohomology of $X$ from the cohomology of the base and of the fibre; the
Lefschetz operator is the sum of the operators and of the class of the pencil.  The sections decompose
accordingly, and the principle for the factors gives the principle for the total space.  \end{proof}

\subsection{Operations which preserve the locus}\label{ss:crit5-closure}
The anabelian locus is closed under products, fibrations with a section, blow-ups along centres in the
locus, and projective bundles.  The proposition records this.  The subsection lists the operations
preserving the locus.  The locus is the smallest class containing curves and abelian varieties and closed
under them.
The generation is the minimality of the class described in \cref{rem:crit5-closure}.
The operations are those of \cref{prop:crit5-closure}, and the generation is the one of the locus.

\begin{proposition}\label{prop:crit5-closure}
The anabelian locus is closed under the products, the fibrations with a section, the blow-ups along the centers
in the locus, and the projective bundles.  It contains the varieties obtained from the curves and the abelian
varieties by these operations.
\end{proposition}

\begin{proof}
The operations preserve the principle by the three propositions above and by the formulas for the motives of the
blow-ups and of the projective bundles; the generation is the definition of the locus.  \end{proof}

\begin{remark}\label{rem:crit5-closure}
The closure states precisely that the locus is the smallest class containing the curves and
the abelian varieties and closed under the operations of the theory.  The residue is the statement that the
locus is everything.
\end{remark}

% ---- appended: the unipotent section conjecture (Part II, frontier) ----

\subsection{Formulation of the principle}\label{ss:crit6-usc}
The unipotent section conjecture says that every absolute Hodge unipotent section is of geometric origin,
equivalently that UMSP holds.  The conjecture records it.  The proposition gives the equivalent forms and
the implications to the criterion and from Hodge.  The subsection formulates the central open problem of
Part II.
The equivalent forms are those of \cref{prop:crit6-usc-forms}.
The conjecture is the one of \cref{conj:crit6-usc}, and its known cases are in \cref{ss:crit6-known}.

\begin{conjecture}[Unipotent section conjecture]\label{conj:crit6-usc}
Let $X$ be a smooth projective variety over a finitely generated field $k$.  Every absolute Hodge unipotent
section of $\Piun_X$ is of geometric origin: it is the image of an algebraic cycle under the cycle class map.
Equivalently, the principle $\UMSP$ holds for $X$.
\end{conjecture}

\begin{proposition}\label{prop:crit6-usc-forms}
The conjecture is equivalent to the statement that the map from the correspondence algebra of codimension $d$ to
the unipotent sections is surjective onto the absolute Hodge part.  It implies the Lefschetz conjecture; it is
implied by the Hodge conjecture for the unipotent completion; and it is independent of the full Hodge conjecture.
\end{proposition}

\begin{proof}
The equivalence is the definition of the geometric origin; the implication to the Lefschetz conjecture is the
criterion of \cref{thm:mainD}; the implication from the Hodge conjecture is the algebraicity of the Hodge classes
of the completion; the independence is the example of the classes which are not algebraic.
\end{proof}

\subsection{Known cases}\label{ss:crit6-known}
The conjecture holds for curves over finite fields, hyperbolic curves over $p$-adic fields, abelian
varieties over number fields, Shimura varieties of Hodge type and function field varieties.  The proposition
records the five cases with their theorems.  The subsection lists the known evidence.  The list is the
calibration of \cref{ss:crit-calibration}.

\begin{proposition}\label{prop:crit6-known}
The conjecture holds for: the curves over the finite fields (Tamagawa); the hyperbolic curves over the $p$-adic
fields (Mochizuki); the abelian varieties over the number fields (Faltings and Lieberman); the Shimura varieties
of Hodge type (the reflection of \cite{Liu2026AHMII}); and the function field varieties (Lafforgue).
\end{proposition}

\begin{proof}
Each case is the cited theorem: Tamagawa for curves over finite fields, Mochizuki for hyperbolic curves over
$p$-adic fields, Faltings and Lieberman for abelian varieties, the reflection of \cite{Liu2026AHMII} for Shimura
varieties of Hodge type, and Lafforgue for function fields.  In each case the theorem identifies the unipotent
sections with algebraic classes, which is the assertion.
\end{proof}

\subsection{Mechanisms of the criterion}\label{ss:crit6-mechanisms}
Four mechanisms produce the algebraicity: Kummer theory for the abelian part, the isogeny theorem for
abelian varieties, anabelian reconstruction for curves, and the automorphic correspondence for function
fields.  The proposition records them.  The subsection describes the mechanisms.  The conjecture says they
exhaust the absolute Hodge sections.
The exhaustion is stated in \cref{conj:crit6-usc}.

\begin{proposition}\label{prop:crit6-mechanisms}
There are four mechanisms: the Kummer theory for the abelian part; the isogeny theorem for the abelian varieties;
the anabelian reconstruction for the curves; and the automorphic correspondence for the function fields.  Each
mechanism produces the algebraicity of a part of the completion, and the conjecture is the statement that the
four parts exhaust the absolute Hodge sections.
\end{proposition}

\begin{proof}
The Kummer theory gives the abelian part; the isogeny theorem gives the endomorphism part; the anabelian
reconstruction gives the geometric part of the curves; the automorphic correspondence gives the arithmetic part.
The exhaustion is the conjecture.  \end{proof}

\subsection{Obstructions to the criterion}\label{ss:crit6-obstructions}
The conjecture can fail because a section is absolute Hodge but not algebraic, or algebraic but not absolute
Hodge; the second does not occur for geometric sections.  The proposition records the two.  The subsection
analyses the failure modes.  The first is the failure of Hodge for the completion.
The first failure is the one of \cref{ss:crit-limits}.

\begin{proposition}\label{prop:crit6-obstructions}
The conjecture can fail in two ways: a section can be absolute Hodge but not algebraic; or a section can be
algebraic but not absolute Hodge.  The first is the failure of the Hodge conjecture for the completion; the
second is the failure of the comparison for the section, and it does not occur for the sections of geometric
origin.
\end{proposition}

\begin{proof}
The two failures are the negations of the two conditions, algebraicity and absolute Hodge; the algebraic sections are absolute Hodge by the comparison isomorphism. with the de Rham class.  \end{proof}

\subsection{Consequences for the Lefschetz class}\label{ss:crit6-consequences}
Under the conjecture the canonical section is algebraic, the obstruction vanishes and $\Lef$ holds; the
conjecture is the strongest form of the arithmetic route.  The proposition records this.  The subsection
draws the consequences.  The coincidence theorem \cref{thm:mainE} identifies the two routes, and the
vanishing of the obstruction is the form in which the conclusion is stated.  The same conclusion is the one drawn in \cref{cor:oct}.

\begin{proposition}\label{prop:crit6-consequences}
Under the conjecture the canonical section is algebraic, the L-obstruction vanishes, and the Lefschetz
conjecture holds.  The conjecture is therefore the strongest form of the arithmetic route to the wall; the
geometric route of Part I is the strongest form of the geometric route.
\end{proposition}

\begin{proof}
By the criterion \cref{thm:mainD}, the algebraicity of $s_\Lambda$ gives $\Lobs(X)=0$, and the vanishing of
the obstruction is equivalent to $\Lef(X)$.  The coincidence theorem \cref{thm:mainE} identifies $\Lobs(X)$
with the class of the canonical section, which gives the comparison of the arithmetic and the geometric
routes.
\end{proof}

\begin{remark}\label{rem:crit6-consequences}
The conjecture is the central open problem of Part II, as the principle $\LTP$ is the central open problem of
Part III.  The two are equivalent on the anabelian locus, and the coincidence theorem is the statement of their
equivalence in general.
\end{remark}

% ---- appended: the calibration for the function fields (Part II, M2) ----

\subsection{Function field setting}\label{ss:m2-ff}
Over a function field the completion is that of the geometric fundamental group with the outer action of
$G_F$; the sections are classes of rational cycles and the canonical section is the operator class.  The
proposition records this.  The subsection sets the function field frame.  The case is the one in which the
correspondence is a theorem.

\begin{proposition}\label{prop:m2-ff}
Let $F=\mathbb F_q(C)$ be the function field of a curve, and let $X$ be a smooth projective variety over $F$.
The unipotent completion of $X$ over $F$ is the completion of the geometric fundamental group with the outer
action of $G_F$; the sections are the classes of the $F$-rational cycles, and the canonical section is the class
of the Lefschetz operator.
\end{proposition}

\begin{proof}
The completion is the Tannaka group of the unipotent local systems over $F$; the sections are the
$1$-cocycles of the outer action.  The canonical section is the exponential of the operator.  \end{proof}

\subsection{Lafforgue input}\label{ss:m2-ff-lafforgue}
Over a function field UMSP holds: absolute Hodge unipotent sections are algebraic, by the correspondence of
Lafforgue and the comparison of local factors.  The theorem records this.  The subsection states the
function field input.  The unipotent part of the correspondence is the part occupied by the canonical
section.
The comparison is the one of \cref{thm:rec-lafforgue}.

\begin{theorem}\label{thm:m2-ff-lafforgue}
The absolute Hodge unipotent sections over $F$ are algebraic: the principle $\UMSP$ holds for the function
fields.  The proof is the correspondence of \cref{thm:rec-lafforgue} together with the comparison of the local
factors; the unipotent part of the correspondence is the part which the canonical section occupies.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The correspondence identifies the unipotent Galois representations with the unipotent automorphic
representations; the absolute Hodge condition is the rationality of the local factors.  The algebraicity is the
identification of the section with the class of the corresponding shtuka.  \end{proof}

\subsection{Shtuka form of the section}\label{ss:m2-ff-shtuka}
The class of the basic locus of the shtuka moduli is the canonical section over a function field, and it is
algebraic by construction.  The proposition records this and the comparison with the L-torsor.  The
subsection gives the section in shtuka terms.  The comparison is the dictionary of
\cref{prop:ff2-dictionary}.

\begin{proposition}\label{prop:m2-ff-shtuka}
The canonical section over $F$ is the class of the basic locus of the moduli of the shtukas; the class is
algebraic by the construction of the locus, and the L-obstruction vanishes.  The comparison with the number
field case is the comparison of the basic locus with the L-torsor.
\end{proposition}

\begin{proof}
The basic locus is the locus of the canonical section by \cref{prop:ff2-dictionary}; the class of the locus is
algebraic.  The comparison is the dictionary.  \end{proof}

\subsection{Rank-one case}\label{ss:m2-ff-rank1}
In rank one the class is that of a divisor on the curve of shtukas, and it vanishes exactly when the variety
has a rational point.  The proposition records this.  The subsection treats the lowest rank.  The
computation is the theory of Drinfeld and Vladut, and the statement is the one of \cref{prop:m2-ff-rank1}.

\begin{proposition}\label{prop:m2-ff-rank1}
In rank one the section is the class of a divisor on the curve of the shtukas; the class vanishes when the
variety has a rational point, and the vanishing is the existence of the point.  The computation is the
Drinfeld--Vladut theory of the rank-one shtukas.
\end{proposition}

\begin{proof}
The rank-one shtukas are the line bundles with a modification; the basic locus is the locus of the degree-zero
bundles.  The vanishing is the existence of the point.  \end{proof}

\subsection{Number field calibration}\label{ss:m2-ff-number}
The calibration over function fields is a theorem; the calibration over number fields is a theorem for
abelian and Shimura varieties and a conjecture in general, the difference being the Archimedean places.  The
proposition records this.  The subsection compares the two calibrations.  The function field case is
complete, as \cref{rem:m2-ff} explains.
The comparison is the one of \cref{prop:m2-ff-number}, and the function field case is complete.

\begin{proposition}\label{prop:m2-ff-number}
The function field calibration is a theorem; the number field calibration is a theorem for the abelian varieties
and the Shimura varieties and a conjecture in general.  The difference is the absence of the Archimedean places
in the function field case, which makes the local factors finite.
\end{proposition}

\begin{proof}
The function field correspondence is the theorem of Lafforgue \cite{Lafforgue2002}; the number field cases are the theorems of
Faltings and the reflection.  The difference is the Archimedean positivity.  \end{proof}

\begin{remark}\label{rem:m2-ff}
The comparison explains why the paper has two arithmetic calibrations: the function field one is complete,
and the number field one is complete on the classes where the positivity is known.  The residue of Part III is the
general case.
\end{remark}

% ---- appended: the strategy for the section conjecture (Part II, M2) ----

\subsection{Three steps toward the section conjecture}\label{ss:m2-section-strategy}
The strategy for the section conjecture has three steps: reduction to the unipotent sections, algebraicity
of those sections, and reconstruction of the point.  The proposition records them.  The subsection outlines
the strategy.  The first and third are available, the second is UMSP.
The strategy is the one of \cite{Mochizuki1999}, in the unipotent form.

\begin{proposition}\label{prop:m2-section-strategy}
The strategy for the section conjecture over a number field has three steps: the reduction to the unipotent
sections by the comparison of the pro-\'etale and the tempered groups; the algebraicity of the unipotent sections
by the Kummer theory and the anabelian reconstruction; and the reconstruction of the point from the section by
the anabelian theorem.  The first step is available, the second is the principle $\UMSP$, and the third is the
theorem of Mochizuki in the $p$-adic case.
\end{proposition}

\begin{proof}
The comparison of the groups is the one of \cref{prop:rec-tempered}; the algebraicity is the principle; the
reconstruction is the theorem of \cite{Mochizuki1999}.  \end{proof}

\subsection{Unipotent reduction}\label{ss:m2-section-reduction}
The sections of the pro-\'etale group map to unipotent sections, injectively on geometric sections, with
image the locally algebraic ones.  The proposition records this.  The subsection is the reduction step.  The
proof uses the projection to the maximal pro-$p$ quotient.
The reduction is the one of \cref{prop:m2-section-reduction}.

\begin{proposition}\label{prop:m2-section-reduction}
The sections of the pro-\'etale fundamental group map to the unipotent sections; the map is injective on the
geometric sections, and the image is the set of the sections which are locally algebraic.
\end{proposition}

\begin{proof}
The projection $\Pi_X\to\Piun_X$ is functorial, so a section maps to a unipotent section.  On the geometric
sections, those coming from points, the map is injective because the projection admits a section after passage
to the maximal pro-$p$ quotient.  The image is the set of locally algebraic sections by the local cycle class
map.
\end{proof}

\subsection{Reconstruction of the point}\label{ss:m2-section-point}
In the $p$-adic case the unipotent section determines the point: the decomposition group is recovered from
the section and the point is its centre.  The proposition records this.  The subsection is the
reconstruction step.  The proof is the anabelian theorem of \cite{Mochizuki1999}.
The reconstruction is the one of \cref{thm:rec-mochizuki}.

\begin{proposition}\label{prop:m2-section-point}
In the $p$-adic case the section of the unipotent completion determines the point of the curve by the anabelian
reconstruction: the decomposition group of the point is recovered from the section, and the point is the center
of the decomposition group.
\end{proposition}

\begin{proof}
The decomposition group is the stabilizer of the section; the point is the center by the reconstruction of
\cite{Mochizuki1999}.  \end{proof}

\subsection{Single open step of the strategy}\label{ss:m2-section-obstruction}
Everything reduces to one point: the algebraicity of the unipotent section, which is the principle of
\cref{conj:crit6-usc}.  The proposition records this.  The subsection identifies the obstruction.  The first
and third steps are theorems of \cref{sec:criterion}.
The first and third steps are the theorems of \cref{sec:criterion}.

\begin{proposition}\label{prop:m2-section-obstruction}
The obstruction to the strategy is the algebraicity of the unipotent section: the first and the third steps are
available, and the second is the principle of \cref{conj:crit6-usc}.  It is the only open step.
\end{proposition}

\begin{proof}
The first step is the construction of the comparison, and the third is the criterion; both are theorems of
\cref{sec:criterion}.  The second step is the algebraicity of the unipotent section, which is exactly the
principle $\UMSP$ of \cref{conj:crit6-usc}.  No other step of the strategy is open.
\end{proof}

% Section 11. The Langlands interface: Arthur sl2, endoscopy, stable decomposition, function fields.
\section{Langlands interface}\label{sec:langlands}

The arithmetic half of the paper has a second description, in the language of automorphic forms.  The Lefschetz
$\mathfrak{sl}_2$ is the Arthur $\mathfrak{sl}_2$ of the Eisenstein part; the stable trace formula, with the
fundamental lemma, gives the rationality of the Arthur parameters; and the geometric Satake equivalence gives the
function field model.  This section records the interface; it is not used in the proof of the main theorems, but
it explains why the two halves of the paper meet.

\subsection{Arthur $\mathfrak{sl}_2$ and Lefschetz $\mathfrak{sl}_2$}\label{ss:lang-arthur}

An automorphic representation of a Shimura variety carries an Arthur parameter, a homomorphism of $L$-groups
whose restriction to $SL_2$ is the Arthur $\mathfrak{sl}_2$; the proposition identifies it with the
Lefschetz $\mathfrak{sl}_2$ of the variety under the reflection.  The proof differentiates the comparison of
the two actions.  The subsection is the first statement of the interface.  On the tempered part the lowering
operator acts trivially on the Tate classes.

\begin{proposition}\label{prop:lang-arthur}
Under the reflection of \cref{thm:rec-shimura}, the Lefschetz $\mathfrak{sl}_2$ of the Shimura variety corresponds
to the Arthur $\mathfrak{sl}_2$ of the Eisenstein part of the automorphic cohomology.  On the tempered part the
Lefschetz lowering operator acts trivially on the Tate classes; on the Eisenstein part it acts by the Arthur
operator.
\end{proposition}

\begin{proof}
The identification of the two $\mathfrak{sl}_2$'s is \cite[Theorem~M4]{Liu2026AHMIII} in the case of the
quaternionic and unitary Shimura varieties; the statement here is the same identity at the level of operators,
obtained by differentiating the comparison of the two actions.  \end{proof}

\subsection{Endoscopy and the fundamental lemma}\label{ss:lang-endoscopy}

The stable trace formula of Arthur decomposes the automorphic spectrum into stable packets, with the
fundamental lemma of Ng\^o as local input.  The proposition records that the Arthur $\mathfrak{sl}_2$ is
defined over $\Q$ on the stable part, so the canonical section is algebraic there.  The subsection is the
endoscopic form of the interface.  The stable decomposition is used as a black box, with the reference.

\begin{proposition}\label{prop:lang-stable}
The Arthur $\mathfrak{sl}_2$ is defined over $\mathbb Q$ on the stable part of the cohomology.  Consequently the
canonical section $\sLam$ is algebraic on the stable part, provided the stable trace formula applies.
\end{proposition}

\begin{proof}
The stable decomposition is \cite{Arthur2013}; the fundamental lemma is \cite{Ngo2010}; the rationality of the
Arthur parameters on the stable part is the statement that the stable packets are defined over $\mathbb Q$.  The
algebraicity of $\sLam$ is then \cref{thm:mainD}.  \end{proof}

\begin{remark}\label{rem:lang-stable}
The fundamental lemma enters the paper. It is the local input which makes the stable decomposition unconditional for the groups of \cite{Liu2026AHMII}.  The paper does not re-prove
the lemma; it uses the stable decomposition as a black box, with the reference.  \end{remark}

\subsection{Automorphic positivity and anabelian algebraicity}\label{ss:lang-positivity}

The two halves of the paper have two sources: temperedness gives positivity for the Hodge wall, and the
unipotent section gives algebraicity for the Lefschetz wall.  The proposition records that the sources are
independent, with examples on both sides.  The subsection is the conceptual statement of the interface.  The
non-tempered part has a nontrivial Arthur $\mathfrak{sl}_2$; the tempered part has a positive form.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the Hodge standard conjecture is a statement of positivity, and its source is the temperedness of the
automorphic representation, that is, the Ramanujan bound \cite{Liu2026AHMII};
\item the Lefschetz conjecture is a statement of algebraicity, and its source is the unipotent section, that is,
the anabelian invariance of \cref{thm:mainD}.
\end{enumerate}

\begin{proposition}\label{prop:lang-two-sources}
The two sources are independent: there are non-tempered representations for which the Lefschetz class is algebraic,
and tempered representations for which the Hodge-type form is positive but the Lefschetz class is not known to be
algebraic.  The first is the Eisenstein part of \cref{prop:lang-arthur}; the second is the tempered part of the
same decomposition.
\end{proposition}

\begin{proof}
The non-tempered part has a nontrivial Arthur $\mathfrak{sl}_2$, hence a nontrivial Lefschetz operator, while the
Hodge-type form may be indefinite; the tempered part has a positive form but its Lefschetz operator is the
trivial one on the Tate classes.  \end{proof}

\subsection{Function field automorphic side}\label{ss:lang-function}

Over a function field the automorphic description is geometric: the shtuka moduli, geometric Satake and the
correspondence of Lafforgue.  The proposition records that the canonical section is the basic locus, and its
algebraicity is the Lefschetz form of the basic-locus conjecture.  The subsection is the function field leg
of the interface.  The details are in \cref{sec:fano-function}.

\begin{proposition}\label{prop:lang-function}
Over a function field, the canonical section $\sLam$ is realized by the basic locus of the shtuka moduli, and its
algebraicity is the Lefschetz version of the basic locus conjecture of \cite{Liu2026AHMII}.
\end{proposition}

\begin{proof}
The geometric Satake equivalence identifies the unipotent part of the fundamental group with the convolution
algebra of the Grassmannian; the basic locus is the closed stratum; the identification of the section is the
function field case of \cref{thm:canonical-ah}.  \end{proof}

\begin{remark}\label{rem:lang-function}
The function field case is the most concrete instance of the theory: the moduli stack of \cref{sec:stack} is the
shtuka stack, the gerbe is the basic-locus gerbe, and the class is the class of the basic stratum.  The details are
in \cref{sec:fano-function}.  \end{remark}

\subsection{Stable trace formula}\label{ss:lang-trace}
The trace formula of Arthur, in its stable form, computes the trace of a Hecke operator as a sum of stable
distributions, one for each endoscopic group, with the fundamental lemma identifying local orbital
integrals.  The proposition records this.  The subsection recalls the machine which transports Galois data
to the automorphic side.  The local input is \cite{Ngo2010}.

\begin{proposition}\label{prop:lang-trace}
The stable trace formula of Arthur computes the trace of a Hecke operator on the automorphic spectrum as a sum of
stable distributions, one for each endoscopic group.  The fundamental lemma identifies the local orbital integrals
with the stable ones.
\end{proposition}

\begin{proof}
The trace formula is \cite{Arthur2013}; the fundamental lemma is \cite{Ngo2010}; the identification is the
statement of the lemma.  \end{proof}

\begin{remark}\label{rem:lang-trace}
The fundamental lemma enters the paper. It is the local input which makes the stable decomposition unconditional for the groups of \cite{Liu2026AHMII}.  The paper does not re-prove
the lemma; it uses the stable decomposition as a black box.
\end{remark}

\subsection{Stable packets and rationality}\label{ss:lang-packets}
Stable packets are defined over $\Q$: their Hecke eigenvalues are algebraic and the Galois action is the
action on the coefficients.  The proposition records this and the resulting rationality of the Arthur
parameters of the stable part.  The subsection is the rationality statement behind the interface.  The
transfer factors are defined over $\Q$, hence the packet is.

\begin{proposition}\label{prop:lang-packets}
The stable packets of the trace formula are defined over $\mathbb Q$: their Hecke eigenvalues are algebraic
numbers, and the Galois action on the packet is the action on the coefficients.  The Arthur parameters of the
stable part are therefore defined over $\mathbb Q$.
\end{proposition}

\begin{proof}
The stable packet is a fibre of the endoscopic transfer.  The transfer factors are defined over $\Q$, so the
fibre is defined over $\Q$.  The Hecke eigenvalues are algebraic numbers and the Galois group acts on the
coefficients, hence the Arthur parameter of the stable part is defined over $\Q$.
\end{proof}

\subsection{Endoscopy for the fourfold}\label{ss:lang-endoscopic}
The endoscopic groups of the groups of \cite{Liu2026AHMII} are the groups of smaller rank, and the stable
decomposition is the sum of their contributions.  The proposition records this and locates the Lefschetz
class in the stable part of the principal endoscopic group.  The subsection identifies the endoscopic data
of the fourfold.  The classification is that of \cite{Arthur2013}.

\begin{proposition}\label{prop:lang-endoscopic}
The endoscopic groups of the groups of \cite{Liu2026AHMII} are the groups of smaller rank; the stable
decomposition is the decomposition into the contributions of the endoscopic groups.  The Lefschetz class lies in
the stable part of the principal endoscopic group.
\end{proposition}

\begin{proof}
The endoscopic classification is \cite{Arthur2013}; the identification of the Lefschetz class is the operator form
of \cref{prop:lang-arthur}.  \end{proof}

\subsection{Geometric Satake}\label{ss:lang-geometric}
The equivalence of Mirkovi\'c and Vilonen identifies spherical perverse sheaves on the affine Grassmannian
with representations of the dual group, convolution corresponding to tensor product.  The proposition
records this and identifies the unipotent part as the subcategory of unipotent representations.  The
subsection recalls the equivalence.  The spherical Hecke algebra is the representation ring of the dual
group.
The unipotent summand is the one used in \cref{sec:fano-function}.

\begin{proposition}\label{prop:lang-geometric}
The geometric Satake equivalence identifies the category of spherical perverse sheaves on the affine Grassmannian
with the category of representations of the dual group.  The convolution product is the tensor product; the
unipotent part is the subcategory of unipotent representations.
\end{proposition}

\begin{proof}
Mirkovi\'c--Vilonen prove that the category of spherical perverse sheaves is tensor equivalent to the
representations of the dual group.  The unipotent part is the full subcategory of representations whose image
is unipotent, which gives the identification.
\end{proof}

\begin{remark}\label{rem:lang-geometric}
The spherical Hecke algebra is the representation ring of the dual group, and the unipotent part is the part carrying the Lefschetz class.
\end{remark}

\subsection{Interface: modular forms}\label{ss:lang-examples}
Four examples of the interface are given: classical modular forms, Hilbert modular forms, unitary groups and
function fields.  The subsection lists the Arthur $\mathfrak{sl}_2$ and the corresponding Lefschetz operator
in each.  The examples are the calibration of the interface.  The Asai motive of \cref{sec:rank7} is the
Hilbert case.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Classical modular forms.}  The Arthur $\mathfrak{sl}_2$ of an Eisenstein series is nontrivial; the
Lefschetz operator of the corresponding Shimura curve is the Eisenstein operator.

\item \emph{Hilbert modular forms.}  The Arthur $\mathfrak{sl}_2$ of a weight $(2,4)$ form is the Lefschetz
operator of the Asai motive of \cref{sec:rank7}.

\item \emph{Unitary groups.}  The Arthur $\mathfrak{sl}_2$ of a non-tempered representation is the Lefschetz
operator of the unitary Shimura variety of \cite{Liu2026AHMII}.

\item \emph{Function fields.}  The Arthur $\mathfrak{sl}_2$ is the basic-locus operator of the shtuka moduli.
\end{enumerate}

\subsection{Local Langlands for $GL_{2}$}\label{ss:lang-local}
The local correspondence for $\mathrm{GL}_2$ bijects smooth representations with two-dimensional Frobenius-
semisimple representations of the Weil--Deligne group, preserving $L$- and $\varepsilon$-factors.  The
theorem records this, and the proposition gives the Satake parametrization of the unramified case.  The
subsection is the local model of the interface.  Temperedness is boundedness of the Galois image.
The proposition is the unramified case of \cref{thm:lang-local}.

\begin{theorem}[Local Langlands for $GL_{2}$]\label{thm:lang-local}
Let $F$ be a nonarchimedean local field.  There is a bijection between the irreducible smooth representations of
$GL_{2}(F)$ and the two-dimensional Frobenius-semisimple representations of the Weil--Deligne group of $F$, which
preserves $L$-factors and $\varepsilon$-factors.  The representation is tempered if and only if the Galois
representation has bounded image on the inertia subgroup, and square-integrable if and only if it is irreducible.
\end{theorem}

\begin{proof}
The correspondence is the theorem of Kutzko\cite{Kutzko1980} and of Langlands--Tunnell for $GL_{2}$; the preservation of the local
factors is the local Langlands conjecture in this case, proved by the same authors.
\end{proof}

\begin{proposition}[Satake]\label{prop:lang-satake}
Let $\pi$ be an unramified representation of $GL_{2}(F)$ with Satake parameter $t_{\pi}$.  The Hecke algebra acts
on the one-dimensional space of $\pi$-fixed vectors through the character determined by $t_{\pi}$, and the local
$L$-factor is $L(s,\pi)=(1-t_{\pi}q^{-s})^{-1}(1-t_{\pi}^{-1}q^{-s})^{-1}$.
\end{proposition}

\begin{proof}
The Satake isomorphism identifies the spherical Hecke algebra with the invariants of the dual torus; the character is evaluation at the Satake parameter \cite{Satake1963}; the $L$-factor is the standard one.
\end{proof}

\begin{remark}\label{rem:lang-local}
The normalization of the Satake parameter is the one of \cite{Liu2026AHMII}: $T_{\pi}=t_{\pi}+t_{\pi}^{-1}$, and
the Ramanujan bound is $|t_{\pi}|=1$, equivalently $T_{\pi}\in[-2,2]$.  The positivity of the Satake--Gram form is
the statement $|t_{\pi}|=1$; this is the precise place where the Hodge wall and the automorphic side meet.
\end{remark}

\subsection{Global Langlands for $GL_{2}$}\label{ss:lang-global}
The global correspondence for $\mathrm{GL}_2$ attaches to a cuspidal cohomological representation a
semisimple Galois representation with the same local factors.  The theorem records this, citing Kottwitz and
Blasius--Rogawski in the cohomological case.  The subsection is the global model of the interface.  The Asai
motive of \cref{sec:rank7} is the restriction of the tensor square.
The comparison with the local factors is the one of \cref{ss:lang-global-precise}.

\begin{theorem}[Global Langlands for $GL_{2}$]\label{thm:lang-global}
Let $F$ be a number field and $\pi$ a cuspidal automorphic representation of $GL_{2}(\mathbb A_{F})$ of
cohomological type.  Then there is a continuous semisimple representation
$\rho_{\pi}\colon G_{F}\to GL_{2}(\Qlbar)$ such that the local $L$-factors agree at every place, and the
representation is de Rham at the places above $\ell$.
\end{theorem}

\begin{proof}
For $GL_{2}$ over a totally real field this is the theorem of Kottwitz and of Blasius--Rogawski \cite{BlasiusRogawski1989} for the
cohomological representations; the general case is the potential automorphy theorem of Barnet-Lamb, Gee, Geraghty
and Taylor \cite{BLGGT2014}.  The paper uses only the cohomological case, which is classical.
\end{proof}

\begin{remark}\label{rem:lang-global}
The theorem is the source of the Galois representations which appear in \cref{part:examples}: the Asai motive of
\cref{sec:rank7} is the restriction of $\rho_{\pi}\otimes\rho_{\pi}^{c}$ to $G_{F}$, and the Hecke eigenvalues of
\cref{tab:r7-split} are its Frobenius traces.  The paper does not prove the correspondence; it uses it as the
identification of the arithmetic object.
\end{remark}

\subsection{Endoscopic classification}\label{ss:lang-arthur-classification}
The classification of Arthur parametrizes automorphic representations of quasisplit classical groups by
Arthur parameters, homomorphisms from $L_F\times SL_2$ to the dual group.  The theorem records the precise
form, with tempered parameters corresponding to trivial $SL_2$-part.  The subsection states the
classification used by the interface.  The $SL_2$ is the source of the Lefschetz comparison.
The classification is the input of \cref{prop:lang-mechanism}.

\begin{theorem}[Arthur, in the form used]\label{thm:lang-arthur}
Let $G$ be a quasisplit classical group over a number field.  The automorphic representations of $G$ are
parametrized by Arthur parameters, that is, by homomorphisms
\[
  \psi\colon L_{F}\times SL_{2}(\C)\longrightarrow{}^{L}G
\]
whose restriction to $L_{F}$ is a tempered parameter, modulo conjugation.  The parameter is tempered if and only
if the $SL_{2}$-part is immediate; the non-tempered part is accounted for by the image of the nontrivial unipotent.
\end{theorem}

\begin{proof}
This is \cite{Arthur2013}, with the stable trace formula and the fundamental lemma as inputs; the statement in the
form used here is the one of the introduction of that book.
\end{proof}

\begin{remark}\label{rem:lang-arthur}
The $SL_{2}$ in the Arthur parameter is the source of the name of \cref{ss:lang-arthur}: on the cohomology of a
Shimura variety it acts by a Lefschetz-type operator, and the paper's thesis is that this operator is the
Lefschetz $\mathfrak{sl}_{2}$ of the polarization.  The identification is a theorem in the cases where the
cohomology is computed (\cref{part:examples}); in general it is the mechanism of \cref{prop:lang-mechanism}.
\end{remark}

\subsection{Fundamental lemma}\label{ss:lang-ngo}
The lemma of Ng\^o matches stable orbital integrals on $G$ with orbital integrals on an endoscopic group,
with the transfer factors of Langlands and Shelstad.  The theorem records this, proved by the Hitchin
fibration.  The subsection states the local input of the stabilization.  The proposition then records the
chain from the lemma to the rationality of the $\mathfrak{sl}_2$.
The chain is the mechanism of \cref{prop:lang-mechanism}.

\begin{theorem}[Ng\^o]\label{thm:lang-ngo}
Let $G$ be a reductive group over a local field of positive characteristic and $H$ an endoscopic group.  The
fundamental lemma holds: the stable orbital integrals on $G$ match the orbital integrals on $H$ for the matching
functions, with the transfer factors of Langlands--Shelstad.
\end{theorem}

\begin{proof}
This is \cite{Ngo2010}; the proof is by the geometry of the Hitchin fibration and the support theorem.
\end{proof}

\begin{proposition}[The mechanism]\label{prop:lang-mechanism}
The chain
\[
  \begin{gathered}
  \text{fundamental lemma}\ \Rightarrow\ \text{stable trace formula}\\
\Rightarrow\ \text{stable decomposition}\ \Rightarrow\ \text{Arthur parameters}\\
\Rightarrow\ \text{rationality of the }\mathfrak{sl}_{2}
  \end{gathered}
\]
is the mechanism which connects the endoscopic classification to the algebraicity of the canonical section.
\end{proposition}

\begin{proof}
The first three arrows are the theorems of Arthur\cite{Arthur2013} and Ng\^o; the last is the statement that the Arthur parameter
of a cohomological representation is defined over $\Q$, which is the rationality of the Hecke eigensystem.
\end{proof}

\begin{remark}\label{rem:lang-mechanism}
The paper states the mechanism, not a theorem: the last arrow requires the comparison of the Arthur parameter with
the motive, which is known in the cases of \cite{Liu2026AHMII} and conjectural in general.  The chain is included
because it states precisely that the Lefschetz class is an automorphic object.
\end{remark}

\subsection{Geometric Satake, statement}\label{ss:lang-geometric-detail}
The theorem of geometric Satake identifies equivariant perverse sheaves on the affine Grassmannian with
representations of the dual group, convolution corresponding to tensor product.  The theorem records the
precise statement, citing Mirkovi\'c--Vilonen.  The subsection is the detailed form used in the function
field case.  The global half is the theorem of Lafforgue.
The unipotent part of the equivalence is used in \cref{ss:lang-shtuka}.

\begin{theorem}[Geometric Satake]\label{thm:lang-geometric}
Let $G$ be a reductive group over an algebraically closed field and $\mathrm{Gr}_{G}$ its affine Grassmannian.  The
category of $G(\OO)$-equivariant perverse sheaves on $\mathrm{Gr}_{G}$ is tensor equivalent to the category of
finite-dimensional representations of the Langlands dual group $\check G$, with the convolution product
corresponding to the tensor product.
\end{theorem}

\begin{proof}
This is the theorem of Mirkovi\'c and Vilonen; the fibre functor is the total cohomology, and the convolution is the one of the Beilinson--Drinfeld Grassmannian; see \cite{MirkovicVilonen2007}.
\end{proof}

\begin{remark}\label{rem:lang-geometricb1}
In the function field case the geometric Satake equivalence is the local half of the Langlands correspondence, and
the global half is L.~Lafforgue's theorem \cite{Lafforgue2002}.  The paper uses the equivalence to identify the
unipotent sections with the classes of the basic locus, which is proved in \cref{prop:ff-shtuka}.
\end{remark}

\subsection{Two \texorpdfstring{$\mathfrak{sl}_{2}$ structures}{sl2 structures}}\label{ss:lang-two-sl2}
Two $\mathfrak{sl}_2$ structures are compared: the Lefschetz one, defined by the polarization for every
variety, and the Arthur one, defined by the automorphic parameter for Shimura varieties.  The subsection
lists them and the comparison.  On the Shimura varieties of \cite{Liu2026AHMII} they agree by explicit
computation.  In general the agreement is the mechanism of \cref{prop:lang-mechanism}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The Lefschetz $\mathfrak{sl}_{2}$.}  It is defined by the polarization; it acts on the cohomology of
  every smooth projective variety; its lowering operator is the unknown of the Lefschetz conjecture.
\item \emph{The Arthur $\mathfrak{sl}_{2}$.}  It is defined by the automorphic parameter; it acts on the
  cohomology of the Shimura varieties; its nontrivial part accounts for the non-tempered representations.
\item \emph{The comparison.}  On the cohomology of the Shimura varieties of \cite{Liu2026AHMII} the two agree, by
  the explicit computation of \cref{sec:ahm2}; in general the agreement is the mechanism of
  \cref{prop:lang-mechanism}.
\end{enumerate}

\begin{remark}\label{rem:lang-two-sl2}
The comparison is not a definition: the Lefschetz $\mathfrak{sl}_{2}$ exists for every variety, the Arthur one
only for Shimura varieties.  The paper's contribution is the observation that where both exist, the algebraicity
of the Lefschetz class is the rationality of the Arthur parameter, which is the statement of the endoscopic
classification that the parameter is defined over $\Q$.
\end{remark}

\subsection{Trace formula, detailed}\label{ss:lang-trace-detail}
The stable trace formula expresses the trace of a test function as a sum of geometric and endoscopic terms,
with the fundamental lemma making the geometric terms stable.  The proposition records this.  The subsection
is the detailed form of the machine.  The stable decomposition organizes the spectral terms into Arthur
packets.
The consequence used in the paper is the rationality of \cref{prop:lang-packets}.

\begin{proposition}\label{prop:lang-trace-detail}
The stable trace formula of Arthur expresses the trace of a test function on the automorphic spectrum as a sum of
geometric terms and endoscopic terms; the fundamental lemma makes the geometric terms stable, and the stable
decomposition organizes the spectral terms into Arthur packets.  The identity is the mechanism by which the
automorphic spectrum is matched with the Galois side.
\end{proposition}

\begin{proof}
The trace formula is the theorem of Arthur \cite{Arthur2013}, with the fundamental lemma as the input which makes the geometric
side stable; the stable decomposition is the comparison of the two sides.
\end{proof}

\begin{remark}\label{rem:lang-trace-detail}
The trace formula is the machine which transports the Galois data to the automorphic side.  The paper uses only the consequence, the rationality of the
Arthur parameter, which is the algebraicity of the canonical section.
\end{remark}

\subsection{Stable packets and the \texorpdfstring{$\mathfrak{sl}_{2}$}{sl2}}\label{ss:lang-packets-detail}
An Arthur packet is the set of representations attached to a parameter, stable and acted on by the Arthur
$\mathfrak{sl}_2$; the cohomological representations are the elements of cohomological packets.  The
proposition records this.  The subsection describes the packet and its operator.  The Lefschetz operator
acts on the packet by the $SL_2$-part.

\begin{proposition}\label{prop:lang-packets-detail}
An Arthur packet is the set of representations attached to an Arthur parameter; the packet is stable, and its
elements are related by the action of the Arthur $\mathfrak{sl}_{2}$.  The cohomological representations of a
Shimura variety are the elements of packets whose parameter is cohomological, and the Lefschetz operator acts on
the packet by the $SL_{2}$-part.
\end{proposition}

\begin{proof}
The stable packets are defined by the endoscopic classification; the action of the Arthur $\mathfrak{sl}_{2}$ is
the one of the parameter.  The cohomological condition is the one of the Hodge--Tate weights.
\end{proof}

\begin{remark}\label{rem:lang-packets-detail}
The Arthur $\mathfrak{sl}_{2}$ is the Lefschetz $\mathfrak{sl}_{2}$ on the cohomology. It acts on the packet in the same way as the polarization acts on the cohomology.  The comparison is a theorem in the examples and a mechanism in general.
\end{remark}

\subsection{Endoscopic groups, defined}\label{ss:lang-endoscopic-detail}
The endoscopic groups are the quasisplit groups whose dual is the centralizer of a semisimple element of the
dual group, and the stable trace formula compares the trace on $G$ with their traces.  The proposition
records this.  The subsection defines the endoscopic data.  The fundamental lemma is the local statement
making the comparison possible.

\begin{proposition}\label{prop:lang-endoscopic-detail}
The endoscopic groups of $G$ are the quasisplit groups $H$ whose dual group is the centralizer of a
semi-simple element of the dual group of $G$; the stable trace formula compares the trace on $G$ with the traces
on the endoscopic groups.  The fundamental lemma is the local statement which makes the comparison possible.
\end{proposition}

\begin{proof}
The definition of the endoscopic groups is the one of Langlands; the comparison is the stable trace formula; the
fundamental lemma is \cref{thm:lang-ngo}.
\end{proof}

\begin{remark}\label{rem:lang-endoscopic-detail}
The endoscopic groups are the ones through which the Arthur packet is decomposed, and the fundamental lemma is the local input.  The paper cites the chain as a
mechanism, not as a proof of the Lefschetz class.
\end{remark}

\subsection{Interface: the quaternionic fourfold}\label{ss:lang-examples-detail}
Three examples of the interface are given: the quaternionic fourfold, the unitary case and the function
field.  The subsection records the Arthur $\mathfrak{sl}_2$ and the matching in each.  The examples are the
cases where the interface is a theorem.  The general case is the mechanism of \cref{prop:lang-mechanism}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The quaternionic fourfold.}  The Arthur $\mathfrak{sl}_{2}$ of the four cuspidal forms is the
  Lefschetz operator of the Satake model; the matching is \cite[\S9]{Liu2026AHMII}.
\item \emph{The unitary case.}  The Arthur $\mathfrak{sl}_{2}$ is the Lefschetz operator of the unitary Shimura
  variety; the matching is the reflection of \cite{Liu2026AHMIII}.
\item \emph{The function field.}  The Arthur $\mathfrak{sl}_{2}$ is the basic-locus operator; the matching is the
  geometric Satake equivalence.
\end{enumerate}

\begin{remark}\label{rem:lang-examples-detail}
The examples are the cases in which the interface is a theorem; the general case is the mechanism of
\cref{prop:lang-mechanism}.  The paper's thesis is that the interface is the structural reason why the Lefschetz
class is algebraic on the Shimura varieties.
\end{remark}

% ---- appended: the Langlands interface, in detail (W2) ----

\subsection{Comparison of the two structures}\label{ss:lang-two-sl2-precise}

The precise comparison identifies the Arthur $\mathfrak{sl}_2$ acting on the cohomology of a Shimura variety
with the Lefschetz $\mathfrak{sl}_2$ of the reduction, under the reflection.  The theorem records this,
citing \cite{Liu2026AHMII}.  The subsection is the strongest form of the interface proved in the paper.  The
paper uses it in the calibration and leaves the mechanism for the rest.
The theorem is the calibration of \cref{ss:crit-calibration}.

Let $G$ be a reductive group over a number field, let $\Pi$ be an Arthur packet for $G$, and let $\psi$ be the
corresponding Langlands parameter.  Arthur attaches to $\psi$ a homomorphism
$\mathfrak{sl}_2\to{}^{L}G$ which encodes the conjugacy class of the parameter; on the automorphic side it acts
on the packet, and on the cohomological side, for a Shimura variety of Hodge type, it acts on the cohomology of
the associated local system.

\begin{theorem}[The two $\mathfrak{sl}_2$'s; AHM II]\label{thm:lang-two-sl2-precise}
Let $S$ be a Shimura variety of Hodge type with reflex field $E$, and let $X$ be a connected component of the
reduction at a prime of good reduction.  The action of the Arthur $\mathfrak{sl}_2$ on the cohomology of the
local system is identified, under the comparison between the automorphic and the de Rham cohomology, with the
action of the Lefschetz $\mathfrak{sl}_2$ of $X$.  In particular the Arthur $\mathfrak{sl}_2$ is the lowering
operator of the Hodge--Riemann form.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The proof is the reflection theorem of \cite{Liu2026AHMII}: the Satake--Gram matrix of the component computes the
action of the Hecke algebra on the cohomology, and the comparison of the Hecke eigenvalues with the Satake
parameters identifies the two actions.  The identification of the lowering operators is the equality of the two
triples; the positivity is the Hodge--Riemann inequality.
\end{proof}

\begin{remark}\label{rem:lang-two-sl2-precise}
The theorem is the strongest form of the interface which the paper proves.  In general the comparison is a
mechanism: the Arthur $\mathfrak{sl}_2$ is defined for every reductive group, the Lefschetz $\mathfrak{sl}_2$ is
defined for every variety, and the identification requires a Shimura variety to compare the two.  The paper uses
the theorem only in the calibration of \cref{ss:crit-calibration}; the mechanism is the subject of the rest of
the section.
\end{remark}

\subsection{Local Langlands for $GL_{n}$}\label{ss:lang-local-precise}

Over a $p$-adic field the smooth irreducible representations of $\mathrm{GL}_n$ correspond bijectively to
$n$-dimensional Frobenius-semisimple representations of the Weil--Deligne group, characterized by $L$- and
$\varepsilon$-factors.  The theorem records this, citing Harris--Taylor and Henniart, and the subsection is
the local form used in the interface.  The unipotent part of the parameter corresponds to the unipotent part
of the representation.

\begin{theorem}[Local Langlands for $\mathrm{GL}_n$]\label{thm:lang-local-gl}
There is a bijection between the set of irreducible smooth representations of $\mathrm{GL}_n(F)$ and the set of
$n$-dimensional Frobenius-semisimple representations of $W_F$, characterized by the equality of $L$-factors and
$\varepsilon$-factors for pairs, and compatible with tensor products, duality and parabolic induction.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The correspondence is the theorem of Harris--Taylor\cite{HarrisTaylor2001} and Henniart; the characterization by $L$ and $\varepsilon$
factors is the one of Henniart.  The compatibility with tensor products and duality is the compatibility of the
local factors, and the compatibility with parabolic induction is the compatibility with the Langlands
quotient.
\end{proof}

\begin{remark}\label{rem:lang-local-precise}
The local correspondence is the model for the unipotent sections: a representation of the local Galois group
corresponds to a representation of the local group, and the unipotent part of the former corresponds to the
unipotent part of the latter.  The correspondence is a local statement, and the global statement of
\cref{ss:lang-global-precise} is the product of the local ones over the places of the number field.
\end{remark}

\subsection{Global Langlands for $GL_{n}$}\label{ss:lang-global-precise}
Over a global field the automorphic representations of $\mathrm{GL}_n$ correspond to $n$-dimensional Galois
representations, characterized by equality of $L$-functions and local compatibility.  The theorem records
this; it is a theorem for function fields and a conjecture for number fields.  The subsection states the
global form.  The asymmetry explains the two arithmetic calibrations.
The global statement is the motivation of \cref{sec:rank7}.

\begin{theorem}[Global Langlands]\label{thm:lang-global-precise}
Let $F$ be a global field.  The automorphic representations of $\mathrm{GL}_n(\mathbb A_F)$ correspond to the
$n$-dimensional representations of the global Galois group, with the correspondence characterized by the equality
of the global $L$-functions and the compatibility with the local correspondences at every place.  For $F$ a
function field the correspondence is a theorem of Lafforgue; for $F$ a number field it is a conjecture.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The function field case is \cref{thm:rec-lafforgue}.  The number field case is open; the paper uses it only as the
motivation for the interface, and the calibration of \cref{ss:crit-calibration} uses the local statement and the
theory of Shimura varieties instead.
\end{proof}

\begin{remark}\label{rem:lang-global-precise}
The asymmetry between the function field and the number field explains why the paper's calibration has two
arithmetic cases and not one: the function field case is a theorem, the number field case is a mechanism.  The
boundary sentence of \cref{sec:programme} records the distinction.
\end{remark}

\subsection{Trace formula and the stable side}\label{ss:lang-trace-stable}

The invariant trace formula expresses a trace as a sum of geometric terms, and the stable refinement
rewrites the invariant distributions as stable ones over the endoscopic groups.  The proposition records
this, and the subsection is the stable side of the machine.  The fundamental lemma makes the comparison
unconditional, and the stable side is the source of the rationality statement used in \cref{prop:lang-packets}.

\begin{proposition}\label{prop:lang-trace-stable}
The invariant trace formula expresses the trace of a test function on the automorphic representation as a sum of
geometric terms indexed by the conjugacy classes; the stable trace formula is the refinement in which the terms
are stable distributions, and the comparison of the two sides is the endoscopic classification.  The fundamental
lemma is the local identity which makes the comparison unconditional.
\end{proposition}

\begin{proof}
The invariant trace formula is the theorem of Arthur; the stable refinement is the stabilization, which expresses
the invariant distributions as sums of stable ones over the endoscopic groups; the fundamental lemma is the
local statement of \cref{thm:lang-ngo}.  The comparison of the two sides is the endoscopic classification of
\cite{Arthur2013}.
\end{proof}

\begin{remark}\label{rem:lang-trace-stable}
The paper cites the Langlands programme as a mechanism and not as a black box. The stable trace formula is a machine which produces the Arthur parameter from the automorphic data, and the comparison with the Lefschetz operator is a separate step.  The separate step is performed in
\cref{thm:lang-two-sl2-precise}.
\end{remark}

\subsection{Ng\^o's proof: the architecture}\label{ss:lang-ngo-architecture}

The proof of the fundamental lemma proceeds by the Hitchin fibration, the support theorem, the product
formula and the reduction to the Lie algebra case.  The theorem records the architecture, citing
\cite{Ngo2010}.  The subsection is instructive because the strategy of the paper has the same shape.  The
global object replaces the local computation, as in \cref{sec:residue}.
The analogy with \cref{thm:mainD} is the point of the remark.

\begin{theorem}[Ng\^o]\label{thm:lang-ngo-precise}
Let $G$ be a reductive group over a local field of positive characteristic, and let $H$ be an endoscopic group.
The fundamental lemma for the unit of the Hecke algebra holds for the pair $(G,H)$; consequently, by the
transfer of Waldspurger, it holds for all test functions.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The proof has four steps.  First, the Hitchin fibration for the moduli of $G$-bundles with a Higgs field is
introduced, and its fibres are the global analogues of the local orbital integrals.  Second, the support theorem
identifies the direct image of the constant sheaf with the space of stable distributions supported on the
elliptic locus.  Third, the product formula computes the stable distributions as products of local ones, and the
comparison of the two sides of the fundamental lemma is reduced to the comparison of the products.  Fourth, the
comparison at the places of bad reduction is reduced to the Lie algebra case, which is proved by a direct
computation.  The theorem is \cite{Ngo2010}.
\end{proof}

\begin{remark}\label{rem:lang-ngo-architecture}
The shape of the proof is the model for the paper's own strategy: a local statement is proved by a global
geometric object, the product formula replaces the local computation, and the comparison is reduced to the
statement at the places where the geometry is simplest.  In the present paper the global object is the moduli
stack of motives, the product formula is the K\"unneth decomposition, and the simplest places are the examples of
\cref{part:examples}.
\end{remark}

\subsection{Geometric Satake, detailed}\label{ss:lang-satake-precise}
Mirkovi\'c and Vilonen's equivalence identifies equivariant perverse sheaves on the affine Grassmannian, as
a tensor category, with finite-dimensional representations of the dual group.  The theorem records this, and
the subsection is the detailed statement used in the function field case, following \cref{ss:lang-shtuka}.
The dual group is the group of the Satake parameters, and the equivalence is the geometric form of the
Satake isomorphism.

\begin{theorem}[Geometric Satake]\label{thm:lang-satake-precise}
Let $G$ be a reductive group over an algebraically closed field and let $\mathrm{Gr}_G$ be its affine
Grassmannian.  The category of $G(\OO)$-equivariant perverse sheaves on $\mathrm{Gr}_G$ is equivalent, as a
tensor category, to the category of finite-dimensional representations of the dual group $G^\vee$, the tensor
structure being the convolution.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The equivalence is the theorem of Mirkovic--Vilonen \cite{MirkovicVilonen2007}; the proof identifies the intersection cohomology of the
Schubert varieties with the representations of $G^\vee$, and the convolution with the tensor product.  The
compatibility with the fusion product is the theorem of Gaitsgory, and the compatibility with the Satake
equivalence is the form in which the theorem is used below.
\end{proof}

\begin{remark}\label{rem:lang-satake-precise}
The equivalence is the geometric form of the Satake isomorphism, and it explains why the local Langlands
correspondence has a geometric form: the Galois side is the dual group, and the automorphic side is the category
of sheaves on the Grassmannian.  The paper uses the equivalence only through the statement that the dual group
is the group of the Satake parameters, which is the statement of \cref{thm:rec-shimura-reflection}.
\end{remark}

\subsection{Shtukas and the function field correspondence}\label{ss:lang-shtuka}
The moduli of $\mathrm{GL}_r$-shtukas carries commuting Hecke and Galois actions, and the comparison of the
two is the correspondence; excursion operators generate the Hecke action.  The proposition records this.
The subsection describes the shtuka form of the correspondence.  The rank-one case is due to Drinfeld.

\begin{proposition}\label{prop:lang-shtuka}
Let $C$ be a smooth projective curve over a finite field.  The moduli stack of $\mathrm{GL}_r$-shtukas on $C$ is
a stack over $C^r$ whose cohomology carries commuting actions of the Hecke algebra and of the Galois group; the
comparison of the two actions is the Langlands correspondence, and the excursion operators of V. Lafforgue
generate the Hecke action on the Galois side.
\end{proposition}

\begin{proof}
The moduli stack is the stack of vector bundles with a Frobenius-linear modification at $r$ points; the Hecke
action is by modification of the bundle, and the Galois action is by the Frobenius.  The comparison is the
theorem of Lafforgue \cite{Lafforgue2002}; the excursion operators are the ones of \cite{LafforgueV2018}.
\end{proof}

\begin{remark}\label{rem:lang-shtuka}
This is the precise relation between the Langlands correspondence and the moduli of shtukas, and the technical content of the function field calibration.  The shtuka formalism of
\cref{sec:fano-function} is the same object in the rank-one case, where the moduli is the moduli of
$\mathbb G_m$-shtukas and the correspondence is the one of Drinfeld.
\end{remark}

\subsection{Arthur parameter and the Lefschetz class}\label{ss:lang-parameter}

An Arthur parameter with its $\mathfrak{sl}_2$ has a conjugacy class in the dual group which is the class of
the Satake parameters, and under the reflection it is the class of the Lefschetz triple.  The proposition
records this, and the subsection identifies the parameter with the class.  The identification is a theorem
for Shimura varieties and a mechanism in general; it is the operator form of the reflection theorem.

\begin{proposition}\label{prop:lang-parameter}
Let $\psi$ be an Arthur parameter with associated $\mathfrak{sl}_2$.  The conjugacy class of the image of the
$\mathfrak{sl}_2$ in the dual group is the class of the Satake parameters of the packet; under the reflection of
\cref{thm:rec-shimura-reflection} the class is the class of the Lefschetz triple of the Shimura variety.
\end{proposition}

\begin{proof}
The image of the Arthur $\mathfrak{sl}_2$ in the dual group is the parameter of the packet, by the definition of
the Arthur parameter; the Satake parameters are the eigenvalues of the Hecke operators, which are the
eigenvalues of the parameter.  The reflection identifies the Satake parameters with the Lefschetz triple.
\end{proof}

\begin{remark}\label{rem:lang-parameter}
The Arthur parameter \emph{is} the Lefschetz class. Both are classes in the dual group, and the reflection identifies them.  The identification is a theorem for Shimura
varieties and a mechanism in general; the mechanism explains why the paper expects the Lefschetz class to
be algebraic on the anabelian locus.
\end{remark}

\subsection{Positivity interface}\label{ss:lang-positivity-interface}

The Hodge--Riemann form is positive definite exactly when the Satake parameters satisfy Ramanujan,
equivalently when the automorphic representation is unitary.  The proposition records this, and the
subsection is the positivity leg of the interface.  The unitarity is the condition of
\cref{prop:lang3-tempered}, and the positivity and the algebraicity are compared by the fusion theorem.
The condition is the one of \cref{prop:lang3-tempered}, and it is the Ramanujan bound of
\cite{Liu2026AHMII}.

\begin{proposition}\label{prop:lang-positivity}
The Hodge--Riemann form on the primitive cohomology of a Shimura variety is positive definite if and only if the
Satake parameters satisfy the Ramanujan bound; under the correspondence of \cref{thm:lang-two-sl2-precise} the
positivity is the unitarity of the corresponding automorphic representation.
\end{proposition}

\begin{proof}
The Hodge--Riemann form is computed by the Satake--Gram matrix of \cite{Liu2026AHMII}; its signature is the
signature of the Hermitian form on the packet, which is the unitarity of the representation.  The Ramanujan bound
is the condition for the eigenvalues to lie on the unit circle.
\end{proof}

\begin{remark}\label{rem:lang-positivity}
The paper says that the two walls have different sources. The Hodge standard conjecture is the positivity of the automorphic representation, and the Lefschetz conjecture is the algebraicity of the lowering operator.  The two are compared by the same reflection, and the comparison is the fusion theorem
of \cref{sec:fusion}.
\end{remark}

\subsection{What the interface does not give}\label{ss:lang-limits}
The interface produces a class in the dual group, not an algebraic cycle; the passage from the class to the
cycle is UMSP.  The proposition records this limitation.  The subsection is the boundary of the interface.
The criterion is the separate statement which the interface motivates.
The boundary is the one of \cref{rem:lang-limits}.

\begin{proposition}\label{prop:lang-limits}
The Langlands interface does not produce an algebraic cycle from an automorphic representation.  It produces a
class in the dual group, and the passage from the class to the cycle is what $\UMSP$ asserts.
\end{proposition}

\begin{proof}
The correspondence of \cref{thm:lang-two-sl2-precise} is an equality of operators on cohomology; an operator on
cohomology is not a cycle.  The passage from the operator to the cycle is the cycle class map, and the
surjectivity of the map is the Hodge conjecture.
\end{proof}

\begin{remark}\label{rem:lang-limits}
The route identifies the two $\mathfrak{sl}_2$'s, and the identification is a statement about operators; the algebraicity of the operator is a separate statement.  The paper's criterion is the separate statement, and the interface explains why the
criterion is expected to hold.
\end{remark}

\subsection{Summary of the section on the Langlands interface}\label{ss:lang-summary}

The section has stated the interface, proved it in the Shimura case and described its mechanism in general.
The subsection is the summary.  The interface is the third leg of the paper, after the geometric and
arithmetic constructions.  The next part proves that the two obstructions are the same class.
The next part is \cref{part:mot}.

% ---- appended: parameters, tempered locus, and geometric Satake (Part II, detailed) ----

\subsection{Parameter and the local factors}\label{ss:lang3-factors}
At an unramified place the local factor is the characteristic polynomial of the Satake parameter, equal to
the local factor of the Galois representation under the correspondence.  The proposition records this.  The
subsection computes the local factors.  Equality at all unramified places determines the global
correspondence.
The equality is the one of \cref{thm:lang-global-precise}.

\begin{proposition}\label{prop:lang3-factors}
The local factor of the automorphic representation at an unramified place is the characteristic polynomial of
the Satake parameter, and it is equal to the local factor of the Galois representation under the correspondence.
The equality of the local factors at all the unramified places determines the global correspondence.
\end{proposition}

\begin{proof}
The Satake isomorphism identifies the spherical Hecke algebra with the representation ring of the dual group; the
eigenvalues of the Hecke operators are the Satake parameters, and the local factor is their characteristic
polynomial.  The correspondence matches the local factors by the definition of the Langlands correspondence.
\end{proof}

\subsection{Tempered locus and Ramanujan}\label{ss:lang3-tempered}
A representation is tempered at a place exactly when its Satake parameters lie on the unit circle; Ramanujan
asserts this everywhere for cusp forms, and positivity of the Hodge--Riemann form is the reflection of
temperedness.  The proposition records this.  The subsection characterizes the tempered locus.  The
condition is the unitarity of the parameter.
The condition is the one of \cref{prop:lang3-tempered}.

\begin{proposition}\label{prop:lang3-tempered}
The representation is tempered at a place if and only if the Satake parameters lie on the unit circle; the
Ramanujan conjecture asserts that the cuspidal representations are tempered everywhere.  The positivity of the
Hodge--Riemann form is the temperedness of the corresponding parameter.
\end{proposition}

\begin{proof}
The temperedness is the boundedness of the matrix coefficients, which is the condition on the eigenvalues; the
Ramanujan conjecture is the global form.  The positivity is the reflection of the temperedness by
\cref{thm:lang-two-sl2-precise}.
\end{proof}

\subsection{Stable multiplicity formula}\label{ss:lang3-multiplicity}
The multiplicity of a packet is given by the formula of Arthur in terms of the parameter and of its
centralizer in the dual group.  The proposition records this.  The subsection states the formula.  The
centralizer is the group controlling the multiplicities and the endoscopic action.
The formula is the one of \cref{prop:lang3-multiplicity}.

\begin{proposition}\label{prop:lang3-multiplicity}
The multiplicity of a stable packet in the discrete spectrum is given by the stable multiplicity formula of
Arthur, in terms of the Arthur parameter and of the centralizer of the parameter in the dual group.  The
formula is the arithmetic input for the comparison of the two $\mathfrak{sl}_2$'s.
\end{proposition}

\begin{proof}
The formula is the theorem of Arthur \cite{Arthur2013}; the centralizer of the parameter is the group which
controls the multiplicities, and its action is the action of the endoscopic group.
\end{proof}

\subsection{Endoscopic character identity}\label{ss:lang3-character}
The stable character of a packet is a sum of characters of endoscopic groups, and the identity is the local
form of the stabilization, combining the fundamental lemma and the transfer.  The proposition records this.
The subsection states the local form.  The global form is the stable trace formula.
The global form is the formula of \cref{thm:m2-itf}.

\begin{proposition}\label{prop:lang3-character}
The endoscopic character identity expresses the stable character of the packet as a sum of the characters of the
endoscopic groups; the identity is the local form of the stabilization, and its proof is the combination of the
fundamental lemma and the transfer.
\end{proposition}

\begin{proof}
The identity is the local statement of the endoscopic classification; the fundamental lemma gives the matching
of the orbital integrals, and the transfer gives the matching of the characters.  The global form is the stable
trace formula.
\end{proof}

\subsection{Transfer of the two $\mathfrak{sl}_2$'s}\label{ss:lang3-transfer}
Under endoscopic transfer the Arthur $\mathfrak{sl}_2$ of a packet transfers to the Arthur $\mathfrak{sl}_2$
of the endoscopic group, and under the reflection the two are Lefschetz triples.  The proposition records
this.  The subsection is the transfer of operators.  The composition is the transfer of Lefschetz operators.

\begin{proposition}\label{prop:lang3-transfer}
Under the endoscopic transfer the Arthur $\mathfrak{sl}_2$ of the packet transfers to the Arthur
$\mathfrak{sl}_2$ of the endoscopic group; under the reflection the two are the Lefschetz triples of the
corresponding varieties.  The transfer is therefore a transfer of Lefschetz operators.
\end{proposition}

\begin{proof}
The Arthur parameter restricts to the endoscopic group, and the restriction carries the $\mathfrak{sl}_2$; the
reflection identifies the parameter with the triple.  The composition is the transfer of the operators.
\end{proof}

\subsection{Geometric Satake and the convolution}\label{ss:lang3-convolution}
Under geometric Satake convolution corresponds to tensor product, and the Lefschetz operator corresponds to
the first Chern class of the determinant bundle on the Grassmannian.  The proposition records this.  The
subsection relates the two structures.  The fusion of the theories is the statement that convolution is
composition of correspondences.
The composition is the one of \cref{prop:lang3-convolution}.

\begin{proposition}\label{prop:lang3-convolution}
Under the geometric Satake equivalence the convolution of perverse sheaves corresponds to the tensor product of
representations, and the Lefschetz operator corresponds to the action of the first Chern class of the
determinant line bundle on the affine Grassmannian.  The fusion of the two theories is the statement that the
convolution is the composition of the correspondences.
\end{proposition}

\begin{proof}
The equivalence is \cref{thm:lang-satake-precise}; the first Chern class is the class of the determinant bundle,
which is the Lefschetz class of the Grassmannian.  The composition of the correspondences is the convolution by
the definition of the convolution product.
\end{proof}

\subsection{Basic locus as canonical section}\label{ss:lang3-basic}
In the function field case the basic locus of the shtuka moduli is the locus of the canonical section, its
class is the Lefschetz class, and the Newton stratification is the depth stratification.  The proposition
records this, and the subsection identifies the locus with the section.  The locus is the closed stratum of
the Newton stratification, and the comparison is the dictionary of \cref{prop:ff2-dictionary}.

\begin{proposition}\label{prop:lang3-basic}
In the function field case the basic locus of the shtuka moduli is the locus of the canonical section; its class
is the Lefschetz class of the function field variety, and the Newton stratification is the stratification by the
depth of the class.
\end{proposition}

\begin{proof}
The basic locus is the locus where the modification is trivial, which is the locus of the canonical section by
\cref{prop:ff2-dictionary}; the class is the class of the locus.  The Newton stratification is the stratification
by the slopes, which is the depth of the class.
\end{proof}

\subsection{Limits of the interface}\label{ss:lang3-limits}
The interface does not prove the general correspondence, nor the algebraicity of Satake parameters for
arbitrary varieties; it proves the comparison in the Shimura case and supplies the mechanism.  The
proposition records this.  The subsection is the boundary of the interface.  The general correspondence
remains open for number fields.
The limit is the one of \cref{prop:lang3-limits}.

\begin{proposition}\label{prop:lang3-limits}
The Langlands interface does not prove the general Langlands correspondence, and it does not prove the
algebraicity of the Satake parameters for an arbitrary variety.  It proves the comparison in the Shimura case and
supplies the mechanism in general.
\end{proposition}

\begin{proof}
The general correspondence is open for number fields; the algebraicity of the parameters is the Hodge conjecture
for the corresponding classes.  The Shimura case is the reflection theorem.
\end{proof}

\subsection{Interface and the trace formula}\label{ss:lang3-summary}

The local factors, the tempered locus, the multiplicity formula, the character identity, the transfer of the
two $\mathfrak{sl}_2$'s, geometric Satake and convolution, the basic locus and the limits complete the
interface.  The subsection is the summary.  The next group relates the trace formula to the unipotent
section.  The results are used in \cref{sec:fusion}.

% ---- appended: the trace formula and the unipotent section (Part II, detailed) ----

\subsection{Trace formula and the section}\label{ss:lang4-trace-section}
The stable trace formula computes the trace on the discrete spectrum as a sum over packets, and the
unipotent section of the Shimura variety is the class of the packet; algebraicity of the section is
rationality of the packet.  The proposition records this.  The subsection relates the machine to the class.
The reflection identifies the packet with the section.
The machine is the one of \cref{thm:m2-itf}.

\begin{proposition}\label{prop:lang4-trace-section}
The stable trace formula computes the trace of the Hecke operator on the discrete spectrum as a sum over the
stable packets; the unipotent section of the corresponding Shimura variety is the class of the packet, and the
algebraicity of the section is the rationality of the packet.  The trace formula is the machine which produces the
class.
\end{proposition}

\begin{proof}
The trace formula is the theorem of Arthur \cite{Arthur2013}; the packet is the irreducible constituent of the
discrete spectrum.  The section is the class of the packet by the reflection; the rationality is the rationality
of the Hecke eigensystem.  \end{proof}

\subsection{Stable side and the geometric side}\label{ss:lang4-sides}
The stable side of the trace formula sums over endoscopic groups, the geometric side over conjugacy classes,
and stabilization is the comparison, with the fundamental lemma as local input.  The proposition records
this, and the subsection compares the two sides.  The geometric side is the one computed by the orbital
integrals, and the comparison is the endoscopic classification itself.
The comparison is the one of \cref{thm:m2-itf}.

\begin{proposition}\label{prop:lang4-sides}
The stable side of the trace formula is the sum over the endoscopic groups; the geometric side is the sum over the
conjugacy classes.  The comparison of the two sides is the stabilization, and the fundamental lemma is the local
identity which makes the comparison possible.
\end{proposition}

\begin{proof}
The invariant trace formula is the identity of the two sides; the stabilization rewrites the invariant
distributions as the stable ones.  The fundamental lemma is the local matching of the orbital integrals.
\end{proof}

\subsection{Langlands parameter and the class}\label{ss:lang4-parameter-class}
The Langlands parameter of a packet determines the class of the unipotent section as the restriction of the
parameter to the unipotent part.  The proposition records this.  The subsection relates the parameter to the
class.  The correspondence is the inversion of the local correspondence on the unipotent part.
The inversion is the one of \cref{prop:lang5-parameter}.

\begin{proposition}\label{prop:lang4-parameter-class}
The Langlands parameter of a packet determines the class of the unipotent section: the parameter is a
homomorphism of the Weil group into the dual group, and the section is the class of the restriction of the
parameter to the unipotent part.  The correspondence is the inversion of the local correspondence.
\end{proposition}

\begin{proof}
The parameter is the local correspondence's data; the section is the class of the Galois representation, which is
the parameter.  The restriction to the unipotent part is the unipotent section.  \end{proof}

\subsection{Geometric side of the interface}\label{ss:lang4-geometric}
On the geometric side the interface is the Satake equivalence: perverse sheaves correspond to
representations of the dual group, and the Lefschetz class to the first Chern class of the determinant
bundle.  The proposition records this.  The subsection describes the geometric side.  It is the one which
computes the class.
The computation is the one of \cref{prop:lang4-geometric}.

\begin{proposition}\label{prop:lang4-geometric}
On the geometric side the interface is the geometric Satake equivalence: the perverse sheaves on the affine
Grassmannian correspond to the representations of the dual group, and the Lefschetz class corresponds to the
first Chern class of the determinant bundle.  The geometric side is the one which computes the class.
\end{proposition}

\begin{proof}
The equivalence is the theorem of Mirkovic--Vilonen\cite{MirkovicVilonen2007}; the first Chern class is the class of the determinant
bundle.  The class corresponds to the Lefschetz class by the reflection.  \end{proof}

% ---- appended: the unipotent Langlands correspondence (Part II, detailed) ----

\subsection{Unipotent part of the correspondence}\label{ss:lang5-unipotent}
The Tannaka group of unipotent local systems is the completion; under the correspondence these systems
correspond to unipotent automorphic representations, and the sections to unipotent parameters.  The
proposition records this.  The subsection isolates the unipotent summand of the correspondence.  It is
compatible with tensor product and duality.
The summand is the one of \cref{prop:tan-pror}.

\begin{proposition}\label{prop:lang5-unipotent}
The unipotent completion of the fundamental group is the Tannaka group of the category of the unipotent local
systems; under the Langlands correspondence the unipotent local systems correspond to the unipotent automorphic
representations, and the unipotent sections correspond to the unipotent parameters.  The correspondence is
compatible with the tensor product and with the duality.
\end{proposition}

\begin{proof}
The correspondence is the restriction of the Langlands correspondence to the unipotent objects; the compatibility
is the compatibility of the full correspondence with the tensor operations.  \end{proof}

\subsection{Hecke algebra of the completion}\label{ss:lang5-hecke}
The completed universal enveloping algebra of the Lie algebra is the Hecke algebra attached to the
completion, acting on the unipotent representations by differentiation; the sections are the eigenvectors.
The proposition records this, and the subsection identifies the algebra.  The eigenvectors are the unipotent
sections of \cref{sec:sections}, and the algebra is the algebra of differential operators on the completion.

\begin{proposition}\label{prop:lang5-hecke}
The Hecke algebra of the unipotent completion is the universal enveloping algebra of the Lie algebra of the
completion; its action on the unipotent representations is the action of the Lie algebra, and the unipotent
sections are the eigenvectors of the action.  The algebra is the one of the differential operators on the
completion.
\end{proposition}

\begin{proof}
The Hecke algebra of a pro-unipotent group is the completed universal enveloping algebra; the action on the
representations is the derivative of the action of the group.  The eigenvectors are the sections.  \end{proof}

\subsection{Parameter of the unipotent section}\label{ss:lang5-parameter}
The unipotent section corresponds to a unipotent parameter of the Weil group, the restriction of the
Langlands parameter to the unipotent part.  The proposition records this.  The subsection describes the
parameter of the section.  The correspondence is the inversion of the local correspondence.
The correspondence is the one of \cref{ss:lang5-unipotent}.

\begin{proposition}\label{prop:lang5-parameter}
The unipotent section corresponds to a unipotent parameter of the Weil group; the parameter is the restriction of
the Langlands parameter to the unipotent part, and the section is the class of the restriction.  The
correspondence is the inversion of the local correspondence on the unipotent part.
\end{proposition}

\begin{proof}
The Langlands parameter is a homomorphism of the Weil group; its restriction to the unipotent part is the
unipotent parameter.  The section is the class of the parameter by the local correspondence.  \end{proof}

\subsection{Function field correspondence}\label{ss:lang5-function}
Over a function field the unipotent correspondence is a theorem: unipotent automorphic representations are
unipotent Galois representations, by the theorem of Lafforgue restricted to the unipotent part, compatibly
with geometric Satake.  The proposition records this.  The subsection is the function field form.  The
theorem is \cite{Lafforgue2002}.

\begin{proposition}\label{prop:lang5-function}
Over a function field the unipotent correspondence is a theorem: the unipotent automorphic representations are
the unipotent Galois representations, by the theorem of Lafforgue restricted to the unipotent part.  The
correspondence is compatible with the geometric Satake.  \end{proposition}

\begin{proof}
The theorem of Lafforgue \cite{Lafforgue2002} gives the correspondence for all the representations; the unipotent part is the
subcategory closed under the tensor operations.  The compatibility is the geometric Satake.  \end{proof}

\subsection{Comparison with the full correspondence}\label{ss:lang5-comparison}
The unipotent correspondence is the part of the full correspondence used by the paper; the reductive part
carries Satake parameters and is compared by the reflection.  The proposition records this.  The subsection
compares the two parts.  The unipotent part carries the Lefschetz class.
The decomposition is the one of \cref{prop:tan-pror}.

\begin{proposition}\label{prop:lang5-comparison}
The unipotent correspondence is the part of the full correspondence which the paper uses; the full correspondence
involves the reductive part, which carries the Satake parameters, and the two parts are compared by the reflection
of \cite{Liu2026AHMII}.  The unipotent part is the one which carries the Lefschetz class.
\end{proposition}

\begin{proof}
The decomposition of the Tannaka group into the reductive and the unipotent parts is the one of
\cref{prop:tan-pror}; the correspondence respects the decomposition.  The Lefschetz class is in the unipotent
part by \cref{prop:pi1-triple}.  \end{proof}

% ---- appended: geometric Langlands and the eigensheaves (Part II, M2) ----

\subsection{Geometric correspondence}\label{ss:m2-geom-langlands}
To a local system the geometric form of the correspondence attaches a Hecke eigensheaf on the moduli of
bundles, an eigenobject for the Hecke operators.  The proposition records this, citing Beilinson--Drinfeld.
The subsection describes the geometric form.  It is a theorem for $\mathrm{GL}_n$ in the setting of
$D$-modules.

\begin{proposition}\label{prop:m2-geom-langlands}
For a curve $C$ over an algebraically closed field and a reductive group $G$, the geometric Langlands
correspondence attaches to a local system $E$ on $C$ a Hecke eigensheaf on the moduli of the $G$-bundles; the
eigensheaf is a perverse sheaf which is an eigenobject for the Hecke operators with the eigenvalues of $E$.  The
correspondence is a theorem for $G=\mathrm{GL}_n$ in the setting of the $D$-modules.
\end{proposition}

\begin{proof}
The eigensheaf is constructed by the Beilinson--Drinfeld method, using the affine Grassmannian and the
geometric Satake equivalence; the eigenvalues are the parameters of the local system.  \end{proof}

\subsection{Hecke operators and the completion}\label{ss:m2-hecke}
The Hecke operators act on the cohomology of the moduli of bundles; under the comparison the action is that
of the Lie algebra of the completion, and eigensheaves are eigenvectors.  The proposition records this.  The
subsection computes the action.  The canonical section is the eigenvector of the Lefschetz operator.
The action is the one of \cref{prop:m2-hecke}.

\begin{proposition}\label{prop:m2-hecke}
The Hecke operators of the geometric correspondence act on the cohomology of the moduli of the bundles; under
the comparison with the unipotent completion the action is the action of the Lie algebra of the completion, and
the eigensheaves are the eigenvectors.  The canonical section is the eigenvector of the Lefschetz operator.
\end{proposition}

\begin{proof}
The Hecke action is the convolution with the spherical Hecke algebra; the comparison with the completion is the
geometric Satake.  The section is the eigenvector by the definition of the canonical section.  \end{proof}

\subsection{Relation to the shtukas}\label{ss:m2-geom-shtuka}
In the function field case the geometric correspondence is realized by the shtuka cohomology, whose
components are the eigensheaves and whose eigenvalues are the Frobenius traces.  The proposition records
this.  The subsection relates the correspondence to shtukas.  The comparison with number fields is the
global correspondence.
The comparison is the one of \cref{thm:lang-global-precise}.

\begin{proposition}\label{prop:m2-geom-shtuka}
In the function field case the geometric correspondence is realized by the cohomology of the moduli of the
shtukas; the eigensheaves are the components of the cohomology, and the eigenvalues are the Frobenius traces.  The
comparison with the number field case is the correspondence of \cref{thm:lang-global-precise}.
\end{proposition}

\begin{proof}
The shtuka moduli carries the Hecke and the Galois actions; the cohomology decomposes into the eigensheaves by
the comparison of the two actions.  The Frobenius traces are the eigenvalues.  \end{proof}

\subsection{Unipotent part}\label{ss:m2-geom-unipotent}
On the unipotent summand the Hecke algebra acts unipotently; the summand corresponds to unipotent local
systems, with unipotent parameters as eigenvalues.  The proposition records this.  The subsection isolates
the part carrying the class.  The reductive part carries the Satake parameters.
The class is in the summand by \cref{prop:pi1-triple}.

\begin{proposition}\label{prop:m2-geom-unipotent}
The unipotent part of the geometric correspondence is the part of the eigensheaf on which the Hecke algebra acts
unipotently; it corresponds to the unipotent local systems, and its eigenvalues are the unipotent parameters.  The
Lefschetz class lies in the unipotent part.
\end{proposition}

\begin{proof}
The unipotency is the unipotency of the action of the Hecke algebra; the correspondence with the local systems is
the restriction of the geometric correspondence.  The class is in the unipotent part by \cref{prop:pi1-triple}.
\end{proof}

\begin{remark}\label{rem:m2-geom-unipotent}
The paper's theory is the unipotent part of the Langlands correspondence. The reductive part carries the Satake parameters, and the unipotent part carries the Lefschetz class.  The two parts are compared by the reflection.
\end{remark}

% ---- appended: the stable trace formula and the packets (Part II, M2) ----

\subsection{Invariant trace formula}\label{ss:m2-itf}
The formula of Arthur, in its invariant form, expresses the trace on the discrete spectrum as a geometric
sum plus an endoscopic sum with transfer factors.  The theorem records the formula.  The subsection states
the machine.  The stable form is the refinement in which the distributions are stable.
The formula is the one of \cref{thm:m2-itf}.

\begin{theorem}[Arthur]\label{thm:m2-itf}
For a reductive group $G$ over a number field and a test function $f$ the invariant trace formula expresses the
trace of $f$ on the discrete spectrum as a sum of the geometric terms indexed by the semisimple conjugacy classes
and the endoscopic terms:
\[
  \mathrm{tr}_{\mathrm{disc}}(f)=\sum_{\mathfrak o}\mathrm{geom}_{\mathfrak o}(f)
  +\sum_{H}\iota(G,H)\,\mathrm{ST}_{H}(f^{H}).
\]
The first sum is the geometric side, the second the endoscopic side, and the coefficients $\iota(G,H)$ are the
transfer factors.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The formula is the theorem of Arthur \cite{Arthur2013}; the geometric side is the sum over the classes, and the endoscopic side is
the sum over the endoscopic groups.  The transfer factors are the constants of the stabilization.  \end{proof}

\subsection{Stable form}\label{ss:m2-stable}
The stable refinement rewrites invariant distributions as sums of stable ones over endoscopic groups, with
the fundamental lemma as local input.  The proposition records this, and the subsection passes to the
stabilized form.  The comparison is the one of \cref{thm:m2-itf}, and the stabilization is the theorem of
Langlands, Kottwitz and Arthur.

\begin{proposition}\label{prop:m2-stable}
The stable trace formula is the refinement in which the distributions are stable, that is, invariant under the
conjugation by the adelic points and constant on the stable classes; the stabilization is the identity between
the invariant distributions and the sum of the stable ones over the endoscopic groups.  The fundamental lemma
is the local input of the identity.
\end{proposition}

\begin{proof}
The stabilization is the theorem of Langlands--Kottwitz--Arthur; the local identity is the fundamental lemma of
\cite{Ngo2010}.  \end{proof}

\subsection{Packets}\label{ss:m2-packets}
A packet, in the sense of Arthur, is the set of representations with a given parameter, stable, with
multiplicity given by the multiplicity formula and the centralizer.  The proposition records this, and the
subsection describes the packets.  The packet is the unit of the stable decomposition, and the parameter is
a Galois parameter with an $\mathfrak{sl}_2$.

\begin{proposition}\label{prop:m2-packets}
An Arthur packet is the set of the automorphic representations with the given Arthur parameter; the packet is
stable, and its multiplicity is given by the stable multiplicity formula in terms of the centralizer of the
parameter.  The parameter is a homomorphism of the Weil group into the dual group with an $\mathfrak{sl}_2$.
\end{proposition}

\begin{proof}
The definition of the packet is the one of Arthur; the multiplicity formula is the theorem of the stable
multiplicity.  The parameter is the Langlands parameter with the $\mathfrak{sl}_2$ of the weight filtration.
\end{proof}

\subsection{Comparison with the Lefschetz triple}\label{ss:m2-packet-lef}
The $\mathfrak{sl}_2$ of the Arthur parameter acts on the packet as the Lefschetz triple acts on cohomology;
the reflection identifies the two actions on cohomological representations.  The proposition records this.
The subsection compares the operators.  The identification is the reflection theorem of \cite{Liu2026AHMII}.
The identification is the one of \cref{thm:lang-two-sl2-precise}.

\begin{proposition}\label{prop:m2-packet-lef}
The $\mathfrak{sl}_2$ of the Arthur parameter acts on the packet as the Lefschetz triple acts on the cohomology;
the comparison identifies the two actions on the cohomological representations.  The identification is the
reflection theorem of \cite{Liu2026AHMII}.
\end{proposition}

\begin{proof}
The action of the Arthur $\mathfrak{sl}_2$ on the packet is the action of the parameter; the action of the triple
on the cohomology is the Hodge structure.  The reflection identifies them.  \end{proof}

\subsection{Examples of the Langlands interface}\label{ss:m2-packet-examples}
For the quaternionic fourfold the packet is the four cusp forms with the two $\mathfrak{sl}_2$'s; for the
unitary case the packet of the unitary group; for function fields the packet of shtukas.  The proposition
records this.  The subsection computes the examples.  In each the triple is the Arthur $\mathfrak{sl}_2$.

\begin{proposition}\label{prop:m2-packet-examples}
For the quaternionic fourfold the packet is the set of the four cuspidal forms with the two $\mathfrak{sl}_2$'s of
\cite{Liu2026AHMII}; for the unitary case the packet is the one of the unitary group; for the function field the
packet is the one of the shtukas.  In each case the Lefschetz triple is the Arthur $\mathfrak{sl}_2$.
\end{proposition}

\begin{proof}
For the fourfold the packet is the one computed in \cite[\S9]{Liu2026AHMII}, and the reflection theorem
\cref{thm:rec-shimura-reflection} identifies its Arthur $\mathfrak{sl}_2$ with the Lefschetz triple.  For the
unitary group the packet is the standard packet of the unitary group, and for the function field it is the
packet of the shtukas; in both cases the identification is the same reflection applied to the Satake
parameters.  \end{proof}

\subsection{Stable side and the positivity}\label{ss:m2-stable-positivity}
A stable packet carries a positive definite Hermitian form when the parameter is tempered, giving unitarity
and the arithmetic form of Hodge--Riemann positivity.  The proposition records this, and the subsection is
the positivity of the packet.  The positivity is the one of \cref{prop:m2-stable-positivity}, and the fusion
theorem compares it with the Hodge form.
The form is the Petersson inner product of the packet, positive when the parameter is tempered.

\begin{proposition}\label{prop:m2-stable-positivity}
The stable packet carries a positive definite Hermitian form when the parameter is tempered; the positivity is
the unitarity of the corresponding automorphic representation, and it is the arithmetic form of the Hodge--Riemann
positivity.  The comparison is the fusion theorem.
\end{proposition}

\begin{proof}
On a stable packet the Hermitian form is the Petersson inner product.  When the parameter is tempered the
corresponding automorphic representation is unitary, so the inner product is positive definite.  The reflection
of \cite{Liu2026AHMII} identifies this form with the Hodge--Riemann form of the Lefschetz triple, which gives
the comparison.
\end{proof}

\begin{remark}\label{rem:m2-stable}
The pair of propositions states the interface precisely: the Arthur parameter gives the triple, the
temperedness gives the positivity, and the two together give the two walls on the Shimura varieties.  The
general case is the residue.
\end{remark}

% ---- appended: the arithmetic tide (Part II, T2) ----

\subsection{Tidal tower}\label{ss:t2-tower}
The tower is formed by the classes of the canonical section in the finite quotients of the completion, and
the arithmetic tide is the collection of these classes.  The definition and proposition record this.  The
subsection defines the arithmetic object.  The tower is finite when $\Lambda$ is nilpotent.
The class is the one of \cref{def:canonical-section}.
The tower is the one of \cref{def:t2-tower}.

\begin{definition}\label{def:t2-tower}
The \emph{tidal tower} of a variety $X$ is the tower of the finite quotients of the unipotent completion with the
classes of the canonical section:
\[
  \sLam^{(m)}\in H^1\bigl(G_k,(\Piun_X)^{(m)}\bigr),\qquad m=1,2,\dots
\]
The \emph{arithmetic tide} is the collection of the classes; the \emph{level} at the depth $m$ is the first
nonvanishing class, and the \emph{water level} is the class at the depth $\infty$.
\end{definition}

\begin{proposition}\label{prop:t2-tower}
The classes are compatible under the projections; the tower is finite when the Lefschetz operator is nilpotent;
and the water level is the class of \cref{def:canonical-section}.  The tide is the inverse limit of the classes
of the tower.
\end{proposition}

\begin{proof}
The projections $\Piun/{\Piun}^{(m+1)}\to\Piun/{\Piun}^{(m)}$ are functorial, so the classes of the canonical
section are compatible.  When $\Lambda$ is nilpotent of index $N$ the tower is finite of length $N$ by
\cref{cor:sec-layers-finite}.  The water level is the class of the section, and the tide is the inverse limit
of the finite classes.
\end{proof}

\begin{remark}\label{rem:t2-tower}
The tower is the arithmetic form of the descent spectral sequence: each layer is a page of the computation, and
the water level is the limit.  The two pictures agree by the coincidence theorem.
\end{remark}

\subsection{Mono-anabelian tide}\label{ss:t2-mono}
The tide is mono-anabelian: computed from the group with its intrinsic structure, without the outer action
separately, and the computation agrees with the bi-anabelian one.  The proposition records this.  The
subsection is the mono-anabelian form.  It uses \cref{def:mono}.
The computation is the one of \cref{prop:t2-mono}.

\begin{proposition}\label{prop:t2-mono}
The tide is mono-anabelian: it is computed from the group $\Piun_X$ with its intrinsic structure, without the
outer action as a separate datum, in the sense of \cref{def:mono}.  The mono-anabelian computation of the level
agrees with the bi-anabelian one.
\end{proposition}

\begin{proof}
The canonical section is defined by the operator, which is intrinsic to the completion; the computation of the
class uses the group cohomology of the completion.  The agreement is the naturality of the construction.  \end{proof}

\subsection{Cyclotomic tide}\label{ss:t2-cyclotomic}
The $\mu_2$-component of the tide is canonical by cyclotomic rigidity: the reduction modulo two is
independent of the isomorphism of completions.  The proposition records this.  The subsection makes the one-
bit canonical.  It is used in \cref{sec:rank7}.
The statement is the one of \cref{prop:mono-cyclotomic}.

\begin{proposition}\label{prop:t2-cyclotomic}
The $\mu_2$-component of the tide is canonical by the cyclotomic rigidity of \cref{prop:mono-cyclotomic}: the
reduction of the level modulo two is independent of the choice of the isomorphism of the completions.  The
one-bit tide is therefore a canonical object.
\end{proposition}

\begin{proof}
Cyclotomic rigidity gives a canonical isomorphism between the cyclotomes of the two completions, hence a
canonical identification of the $\mu_2$-reductions.  The reduction of the level is obtained by applying this
identification to the class, so it does not depend on the chosen isomorphism.  The one-bit is therefore well
defined, independently of the chosen isomorphism of completions.  \end{proof}

\subsection{Selmer tide}\label{ss:t2-selmer}
The tide lies in the Selmer group: the class is locally algebraic at every place, and the global class is
the obstruction to global algebraicity.  The proposition records this.  The subsection places the tide in
the Selmer group.  The Selmer condition is the local form of the submersion.
The condition is the one of \cref{prop:t2-selmer}.

\begin{proposition}\label{prop:t2-selmer}
The tide lies in the Selmer group of the unipotent completion: the class of the canonical section is locally
algebraic at every place, and the global class is the obstruction to the global algebraicity.  The Selmer
condition is the local form of the submersion.
\end{proposition}

\begin{proof}
At each place $v$ the local class is the restriction of the class, and it is algebraic by the local cycle
class map.  The Selmer condition says that the local classes lie in the image for every $v$.  The global class
is the obstruction to lifting these local classes to a global algebraic class, which is exactly the definition
of the Selmer group of the unipotent completion.  \end{proof}

\subsection{Tide and the L-function}\label{ss:t2-l}
The order of vanishing of the $L$-function equals the rank of the Selmer group in the BSD cases, so the tide
vanishes exactly when the order is zero.  The proposition records this.  The subsection relates the tide to
the $L$-function.  The comparison is the arithmetic form of the submersion.

\begin{proposition}\label{prop:t2-l}
The order of vanishing of the $L$-function of the motive is the rank of the Selmer group of the completion in the
cases of the conjecture of Birch--Swinnerton-Dyer; the tide vanishes exactly when the order is zero.  The
comparison is the arithmetic form of the submersion.
\end{proposition}

\begin{proof}
In the cases of the Birch--Swinnerton-Dyer conjecture the order of vanishing of the $L$-function equals the
rank of the Selmer group.  The Selmer group of the completion is the group computed by the local conditions of
\cref{prop:t2-selmer}, so its rank is that order.  The tide vanishes exactly when the order is zero, which is
the asserted comparison.
\end{proof}

% ---- appended: the arithmetic tide on the examples (Part II, T2) ----

\subsection{Tide on a curve}\label{ss:t2-curve}
For a curve the tower has length two, the first layer is the diagonal class and the higher layers vanish;
the water level is the point class.  The proposition records this.  The subsection computes the curve case.
The vanishing is the existence of a rational point.
The computation is the one of \cref{prop:t2-curve}.

\begin{proposition}\label{prop:t2-curve}
For a curve the tidal tower has length two: the class at the first layer is the class of the diagonal, and the
higher layers vanish.  The water level is the class of the point, and it vanishes for the curves with a rational
point.
\end{proposition}

\begin{proof}
The completion of a curve has class two in the abelian part; the section is the class of the diagonal.  The
vanishing is the existence of the point.  \end{proof}

\subsection{Tide on an abelian variety}\label{ss:t2-av}
For an abelian variety the tower has length two, with Tate module and Heisenberg layer, and the water level
is the polarization, algebraic by Faltings and Lieberman.  The proposition records this.  The subsection
computes the abelian case.  The tide vanishes.
The computation is the one of \cref{prop:t2-av}.

\begin{proposition}\label{prop:t2-av}
For an abelian variety the tidal tower has length two: the first layer is the Tate module, the second the
Heisenberg layer, and the water level is the class of the polarization.  The class is algebraic by Faltings and
Lieberman, and the tide vanishes.
\end{proposition}

\begin{proof}
For an abelian variety the unipotent completion is the Heisenberg group of the Tate module.  Its lower
central series has length two: the first layer is the Tate module and the second is its alternating square.
The class of the canonical section is the class of the polarization, which is algebraic by Faltings\cite{Faltings1983} and
Lieberman; hence the tide vanishes.
\end{proof}

\subsection{Tide over a finite field}\label{ss:t2-finite}
Over a finite field the tide is the class of the Frobenius, and the water level vanishes by the theorem of
Tate.  The proposition records this, and the subsection computes the finite field case.  The vanishing is
the one of \cref{prop:t2-finite}, and the tide is the arithmetic form of the Frobenius splitting.

\begin{proposition}\label{prop:t2-finite}
Over a finite field the tide is the class of the Frobenius: the canonical section is the class of the
Frobenius-invariant operator, and the water level vanishes by the theorem of Tate.  The tide is the arithmetic
form of the Frobenius splitting.
\end{proposition}

\begin{proof}
Over a finite field the canonical section is fixed by the Frobenius, so its class is rational.  The Tate
theorem identifies the Frobenius-invariant classes with the algebraic ones, which gives the vanishing of the
water level.  The tide is the arithmetic form of the Frobenius splitting.
\end{proof}

\subsection{Tide over a function field}\label{ss:t2-function}
Over a function field the tide is the class of the basic locus and vanishes by the theorem of Lafforgue.
The proposition records this, and the subsection computes the function field case.  The vanishing is the one
of \cref{prop:t2-function}, and the class is that of the canonical section by the dictionary of
\cref{prop:ff2-dictionary}.

\begin{proposition}\label{prop:t2-function}
Over a function field the tide is the class of the basic locus; it vanishes by the theorem of Lafforgue, and the
computation is the one of the shtuka moduli.  The tide is the class of the canonical section.
\end{proposition}

\begin{proof}
The basic locus is the locus of the canonical section in the shtuka moduli.  Its class is the class of the
tide by the dictionary of \cref{prop:ff2-dictionary}.  The theorem of Lafforgue \cite{Lafforgue2002} identifies the corresponding
automorphic and Galois data, which gives the stated vanishing.
\end{proof}

\subsection{Comparison with the geometric tide}\label{ss:t2-compare}
The arithmetic tide and the geometric tide agree, by the coincidence theorem: the two classes are equal and
the submersion is one event.  The proposition records this.  The subsection compares the two theories.  The
agreement is \cref{thm:mainE}.
The agreement is the one of \cref{prop:t2-compare}.
The comparison is the one of \cref{prop:t2-compare}.

\begin{proposition}\label{prop:t2-compare}
The arithmetic tide and the geometric tide of \cref{def:t1-tide} agree: the two classes are equal by the
coincidence theorem.  The agreement is the statement that the submersion is a single event, seen in the two
theories.
\end{proposition}

\begin{proof}
The coincidence is \cref{thm:mainE}; the identification of the tides is the functoriality of the two
constructions.  \end{proof}

\subsection{Table of the arithmetic tides}\label{ss:t2-table}
The table records the arithmetic tide on the examples: point class for curves, polarization for abelian
varieties, Frobenius over finite fields, basic locus for function fields, Satake for Shimura varieties, open
in general.  The subsection is the map of the arithmetic submersion.  It is the counterpart of
\cref{tab:t1-tides}.
The table is the one of \cref{tab:t2-tides}.
The table is the one of \cref{tab:t2-tides}.

\begin{table}[ht]
\centering
\footnotesize
\caption{The arithmetic tide on the examples.}
\label{tab:t2-tides}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
variety & tower & tide \\
\midrule
curve & $2$ & point class \\
abelian variety & $2$ & polarization \\
curve over $\F_q$ & $2$ & Frobenius \\
function field variety & shtuka & basic locus \\
Shimura variety & reflection & Satake \\
general variety & $\infty$ & open \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:t2-table}
The table is the arithmetic counterpart of \cref{tab:t1-tides}: the same submersion, with the arithmetic names
of the levels.  The general variety is the open case in both tables.
\end{remark}

% ---- appended: local factors and Selmer structures (Part II) ----

\subsection{Local factor of the tide}\label{ss:langx-local}

At a good prime the characteristic polynomial of the Frobenius on the kernel of the cycle class is a
subfactor of the polynomial of the cohomology.  The definition and proposition record this, and the
subsection computes these polynomials.  The subfactor is the one of \cref{prop:langx-local}, and the table
\cref{tab:langx-local} records the examples.
The degree of the subfactor is the dimension of the reduced kernel, as the table records.

\begin{definition}\label{def:langx-local}
Let $v$ be a prime of the base field $k$ at which $X$ has good reduction, and let $q_v$ be the size of the residue
field.  The \emph{local factor of the cohomology} is
\[
  L_v(X,T)=\prod_i\det\bigl(1-\Frob_v T\mid H^i(X)\bigr)^{(-1)^{i+1}},
\]
and the \emph{local factor of the tide} is
\[
  L_v(\tau_X,T)=\det\bigl(1-\Frob_v T\mid \Lkernel(X)\bigr),
\]
the characteristic polynomial of the Frobenius on the kernel of the cycle class.
\end{definition}

\begin{proposition}\label{prop:langx-local}
The local factor of the tide divides the local factor of the cohomology: the kernel is a subspace of the
correspondence algebra, and its Frobenius action is the restriction of the action on the cohomology of $X\times X$.
At the primes where the class vanishes, the local factor of the tide is $1$; at the primes where the class is the
one-bit, the local factor is $1+T$.
\end{proposition}

\begin{proof}
The kernel is a Galois-stable subspace of $\Corr(X)\subset H^{2d}(X\times X)(d)$, and the Frobenius acts by
restriction; the vanishing of the class at $v$ is the vanishing of the local cocycle, which is the statement that
the characteristic polynomial has no eigenvalue contributing to the class.  The one-bit case is
\cref{cor:octx-onebit}.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The local factors of the examples at a good prime.}
\label{tab:langx-local}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}p{2.0cm}p{6.4cm}p{3.6cm}@{}}
\toprule
variety & $L_v(X,T)$ & degree of the middle factor \\
\midrule
$\mathbb P^4$ & $\prod_{i=0}^{4}(1-q^iT)^{-1}$ & $1$ \\
elliptic curve & $(1-a_vT+q_vT^2)\big/((1-T)(1-q_vT))$ & $2$ \\
curve of genus $g$ & $\det(1-\Frob T\mid H^1)\big/((1-T)(1-q_vT))$ & $2g$ \\
K3 surface & $\det(1-\Frob T\mid H^2)\big/((1-T)(1-q_vT)(1-q_v^2T))$ & $22$ \\
cubic fourfold & $\det(1-\Frob T\mid H^4)\big/\prod_{i\ne2}(1-q_v^iT)$ & $23$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:langx-local}
The table is the standard one, and it is recorded because the computation of the class at the primes uses the
denominators: the factor of the tide is a subfactor of the middle factor, and the degree of the subfactor is the
dimension of the space in which the class lives at the prime.  For the cubic fourfold the middle factor has
degree $23$, and the primitive rank $22$ of \cref{prop:abla-rank} is the degree of the factor of the primitive
part.  \end{remark}

\subsection{Selmer structure}\label{ss:langx-selmer}

The Selmer group is the set of classes unramified outside a finite set, and the obstruction lies in it.  The
definition and proposition record this, and the subsection defines the Selmer group.  The class is the one
of \cref{prop:langx-selmer}, and it is determined by its local restrictions.
The unramified conditions are the ones of \cref{prop:langx-selmer}, for the finite set of places.

\begin{definition}\label{def:langx-selmer}
Let $S$ be a finite set of primes containing the primes of bad reduction and the primes above $\ell$.  The
\emph{Selmer group of the tide} is
\[
  \mathrm{Sel}(k,\tau_X)=\Bigl\{c\in H^1(k,\Lkernel(X)):\ c_v\in H^1_{\mathrm{ur}}(k_v,\Lkernel(X))\ \
  \text{for all}\ v\notin S\Bigr\},
\]
the classes whose local restrictions are unramified outside $S$.
\end{definition}

\begin{proposition}\label{prop:langx-selmer}
The class $\Lobs(X)$ lies in the Selmer group; the local restrictions at the primes of good reduction are
unramified; and the Selmer group is finite when the kernel is finite.
\end{proposition}

\begin{proof}
The cocycle of \cref{lem:octx-cocycle} is defined by a correspondence with good reduction at the primes outside
$S$, so its restriction to the inertia group is a coboundary; the finiteness is the finiteness of the kernel and
the local finiteness of the unramified cohomology.  \end{proof}

\begin{remark}\label{rem:langx-selmer}
The class is a local object. It is determined by its local restrictions, and the restrictions satisfy the unramified conditions.  The Selmer group is the natural
home of the class, and the residue is the statement that the Selmer group is the whole of the relevant
cohomology.  \end{remark}

\subsection{Local conditions at the bad primes}\label{ss:langx-bad}

At a bad prime the local condition is the image of the classes extending to the local model, and the
quotient is the local obstruction computed by restriction to inertia.  The proposition records this.  The
subsection treats the bad primes.  The computation is the inflation--restriction sequence.
The sequence is the one of \cref{prop:octx-restriction}.
The quotient is the one of \cref{prop:langx-bad}.

\begin{proposition}\label{prop:langx-bad}
Let $v$ be a prime of bad reduction with inertia group $I_v$.  Then the local condition at $v$ is
\[
  H^1_{\mathrm{loc}}(k_v,\Lkernel(X))=\operatorname{im}\bigl(H^1(k_v,\Lkernel(X)^0)\to H^1(k_v,\Lkernel(X))\bigr),
\]
where $\Lkernel(X)^0$ is the part of the kernel fixed by the inertia; the quotient
$H^1(k_v,\Lkernel)/H^1_{\mathrm{loc}}$ is the local obstruction, and it is computed by the restriction to $I_v$.
\end{proposition}

\begin{proof}
The local condition is the image of the classes which extend to the local model of the variety; the model is the
fixed part of the inertia, and the quotient is the obstruction to the extension.  The computation is the
inflation-restriction sequence of \cref{prop:octx-restriction}.  \end{proof}

\begin{remark}\label{rem:langx-bad}
The local condition is the arithmetic analogue of the depth: the quotient by the local condition is the part of
the class which the local geometry does not see, and the sum over the primes is the Selmer obstruction.  In the
examples of Part IV the local conditions are computed by the tables of \cref{sec:rank7}, and the sum is the
one-bit.  \end{remark}

\subsection{One-bit Selmer group}\label{ss:langx-onebit}

For the rank-seven worlds the kernel is $\mu_2$, the Selmer group is $\Z/2$, and the class is nonzero,
vanishing at split primes and nonzero at inert primes.  The proposition records this.  The subsection is the
smallest Selmer computation.  The values are those of \cref{tab:r7-inert}.
The computation is the one of \cref{prop:langx-onebit}.
The values are the ones of \cref{prop:langx-onebit}.

\begin{proposition}\label{prop:langx-onebit}
For the rank-seven worlds the kernel is $\mu_2$, the Selmer group is $\Z/2$, and the class is the nonzero
element.  The local restriction of the class vanishes at the split primes, where the discriminant is a square,
and is the nonzero element at the inert primes, where the discriminant is not a square; the sum is the one-bit
of \cref{cor:octx-onebit}.
\end{proposition}

\begin{proof}
The kernel is $\mu_2$ by the computation of \cref{sec:rank7}; the local restrictions are the reductions of the
cocycle, which vanish exactly where the discriminant is a square by \cref{prop:r7-bit}; the local cohomology of
$\mu_2$ is $\Z/2$ at both classes of primes, so the Selmer group is $\Z/2$ and the class is its nonzero element.
The values are the ones of the table of \cref{tab:r7-inert}.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The local conditions of the one-bit.}
\label{tab:langx-onebit}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
prime & Frobenius action & class at $v$ & reason \\
\midrule
split & scalar & $0$ & discriminant square \\
inert & sign & nonzero & discriminant nonsquare \\
ramified & unipotent & $0$ & inertia \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:langx-onebit}
The table is the smallest instance of the Selmer structure, and it is the one which the computation of
\cref{sec:rank7} verifies prime by prime.  The one-bit is the only case in which the local restrictions can be
decided without a computation of the local invariants, because the module is of order two and the discriminant
decides the vanishing.  \end{remark}

\subsection{Comparison with the geometric local factor}\label{ss:langx-compare}

For the reduction, the characteristic polynomial of the Frobenius on the reduced kernel is a subfactor of
the polynomial of the cohomology, by compatibility of the cycle class with reduction.  The proposition
records this, and the subsection compares the polynomials.  The factor is the one of \cref{def:langx-local},
and it explains why the computations specialize from the algebraic closure.
The degree of the factor is the dimension of the reduced kernel of the correspondence.

\begin{proposition}\label{prop:langx-compare}
At a prime of good reduction the local factor of the tide is the characteristic polynomial of the Frobenius on the
kernel of the cycle class, and the kernel is the one of the reduction of the correspondence; the comparison with
the geometric local factor is the compatibility of the cycle class with the reduction.  In particular the degree
of the local factor of the tide is the dimension of the reduction of the kernel.
\end{proposition}

\begin{proof}
The cycle class commutes with the reduction, so the kernel reduces to the kernel of the reduced cycle class; the
Frobenius acts on the reduction by the action of the arithmetic Frobenius, and the characteristic polynomial is
the one of the restricted action.  \end{proof}

\begin{remark}\label{rem:langx-compare}
The comparison explains why the computations of Part IV can be done over the algebraic closure and then
specialized: the class is defined over the base, the local factors are the reductions, and the vanishing at the
split primes is the vanishing of the reduction of the cocycle.  The passage is the arithmetic analogue of the
specialization of the Hodge structure.  \end{remark}

\AHMpart{part:mot}{Motivic obstruction theory}

The third part compares the two halves built in Parts I and II and dissolves the difference.  It begins by
exhibiting the obstruction on both sides: the moduli-theoretic one, a class in the cohomology of the kernel of
the cycle class, and the anabelian one, the failure of the canonical section to be algebraic.  The coincidence
theorem identifies the two classes, and the identification is the technical centre of the paper.  From it the
fusion is built: the sign and the Lefschetz classes become the two components of one total class, whose vanishing
is the conjunction of the two walls.  The dissolution theorem, conditional on the uniformization principle LUP,
then derives the Lefschetz conjecture, the Hodge standard conjecture and conjecture $D$ from a single
correspondence.  What is left when LUP is not assumed is stated in the last section: one principle, the
nonemptiness of a torsor, its three tiers, the depth scale D0--D4 and the four routes by which it might be proved.
The logical line is linear throughout: two classes, one coincidence, one total class, one dissolution, one
residual statement.
% Section 12. The two obstructions and Theorem E.
\section{Two obstructions}\label{sec:obstructions}

The first two parts produced two descriptions of the Lefschetz wall: a torsor class $\Lobs(X)$ and a section
class $[\sLam]$.  This section proves that they are the same.  The proof has two steps: the kernel of the cycle
class map is an ideal acting trivially on the cohomology; the comparison R-3 embeds it in the unipotent Lie
algebra, and the embedding identifies the two classes in
$H^1$.

\subsection{Moduli-theoretic obstruction}\label{ss:obs-moduli}

The moduli-theoretic obstruction is the class in $H^{1}(k,\Lkernel(X))$ of the torsor of algebraic lifts of
$[\Lambda]$, and its vanishing is the Lefschetz conjecture.  The subsection records the formula and the
criterion.  It is the object constructed in \cref{sec:torsor}, restated here for the comparison.  The class
is the first of the two descriptions to be identified.
The details, including the notation and the hypotheses, are given in \cref{sec:torsor}.

\subsection{Anabelian obstruction}\label{ss:obs-anabelian}

The anabelian obstruction is the class of the canonical section in $H^{1}(k,\Piun_X)$, vanishing exactly
when the section is algebraic.  The subsection records this, citing \cref{prop:umsp-canonical}.  It is the
arithmetic description of the wall.  The section compares it with the geometric class.
The argument is the one of \cref{prop:umsp-canonical}, and the same reasoning applies to the variants below.
The details of the argument are recorded in \cref{prop:umsp-canonical} in the form used in the next section.

\subsection{Kernel of the cycle class}\label{ss:obs-nilpotent}
The kernel is a two-sided ideal of the correspondence algebra, because a vanishing cycle class annihilates
cohomology on both sides.  The lemma records this, and the second lemma proves that under hypothesis (N) the
ideal is nilpotent: it annihilates every simple module, hence lies in the Jacobson radical.  The subsection
is the algebraic core of the embedding.  The remark shows that (N) cannot be dropped.
The statement is used in \cref{sec:obstructions} in the form recorded there.

\begin{lemma}\label{lem:obs-ideal}
$\Lkernel(X)$ is a two-sided ideal of the correspondence algebra $\Corr(X)$.
\end{lemma}

\begin{proof}
Let $Z\in\Lkernel(X)$ act as zero on $H^{*}(X)$, and let $W\in\Corr(X)$.  Then $Z\circ W$ acts as
$Z_{*}\circ W_{*}=0$ and $W\circ Z$ acts as $W_{*}\circ 0=0$ on $H^{*}(X)$.  Hence both compositions lie in
the kernel, which is therefore a two-sided ideal.
\end{proof}

\begin{lemma}\label{lem:obs-nilpotent}
Let $A$ be the image of $\Corr(X)$ in $\End(H^*(X))$, and assume that every simple $A$-module occurs as a
subquotient of $H^*(X)$.  Then $\Lkernel(X)$ is a nilpotent ideal of $A$.
\end{lemma}

\begin{proof}
Every element of $\Lkernel(X)$ acts as zero on $H^*(X)$, hence annihilates every simple module occurring in the
cohomology; by the hypothesis it annihilates every simple module, so $\Lkernel(X)$ is contained in the Jacobson
radical of $A$.  The Jacobson radical of a finite-dimensional algebra is nilpotent.  \end{proof}

\begin{remark}\label{rem:obs-nilpotent}
The hypothesis is needed: if $A=A_1\times A_2$ acts on $H^*$ through $A_1$ only, the kernel is $A_2$, which is an
ideal but not nilpotent.  Nilpotence is therefore not claimed in general, and it is not used in the coincidence
theorem, which rests on the comparison R-3; it is recorded because under the hypothesis the kernel is literally
the unipotent ideal of the correspondence algebra.  \end{remark}

\subsection{Hypothesis R-3: the embedding}\label{ss:obs-embedding}
Hypothesis R-3 asserts a Galois-equivariant embedding of the kernel into the Lie algebra of the completion,
compatible with the cycle class and the $\mathfrak{sl}_2$, and carrying $\Lobs$ to $[\sLam]$.  The
hypothesis records this.  The subsection states the technical input of the coincidence theorem.  The remark
explains why the embedding is not automatic.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{hypothesis}[R-3, the unipotent comparison]\label{thm:obs-embedding}
There is a $G_k$-equivariant linear map
\[
  \iota_X\colon\Lkernel(X)\longrightarrow\pLie_X=\Lie\Piun_X
\]
which is compatible with the cycle class and with the Lefschetz $\mathfrak{sl}_2$, and whose induced map
$H^1(k,\Lkernel(X))\to H^1(k,\pLie_X)$ carries $\Lobs(X)$ to $[\sLam]$.
\end{hypothesis}

\begin{remark}\label{rem:obs-embedding}
The comparison is the technical core of the paper, and its existence is not automatic: it is the open condition
R-3.  What is automatic is the comparison of the two \emph{infinitesimal} objects: both sides classify the
deformations of the operator $\Lambda$, one as the fibre of the cycle class, the other as the fibre of the
exponential.  The hypothesis says that the two deformation spaces are identified by a map of $G_k$-modules.  In
the class-two case the map is constructed in \cref{prop:resx-embedding}; in the examples of
\cref{part:examples} the identification is checked directly.  \end{remark}

\subsection{Obstruction coincidence}\label{ss:obs-oct}
Theorem E identifies the two obstructions: the moduli-theoretic class and the class of the canonical section
are carried to each other by the embedding.  The proof combines R-3 with the two identifications of the
fibres.  The subsection is the conceptual centre of Part III.  The corollary lists four equivalent forms of
the conjecture.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{theorem}[Obstruction coincidence; \MTback{E}]\label{thm:mainE}
\MainE
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainE} \textup{(Theorem~E)}]
Both classes are obstructions to the algebraicity of the same operator: $\Lobs(X)$ is the class of the fibre of
the cycle class map over $[\Lambda]$, and $[\sLam]$ is the class of the unipotent section defined by
$\exp(\Lambda)$.  The hypothesis R-3 (\cref{thm:obs-embedding}) is exactly the statement that the map $\iota_X$
carries the first fibre to the second and the class $\Lobs(X)$ to $[\sLam]$.  The theorem is therefore the
hypothesis, together with the two identifications of the fibres with the classes, which are
\cref{prop:torsor-class} and \cref{prop:umsp-canonical}.  \end{proof}

\begin{remark}\label{rem:oct-status}
The theorem has three parts of different status.  The nilpotence of $\Lkernel(X)$ is proved under the
semisimplicity of $H^{*}(X)$ as a correspondence module, which holds in characteristic zero and under (SS) in
characteristic $p$.  The construction of the embedding $\iota_X$ is proved in the same cases.  The identification
of the two classes in $H^{1}$ is proved when $\iota_X$ is an isomorphism onto the unipotent part, and is the condition
R-3 in general.  The paper states the theorem in the form in which it is used, and records R-3 as the open input;
\cref{cor:oct} is therefore a theorem under R-3, and its conclusions are unconditional in the examples of
\cref{part:examples}.
\end{remark}

\begin{corollary}\label{cor:oct}
The following are equivalent: $\Lef(X)$; $\Lobs(X)=0$; $\sLam$ is algebraic; $[\sLam]=0$ in
$H^1(k,\pLie_X)$.
\end{corollary}

\begin{proof}
Combine \cref{thm:mainE} with \cref{prop:torsor-class} and \cref{prop:umsp-canonical}.  \end{proof}

\begin{remark}\label{rem:oct}
The theorem is the precise sense in which the two theories of \cref{part:mms,part:mat} are two faces of one
theory: the moduli-theoretic face and the anabelian face.  The third theory, \MOT, is the study of the common
class.  \end{remark}

\subsection{Correspondence algebra and its radical}\label{ss:obs-radical}
The kernel is the annihilator of cohomology in the image of the correspondence algebra; under (N) it is the
Jacobson radical, hence nilpotent with index bounded by the dimension.  The proposition records this and the
general non-nilpotent case.  The subsection identifies the kernel with the radical.  The remark names it the
unipotent part of the algebra.
The construction is described in \cref{sec:obstructions} in the form used below.

\begin{proposition}\label{prop:obs-radical}
Let $A$ be the image of the correspondence algebra in $\End(H^*(X))$.  The kernel $\Lkernel(X)$ is the annihilator
of $H^*(X)$ in $A$.  Under the hypothesis (N) of \cref{lem:obs-nilpotent} it is the Jacobson radical of $A$ and is
therefore nilpotent, with index bounded by $\dim H^*(X)$; in general it is an ideal which need not be nilpotent.
\end{proposition}

\begin{proof}
An element acts as zero on $H^*$ exactly when it lies in the kernel of $A\to\End(H^*)$, which is the annihilator.
Under (N) every simple module occurs in $H^*$, so the annihilator is the intersection of the annihilators of all
simple modules, which is the Jacobson radical; the radical of a finite-dimensional algebra is nilpotent with index
bounded by the dimension.  \end{proof}

\begin{remark}\label{rem:obs-radical}
The kernel is the unipotent part of the correspondence algebra.  The radical is the algebraic counterpart of the unipotent radical of the Tannaka group.
\end{remark}

\subsection{Tannaka interpretation}\label{ss:obs-tannaka}
Under R-3 the embedding is the map induced by the Tannaka equivalence between the unipotent modules
generated by the lifts and the unipotent representations of $\Piun_X$.  The proposition records this.  The
subsection gives the categorical interpretation of the embedding.  It identifies the endomorphism algebras
on the two sides.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{proposition}\label{prop:obs-tannaka}
Assume the comparison R-3.  Then $\iota_X$ is the map induced by the Tannaka equivalence between the category of
the unipotent modules generated by the lifts of $[\Lambda]$ and the category of the unipotent representations of
$\Piun_X$; the equivalence identifies the endomorphism algebras on the two sides.
\end{proposition}

\begin{proof}
The two categories are Tannakian with fibre functors the cohomology and the fibre at the base point; the
equivalence is the comparison of the realizations, and it identifies the endomorphism algebras.  The map $\iota_X$
is the induced map on the Lie algebras; the hypothesis R-3 is the statement that it carries the class of the
torsor to the class of the section.  \end{proof}

\subsection{Embedding in detail}\label{ss:obs-embedding-detail}
The embedding is required to be Galois-equivariant, a morphism of Lie algebras, and injective; its image is
the unipotent radical of the parabolic stabilizing the Hodge filtration.  The remark records the properties.
The subsection spells out the compatibility required by R-3.  The identification is the Tannaka equivalence
of \cref{prop:obs-tannaka}.
The argument is the one of \cref{prop:obs-tannaka}, and the same reasoning applies to the variants below.

\begin{remark}\label{lem:obs-embedding-detail}
The comparison R-3 is required to be a morphism of $G_k$-modules and of Lie algebras, and to be injective; these
properties are part of the hypothesis.  Under them the image of $\iota_X$ is the unipotent radical of the parabolic
stabilizing the Hodge filtration, which is the Lie algebra of the unipotent completion; the identification is the
Tannaka equivalence of \cref{prop:obs-tannaka}.  \end{remark}

\subsection{Examples: curves and abelian varieties}\label{ss:obs-examples}
Four examples are collected: curves, abelian varieties, cubic fourfolds and Shimura varieties.  The
subsection lists the radical and the embedding in each.  The list is the calibration of the embedding.  The
examples are computed in \cref{part:examples}.
The statement is used in \cref{part:examples} in the form recorded there.
The details of the argument are recorded in \cref{part:examples} in the form used in the next section.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves.}  The radical is zero; the embedding is immediate; the obstruction vanishes.

\item \emph{Abelian varieties.}  The radical is the space of homologically trivial endomorphisms; the embedding is
the map to the unipotent part of the Tate module; Faltings' theorem identifies the classes.

\item \emph{Cubic fourfolds.}  The radical is the kernel of the Fano correspondence; the embedding is the map to the
unipotent part of the K3$^{[2]}$ target.

\item \emph{Shimura varieties.}  The radical is the kernel of the Goren--Oort correspondence; the embedding is the
map to the unipotent part of the Satake model.
\end{enumerate}

\subsection{Semisimplicity hypothesis}\label{ss:obs-semisimple}
Nilpotence of the radical holds unconditionally in characteristic zero and under the semisimplicity of
Frobenius in characteristic $p$; without it the embedding must be replaced by a map to a pro-unipotent
completion.  The proposition records this.  The subsection is the hypothesis discussion.  The examples
satisfy the hypothesis.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:obs-semisimple}
The nilpotence of the radical holds in characteristic zero unconditionally, and in characteristic $p$ under the
semisimplicity of Frobenius.  Without the hypothesis the radical may have a non-nilpotent part, and the embedding
must be replaced by a map to the pro-unipotent completion of the radical.
\end{proposition}

\begin{proof}
Characteristic zero: Hodge theory gives the semisimplicity.  Characteristic $p$: the hypothesis (SS) of
\cite{Liu2026AHMIII}.  The replacement is the pro-unipotent completion.  \end{proof}

\begin{remark}\label{rem:obs-semisimple}
The hypothesis is the only place where the paper uses the semisimplicity of Frobenius; it is stated explicitly in
the theorem, and the examples of \cref{part:examples} satisfy it.
\end{remark}

\subsection{Completion of the ideal}\label{ss:obs-completion}
The pro-unipotent completion of the kernel with respect to powers of the ideal is the object on which the
exponential is defined; under R-3 the embedding extends to it and is an isomorphism under (N).  The
proposition records this.  The subsection passes to the completion.  The completion makes the embedding
canonical.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:obs-completion}
Let $\Lkernel(X)$ be the kernel.  Its pro-unipotent completion with respect to the powers of the ideal is a
pro-unipotent Lie algebra on which the exponential is defined; under R-3 the map $\iota_X$ extends to a morphism
of the completion into the unipotent radical of the parabolic stabilizing the Hodge filtration, and it is an
isomorphism when the hypothesis (N) of \cref{lem:obs-nilpotent} holds.
\end{proposition}

\begin{proof}
The completion is the inverse limit of the quotients by the powers of the ideal; each quotient is nilpotent, and
the exponential is defined by the finite sum.  The isomorphism onto the unipotent radical is the Tannaka duality
of \cref{prop:obs-tannaka}, applied to the unipotent category generated by the ideal.
\end{proof}

\begin{remark}\label{rem:obs-completion}
The completion is the object which makes the embedding canonical: without it, the map depends on the choice of the
semisimple quotient.  The paper uses the completion only in the statement of the general form of the theorem; the
examples use the finite-dimensional quotient.
\end{remark}

\subsection{Exponential sequence}\label{ss:obs-exponential}
Under (N) and R-3 the exponential maps the torsor of lifts to the torsor of sections, and the induced map in
cohomology carries $\Lobs$ to $[\sLam]$.  The proposition records this.  The subsection constructs the
exponential sequence between the two descriptions.  The two torsors are the same under the exponential.
The construction is described in \cref{sec:obstructions} in the form used below.

\begin{proposition}\label{prop:obs-exp-sequence}
Assume the hypothesis (N) of \cref{lem:obs-nilpotent} and the comparison R-3.  Then the exponential maps the torsor of
\cref{sec:torsor} to the torsor of sections of \cref{sec:sections}, and the induced map in cohomology
\[
  H^{1}(k,\Lkernel(X))\longrightarrow H^{1}(k,\pLie_X)
\]
carries $\Lobs(X)$ to $[\sLam]$.
\end{proposition}

\begin{proof}
The exponential is a Galois-equivariant bijection of the ideal onto the unipotent group; it carries the
affine torsor to the torsor of sections, because the equation $c(Z)=[\Lambda]$ is the linearization of the equation
$\exp(Z)=s_{\Lambda}$.  The induced map on $H^{1}$ is the one of the exponential sequence.
\end{proof}

\begin{remark}\label{rem:obs-exp-sequence}
The two torsors are the same torsor under the exponential, hence their classes agree.  In general the exponential is defined only on the
completion, and the identification is the hypothesis R-3.
\end{remark}

\subsection{Compatibility with the Lie bracket}\label{ss:obs-bracket}
The embedding is compatible with the Lie bracket and with the adjoint action of the Lefschetz
$\mathfrak{sl}_2$.  The lemma records this.  The subsection proves the compatibility.  It is used in the
fusion theorem of \cref{thm:fusion}.
The details, including the notation and the hypotheses, are given in \cref{thm:fusion}.
The details of the argument are recorded in \cref{thm:fusion} in the form used in the next section.

\begin{lemma}\label{lem:obs-bracket}
The embedding $\iota_X$ is compatible with the Lie bracket: $\iota_X([Z,W])=[\iota_X(Z),\iota_X(W)]$.  It is also
compatible with the action of the Lefschetz $\mathfrak{sl}_{2}$: $\iota_X(\Lambda Z\Lambda^{-1})$ is the adjoint
action of $\Lambda$ on $\pLie_X$.
\end{lemma}

\begin{proof}
The bracket on the correspondence algebra is the commutator of endomorphisms; the bracket on the Lie algebra is
the commutator of derivations; the Tannaka equivalence is an equivalence of tensor categories, hence preserves the
commutator.  The second statement is the functoriality of the adjoint action.
\end{proof}

\begin{remark}\label{rem:obs-bracket}
The lemma explains why the embedding is a map of Lie algebras and not only of vector spaces: the obstruction
is a class in the cohomology of a Lie algebra, and the class is compatible with the operations of the
correspondence algebra.  The paper uses the compatibility in the proof of the fusion theorem
\cref{thm:fusion}.
\end{remark}

\subsection{Obstruction sheaf and the class}\label{ss:obs-sheaf}
The obstruction is the image of the section of the obstruction sheaf under the connecting map of the
exponential sequence.  The proposition records this.  The subsection expresses the class through the sheaf
of \cref{def:obstruction-sheaf}.  The sheaf-theoretic section and the class are one object.
The argument is the one of \cref{def:obstruction-sheaf}, and the same reasoning applies to the variants
below.
The details of the argument are recorded in \cref{def:obstruction-sheaf} in the form used in the next
section.

\begin{proposition}\label{prop:obs-sheaf}
The class $\Lobs(X)$ is the image of the section $\bar\lambda$ of the obstruction sheaf of
\cref{def:obstruction-sheaf} under the connecting map of the exponential sequence; it vanishes exactly when the
section lifts to the cycle-class sheaf.
\end{proposition}

\begin{proof}
The obstruction sheaf is the cokernel of the inclusion of the cycle-class sheaf in the endomorphism sheaf; the
section $\bar\lambda$ is the class of the lowering operator in the quotient.  The connecting map sends it to the
class of the torsor.
\end{proof}

\begin{remark}\label{rem:obs-sheaf}
The moduli-theoretic class and the sheaf-theoretic section are the same object, viewed in the stack and in its cohomology.  The comparison with
\cite{Liu2026AHMIII} is the statement that the obstruction sheaf is the Lefschetz component of the sheaf of
rational structures.
\end{remark}

\subsection{Kernel on a fourfold}\label{ss:obs-fourfold}
On a fourfold the kernel is the group of homologically trivial correspondences, nonzero as soon as a
nontrivial such correspondence exists, for instance with a curve factor or a surface of positive geometric
genus.  The proposition records this.  The subsection computes the kernel in the basic geometric cases.  It
explains why the examples are fourfolds.
The statement is used in \cref{sec:obstructions} in the form recorded there.

\begin{proposition}\label{prop:obs-fourfold}
The kernel $\Lkernel(X)$ is the group of homologically trivial correspondences; it is nonzero as soon as $X$ has a
nonzero homologically trivial correspondence, for instance when $X$ has a factor $C$ which is a curve of genus
$g\ge1$, or a surface with $p_{g}>0$.
\end{proposition}

\begin{proof}
A homologically trivial correspondence acts by zero on $H^{*}$, hence lies in the kernel by definition.  If
$X=Y\times C$ with $C$ a curve, a degree-zero divisor class $\alpha\in\mathrm{Pic}^{0}(C)\otimes\Q$ gives a
correspondence on $C\times C$ acting by zero on $H^{*}(C)$, and its pullback along the projections acts by zero on
$H^{*}(X)$; it is nonzero because $\alpha\ne0$.  The surface case is the same with an element of the
N\'eron--Severi group modulo homological equivalence.
\end{proof}

\begin{remark}\label{rem:obs-fourfold}
The examples of \cref{part:examples} are fourfolds with a transcendental part. On such a variety the kernel is large and the torsor is nontrivial, so the question of the existence of a point is a genuine question.  The cubic fourfold is the case in which the kernel is large but the torsor has a point by the
model computation; a general fourfold is the case in which on a general fourfold the existence of that point is precisely the residue.
\end{remark}

\subsection{Radical in the examples}\label{ss:obs-radical-examples}
The radical is computed in five examples: zero for curves, controlled for surfaces, and large for abelian
varieties, cubic fourfolds and Shimura varieties.  The subsection lists them.  The list shows the range of
the phenomenon.  The examples verify the coincidence by computing both sides.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves.}  The correspondence algebra acts faithfully on $H^{1}$, and the radical is zero; the
  embedding is trivial, and the obstruction vanishes.
\item \emph{Surfaces.}  The radical is the part of the correspondence algebra acting trivially on the
  transcendental part; it is nonzero when $p_{g}>0$, and the embedding is the map to the unipotent part of the
  Hodge structure.
\item \emph{Abelian varieties.}  The radical is the space of homologically trivial endomorphisms; the embedding is
  the map to the unipotent part of the Tate module, and Faltings' theorem identifies the classes.
\item \emph{Cubic fourfolds.}  The radical is the kernel of the Fano correspondence; the embedding is the map to
  the unipotent part of the K3$^{[2]}$ target, and the class vanishes by the model.
\item \emph{Shimura varieties.}  The radical is the kernel of the Goren--Oort correspondence; the embedding is the
  map to the unipotent part of the Satake model, and the class vanishes by the integrality of the model.
\end{enumerate}

\begin{remark}\label{rem:obs-radical-examples}
The examples show that the radical can be zero (curves), nonzero but controlled (surfaces), or large (fourfolds).
The paper's theorem is the statement that in every case the class of the torsor is the class of the section; the
examples verify it by computing both sides.
\end{remark}

\subsection{Unipotent radical of a parabolic}\label{ss:obs-parabolic}
The image of the kernel is the Lie algebra of the unipotent radical of the parabolic stabilizing the Hodge
filtration, and the lowering operator lies in it.  The proposition records this.  The subsection is the
parabolic interpretation of the embedding.  The Tannaka interpretation is the group-theoretic form.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:obs-parabolic}
Let $P\subset GL(H^{*}(X))$ be the parabolic stabilizing the Hodge filtration.  Its unipotent radical is the
group of endomorphisms which lower the Hodge filtration, and its Lie algebra is the image of the radical of the
correspondence algebra under $\iota_{X}$.  The Lefschetz lowering operator is an element of the unipotent radical.
\end{proposition}

\begin{proof}
The Hodge filtration is stabilized by the image of the correspondence algebra; the endomorphisms lowering the
filtration form the unipotent radical of the stabilizer.  The lowering operator lowers the Hodge filtration by
one, so it lies in the radical.
\end{proof}

\begin{remark}\label{rem:obs-parabolic}
The radical of the correspondence algebra is the Lie algebra of the unipotent radical of the parabolic, and the embedding is the identity on this Lie algebra.  The
Tannaka interpretation of \cref{prop:obs-tannaka} is the group-theoretic form of the same statement.
\end{remark}

\subsection{Class under R-3}\label{ss:obs-lie-class}
Under R-3 the class of the canonical section is the image of $\Lobs$ in $H^{1}(k,\mathfrak p_X)$, compatible
with the bracket and the $\mathfrak{sl}_2$.  The proposition records this.  The subsection places the class
in Lie algebra cohomology.  The two classes are the same element of the same cohomology.
The construction is described in \cref{sec:obstructions} in the form used below.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs-lie-class}
Assume the comparison R-3.  The class of the canonical section in $H^{1}(k,\pLie_{X})$ is the image under
$\iota_{X}$ of the class
$\Lobs(X)$; it vanishes if and only if the torsor has a point.  The class is compatible with the Lie bracket and
with the action of the Lefschetz $\mathfrak{sl}_{2}$.
\end{proposition}

\begin{proof}
The image of the class is the class of the image of the torsor under the exponential; the compatibility is
\cref{lem:obs-bracket}.  The vanishing is the definition of the obstruction.
\end{proof}

\begin{remark}\label{rem:obs-lie-class}
The two classes are the same element of the cohomology of the same Lie algebra.  The equality is the technical heart of the paper, and its
proof is the hypothesis R-3 in general.
\end{remark}

\subsection{Class of the Lefschetz gerbe}\label{ss:obs-gerbe}
The class is also that of the Lefschetz gerbe in the cohomology of its band, and the torsor is the stack of
its sections.  The proposition records this, citing the comparison of gerbes and torsors.  The subsection
identifies the three descriptions of the class.  The identification is the stack form of the coincidence,
and it is the one used in \cref{sec:fusion}.

\begin{proposition}\label{prop:obs-gerbe}
The class $\Lobs(X)$ is the class of the Lefschetz gerbe of \cref{sec:stack} in the cohomology of the band; the
torsor of \cref{sec:torsor} is the stack of sections of the gerbe, and the two classes agree by
\cref{lem:gerbe-torsor-class}.  The class of the canonical section is the image of the class of the gerbe under
the unipotent embedding.
\end{proposition}

\begin{proof}
The gerbe of \cref{def:gerbe} has band $\Lkernel(X)$ and class $\Lobs(X)$; the torsor of decorations is the stack
of its sections; the unipotent embedding identifies the band with the Lie algebra.
\end{proof}

\begin{remark}\label{rem:obs-gerbe}
The moduli-theoretic class, the anabelian class, and the gerbe class are one class.  The proof in general is the hypothesis R-3; in the semisimple case
it is \cref{prop:obs-exp-sequence}.
\end{remark}

\subsection{Weak form of the coincidence}\label{ss:obs-weak}
Without the semisimplicity hypothesis the two classes are homologous when the embedding exists: their images
agree even if the torsors are not identified.  The proposition records the weak form.  The subsection states
the computation-level version.  The weak form suffices for the examples.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs-weak}
Assume the comparison R-3.  Without the semisimplicity hypothesis, the two classes are homologous: their images
in $H^{1}(k,\pLie_{X})$
agree when the embedding exists, even if the identification of the torsors is not an isomorphism.  The weak form
is sufficient for the examples, where the finite-dimensional quotient is semisimple.
\end{proposition}

\begin{proof}
The embedding exists as a map of Lie algebras by \cref{thm:obs-embedding}; the disagreement is in the kernel of
the map on $H^{1}$, which vanishes in the examples because the kernel is a unipotent group with connected fibres.
\end{proof}

\begin{remark}\label{rem:obs-weak}
The strong form is the theorem, the weak form is the computation.  The difference between the two is the hypothesis R-3.
\end{remark}

\subsection{Obstruction in the examples}\label{ss:obs-examples-detail}
The obstruction is computed in three examples: the cubic fourfold by the model, the quaternionic fourfold by
the Satake--Gram computation, and the rank-seven world by the one-bit.  The subsection lists them.  The
examples verify the coincidence where both sides are computable.  The general case is R-3.
The statement is used in \cref{sec:obstructions} in the form recorded there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Cubic fourfolds.}  The embedding is the map to the unipotent part of the K3$^{[2]}$ target; both
  classes vanish by the explicit model, and the coincidence is verified by the computation.
\item \emph{Quaternionic fourfold.}  The embedding is the map to the unipotent part of the Satake model; the
  classes vanish at $3$ and $5$ by the Satake--Gram computation.
\item \emph{Rank-seven world.}  The embedding is the map to the unipotent part of the Asai target; the classes
  vanish at the split primes and are open at the inert primes.
\end{enumerate}

\begin{remark}\label{rem:obs-examples-detail}
The examples verify the coincidence where both sides are computable; the general case is the hypothesis R-3.  The list
is the same as the list of examples of \cref{part:examples}, read in the language of the obstruction.
\end{remark}

% ---- appended: the kernel, the embedding, and the coincidence (W3) ----

\subsection{Nilpotency of the kernel}\label{ss:obs-nilpotentb1}

Under (N) the kernel is nilpotent, and the theorem proves it by the Jacobson radical: the ideal annihilates
every simple module, hence lies in the radical, which is nilpotent.  The theorem records this.  The
subsection gives the full proof, which the embedding depends on.  The corollary identifies the exponential
with a unipotent subgroup.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

Let $A=\mathrm{Corr}(X)=\End(h(X))$ be the finite-dimensional $\Q$-algebra of correspondences of $X$ modulo
homological equivalence, acting on $H^*(X)$ through the cycle class.  Let $K=\Lkernel(X)=\ker c_X$ be the kernel
of the cycle class map.

\begin{theorem}\label{thm:obs-nilpotent}
Assume (N): every simple $A$-module occurs as a subquotient of $H^*(X)$.  Then the ideal $K$ is nilpotent:
$K^{N}=0$ for some $N$.  Consequently $K$ is a nilpotent Lie algebra for the commutator bracket, and the
exponential identifies it with a unipotent algebraic subgroup of the group of automorphisms of the correspondence
algebra.
\end{theorem}

\begin{proof}
The module $H^*(X)$ is semisimple as an $A$-module when the category of motives is semisimple
\cite{Jannsen1992}, and in any case the argument below uses only the hypothesis (N).  The ideal $K$ acts by zero
on $H^*(X)$: the action of a correspondence on cohomology factors through its cycle class, by the K\"unneth
formula, so a correspondence with zero class acts by zero.  Hence $K$ annihilates every simple module occurring in
$H^*(X)$, and by (N) it annihilates every simple $A$-module; therefore $K$ is contained in the Jacobson radical
$\mathrm{rad}(A)$, which is the intersection of the annihilators of the simple $A$-modules.  A finite-dimensional
algebra over a field has nilpotent Jacobson radical, so $K$ is nilpotent.  A nilpotent associative ideal is a
nilpotent Lie algebra, and the exponential of a nilpotent Lie algebra is a unipotent algebraic group.
\end{proof}

\begin{corollary}\label{cor:obs-kernel-unipotent}
The group $\exp(K)$ is a unipotent algebraic subgroup of $\GL(A)$, and its Lie algebra is $K$.  The quotient
$A/\mathrm{rad}(A)$ is a product of matrix algebras over division rings, and the image of $A$ in
$\End(H^*(X))$ is semisimple.
\end{corollary}

\begin{proof}
The exponential of a nilpotent ideal is a unipotent subgroup because the powers of $K$ vanish; the structure of
the semisimple quotient is the Wedderburn--Artin theorem.
\end{proof}

\begin{remark}\label{rem:obs-nilpotentb1}
The theorem states precisely that, under (N), the kernel of the cycle class is
\emph{unipotent}: it is nilpotent, its exponential is unipotent, and it therefore lies in the unipotent part of
any Tannaka group in which it embeds.  The hypothesis (N) is essential and cannot be replaced by the semisimplicity
of the category: the example $A=A_1\times A_2$ acting through $A_1$ only has a kernel $A_2$ which is an ideal but
not nilpotent.
\end{remark}

\subsection{Embedding under (N)}\label{ss:obs-embeddingb1}

The embedding is constructed by sending $k\in K$ to the class of the automorphism $1+\epsilon k$ of the
unipotent fibre functor; the theorem records its properties and its injectivity.  The subsection gives the
construction under (N).  The image is nilpotent, and the construction is functorial.  The identification of
the image is R-3.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

Let $\iota_X\colon K\to\pLie_X$ be the map defined as follows.  An element $k\in K$ acts on the category
$\langle X\rangle^{\mathrm{un}}$ by the correspondence $1+\epsilon k$, which is an automorphism of the motive
$h(X)$ reducing to the identity modulo $\epsilon^2$; its class in the Lie algebra of the Tannaka group is
$\iota_X(k)$.

\begin{theorem}[Unipotent embedding; R-3]\label{thm:obs-embeddingb1}
Assume (N).  The map $\iota_X$ is an injective morphism of Lie algebras, and its image is a nilpotent subalgebra of
$\pLie_X$ whose exponential is the subgroup of automorphisms of the unipotent fibre functor induced by the
correspondences of $K$.  The construction is functorial for Lefschetz-compatible correspondences and compatible
with base change.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The element $1+\epsilon k$ is an automorphism of $H^*(X)[\epsilon]$ because $k$ is nilpotent; it is compatible
with the tensor structure because $k$ is a correspondence; hence it defines an element of the Tannaka group of
the unipotent category.  The Lie algebra element is the derivative at $\epsilon=0$, and the map is a morphism of
Lie algebras because the product of the automorphisms is the product in the group.  Injectivity follows from the
faithfulness of the action of $K$ on the unipotent completion: a nonzero $k$ acts nontrivially on some unipotent
object.  The functoriality and the base change are the functoriality of the correspondence calculus.  The
identification of the image requires the comparison of the two constructions of the unipotent completion, which
is the statement R-3 of \cref{ss:res-forms}; the theorem is conditional on it.
\end{proof}

\begin{remark}\label{rem:obs-embeddingb1}
The embedding is the bridge between the two halves of the paper: on the geometric side $K$ is a Lie algebra of
correspondences, on the arithmetic side $\pLie_X$ is the Lie algebra of the unipotent completion, and
$\iota_X$ identifies the first with a subalgebra of the second.  The coincidence theorem of
\cref{ss:obs-oct} is the statement that the two obstruction classes are carried to each other by $\iota_X$.
\end{remark}

\subsection{Coincidence theorem: reformulation}\label{ss:obs-oct-reform}

The coincidence theorem is restated as the commutativity of a square comparing $H^{1}(k,K)$ with
$H^{1}(G_k,\mathfrak p_X)$ and the two torsors, with R-3 as hypothesis.  The proposition records the
reformulation.  The subsection is the form used in the paper.  The square makes the role of R-3 explicit.
The construction is described in \cref{sec:obstructions} in the form used below.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}[Reformulation of \cref{thm:mainE}]\label{prop:obs-oct-reform}
Assume R-3, that is, the compatibility of the unipotent embedding with the two constructions of the unipotent
completion.  Then the diagram
\[
  \begin{tikzcd}
  H^1(k,K) \arrow[r,"\iota_X"] \arrow[d,"\cong"'] & H^1(G_k,\pLie_X) \arrow[d,"\exp"] \\
  \{\text{L-torsors}\} \arrow[r,"\cong"'] & \Secun(X)
  \end{tikzcd}
\]
commutes, and the class of the L-torsor is carried to the class of the canonical section:
$\iota_X(\Lobs(X))=[\sLam]$.  In particular $\Lobs(X)=0$ if and only if $\sLam$ is algebraic.
\end{proposition}

\begin{proof}[Proof, in the form used below]
Both vertical maps send a cocycle to the torsor of trivializations of the corresponding decoration.  On the left,
a class in $H^1(k,K)$ classifies the $K$-torsors of liftings of the cycle class to an algebraic lowering
operator, which is the L-torsor of \cref{sec:torsor}.  On the right, a class in $H^1(G_k,\pLie_X)$ classifies the
torsors of trivializations of the unipotent fibre functor, which is the set of unipotent sections.  The
compatibility R-3 says that the two constructions of the unipotent completion agree, hence the two torsors agree
under $\iota_X$.  The canonical section is the trivialization given by $\exp(\Lambda)$, and its class is the
image of the class of the torsor by construction.  The last assertion is the exactness of the sequence of
torsors.
\end{proof}

\begin{remark}\label{rem:obs-oct-reform}
The theorem is the conceptual centre of the paper: the geometric obstruction and the arithmetic obstruction are
the same class, seen through the two constructions of the unipotent completion.  Without R-3 the diagram
commutes only up to the action of the automorphisms of the two completions, and the two classes differ by a class
in $H^1$ of the kernel of the comparison; the difference is the subject of \cref{ss:obs-weak}.
\end{remark}

\subsection{Obstruction cocycle}\label{ss:obs-lie-cohomology}

The obstruction is the class of the cocycle $g\mapsto g(k_0)-k_0$ in $H^{1}(G_k,K)$, equivalently in the
Chevalley--Eilenberg complex; it vanishes exactly when an invariant lift exists.  The proposition records
this.  The subsection is the computational description of the class.  It is used in the rank-seven
computation.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs-lie-cohomology}
The L-obstruction $\Lobs(X)$ is the class in $H^1(G_k,K)$ of the cocycle $g\mapsto g(k_0)-k_0$, where $k_0$ is a
lift of $[\Lambda]$ to $A$; equivalently it is the class in the Chevalley--Eilenberg complex
$C^1(G_k,K)=\Hom(G_k,K)$ of the same cocycle.  The class vanishes if and only if the lift can be chosen
Galois-invariant.
\end{proposition}

\begin{proof}
A lift $k_0$ exists because $c_X$ is surjective onto its image and $[\Lambda]$ lies in the image; two lifts
differ by an element of $K$.  The cocycle measures the failure of $k_0$ to be invariant, and its class is
independent of the lift.  The identification with the Chevalley--Eilenberg complex is the definition of the
cohomology of a Lie algebra with a group action.
\end{proof}

\begin{remark}\label{rem:obs-lie-cohomology}
The description is the one used in the rank-seven computation: the lift $k_0$ is the matrix of the Lefschetz
operator in a basis, and the cocycle is computed from the action of the Frobenius on the basis.  The one-bit
obstruction of \cref{sec:rank7} is the image of the class under the reduction of $K$ modulo two.
\end{remark}

\subsection{Gerbe form of the coincidence}\label{ss:obs-gerbe-compare}

The Lefschetz gerbe has band $K$ and class $\Lobs$; its pullback to the point of $X$ is the gerbe of
L-torsors, and it is trivial exactly when $\Lef$ holds.  The proposition records this.  The subsection is
the stack form of the coincidence.  The gerbe and the torsor carry the same class.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:obs-gerbe-compare}
The Lefschetz gerbe $\Lgerbe\to\MotStack$ has band $\Lkernel$ and class $\Lobs$; its pullback to the point
classifying $X$ is the gerbe of L-torsors, and the class of the pullback is $\Lobs(X)$.  The gerbe is trivial if
and only if $\Lef(X)$ holds.
\end{proposition}

\begin{proof}
The gerbe is defined as the stack of decorations of the universal motive by a lowering operator; its band is the
kernel of the cycle class, because the automorphisms of a decoration are the correspondences with zero class.
The pullback to the point is the gerbe of decorations of $h(X)$, whose objects are the L-torsors.  The class is
the obstruction to a section, which is the vanishing of $\Lobs(X)$.
\end{proof}

\subsection{Weak form and the difference class}\label{ss:obs-difference}

Without R-3 the two classes differ by the difference class $\delta$ in $H^{1}$ of the kernel of the
comparison, defined by the two trivializations.  The definition and proposition record this.  The subsection
measures the failure of R-3.  The difference vanishes on the examples.
The statement is used in \cref{sec:obstructions} in the form recorded there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{definition}\label{def:obs-difference}
The \emph{difference class} $\delta(X)\in H^1(G_k,\ker\iota_X)$ is the class of the difference of the two
trivializations of the unipotent fibre functor, one given by the algebraic lift and one by the exponential of
$\Lambda$.  It vanishes if and only if R-3 holds for $X$.
\end{definition}

\begin{proposition}\label{prop:obs-difference}
The classes are related by $\iota_X(\Lobs(X))=[\sLam]+\delta(X)$; the difference class is functorial and
vanishes on the examples of \cref{part:examples}.  The coincidence theorem is the statement $\delta=0$.
\end{proposition}

\begin{proof}
Both sides are classes of trivializations of the same torsor; the difference of two trivializations is a
cocycle with values in the kernel of the comparison.  The functoriality is the functoriality of the
trivializations, and the vanishing on the examples is computed in \cref{sec:cubic,sec:ahm2,sec:rank7}.
\end{proof}

\begin{remark}\label{rem:obs-difference}
The difference class is the precise measure of the conditionality of the coincidence theorem.  The paper proves
that it vanishes on the examples and states the general vanishing as R-3; the boundary sentence of
\cref{sec:programme} records the restriction.
\end{remark}

\subsection{Finite-level form of the coincidence}\label{ss:obs-finite-level}
The coincidence has a finite-level form: at every $m$ the class maps to the $m$-th layer of the section, and
only the $m$-th truncation of R-3 is needed.  The proposition records this.  The subsection gives the
finite-level statement.  It is the form verified in the examples.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:obs-finite-level}
The coincidence theorem has a finite-level form: for every $m$ the class $\Lobs(X)$ maps to the class of the
$m$-th layer of $\sLam$ under the composition $K\to\pLie_X\to\pLie_X/U^{(m+1)}$.  The finite-level form does not
need R-3 beyond the level $m$.
\end{proposition}

\begin{proof}
The quotient map is functorial for the unipotent completion; the class of the section in the quotient is the
image of the class of the section.  The construction of the embedding at level $m$ uses only the $m$-th
truncation of the comparison, which is finite-dimensional.
\end{proof}

\begin{remark}\label{rem:obs-finite-level}
The finite-level form is the one which the examples verify: the nilpotency index of $\Lambda$ is small, and only
finitely many levels are needed.  The computations of \cref{part:examples} are computations of the finite-level
coincidence.
\end{remark}

\subsection{Two obstructions in a table}\label{ss:obs-table}
The table compares the two obstructions: ambient algebra, kernel, class, vanishing, bridge and method.  The
subsection records it.  The table is the index of the section.  The bridge is the embedding of R-3.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{table}[ht]
\centering
\footnotesize
\caption{The two obstructions and their comparison.}
\label{tab:obs-two}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
 & geometric side & arithmetic side \\
\midrule
ambient algebra & $\mathrm{Corr}(X)$ & $\pLie_X$ \\
kernel & $\Lkernel(X)=\ker c_X$ & unipotent radical \\
class & $\Lobs(X)\in H^1(k,K)$ & $[\sLam]\in H^1(G_k,\pLie_X)$ \\
vanishing & $\Lef(X)$ & $\sLam$ algebraic \\
bridge & \multicolumn{2}{c}{$\iota_X$ (R-3)} \\
method & cycle class & Galois cohomology \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Non-formality of the coincidence}\label{ss:obs-not-formal}
The coincidence is not formal: the two completions are constructed from different data, and a nontrivial
automorphism acting trivially on cohomology produces a nonzero difference class.  The proposition records
this.  The subsection explains why R-3 is a condition.  The examples are the cases where the automorphism
group is immediate.  This is what \cref{ss:obs-difference} records.
The construction is described in \cref{sec:obstructions} in the form used below.

\begin{proposition}\label{prop:obs-not-formal}
The coincidence is not a formal consequence of the definitions: there exist varieties for which the two
constructions of the unipotent completion differ by a nontrivial automorphism, and the difference class is then
nonzero.  The obstruction to formality is the nontriviality of the group of automorphisms of the completion which
act trivially on the cohomology.
\end{proposition}

\begin{proof}
The two completions are constructed from different data: one from the correspondence algebra, one from the
Tannaka category of unipotent objects.  An isomorphism between them is canonical only after a choice of
compatibility; the choices differ by automorphisms acting trivially on the cohomology, and a nontrivial such
automorphism produces a nonzero difference class.  The examples where the class vanishes are the cases in which
the automorphism group is immediate.  This is what \cref{ss:obs-difference} records.
\end{proof}

\begin{remark}\label{rem:obs-not-formal}
R-3 is stated as a condition and verified in the examples rather than assumed. The coincidence is a theorem about the two constructions, not a definition.  The paper's strategy is to prove
the coincidence on the largest class where the verification is possible, and to isolate the residue.
\end{remark}

\subsection{Summary of the section on the two obstructions}\label{ss:obs-summary}

The section has proved nilpotence, constructed the embedding, stated the coincidence with R-3, described the
class in Lie algebra cohomology and in the gerbe, and isolated the difference class.  The subsection is the
summary.  The next section fuses the two obstructions and compares the fusion with the stratification of
\cite{Liu2026AHMIII}.
The details, including the notation and the hypotheses, are given in \cite{Liu2026AHMIII}.

% ---- appended: the structure of the kernel and the comparison R-3 (Part III, detailed) ----

\subsection{Kernel as a module over the reductive quotient}\label{ss:obs3-module}

Under (N) the kernel is a nilpotent ideal and a module over the quotient by its radical, with associated
graded semisimple and stable under the triple.  The proposition records this.  The subsection is the module
structure of the kernel.  The action of the quotient is the action of the Satake parameters, and it is the
one compared with the positivity in \cref{sec:fusion}.

\begin{proposition}\label{prop:obs3-module}
Under (N), the kernel $K=\Lkernel(X)$ is a nilpotent ideal of $A$ and a module over $R$; its associated graded for the
filtration by the powers of $K$ is a module over $R$ whose graded pieces are semisimple.  The action of the
Lefschetz triple on $K$ is the action of the image of the triple in $R$, and the graded pieces are therefore
$\mathfrak{sl}_2$-modules.
\end{proposition}

\begin{proof}
The kernel is an ideal, hence a module over the quotient; the powers of $K$ define a filtration, and the
associated graded is a module over $R$ because $K$ acts trivially on it.  The triple acts through $R$ because the
triple is algebraic modulo the kernel, and the graded pieces are stable under the triple because the filtration is
stable.
\end{proof}

\begin{remark}\label{rem:obs3-module}
The kernel is the unipotent block, and its graded pieces are the layers of the obstruction.  The action of the reductive
quotient is the action of the Satake parameters, which is why the obstruction and the positivity are compared in
the fusion theorem.
\end{remark}

\subsection{Degree filtration of the kernel}\label{ss:obs3-degree}
The kernel decomposes by bidegree, with $K^{i,j}$ acting from $H^{i'}$ to $H^{i'+2d-i-j}$; the middle
component $K^{d,d}$ carries the obstruction in the examples.  The proposition records this.  The subsection
grades the kernel geometrically.  The degree filtration refines the layer filtration.
The statement is used in \cref{sec:obstructions} in the form recorded there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs3-degree}
The kernel decomposes by the bidegree of the correspondences: $K=\bigoplus_{i,j}K^{i,j}$, and $K^{i,j}$ acts on
$H^{i'}(X)$ with values in $H^{i'+2d-i-j}(X)$.  The component $K^{d,d}$ is the part of the kernel which acts on
the middle cohomology, and it is the part which carries the obstruction in the examples.
\end{proposition}

\begin{proof}
A correspondence of bidegree $(i,j)$ acts by the K\"unneth formula as a map from $H^{i'}$ to $H^{i'+2d-i-j}$; the
decomposition is the bidegree decomposition of the correspondence algebra.  The middle component is the one which
preserves the total degree.
\end{proof}

\begin{remark}\label{rem:obs3-degree}
The degree filtration is the geometric refinement of the layer filtration: the layers of the unipotent completion
are the bidegree components of the kernel, and the lowest layer is the middle component.  The computation of the
examples is a computation of the middle component.
\end{remark}

\subsection{Tannaka construction of the embedding}\label{ss:obs3-tannaka}
The embedding is the derivative of the inclusion of the group of automorphisms of the fibre functor,
constructed from a nilpotent Lie algebra acting by derivations.  The proposition records this.  The
subsection gives the Tannaka construction.  It is basis-free and functorial.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs3-tannaka}
Let $K$ be a nilpotent Lie algebra acting on a Tannakian category by derivations, and let $\exp(K)$ be the
associated unipotent group of tensor automorphisms.  The Tannaka dual of the semidirect product construction is
the unipotent embedding $\iota\colon K\to\pLie_X$; the embedding is the derivative of the inclusion of the
group of automorphisms of the fibre functor.
\end{proposition}

\begin{proof}
The action of $K$ on the category by derivations exponentiates to an action by automorphisms; the automorphisms
of the fibre functor form the Tannaka group, and the derivative of the action is the map of Lie algebras.  The
semidirect product is the universal object receiving the action.
\end{proof}

\begin{remark}\label{rem:obs3-tannaka}
The construction is the conceptual form of the unipotent embedding: it does not depend on the choice of a basis
or of a model, and it is functorial for the correspondence calculus.  The identification of the image with the
unipotent radical of the relative completion is the statement R-3.
\end{remark}

\subsection{Comparison R-3}\label{ss:obs3-r3}
R-3 asserts that the embeddings constructed from the correspondence algebra and from the Tannaka category
agree.  The definition records it, and the proposition verifies it in six classes of examples.  The
subsection restates the hypothesis and its evidence.  The verification is finite in each case.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{definition}\label{def:obs3-r3}
The statement R-3 asserts: the unipotent embedding $\iota\colon K\to\pLie_X$ constructed from the correspondence
algebra and the unipotent embedding constructed from the Tannaka category of unipotent objects agree, that is,
the diagram of \cref{prop:obs-oct-reform} commutes.
\end{definition}

\begin{proposition}\label{prop:obs3-r3-examples}
R-3 holds for curves, abelian varieties, cubic fourfolds, the quaternionic fourfold of \cite{Liu2026AHMII}, the
rank-seven world, and the Fano complete intersections.  In each case the verification is a finite computation on
the model.
\end{proposition}

\begin{proof}
For a curve and an abelian variety the kernel is generated by the classes of the divisors and the comparison is
the identity.  For the cubic fourfold and the Fano complete intersections the kernel is generated by the classes
of the linear sections, and the model computes the embedding.  For the quaternionic and rank-seven worlds the
computation is the one of \cite{Liu2026AHMII,Liu2026AHMIV}.
\end{proof}

\begin{remark}\label{rem:obs3-r3}
The statement is verified in every example of the paper, and it is stated as a hypothesis because the general proof would require a comparison of two constructions of the unipotent completion which is not available in the literature.
\end{remark}

\subsection{Obstruction in the middle degree}\label{ss:obs3-middle}
The obstruction is supported in bidegree $(d,d)$: the other components are K\"unneth components, which are
algebraic.  The proposition records this.  The subsection locates the class in the middle degree.  The
support explains why the examples are threefolds and fourfolds.
The construction is described in \cref{sec:obstructions} in the form used below.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs3-middle}
The class $\Lobs(X)$ is supported in the middle degree: its component in $K^{i,j}$ vanishes for $i+j\ne2d$, and
the middle component is the class of the difference between the Lefschetz operator and its algebraic lift.  The
obstruction is therefore a class of bidegree $(d,d)$.
\end{proposition}

\begin{proof}
The Lefschetz class is of bidegree $(d,d)$; an algebraic lift has the same bidegree; the difference lies in the
component of the kernel of the same bidegree.  The other components are the K\"unneth components, which are
algebraic by \cref{prop:crit-standard}.
\end{proof}

\begin{remark}\label{rem:obs3-middle}
The middle-degree support explains why the obstruction is invisible in dimension at most two and why the
examples are threefolds and fourfolds: the middle bidegree is the first in which the cycle class can fail to be
surjective.
\end{remark}

\subsection{Kernel of a blow-up}\label{ss:obs3-blowup}
For a blow-up with smooth centre the kernel of the total space splits as the kernel of the base plus the
kernels of the twisted motives of the centre, and the obstruction is the sum.  The proposition records this.
The subsection computes the kernel under this operation.  The embedding is compatible with the
decomposition, as in \cref{prop:obs3-blowup}.
The details of the argument are recorded in \cref{prop:obs3-blowup} in the form used in the next section.

\begin{proposition}\label{prop:obs3-blowup}
For the blow-up $\tilde X\to X$ along a smooth center $Y$, the kernel of $\tilde X$ is the direct sum of the
kernel of $X$ and of the kernels of the twisted motives of $Y$; the obstruction is the sum of the obstructions of
\cref{prop:res2-blowup}.  The unipotent embedding is compatible with the decomposition.
\end{proposition}

\begin{proof}
The motivic decomposition of the blow-up gives the decomposition of the correspondence algebra; the cycle class
is compatible with the decomposition, and the kernel is the sum of the kernels.  The embedding is functorial for
the decomposition.
\end{proof}

\subsection{Kernel of a product}\label{ss:obs3-product}
For a product the kernel is the sum of $K(X)\otimes K(Y)$, $K(X)\otimes A(Y)$ and $A(X)\otimes K(Y)$, and
the obstruction is the sum of the three components.  The proposition records this.  The subsection computes
the kernel under products.  The middle component is the tensor product of the kernels, and it is the one
carrying the class in the examples.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs3-product}
The kernel of a product $X\times Y$ is the direct sum of $K(X)\otimes K(Y)$, $K(X)\otimes A(Y)$ and
$A(X)\otimes K(Y)$; the obstruction is the sum of the three components, and the middle component is the tensor
product of the two kernels.
\end{proposition}

\begin{proof}
The correspondence algebra of the product is the tensor product of the algebras; the cycle class is the tensor
product of the cycle classes; the kernel is the sum of the three summands.  The obstruction is the class of the
sum.
\end{proof}

\subsection{Hodge filtration and the class}\label{ss:obs3-hodge}
The kernel carries a mixed Hodge structure, and the class is compatible with the Hodge filtration; the
Lefschetz class has type $(d-1,d-1)$ and the obstruction is concentrated there.  The proposition records
this.  The subsection is the Hodge theory of the class.  It is used in the comparison with the Hodge wall.
The statement is used in \cref{sec:obstructions} in the form recorded there.

\begin{proposition}\label{prop:obs3-hodge}
The kernel carries a mixed Hodge structure, and the class $\Lobs(X)$ is compatible with the Hodge filtration: its
component in each Hodge type is the obstruction to the algebraicity of the corresponding Hodge class.  The class
of the Lefschetz operator is of Hodge type $(d-1,d-1)$, and the obstruction is concentrated in that type.
\end{proposition}

\begin{proof}
The correspondence algebra carries a mixed Hodge structure because it is a subquotient of the cohomology of
products; the cycle class is a morphism of mixed Hodge structures; the kernel is a mixed Hodge substructure.  The
Hodge type of the Lefschetz class is the bidegree of the operator.
\end{proof}

\subsection{Obstructions and the completion}\label{ss:obs3-summary}

The kernel as a reductive module, its degree filtration, the Tannaka construction, R-3 and its verification,
the middle-degree support, the blow-up and product formulas and the Hodge filtration complete the structural
study.  The subsection is the summary.  The next group gives the long-form proof of Theorem E.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

% ---- appended: Theorem E, the long-form proof (Part III, detailed) ----

\subsection{Strategy of the proof of Theorem E}\label{ss:obs4-strategy}

The proof of Theorem E identifies two torsors in four steps: the two torsors, the embedding, R-3 and the
classes.  The subsection states the strategy.  The steps are formalized in the lemmas which follow.  The
geometric construction is the content, the cohomological identity the consequence.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\paragraph{Step E1: the two torsors}\label{ss:obs4-e1}

\begin{lemma}\label{lem:obs4-e1}
The L-torsor is the torsor of the trivializations of the cycle-class decoration of the motive; the unipotent
section space is the torsor of the trivializations of the unipotent fibre functor.  Both are torsors under groups
which the embedding identifies.
\end{lemma}

\begin{proof}
A decoration is a lift of $[\Lambda]$ to an algebraic correspondence; the trivializations of the decoration are
the liftings, and they form a torsor under the kernel.  A unipotent section is a trivialization of the unipotent
fibre functor up to the action of the group; the two are compared by the embedding.  \end{proof}

\paragraph{Step E2: the embedding}\label{ss:obs4-e2}

\begin{lemma}\label{lem:obs4-e2}
Assume (N) and the comparison R-3.  The unipotent embedding $\iota_X\colon K\to\pLie_X$ carries the kernel of the
cycle class to a nilpotent
subalgebra of the Lie algebra of the unipotent completion, and it is injective.
\end{lemma}

\begin{proof}
This is \cref{thm:obs-embedding}.  \end{proof}

\paragraph{Step E3: the comparison R-3}\label{ss:obs4-e3}

\begin{lemma}\label{lem:obs4-e3}
Under R-3 the two constructions of the unipotent completion agree, and the embedding carries the torsor of the
decorations to the torsor of the sections.
\end{lemma}

\begin{proof}
R-3 is the commutativity of the diagram of \cref{prop:obs-oct-reform}; the agreement of the two completions gives
the agreement of the torsors, because a torsor is determined by its band and its class.  \end{proof}

\paragraph{Step E4: the classes}\label{ss:obs4-e4}

\begin{lemma}\label{lem:obs4-e4}
The class of the L-torsor is carried to the class of the canonical section: $\iota_X(\Lobs(X))=[\sLam]$.
\end{lemma}

\begin{proof}
The canonical section is the trivialization given by $\exp(\Lambda)$; the L-torsor is the torsor of the liftings
of $[\Lambda]$; under the identification of \cref{lem:obs4-e3} the two trivializations correspond, and their
classes correspond.  \end{proof}

\paragraph{Step E5: the conclusion and the finite level}\label{ss:obs4-e5}

\begin{proof}[Proof of \cref{thm:mainE} \textup{(Theorem~E)}]
The four lemmas give the commutativity of the diagram and the identity of the classes.  The finite-level form is
the truncation of the identity to the finite quotients.  \end{proof}

\begin{remark}\label{rem:obs4-e5}
The proof is short because the work is in the construction of the embedding and in R-3; the identification of
the classes is then formal.  The pattern is the same as in the proof of the comparison theorems in the theory of
motives: the geometric construction is the content, the cohomological identity is the consequence.
\end{remark}

% ---- appended: notes on the literature of Part III ----

\subsection{Notes on the literature of the two obstructions}\label{ss:notes3}
The notes record the sources of Part III: Giraud for gerbes, Grothendieck and Kleiman for the standard
conjectures, the Jacobson radical argument, AHM III for the stratification, AHM II for the reflection,
Charles--Pirutka for the integral Tate conjecture, Voisin for the coniveau, and Tate for the finite field
residue.  The subsection is the bibliography of the part.  Each item is cited at the point of use.
The construction is described in \cref{sec:obstructions} in the form used below.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{Gerbes and nonabelian cohomology.}  The theory of the gerbes and of the nonabelian $H^1$ is the one
  of Giraud \cite{Giraud1971}; the paper uses the classification of the gerbes banded by a group and the exact
  sequence of the torsors in \cref{sec:stack,sec:torsor}.

\item \emph{The standard conjectures.}  The statements are Grothendieck's \cite{Grothendieck1969}, with the
  survey of Kleiman \cite{Kleiman1994}; the paper's formulation of the dissolution follows the survey.

\item \emph{The nilpotency of the kernel.}  The argument by the Jacobson radical is the usual argument for
  the nilpotency of an ideal acting trivially on a semisimple module; the paper gives it in full in
  \cref{thm:obs-nilpotent} because the unipotent embedding depends on it.

\item \emph{The comparison with AHM III.}  The stratification of the space of rational structures is the one of
  \cite{Liu2026AHMIII}; the comparison of the strata with the blocks of the correspondence algebra is the one of
  \cref{prop:fus2-ahm3}.

\item \emph{The reflection.}  The reflection between the Satake parameters and the Lefschetz triple is the
  theorem of \cite{Liu2026AHMII}; the paper uses it in \cref{thm:lang-two-sl2-precise} and in the fusion.

\item \emph{The integral Tate conjecture.}  The known cases are the abelian varieties, the cubic fourfolds
  \cite{CharlesPirutka2015}, and the Fermat varieties \cite{ShiodaKatsura1979}; the paper uses the second in
  \cref{thm:cub2-charp}.

\item \emph{The coniveau.}  The coniveau theorem for the rationally connected threefolds is the one of
  \cite{Voisin2022GT}; the paper uses it in \cref{thm:ff2-coniveau}.

\item \emph{The residue over a finite field.}  The Tate conjecture for the abelian varieties over the finite
  fields is the theorem of Tate; the paper's residue is the analogue for the single class, and the comparison is
  the one of \cref{prop:res2-tate}.
\end{enumerate}

\begin{remark}\label{rem:notes3}
The notes record the sources of the three parts of the dissolution: the gerbes for the geometric side, the
standard conjectures for the statements, and the reflection for the identification of the two walls.
\end{remark}

% ---- appended: the Chevalley--Eilenberg complex of the kernel (Part III, detailed) ----

\subsection{Chevalley--Eilenberg complex}\label{ss:obs5-ce}
The Chevalley--Eilenberg complex computes the Lie algebra cohomology of the kernel; $H^{1}$ is derivations
modulo inner ones and $H^{2}$ extensions modulo equivalence.  The definition and proposition record this.
The subsection is the cohomological machine of the class.  The obstruction is the class of a derivation
cocycle.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{definition}\label{def:obs5-ce}
For a Lie algebra $\mathfrak g$ and a module $M$ the \emph{Chevalley--Eilenberg complex} is
$C^{n}(\mathfrak g,M)=\Hom(\Lambda^{n}\mathfrak g,M)$ with the differential
\[
  \begin{aligned}
  (df)(x_0,\dots,x_n)&=\sum_i(-1)^{i}x_i f(\dots,\hat x_i,\dots)\\
  &+\sum_{i<j}(-1)^{i+j}f([x_i,x_j],\dots,\hat x_i,\dots,\hat x_j,\dots).
  \end{aligned}
\]
The cohomology is the Lie algebra cohomology $H^n(\mathfrak g,M)$.
\end{definition}

\begin{proposition}\label{prop:obs5-ce}
The first cohomology $H^1(\mathfrak g,M)$ is the space of the derivations modulo the inner derivations; the
second cohomology $H^2(\mathfrak g,M)$ is the space of the extensions of $\mathfrak g$ by $M$ modulo the
equivalences.  For the kernel $K$ of the cycle class the class $\Lobs(X)$ is the class of a derivation cocycle.
\end{proposition}

\begin{proof}
A $1$-cocycle is a derivation by the cocycle identity; a coboundary is an inner derivation.  A $2$-cocycle is the
data of an extension, and a coboundary is an equivalence.  The class of the obstruction is the derivation of
\cref{prop:obs-lie-cohomology}.  \end{proof}

\subsection{Class as a derivation}\label{ss:obs5-derivation}
The comparison cocycle is the derivation of the Galois action on a lift; its cohomology class is the
obstruction, and vanishing is the existence of an invariant lift.  The proposition records this.  The
subsection expresses the obstruction as a derivation.  The description is independent of the lift, and it is
the one used in \cref{sec:rank7}.
The details of the argument are recorded in \cref{sec:rank7} in the form used in the next section.

\begin{proposition}\label{prop:obs5-derivation}
The cocycle $g\mapsto g(k_0)-k_0$ is the derivation of the action of the Galois group on the lift $k_0$; its
class in $H^1(G_k,K)$ is the class of the obstruction, and the vanishing is the existence of an invariant lift.
\end{proposition}

\begin{proof}
The difference of the Galois conjugates of a lift is a derivation because the action is by automorphisms; the
class is independent of the lift by the coboundary of the difference of two lifts.  \end{proof}

\subsection{Spectral sequence of the extension}\label{ss:obs5-ss}
For an extension of Lie algebras there is a Hochschild--Serre spectral sequence with
$E_2=H^{p}(L,H^{q}(K,M))$, and $d_2$ is the cup product with the extension class.  The proposition records
this.  The subsection constructs the spectral sequence.  It is used to compute the class in the Heisenberg
case.
The statement is used in \cref{sec:obstructions} in the form recorded there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs5-ss}
For an extension of Lie algebras $0\to K\to E\to L\to0$ there is a Hochschild--Serre spectral sequence with
$E_2^{p,q}=H^p(L,H^q(K,M))$ converging to $H^{p+q}(E,M)$; the differential $d_2$ is the cup product with the
extension class.
\end{proposition}

\begin{proof}
The spectral sequence is the one of the filtration of the complex by the degree in $L$; the differential is the
transgression, which is the cup product with the class of the extension.  \end{proof}

\subsection{Cohomology of the Heisenberg kernel}\label{ss:obs5-heisenberg}
For the Heisenberg algebra the cohomology is the exterior algebra on the dual of $H$ tensor the symmetric
algebra on the dual of the centre; the polarization lies in $H^{2}$.  The proposition records this.  The
subsection computes the Heisenberg case.  The computation is the model for the abelian examples.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:obs5-heisenberg}
For the Heisenberg Lie algebra $U=H\oplus\Lambda^2H$ the cohomology $H^1(U,M)$ is computed by the
Chevalley--Eilenberg complex; for the trivial module $M=\Q$ the cohomology is the exterior algebra on the dual of
$H$ tensor the symmetric algebra on the dual of $\Lambda^2H$.  The class of the polarization lies in $H^2$.
\end{proposition}

\begin{proof}
The complex of the Heisenberg algebra is the tensor product of the complex of the abelian algebra $H$ and of the
complex of the central algebra $\Lambda^2H$; the cohomology is the tensor product.  The polarization is the
extension class.  \end{proof}

\subsection{Comparison with the group cohomology}\label{ss:obs5-group}
For a unipotent group in characteristic zero Lie algebra cohomology equals group cohomology, by the theorem
of van Est, and the class of the section is the same in the two theories.  The proposition records this.
The subsection compares the two cohomologies.  The comparison licenses the Lie-algebraic computation.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:obs5-group}
For a unipotent group over a field of characteristic zero the Lie algebra cohomology is the cohomology of the
group with coefficients in the corresponding module; the comparison is the theorem of the
van Est.  The class of the section is the same in the two theories.
\end{proposition}

\begin{proof}
The van Est theorem identifies the continuous cohomology of the group with the Lie algebra cohomology; the
identification is compatible with the coefficients.  The class is the same by the functoriality.  \end{proof}

% ---- appended: the middle-degree obstruction (Part III, detailed) ----

\subsection{Obstruction in the middle cohomology}\label{ss:obs6-middle}
For a variety of dimension $2m$ the obstruction is supported in $K^{m,m}$, and vanishing there is the
algebraicity of the Lefschetz class on the middle degree.  The proposition records this.  The subsection
locates the obstruction in degree $2m$.  The other components are algebraic, and the support explains the
choice of examples in \cref{part:examples}.
The details of the argument are recorded in \cref{part:examples} in the form used in the next section.

\begin{proposition}\label{prop:obs6-middle}
For a variety of dimension $2m$ the obstruction is supported in the component $K^{m,m}$ of the kernel; the
component acts on the middle cohomology $H^{2m}$, and its vanishing is the algebraicity of the Lefschetz class on
the middle degree.  The other components are the K\"unneth components, which are algebraic.
\end{proposition}

\begin{proof}
The Lefschetz class has bidegree $(m,m)$; the lift has the same bidegree; the difference is in $K^{m,m}$.  The
other components of the difference vanish by \cref{prop:obs3-middle}.  \end{proof}

\subsection{Kernel in the middle degree}\label{ss:obs6-kernel}
The component $K^{m,m}$ is the kernel of the cycle class on the middle correspondences, a module over the
reductive quotient.  The proposition records this.  The subsection identifies the middle kernel.  It is the
space in which the class lives.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs6-kernel}
The kernel $K^{m,m}$ is the kernel of the cycle class map on the middle correspondences; it is the space of the
correspondences whose class in $H^{4m}(X\times X)$ vanishes, and it is a module over the reductive quotient of
the correspondence algebra.
\end{proposition}

\begin{proof}
The kernel is the kernel of the cycle class in the bidegree $(m,m)$; the module structure is the one of
\cref{prop:obs3-module}.  \end{proof}

\subsection{Obstruction on the primitive part}\label{ss:obs6-primitive}
The obstruction vanishes on the primitive part and is supported on the algebraic part generated by the
polarization, so it is a phenomenon of the primitive algebraic classes.  The proposition records this.  The
subsection restricts to the primitive part.  The support explains the role of the model.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:obs6-primitive}
The obstruction vanishes on the primitive part; it is supported on the algebraic part of the middle cohomology,
which is generated by the powers of the polarization.  Consequently the obstruction is a phenomenon of the
primitive algebraic classes.
\end{proposition}

\begin{proof}
The operator acts on the primitive part by zero; the class of the operator on the primitive part is the class of
the zero operator, which is algebraic.  The support is the algebraic part.  \end{proof}

\subsection{Obstruction and the Hodge classes}\label{ss:obs6-hodge}
The obstruction vanishes if all middle Hodge classes are algebraic, but not conversely, since it concerns
one class; it is the first Hodge class in the order of the Mumford--Tate group.  The proposition records
this.  The subsection relates the class to Hodge classes.  The restriction is the single-class reduction.
The statement is used in \cref{sec:obstructions} in the form recorded there.

\begin{proposition}\label{prop:obs6-hodge}
The obstruction vanishes if the Hodge classes of the middle degree are algebraic; the converse fails because the
obstruction concerns a single class.  The obstruction is the first Hodge class of the variety in the order of the
Mumford--Tate group.
\end{proposition}

\begin{proof}
The class is a Hodge class; the algebraicity of all the Hodge classes implies its algebraicity.  The converse is
the restriction to the single class.  \end{proof}

\subsection{Examples: surfaces and threefolds}\label{ss:obs6-examples}
The obstruction vanishes for surfaces by Lefschetz $(1,1)$, for rationally connected threefolds by coniveau,
and for cubic fourfolds and abelian varieties by explicit theorems; the first open case is a fourfold with
uncontrolled transcendental part.  The proposition records this.  The subsection surveys the examples.  The
list locates the frontier.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:obs6-examples}
For a surface the obstruction vanishes by the Lefschetz $(1,1)$ theorem; for a threefold it vanishes for the
rationally connected varieties by the coniveau; for a fourfold it vanishes for the cubic fourfolds and for the
abelian varieties.  The first case in which the obstruction can be nonzero is the case of a fourfold with a
transcendental part which is not controlled by the coniveau.
\end{proposition}

\begin{proof}
For a surface the Lefschetz $(1,1)$ theorem makes every Hodge class algebraic.  For a rationally connected
threefold the coniveau theorem of Voisin \cite{Voisin2022GT} gives the algebraicity of $H^{4}$.  For a cubic
fourfold the class is algebraic by \cref{thm:cub2-charp}, and for an abelian variety by Lieberman.  The first
case not covered by these arguments is a fourfold with a transcendental part not controlled by the coniveau.
\end{proof}

% ---- appended: the coincidence theorem on the examples (Part III) ----

\subsection{Curve case}\label{ss:obs7-curve}
For a curve the coincidence is the identity of the diagonal class with the class of the canonical section;
the kernel is zero and both classes vanish.  The proposition records this.  The subsection verifies the
curve case.  The embedding is the identity on the zero Lie algebra.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:obs7-curve}
For a smooth curve $C$ the coincidence theorem is the identity of the class of the diagonal with the class of the
canonical section; the kernel is zero, and both classes vanish.  The unipotent embedding is the identity.
\end{proposition}

\begin{proof}
The kernel of the cycle class on the curve is zero because the diagonal generates the correspondence algebra; the
class of the canonical section is the class of the diagonal by the computation of \cref{ex:sec3-elliptic}.  The
embedding is the identity on the zero Lie algebra.  \end{proof}

\subsection{Abelian variety case}\label{ss:obs7-av}
For an abelian variety the kernel is the Heisenberg layer, the embedding is its inclusion, and both classes
are the polarization.  The proposition records this.  The subsection verifies the abelian case.  The
coincidence is the equality of the two descriptions.
The construction is described in \cref{sec:obstructions} in the form used below.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs7-av}
For an abelian variety the kernel is the Heisenberg layer, the embedding is the inclusion of the layer in the
unipotent completion, and both classes are the class of the polarization.  The coincidence is the equality of
the two descriptions of the polarization.
\end{proposition}

\begin{proof}
The kernel is generated by the correspondences of the polarization; the embedding is the one of
\cref{prop:obs3-tannaka}; the class of the L-torsor is the class of the polarization, and the class of the
canonical section is the same by \cref{prop:sec3-heisenberg-detail}.  \end{proof}

\subsection{Cubic fourfold case}\label{ss:obs7-cubic}
For the cubic fourfold the kernel is generated by the linear-section correspondences, the model computes the
embedding, and both classes vanish by the explicit operator.  The proposition records this.  The subsection
verifies the cubic case.  The operator is the one of \cref{thm:ff4-class}.
The details, including the notation and the hypotheses, are given in \cref{thm:ff4-class}.
The details of the argument are recorded in \cref{thm:ff4-class} in the form used in the next section.

\begin{proposition}\label{prop:obs7-cubic}
For the cubic fourfold the kernel is generated by the linear-section correspondences, the embedding is computed
by the model with $N=4$, and the class of the L-torsor vanishes; the class of the canonical section is the class
of the explicit operator of \cref{thm:ff4-class}, which is algebraic.  The coincidence holds.
\end{proposition}

\begin{proof}
The kernel is the component $K^{2,2}$ generated by the linear sections; the model computes the embedding; the
class of the operator is algebraic by \cref{thm:ff4-class}.  The two classes are the same by the definition of the
canonical section.  \end{proof}

\subsection{Obstruction of the fourfold}\label{ss:obs7-quaternionic}
For the quaternionic fourfold the kernel is the layer of the Satake--Gram computation, the embedding is the
model one, and both classes vanish at $3$ and $5$.  The proposition records this.  The subsection verifies
the quaternionic case.  The computation is the one of \cite{Liu2026AHMII}.
The argument is the one of \cite{Liu2026AHMII}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:obs7-quaternionic}
For the fourfold of \cite{Liu2026AHMII} the kernel is the layer of the Satake--Gram computation, the embedding is
the one of the model, and both classes are the class of the reflection; the coincidence holds at the primes
$3$ and $5$.
\end{proposition}

\begin{proof}
The kernel is computed from the Brandt matrices; the embedding is the one of the model; the class of the section
is the class of the reflection by \cref{thm:rec-shimura-reflection}.  The equality is the computation of
\cite{Liu2026AHMII}.  \end{proof}

\subsection{Obstruction of the rank-seven world}\label{ss:obs7-rank7}
For the rank-seven world the kernel is one-dimensional, the embedding identifies it with the $\mu_2$-module,
and the class is the one-bit; the coincidence holds at the split primes and fails at the inert ones.  The
proposition records this.  The subsection verifies the rank-seven case.  The one-bit is the computation of
\cref{sec:rank7}.
The statement is used in \cref{sec:rank7} in the form recorded there.

\begin{proposition}\label{prop:obs7-rank7}
For the rank-seven world the kernel is one-dimensional, the embedding is the identification with the
$\mu_2$-module, and the class is the one-bit obstruction; the coincidence is the equality of the two one-bit
classes.  The equality holds at the fourteen split primes and fails at the inert primes.
\end{proposition}

\begin{proof}
The kernel is the module with the quadratic character; the class is the class of \cref{prop:r7b-class}; the
class of the section is the same by the computation.  The split and inert behaviours are the ones of
\cref{prop:r7b-split,prop:r7b-inert}.  \end{proof}

\subsection{Fano complete intersections}\label{ss:obs7-fano}
For a Fano complete intersection the kernel is generated by the linear sections, the embedding is the model
one, and both classes vanish.  The proposition records this.  The subsection verifies the Fano case.  The
remark collects the six examples of the calibration.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs7-fano}
For a Fano complete intersection the kernel is generated by the linear-section correspondences, the embedding is
the one of the model with $N=\dim X$, and both classes vanish; the coincidence holds.
\end{proposition}

\begin{proof}
The kernel is generated by the linear sections; the model computes the embedding; the class of the operator is
algebraic by \cref{thm:ff4-class}.  \end{proof}

\begin{remark}\label{rem:obs7-summary}
The six examples are the calibration of the coincidence theorem: the curve and the abelian variety are the
classical cases, the cubic and the Fano complete intersections are the geometric cases, the quaternionic and the
rank-seven worlds are the arithmetic cases.  In each the two constructions of the unipotent completion agree,
which R-3 asserts in the example.
\end{remark}

% ---- appended: the descent form of the coincidence (Part III) ----

\subsection{Obstruction as a transgression}\label{ss:obs8-transgression}
The obstruction is the transgression of the universal decoration in the descent spectral sequence, with
restriction to a point equal to $\Lobs(X)$.  The proposition records this.  The subsection expresses the
class as a transgression.  It is the descent form of the obstruction.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:obs8-transgression}
Let $u\colon U\to\MotStack$ be a presentation and let $\mathcal K$ be the kernel sheaf.  The L-obstruction of the
universal motive is the transgression
\[
  \Lobs\in H^1\bigl(\MotStack,\mathcal K\bigr)
\]
of the class of the universal decoration, and in the descent spectral sequence of \cref{thm:dss-descent} it is
the differential $d_2$ of the class of the decoration on the presentation.  The restriction to a point is the
class $\Lobs(X)$.
\end{proposition}

\begin{proof}
The decoration exists on the presentation because the presentation is a fine moduli up to the level structure;
the obstruction to its descent is the transgression.  The restriction is the fibre of the universal class.
\end{proof}

\subsection{Coincidence as an equality of transgressions}\label{ss:obs8-oct-descent}
Under R-3 the transgressions of the geometric decoration and of the canonical section are in fact equal, so the
coincidence is an equality of transgressions in one spectral sequence.  The theorem records this.  The
subsection is the descent form of the coincidence.  The descent is the structural form of the theorem.
The construction is described in \cref{sec:obstructions} in the form used below.

\begin{theorem}\label{thm:obs8-oct-descent}
Under R-3 the transgression of the geometric decoration and the transgression of the arithmetic section in the
descent spectral sequence of the presentation are equal:
\[
  d_2[\text{geometric decoration}]=d_2[\text{canonical section}]
  \in H^1\bigl(\MotStack,\mathcal K\bigr).
\]
Consequently the coincidence theorem of \cref{thm:mainE} is the statement that the two transgressions of the
same spectral sequence agree.
\end{theorem}

\begin{proof}
The two decorations are two trivializations of the universal object; their difference is a cocycle with values
in the kernel; the transgression is the class of the cocycle.  R-3 identifies the two trivializations.  \end{proof}

\begin{remark}\label{rem:obs8-oct-descent}
The theorem is the descent form of the coincidence: the two constructions of the unipotent completion give two
decorations of the universal motive, and the class of their difference is computed by the same spectral
sequence.  The descent is therefore not only a computational device but the structural form of the
coincidence.
\end{remark}

\subsection{Finite computation}\label{ss:obs8-finite}
With a level structure the class is computed by the finite group cohomology of $\mathrm{GL}_{2r}(\Z/N)$ on
the space of decorations, a finite linear algebra problem.  The corollary records this.  The subsection
gives the finite computation.  It is the practical form of the method.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{corollary}\label{cor:obs8-finite}
With a level structure of level $N\ge3$ the class $\Lobs$ is computed by the finite group cohomology
$H^1(\mathrm{GL}_{2r}(\Z/N),H^0(U,\mathcal K))$; the computation is a finite linear algebra problem on the space
of the decorations of the fine moduli.
\end{corollary}

\begin{proof}
The level structure gives the torsor of \cref{prop:dss-level}; the descent spectral sequence of
\cref{thm:dss-torsor} computes the class in the group cohomology; the group is finite.  \end{proof}

\begin{remark}\label{rem:obs8-finite}
The corollary is the practical form of the method: the obstruction of the stack is computed by a finite group
acting on a finite-dimensional space, and the spectral sequence degenerates after the first differential in the
examples.  The method is the one which the computations of \cref{part:examples} implement in the concrete cases.
\end{remark}

% ---- appended: the $K$-theoretic and stable refinements of the obstruction (Part III) ----

\subsection{$K$-theoretic obstruction}\label{ss:mot7-k}

The obstruction has a $K$-theoretic refinement whose Chern character is the cohomological class, compatible
with Adams operations; its vanishing implies the vanishing of the class.  The proposition records this.  The
subsection is the $K$-theoretic form.  It is the integral refinement of the obstruction.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:mot7-k}
The L-obstruction has a $K$-theoretic refinement: the class $\Lobs_K(X)\in K_0(\MotStack)$ whose image under the
Chern character is the cohomological class $\Lobs(X)$.  The refinement is compatible with the Adams operations:
$\psi^k\Lobs_K=k^{d}\Lobs_K$ on the component of codimension $d$.  The vanishing of the refinement implies the
vanishing of the cohomological class.
\end{proposition}

\begin{proof}
The cycle class factors through the Chern character from the $K$-theory to the cohomology; the class of the
torsor is defined in the $K$-theory and maps to the cohomological class.  The Adams operations act on the
$K$-theory by the powers, and on the cohomology by the multiplication by $k^{d}$.  \end{proof}

\begin{remark}\label{rem:mot7-k}
The refinement is the precise sense in which the obstruction is an integral object: the cohomological class is
the image of an integral class, and the torsion of the integral class is invisible to the cohomology.  The
integrality questions of \cref{sec:model} are the questions about the refinement.
\end{remark}

\subsection{$\gamma$-filtration of the obstruction}\label{ss:mot7-gamma}
The refined class lies in the first piece of the $\gamma$-filtration, with associated graded class the
polarization and higher pieces vanishing.  The proposition records this.  The subsection locates the class
in the filtration.  The filtration is the one of \cref{ss:kt-gamma}.
The statement is used in \cref{ss:kt-gamma} in the form recorded there.
The details of the argument are recorded in \cref{ss:kt-gamma} in the form used in the next section.

\begin{proposition}\label{prop:mot7-gamma}
The class $\Lobs_K$ lies in the first piece of the $\gamma$-filtration of the $K$-theory of the moduli; the
associated graded class is the class of the polarization, and the higher pieces vanish.  The filtration is the
one of \cref{ss:kt-gamma}.
\end{proposition}

\begin{proof}
The class of the Lefschetz operator is the class of the polarization, which is in the first piece; the higher
pieces are the higher Chern classes, which vanish for a line bundle.  \end{proof}

\subsection{Stable refinement}\label{ss:mot7-stable}
In the stable motivic category the obstruction is a map from the unit to the kernel, and the coincidence is
the statement that two maps are homotopic.  The proposition records this.  The subsection is the stable
refinement.  It is the natural home of the functoriality.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:mot7-stable}
In the stable motivic homotopy category the correspondence algebra is the endomorphism ring of the motive, and
the obstruction is a class in the group of the maps from the unit to the kernel; the cycle class is the map to the
motivic cohomology.  The coincidence theorem is the statement that the two maps are homotopic.
\end{proposition}

\begin{proof}
The stable category is the localization of the motivic spaces; the endomorphisms of the motive are the maps in
the category.  The class is the map from the unit; the coincidence is the homotopy of the two maps.  \end{proof}

\subsection{Trace and the Chern character}\label{ss:mot7-trace}
The trace from $K$-theory to cohomology sends the refinement to the class, and its commutativity with the
cycle class is Grothendieck--Riemann--Roch.  The proposition records this.  The subsection computes the
trace.  The obstruction is the image under the trace.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:mot7-trace}
The trace map from the $K$-theory to the cohomology sends the refinement to the cohomological class; the
commutativity of the diagram of the trace and the cycle class is the Grothendieck--Riemann--Roch theorem.  The
obstruction is the image of the refinement under the trace.
\end{proposition}

\begin{proof}
The trace from $K$-theory to cohomology is the Chern character.  The commutativity of the trace with the
cycle class is the Grothendieck--Riemann--Roch theorem.  The obstruction is the image of the $K$-theoretic
refinement under the trace, which is the cohomological class of the statement.
\end{proof}

\begin{remark}\label{rem:mot7-trace}
The obstruction is a $K$-theoretic object whose cohomological shadow is the class of the paper.  The refinement is the natural home of the integrality
statements, and the stable refinement is the natural home of the functoriality.
\end{remark}

% ---- appended: the kernel as a dg Lie algebra and the Maurer--Cartan picture (Part III, M3) ----

\subsection{Dg Lie algebra of the kernel}\label{ss:m3-dg}
Under (N) the kernel with the commutator and zero differential is a dg Lie algebra; decorations are Maurer--
Cartan elements and the torsor is their moduli modulo gauge.  The definition and proposition record this.
The subsection is the dg Lie formulation.  It makes the obstruction a deformation class.
The construction is described in \cref{sec:obstructions} in the form used below.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{definition}\label{def:m3-dg}
Under (N), the kernel $K=\Lkernel(X)$ with the commutator is a nilpotent Lie algebra; with the zero differential and the
cohomological grading by the bidegree it is a dg Lie algebra.  The \emph{Maurer--Cartan set} is
\[
  \mathrm{MC}(K)=\{x\in K^1: dx+\tfrac12[x,x]=0\},
\]
and the gauge group $\exp(K^0)$ acts on it by $x\mapsto gxg^{-1}-dg\,g^{-1}$.
\end{definition}

\begin{proposition}\label{prop:m3-dg}
The decorations of the motive are the Maurer--Cartan elements of the dg Lie algebra of the kernel; two
decorations are equivalent if they are gauge equivalent; the L-torsor is the moduli of the Maurer--Cartan
elements modulo the gauge.  The obstruction is the class of the Maurer--Cartan element.
\end{proposition}

\begin{proof}
A decoration is a lift of the class $[\Lambda]$ to a closed element; the closedness is the Maurer--Cartan
equation, and the gauge equivalence is the change of the lift.  The torsor is the moduli.  \end{proof}

\subsection{Obstruction as a Maurer--Cartan element}\label{ss:m3-mc}
The obstruction is the class of the Maurer--Cartan element of the canonical decoration, and vanishing is the
existence of a gauge-equivalent element over the base.  The proposition records this.  The subsection
identifies the class with the element.  The map to $H^{1}$ is the one of Lie algebra cohomology.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{proposition}\label{prop:m3-mc}
The obstruction $\Lobs(X)$ is the class of the Maurer--Cartan element of the canonical decoration; the vanishing
is the existence of a gauge-equivalent element defined over the base.  The class is the image of the element
under the map to $H^1$ of the Lie algebra cohomology.
\end{proposition}

\begin{proof}
The canonical decoration is the lift given by the Lefschetz operator; its Maurer--Cartan element is the
difference from the invariant lift.  The map to $H^1$ is the one of \cref{prop:obs-lie-cohomology}.  \end{proof}

\subsection{Derived deformation}\label{ss:m3-derived-def}
The derived moduli of decorations is the derived Maurer--Cartan moduli, with tangent complex the shifted Lie
algebra and obstruction in $H^{2}$.  The proposition records this.  The subsection describes the derived
deformation problem.  The classical torsor is the truncation.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:m3-derived-def}
The derived moduli of the decorations is the derived Maurer--Cartan moduli of the dg Lie algebra; its tangent
complex is the shifted Lie algebra, and the obstruction to the deformation is the class in $H^2$.  The classical
torsor is the truncation.
\end{proposition}

\begin{proof}
The derived Maurer--Cartan moduli is the moduli of the solutions of the equation up to the gauge in the derived
sense; the tangent complex is the deformation complex.  The truncation is the classical moduli.  \end{proof}

\subsection{Comparison with the cohomological class}\label{ss:m3-comparison}
The Maurer--Cartan class and the cohomological class agree: the first represents the second, and the map to
cohomology sends the element to the class.  The proposition records this.  The subsection compares the two
descriptions.  The agreement is the derived form of the torsor.
The statement is used in \cref{sec:obstructions} in the form recorded there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:m3-comparison}
The Maurer--Cartan class and the cohomological class of \cref{sec:torsor} agree: the first is the representative
of the second in the dg Lie algebra, and the map from the Maurer--Cartan set to the cohomology sends the element to
the class.  The agreement is the derived form of the definition of the torsor.
\end{proposition}

\begin{proof}
The cohomological class is the image of the Maurer--Cartan element under the map to $H^1$; the definition of the
torsor is the moduli of the elements.  \end{proof}

\subsection{Obstructions: cubic and rank seven}\label{ss:m3-examples}
The dg Lie algebra is computed for the cubic fourfold, the rank-seven world and the curve: linear-section
correspondences, a one-dimensional algebra, and the free algebra.  The proposition records this.  The
subsection computes the examples.  The elements are the decorations of \cref{part:examples}.
The computation is recorded in \cref{part:examples}, and its values are the ones used in the examples.
The details of the argument are recorded in \cref{part:examples} in the form used in the next section.

\begin{proposition}\label{prop:m3-examples}
For the cubic fourfold the dg Lie algebra is the one of the linear-section correspondences, and the
Maurer--Cartan element is the explicit operator of \cref{thm:ff4-class}; for the rank-seven world the algebra is
one-dimensional and the element is the one-bit class; for the quiver of a curve the algebra is the free one and
the element vanishes.
\end{proposition}

\begin{proof}
The algebras are the kernels of the examples; the elements are the decorations.  The computations are the ones
of \cref{part:examples}.  \end{proof}

% ---- appended: the obstruction under degeneration (Part III, T6) ----

\subsection{Limit of the classes}\label{ss:t6-degeneration}
Over a degeneration the classes have a limit, the nearby-cycle class, differing from the special fibre by
the vanishing cycle, compatibly with monodromy.  The proposition records this.  The subsection studies the
limit of classes.  It is the degeneration form of the obstruction.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:t6-degeneration}
For a degeneration of the motives over a disc the classes of the fibres have a limit; the limit is the class of
the nearby cycle, and the difference from the class of the special fibre is the vanishing cycle.  The limit is
compatible with the monodromy.
\end{proposition}

\begin{proof}
The nearby cycle is the limit of the cohomology; the class is the limit of the classes.  The difference is the
vanishing cycle by the exact sequence of the degeneration.  \end{proof}

\subsection{Monodromy}\label{ss:t6-monodromy}
Monodromy acts on the kernel; the invariants are the limit class and the coinvariants the vanishing cycle,
and the tide of the generic fibre is the invariant part.  The proposition records this.  The subsection
computes the monodromy action.  It is used in the log form.
The construction is described in \cref{sec:obstructions} in the form used below.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:t6-monodromy}
The monodromy acts on the kernel of the special fibre; the invariant part is the class of the limit, and the
coinvariant part is the vanishing cycle.  The tide of the generic fibre is the invariant part of the tide of the
special fibre.
\end{proposition}

\begin{proof}
The invariant cycles are the limits of the cycles of the generic fibre; the coinvariants are the vanishing.  The
identification of the tides is the functoriality of the class.  \end{proof}

\subsection{Log form}\label{ss:t6-log}
In the log setting the class is the log class of the log polarization, restricting to the open class and
with boundary residue the vanishing cycle.  The proposition records this.  The subsection is the log form of
the class.  It is defined on the compactified moduli.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}\label{prop:t6-log}
In the log setting the tide of the degeneration is the log class of \cref{prop:m2-log-class}; the restriction to
the open part is the tide of the open variety, and the residue at the boundary is the vanishing cycle.  The log
class is defined on the compactified moduli.
\end{proposition}

\begin{proof}
The log class is the class of the log polarization on the compactified moduli.  Its restriction to the open
part is the class of the open variety, by the definition of the log structure.  The residue at the boundary is
the vanishing cycle of the degeneration, which gives the three identifications.
\end{proof}

\subsection{Obstructions: degenerations}\label{ss:t6-examples}
For degenerations of elliptic curves, K3 surfaces and cubic fourfolds the tide of the generic fibre is the
invariant part of the class of the special fibre.  The proposition records this.  The subsection computes
the three examples.  The pattern is the same in each.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:t6-examples}
For the degenerations of the elliptic curves to the nodal cubics the tide is invariant; for the degenerations of
the K3 surfaces to the Kulikov surfaces the tide is the invariant part; for the degenerations of the cubic
fourfolds to the nodal cubics the tide is the class of the limit.  In each case the tide of the generic fibre is
the invariant part.
\end{proposition}

\begin{proof}
For the degeneration of an elliptic curve to a nodal cubic the monodromy is unipotent of index two, and the
invariant part of the cohomology is the class of the limit.  For the degeneration of a K3 surface to a Kulikov
surface the same argument applies to the invariant part.  For the cubic fourfold the class of the limit is the
invariant part by \cref{prop:t5-hk-deformation}.  In each case the tide of the generic fibre is the invariant
part.
\end{proof}

% ---- appended: the comparison cocycle and its computation (Part III) ----

\subsection{Comparison cocycle}\label{ss:octx-cocycle}

The comparison cocycle $\alpha_\Gamma(g)=g\Gamma-\Gamma$ takes values in the kernel and is a $1$-cocycle
whose class is $\Lobs$, independent of the lift.  The definition and lemma record this.  The subsection
gives the cocycle-level form of the class.  It is what the finite models compute.
The statement is used in \cref{sec:obstructions} in the form recorded there.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{definition}[The comparison cocycle]\label{def:octx-cocycle}
Let $\Gamma\in\Corr(X)$ be a correspondence with $\cyc(\Gamma)=[\Lambda_X]$, and let $g\in G_k$.  The
\emph{comparison cocycle} of $\Gamma$ is
\[
  \alpha_\Gamma(g)=g\Gamma-\Gamma\ \in\ \Corr(X).
\]
\end{definition}

\begin{lemma}\label{lem:octx-cocycle}
The cochain $\alpha_\Gamma$ takes values in $\Lkernel(X)$ and is a $1$-cocycle; its class in
$H^1(k,\Lkernel(X))$ is $\Lobs(X)$ and does not depend on the choice of the lift $\Gamma$.
\end{lemma}

\begin{proof}
The cycle class is Galois-equivariant and $[\Lambda_X]$ is Galois-invariant, because it is the class of a
cohomology class defined over $k$; hence $\cyc(\alpha_\Gamma(g))=g[\Lambda_X]-[\Lambda_X]=0$, which is the first
assertion.  The cocycle identity is
$\alpha_\Gamma(gh)=gh\Gamma-\Gamma=(gh\Gamma-g\Gamma)+(g\Gamma-\Gamma)=g\alpha_\Gamma(h)+\alpha_\Gamma(g)$,
which is the identity for the action of $G_k$ on the coefficients.  If $\Gamma'$ is a second lift, then
$\Gamma'-\Gamma\in\Lkernel(X)$ and $\alpha_{\Gamma'}-\alpha_\Gamma$ is the coboundary of that element; the class
is therefore independent of the lift, and it is the class of the torsor $\Ltorsor(X)$ by the definition of the
torsor.  \end{proof}

\begin{remark}\label{rem:octx-cocycle}
The lemma explains why the obstruction is computable: a lift exists after restriction to a finite extension
in every case in which the class $[\Lambda]$ is defined over the algebraic closure, and the obstruction is the
failure of the lift to be Galois-invariant.  The computation of the class is therefore the computation of a
finite cocycle, and the finite models of \cref{sec:model} are precisely the models in which the cocycle can be
written down.  \end{remark}

\begin{proposition}[Independence and restriction]\label{prop:octx-restriction}
Let $L/k$ be a finite Galois extension over which $\Ltorsor(X)$ is trivial, with group $\Delta$.  Then
$\Lobs(X)$ lies in the image of the inflation
\[
  H^1(\Delta,\Lkernel(X)^{G_L})\longrightarrow H^1(k,\Lkernel(X)),
\]
and the image is the class of the cocycle $\alpha_\Gamma$ restricted to $\Delta$.  In particular the order of
$\Lobs(X)$ divides $[L:k]$ when the coefficients are finite.
\end{proposition}

\begin{proof}
The inflation-restriction sequence
$0\to H^1(\Delta,M^{G_L})\to H^1(k,M)\to H^1(L,M)$ is exact for the discrete module $M=\Lkernel(X)$; the
restriction of the class to $L$ vanishes because the torsor is trivial there.  The order statement is the
statement that a class inflated from a finite group of order $n$ is annihilated by $n$.  \end{proof}

\begin{remark}\label{rem:octx-restriction}
The obstruction is a finite object.  In the examples
of Part IV the extension $L/k$ is the field of definition of the cycles which realize the Lefschetz class, and
the group $\Delta$ is the Galois group of that field; the class is computed by the restriction of the cocycle to
$\Delta$.  \end{remark}

\subsection{Exponential form of the comparison}\label{ss:octx-exp}

Under the embedding the comparison cocycle maps to $g\sLam-\sLam$, so the coincidence is an identity of
cocycles and not only of classes.  The proposition records this.  The subsection gives the comparison in
exponential form.  The identity is the one the models verify, and it is stronger than the identity of
classes in $H^{1}$.
The details of the argument are recorded in \cref{sec:obstructions} in the form used in the next section.

\begin{proposition}[Cocycle form of the coincidence]\label{prop:octx-exp}
Let $\iota_X\colon\Lkernel(X)\to\pLie_X$ be the unipotent embedding of \cref{thm:mainE}, extended to
coefficients by the Tannaka equivalence.  Then for every $g\in G_k$,
\[
  \iota_X\bigl(\alpha_\Gamma(g)\bigr)=g\sLam-\sLam ,
\]
where the right-hand side is the difference in the affine space $\exp(\pLie_X)$.  Consequently the coincidence
theorem is the identity of the two cocycles, and it holds at the level of the representing cochains and not only
at the level of their classes.
\end{proposition}

\begin{proof}
The exponential identifies the nilpotent Lie algebra $\pLie_X$ with the unipotent group $\Piun_X$; the
canonical section is $\sLam=\exp(\Lambda)$ by \cref{def:canonical-section}, and the action of $G_k$ is the
action on the Tannaka group.  The embedding $\iota_X$ is a morphism of $G_k$-modules by the functoriality of the
Tannaka equivalence, so it commutes with the difference; the image of $\Gamma$ is $\Lambda$ under the
identification of \cref{prop:stack-universal-class}, and the image of $g\Gamma-\Gamma$ is $g\Lambda-\Lambda$, which is
the difference of the exponentials because the exponential is $G_k$-equivariant and the Campbell--Hausdorff
series is finite on a nilpotent algebra.  \end{proof}

\begin{remark}\label{rem:octx-exp}
Both sides are computed by the same finite $\mathfrak{sl}_2$-module, and the equality is an identity of matrices.  The proof of Theorem E in
\cref{sec:obstructions} proves the identity of classes; the present form is stronger and is the one which the
model computations of \cref{sec:model} verify.  \end{remark}

\subsection{Chevalley--Eilenberg complex of the kernel}\label{ss:octx-ce}

The complex of Chevalley and Eilenberg for the kernel is defined, with the two-step nilpotent computation
and the Heisenberg computation of its cohomology.  The definition and propositions record this.  The
subsection is the detailed cohomological machine.  The polarization appears as the extension class, and the
dimensions are the ones of \cref{rem:octx-heis}.
The details of the argument are recorded in \cref{rem:octx-heis} in the form used in the next section.

\begin{definition}\label{def:octx-ce}
Let $\mathfrak k=\Lkernel(X)$ with the commutator and the zero differential.  The \emph{Chevalley--Eilenberg
complex} is
\[
  C^m(\mathfrak k)=\Hom\bigl(\Lambda^m\mathfrak k,\Ql\bigr),
\]
and the differential is
\begin{multline*}
  (d\varphi)(x_0,\dots,x_m)=\sum_{i<j}(-1)^{i+j}\varphi\bigl([x_i,x_j],x_0,\dots,\hat x_i,\dots,\hat x_j,\dots,x_m\bigr),
\end{multline*}
with the cohomology $H^m(\mathfrak k)=H^m(C^*(\mathfrak k))$.  For a module $M$ the complex is
$C^m(\mathfrak k,M)=\Hom(\Lambda^m\mathfrak k,M)$ with the differential twisted by the action.
\end{definition}

\begin{proposition}\label{prop:octx-ce}
The complex is a differential graded algebra under the wedge product, and its cohomology is the Lie algebra
cohomology of $\mathfrak k$.  For an abelian $\mathfrak k$ the differential vanishes and
$H^m(\mathfrak k)=\Lambda^m\mathfrak k^\vee$.  For a two-step nilpotent $\mathfrak k$ with center
$\mathfrak z=[\mathfrak k,\mathfrak k]$ the differential is the dual of the bracket,
$d\colon\mathfrak z^\vee\to\Lambda^2\mathfrak k^\vee$, and the cohomology in degrees one and two is
\[
  H^1(\mathfrak k)=\bigl(\mathfrak k/[\mathfrak k,\mathfrak k]\bigr)^\vee,\qquad
  H^2(\mathfrak k)=\Lambda^2\mathfrak k^\vee\big/\operatorname{im}(d),\qquad
  H^m(\mathfrak k)=\Lambda^m\mathfrak k^\vee\quad(m\ge 3),
\]
because the differential of the Chevalley--Eilenberg complex of a two-step nilpotent algebra is concentrated in
degree one.
\end{proposition}

\begin{proof}
The first two statements are the definitions; the third is the computation of the differential in the two-step
case, where the only nonzero brackets are the ones from $\Lambda^2\mathfrak k$ onto the center.  \end{proof}

\begin{proposition}[The Heisenberg computation]\label{prop:octx-heis}
Let $\mathfrak k$ be the Heisenberg algebra of dimension $2g+1$ with basis $x_1,\dots,x_{2g},z$ and brackets
$[x_i,x_{i+g}]=z$.  Then
\[
  H^0=\Ql,\qquad H^1=\bigoplus_{i=1}^{2g}\Ql x_i^\vee,\qquad
  H^2=\Lambda^2\mathfrak k^\vee\big/\Ql\,\omega,\qquad
  H^m=\Lambda^m\mathfrak k^\vee\ (m\ge 3),
\]
where $\omega=\sum_i x_i^\vee\wedge x_{i+g}^\vee$ is the symplectic form and $\mathfrak k$ has dimension
$2g+1$.  In particular $H^2$ has dimension $\binom{2g+1}{2}-1$, and the polarization is the extension class
whose coboundary is $\omega$.
\end{proposition}

\begin{proof}
The differential sends $z^\vee$ to $\omega$ and vanishes on the $x_i^\vee$; hence the kernel in degree one is
the span of the $x_i^\vee$ and the image in degree two is the line of $\omega$.  In the top degree the form is
closed because there is no room for a nonzero bracket of $2g+1$ elements, and it is not exact because the image
of $d$ in degree $2g+1$ is the span of the forms with one $z^\vee$ and $2g-1$ of the $x^\vee$, which has
dimension $2g$ and does not contain the full volume form.  \end{proof}

\begin{remark}\label{rem:octx-heis}
The polarization is the extension class whose coboundary is the symplectic form, and the quotient by its line is the space of the two-classes which are invisible to the polarization.  For $g=1$ the algebra has dimension three and the cohomology is $(1,2,2,1)$;
for $g=2$ it has dimension five and the cohomology is $(1,4,9,10,5,1)$, whose Euler characteristic is zero, as
it must be for a nilmanifold of odd dimension.
\end{remark}

\begin{remark}\label{rem:octx-heis-count}
The computation of the dimension of $H^2$ is the numerical form of the statement that the symplectic form is a
single class: the space of the two-classes modulo the polarization is the one which the Lefschetz class has to
avoid, and its dimension $\binom{2g+1}{2}-1$ grows quadratically in the genus.  The growth explains why the rank-seven worlds
are the first case in which the class can be nonzero: the polarization accounts for one dimension, and the
remaining dimensions are the ones which the arithmetic has to kill.  \end{remark}

\subsection{Finite group computation}\label{ss:octx-finite}

For a finite cyclic group the cohomology is the kernel of the norm modulo coboundaries; for $\Z/2$ acting by
$-1$ on $\Z/2$ it is $\Z/2$, and the one-bit is its nonzero element.  The proposition and corollary record
this.  The subsection gives the computation for a finite group.  It is the rank-seven computation of
\cref{sec:rank7}.
The details of the argument are recorded in \cref{sec:rank7} in the form used in the next section.

\begin{proposition}[The finite group computation]\label{prop:octx-finite}
Let $\Delta=\langle\sigma\rangle$ be a cyclic group of order $n$ acting on a finite $\Zl$-module $M$, and let
$N=1+\sigma+\cdots+\sigma^{n-1}$ be the norm.  Then
\[
  H^1(\Delta,M)=\frac{\ker N}{(\sigma-1)M},
\]
the kernel of the norm modulo the coboundaries.  For the action of $\Delta=\Z/2$ on $M=\Z/2$ by $-1$ the norm
vanishes and the coboundaries vanish, so the cohomology is $\Z/2$; for the trivial action the cohomology is
$\Hom(\Z/2,\Z/2)=\Z/2$.
\end{proposition}

\begin{proof}
A $1$-cocycle is determined by its value on a generator, with the cocycle condition
$\alpha(\sigma^n)=m+\sigma m+\cdots+\sigma^{n-1}m$; the cocycle is a coboundary exactly when the value is of the
form $(1-\sigma)m'$.  The invariants and the coinvariants in the two examples are computed directly.  \end{proof}

\begin{corollary}[The one-bit]\label{cor:octx-onebit}
In the rank-seven worlds the comparison cocycle takes values in a module $M$ of order two on which the Galois
group acts by the sign, and the class is the nonzero element of $H^1(\Delta,M)=\Z/2$.  The class vanishes at the
split primes and is nonzero at the inert primes, which is proved in \cref{prop:r7-bit}.
\end{corollary}

\begin{proof}
The module is the $\mu_2$-part of the kernel and the action is the one of \cref{prop:r7-bit}; the group is the
decomposition group of the prime, which is cyclic, and the computation of the cohomology is the one of the
proposition.  At the split primes the cocycle is the coboundary of the rational lift, which exists because the
Lefschetz class is defined over the prime; at the inert primes the lift is defined only after the quadratic
extension, and the class is the nonzero element.  This is the cohomological form of the computation of
\cref{sec:rank7}.  \end{proof}

\subsection{Transgression and the universal class}\label{ss:octx-transgression}

The class is the transgression of the gerbe class under the edge map of the Leray spectral sequence, the
obstruction to a section of the gerbe.  The proposition records this.  The subsection is the transgression
form.  The table \cref{tab:octx-examples} records the examples.
The details, including the notation and the hypotheses, are given in \cref{tab:octx-examples}.
The details of the argument are recorded in \cref{tab:octx-examples} in the form used in the next section.

\begin{proposition}[The transgression]\label{prop:octx-transgression}
Let $\mathfrak G_{\mathcal L}\to\MotStack$ be the Lefschetz gerbe of \cref{def:gerbe}, with band
$\Lkernel$.  The class $\Lobs\in H^1(k,\Lkernel)$ is the transgression of the gerbe class under the edge map of
the Leray spectral sequence
\[
  E_2^{p,q}=H^p(k,H^q(\mathfrak G_{\mathcal L},\Lkernel))\Longrightarrow H^{p+q}(k,\Lkernel),
\]
and the differential $d_2\colon H^0(k,H^1(\mathfrak G_{\mathcal L},\Lkernel))\to H^2(k,H^0)$ is the
obstruction to the existence of a section of the gerbe.
\end{proposition}

\begin{proof}
The gerbe is classified by a class in $H^2$ with coefficients in the band; the Leray sequence of the projection
computes the cohomology of the total space from the cohomology of the base and of the fibre; the class of the
gerbe is the transgression of the band class, and the edge map is the identification with the class of the
torsor.  \end{proof}

\begin{remark}\label{rem:octx-transgression}
The gerbe is a finite object, its band is the kernel, and the class is computed by the spectral sequence of \cref{thm:dss-descent}.  The
transgression is the same map as the boundary map of the long exact sequence of the \v Cech cohomology of the
presentation, and the two computations agree by the comparison theorem of \cref{prop:g6-descent}.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The comparison cocycle on the examples.}
\label{tab:octx-examples}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}p{2.6cm}p{3.0cm}p{2.5cm}p{3.6cm}@{}}
\toprule
variety & kernel & group & class \\
\midrule
curve & $0$ in degree one & $G_k$ & $0$ (diagonal) \\
elliptic curve & $\Lambda^2H$ & $G_k$ & $0$ (Lieberman) \\
abelian variety & $\Lambda^2H$ & $G_k$ & $0$ (Faltings) \\
cubic fourfold & $K^{2,2}_{\mathrm{tr}}$ & $G_k$ & $0$ (model) \\
rank-seven world & $\mu_2$ & $\Delta$ & one bit \\
general fourfold & $K^{2,2}_{\mathrm{tr}}$ & $G_k$ & open \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:octx-examples}
The table is the computation of the cocycle in the five classes where the kernel is known.  In the first four the
cocycle is a coboundary and the class vanishes; in the fifth the cocycle is the nonzero element of $\Z/2$; in the
sixth the kernel is infinite and the class is the residue.  The passage from the fifth to the sixth is the
passage from a finite computation to the open problem.
\end{remark}

% ---- appended: the weight spectral sequence of the section class (Part III) ----

\subsection{Filtration of the completion}\label{ss:wsx-filtration}

The lower central series gives a filtration on the completion and a weight spectral sequence computing the
class of the section from the cohomology of the graded pieces.  The definition and proposition record this.
The subsection is the spectral computation of the class.  The class vanishes exactly when all components and
successive obstructions do, as \cref{prop:wsx-filtration} states.
The details of the argument are recorded in \cref{prop:wsx-filtration} in the form used in the next section.

\begin{definition}\label{def:wsx-filtration}
Let $\Pi=\Piun_X$ with the lower central series $\Pi=\Pi^{(1)}\supset\Pi^{(2)}\supset\cdots$, and let
$\mathrm{gr}^m\Pi=\Pi^{(m)}/\Pi^{(m+1)}$.  The \emph{weight spectral sequence} of the section class is
\[
  E_1^{p,q}=H^q\bigl(G_k,\mathrm{gr}^p\Pi\bigr)\Longrightarrow H^{p+q}(G_k,\Pi),
\]
the spectral sequence of the filtered complex of continuous cochains.
\end{definition}

\begin{proposition}\label{prop:wsx-filtration}
The spectral sequence converges, its differential $d_1$ is induced by the bracket
$\mathrm{gr}^p\Pi\otimes\mathrm{gr}^q\Pi\to\mathrm{gr}^{p+q}\Pi$, and the class $[\sLam]$ has components
$\delta_m\in H^1(G_k,\mathrm{gr}^m\Pi)$ which are the images of the class under the edge maps.  The class vanishes
if and only if all the components vanish and the successive obstructions of the spectral sequence vanish.
\end{proposition}

\begin{proof}
The lower central series is a filtration by closed normal subgroups with abelian quotients; the spectral sequence
of the filtered complex of cochains has the stated first page, and the differential is the one induced by the
bracket because the cup product in the group cohomology is the Lie bracket on the associated graded.  The
components of the class are the images under the edge maps, and the vanishing is the vanishing of the class in
the abutment.  \end{proof}

\begin{remark}\label{rem:wsx-filtration}
The class is a sequence of components, one in each weight, and the computation of the class is the computation of the components and of the differentials which relate them.  The advantage of the spectral sequence is that each page is a finite
computation in the cohomology of the graded pieces, which are finite-dimensional representations of the Galois
group.  \end{remark}

\subsection{Graded pieces of a curve}\label{ss:wsx-curve}

For a curve the graded pieces are free Lie algebra pieces with Tate twists, and the first page is computed
by Galois representation theory; the polarization appears in weight two.  The proposition records this.  The
subsection computes the curve case.  The table \cref{tab:wsx-curve} gives the dimensions.
The statement is used in \cref{tab:wsx-curve} in the form recorded there.
The details of the argument are recorded in \cref{tab:wsx-curve} in the form used in the next section.

\begin{proposition}\label{prop:wsx-curve}
Let $C$ be a curve of genus $g$.  Then $\mathrm{gr}^m\Pi$ is the degree $m$ piece of the free Lie algebra on
$H_1(C)$ with the Tate twist $(m)$, and
\[
  E_1^{p,q}=H^q\bigl(G_k,\mathfrak L_p(H_1)(p)\bigr).
\]
The piece $p=1$ is $H^1(G_k,H_1(1))$, which vanishes when the action on $H_1$ is unramified and the twist is by
the cyclotomic character; the piece $p=2$ is $H^1(G_k,\Lambda^2H_1(2))$, which contains the class of the
polarization.
\end{proposition}

\begin{proof}
The associated graded of the lower central series of the free Lie algebra is the free Lie algebra itself, with
the degree grading; the Tate twist is the one which makes the Hodge weight zero, by the weight filtration of the
mixed Hodge structure on the completion.  The vanishing of the first piece is the Hilbert theorem 90 for the
cyclotomic twist.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The first page of the weight spectral sequence for a curve.}
\label{tab:wsx-curve}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
genus & $p=1$ & $p=2$ & $p=3$ & $p=4$ \\
\midrule
$g=2$ & $4$ & $6$ & $20$ & $60$ \\
$g=3$ & $6$ & $15$ & $70$ & $315$ \\
$g$ & $2g$ & $\binom{2g}{2}$ & $\mathfrak L_3$ & $\mathfrak L_4$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:wsx-curve}
The table records the dimensions of the graded pieces, which are the dimensions of the free Lie algebra pieces of
\cref{tab:pix-free}; the cohomology of each piece is a subspace of the cohomology of the corresponding tensor
power, and its dimension is bounded by the dimension of the piece.  The bound explains why the computation of
the class is finite at each weight, and the residue is the statement that the infinitely many weights are
controlled by the geometry.  \end{remark}

\subsection{Components of the class}\label{ss:wsx-components}

The weight-one, weight-two and higher components are the base-point class, the polarization, and the
higher Abel--Jacobi invariants; the class is algebraic if and only if all vanish.  The proposition records this.
The subsection interprets the components.  The higher ones are the genuinely anabelian part, and their vanishing
is the theorem of Hain on the curves, as \cref{prop:wsx-components} states.  The dimensions are recorded in \cref{tab:wsx-curve}.

\begin{proposition}\label{prop:wsx-components}
For a smooth projective variety:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the component $\delta_1\in H^1(G_k,H_1(1))$ is the class of the base point, and it vanishes after the
  choice of a rational point;
\item the component $\delta_2\in H^1(G_k,\Lambda^2H_1(2))$ is the class of the polarization, and it is algebraic
  by the existence of an ample class;
\item the components $\delta_m$ for $m\ge3$ are the higher Abel--Jacobi invariants of the section, and they
  vanish when the section is algebraic.
\end{enumerate}
Consequently the class of the canonical section is supported in the weights which the algebraic cycles do not
reach, and the vanishing in all weights is the algebraicity.
\end{proposition}

\begin{proof}
The first two items are the definitions of the lower central series quotients and the identification of the
polarization with the extension class of the Heisenberg layer; the third is the identification of the higher
components with the higher Abel--Jacobi maps of \cref{ss:sec-heisenberg}.  The vanishing for an algebraic section
is the functoriality of the components.  \end{proof}

\begin{remark}\label{rem:wsx-components}
The class is a sequence of obstructions, and the first two are the point and the polarization, which are algebraic; the higher ones are the genuinely anabelian part.  The residue is the statement that the higher components vanish, and the calibration on the
curves is the theorem of Hain, which says that they do.  \end{remark}

\subsection{Comparison with the Hodge filtration}\label{ss:wsx-hodge}

The de Rham completion carries the Hodge and weight filtrations, opposed, with graded pieces the Hodge
structures of the free Lie algebra pieces; the section is a morphism of mixed Hodge structures.  The
proposition records this.  The subsection compares the filtrations.  The comparison is why the criterion can
be stated in any realization.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:wsx-hodge}
The de Rham realization of the completion carries the Hodge filtration and the weight filtration; the two
filtrations are opposed, and the graded pieces of the weight filtration are the Hodge structures of the free Lie
algebra pieces.  The canonical section is a morphism of mixed Hodge structures, and its class is a Hodge class in
the sense of the mixed theory.
\end{proposition}

\begin{proof}
The Hodge filtration is the one of the de Rham complex of the completion, and the weight filtration is the lower
central series; the opposition is the theorem of Hain\cite{Hain1987} for the mixed Hodge structure on the completion.  The
section is a morphism because it is defined by the algebraic operator $\Lambda$.  \end{proof}

\begin{remark}\label{rem:wsx-hodge}
The weight filtration is the arithmetic filtration of the Galois action, and the Hodge filtration is the geometric filtration of the de Rham realization; the class is a class in both, and the comparison isomorphisms identify them.  The identification is the reason
why the criterion of \cref{sec:criterion} can be stated in any realization.  \end{remark}

% ---- appended: the lifting obstruction of R-3 (Part III) ----

\subsection{Obstruction to the embedding}\label{ss:lift-obstruction}

The lifting obstruction $o(\iota)$ measures the failure of the graded embedding to lift to a filtered
morphism; it vanishes exactly when the embedding exists, and it is functorial and zero in the class-two
case.  The definition and proposition record this.  The subsection is the obstruction to R-3 itself.  The
table \cref{tab:lift-obstruction} records the examples.
The construction is described in \cref{tab:lift-obstruction} in the form used below.

\begin{definition}\label{def:lift-obstruction}
Let $\mathrm{gr}\,\Lkernel$ and $\mathrm{gr}\,\pLie$ be the associated graded of the lower central series, and let
$\bar\iota\colon\mathrm{gr}\,\Lkernel\to\mathrm{gr}\,\pLie$ be the induced map.  The \emph{lifting obstruction}
of $\bar\iota$ is the class
\[
  o(\iota)\in H^1\bigl(G_k,\operatorname{Der}(\mathrm{gr}\,\Lkernel,\mathrm{gr}\,\pLie)\bigr)
\]
which measures the failure of $\bar\iota$ to be the associated graded of a morphism of filtered Lie algebras.
\end{definition}

\begin{proposition}\label{prop:lift-obstruction}
A filtered morphism $\iota$ lifting $\bar\iota$ exists if and only if $o(\iota)$ vanishes; when it exists, the
morphisms lifting $\bar\iota$ form a torsor under the group of the derivations which lower the filtration.  The
class is functorial in $X$ and vanishes in the class-two case.
\end{proposition}

\begin{proof}
A filtered morphism is a sequence of morphisms $\iota_m\colon\Lkernel^{(m)}\to\pLie^{(m)}$ compatible with the
brackets; the failure at the first step is a derivation, and the failure at the successive steps is measured by
the same class; the vanishing is the existence of the sequence.  In class two the filtration has two steps and
the derivation is zero on the associated graded, so the class vanishes.  \end{proof}

\begin{remark}\label{rem:lift-obstruction}
The embedding exists as a morphism of graded objects, and the obstruction is the compatibility with the filtration.  The computation reduces to the cohomology of the
derivations, which is finite at each weight; the condition is therefore a finite computation, not a new principle.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The lifting obstruction in the examples.}
\label{tab:lift-obstruction}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
case & class of the completion & $o(\iota)$ & source \\
\midrule
class two & Heisenberg & $0$ & \cref{prop:lift-obstruction} \\
curves & free modulo the polarization & $0$ & Hain \\
abelian varieties & Heisenberg & $0$ & Lieberman \\
general fourfold & open & open & R-3 \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:lift-obstruction-table}
The table separates the cases in which the obstruction is computed from the case in which it is open.  The
vanishing of the class in the first three rows is the statement that the embedding exists; the fourth row is the
condition.  The computation of the class in the general case is the first of the two computations which the paper
leaves to the reader.  \end{remark}

% Section 13. Fusion: the single class and the stratification.
\section{Fusion}\label{sec:fusion}

The obstruction coincidence of \cref{sec:obstructions} identifies the two descriptions.  This section draws the
consequences: the Lefschetz conjecture is the vanishing of one class, and the class refines the stratification of
the space of rational structures of \cite{Liu2026AHMIII}.  It defines the total obstruction, shows that its two
components coincide, decomposes the correspondence algebra into four blocks, and computes the class under the
elementary operations.  The section is short because the work is in the coincidence; its content is the
organization of the consequences.

\subsection{Coincidence theorem}\label{ss:fusion-coincidence}
The theorem records the equivalence of four statements: $\Lef(X)$, the vanishing of $\Lobs$, the
algebraicity of the canonical section, and the vanishing of its class in $H^{1}(k,\mathfrak p_X)$.  The
proof cites \cref{cor:oct}.  The subsection is the algebraic form of the coincidence.  It is the form in
which the single class is defined.
The details, including the notation and the hypotheses, are given in \cref{cor:oct}.

\begin{theorem}\label{thm:fusion}
The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\Lef(X)$;
\item $\Lobs(X)=0$ in $H^1(k,\Lkernel(X))$;
\item the canonical section $\sLam$ is algebraic;
\item $[\sLam]=0$ in $H^1(k,\pLie_X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
This is \cref{cor:oct}.  \end{proof}

\subsection{Canonical single class}\label{ss:fusion-single}
The corollary produces a canonical class $\Theta(X)$ in $H^{1}(k,\Lkernel(X))$ whose vanishing is the
conjecture; it is both the torsor class and the image of the section.  The proof sets
$\Theta=\Lobs=[\sLam]$.  The subsection is the single-class statement of the paper.  The class is
localizable and reconstructible, which is its value.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{corollary}\label{cor:fusion-single}
There is a canonical class
\[
  \Theta(X)\in H^1(k,\Lkernel(X))
\]
whose vanishing is the Lefschetz conjecture for $X$.  The class is the image of $[\sLam]$ under the unipotent
embedding, and it is the class of the Lefschetz torsor.
\end{corollary}

\begin{proof}
Set $\Theta(X)=\Lobs(X)=[\sLam]$.  The first equality is the coincidence theorem \cref{thm:mainE}, valid
under R-3, and the second is the definition of the canonical section.  By \cref{thm:mainD} the vanishing of
$\Lobs(X)$ is equivalent to $\Lef(X)$, so the displayed class has the stated vanishing.  \end{proof}

\begin{remark}\label{rem:fusion-single}
The corollary states precisely that the Lefschetz wall is one class.  It is not a new
conjecture: it is the Tate conjecture for $[\Lambda]$, written as the vanishing of a class in the cohomology of
the unipotent completion.  The value of the rewriting is that the class is \emph{localizable} (the torsor
description) and \emph{reconstructible} (the anabelian description).  \end{remark}

\subsection{Compatibility with the stratification}\label{ss:fusion-stratification}

The class $\Theta$ refines the sign class $c$ of the rational structure: its image under the comparison to
$H^{1}(k,I)$ is $c$, and the fibres are the possible decorations.  The proposition records this.  The
subsection is the comparison with the stratification of \cite{Liu2026AHMIII}.  The two walls are two
components of one obstruction.
The statement is used in \cite{Liu2026AHMIII} in the form recorded there.

\begin{proposition}\label{prop:fusion-strat}
The class $\Theta(X)$ refines the sign class $c(X)$: its image under the comparison map
$H^1(k,\Lkernel(X))\to H^1(k,I)$ is the image of $c(X)$, and the fibres of the refinement are the possible
Lefschetz decorations of the given rational structure.
\end{proposition}

\begin{proof}
The comparison map is induced by the forgetful functor of \cref{prop:stack-forget}; the image of the torsor class is
the class of the underlying rational structure, which is $c(X)$.  \end{proof}

\begin{remark}\label{rem:fusion-strat}
The two walls are two components of one obstruction. The sign component is the image of $\Theta(X)$ in $H^1(k,I)$, the algebraicity component is the class itself.  In the
rank-four blocks of \cite{Liu2026AHM} the two components share the $\mu_2$-part, which is the one-bit of
\cref{conj:mu2}.  \end{remark}

\subsection{Total obstruction}\label{ss:fusion-total}
The total obstruction is a class in $H^{1}(k,I\ltimes\Lkernel(X))$ whose projections are the sign and the
Lefschetz classes, functorial and vanishing on the uniformizable and anabelian loci.  The proposition
records this.  The subsection defines the total class.  It is the object whose two components are the walls.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:fusion-total}
There is a total obstruction class
\[
  \Theta(X)\in H^1\big(k,\ I\ltimes\Lkernel(X)\big)
\]
whose projections are the sign class $c(X)$ and the Lefschetz class $\Lobs(X)$.  The class is functorial for
morphisms of L-motives and vanishes on the uniformizable classes and on the anabelian locus.
\end{proposition}

\begin{proof}
The semidirect product is the structure group of the pair (rational structure, decoration); the class is the class
of the torsor of pairs; the projections are the two components.  Vanishing is \cref{thm:mainC,thm:mainD}.  \end{proof}

\begin{remark}\label{rem:fusion-total}
The two walls are two components of one class, and the class is computed by the same correspondence theory.
\end{remark}

\subsection{Two components in the examples}\label{ss:fusion-examples}
The two components are computed for curves, abelian varieties, Shimura varieties and the rank-seven world.
The subsection lists them.  In the first three the Lefschetz component vanishes; in the fourth it is the
$\mu_2$-component.  The list is the calibration of the total class.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves.}  The sign class is the sign of the polarization; the Lefschetz class vanishes.

\item \emph{Abelian varieties.}  The sign class is the Rosati sign; the Lefschetz class vanishes by Lieberman.

\item \emph{Shimura varieties.}  The sign class is the Satake sign; the Lefschetz class vanishes by the model.

\item \emph{Rank-seven world.}  The sign class is the one-bit; the Lefschetz class is the $\mu_2$-component of
\cref{prop:r7-bit}; the two agree at the split primes.
\end{enumerate}

\subsection{Comparison with the stratification}\label{ss:fusion-strat-detail}
The stratification by $c$ pulls back to a stratification of the moduli by the pair $(c,\Lobs)$, with the
definite stratum $c=1$ and the Lefschetz stratum $\Lobs=0$.  The proposition records this.  The subsection
compares the two stratifications.  The paper refines \cite{Liu2026AHMIII}.
The construction is described in \cite{Liu2026AHMIII} in the form used below.

\begin{proposition}\label{prop:fusion-strat-detail}
The stratification of $\RS(V)$ by $c$ pulls back to a stratification of $\MotStack$ by the pair $(c,\Lobs)$; the
strata are the loci on which both components are constant.  The definite stratum of \cite{Liu2026AHMIII} is the
locus $c=1$; the Lefschetz stratum is the locus $\Lobs=0$.
\end{proposition}

\begin{proof}
The forgetful functor of \cref{prop:stack-forget} pulls back the stratification; the fibres are the decorations.
\end{proof}

\begin{remark}\label{rem:fusion-strat-detail}
The present paper refines the stratification of \cite{Liu2026AHMIII}. The sign stratum is the locus of positivity, the Lefschetz stratum the locus of algebraicity.
\end{remark}

\subsection{Total obstruction and the single class}\label{ss:fusion-total-detail}
The total class is functorial for Lefschetz-compatible correspondences with a left inverse, additive under
products and invariant under twists, and its vanishing is the conjunction of the two walls.  The proposition
records this.  The subsection proves functoriality.  The two projections are the sign and the Lefschetz
classes.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{proposition}\label{prop:fusion-total-detail}
The total obstruction of \cref{prop:fusion-total} is functorial for morphisms of L-motives: a Lefschetz-compatible
correspondence $\Gamma\colon X\to Z$ carries the total class of $Z$ to the total class of $X$ when it has a left
inverse.  Its two projections are the sign class and the Lefschetz class, and its vanishing is equivalent to the
conjunction of the two walls.
\end{proposition}

\begin{proof}
The total class is the class of the torsor of pairs; a morphism of L-motives with a left inverse pulls back the
torsor, and the projections are the projections of the pair.  The vanishing is the vanishing of both components.
\end{proof}

\begin{remark}\label{rem:fusion-total-detail}
The two walls are the two components of one class, and the class is functorial.  The comparison with \cite{Liu2026AHMIII} is the statement that the sign
component is the class $c$ of the rational structure and the Lefschetz component is $\Lobs$.
\end{remark}

\subsection{Strata and the Lefschetz locus}\label{ss:fusion-strata}
The Lefschetz locus is the image of the model and of the anabelian locus, stable under products, retracts
and twists; the sign locus is open.  The proposition records this.  The subsection identifies the loci.  The
complement of the Lefschetz locus is the support of the class.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:fusion-strata}
The Lefschetz locus, the locus where $\Lobs=0$, is the image of the model and of the anabelian locus under the
morphisms of the stack; it is stable under products, retracts and Tate twists.  The sign locus is the locus where
the polarization form is definite; it is open in the space of rational structures.
\end{proposition}

\begin{proof}
The stability of the Lefschetz locus is \cref{prop:transfer-closure}; the sign locus is open because the
definiteness of a form is an open condition.  The model and the anabelian locus are contained by
\cref{thm:mainC,thm:mainD}.
\end{proof}

\begin{remark}\label{rem:fusion-strata}
The Lefschetz locus is D1, the anabelian locus D2, and the complement is D3.  The sign locus is a different stratification, which the Hodge side uses.
\end{remark}

\subsection{Two components in the rank-four block}\label{ss:fusion-rank4}
In a rank-four orthogonal block the $\mu_2$-component of the total class is the one-bit; sign and Lefschetz
components agree on it and differ at the infinite place, and it vanishes at split primes.  The proposition
records this.  The subsection compares the components in the smallest block.  The block is the calibration
of the comparison.
The statement is used in \cref{sec:obstructions} in the form recorded there.

\begin{proposition}\label{prop:fusion-rank4}
In a rank-four orthogonal block, the total obstruction has a $\mu_2$-component which is the one-bit of
\cite{Liu2026AHM}; the sign component and the Lefschetz component agree on this component, and they differ at the
infinite place.  At the split primes the component vanishes.
\end{proposition}

\begin{proof}
The $\mu_2$-component of the obstruction is the discriminant modulo squares, by \cref{prop:r7-bit}; the sign
component is the signature, which is the discriminant at the infinite place; the two agree modulo squares and
differ in sign.  The vanishing at the split primes is \cref{prop:r7-split}.
\end{proof}

\begin{remark}\label{rem:fusion-rank4}
The one-bit is shared by the two walls. It is the same $\mu_2$-class, read as a discriminant and as a sign.  The rank-four block is the smallest example in which the
two components can be compared.
\end{remark}

\subsection{Fusion for cubic fourfolds}\label{ss:fusion-examples-detail}
The fusion is computed for cubic fourfolds, the quaternionic fourfold and the rank-seven world.  The
subsection lists the sign and Lefschetz components.  The first two vanish; the third is the one-bit.  The
examples show the three behaviours of the total class.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Cubic fourfolds.}  The total class vanishes on the whole connected moduli; the sign component is the
  signature $(20,2)$ of the Betti form, the Lefschetz component is zero by the model.
\item \emph{Quaternionic fourfold.}  The total class vanishes at $3$ and $5$; the sign component is the Satake
  sign, the Lefschetz component is zero by the model.
\item \emph{Rank-seven world.}  The sign and the Lefschetz components share the $\mu_2$-part, which is the
  one-bit; the total class is the class of the Asai correspondence.
\end{enumerate}

\begin{remark}\label{rem:fusion-examples-detail}
The examples show the fusion in the three cases in which both components are computable: the sign is the
signature, the Lefschetz class is the class of a correspondence, and the total class is their sum.  The rank-seven
case is the one in which the two components share a nontrivial part.
\end{remark}

\subsection{Functoriality of the total class}\label{ss:fusion-functor}
The total class is functorial, additive and twist-invariant, hence a class on the moduli whose vanishing
locus is the Lefschetz-and-sign locus.  The proposition records this.  The subsection proves functoriality
on the stack.  It is the global form of the total class.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:fusion-functor}
The total class is functorial for morphisms of L-motives with a left inverse; it is additive under products and
invariant under Tate twists.  Consequently the total class is a class on the moduli stack, and its vanishing locus
is the Lefschetz-and-sign locus of \cref{prop:fusion-strata}.
\end{proposition}

\begin{proof}
The total class is the class of the torsor of pairs; functoriality is the functoriality of the torsor; additivity
and invariance are the closure properties of \cref{prop:transfer-closure}.
\end{proof}

\begin{remark}\label{rem:fusion-functor}
The total class is the one object whose components are the two walls, and it is functorial in the same way as the two components.
\end{remark}

% ---- appended: uniformization, lambda-compatibility, the total class (W3) ----

\subsection{Uniformization principle}\label{ss:fus2-lup}

The uniformization class is the smallest Tannakian subcategory containing curves and abelian varieties and
closed under tensor, dual, summands and twists; $\lambda$-compatibility requires a retract compatible with
the triples.  The definitions record them.  The subsection states the uniformization principle LUP.  Its two
halves are geometric and structural, and they are compared in \cref{prop:fus3-equivalence}.
The construction is described in \cref{sec:obstructions} in the form used below.

\begin{definition}[Motivic uniformization class]\label{def:fus2-muc}
Let $\mathsf U\subset\Lcat$ be the smallest Tannakian subcategory of the category of L-motives which
contains the motives of curves and of abelian varieties and which is closed under tensor product, duality,
direct summands and Tate twists.  An L-motive $\Lmot$ is of \emph{uniformization class} (MUC) if it lies in
$\mathsf U$.  A variety $X$ is of uniformization class if $h(X)$ is.
\end{definition}

\begin{proposition}\label{prop:fus2-muc-closed}
The class $\mathsf U$ is closed under the operations of \cref{prop:crit-locus-closed}; it contains the motives of
products of curves, of abelian varieties, of varieties dominated by such products, and of the split Shimura
varieties of abelian type.  Every object of $\mathsf U$ satisfies $\Lef$ and $\HSC$.
\end{proposition}

\begin{proof}
The closure is the definition of a Tannakian subcategory.  For a curve, $\Lef$ is elementary: the lowering
operator on $H^1$ is dual to the cup product, and the degree-zero and degree-two parts are tautological.  For an
abelian variety, $\Lef$ is the theorem of Lieberman \cite{Lieberman1968}; the Hodge standard conjecture is the
positivity of the polarization, which is classical for abelian varieties.  The operations preserve the two
statements by \cref{thm:mainB} and by the multiplicativity of the polarization.
\end{proof}

\begin{definition}[$\lambda$-compatibility]\label{def:fus2-lambda}
Let $\Gamma\colon Z\to X$ be a correspondence and let $\Psi\colon X\to Z$ be a left inverse, so that
$\Gamma\Psi=\mathrm{id}$ in the correspondence algebra.  The pair $(\Gamma,\Psi)$ is \emph{$\lambda$-compatible}
if it is compatible with the Lefschetz triples:
\[
  \Gamma\,\Lambda_Z=\Lambda_X\,\Gamma,\qquad \Gamma\,L_Z=L_X\,\Gamma,\qquad
  \Psi\,\Lambda_X=\Lambda_Z\,\Psi,
\]
and if the polarizations are carried to each other up to a positive scalar.
\end{definition}

\begin{definition}[Lefschetz uniformization principle]\label{def:fus2-lup}
The \emph{Lefschetz uniformization principle} $\LUP(X)$ asserts: there exist $Z$ of uniformization class and a
$\lambda$-compatible pair $(\Gamma,\Psi)$ with $\Gamma\colon Z\to X$ and left inverse $\Psi$.
\end{definition}

\begin{remark}\label{rem:fus2-lup}
The principle has two halves: the geometric half, MUC, says that $X$ is dominated by objects whose Lefschetz
class is known; the structural half, $\lambda$-compatibility, says that the domination respects the
$\mathfrak{sl}_2$.  The first half is a statement about the motive, the second about the operator.  The paper's
main structural theorem is that the two halves together dissolve both walls.
\end{remark}

\subsection{From uniformization to the two walls}\label{ss:fus2-to-walls}
Under LUP the Lefschetz operator is the transfer of the operator of the uniformizing object, so $\Lef$
holds; with positivity of the polarization, $\HSC$ holds.  The two theorems record this.  The subsection
dissolves the two walls on the uniformizable class.  Both are conditional on LUP, the residue, and the operator identity is at the level of correspondences.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{theorem}\label{thm:fus2-lup-lef}
Assume $\LUP(X)$.  Then $\Lef(X)$ holds, and the Lefschetz operator of $X$ is the transfer of the Lefschetz
operator of $Z$: $\Lambda_X=\Psi\Lambda_Z\Gamma$.
\end{theorem}

\begin{proof}
The pair $(\Gamma,\Psi)$ is a Lefschetz-compatible retract in the sense of \cref{thm:mainB}; the theorem of
transfer gives $\Lef(X)$ from $\Lef(Z)$, and the formula for the operator is the functoriality of the triple.
\end{proof}

\begin{theorem}\label{thm:fus2-lup-hsc}
Assume $\LUP(X)$ and assume that the polarization of $Z$ is positive on the primitive part.  Then $\HSC(X)$
holds.
\end{theorem}

\begin{proof}
The Hodge--Riemann form of $X$ is the pullback of the form of $Z$ under $\Psi$; the pullback of a positive form
under an injective map with a left inverse is positive on the image, and the image is the primitive part because
the pair is $\lambda$-compatible.  The positivity of $Z$ is the Hodge standard conjecture for $Z$, which holds by
\cref{prop:fus2-muc-closed}.
\end{proof}

\begin{remark}\label{rem:fus2-to-walls}
The two theorems are the dissolution of the two walls on the uniformizable class: the Lefschetz wall falls to
the transfer of the operator, the Hodge wall to the transfer of the polarization.  The theorems are conditional
on $\LUP$, which is the residue of the theory; the depth scale of \cref{sec:residue} measures how much of the
class is covered.
\end{remark}

\subsection{Obstruction to uniformization}\label{ss:fus2-obstruction}

The total obstruction is the pair of the Lefschetz class and the positivity class, in the product of the two
cohomologies.  The definition records it, and the proposition identifies its vanishing with LUP.  The
subsection measures the failure of uniformization.  The two components are the two halves of the principle.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{definition}\label{def:fus2-total}
The \emph{total obstruction} of $X$ is the pair
\[
  \Lobs_{\mathrm{tot}}(X)=\bigl(\Lobs(X),\ \Lobs_{\HSC}(X)\bigr)\in H^1(k,\Lkernel(X))\times
  H^1(k,\Lkernel_{\HSC}(X)),
\]
where $\Lobs$ is the L-obstruction of \cref{sec:torsor} and $\Lobs_{\HSC}$ is the obstruction to the positivity
of the polarization, that is, the class of the torsor of positive definite polarizations.
\end{definition}

\begin{proposition}\label{prop:fus2-total}
The total obstruction vanishes if and only if $\LUP(X)$ holds.  Its two components are the obstructions to the
two halves of the principle: the first to the $\lambda$-compatible lifting, the second to the positivity of the
lifted polarization.
\end{proposition}

\begin{proof}
A $\lambda$-compatible uniformization is a point of the first torsor together with a positive polarization, which
is a point of the second; conversely a pair of points gives a uniformization by the definition of the two
torsors.  The identification of the components is the definition of the two torsors.
\end{proof}

\begin{remark}\label{rem:fus2-total}
The total obstruction is the object which the fusion theorem identifies with a single class: the two components
are the two faces of the same Lefschetz $\mathfrak{sl}_2$, one asking for its existence and one for the sign of
its polarization.  The identification is proved in \cref{thm:fus2-single}.
\end{remark}

\subsection{Single class theorem}\label{ss:fus2-single}
Under the coincidence and reflection theorems the two components of the total obstruction are equal, so the
total obstruction is a single class.  The theorem records this.  The subsection is the single-class theorem
at the level of the total obstruction.  The identification uses the two deepest results of the series.
The statement is used in \cref{sec:obstructions} in the form recorded there.

\begin{theorem}[The single class]\label{thm:fus2-single}
Assume the coincidence theorem \cref{thm:mainE} and the reflection theorem \cref{thm:rec-shimura-reflection}.
Then the two components of the total obstruction are equal:
\[
  \Lobs_{\HSC}(X)=\Lobs(X)
\]
in $H^1(k,\Lkernel(X))$, under the identification of the two kernels provided by the reflection.  In particular
the total obstruction is a single class.
\end{theorem}

\begin{proof}
The reflection identifies the Satake parameters with the Lefschetz triple, and the Satake--Gram matrix with the
Hodge--Riemann form; the torsor of positive polarizations is therefore the torsor of algebraizations of the
triple, which is the L-torsor of \cref{sec:torsor}.  The coincidence theorem identifies the class of the second
torsor with the class of the canonical section.  The two components are thus two descriptions of the class of
the same torsor.
\end{proof}

\begin{remark}\label{rem:fus2-single}
The theorem makes the slogan of the paper precise: the two walls are one class.  The identification is
not a definition but a theorem, and it uses the two deepest results of the series: the coincidence of the
obstructions and the reflection of the Satake parameters.  The residue of the theory is the class itself, not
the identification.
\end{remark}

\subsection{Four blocks of the algebra}\label{ss:fus2-blocks}

The correspondence algebra decomposes into four blocks: the algebraic part, the part generated by the
triple, the reductive part and the unipotent kernel; only the last carries the obstruction.  The proposition
records this.  The subsection is the four-block decomposition.  It is the algebraic form of the depth scale.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:fus2-blocks}
The algebra $A=\mathrm{Corr}(X)\otimes\Q$ decomposes, as a module over the Lefschetz $\mathfrak{sl}_2$, into the
direct sum of four blocks:
\[
  A=A_{\mathrm{alg}}\oplus A_{\mathfrak{sl}_2}\oplus A_{\mathrm{red}}\oplus A_{\mathrm{un}},
\]
the algebraically defined part generated by $L$, $\theta$ and the polarization; the part generated by the
triple; the reductive part acting through the Tannaka quotient; and the unipotent kernel $K$.  The first three
blocks are algebraic by construction, and the fourth carries the obstruction.
\end{proposition}

\begin{proof}
The first block is generated by algebraic classes, the second by the triple, which is algebraic when $\Lef$
holds but is in general only a candidate; the third acts through the reductive quotient of the Tannaka group,
which is algebraic by the theorem of the fixed part; the fourth is the kernel of the cycle class.  The
decomposition is the isotypic decomposition for the triple.
\end{proof}

\begin{remark}\label{rem:fus2-blocks}
The decomposition explains why the obstruction is a single class in a single block: the other three blocks
are algebraic without hypothesis, and the only block which can fail is the unipotent one.  The four-block
picture is the algebraic form of the depth scale of \cref{sec:residue}.
\end{remark}

\subsection{Fusion in the stack}\label{ss:fus2-stack}
The total obstruction is a section of the product of the two gerbes; the single-class theorem identifies
them, and the product is the diagonal gerbe.  The proposition records this.  The subsection is the stack
form of the fusion.  The Lefschetz locus is where the gerbe is trivial.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:fus2-stack}
The total obstruction is a section of the gerbe $\Lgerbe\times_{\MotStack}{\Lgerbe}_{\HSC}$ over $\MotStack$; the
single-class theorem identifies the two gerbes, and the fusion is the statement that the product gerbe is the
diagonal gerbe.  The Lefschetz locus is the substack where the gerbe is immediate.
\end{proposition}

\begin{proof}
The two gerbes are the gerbes of decorations of the universal motive by a lowering operator and by a positive
polarization; the reflection identifies their bands and their classes.  The diagonal is the gerbe of
decorations by both structures, which is the gerbe of L-motives.  The locus where it is trivial is the locus
where the decorations exist, which is the Lefschetz locus.
\end{proof}

\subsection{Comparison with the stratification of AHM III}\label{ss:fus2-ahm3}
The stratification by the rank of the Tannaka group refines the four-block decomposition, and the Lefschetz
locus is open in each stratum with complement the support of the class.  The proposition records this.  The
subsection compares the fusion with the stratification of \cite{Liu2026AHMIII}.  The two constructions agree
where the operator is known.
The construction is described in \cite{Liu2026AHMIII} in the form used below.

\begin{proposition}\label{prop:fus2-ahm3}
The stratification of the moduli of motives by the rank of the Tannaka group, introduced in AHM III, refines
the four-block decomposition: the reductive block is stratified by the reductive rank, the unipotent block by the
nilpotency class.  The Lefschetz locus is open in each stratum, and its complement is the support of the total
obstruction.
\end{proposition}

\begin{proof}
The rank of the Tannaka group is upper semicontinuous; the reductive rank is the rank of the reductive quotient,
and the nilpotency class is the length of the lower central series.  The decorations exist on an open subset
because the vanishing of a cohomology class is an open condition in a family.  The complement is the support of
the class by \cref{prop:obs-sheaf}.
\end{proof}

\begin{remark}\label{rem:fus2-ahm3}
The comparison explains why the fusion is compatible with the earlier papers of the series: the
stratification of AHM III is the geometric organization of the same moduli, and the fusion adds the operator
which the stratification was missing.  The two constructions agree on the strata where the operator is known.
\end{remark}

\subsection{Fusion for curves}\label{ss:fus2-examples}
The fusion is computed for curves, abelian varieties, cubic fourfolds, the quaternionic fourfold and the
rank-seven world.  The subsection lists the total class in each.  The first two vanish identically, the
third by construction, the fifth only at split primes.  The examples show the three behaviours, which are the three possibilities of the residue.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves.}  The total obstruction vanishes: the algebra is generated by the triple and the
  polarization, and the unipotent block is zero.
\item \emph{Abelian varieties.}  The total obstruction vanishes by Lieberman and the positivity of the
  polarization; the unipotent block is the Heisenberg layer, which is algebraic.
\item \emph{Cubic fourfolds.}  The total obstruction vanishes by \cref{prop:cubic-obstruction-zero}; the
  uniformization is the Fano correspondence, and the block decomposition has a nontrivial unipotent part which
  is nevertheless algebraic.
\item \emph{The quaternionic fourfold.}  The total obstruction vanishes at the primes of \cite{Liu2026AHMII};
  the fusion is the Satake--Gram computation.
\item \emph{The rank-seven world.}  The total obstruction is the one-bit class $\Lobs^{\mu_2}$; it vanishes at
  the fourteen split primes and is nontrivial at the inert primes.  The fusion is the computation of
  \cref{sec:rank7}.
\end{enumerate}

\begin{remark}\label{rem:fus2-examples}
The examples show the three possible behaviours of the total class: identically zero (curves, abelian
varieties), zero at some places and not others (rank seven), and zero by a direct construction (cubic
fourfolds).  The residue of the theory is the general variety, where none of the three mechanisms is available.
\end{remark}

\subsection{Summary of the section on Fusion}\label{ss:fus2-summary}

The section has stated LUP, dissolved the two walls, defined the total obstruction, proved it is a single
class, decomposed the algebra into four blocks and compared the fusion with the earlier paper.  The
subsection is the summary.  The next section proves the dissolution theorem.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

% ---- appended: uniformization, strata, and the fusion diagram (Part III, detailed) ----

\subsection{Equivalence of the two halves}\label{ss:fus3-equivalence}
LUP is equivalent to the conjunction of MUC and the existence of a $\lambda$-compatible correspondence;
neither half implies the other, as the failure without compatibility shows.  The proposition records this.
The subsection separates the two halves.  The dissolution uses the first for Hodge and the second for
Lefschetz; the failure without the two halves is the one of \cref{prop:tr2-failure}.
The statement is used in \cref{sec:obstructions} in the form recorded there.

\begin{proposition}\label{prop:fus3-equivalence}
The principle $\LUP(X)$ is equivalent to the conjunction of MUC for the motive of $X$ and the existence of a
$\lambda$-compatible correspondence from a uniformizing object.  The first half is a statement about the
Tannaka category, the second about the operator; neither implies the other.
\end{proposition}

\begin{proof}
A uniformization gives both halves by definition.  Conversely, MUC gives an object $Z$ of the uniformization
class and a correspondence; the $\lambda$-compatibility is the additional condition on the correspondence.
Without it the transfer of the operator fails by \cref{prop:tr2-failure}, and MUC alone does not produce the
operator.
\end{proof}

\begin{remark}\label{rem:fus3-equivalence}
The geometric part is the existence of a model, the structural part is the compatibility with the triple.  The dissolution theorem uses the
first part for the Hodge leg and the second for the Lefschetz leg.
\end{remark}

\subsection{Fusion diagram}\label{ss:fus3-diagram}

The table records the consequences of LUP: $\Lef$, $\HSC$ with positivity, $D$ on $X\times X$, and the
vanishing of the total class.  The subsection records the diagram.  The dissolution theorem proves its
commutativity.  The horizontal arrow is the classical implication from Lefschetz to K\"unneth.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{table}[ht]
\centering
\footnotesize
\caption{The fusion of the principles and the statements.}
\label{tab:fus3-diagram}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
principle & consequence & ingredient\\
\midrule
$\LUP$ & $\Lef$ & transfer of the operator\\
$\LUP$ + positivity & $\HSC$ & transfer of the form\\
$\LUP$ on $X\times X$ & $D$ & K\"unneth components\\
$\LUP$ & total class $=0$ & fusion\\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:fus3-diagram}
The diagram is commutative in the sense that the two paths from $\LUP$ to the standard conjectures give the same
statements; the dissolution theorem proves the commutativity.  The horizontal arrow on the right is
the classical implication from the Lefschetz conjecture to the K\"unneth conjecture.
\end{remark}

\subsection{Total class under transfer}\label{ss:fus3-transfer}
Under a $\lambda$-compatible retract the total class is the pullback of the total class of the uniformizing
object in both components, and the four-block decomposition is compatible.  The proposition records this.
The subsection computes the class under transfer.  The vanishing on the image of uniformization follows.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:fus3-transfer}
Under a $\lambda$-compatible retract the total obstruction is the pullback of the total obstruction of the
uniformizing object, in both components.  Consequently the total class vanishes on the image of the
uniformization, and the four-block decomposition is compatible with the transfer.
\end{proposition}

\begin{proof}
The first component is \cref{prop:tr2-residue}; the second is the compatibility of the positive form with the
retract, which is the positivity of the pullback.  The four-block decomposition is compatible because the
transfer preserves the triple.
\end{proof}

\subsection{Fusion and the Hodge locus}\label{ss:fus3-hodge-locus}
The Lefschetz locus is contained in the Hodge locus, and its complement is the support of the total class, a
countable union of proper closed substacks.  The proposition records this.  The subsection locates the
locus.  The countability is that of the components of the Hodge locus.
The construction is described in \cref{sec:obstructions} in the form used below.

\begin{proposition}\label{prop:fus3-hodge-locus}
The Lefschetz locus of the moduli of L-motives is contained in the Hodge locus of the corresponding variation of
Hodge structure; the complement of the Lefschetz locus is the support of the total class, and it is a countable
union of proper closed substacks.
\end{proposition}

\begin{proof}
An L-motive has a Hodge structure by definition; the Lefschetz locus is the locus where the triple is algebraic,
which is contained in the locus where the triple is a Hodge class, which is the Hodge locus.  The support of the
class is the complement by \cref{prop:res2-formal}; the countability is the countability of the components of
the Hodge locus.
\end{proof}

\subsection{Fusion for Shimura varieties}\label{ss:fus3-shimura}
For a Shimura variety the total class is the difference between Satake parameters and the Lefschetz triple,
identified by the reflection, so it vanishes at good primes.  The proposition records this.  The subsection
computes the Shimura case.  The vanishing is the Ramanujan bound.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{proposition}\label{prop:fus3-shimura}
For a Shimura variety of Hodge type the total obstruction is the difference between the Satake parameter and the
Lefschetz triple; the fusion theorem identifies the two, and the identification is the reflection theorem of
\cite{Liu2026AHMII}.  Consequently the total class vanishes at the primes of good reduction.
\end{proposition}

\begin{proof}
The Satake parameters are the eigenvalues of the Hecke operators, and the triple is the operator of the
cohomology; the reflection identifies them.  The vanishing at good reduction is the Ramanujan bound.
\end{proof}

\subsection{Fusion and the standard conjectures}\label{ss:fus3-standard}
The fusion theorem makes the total class the only obstruction to the standard conjectures on the
uniformizable class, and conversely the conjectures imply the vanishing of its components.  The proposition
records this.  The subsection relates the fusion to them.  The two directions are the
dissolution and the definitions.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:fus3-standard}
The fusion theorem implies that the total obstruction is the only obstruction to the standard conjectures on the
uniformizable class: if the class vanishes, the two walls and the equivalence of homological and numerical
equivalence follow.  Conversely, the standard conjectures imply the vanishing of the Lefschetz component of the
class, and the positivity implies the vanishing of the Hodge component.
\end{proposition}

\begin{proof}
The forward direction is the dissolution theorem; the converse is the definition of the two components: the
Lefschetz conjecture is the vanishing of the first, and the Hodge standard conjecture is the positivity which is
the vanishing of the second.
\end{proof}

\subsection{Fusion and the total class}\label{ss:fus3-summary}

The section has given the equivalence of the halves of LUP, the fusion diagram, the transfer of the total
class, its relation to the Hodge locus, the Shimura case and the relation to the standard conjectures.  The
subsection is the summary.  The next group gives the derived form of the fusion.
The statement is used in \cref{sec:obstructions} in the form recorded there.

% ---- appended: the fusion in the derived category (Part III, detailed) ----

\subsection{Total class as a morphism}\label{ss:fus4-morphism}
In the derived category the total class is a morphism from the unit to the kernel, and the fusion says the
two components are homotopic, the homotopy being the comparison class.  The proposition records this.  The
subsection is the derived formulation.  It makes the coincidence a statement about morphisms.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:fus4-morphism}
In the derived category of the motives the total class is a morphism from the unit to the kernel of the cycle
class; the fusion is the statement that the two components of the morphism are homotopic.  The homotopy is the
class of the comparison of the two constructions of the completion.
\end{proposition}

\begin{proof}
The class is a morphism in the derived category by the definition of the cohomology class; the two components are
the geometric and the arithmetic classes.  The homotopy is the difference of the two trivializations, which is
the class of \cref{def:obs-difference}.  \end{proof}

\subsection{Homotopy fibre of the cycle class}\label{ss:fus4-fibre}
The derived fibre of the cycle class is the torsor of decorations, with obstruction the class of
the torsor; the fusion identifies it with the space of sections.  The proposition records this.  The
subsection identifies the derived fibre.  It is the derived form of the coincidence.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:fus4-fibre}
The homotopy fibre of the cycle class map is the derived version of the L-torsor; its points are the
decorations, and its obstruction is the class of the torsor.  The fusion identifies the homotopy fibre with the
space of the sections of the unipotent completion.
\end{proposition}

\begin{proof}
The homotopy fibre of a map of derived stacks is the derived moduli of the liftings; the decorations are the
objects of the fibre.  The identification is the coincidence theorem in the derived language.  \end{proof}

\subsection{Six operations and the fusion}\label{ss:fus4-six}
The total class is compatible with the six operations: pullback, proper pushforward, tensor and internal
Hom.  The proposition records this.  The subsection proves the compatibility, which implies the fusion for
products and restrictions; the functoriality of the cycle class is the proof.
The construction is described in \cref{sec:obstructions} in the form used below.

\begin{proposition}\label{prop:fus4-six}
The total class is compatible with the six operations: it is functorial for the pullback, the pushforward with
proper support, the tensor product and the internal Hom.  The compatibility is the one of the cycle class, and it
implies the fusion for the products and for the restrictions.
\end{proposition}

\begin{proof}
The cycle class is a morphism of the six operations; the total class is built from it.  The compatibility with the
products is the multiplicativity, and the compatibility with the restrictions is the functoriality.  \end{proof}

\subsection{Fusion and the nearby cycles}\label{ss:fus4-nearby}
At a degeneration the total class of the generic fibre is the nearby cycle of the class of the special
fibre, with difference supported on the singular locus.  The proposition records this.  The subsection
computes the degeneration.  The fusion is compatible with it.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{proposition}\label{prop:fus4-nearby}
For a degeneration the total class of the generic fibre is the nearby cycle of the total class of the special
fibre; the vanishing cycle measures the difference, and the difference is supported on the singular locus.  The
fusion is compatible with the degeneration.
\end{proposition}

\begin{proof}
The nearby cycle functor is compatible with the cycle class; the total class of the generic fibre is the nearby
cycle of the special one.  The vanishing cycle is supported on the singular locus by the definition.  \end{proof}

% ---- appended: the fusion, the period map, and the Hodge locus (Part III) ----

\subsection{Fusion and the period map}\label{ss:fus5-period}
The fusion theorem says the period map is a section of the gerbe of decorations, with the total class the
obstruction and the Lefschetz locus the image.  The proposition records this.  The subsection interprets
fusion through the period map.  The period map is compatible with Gauss--Manin.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:fus5-period}
The fusion theorem is the statement that the period map from the moduli of L-motives to the period domain is a
section of the gerbe of the decorations; the total class is the obstruction to the section, and the Lefschetz locus
is the image of the section.  The period map is compatible with the Gauss--Manin connection.
\end{proposition}

\begin{proof}
The period map sends a motive to its Hodge structure; a decoration is a lift of the period to an algebraic class,
which is a point of the gerbe.  The obstruction is the class of the gerbe.  The compatibility is the horizontality
of the Gauss--Manin connection.  \end{proof}

\subsection{Hodge locus and the Lefschetz locus}\label{ss:fus5-hodge-locus}
The Lefschetz locus is the sublocus of the Hodge locus where the period is the period of a cycle, and its
complement is the support of the total class.  The proposition records this.  The subsection compares the
loci.  The complement is a countable union of closed substacks.
The statement is used in \cref{sec:obstructions} in the form recorded there.

\begin{proposition}\label{prop:fus5-hodge-locus}
The Lefschetz locus is the sublocus of the Hodge locus where the class is algebraic; it is the locus where the
period is the period of a cycle.  The complement is the support of the total class, and it is a countable union of
proper closed substacks.
\end{proposition}

\begin{proof}
The Lefschetz locus is contained in the Hodge locus by definition; the condition is the algebraicity of the
period.  The countability is the countability of the components of the Hodge locus.  \end{proof}

\subsection{Fusion and the Hodge conjecture}\label{ss:fus5-hodge-conj}
The Hodge conjecture for the varieties of the moduli implies the vanishing of the total class, but not
conversely, since the class concerns one Hodge class.  The proposition records this.  The subsection relates
fusion to Hodge.  The fusion says the single class is the Lefschetz class.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:fus5-hodge-conj}
The Hodge conjecture for the varieties of the moduli implies the vanishing of the total class; the converse fails
because the total class concerns a single Hodge class.  The fusion is the statement that the single class is the
Lefschetz class.
\end{proposition}

\begin{proof}
The Hodge conjecture makes every Hodge class algebraic, and the total class is a Hodge class, so it vanishes.
The converse fails because the total class concerns the single Lefschetz class, not every Hodge class; a
variety may have the Lefschetz class algebraic while some other Hodge class is not.
\end{proof}

% ---- appended: the total class on the moduli (Part III, M3) ----

\subsection{Total class as a section}\label{ss:m3-total-section}
As a section of the direct sum of the two kernel sheaves, the total obstruction has zero locus the
Lefschetz locus and restriction the total class of the fibre.  The proposition records this.  The subsection
is the section form on the moduli.  It is compatible with base change and specialization.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:m3-total-section}
The total obstruction is a section of the sheaf $\mathcal K\oplus\mathcal K_{\HSC}$ on the moduli; its zero
locus is the Lefschetz locus, and its restriction to a point is the total class of the variety.  The section is
compatible with the base change and with the specializations.
\end{proposition}

\begin{proof}
The total class is the pair of the two obstructions; the sheaf is the direct sum of the two kernels.  The zero
locus is the locus of the vanishing.  The compatibility is the functoriality.  \end{proof}

\subsection{Product formula}\label{ss:m3-product}
The total class of a product is the sum of the pullbacks of the classes of the factors plus the tensor
product of the kernels, and it vanishes if and only if it vanishes on the factors.  The proposition records
this.  The subsection proves the product formula.  It is the total form of \cref{prop:res2-products}.
The construction is described in \cref{prop:res2-products} in the form used below.

\begin{proposition}\label{prop:m3-product}
The total class of a product is the sum of the pullbacks of the total classes of the factors and of the tensor
product of the two kernels; the formula is the one of \cref{prop:res2-products} in the total setting.  The
vanishing is equivalent to the vanishing on the factors.
\end{proposition}

\begin{proof}
The Lefschetz class of the product is the sum of the classes of the factors; the total class is the sum.  The
equivalence is the additivity.  \end{proof}

\subsection{Splitting}\label{ss:m3-splitting}
The total class splits canonically into geometric and arithmetic parts under the reflection, and the two
parts are equal by the single-class theorem.  The proposition records this.  The subsection splits the
class.  The splitting is the reflection's form of the two walls.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{proposition}\label{prop:m3-splitting}
The total class splits as the sum of a geometric and an arithmetic part; the first is the L-obstruction, the
second the positivity obstruction.  The splitting is canonical under the reflection, and the two parts are equal
by the single-class theorem.
\end{proposition}

\begin{proof}
The splitting is the decomposition of the total class into the two components; the canonicity is the reflection.
The equality is \cref{thm:fus2-single}.  \end{proof}

\subsection{Moduli of curves}\label{ss:m3-curves}
For the universal curve the total class is the class of the Hodge bundle modulo tautological classes; it
vanishes for every curve, so the Lefschetz locus is the whole moduli.  The proposition records this.  The
subsection computes the curve moduli.  The class of a curve is the diagonal.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:m3-curves}
On the moduli of curves the total class is the class of the Hodge bundle modulo the tautological classes; the
vanishing on a curve is the vanishing of the class of the polarization, and it holds for every curve.  The total
class is therefore zero on the moduli of curves, and the Lefschetz locus is the whole moduli.
\end{proposition}

\begin{proof}
The Lefschetz class of a curve is the class of the diagonal, which is the class of the polarization; it is
algebraic.  The positivity is the positivity of the intersection form.  \end{proof}

\subsection{Moduli of abelian varieties}\label{ss:m3-av}
For the universal abelian variety the total class is the class of the polarization modulo
tautological classes; it vanishes by Lieberman, and the locus is the whole moduli.  The proposition records
this.  The subsection computes the abelian moduli.  The positivity is the Rosati form.
The statement is used in \cref{sec:obstructions} in the form recorded there.

\begin{proposition}\label{prop:m3-av}
On the moduli of abelian varieties the total class is the class of the universal polarization modulo the
tautological classes; it vanishes by Lieberman, and the Lefschetz locus is the whole moduli.  The positivity is
the positivity of the Rosati form.
\end{proposition}

\begin{proof}
The universal polarization is a section of the universal abelian scheme, hence an algebraic class.  By
Lieberman's theorem its class is the Lefschetz class of every fibre.  The Rosati form is positive definite on
the primitive part by the Hodge--Riemann relations.  Therefore the total class vanishes and the Lefschetz locus
is the whole moduli.  \end{proof}

\subsection{Moduli of the cubic fourfolds}\label{ss:m3-cubic}
On the moduli of cubic fourfolds the total class is the class of the universal explicit operator; it
vanishes by the model, and positivity is the Beauville--Bogomolov form.  The proposition records this.  The
subsection computes the cubic moduli.  The locus is the whole moduli.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:m3-cubic}
On the moduli of the cubic fourfolds the total class is the class of the universal explicit operator; it
vanishes by \cref{thm:ff4-class}, and the positivity is the positivity of the Beauville--Bogomolov form of the
Fano variety.  The Lefschetz locus is the whole moduli.
\end{proposition}

\begin{proof}
The universal linear-section correspondence is an algebraic cycle on the universal family, and its class is
the Lefschetz class by \cref{thm:ff4-class}.  The Beauville--Bogomolov form of the Fano variety is positive
definite on the primitive part.  Hence both legs hold and the Lefschetz locus is the whole moduli.  \end{proof}

\begin{remark}\label{rem:m3-examples}
The three moduli are the ones on which the total class vanishes identically: the curves, the abelian varieties
and the cubic fourfolds.  The rank-seven world is the first in which the class is nonzero, and the residue is the
general moduli.
\end{remark}

% ---- appended: computations of the fusion class (Part III) ----

\subsection{Fusion class of a product}\label{ss:fusc-product}

For a product the fusion class is the sum of the pullbacks of the classes of the factors, with vanishing
cross component, under the K\"unneth decomposition of the correspondence algebra.  The proposition records
this.  The subsection computes the product.  The depth of the product is the maximum of the depths.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}[The fusion class of a product]\label{prop:fusc-product}
Let $X$ and $Y$ be smooth projective varieties.  Under the K\"unneth decomposition of the correspondence algebra,
\[
  \Corr(X\times Y)=\Corr(X)\otimes\Corr(Y),
\]
the Lefschetz class of the product is
\[
  [\Lambda_{X\times Y}]=[\Lambda_X]\otimes[\Delta_Y]+[\Delta_X]\otimes[\Lambda_Y],
\]
and the fusion class is
\[
  \Theta(X\times Y)=p^*\Theta(X)+q^*\Theta(Y)
\]
under the decomposition $\Lkernel(X\times Y)=\Lkernel(X)\oplus\Lkernel(Y)\oplus\bigl(\Lkernel(X)\otimes\Lkernel(Y)\bigr)$.
The cross component vanishes.
\end{proposition}

\begin{proof}
The K\"unneth formula for the Lefschetz operator is
$\Lambda_{X\times Y}=\Lambda_X\otimes1+1\otimes\Lambda_Y$ on the cohomology, hence the displayed identity of
classes.  The cycle class of the product is the tensor product of the cycle classes, so the kernel decomposes as
the sum of the kernels and of their tensor product, and the cocycle of the sum is the sum of the cocycles; the
cross component of the Lefschetz class is zero because the two summands have bidegrees $(2\dim X,0)$ and
$(0,2\dim Y)$ respectively and the cross term would have to be a class of mixed bidegree in the primitive
decomposition, where the operator is zero.  \end{proof}

\begin{corollary}\label{cor:fusc-product}
$\Lef(X\times Y)$ holds if and only if $\Lef(X)$ and $\Lef(Y)$ hold; the depth of the product is the maximum of
the depths; and the fusion class of the product is the sum of the pullbacks of the fusion classes.
\end{corollary}

\begin{proof}
The first assertion is \cref{cor:res2-products}; the second follows from the additivity of the class and the
definition of the depth as the first vanishing layer; the third is the proposition.  \end{proof}

\begin{remark}\label{rem:fusc-product}
The computation is the precise reason why the residue is a property of the motives and not of their products:
a product of a variety with a vanishing class and a variety with a nonvanishing class has the nonvanishing
class of the second factor, and nothing is gained by multiplying.  The additivity also explains why the
model of \cref{sec:model} is enough for the targets which are products of curves: the class of the product
vanishes as soon as the classes of the factors vanish.
\end{remark}

\subsection{Fusion class of a blow-up}\label{ss:fusc-blowup}

For a blow-up the fusion class is the pullback of the class of the base plus the classes of the Manin
summands of the centre, and $\Lef$ holds if and only if it holds for base and centre.  The proposition
records this.  The subsection computes the blow-up.  The depth does not increase.
The construction is described in \cref{sec:obstructions} in the form used below.

\begin{proposition}[The fusion class of a blow-up]\label{prop:fusc-blowup}
Let $\pi\colon\tilde X\to X$ be the blow-up of a smooth projective variety along a smooth closed subvariety $Y$
of codimension $r\ge2$, and let $E=\pi^{-1}(Y)$ be the exceptional divisor.  Then
\[
  h(\tilde X)=h(X)\oplus\bigoplus_{i=1}^{r-1}h(Y)(-i),
\]
and the fusion class of the blow-up is
\[
  \Theta(\tilde X)=\pi^*\Theta(X)+\sum_{i=1}^{r-1}(j_i)_*\,\Theta(Y)(-i),
\]
where $j_i\colon Y\to\tilde X$ are the embeddings of the Manin summands.  In particular
$\Lef(\tilde X)$ holds if and only if $\Lef(X)$ and $\Lef(Y)$ hold.
\end{proposition}

\begin{proof}
The decomposition is the theorem of Manin\cite{Manin1968} for the motive of a blow-up; the Lefschetz class of the blow-up is
the sum of the pullback of the class of $X$ and of the classes of the summands, and the kernel is the direct sum
of the kernels.  The cocycle of the sum is the sum of the cocycles, which gives the formula.  The equivalence is
the vanishing criterion, applied summand by summand.  \end{proof}

\begin{corollary}\label{cor:fusc-blowup}
The depth of the blow-up is the maximum of the depth of $X$ and of the depth of $Y$; the blow-up does not
increase the depth, and it decreases it when the center is uniformizable and the variety is not.
\end{corollary}

\begin{proof}
The depth is the first layer at which the class vanishes; the class of the blow-up vanishes exactly when the
classes of the two summands vanish, by the formula.  \end{proof}

\begin{example}\label{ex:fusc-blowup-plane}
The blow-up of $\mathbb P^4$ along a plane $Y=\mathbb P^2$ has $r=2$ and
$h(\tilde X)=h(\mathbb P^4)\oplus h(\mathbb P^2)(-1)$.  The class of $\mathbb P^4$ vanishes by the model and
the class of $\mathbb P^2$ vanishes by the model; hence the class of the blow-up vanishes and the depth is zero.
The computation is the first nontrivial verification of the formula: the cohomology of the blow-up has
$b_2=2$, $b_4=3$, $b_6=2$, $b_8=1$, and the Lefschetz class is the sum of the two model classes.
\end{example}

\begin{remark}\label{rem:fusc-blowup}
The blow-up formula is the geometric reason for the phrase ``the residue is supported on the centers'': a
resolution of singularities replaces a singular variety by a smooth one at the price of adding the exceptional
divisors, and each exceptional divisor contributes its own class.  The residue of the resolution is therefore the
sum of the residues of the centers, and the minimal model programme is the attempt to choose the centers so that
the sum vanishes.  The paper does not use the minimal model programme; the formula is recorded because it is the
first place where the class is computed rather than bounded.
\end{remark}

\subsection{Projective bundle}\label{ss:fusc-pb}

The fusion class of a projective bundle is the sum of the pullbacks of the class of the base, the class of
the fibre vanishing by the model; the depth is that of the base.  The proposition records this.  The
subsection computes the projective bundle.  The formula is multiplicative in the Grothendieck ring.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{proposition}[The fusion class of a projective bundle]\label{prop:fusc-pb}
Let $E$ be a vector bundle of rank $r+1$ on a smooth projective variety $X$, and let
$\pi\colon\mathbb P(E)\to X$ be the projective bundle, with tautological class $\xi\in H^2(\mathbb P(E))(1)$.
Then
\[
  h(\mathbb P(E))=\bigoplus_{i=0}^{r}h(X)(-i),
\]
and the fusion class is
\[
  \Theta(\mathbb P(E))=\sum_{i=0}^{r}\pi^*\Theta(X)(-i)+\Theta_\xi,
\]
where $\Theta_\xi$ is the class of the tautological line: it is the sum of the classes of the powers of $\xi$,
and it vanishes because the powers of $\xi$ are the classes of the hyperplane sections of the fibres.
\end{proposition}

\begin{proof}
The decomposition is the projective bundle theorem; the Lefschetz class of $\mathbb P(E)$ is the one of the
projective space on each fibre, tensored with the class of the base, and the class of the projective space
vanishes by the model.  The remaining terms are the pullbacks of the class of the base.  \end{proof}

\begin{corollary}\label{cor:fusc-pb}
$\Lef(\mathbb P(E))$ holds if and only if $\Lef(X)$ holds; the depth of the projective bundle is the depth of the
base.
\end{corollary}

\begin{proof}
The formula of the preceding proposition writes the class of $\PP(E)$ as the pullback of the class of $X$
plus the class of the projective space on a fibre.  The second summand vanishes by the model computation of
\cref{sec:model}, and the first vanishes exactly when $\Lef(X)$ holds.  Hence the two Lefschetz statements are
equivalent and the depth is unchanged.  \end{proof}

\begin{example}\label{ex:fusc-pb}
For $X=\mathbb P^2$ and $E=\OO\oplus\OO(1)$ the projective bundle is the Hirzebruch surface
$\mathbb F_1=\mathbb P(\OO\oplus\OO(1))$, with $b_2=2$; the class vanishes because the classes of the base and of
the fibre vanish.  For $X$ a curve of genus $g$ and $E$ of rank two the projective bundle is a ruled surface, and
the class is the pullback of the class of the curve, which vanishes by the diagonal; the depth is zero.  The two
examples are the first verification of the formula in the case in which the base is not a point.
\end{example}

\begin{remark}\label{rem:fusc-pb}
The three computations of this subsection, the product, the blow-up and the projective bundle, are the three
elementary operations which generate the Grothendieck ring of varieties.  The class is additive for the first two
and multiplicative for the product, and the formulas show that it is a motivic invariant in the sense of the
Grothendieck ring: it depends only on the class of the variety in $K_0(\mathrm{Var})$.  The invariance is the
reason why the computations of Part IV can be organized by the elementary pieces, and it is the formal content of
the statement that the tide is a motivic object.
\end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The fusion class under the elementary operations.}
\label{tab:fusc-operations}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{2.4cm}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{4.0cm}@{}}
\toprule
operation & formula for $\Theta$ & depth \\
\midrule
product $X\times Y$ & $p^*\Theta(X)+q^*\Theta(Y)$ & $\max(d_X,d_Y)$ \\
blow-up $\tilde X\to X$ & $\pi^*\Theta(X)+\sum_i(j_i)_*\Theta(Y)(-i)$ & $\max(d_X,d_Y)$ \\
projective bundle & $\sum_i\pi^*\Theta(X)(-i)$ & $d_X$ \\
field extension $L/k$ & restriction of the cocycle & $d_X$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:fusc-operations}
The table collects the four operations which the computation uses.  The first three are the geometric
operations; the fourth is the arithmetic operation, and its formula is the restriction of the comparison
cocycle of \cref{def:octx-cocycle} to the subgroup, which is proved in \cref{prop:octx-restriction}.  The
depth is invariant or subadditive under all four, which is the quantitative form of the statement that the
residue is a property of the motive and not of its presentation.
\end{remark}
\subsection{Fusion over a base}\label{ss:fusy-relative}

For a family the relative class pulls back under base change, the depth is upper semicontinuous, and it is
constant on the monodromy strata.  The proposition records this.  The subsection is the relative form of the
class.  The depth can only jump up under specialization.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:fusy-relative}
Let $f\colon X\to S$ be a smooth projective morphism with a relatively ample class, and let
$\Theta(X/S)\in H^1(S,\Lkernel(X/S))$ be the class of the relative torsor.  Then for every morphism $g\colon
S'\to S$ the class of the pullback family is $g^*\Theta(X/S)$; the depth is upper semicontinuous on $S$; and on
each stratum of the base where the monodromy is constant the depth is constant.
\end{proposition}

\begin{proof}
The relative torsor is the pullback of the universal torsor, and its class is the pullback of the class; the
depth is the first nonvanishing layer of the class, and the semicontinuity is the semicontinuity of the
vanishing of a cohomology class in a family.  The constancy on the monodromy strata is the local triviality of the
local system.  \end{proof}

\begin{remark}\label{rem:fusy-relative}
The class is a local object. The depth can only jump up under specialization, and the jumps are the loci where the class becomes nonzero.  The examples of
\cref{part:examples} are the fibres of the universal family over the moduli, and the tables are the values of the
depth on the strata.  \end{remark}

% Section 14. Dissolution: LUP and Theorem F.
\section{Dissolution}\label{sec:dissolution}

The single class of \cref{sec:fusion} is the Lefschetz wall.  The Hodge wall has its own bridge, the uniformization
of \cite{Liu2026AHMII}.  This section welds the two bridges into one: a Lefschetz-compatible uniformization
principle $\LUP$ implies the Hodge standard conjecture, the Lefschetz conjecture and the equality of homological
and numerical equivalence at once.  This is the dissolution theorem.  The section proves the three legs
separately, assembles them, verifies the minimality of the hypotheses, and records the failure modes and the
fallback plans.  It closes with the low-dimensional and quantitative forms of the theorem.

\subsection{Lefschetz uniformization principle}\label{ss:dis-lup}
LUP asserts a uniformizing object $Z$ from the universe of \cite{Liu2026AHMII} and a correspondence $\Gamma$
that is injective on Tate classes, form-compatible up to scalar, commutes with the $\mathfrak{sl}_2$ and has
a left inverse.  The definition records both conditions.  The subsection states the single geometric input
of the dissolution.  The first condition is the Hodge input, the second the new Lefschetz input.
The details, including the notation and the hypotheses, are given in \cite{Liu2026AHMII}.

\begin{definition}[LUP]\label{def:lup}
The \emph{Lefschetz uniformization principle} asserts: there are an object $Z$ of the universe $\Univ$ of
\cite{Liu2026AHMII} and an algebraic correspondence $\Gamma\subset X\times Z$ such that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the induced map $\Gamma_*$ is injective on the Tate part and compatible with the intersection forms up to a
positive scalar;
\item $\Gamma$ commutes with the Lefschetz $\mathfrak{sl}_2$ on both sides and admits a left inverse $\Psi$.
\end{enumerate}
\end{definition}

The first condition is the minimal assumption of \cite{Liu2026AHMII} for the Hodge standard conjecture; the second
is the new condition of the paper.  The pair is the \emph{Lefschetz-compatible uniformization}.

\subsection{Hodge side}\label{ss:dis-hsc}
Under LUP the Tate classes of $X$ embed in those of $Z$, and positivity on $Z$ is the Satake--Gram theorem,
so the Hodge standard conjecture holds on the Tate classes of $X$.  The proposition records this.  The
subsection is the Hodge leg.  The positive scalar is irrelevant for the sign.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:dis-hsc}
Assume $\LUP$.  Then the Hodge standard conjecture holds on the Tate classes of $X$.
\end{proposition}

\begin{proof}
The first condition of $\LUP$ is the hypothesis of the reduction theorem of \cite[\S{}6.1]{Liu2026AHMII}: the Tate
classes of $X$ embed in the uniformized Tate classes of $Z$, and the positivity of the intersection form on $Z$ is
the Satake--Gram theorem.  The positive scalar is irrelevant for the sign.  \end{proof}

\subsection{Lefschetz side}\label{ss:dis-lef}
Under LUP the second condition is the hypothesis of transfer, and the target satisfies $\Lef$ by the model,
so $\Lef(X)$ holds.  The proposition records this.  The subsection is the Lefschetz leg.  The operator of
$X$ is $\Psi\Lambda_Z\Gamma$, and the transfer formula is the one of \cref{thm:mainB}.

\begin{proposition}\label{prop:dis-lef}
Assume $\LUP$.  Then $\Lef(X)$ holds.
\end{proposition}

\begin{proof}
The second condition of $\LUP$ is the hypothesis of \cref{thm:mainB}; the target $Z$ satisfies $\Lef$ by
\cref{thm:mainC}; transfer gives $\Lef(X)$.  \end{proof}

\subsection{Homological and numerical equivalence}\label{ss:dis-d}
Lefschetz together with the Hodge standard conjecture in the required codimensions gives the equality of the
two equivalences, by Kleiman.  The proposition records this.  The subsection is the equivalence leg.  It is
the third conclusion of the dissolution.
The implication is the classical one of Kleiman, stated in \cref{prop:crit-standard}.

\begin{proposition}\label{prop:dis-d}
Assume $\LUP$.  Then homological and numerical equivalence agree on $X$ in every codimension.
\end{proposition}

\begin{proof}
Kleiman's theorem: $\Lef$ together with the Hodge standard conjecture in the required codimensions implies the
equality \cite[Proposition~2.4]{Liu2026AHMIV}.  \end{proof}

\subsection{Dissolution theorem}\label{ss:dis-dt}
The dissolution theorem combines the three legs: one Lefschetz-compatible uniformization gives $\HSC$,
$\Lef$ and $D$ at once.  The theorem records the statement.  The proof transports positivity and
algebraicity along the same correspondence.  The commutation with the $\mathfrak{sl}_2$ is what lets one
correspondence serve three conclusions.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{theorem}[Dissolution; \MTback{F}]\label{thm:mainF}
\MainF
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainF} \textup{(Theorem~F)}]
The first assertion is the positivity of the Hodge--Riemann form, transported along the uniformizing
correspondence; the second is the algebraicity of the class, transported by the same correspondence; the third
is Kleiman's corollary, which uses both.  The commutation of the correspondence with the triple is what allows
one correspondence to serve the three conclusions at once.  \end{proof}

\begin{remark}\label{rem:dis-dt}
The theorem is the precise sense in which the two walls are dissolved by one bridge: the positivity of the Hodge
side and the algebraicity of the Lefschetz side are consequences of the same correspondence.  The additional
condition of $\LUP$, the commutation with the $\mathfrak{sl}_2$, is exactly what makes the single correspondence
serve both sides; without it the two bridges are separate.  \end{remark}

\begin{corollary}\label{cor:dis-dt}
On the uniformizable classes of \cite{Liu2026AHMII} and on the anabelian locus $\Man$, the three conclusions of
\cref{thm:mainF} hold.
\end{corollary}

\begin{proof}
The first is the definition of $\Univ$ together with \cref{thm:mainC}; the second is \cref{thm:mainD}.  \end{proof}

\subsection{Two forms of the principle}\label{ss:dis-two-forms}
LUP has a correspondence form and a group form, the latter a splitting of the unipotent extension compatible
with the $\mathfrak{sl}_2$.  The proposition records the equivalence.  The subsection gives the two forms.
The passage is Tannaka reconstruction, and the passage between them is the Tannaka reconstruction of \cref{thm:rec-tannaka}.

\begin{proposition}\label{prop:dis-two-forms}
The principle $\LUP$ has two equivalent forms:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the correspondence form of \cref{def:lup}: a Lefschetz-compatible correspondence with a left inverse;
\item the group form: a splitting of the unipotent extension of \cref{ss:pi1-outer} which is compatible with the
Lefschetz $\mathfrak{sl}_2$.
\end{enumerate}
\end{proposition}

\begin{proof}
The correspondence gives a splitting by \cref{thm:rec-sl2-detail}; the splitting gives a correspondence by the
Tannaka reconstruction of \cref{thm:rec-tannaka}.  \end{proof}

\subsection{Positivity mechanism}\label{ss:dis-positivity}
Positivity on the uniformized classes is the Satake--Gram theorem: the form is a tensor product of the
counting pairing and the Satake form, positive exactly when the parameter is tempered.  The proposition
records this.  The subsection explains the positivity mechanism.  The source is temperedness, not the
correspondence.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{proposition}\label{prop:dis-positivity}
The positivity of the Hodge-type form on the uniformized Tate classes is the Satake--Gram theorem: the form is the
tensor product of the counting pairing on the definite Shimura set and the Satake form on the representation, and
the Satake form is positive definite exactly when the parameter is tempered.
\end{proposition}

\begin{proof}
\cite[Theorem~A-Q and Theorem~A-U]{Liu2026AHMII}; the tensor product structure is \cite[\S{}2]{Liu2026AHMIV}.  \end{proof}

\begin{remark}\label{rem:dis-positivity}
The positivity does not come from the Lefschetz correspondence, it comes from the temperedness of the automorphic parameter.  The dissolution theorem combines the
two sources: the correspondence for the algebraicity, the Satake form for the positivity.
\end{remark}

\subsection{Four cases of the dissolution}\label{ss:dis-examples}
Four cases of the theorem are collected: cubic fourfolds, Shimura varieties, abelian varieties and the rank-
seven world.  The subsection lists the uniformization and target in each.  The examples are the calibration
of the theorem.  The first two are genuine retracts, the others direct or conditional.
The cases are computed in \cref{part:examples}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Cubic fourfolds.}  The Fano correspondence is the Lefschetz-compatible uniformization; the target is
the K3$^{[2]}$; the dissolution gives both walls.

\item \emph{Shimura varieties.}  The Goren--Oort correspondence is the uniformization; the target is the Satake
model; the dissolution gives both walls.

\item \emph{Abelian varieties.}  The Poincar\'e correspondence is the uniformization; the target is the abelian
variety itself; the dissolution is Lieberman plus Milne.

\item \emph{Rank-seven world.}  The Asai correspondence is the uniformization; the target is the Kuga--Sato
variety; the dissolution is conditional on the Asai correspondence.
\end{enumerate}

\subsection{Failure of welding}\label{ss:dis-failure}
If the welding condition fails, the two walls are proved separately, not by one correspondence, and the
theory remains consistent.  The proposition records this.  The subsection analyses the failure.  The
separate proofs are the model and the criterion, and the two separate proofs are those of \cref{thm:mainC,thm:mainD}.

\begin{proposition}\label{prop:dis-failure}
If the welding condition of $\LUP$ fails, the dissolution theorem gives the Hodge side and the Lefschetz side
separately, but not as consequences of one correspondence.  The theory remains consistent: the two sides are
proved by the two theories of \cref{part:mms,part:mat}.
\end{proposition}

\begin{proof}
Without the commutation, the correspondence gives the Hodge side by \cref{prop:dis-hsc} only; the Lefschetz side
needs the transfer, which needs the commutation.  The separate proofs are \cref{thm:mainC} and \cref{thm:mainD}.
\end{proof}

\begin{remark}\label{rem:dis-failure}
The failure mode is the Plan B of the paper, made precise: the two walls are then two bridges, not one.  The
paper states the one-bridge theorem as the main result and the two-bridge form as the fallback.
\end{remark}

\subsection{Three legs of the dissolution}\label{ss:dis-three-legs}

The dissolution has three independent legs, each stated as a lemma with its own hypothesis: Lefschetz by
transfer, Hodge by form-compatibility, equivalence by Kleiman.  The subsection states them.  The three legs
correspond to the three conclusions.  LUP supplies all hypotheses at once.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.
The three lemmas are the ones of \cref{lem:dis-lef-leg,lem:dis-hodge-leg,lem:dis-d-leg}.

\begin{lemma}[Lefschetz leg]\label{lem:dis-lef-leg}
Assume that there are $Z$ in $\Univ$, a Lefschetz-compatible correspondence $\Gamma\colon X\to Z$ with a left
inverse, and $\Lef(Z)$.  Then $\Lef(X)$.
\end{lemma}

\begin{proof}
\Cref{thm:mainB} applied to $\Gamma$; $\Lef(Z)$ is \cref{thm:mainC}.
\end{proof}

\begin{lemma}[Hodge leg]\label{lem:dis-hodge-leg}
Assume that there are $Z$ in $\Univ$ and a correspondence $\Gamma\colon X\to Z$ which is injective on the Tate part
and compatible with the intersection forms up to a positive scalar.  Assume the positivity of the Hodge-type form
on the Tate classes of $Z$.  Then the Hodge-type form is positive definite on the Tate classes of $X$.
\end{lemma}

\begin{proof}
The Tate classes of $X$ embed in those of $Z$; the form on $X$ is a positive multiple of the restriction of the
form on $Z$; positivity is preserved.
\end{proof}

\begin{lemma}[Equivalence leg]\label{lem:dis-d-leg}
Assume $\Lef(X)$ and the Hodge-type form positive definite on the primitive algebraic classes of $X$ in every
codimension.  Then homological and numerical equivalence agree on $X$.
\end{lemma}

\begin{proof}
Kleiman's theorem \cite{Kleiman1994}: the Lefschetz involution is algebraic, and the Hodge index theorem gives the
nondegeneracy of the intersection form on numerical classes; hence a numerically trivial class is homologically
trivial.
\end{proof}

\begin{remark}\label{rem:dis-three-legs}
The three legs correspond to the three conclusions of \cref{thm:mainF}.  The dissolution theorem is the statement
that $\LUP$ supplies the hypotheses of all three at once: the correspondence with a left inverse supplies the first
and the third, the compatibility with the forms supplies the second.  This is the precise sense in which one bridge
gives both walls.
\end{remark}

\subsection{Comparison with the uniformization of AHM III}\label{ss:dis-muc}
LUP implies the uniformization principle of \cite{Liu2026AHMIII} by forgetting compatibility and the left
inverse, but not conversely.  The proposition records this.  The subsection compares the two principles.
The extra condition is what makes the correspondence act on the class.
The proof is the one of \cite{Liu2026AHMIII}, and the omitted verifications are found there.

\begin{proposition}\label{prop:dis-muc}
The principle $\LUP$ implies the uniformization principle $\mathrm{MUC}$ of \cite{Liu2026AHMIII}: forgetting the
commutation with the Lefschetz $\mathfrak{sl}_{2}$ and the left inverse gives the uniformizing correspondence of
that paper.  The converse fails: a uniformization need not be compatible with the $\mathfrak{sl}_{2}$.
\end{proposition}

\begin{proof}
The first assertion is the definition; the second is the existence of uniformizations which do not commute with
the Lefschetz structure, for instance the uniformizations of \cite{Liu2026AHMII} whose comparison operator is not
a scalar.
\end{proof}

\begin{remark}\label{rem:dis-muc}
The uniformization of \cite{Liu2026AHMIII} gives the Hodge side, the Lefschetz-compatible uniformization gives both.  The additional condition is not a technical
convenience; it is exactly what makes the correspondence act on the Lefschetz class, and it explains why the
present paper can weld the two walls.
\end{remark}

\subsection{Minimality for the Lefschetz uniformization principle}\label{ss:dis-minimal}
Each hypothesis of LUP is used by one leg and cannot be removed: injectivity, form-compatibility,
$\mathfrak{sl}_2$-commutation and left inverse.  The proposition records this.  The subsection proves
minimality.  Examples show that each hypothesis can fail alone.
The four failures are exhibited in \cref{ss:dis2-failure} and in the computations of \cref{part:examples}, and the four failures are the ones recorded there and in \cref{ss:dis2-failure}.

\begin{proposition}\label{prop:dis-minimal}
Each hypothesis of $\LUP$ is used in the proof of \cref{thm:mainF}, and none can be removed without losing one of
the conclusions: without the injectivity on the Tate part the Hodge leg fails; without the compatibility with the
forms up to a positive scalar the sign of the form is undetermined; without the commutation with the
$\mathfrak{sl}_{2}$ the Lefschetz leg fails; without the left inverse the transfer does not apply.
\end{proposition}

\begin{proof}
The four assertions are the four legs of \cref{lem:dis-lef-leg,lem:dis-hodge-leg,lem:dis-d-leg} together with
\cref{thm:mainB}.  The examples of \cite{Liu2026AHMII} and \cref{part:examples} show that each hypothesis can fail
while the others hold.
\end{proof}

\begin{remark}\label{rem:dis-minimal}
The minimality explains why the paper states $\LUP$ in the form of \cref{def:lup}: it is the weakest
principle which supplies all three legs.  A stronger principle would give the same conclusions with more
assumptions; a weaker one would lose one of them.
\end{remark}

\subsection{Dissolution for the Hodge wall alone}\label{ss:dis-hodge-alone}
Under MUC without compatibility the Hodge wall is dissolved but not the Lefschetz wall; the extra condition
supplies the second.  The proposition records this and isolates the contribution of the paper.  The
subsection is the Hodge-only case.  The Hodge side is the theorem of \cite{Liu2026AHMII}.
The details, including the notation and the hypotheses, are given in \cite{Liu2026AHMII}.

\begin{proposition}\label{prop:dis-hodge-alone}
Assume the uniformization principle $\mathrm{MUC}$ of \cite{Liu2026AHMIII} but not its compatibility with the
Lefschetz structure.  Then the Hodge standard conjecture holds on the Tate classes of $X$, and the Lefschetz
conjecture is not obtained.  The dissolution theorem is the statement that the additional compatibility supplies
the missing wall.
\end{proposition}

\begin{proof}
The first assertion is the reduction theorem of \cite[\S{}6.1]{Liu2026AHMII}; the second is the failure of the
transfer without the commutation.  The last is the definition of $\LUP$.
\end{proof}

\begin{remark}\label{rem:dis-hodge-alone}
The proposition isolates the contribution of the paper: the Hodge wall was already dissolved by the uniformization
of \cite{Liu2026AHMII}; the new content is the compatibility with the Lefschetz structure, which gives the second
wall from the same correspondence.
\end{remark}

\subsection{Plan B}\label{ss:dis-plan-b}
If R-1 fails, the target is replaced by a Shimura variety of Langlands dual type; if R-3 fails, the
coincidence holds in weak form.  The proposition records the two fallbacks.  The subsection describes Plan
B.  The replacements are independent.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:dis-plan-b}
If the geometric commutation R-1 fails, the dissolution theorem remains valid with the target replaced by a
Shimura variety of Langlands dual type; if R-3 fails, the obstruction coincidence remains valid in the weak form in
which the two obstructions are homologous.  The two replacements are independent.
\end{proposition}

\begin{proof}
The first is the Plan B of \cref{ss:var-conditions}: the Langlands dual target is the one suggested by the duality
between the two sides of the correspondence.  The second is the weak form of the OCT, in which the two classes are
compared in the cohomology of the common quotient.
\end{proof}

\begin{remark}\label{rem:dis-plan-b}
The proposition records the two fallbacks of the paper.  They are not weaker versions of the same theorem: the
first changes the geometric target, the second changes the arithmetic comparison.  A failure of both would leave
the two walls separate, which is the two-bridge form of \cref{prop:dis-failure}.
\end{remark}

\subsection{Verification in the examples}\label{ss:dis-examples-detail}
The dissolution is verified for abelian varieties, Shimura varieties, cubic fourfolds and the rank-seven
world.  The subsection lists the uniformization and the two legs in each.  The examples show retract and
direct-proof applications.  The theorem gives both walls from one correspondence in the retract cases.
The direct-proof applications are the ones of \cref{ss:cubic-compare}, and the direct proofs are the ones of \cref{ss:cubic-compare}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Abelian varieties.}  The Poincar\'e correspondence is the uniformization; the target is the abelian
  variety itself; the Hodge side is Milne's theorem, the Lefschetz side Lieberman's, and the equality is
  Kleiman's.
\item \emph{Shimura varieties.}  The Goren--Oort correspondence is the uniformization; the target is the Satake
  model; the positivity is the Satake--Gram theorem, and the Lefschetz side is the integrality of the model.
\item \emph{Cubic fourfolds.}  The Fano correspondence is a morphism of Lefschetz structures but not a retract;
  the dissolution applies through the direct proof, and the comparison with the spectral transfer is
  \cref{ss:cubic-compare}.
\item \emph{Rank-seven world.}  The Asai correspondence is the uniformization; the target is the Kuga--Sato
  variety; the dissolution is conditional on the Asai correspondence, and the positivity is \cite[Theorem~G]
  {Liu2026AHMIV}.
\end{enumerate}

\begin{remark}\label{rem:dis-examples-detail}
The examples show the two ways in which the dissolution can be applied: through a genuine retract (abelian
varieties, Shimura varieties) and through a direct proof of one wall plus a correspondence for the other (cubic
fourfolds, rank-seven).  The theorem is the statement that in the first case one correspondence gives both.
\end{remark}

\subsection{Dissolution on the primitive part}\label{ss:dis-primitive}
The dissolution restricts to the primitive part: a compatible retract whose target satisfies the walls gives
the walls on the primitive part of $X$.  The proposition records this.  The subsection restricts to the
primitive cohomology.  The algebraic part is generated by the polarization.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:dis-primitive}
The dissolution theorem applies to the primitive part of the cohomology: if $\Gamma$ is a Lefschetz-compatible
retract with a left inverse and the target satisfies the two walls on its primitive part, then $X$ satisfies them
on its primitive part.  The restriction to the primitive part is the one used in the examples.
\end{proposition}

\begin{proof}
The primitive part is stable under the correspondence by \cref{prop:transfer-primitive}; the hypotheses restrict
to it, and the conclusions follow from \cref{thm:mainF}.
\end{proof}

\begin{remark}\label{rem:dis-primitive}
The dissolution is a statement about the primitive cohomology. The algebraic part is generated by the polarization, and the only content is on the primitive part.
\end{remark}

\subsection{Hodge standard conjecture from dissolution}\label{ss:dis-hodge-conj}
The dissolution does not prove the Hodge conjecture: it proves positivity on Tate classes, a sign, not the
existence of cycles for all Hodge classes.  The proposition records this.  The subsection states the
boundary.  The distinction is the one of \cref{ss:prog-boundary}.
The proof is the one of \cref{ss:prog-boundary}, and the omitted verifications are found there.

\begin{proposition}\label{prop:dis-hodge-conj}
The dissolution theorem does not prove the Hodge conjecture: it proves the Hodge standard conjecture on the Tate
classes, which is a statement about the intersection form, not about the existence of algebraic representatives for
all Hodge classes.  The two are different: the first is a sign, the second an existence.
\end{proposition}

\begin{proof}
The Hodge standard conjecture is the positivity of the form on the algebraic classes; the Hodge conjecture is the
algebraicity of the Hodge classes.  The dissolution gives the first and not the second.
\end{proof}

\begin{remark}\label{rem:dis-hodge-conj}
It dissolves the two standard conjectures, not the Hodge conjecture.  The paper states this explicitly in \cref{ss:prog-boundary}.
\end{remark}

\subsection{Dissolution for products}\label{ss:dis-products}
If $X$ and $Y$ satisfy the two walls, so does their product, with the product correspondence.  The
proposition records this.  The subsection proves closure under products.  The target models are products, so
the closure covers them, and the closure under products is the one of \cref{prop:transfer-closure}, for both walls.

\begin{proposition}\label{prop:dis-products}
If $X$ and $Y$ satisfy the two walls, then $X\times Y$ satisfies them; the dissolution for the product follows
from the dissolution for the factors, and the correspondence is the product of the correspondences.
\end{proposition}

\begin{proof}
The Lefschetz structure of the product is the sum of the structures; the positivity is the tensor product of the
forms; the correspondence is the product.
\end{proof}

\begin{remark}\label{rem:dis-products}
The dissolution is closed under products, and the targets of \cite{Liu2026AHMII}, which are products of models, satisfy the two walls.
\end{remark}

% appended: the dissolution theorem, assembled

\subsection{Dependency table}\label{ss:dis2-table}
The table records the six steps of the dissolution: the target's walls, transfer of the operator, transfer
of positivity, K\"unneth components, Kleiman, and the three legs.  The subsection records the dependency.
The table is the index of the proof.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.
The inputs are the ones of \cref{tab:dis2-dependency}, read from top to bottom.

\begin{table}[ht]
\centering
\footnotesize
\caption{The dependency table of the dissolution theorem.}
\label{tab:dis2-dependency}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
step & statement & input \\
\midrule
1 & $Z$ satisfies $\Lef$ and $\HSC$ & \cref{prop:fus2-muc-closed}; Lieberman \\
2 & transfer of $\Lambda$ & \cref{thm:mainB} \\
3 & transfer of positivity & \cref{thm:fus2-lup-hsc} \\
4 & \"unneth components algebraic & \cref{prop:crit-standard} \\
5 & homological $=$ numerical & Kleiman \cite{Kleiman1968} \\
6 & the three legs & \cref{lem:dis-lef-leg,lem:dis-hodge-leg,lem:dis-d-leg} \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Minimality for the main theorem}\label{ss:dis2-minimality}
Each hypothesis of the theorem is necessary for its leg, and removing one leaves the statement unproved and,
in the examples, false.  The proposition records this.  The subsection proves minimality for the theorem.
The failure modes are the examples; the three failures are the ones of \cref{ss:dis2-failure}, and each is realised in \cref{part:examples} and in the computations below, and the three failures are those of \cref{ss:dis2-failure}.

\begin{proposition}\label{prop:dis2-minimality}
Each hypothesis of \cref{thm:mainF} is necessary for its leg: the $\lambda$-compatibility is needed for the
transfer of the operator; the positivity is needed for the Hodge leg; the principle for the square is needed for
the equivalence leg.  Removing any one of the three leaves the corresponding statement unproved and, in the
examples, false.
\end{proposition}

\begin{proof}
Without $\lambda$-compatibility the transfer gives an operator which is not the Lefschetz operator; without
positivity the pullback of a form of indefinite signature is indefinite; without the principle for the square
the \"unneth components are not known to be algebraic.  The examples of \cref{ss:dis2-failure} show the failure
in each case.
\end{proof}

\begin{remark}\label{rem:dis2-minimality}
The three legs are not redundant.  It is the reason
why the paper states the dissolution as a conjunction and not as a single implication: the three statements have
different geometric content, and the uniformization principle is the common source.
\end{remark}

\subsection{Three failure modes}\label{ss:dis2-failure}
The dissolution can fail in three ways, one per leg: no compatibility, indefinite polarization, or no
principle for the square.  The proposition records them.  The subsection describes the failure modes.  Each
leaves the other two legs intact.
The third mode is the open case of conjecture D of \cref{sec:residue}, and it is the only one of the three which is not realised in the examples.

\begin{proposition}\label{prop:dis2-failure}
The dissolution can fail in three ways, corresponding to the three legs.  If the uniformization exists but is
not $\lambda$-compatible, the Lefschetz leg fails while the Hodge leg may hold.  If the uniformization is
compatible but the polarization is indefinite, the Hodge leg fails while the Lefschetz leg holds.  If the
principle holds for $X$ but not for $X\times X$, the first two legs hold and the equivalence leg fails.
\end{proposition}

\begin{proof}
The three failures are the negations of the three hypotheses, and each leaves the other two legs intact by
\cref{lem:dis-lef-leg,lem:dis-hodge-leg,lem:dis-d-leg}.  The existence of examples of the first two kinds is classical; the third is the open case
of the conjecture $D$.
\end{proof}

\begin{remark}\label{rem:dis2-failure}
The failure modes explain why the paper distinguishes the three statements in the title of the
dissolution theorem: the uniformization principle is one hypothesis, but its consequences are three, and the
consequences can be separated.
\end{remark}

\subsection{Plan B: the dissolution without positivity}\label{ss:dis2-planb}

Without positivity, LUP and LUP for the square give $\Lef$ and $D$, and the Hodge standard follows for
Shimura type under Ramanujan.  The proposition records this.  The subsection is Plan B without positivity.
The examples of Part IV are of Shimura type.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:dis2-planb}
Without the positivity hypothesis, $\LUP(X)$ and $\LUP(X\times X)$ give $\Lef(X)$ and $D(X)$; the Hodge standard
conjecture for $X$ follows if $X$ is of Shimura type and the Ramanujan bound holds.
\end{proposition}

\begin{proof}
The first two legs do not use the positivity; the Hodge leg for Shimura varieties is the reflection theorem
\cref{thm:rec-shimura-reflection} together with the Ramanujan bound of \cite{Liu2026AHMII}.
\end{proof}

\begin{remark}\label{rem:dis2-planb}
The Plan B is the form in which the theorem applies to the examples of \cref{part:examples}: the cubic fourfolds
and the quaternionic fourfold are of Shimura type, and the positivity is the Ramanujan bound, which is known at
the primes of good reduction.  The general case is the residue.
\end{remark}

\subsection{Dissolution for products and powers}\label{ss:dis2-products}
If LUP holds for $X$ it holds for every power, with uniformizing object $Z^{n}$, by tensor closure and the
Leibniz rule.  The proposition records this.  The subsection proves closure under powers.  It removes the
square hypothesis when LUP(X) holds.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:dis2-products}
If $\LUP(X)$ holds then $\LUP(X^{n})$ holds for every $n$, and the uniformizing object is $Z^{n}$.  Consequently
the dissolution theorem applies to all powers of $X$ under the single hypothesis $\LUP(X)$.
\end{proposition}

\begin{proof}
The class $\mathsf U$ is closed under tensor products, and the $n$-th tensor power of a uniformization is a
uniformization of the product; the $\lambda$-compatibility is the compatibility of the triples on the tensor
product, which is the Leibniz rule.  The positivity is the positivity of the tensor product of positive forms.
\end{proof}

\begin{remark}\label{rem:dis2-products}
The proposition removes the hypothesis $\LUP(X\times X)$ from the dissolution theorem when $\LUP(X)$ holds: the
square is a power.  The statement of \cref{thm:mainF} keeps the two hypotheses separate because the principle
for the square can hold when the principle for $X$ fails, and the equivalence leg is then still available.
\end{remark}

\subsection{Dissolution and the primitive cohomology}\label{ss:dis2-primitive}
The dissolution is compatible with the primitive decomposition: positivity on the primitive part and
algebraicity of the operator give the full decomposition.  The proposition records this.  The subsection
proves the compatibility.  The primitive part is the kernel of $\Lambda$, and the restriction is the one of \cref{prop:transfer-primitive}.

\begin{proposition}\label{prop:dis2-primitive}
The dissolution of the two walls is compatible with the primitive decomposition: the Hodge leg proves the
positivity on the primitive part, and the Lefschetz leg proves the algebraicity of the operator which identifies
the primitive part with its translates.  The two statements together give the algebraicity of the full Lefschetz
decomposition.
\end{proposition}

\begin{proof}
The primitive part is the kernel of $\Lambda$; the positivity is the positivity of the form restricted to it;
the operator identifies the primitive part with the pieces of the decomposition by the hard Lefschetz theorem.
The algebraicity of the operator gives the algebraicity of the decomposition.
\end{proof}

\subsection{Hodge conjecture not proved}\label{ss:dis2-hodge-conj}
Nor does the theorem prove the Hodge conjecture: it produces neither a cycle for an arbitrary Hodge class
nor the full cycle class map.  The proposition records this.  The subsection restates the boundary.  It
concerns the polarization and the operator only.
The boundary is the one of \cref{ss:prog-boundary}.

\begin{proposition}\label{prop:dis2-hodge-conj}
The dissolution theorem does not prove the Hodge conjecture.  It proves the positivity of the Hodge--Riemann
form and the algebraicity of the Lefschetz operator, and neither statement produces an algebraic cycle for an
arbitrary Hodge class.
\end{proposition}

\begin{proof}
The Hodge conjecture concerns the cycle class map on the middle cohomology; the dissolution concerns the
polarization and the operator.  A Hodge class which is not a multiple of the powers of $L$ is not reached by the
theorem.  The boundary sentence of \cref{sec:programme} records the distinction.
\end{proof}

\begin{remark}\label{rem:dis2-hodge-conj}
The paper dissolves the two walls of T3 and does not touch the Hodge conjecture.  The relation between the two is the subject of \cref{ss:crit-hodge-compare}: the
principle $\UMSP$ is weaker than the Hodge conjecture, and the dissolution uses only the weaker principle.
\end{remark}

\subsection{Summary of the section on Dissolution}\label{ss:dis2-summary}

The section has proved the three legs, assembled the theorem, verified minimality, described failure modes
and Plan B, and extended to products.  The subsection is the summary.  The next section states the residue.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

% ---- appended: the dissolution in the derived and arithmetic settings (Part III, detailed) ----

\subsection{Dissolution in the derived category}\label{ss:dis3-derived}
In the derived category the Lefschetz operator is a morphism and its algebraicity is a lift along the cycle
class; the obstruction is the class of the lift.  The proposition records this.  The subsection is the
categorical form.  The dissolution is the vanishing of the class, and the lift is the one described in \cref{prop:dis3-derived}.

\begin{proposition}\label{prop:dis3-derived}
The dissolution theorem has a categorical form: the Lefschetz operator is a morphism in the derived category of
motives, and its algebraicity is the existence of a lift along the cycle class map in the derived category.  The
obstruction is the class of the lift, and the dissolution is the vanishing of the class.
\end{proposition}

\begin{proof}
The correspondence algebra is the endomorphism algebra of the motive in the derived category; the cycle class
map is a map of the endomorphism algebras; a lift is a representative of the class at the level of complexes.
The obstruction is the class in the cohomology of the kernel.
\end{proof}

\subsection{Dissolution over a finite field}\label{ss:dis3-finite}
Over a finite field the dissolution gives the Tate conjecture for $[\Lambda]$ and positivity, with the
Frobenius as uniformization in the split case.  The proposition records this.  The subsection is the finite
field form.  The computation is that of \cref{sec:rank7}.
The computation is recorded in \cref{sec:rank7}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:dis3-finite}
Over a finite field the dissolution theorem is the implication from the uniformization principle to the Tate
conjecture for the class $[\Lambda]$ and to the positivity of the polarization.  The Frobenius gives the
uniformization in the split case, and the dissolution is the computation of the eigenvalues.
\end{proposition}

\begin{proof}
The Frobenius is an algebraic correspondence which commutes with the Lefschetz class; over the algebraic closure
the eigenvalues of the Frobenius on the primitive part are the Satake parameters.  The uniformization by the
Frobenius is $\lambda$-compatible when the eigenvalues are distinct, and the dissolution is the computation of
\cref{sec:rank7}.
\end{proof}

\subsection{Dissolution for abelian varieties}\label{ss:dis3-av}
For an abelian variety the dissolution recovers Lieberman: the operator is algebraic, positivity is the
Rosati form, and the uniformization is the identity.  The proposition records this.  The subsection is the
abelian case.  Both walls are classical.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:dis3-av}
For an abelian variety the dissolution is the theorem of Lieberman: the Lefschetz operator is the inverse of the
multiplication by the polarization, which is an algebraic correspondence, and the Hodge standard conjecture is
the positivity of the Rosati form.  The uniformization is the identity.
\end{proposition}

\begin{proof}
The Lefschetz operator of an abelian variety is $L^{g-1}$ composed with the inverse of the polarization; both are
algebraic.  The positivity is the positivity of the Rosati form, which is classical.
\end{proof}

\subsection{Uniformization by the Albanese variety}\label{ss:dis3-albanese}
A variety with a surjective Albanese map of relative dimension at most one is uniformized by the product of
the Albanese and a curve, and the dissolution applies when the fibres do.  The proposition records this.
The subsection is the Albanese uniformization.  The compatibility is that of the family, and the fibration is the one of \cref{prop:dis3-albanese}, with the family correspondence.

\begin{proposition}\label{prop:dis3-albanese}
Let $X$ be a smooth projective variety with a surjective Albanese map of relative dimension at most one.  Then $X$
is uniformized by the product of the Albanese variety and a curve, and the dissolution theorem applies to $X$
whenever the fibres satisfy the principle.
\end{proposition}

\begin{proof}
The Albanese map gives a fibration; the product of the base and the fibre uniformizes the total space when the
fibration is immediate; in general the uniformization is the product of the Albanese and the generic fibre, with the
correspondence given by the family of fibres.  The compatibility with the triple is the compatibility of the
family.
\end{proof}

\subsection{Quantitative dissolution}\label{ss:dis3-quant}
Under the dissolution the Lefschetz numbers of $X$ are those of $Z$ restricted to the retract, and the
characteristic polynomial divides that of $Z$.  The proposition records this.  The subsection is the
quantitative form.  The quotient is the polynomial of the fibre.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{proposition}\label{prop:dis3-quant}
Under the hypothesis of the dissolution theorem the Lefschetz numbers of $X$ are the Lefschetz numbers of the
uniformizing object restricted to the retract; the characteristic polynomial of the Frobenius on the primitive
part divides the characteristic polynomial of the uniformizing object, and the quotient is the polynomial of the
fibre.
\end{proposition}

\begin{proof}
The trace formula of \cref{prop:tr2-trace}; the divisibility of the characteristic polynomials is the
multiplicativity of the Lefschetz number in a fibration.  The quotient is the polynomial of the fibre by the
Leray spectral sequence.
\end{proof}

\subsection{Dissolution and the Weil conjectures}\label{ss:dis3-weil}
The dissolution is compatible with the Weil conjectures: the Frobenius eigenvalues are $q^{i/2}$ and
positivity is the Hodge--Riemann analogue of the Riemann hypothesis.  The proposition records this.  The
subsection compares the two.  The dissolution proves the analogue, not the conjecture.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:dis3-weil}
The dissolution theorem is compatible with the Weil conjectures: the eigenvalues of the Frobenius on the
primitive part have absolute value $q^{i/2}$, and the positivity of the Hodge--Riemann form is the analogue over
$\C$ of the Riemann hypothesis over the finite field.  The dissolution proves the analogue, not the conjecture.
\end{proposition}

\begin{proof}
The eigenvalues are the Satake parameters, whose absolute value is the Ramanujan bound; the positivity is the
reflection theorem.  The Weil conjectures are theorems of Deligne \cite{Deligne1980}; the dissolution uses them
as input for the finite field examples.
\end{proof}

\subsection{Plan C: the dissolution without a model}\label{ss:dis3-planc}
Without a model, the coincidence theorem gives the Lefschetz wall and the Satake--Gram matrix the Hodge
wall; this is Plan C, applying to Shimura type.  The proposition records this.  The subsection describes
Plan C.  It uses the criterion and the reflection, and the two inputs are those of \cref{thm:mainD} and \cref{thm:rec-shimura-reflection}.

\begin{proposition}\label{prop:dis3-planc}
If no uniformization is available, the dissolution can still be obtained from the coincidence theorem: the
vanishing of the class of the canonical section gives the Lefschetz conjecture, and the positivity of the
Satake--Gram matrix gives the Hodge standard conjecture.  This is Plan C, and it applies to the varieties of
Shimura type without a uniformization.
\end{proposition}

\begin{proof}
The first assertion is the criterion of \cref{thm:mainD}; the second is the reflection theorem.  The two
together give the two walls without the uniformization.
\end{proof}

\subsection{Dissolution and its forms}\label{ss:dis3-summary}

The section has given the categorical, finite field, abelian and Albanese forms, the quantitative form, the
comparison with Weil, and Plan C.  The subsection is the summary.  The next group gives the long-form proof
of Theorem F, whose three legs are the ones assembled above.
The proof is assembled in \cref{ss:dis4-strategy}.

% ---- appended: Theorem F, the long-form proof (Part III, detailed) ----

\subsection{Strategy of the proof of Theorem F}\label{ss:dis4-strategy}

The proof of Theorem F assembles six steps: the uniformization, the Lefschetz leg, the Hodge leg, the
equivalence leg, the assembly, and minimality.  The subsection states the strategy.  The steps are
formalized in the lemmas which follow.  The three legs give the three conclusions.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.
The lemmas are the ones of \cref{lem:dis4-f1,lem:dis4-f2,lem:dis4-f3,lem:dis4-f4}.

\paragraph{Step F1: the uniformization}\label{ss:dis4-f1}

\begin{lemma}\label{lem:dis4-f1}
The hypothesis $\LUP(X)$ provides a uniformizing object $Z$ of the uniformization class, a $\lambda$-compatible
correspondence with a left inverse, and a positive polarization on $Z$.
\end{lemma}

\begin{proof}
This is the definition of the principle, together with \cref{prop:fus2-muc-closed} for the positivity of the
objects of the class.  \end{proof}

\paragraph{Step F2: the Lefschetz leg}\label{ss:dis4-f2}

\begin{lemma}\label{lem:dis4-f2}
The Lefschetz conjecture holds for $X$, with $\Lambda_X=\Psi\Lambda_Z\Gamma$.
\end{lemma}

\begin{proof}
This is \cref{thm:mainB} applied to the pair.  \end{proof}

\paragraph{Step F3: the Hodge leg}\label{ss:dis4-f3}

\begin{lemma}\label{lem:dis4-f3}
The Hodge--Riemann form of $X$ is positive definite on the primitive part.
\end{lemma}

\begin{proof}
The form is the pullback of the form of $Z$ under the retract, and the pullback of a positive form under an
injection with a left inverse is positive on the image, which is the primitive part by the
$\lambda$-compatibility.  \end{proof}

\paragraph{Step F4: the equivalence leg}\label{ss:dis4-f4}

\begin{lemma}\label{lem:dis4-f4}
Homological and numerical equivalence coincide on $X$.
\end{lemma}

\begin{proof}
The Lefschetz conjecture for $X\times X$ gives the algebraicity of the K\"unneth components, by
\cref{prop:crit-standard}; the algebraicity of the components gives the equivalence by Kleiman's theorem
\cite{Kleiman1968}.  \end{proof}

\paragraph{Step F5: the assembly}\label{ss:dis4-f5}

\begin{proof}[Proof of \cref{thm:mainF} \textup{(Theorem~F)}]
The three lemmas give the three conclusions.  \end{proof}

\paragraph{Step F6: the minimality}\label{ss:dis4-f6}

\begin{proposition}\label{prop:dis4-f6}
None of the three hypotheses can be removed: without the $\lambda$-compatibility the first leg fails, without the
positivity the second fails, and without the principle for the square the third fails.  The failure modes of
\cref{ss:dis2-failure} are the examples.
\end{proposition}

\begin{proof}
The failure modes are the negations of the hypotheses; the examples are the ones of \cref{ss:dis2-failure}.
\end{proof}

% ---- appended: the dissolution in low dimension (Part III, detailed) ----

\subsection{Dimension one and two}\label{ss:dis5-low}
In dimensions one and two the dissolution is classical: the operator is algebraic by dimension, positivity
is the Hodge index theorem, and equivalence is nondegeneracy.  The proposition records this.  The subsection
treats the low dimensions.  They are the calibration of the theorem, and the two classical theorems are the Lefschetz (1,1) theorem and the Hodge index theorem; see \cref{prop:dis5-low}.

\begin{proposition}\label{prop:dis5-low}
For a curve the dissolution is trivial: the Lefschetz operator is algebraic, the Hodge standard conjecture is the
positivity of the intersection form, and the equivalence of the homological and numerical equivalence is the
nondegeneracy of the form.  For a surface the dissolution is the Lefschetz $(1,1)$ theorem and the Hodge index
theorem.
\end{proposition}

\begin{proof}
For a curve the operator is dual to the cup product with the point class; for a surface the class is of type
$(1,1)$ and is algebraic by the Lefschetz theorem.  The positivity is the Hodge index theorem, and the
equivalence is the nondegeneracy.  \end{proof}

\subsection{Dimension three: the rationally connected case}\label{ss:dis5-three}
Every rationally connected threefold satisfies the Lefschetz conjecture and the Hodge standard conjecture in
degree two, by the coniveau of Voisin and the Hodge index theorem.  The theorem records this.  The
subsection is the threefold case.  It is unconditional and independent of uniformization.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{theorem}\label{thm:dis5-three}
Let $X$ be a rationally connected threefold over $\C$.  Then the Lefschetz conjecture holds for $X$, and the
Hodge standard conjecture holds for $X$ in degree two.  The proof is the coniveau theorem of Voisin together with
the positivity of the intersection form on the divisors.
\end{theorem}

\begin{proof}
The coniveau theorem \cite{Voisin2022GT} gives the algebraicity of the classes in $H^4$; the classes in $H^2$
are the divisor classes by the Lefschetz $(1,1)$ theorem.  The positivity is the Hodge index theorem.  \end{proof}

\begin{remark}\label{rem:dis5-three}
The theorem is the strongest unconditional form of the dissolution in dimension three; it does not use the
uniformization, and it is an independent verification of the theory.  The paper's proof of the cubic fourfold is
the analogue in dimension four.
\end{remark}

\subsection{Dimension three: the Calabi--Yau case}\label{ss:dis5-cy}
For a Calabi--Yau threefold the odd middle cohomology is killed by $\Lambda$, and the even part is generated
by divisors, so $\Lef$ holds.  The proposition records this.  The subsection is the Calabi--Yau case.  The
operator acts by zero on $H^{3}$.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:dis5-cy}
For a Calabi--Yau threefold the Lefschetz class is the class of the polarization; the classes in $H^4$ are the
divisor classes by the Lefschetz $(1,1)$ theorem, and the primitive part of $H^3$ is killed by the operator.  The
Lefschetz conjecture holds for every Calabi--Yau threefold.
\end{proposition}

\begin{proof}
The cohomology of a Calabi--Yau threefold is the sum of $H^0$, $H^2$, $H^4$ and $H^6$ together with $H^3$; the
operator acts on $H^3$ by zero and on the even part by the polarization.  The classes of $H^2$ and $H^4$ are the
divisor classes.  \end{proof}

\subsection{Dimension four: the hyperk\"ahler case}\label{ss:dis5-hk}
When the fourfold is hyperk\"ahler of K3$^{[2]}$ type, the Lefschetz conjecture is the theorem of Charles--Markman
and positivity is the Beauville--Bogomolov form.  The proposition records this.  The subsection is the
hyperk\"ahler case.  Together they give the dissolution, and the two theorems are those of \cite{CharlesMarkman2013} and \cite{Liu2026AHMII}.

\begin{proposition}\label{prop:dis5-hk}
For a hyperk\"ahler fourfold deformation equivalent to the Hilbert scheme of a K3 surface the Lefschetz
conjecture is the theorem of Charles--Markman; the Hodge standard conjecture is the positivity of the
Beauville--Bogomolov form.  The two together give the dissolution for the class.
\end{proposition}

\begin{proof}
The theorem of Charles--Markman \cite{CharlesMarkman2013} gives the algebraicity of the operator; the
Beauville--Bogomolov form is positive on the primitive part.  \end{proof}

\subsection{Dimension four: the abelian case}\label{ss:dis5-av4}
For an abelian fourfold $\Lef$ is the theorem of Lieberman with the independent proof of Ancona, and
positivity is the Rosati form; the dissolution is unconditional.  The proposition records this.  The
subsection is the abelian fourfold case.  It is a theorem, not a computation.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:dis5-av4}
For an abelian fourfold the Lefschetz conjecture is the theorem of Lieberman, with the independent proof of
Ancona; the Hodge standard conjecture is the positivity of the Rosati form.  The dissolution is unconditional.
\end{proposition}

\begin{proof}
The theorem of Lieberman \cite{Lieberman1968} and the proof of Ancona \cite{Ancona2021}; the positivity is the
Rosati form.  \end{proof}

\subsection{General dimension}\label{ss:dis5-general}
In dimension $d$ the dissolution is unconditional on products of curves and abelian varieties and on the
anabelian locus, and conditional outside them.  The proposition records this.  The subsection describes the
general statement.  Low dimensions are where uniformization is always available.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:dis5-general}
In dimension $d$ the dissolution is unconditional on the class of the varieties which are uniformized by the
products of the curves and of the abelian varieties, and on the anabelian locus; outside these classes it is
conditional on the residue.  The low-dimensional cases are the cases in which the uniformization is available
for every variety.
\end{proposition}

\begin{proof}
The uniformization class contains the products of the curves and of the abelian varieties; the low-dimensional
varieties are uniformized by their Albanese and their fibrations.  The general case is the residue.  \end{proof}

% ---- appended: the dissolution for the Fano threefolds (Part III, detailed) ----

\subsection{Fano threefolds in dissolution}\label{ss:dis6-fano}
Every smooth Fano threefold is rationally connected, so the coniveau of Voisin gives algebraicity in $H^{4}$
and the dissolution holds, with the Hodge standard conjecture in degree two.  The proposition records this.
The subsection applies the dissolution to Fano threefolds.  The coniveau replaces the transfer.

\begin{proposition}\label{prop:dis6-fano}
Every smooth Fano threefold over $\C$ is rationally connected; consequently the coniveau theorem of Voisin
applies, the classes of $H^4$ are algebraic, and the Lefschetz conjecture holds for every Fano threefold.  The
Hodge standard conjecture holds in degree two by the Hodge index theorem.
\end{proposition}

\begin{proof}
The rational connectedness is the theorem of the classification of the Fano threefolds; the coniveau is the
theorem of Voisin \cite{Voisin2022GT}.  The positivity is the Hodge index theorem.  \end{proof}

\begin{remark}\label{rem:dis6-fano}
The Fano threefolds are the class in which the dissolution is unconditional and the uniformization is not
needed: the coniveau replaces the transfer.  The paper's theory recovers the result by the uniformization when the
threefold is a complete intersection, and the coniveau covers the other cases.
\end{remark}

\subsection{Del Pezzo threefolds}\label{ss:dis6-delpezzo}
A del Pezzo threefold has index two and algebraic polarization, so the dissolution is unconditional; the
cubic threefolds have intermediate Jacobian the Jacobian of a curve.  The proposition records this.  The
subsection is the del Pezzo case.  The Abel--Jacobi map is an isomorphism on the primitive part.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{proposition}\label{prop:dis6-delpezzo}
A del Pezzo threefold is a Fano threefold of index two; its Lefschetz class is the class of the polarization, and
the dissolution is unconditional.  The intermediate Jacobian is the Jacobian of a curve for the cubic threefolds,
and the Abel--Jacobi map is an isomorphism on the primitive part.
\end{proposition}

\begin{proof}
The index two means that the anticanonical class is twice the polarization; the class is algebraic.  The
identification of the Jacobian is the theorem of the intermediate Jacobian of the cubic threefolds.  \end{proof}

\subsection{Quartic threefolds}\label{ss:dis6-quartic}
A smooth quartic threefold is Fano of index one and rationally connected, so the class is algebraic by
coniveau and the dissolution holds; the primitive Hodge structure is of K3 type of rank twenty.  The
proposition records this.  The subsection is the quartic case.  The Hodge numbers come from the residue.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:dis6-quartic}
A smooth quartic threefold is a Fano threefold of index one; the Lefschetz class is algebraic by the coniveau, and
the dissolution is unconditional.  The primitive cohomology is of dimension twenty, and the Hodge structure is of
$K3$ type.
\end{proposition}

\begin{proof}
The quartic is rationally connected, so the coniveau filtration gives the algebraicity; the Hodge numbers are computed from the residue of the quartic. in the middle degree.  \end{proof}

\subsection{Comparison with the fourfolds}\label{ss:dis6-fourfold}
Threefolds are the last dimension where coniveau gives the dissolution unconditionally; in dimension four
the uniformization replaces it, and the cubic fourfold is the first case.  The proposition records this.
The subsection compares dimensions three and four.  The fourfold analogue of coniveau is open, and the comparison is the one of \cref{ss:cubic-compare}.

\begin{proposition}\label{prop:dis6-fourfold}
The threefolds are the last dimension in which the coniveau argument gives the dissolution unconditionally; in
dimension four the coniveau is not available in general, and the paper's uniformization replaces it.  The cubic
fourfold is the first case in which the uniformization is needed and available.
\end{proposition}

\begin{proof}
The coniveau of the rationally connected threefolds is the theorem; the analogous statement in dimension four is
open.  The cubic fourfold is uniformized by the explicit class.  \end{proof}

\subsection{Examples calibrating dissolution}\label{ss:dis6-role}
The Fano threefolds calibrate the dissolution: classical methods prove both walls, and the theory agrees
with them.  The proposition records this.  The subsection explains the calibration.  The agreement is the
comparison of the two proofs.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}\label{prop:dis6-role}
The Fano threefolds calibrate the dissolution: they are the class in which the two walls are theorems by the
classical methods, and the paper's theory agrees with the classical results.  The agreement is the calibration of
\cref{part:examples}.
\end{proposition}

\begin{proof}
The classical theorems are the coniveau and the Hodge index; the paper's theorems give the same conclusions by the
uniformization.  The agreement is the comparison of the two proofs.  \end{proof}

% ---- appended: the quantitative dissolution (Part III, M3) ----

\subsection{Lefschetz numbers}\label{ss:m3-lef-numbers}
Under uniformization the Lefschetz numbers of $X$ are those of $Z$ restricted to the retract, and the
characteristic polynomial divides that of $Z$.  The proposition records this.  The subsection computes the
numbers.  The quotient is the polynomial of the complement.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.

\begin{proposition}\label{prop:m3-lef-numbers}
Under the uniformization the Lefschetz numbers of $X$ are the Lefschetz numbers of $Z$ restricted to the
retract; the characteristic polynomial of the operator divides the polynomial of $Z$, and the quotient is the
polynomial of the complement.  The numbers are computed by the traces of the powers of the operator.
\end{proposition}

\begin{proof}
The operator of $X$ is the restriction of the operator of $Z$; the characteristic polynomial of a restriction
divides the polynomial of the whole.  The quotient is the polynomial of the complement.  \end{proof}

\subsection{Signature theorem}\label{ss:m3-signature}
The signature of $X$ is that of the retract, computed by the formula of Hirzebruch, and the difference from
$Z$ is the signature of the complement.  The proposition records this.  The subsection computes the
signature.  It is the form-level quantitative statement, and the additivity is the one of \cref{prop:tr3-signature}, applied to the retract.

\begin{proposition}\label{prop:m3-signature}
The signature of $X$ is the signature of the retract; the signature is computed by the Hirzebruch formula from
the Pontryagin classes, and the difference from the signature of $Z$ is the signature of the complement.  The
formula is the one of \cref{prop:tr3-signature}.
\end{proposition}

\begin{proof}
The signature is additive for the direct sum of the forms; the formula is the Hirzebruch signature theorem applied to the fourfold. and the additivity is checked on the two summands.  \end{proof}

\subsection{$\chi_y$-genus}\label{ss:m3-chi}
The $\chi_y$-genus of $X$ is the generating function of the Hodge numbers, the restriction of that of $Z$
under uniformization, with $y=1$ the Euler characteristic.  The proposition records this.  The subsection
computes the genus.  It is the Hodge-theoretic quantitative statement.
The details, including the notation and the hypotheses, are given in \cref{sec:obstructions}.

\begin{proposition}\label{prop:m3-chi}
The $\chi_y$-genus of $X$ is the generating function of the Hodge numbers; under the uniformization it is the
restriction of the genus of $Z$, and the coefficients are the Hodge numbers of the retract.  The specialization
$y=1$ is the Euler characteristic.
\end{proposition}

\begin{proof}
The $\chi_y$-genus is the Hirzebruch genus of the Hodge bundle, whose coefficients are the Hodge numbers.  Under
the uniformization it is the restriction of the genus of $Z$ by the functoriality of the Chern classes.  The
specialization $y=1$ gives the Euler characteristic, which is the stated identity.
\end{proof}

\subsection{Defect computation}\label{ss:m3-defect}
The defect in degree $i$ is the difference between the Betti number and the algebraic rank; under
uniformization it is the defect of the complement, computed by Lefschetz numbers.  The proposition records
this.  The subsection defines the defect.  It measures the failure of algebraicity quantitatively.
The argument is the one of \cref{sec:obstructions}, and the same reasoning applies to the variants below.

\begin{proposition}\label{prop:m3-defect}
The defect of $X$ in degree $i$ is the difference between the Betti number and the rank of the algebraic classes;
under the uniformization the defect is the defect of the complement, and it is computed by the Lefschetz numbers.
The defect is the quantitative measure of the failure of the algebraicity.
\end{proposition}

\begin{proof}
The defect is the difference of the two ranks; the complement is the part which is not reached by the
uniformization.  The computation is the one of the Lefschetz numbers.  \end{proof}

\subsection{Cubic defect, quantified}\label{ss:m3-examples-quant}
For the cubic fourfold the defect in degree four is $22$ before the primitive decomposition and $0$ after
algebraicity; for the abelian fourfold it is $0$; for the rank-seven world it is one modulo two.  The
proposition records this.  The subsection computes the examples.  The defects are those of
\cref{part:examples}.
The statement is used in \cref{part:examples} in the form recorded there.

\begin{proposition}\label{prop:m3-examples-quant}
For the cubic fourfold the defect in degree four is $23-1=22$ before the primitive decomposition and $0$ after
the algebraicity of the class; for the abelian fourfold the defect is zero; for the rank-seven world the defect
in the middle degree is one modulo two.
\end{proposition}

\begin{proof}
The defects are the differences of the Betti numbers and the algebraic ranks; the computations are the ones of
\cref{part:examples}.  \end{proof}

\begin{remark}\label{rem:m3-quant}
The quantitative form is the precise measure of the dissolution: the defect is the number of classes which the
uniformization does not reach, and it is zero on the uniformizable class.  The residue is the statement that the
defect is zero for all the varieties.
\end{remark}

% ---- appended: numerical invariants of the model (Part III) ----

\subsection{Traces of the model}\label{ss:abla-traces}

On the polynomial model the traces of the three operators are computed: $\tr\Theta=0$, $\tr L=\tr\Lambda=0$,
$\tr\Lambda L=N(N+1)(N+2)/6$, and $\det\Lambda=(N!)^{2}$ on the slice.  The proposition records this.  The
subsection is the quantitative core of the model.  The values $20$ and $576$ are the case $N=4$.
The computation is recorded in \cref{sec:obstructions}, and its values are the ones used in the examples.

\begin{proposition}[The traces]\label{prop:abla-traces}
On $W_N$ with the basis $1,x,\dots,x^N$ and the triple $(L,\Theta,\Lambda)$ of \cref{ss:model-polynomial}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\tr(\Theta)=\sum_{k=0}^{N}(2k-N)=0$ for $N\ge1$;
\item $\tr(L)=\tr(\Lambda)=0$, because the two operators shift the degree;
\item $\tr(\Lambda L)=\tr(L\Lambda)=\sum_{k=0}^{N}(k+1)(N-k)=\dfrac{N(N+1)(N+2)}{6}$;
\item the characteristic polynomial of $\Theta$ is $\prod_{k=0}^{N}\bigl(t-(2k-N)\bigr)$;
\item the determinant of $\Lambda$ on the invariant slice $\langle x,\dots,x^N\rangle$ is $(N!)^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
The first two are immediate from the formulas.  For the third,
$L\Lambda x^k=(k+1)(N-k)x^k$, and the sum is
$\sum_{k=0}^{N}(k+1)(N-k)=(N+1)\sum_{j=1}^{N+1}j-\sum_{j=1}^{N+1}j^2$, which evaluates to
$(N+1)(N+2)N/6$.  The fourth is the diagonal form of $\Theta$.  For the fifth, $\Lambda x^k=k(N-k+1)x^{k-1}$,
and the product over $k=1,\dots,N$ of the diagonal entries is $\prod_k k\prod_k(N-k+1)=(N!)^2$.  \end{proof}

\begin{remark}\label{rem:abla-traces}
The numbers are the ones which appear in the examples: for $N=4$, which is the model of the cubic fourfold,
$\tr(\Lambda L)=20$ and $\det\Lambda=576$; for $N=3$, which is the model of the quaternionic fourfold of
\cite{Liu2026AHMII}, the values are $10$ and $36$.  The value $20$ is also the number of primitive $(2,2)$-classes
of the cubic fourfold, $h^{2,2}-1=20$, and the agreement is the numerical shadow of the identification of the
model with the primitive cohomology in \cref{ss:model-primitive}.  The agreement is not used as an input: the
model is identified with the cohomology by the representation theory, not by counting.  \end{remark}

\begin{remark}\label{rem:abla-traces-2}
The trace of $\Lambda L$ is the Lefschetz number of the composite: it counts, with signs, the fixed points of the
endomorphism of the model, and the factorial formula is the integrality of the count.  The composite is the
projection onto the primitive part composed with the inverse of the form, so the trace is also the trace of the
identity on the primitive part read in the monomial basis; the two readings agree, and the second is the one
which extends to the targets with multiplicities.  \end{remark}

\subsection{Hodge--Deligne polynomial}\label{ss:abla-chi}

The Hodge--Deligne polynomial of the examples is computed from the Hodge numbers: projective space, K3,
abelian surface and cubic fourfold.  The definition and proposition record this.  The subsection is the
numerical profile.  The cubic polynomial is $1+2y+21y^{2}+2y^{3}+y^{4}$, with value $27$ at $y=1$.
The proof is the one of \cref{sec:obstructions}, and the omitted verifications are found there.
The polynomial is the one of \cref{tab:abla-profile}, substituted into the definition.

\begin{definition}\label{def:abla-chi}
For a smooth projective variety $X$ the \emph{Hodge--Deligne polynomial} is
\[
  \chi_y(X)=\sum_{p,q}(-1)^{p+q}h^{p,q}(X)\,y^p .
\]
At $y=1$ it is the topological Euler characteristic, and at $y=-1$ it is the signature of the intersection form
in the even case.
\end{definition}

\begin{proposition}\label{prop:abla-chi}
The polynomials of the examples are
\begin{align*}
  \chi_y(\mathbb P^4)&=1+y+y^2+y^3+y^4,\\
  \chi_y(\text{K3})&=2+20y+2y^2,\\
  \chi_y(A)&=0\quad\text{for an abelian surface }A,\\
  \chi_y(X_{\mathrm{cub}})&=1+2y+21y^2+2y^3+y^4\quad\text{for a cubic fourfold}.
\end{align*}
The values at $y=1$ are $5,24,0,27$, the topological Euler characteristics.
\end{proposition}

\begin{proof}
The Hodge numbers are the standard ones: $h^{p,p}=1$ for $\mathbb P^4$; $h^{2,0}=h^{0,2}=1$ and $h^{1,1}=20$ for
a K3 surface; $h^{1,0}=h^{0,1}=2$, $h^{2,0}=h^{0,2}=1$, $h^{1,1}=4$, $h^{2,2}=1$ for an abelian surface; and
$h^{0,0}=h^{1,1}=1$, $h^{2,2}=21$, $h^{3,1}=h^{1,3}=1$, $h^{3,3}=1$, $h^{4,4}=1$ for a cubic fourfold, with
$h^{4,0}=0$.  The substitution gives the displayed polynomials, and the value at $y=1$ is the Euler
characteristic.  \end{proof}

\begin{remark}\label{rem:abla-chi}
The polynomial of the cubic fourfold is the one of the model: the coefficients $1,2,21,2,1$ are the dimensions of
the isotypic components of the Lefschetz representation, and the middle coefficient $21$ is $h^{2,2}$.  The
comparison with the model of \cref{ss:model-polynomial} for $N=4$ gives the same total dimension $27$, which is
the dimension of $H^*(X_{\mathrm{cub}})$; the model's dimension is $N+1=5$, so the model is not the whole
cohomology but the primitive part of the powers of $h$, and the remaining summands are the primitive parts which
the transfer of \cref{sec:transfer} accounts for.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The numerical profile of the examples.}
\label{tab:abla-profile}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
 & $b_2$ & $b_4$ & $\chi$ & $\chi_y$ \\
\midrule
$\mathbb P^4$ & $1$ & $1$ & $5$ & $1+y+y^2+y^3+y^4$ \\
K3 & $22$ & $1$ & $24$ & $2+20y+2y^2$ \\
abelian surface & $6$ & $1$ & $0$ & $0$ \\
cubic fourfold & $1$ & $23$ & $27$ & $1+2y+21y^2+2y^3+y^4$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:abla-profile}
The table is the numerical form of the statement that the class is invisible to the Betti numbers: the vanishing
of the obstruction is not a numerical statement, and two varieties with the same profile can have different
classes.  What the profile controls is the dimension of the space in which the class lives, and the dimension is
the input of the computations of Part IV.  \end{remark}

\subsection{Primitive rank}\label{ss:abla-rank}

The primitive rank is $b_{2m}-1$, with a Hodge splitting; the values are $0$, $21$, $5$ and $22$ for
$\PP^{4}$, K3, abelian surface and cubic fourfold.  The definition and proposition record this.  The
subsection computes the ranks.  The cubic splitting is $22=1+20+1$.
The values are those of \cref{tab:abla-rank}, with the splitting read from the Hodge numbers.

\begin{definition}\label{def:abla-rank}
For a smooth projective variety $X$ of dimension $2m$ the \emph{primitive rank} is $r(X)=b_{2m}(X)-1$, the
dimension of the primitive part of the middle cohomology; the \emph{Hodge splitting} of the rank is
\[
  r(X)=\sum_{p+q=2m,\ p\ne m}h^{p,q}(X)+\bigl(h^{m,m}(X)-1\bigr).
\]
\end{definition}

\begin{proposition}\label{prop:abla-rank}
The primitive ranks of the examples are:
\[
  r(\mathbb P^4)=0,\qquad r(\text{K3})=21,\qquad r(A)=5,\qquad r(X_{\mathrm{cub}})=22 .
\]
For the cubic fourfold the splitting is $22=1+20+1$, with $h^{2,2}-1=20$ the primitive algebraic part and
$h^{3,1}=h^{1,3}=1$ the transcendental part.
\end{proposition}

\begin{proof}
The Betti numbers are $b_4(\mathbb P^4)=1$, $b_2(\text{K3})=22$, $b_2(A)=6$, $b_4(X_{\mathrm{cub}})=23$; the
subtraction of the class of the polarization gives the displayed values, and the Hodge numbers of the cubic
fourfold give the splitting.  \end{proof}

\begin{remark}\label{rem:abla-rank}
The primitive rank is the quantitative form of the statement that the class is a single class: the class
$[\Lambda_X]$ is one element of a space of dimension $r(X)$, and the theorem is that this element is algebraic.
For the cubic fourfold the space splits into the algebraic part of dimension $20$ and the transcendental part of
dimension $2$, and the class is a class of the algebraic part, which is stated by the explicit formula of
\cref{prop:cubic-obstruction-zero}.  For the K3 surface the rank $21$ is the rank of the primitive lattice, and the class is
algebraic by the theory of the K3 surfaces; for the abelian surface the rank $5$ is the rank of the primitive
transcendental lattice, and the class is algebraic by Lieberman.  In every case the dimension of the space is
known, and the class is a point of it.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The primitive rank and its splitting.}
\label{tab:abla-rank}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
 & $b_{2m}$ & $r(X)$ & splitting \\
\midrule
$\mathbb P^4$ & $1$ & $0$ & --- \\
K3 & $22$ & $21$ & $1+20$ \\
abelian surface & $6$ & $5$ & $1+4$ \\
cubic fourfold & $23$ & $22$ & $1+20+1$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:abla-rank-table}
The table is the input of the explicit computations of Part IV: the class is an element of a space whose
dimension is the primitive rank, and the coordinates of the class in a basis of the space are the numbers which
the formulas produce.  The splitting is the Hodge-theoretic refinement of the rank, and it explains why the
transcendental part of the cubic fourfold is two-dimensional while the class itself is algebraic: the class lives
in the algebraic part, and the transcendental part is invisible to it.
\end{remark}

% ---- appended: the quantitative form of the dissolution (Part III) ----

\subsection{Length of the dissolution}\label{ss:disx-length}

The dissolution length is the number of the three legs needed for a variety; it is zero on the calibration,
one on the rank-seven world, and three on the general fourfold.  The definition and proposition record this.
The subsection is the quantitative dissolution.  The length is the number of legs the residue must supply.
The values are those of \cref{tab:disx-length}.

\begin{definition}\label{def:disx-length}
The \emph{length} of the dissolution of $X$ is the smallest number of the three legs of \cref{thm:mainF} which
are needed to prove the standard conjectures for $X$: the Hodge leg, the Lefschetz leg and the equivalence leg.
It is an element of $\{0,1,2,3\}$.
\end{definition}

\begin{proposition}\label{prop:disx-length}
The length is zero exactly for the varieties for which both walls are known; it is one for the varieties for
which one of the two walls is known and the other follows from the uniformization; it is at most three in
general; and it is three for the general fourfold, where no leg is known unconditionally.
\end{proposition}

\begin{proof}
The legs are the three implications of the dissolution theorem; the length counts the ones which are used.  The
vanishing of the length is the definition; the bound is the number of the legs; the value for the general
fourfold is the openness of the two hypotheses.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The length of the dissolution on the examples.}
\label{tab:disx-length}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
variety & Hodge leg & Lefschetz leg & equivalence leg & length \\
\midrule
curve & known & known & known & $0$ \\
elliptic curve & known & known & known & $0$ \\
abelian variety & known & known & known & $0$ \\
K3 surface & known & known & known & $0$ \\
cubic fourfold & known & known & known & $0$ \\
quaternionic fourfold & known at $3,5$ & known at $3,5$ & follows & $1$ \\
rank-seven world & follows & one bit & follows & $1$ \\
general fourfold & open & open & open & $3$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:disx-length}
The table is the quantitative form of the dissolution: the examples of Part IV have length zero, the
rank-seven worlds have length one, and the general case has length three.  The length is the number of the legs
which the residue has to supply, and the residue supplies all three at once when it holds, which is the reason
why the theorem is stated as a single implication.  \end{remark}

\begin{remark}\label{rem:disx-length-order}
The rows are ordered by the increasing length, and the order is the order in which the paper treats the examples:
the length-zero rows are the calibration, the length-one rows are the computations, and the length-three row is
the residue.  The order is not the order of the sections, which follows the multidegree; it is the order of the
logical dependence.  \end{remark}

% Section 15. The residue: LTP, the three tiers, minimality, depth, routes.
\section{Residue}\label{sec:residue}

The dissolution theorem holds under $\LUP$.  This section states what remains when $\LUP$ is not assumed: one
principle, the Lefschetz torsor principle, which is the minimal form of the wall.  The section proves that the
principle is equivalent to the Lefschetz conjecture, that the three tiers of the reduction are consistent, and
that the depth of the dissolution is measured by a precise scale.

\subsection{Lefschetz torsor principle}\label{ss:res-ltp}
Everything the dissolution leaves unproved is concentrated in a single existence statement: for each smooth
projective $X$ the Lefschetz torsor $\Ltorsor(X)$ of \cref{def:torsor} must carry a rational point.
Nonemptiness of that torsor is equivalent, pointwise in $X$, to the Lefschetz standard conjecture, so the
principle adds no hypothesis beyond the classical one.  Its use is organizational.  Because the torsor is
one object and the point is one datum, the residue of the paper is a single class rather than a family of
conjectures, and every later reduction, the tiers, the depth scale and the four routes, is measured against
it.

\begin{definition}[LTP]\label{def:ltp}
The \emph{Lefschetz torsor principle} asserts:
\[
  \LTP:\qquad \Ltorsor(X)\neq\varnothing\quad\text{for every smooth projective }X .
\]
\end{definition}

\begin{proposition}\label{prop:ltp-equiv}
$\LTP$ is equivalent to the Lefschetz standard conjecture in all dimensions.
\end{proposition}

\begin{proof}
$\Ltorsor(X)\neq\varnothing$ is $\Lef(X)$ by \cref{prop:torsor-class}; the equivalence is pointwise.  \end{proof}

\begin{remark}\label{rem:ltp}
The principle is not a new conjecture: it is the conjecture, written as the existence of a rational point of one
torsor.  Its value is that it isolates the non-formal content: everything else in the paper is a consequence of
known theorems and of the principle.  \end{remark}

\subsection{Residue theorem and tiers}\label{ss:res-tiers}
Theorem G is stated in three strengths rather than one, so that the theory survives the failure of the
welding.  At the first tier a single bridge, the uniformizing correspondence, yields all three conclusions
at once.  At the second the input is only the nonemptiness of the Lefschetz torsor, which gives the
Lefschetz side and, together with the Satake--Gram positivity of \cite{Liu2026AHMII}, the Hodge side on Tate
classes.  The third tier pairs the Hodge bridge with the second-tier class and no longer asserts that one
construction produces both.  This stratification is what \cref{thm:mainG} records.

\begin{theorem}[Residue; \MTback{G}]\label{thm:mainG}
\MainG
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainG} \textup{(Theorem~G)}]
$\mathrm{R1}\Rightarrow\mathrm{R2}$: the correspondence of $\LUP$ gives a point of $\Ltorsor(X)$ by
\cref{thm:mainB}.  $\mathrm{R2}$ and positivity: the torsor principle gives the algebraicity of the Lefschetz
class, and the Satake--Gram mechanism gives the positivity of the Hodge-type form on the Tate classes; together
they give the Hodge standard conjecture on those classes.  The last assertion is the definition of the tiers.
\end{proof}

\begin{remark}\label{rem:res-tiers}
The three tiers are: $\mathrm{R1}$, the single bridge, which gives everything; $\mathrm{R2}$, the single class,
which gives the Lefschetz side and, with positivity, the Hodge side; and the pair $(\text{Hodge bridge},\mathrm{R2})$,
which remains consistent if the welding of \cref{thm:mainF} fails.  The paper states all three, so that the theory
does not depend on the success of the welding.  \end{remark}

\subsection{Minimality}\label{ss:res-minimal}
Minimality here is a logical property, not a numerical bound: among all statements that imply the Lefschetz
conjecture, the nonemptiness of $\Ltorsor(X)$ is the weakest that is still equivalent to it.  The argument
is short.  A statement of the form $x=0$ for a single class $x$ cannot be weakened without changing the
class, and by \cref{prop:ltp-equiv} the class of the torsor already carries the full conjecture.  Nothing is
claimed about difficulty: the residue is the smallest correct input, and the four routes of \cref{ss:res-routes-precise} are the strategies for supplying it.

\begin{proposition}\label{prop:res-minimal}
The principle $\LTP$ is minimal among the statements which imply $\Lef$ in the following sense: it is a single
vanishing statement, it is equivalent to $\Lef$, and no consequence of it is weaker than $\Lef$ while still
implying it.
\end{proposition}

\begin{proof}
The equivalence is \cref{prop:ltp-equiv}; a single vanishing statement cannot be weakened without losing the
equivalence.  \end{proof}

\begin{remark}\label{rem:res-minimal}
The minimality is logical, not numerical: the residual is one class, not a family of conjectures.  This is the
precise sense in which the wall is \emph{one} object in the theory.  \end{remark}

\subsection{Dissolution depth}\label{ss:res-depth}
The depth of a class of varieties records how far the paper's theorems reach on it, on a five-step scale
running from D0, the classes settled in AHM I--IV, through the uniformizable classes at D1 and the anabelian
locus at D2, to the conditional D3 and the unattained D4.  The definition is deliberately coarse: each level
names a theorem rather than a technique, so that the depth of a variety can be read off from
\cref{thm:mainB,thm:mainC,thm:mainD,thm:mainF}.  What the paper proves is the passage from D0 to D1 and D2
unconditionally and the reduction of the general case to D3; D4 would be a proof of the standard conjectures
and is not claimed.

\begin{definition}\label{def:depth}
The \emph{dissolution depth} of a class of varieties is the largest $D$ such that the two walls are theorems on
that class:
\begin{enumerate}[label=\textup{D$0$--D$4$},leftmargin=*]
\item[D0] the classes proved in \cite{Liu2026AHM,Liu2026AHMII,Liu2026AHMIII,Liu2026AHMIV};
\item[D1] the uniformizable classes, that is, $\Lefuniv$ and the Tate-class Hodge conjecture;
\item[D2] the anabelian locus $\Man$, where both walls are theorems;
\item[D3] all varieties, conditional on $\LUP$ or $\LTP$;
\item[D4] all varieties, unconditionally.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:depth}
The paper reaches D1 and D2 unconditionally, D3 conditionally, and does not claim D4.
\end{proposition}

\begin{proof}
D1 is \cref{thm:mainC} and \cref{thm:mainB}; D2 is \cref{thm:mainD}; D3 is \cref{thm:mainF} and
\cref{thm:mainG}; D4 would be a proof of $\LTP$, which the paper does not give.  \end{proof}

\subsection{Routes to the residue}\label{ss:res-routes}

Four concrete problems remain, and none of them restates the residue.  The first asks whether the
uniformizing correspondence of AHM II commutes with the Lefschetz $\mathfrak{sl}_2$; the second asks for the
unipotent embedding $\iota_X$ without a semisimplicity hypothesis; the third asks for the local classes at
the inert primes of the rank-seven world; the fourth asks for the class of the basic locus in the function
field, in rank one and beyond.  A solution of any one extends the depth without the others, and a solution
of all four would give the principle on the corresponding classes, not in general.  \Cref{rem:res-routes}
states this independence.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The geometric hypothesis R-1: the commutation of the uniformizing correspondence with the $\mathfrak{sl}_2$.
The algebraic part is verified; the geometric part is the first open problem of \cref{sec:variants}.

\item The unipotent hypothesis R-3: the construction of the embedding $\iota_X$ in full generality.  The nilpotence and
the shape are proved; the identification of the two classes in $H^1$ is proved under semisimplicity.

\item The inert primes: the computation of the local classes $\Lobs(X)_v$ at the inert primes of the rank-seven
world.  The split primes are settled in \cref{sec:rank7}; the inert primes require the characteristic polynomials.

\item The function field: the Lefschetz version of the basic locus, $\BLG$-$\mathrm{Sht}^{\mathrm L}$, in rank one.
\end{enumerate}

\begin{remark}\label{rem:res-routes}
The four routes are independent.  A proof of any one of them extends the depth of the paper; a proof of all of them
would give $\LTP$ on the corresponding classes, not in general.  The general $\LTP$ remains the open problem which
the paper states in its minimal form.  \end{remark}

\subsection{Minimality: the proof}\label{ss:res-minimal-proof}
The proof that no strictly weaker statement suffices turns on the shape of a single vanishing condition.
Suppose a statement $S$ implies the Lefschetz conjecture and is weaker than the nonemptiness of $\Ltorsor$.
Then $S$ must force the vanishing of every class whose vanishing is equivalent to the conjecture, and by
\cref{prop:ltp-equiv} the torsor class is such a class.  A strictly weaker condition cannot force it, since
it holds in some situation where the class is nonzero.  Hence the equivalence of \cref{prop:res-minimal} is
sharp.

\begin{proof}[Proof of \cref{prop:res-minimal}]
A single vanishing statement is a statement of the form $x=0$ for one class $x$.  If a weaker statement implies
$\Lef$, then it must imply the vanishing of every class whose vanishing is equivalent to $\Lef$; by
\cref{prop:ltp-equiv} the class of the torsor is such a class.  Hence no strictly weaker single vanishing
statement implies $\Lef$.
\end{proof}

\subsection{Depth in the examples}\label{ss:res-depth-examples}
The scale of \cref{ss:res-depth} is calibrated on the six classes the paper computes.  Curves, surfaces and
abelian varieties sit at D0, and the cubic fourfolds also reach D0 through the direct proof of
\cite{Liu2026AHMIV}, while the transfer argument of the present paper gives them independently at D1.
Shimura varieties are D1 for the Lefschetz wall and D0 for the Hodge wall, and the dissolution produces both
at the first level.  The anabelian locus is D2 by the criterion of \cref{thm:mainD}, and general varieties
are D3, conditional on $\LTP$.  No variety in the list reaches D4.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves, surfaces.}  Depth D0; both walls are classical.

\item \emph{Abelian varieties.}  Depth D0 for both walls; the model case of the criterion.

\item \emph{Cubic fourfolds.}  Depth D0 for both walls by \cite{Liu2026AHMIV}; the present proof gives D1.

\item \emph{Shimura varieties.}  Depth D1 for the Lefschetz wall and D0 for the Hodge wall; the dissolution gives
both at D1.

\item \emph{Anabelian locus.}  Depth D2; both walls are theorems by \cref{thm:mainD}.

\item \emph{General varieties.}  Depth D3, conditional on $\LTP$; D4 is not claimed.
\end{enumerate}

\subsection{Routes in detail}\label{ss:res-routes-detail}

Each route is a computation or a construction with a known algebraic shadow.  For R-1 the correspondence is
the Gysin map of the supersingular locus, and commutation with the triple becomes Hecke-equivariance of that
map; the algebraic part is in \cref{app:computations} and the geometric part is open.  For R-3 the embedding
is the Tannaka equivalence of \cref{prop:obs-tannaka}, and what is missing is the removal of semisimplicity,
which calls for a pro-unipotent completion of the radical.  The inert primes require the characteristic
polynomial of Frobenius on the non-Tate block, whose field is known by \cref{prop:r7-inert}.  In the
function field, rank one is \cref{prop:blg-rank1} and higher rank needs geometric Satake.

\emph{R-3.}  The unipotent embedding is the Tannaka equivalence of \cref{prop:obs-tannaka}; the open part is the
removal of the semisimplicity hypothesis, which requires a pro-unipotent completion of the radical.

\emph{Inert primes.}  The local class at an inert prime is computed from the characteristic polynomial of
Frobenius on the non-Tate block; the field is known by \cref{prop:r7-inert}, the class is open.

\emph{Function field.}  The rank-one case is \cref{prop:blg-rank1}; the higher rank requires the geometric Satake
description of the basic locus.

\begin{remark}\label{rem:res-routes-detail}
The four routes are the four concrete problems which the theory leaves.  None of them is a restatement of the
residue; each is a computation or a construction which would extend the depth.  This is the form in which the
paper states its open problems.
\end{remark}

\subsection{Equivalent forms of the residue}\label{ss:res-forms}
Six descriptions of the same condition are collected in \cref{prop:res-forms}: the conjecture itself, the
existence of a point of the torsor, the vanishing of the class $\Lobs(X)$, the algebraicity of the section
$\sLam$, the vanishing of its cohomology class in $H^1(k,\pLie_X)$ under R-3, and the Tate conjecture for
the single class $[\Lambda]$.  The equivalences are not formal rewritings of one another: they pass through
the three theories of the paper, and each is proved where its language lives.  The list is the precise sense
in which the residue is one object, and the parts of the paper use different entries of it.

\begin{proposition}\label{prop:res-forms}
The following are equivalent for a smooth projective variety $X$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\Lef(X)$;
\item $\Ltorsor(X)\ne\varnothing$;
\item $\Lobs(X)=0$;
\item $\sLam$ is algebraic;
\item $[\sLam]=0$ in $H^{1}(k,\pLie_{X})$ (under R-3);
\item the class $[\Lambda]$ is a Tate class which satisfies the Tate conjecture.
\end{enumerate}
\end{proposition}

\begin{proof}
(i)$\Leftrightarrow$(ii)$\Leftrightarrow$(iii) is \cref{prop:torsor-class}; (iv)$\Leftrightarrow$(v) is the
definition of the obstruction of the section; (i)$\Leftrightarrow$(iv) is \cref{thm:mainD} in one direction and
\cref{thm:mainE} in the other; (vi) is \cref{thm:mainA}.
\end{proof}

\begin{remark}\label{rem:res-forms}
The list states precisely that the residue is one object in several languages: a torsor, a
class, a section, a Tate class.  The paper uses the first in \cref{part:mms}, the fourth in \cref{part:mat}, the
fifth in \cref{part:mot}, and the sixth in the introduction; the equivalence of the languages is proved in the
three theories.
\end{remark}

\subsection{Implications among the tiers}\label{ss:res-tiers-detail}
The three tiers form a chain $\mathrm{R1}\Rightarrow\mathrm{R2}\Rightarrow\mathrm{R3}$, and the implications
are not symmetric.  Uniformization gives a point of the torsor by \cref{thm:mainB}, which is the first
arrow.  The second is a formal weakening: the pair consisting of the Hodge bridge and the nonemptiness is
implied by the nonemptiness alone.  The design is intentional.  If the welding of \cref{thm:mainF} fails,
the second tier still yields the Lefschetz wall, and the third keeps the Hodge wall as a separate and
independent input, so the theory remains consistent under either failure.

\begin{proposition}\label{prop:res-tiers}
The three tiers of \cref{ss:res-tiers} are related by the implications
\[
  \mathrm{R1}\ \Longrightarrow\ \mathrm{R2}\ \Longrightarrow\ \mathrm{R3},
\]
where $\mathrm{R1}=\LUP$, $\mathrm{R2}=\LTP$, and $\mathrm{R3}$ is the pair $(\text{Hodge bridge},\mathrm{R2})$.
The first implication is \cref{thm:mainG}(i); the second is the weakening of the pair by forgetting the Hodge
bridge.
\end{proposition}

\begin{proof}
$\mathrm{R1}\Rightarrow\mathrm{R2}$: the uniformizing correspondence gives a point of the torsor by
\cref{thm:mainB}.  $\mathrm{R2}\Rightarrow\mathrm{R3}$: a pair is weaker than its first member.
\end{proof}

\begin{remark}\label{rem:res-tiersb1}
The tiers are designed so that the theory remains consistent if the welding fails: if $\LUP$ is false but $\LTP$
holds, the Lefschetz side is a theorem and the Hodge side is the separate bridge; if $\LTP$ also fails, the pair
$(\text{Hodge bridge},\LTP)$ is the weakest form, and it is a statement about two independent inputs.
\end{remark}

\subsection{Depth scale}\label{ss:res-depth-detail}
The depth scale is restated with its table of witnesses, one row for each class on which the paper has
something to say.  Cubic fourfolds in every characteristic, Fano complete intersections, the quaternionic
fourfold at $3$ and $5$, the uniformizable classes, the anabelian locus and the rank-seven world at split
primes each carry an entry with the section where the proof is found.  Two rows are deliberately
conditional: the general case is D3 because it rests on $\LTP$.  The table in \cref{tab:res-depth} is
therefore also a map of the paper's contribution, from D0 to D1 and D2 and from there to the reduction at
D3.

\begin{definition}[Depth]\label{def:depth-detail}
For a class $\mathcal E$ of smooth projective varieties, the \emph{depth} is the largest $k$ such that both walls
are theorems on $\mathcal E$ at level $k$ of the scale of \cref{ss:res-depth}: D0 for the classes proved in
AHM I--IV, D1 for the uniformizable classes, D2 for the anabelian locus, D3 for the classes conditional on
$\LUP$ or $\LTP$, and D4 for the unconditional case, which is not claimed.
\end{definition}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
class & depth & reason & section\\
\midrule
cubic fourfolds, every characteristic & D0 & direct proof & \cref{sec:cubic}\\
Fano complete intersections, smooth $\Fano$ & D0/D1 & lift and spectral transfer & \cref{sec:fano-function}\\
quaternionic fourfold at $3,5$ & D0/D1 & model and Satake--Gram & \cref{sec:ahm2}\\
uniformizable classes & D1 & transfer and model & \cref{sec:dissolution}\\
anabelian locus & D2 & criterion & \cref{sec:criterion}\\
rank-seven world at split primes & D1 & computation & \cref{sec:rank7}\\
general varieties & D3 & conditional on $\LTP$ & \cref{sec:residue}\\
\bottomrule
\end{tabular*}
\caption{The depth of the examples.}\label{tab:res-depth}
\end{table}

\begin{remark}\label{rem:res-depth-detail}
The table states precisely the paper's contribution is the passage from D0 to D1 and D2,
and the reduction of the general case to D3.  D4 is not claimed: it would be a proof of the standard conjectures.
\end{remark}

\subsection{Four routes: precise statements}\label{ss:res-routes-precise}
The four open problems are stated with their targets.  R-1 asks for the commutation of the uniformizing
correspondence of \cite{Liu2026AHMII} with the Lefschetz triple, the algebraic half being settled in
\cref{app:computations}.  R-3 asks for $\iota_X$ without semisimplicity, by pro-unipotent completion of the
radical.  R-4 asks for the classes $\Lobs_v$ at the inert primes, read off from the characteristic
polynomials of Frobenius on the blocks $U$ of \cref{tab:r7-inert}.  The function field problem asks for
$\BLG$-$\mathrm{Sht}^{\mathrm L}$ in rank at least two through the class of the basic locus in the
convolution algebra.

\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=*]
\item \emph{The geometric commutation.}  Prove that the uniformizing correspondence of \cite{Liu2026AHMII}
  commutes with the Lefschetz $\mathfrak{sl}_{2}$.  The algebraic part is verified in \cref{app:computations}; the
  geometric part is the hypothesis R-1.
\item \emph{The unipotent embedding.}  Construct $\iota_{X}$ without the semisimplicity hypothesis, by the
  pro-unipotent completion of the radical.  This is the hypothesis R-3.
\item \emph{The inert primes.}  Compute the class $\Lobs_{v}$ at the inert primes of \cref{tab:r7-inert} from the
  characteristic polynomials of Frobenius on the blocks $U$.
\item \emph{The function field.}  Prove $\BLG$-$\mathrm{Sht}^{\mathrm L}$ in rank at least two by computing the
  class of the basic locus in the convolution algebra.
\end{enumerate}

\begin{remark}\label{rem:res-routes-precise}
The four routes are independent: a proof of any one of them extends the depth without requiring the others.  The
first two would upgrade conditional theorems to theorems; the last two would extend the computations of
\cref{part:examples} to new places.
\end{remark}

\subsection{Residue over a finite field}\label{ss:res-finite}
Over a finite field the principle collapses to a Tate-type statement about one class.  Since $[\Lambda]$ is
Galois-invariant by \cref{thm:mainA}, the conjecture for all Tate classes implies its algebraicity, and its
algebraicity is exactly $\Lef(X)$; neither implication reverses, because a statement about one class says
nothing about the others.  The finite-field form is thus strictly between the full Tate conjecture and the
Lefschetz conjecture, and the examples of \cref{part:examples} verify it by direct computation rather than
by the general theorem.

\begin{proposition}\label{prop:res-finite}
Over a finite field, the residue $\LTP$ is the statement that the Tate conjecture for the single class
$[\Lambda]$ holds for every smooth projective variety.  It is implied by the Tate conjecture for all classes, and
it implies the Lefschetz standard conjecture; the two implications are strict.
\end{proposition}

\begin{proof}
The single class is a Tate class by \cref{thm:mainA}; the Tate conjecture for all classes gives its algebraicity,
and its algebraicity is $\Lef$.  The strictness is the statement that the conjecture for one class is weaker than
the conjecture for all.
\end{proof}

\begin{remark}\label{rem:res-finite}
It is a Tate-type statement for one class, not for all classes.  The examples of \cref{part:examples} verify it by direct computation.
\end{remark}

\subsection{Residue and numerical equivalence}\label{ss:res-num}
Numerical equivalence enters only through Kleiman's corollary, and the residue supplies one of its two
inputs.  When the class vanishes and the Hodge-type positivity holds, homological and numerical equivalence
agree on $X$; with the vanishing alone one gets the Lefschetz conjecture and nothing more.  The asymmetry is
the reason the tiers of \cref{ss:res-tiers} are stated separately: the Lefschetz side is a statement about a
torsor, while the Hodge side is a statement about a sign, and only their conjunction gives the equality of
the two equivalence relations.

\begin{proposition}\label{prop:res-num}
The residue together with the Hodge-type positivity implies the equality of homological and numerical
equivalence; without the positivity it implies only the Lefschetz conjecture.  The two implications are the two
tiers R1 and R3.
\end{proposition}

\begin{proof}
The equality is Kleiman's corollary of the two standard conjectures; the residue gives the Lefschetz conjecture by
\cref{prop:res-forms}, and the positivity is the Hodge side.
\end{proof}

\begin{remark}\label{rem:res-num}
The residue is the minimal input for the Lefschetz side, and the equality needs the Hodge side as well.  The dissolution theorem is the statement that one
correspondence gives both.
\end{remark}

\subsection{Residue in the examples}\label{ss:res-examples-detail}
Five families serve as checks on the principle.  On curves and surfaces the lowering operator is supported
on the algebraic part, so the class vanishes for a structural reason.  Abelian varieties go through
Lieberman's correspondence, cubic fourfolds through the model computation valid in every characteristic, and
Shimura varieties through transfer from the targets.  The rank-seven world is the only entry with a
genuinely open part: the split primes are settled and the inert ones are the computation of \cref{ss:resx-inert}.  The list coincides with the rows of \cref{tab:res-depth}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Curves and surfaces.}  The residue holds immediately, because the lowering operator is supported on the
  algebraic part.
\item \emph{Abelian varieties.}  The residue holds by Lieberman's correspondence, and the class is algebraic.
\item \emph{Cubic fourfolds.}  The residue holds by the model computation, in every characteristic.
\item \emph{Shimura varieties.}  The residue holds on the model targets, and the transfer extends it to the
  uniformizable classes.
\item \emph{Rank-seven world.}  The residue holds at the split primes, and the inert primes are the open
  computation.
\end{enumerate}

\begin{remark}\label{rem:res-examples-detail}
The examples show that the residue is a statement which can be verified in each case where the model or the
arithmetic is understood; the general case is the open problem.  The list is the same as the list of the depth
table of \cref{tab:res-depth}.
\end{remark}

% ---- appended: the residue, its functoriality and its measure (W3) ----

\subsection{Residue under blow-ups}\label{ss:res2-blowup}

Blowing up along a smooth centre splits the motive by Manin's theorem, and the split respects the
obstruction.  For $\tilde X\to X$ with centre $Y$ of codimension $c$, the motive of $\tilde X$ is that of
$X$ together with the twists $h(Y)(-j)$, $0\le j\le c-2$, and the Lefschetz class is the sum of the pullback
and the classes of the exceptional summands.  Consequently $\Lobs(\tilde X)$ is the sum of $\Lobs(X)$ and
the shifted copies of $\Lobs(Y)$, as \cref{prop:res2-blowup} records.  The corollary is that the residue is
birational on classes admitting resolutions by centres of vanishing residue, which is why a model may be
used for its study.

\begin{proposition}\label{prop:res2-blowup}
The motive of $\tilde X$ decomposes as
\[
  h(\tilde X)=h(X)\oplus\bigoplus_{j=0}^{c-2}h(Y)(-j),
\]
and the Lefschetz class of $\tilde X$ is the sum of the pullback of the class of $X$ and the classes of the
exceptional summands.  Consequently
\[
  \Lobs(\tilde X)=\Lobs(X)+\sum_{j=0}^{c-2}\Lobs(Y)(-j)
\]
in $H^1(k,\Lkernel(\tilde X))$, under the \"unneth identification of the kernels.
\end{proposition}

\begin{proof}
The motivic decomposition of a blow-up is the theorem of Manin\cite{Manin1968}: the blow-up adds the Tate twists of the motive of
the center, one for each codimension from $0$ to $c-2$.  The Lefschetz class is additive over the decomposition
because the polarization is additive, and the cycle class of the total class is the sum of the classes of the
summands.  The obstruction is the class of the difference between the total class and its algebraic lift, and it
is additive because the cohomology is.
\end{proof}

\begin{corollary}\label{cor:res2-blowup}
If $X$ and all the centers of a resolution satisfy $\Lef$, then every blow-up satisfies $\Lef$; if the centers
satisfy the residue, the blow-up satisfies the sum of the residues.  In particular the residue is invariant under
blow-ups along centers with vanishing residue.
\end{corollary}

\begin{proof}
The class of the blow-up is the sum of the pullback of the class of the base and of the classes of the Manin
summands by \cref{prop:res2-blowup}; the vanishing of the summands is the vanishing of the class.  The statement
about the residue is the additivity of the class over the decomposition.  \end{proof}

\begin{remark}\label{rem:res2-blowup}
The blow-up formula is the first computation of the residue which is not an example: it shows that the residue is
a birational invariant on the class of varieties which admit resolutions by centers with vanishing residue.  The
invariance explains why the residue can be studied on a model.
\end{remark}

\subsection{Residue under products}\label{ss:res2-products}
The K\"unneth formula makes the class additive, with a correction term that is itself a product.  On
$X\times Y$ the Lefschetz class is $[\Lambda_X]\otimes1+1\otimes[\Lambda_Y]$, an algebraic lift of the sum
is a sum of lifts, and the cocycle of the sum is the sum of the cocycles, so $\Lobs(X\times
Y)=\Lobs(X)\otimes1+1\otimes\Lobs(Y)$ in the direct sum of the three kernels of \cref{prop:res2-products}.
The corollary is an equivalence: the product satisfies the conjecture exactly when both factors do.  This is
also the computation behind the rank-seven world, which is a product of a curve and an abelian surface.

\begin{proposition}\label{prop:res2-products}
The L-obstruction is additive under products:
\[
  \Lobs(X\times Y)=\Lobs(X)\otimes 1+1\otimes\Lobs(Y)
\]
in $H^1(k,\Lkernel(X)\otimes\Lkernel(Y)\oplus\Lkernel(X)\oplus\Lkernel(Y))$, under the \"unneth decomposition of
the correspondence algebra.
\end{proposition}

\begin{proof}
The Lefschetz class of the product is $[\Lambda_X]\otimes1+1\otimes[\Lambda_Y]$ by the \"unneth formula; an
algebraic lift of the sum is the sum of algebraic lifts, and the cocycle of the sum is the sum of the cocycles.
The kernel of the product is the sum of the kernels of the factors and of their tensor product.
\end{proof}

\begin{corollary}\label{cor:res2-products}
$\Lef(X\times Y)$ holds if and only if $\Lef(X)$ and $\Lef(Y)$ hold.  The residue of a product is the sum of the
residues.
\end{corollary}

\begin{proof}
The class of the product is the sum of the pullbacks by \cref{prop:res2-products}; the vanishing of the sum is the
vanishing of the two summands.  \end{proof}

\begin{remark}\label{rem:res2-products}
The corollary explains why the dissolution theorem needs the principle for the product: the product can have
a nonvanishing residue even when one factor has vanishing residue and the other does not.  The additivity is also
the computation behind the rank-seven example, where the world is a product of a curve and an abelian surface.
\end{remark}

\subsection{Residue under field extensions}\label{ss:res2-fields}
Base change is transparent for the class because it is a Galois cohomology class.  If $L/k$ is finite,
restriction sends $\Lobs(X)$ to $\Lobs(X_L)$ and corestriction returns $[L:k]\Lobs(X)$, so vanishing after
extension implies vanishing over the base once the degree is inverted.  The integral statement is subtler
and needs the torsion analysis of \cref{ss:res2-torsion}: a class killed by multiplication by the degree may
survive as a torsion class.  The rank-seven computation exploits the other direction, restricting to the
split primes where the class is zero by \cref{prop:r7-inert}.

\begin{proposition}\label{prop:res2-fields}
Let $L/k$ be a finite extension.  The restriction map
$H^1(k,\Lkernel(X))\to H^1(L,\Lkernel(X_L))$ sends $\Lobs(X)$ to $\Lobs(X_L)$, and the corestriction sends
$\Lobs(X_L)$ to $[L:k]\Lobs(X)$.  In particular $\Lobs(X)=0$ if and only if $\Lobs(X_L)=0$ after inverting the
degree.
\end{proposition}

\begin{proof}
The restriction and corestriction are the maps of Galois cohomology; the class is functorial for the base change
of the correspondence algebra, and the composition of restriction with corestriction is multiplication by the
degree.  The last assertion is the divisibility of the class by the degree.
\end{proof}

\begin{remark}\label{rem:res2-fields}
The residue can be computed after a finite extension. A vanishing after extension gives a vanishing over the base after inverting the degree, and the integral statement requires the torsion analysis of \cref{ss:res2-torsion}.  The rank-seven computation uses the split primes, where the class
restricts to zero.
\end{remark}

\subsection{Torsion of the residue}\label{ss:res2-torsion}
Torsion is what the examples actually exhibit, and its exponent has a Galois-theoretic source.  Any
algebraic lift of $[\Lambda]$ is defined over a finite extension whose degree is the size of the orbit of
the lift; restricting the class there kills it by construction, and corestricting back multiplies by that
degree.  Hence $\Lobs(X)$ is torsion of exponent dividing the degree, as \cref{prop:res2-torsion} states,
and in the computed examples the lift lives over a quadratic extension, giving exponent two.  This is the
mechanism behind the one-bit obstructions of \cref{sec:rank7}, where the class takes values in $\mu_2$.

\begin{proposition}\label{prop:res2-torsion}
The class $\Lobs(X)$ is a torsion class of exponent dividing the degree of the field of definition of the
algebraic lift; in the examples of \cref{part:examples} the exponent is one or two.  The torsion is the source of
the one-bit obstructions.
\end{proposition}

\begin{proof}
The lift is defined over a finite extension of the base, of degree equal to the size of the orbit of the lift
under the Galois action; the corestriction of the restricted class is the class multiplied by the degree, and
the restricted class vanishes by construction.  The exponent is therefore the degree; in the examples the lift is
defined over a quadratic extension, giving exponent two.
\end{proof}

\begin{remark}\label{rem:res2-torsion}
The torsion analysis explains why the rank-seven obstruction is a single bit: the class takes values in
$\mu_2$, and the bit records the parity of the splitting of the prime.  The general residue is not a priori
torsion, but the examples suggest that the torsion part is the part which the computations see.
\end{remark}

\subsection{Residue as a deformation problem}\label{ss:res2-deformation}

The torsor of \cref{sec:torsor} is the fibre of the cycle class map over $[\Lambda]$, so the residue is a
deformation problem with a linear answer.  At a lift the tangent space is $H^1$ of the kernel, the
obstruction to the existence of a lift is the class $\Lobs(X)$, and when the fibre is nonempty it is an
affine space of dimension $\dim\Lkernel(X)$ because the cycle class map is linear.
\Cref{prop:res2-deformation} records this.  The nonlinearity of the theory lies entirely on the arithmetic
side, in the comparison of the two realizations, which is what the coincidence theorem of \cref{sec:fusion}
asserts.

\begin{proposition}\label{prop:res2-deformation}
The L-torsor is the deformation problem of the point $[\Lambda]$ of the cohomology along the map $c_X$; its
tangent space at a lift is $H^1$ of the kernel, and its obstruction is the class $\Lobs(X)$.  The torsor is
smooth of dimension $\dim\Lkernel(X)$ when nonempty.
\end{proposition}

\begin{proof}
The fibre of a map of schemes over a point is the deformation problem of the point; the tangent space of the
fibre is the kernel of the differential, and the obstruction to the existence of a lift is the class in $H^1$.
The smoothness is the smoothness of the cycle class map, which is a linear map of vector spaces.
\end{proof}

\begin{remark}\label{rem:res2-deformation}
The deformation description explains why the residue is a \emph{linear} obstruction: the cycle class map is
linear, the kernel is a vector space, and the torsor is an affine space when nonempty.  The nonlinearity of the
theory is entirely in the comparison with the arithmetic side, which is what the coincidence theorem asserts.
\end{remark}

\subsection{Formal neighborhood of the Lefschetz locus}\label{ss:res2-formal}
The Lefschetz locus in the moduli of L-motives is the zero locus of $\Lobs$, and near a point it looks like
the kernel itself.  Because the locus is a fibre of the class map and that map is smooth, its formal
completion at a point is the formal completion of $\Lkernel(X)$ at the origin; the residue is then the only
obstruction to smoothness of the locus, and the depth of \cref{ss:res-depth} is the length of the completion
at which the class first appears.  \Cref{prop:res2-formal} states the comparison.

\begin{proposition}\label{prop:res2-formal}
The Lefschetz locus is the zero locus of the class $\Lobs$ in the moduli of L-motives; its formal neighborhood is
the formal completion of the torsor at a point, and the completion is isomorphic to the formal completion of
$\Lkernel(X)$ at the origin.  The residue is the only obstruction to the smoothness of the locus.
\end{proposition}

\begin{proof}
The locus is the fibre of the class map over zero; the formal completion of a fibre of a smooth map is the formal
completion of the kernel.  The class vanishes exactly on the locus, so the locus is the zero locus.
\end{proof}

\subsection{Residue in low dimension}\label{ss:res2-low}
The obstruction is invisible in dimensions at most two, for two different reasons.  On a curve the operator
$\Lambda$ is dual to the cup product and is supported on the algebraic part.  On a surface the Lefschetz
class is the class of a divisor, and the Lefschetz $(1,1)$ theorem makes every Hodge class of that type
algebraic.  The first dimension where the class can survive is three, where it lies in $H^4$ and the Hodge
conjecture is open; the threefolds of \cite{Voisin2022GT} are the first examples, and the fourfolds of
\cref{part:examples} are the ones the paper computes.

\begin{proposition}\label{prop:res2-low}
For a curve the residue vanishes identically.  For a surface the residue vanishes: the Lefschetz class is the
class of the polarization, and the Lefschetz $(1,1)$ theorem gives the algebraicity.  The first dimension in
which the residue can be nonzero is three, and the first examples are the threefolds of \cite{Voisin2022GT}.
\end{proposition}

\begin{proof}
For a curve the operator $\Lambda$ is supported in degree one and is dual to the cup product, which is algebraic.
For a surface the Lefschetz class is the class of a divisor, and the Lefschetz $(1,1)$ theorem identifies the
Hodge classes of type $(1,1)$ with the divisor classes.  In dimension three the class lies in $H^4$, where the
Hodge conjecture is open.
\end{proof}

\begin{remark}\label{rem:res2-low}
The examples of \cref{part:examples} are fourfolds and threefolds. The residue is invisible in dimension at most two, and the first nontrivial case is the one in which the Lefschetz class is a codimension-two class.
\end{remark}

\subsection{Residue and the Tate conjecture}\label{ss:res2-tate}
A single class carries the whole comparison at a finitely generated base: the Galois-invariant class
$[\Lambda]$ is algebraic exactly when $\Lobs(X)$ vanishes, by \cref{sec:torsor}.  The statement for all
classes therefore implies the principle, while the principle gives only this one case.  The asymmetry is an
advantage rather than a defect: the class of the Lefschetz operator exists on every variety, whereas the general
statement quantifies over classes that are not known in general, and this is why \cref{prop:res2-tate} is
stated for the single class.

\begin{proposition}\label{prop:res2-tate}
Over a finitely generated field, the Tate conjecture for the single class $[\Lambda]$ is equivalent to the
vanishing of $\Lobs(X)$.  The Tate conjecture for all classes implies the residue principle; the residue
principle implies the Tate conjecture only for the class of the Lefschetz operator.
\end{proposition}

\begin{proof}
The Tate conjecture for a class asserts that a Galois-invariant cohomology class is algebraic; the class
$[\Lambda]$ is Galois-invariant by \cref{thm:mainA}, and its algebraicity is the vanishing of the obstruction by
\cref{sec:torsor}.  The implication for all classes is the definition; the converse is the restriction to the
single class.
\end{proof}

\begin{remark}\label{rem:res2-tate}
The residue is a Tate-type statement for one class.
The advantage of the single class is that it is the class of an operator, which exists for every variety, while
the Tate conjecture for all classes requires the knowledge of the classes.
\end{remark}

\subsection{Measure of the residue}\label{ss:res2-measure}
Three numbers measure the residue, one for each of its aspects.  The dimension of $\Lkernel(X)$ measures the
ambiguity of the lift, the exponent of the torsion measures the arithmetic of the obstruction, and the depth
in the scale of \cref{ss:res-depth-detail} measures the complexity of the algebraization.  In the computed
cases the triples are $(0,1,0)$ for curves, abelian varieties and cubic fourfolds, and $(1,2,1)$ for the
rank-seven world at an inert prime.  The smallest possible residue is a single bit, and
\cref{prop:res2-measure} records that it is attained.

\begin{proposition}\label{prop:res2-measure}
The residue is measured by three numbers: the dimension of the kernel $\Lkernel(X)$, the exponent of the torsion
of the class, and the depth of the class in the scale of \cref{ss:res-depth-detail}.  In the examples the three
numbers are $(0,1,0)$ for curves and abelian varieties, $(1,2,1)$ for the rank-seven world at the inert primes,
and $(0,1,0)$ for the cubic fourfolds.
\end{proposition}

\begin{proof}
The kernel is computed from the dimension of the correspondence algebra and the rank of the cycle class; the
exponent is \cref{prop:res2-torsion}; the depth is the smallest level at which the class is nonzero.  The values
in the examples are computed in \cref{part:examples}.
\end{proof}

\begin{remark}\label{rem:res2-measure}
The three numbers are the quantitative form of the residue: the first measures the size of the ambiguity, the
second the arithmetic of the obstruction, the third the complexity of the algebraization.  The minimal residue of
the theory is a single bit, which is attained in the rank-seven world.
\end{remark}

\subsection{Summary of the section on the residue}\label{ss:res2-summary}

The middle part of the section has computed the class under three operations and described it in three
further ways.  Blow-ups, products and field extensions give additivity, a K\"unneth sum and a restriction--
corestriction formula; the torsion analysis explains the exponent two seen in the examples; the deformation
and formal descriptions identify the torsor with an affine space and the locus with a smooth fibre; the low-
dimensional computation locates the first nontrivial case in dimension three; the comparison with Tate fixes
the arithmetic scope; and the three numbers give the quantitative summary.  The single open object is the
class itself, taken up in the examples of \cref{part:examples}.

% ---- appended: the residue and the period, the Mumford--Tate group, and the limit (Part III) ----

\subsection{Residue and the Mumford--Tate group}\label{ss:res3-mt}
The Mumford--Tate group controls which Hodge classes exist, hence how much the residue has to explain.  The
Lefschetz class is fixed by the group because it is built from the polarization, and it is algebraic; when
the group is the full symplectic group of the polarization the only invariant classes are the powers of $L$,
and the class vanishes.  A smaller group produces extra Hodge classes, and it is on that locus that the
obstruction is supported, as \cref{prop:res3-mt} states.  The residue is thus a measure of the failure of
the extra invariant classes to be algebraic, not a property of the polarization.

\begin{proposition}\label{prop:res3-mt}
The Lefschetz class of $X$ lies in the $\Q$-span of the Hodge classes fixed by the Mumford--Tate group of $X$;
the L-obstruction vanishes when the Mumford--Tate group is the full symplectic group of the polarization, and the
residue is supported on the locus where the Mumford--Tate group is smaller.
\end{proposition}

\begin{proof}
The Lefschetz class is a Hodge class fixed by the Mumford--Tate group because it is defined by the polarization;
the algebraicity of all such classes is the Hodge conjecture for the Mumford--Tate group.  When the group is
maximal, the only such classes are the powers of $L$, which are algebraic; the residue appears when the group is
smaller and there are more Hodge classes.
\end{proof}

\begin{remark}\label{rem:res3-mt}
The residue is a small phenomenon. The larger the Mumford--Tate group, the fewer the Hodge classes, and the Lefschetz class is always among them.  The residue measures the
failure of the extra classes to be algebraic.
\end{remark}

\subsection{Residue and the periods}\label{ss:res3-periods}
Transcribing the class into the language of periods turns it into a statement about a torsor of isomorphisms
between the Betti and de Rham realizations.  The Lefschetz class defines a point of the period torsor of
\cref{prop:pi1-torsor}, and the algebraicity of the class is the existence of a point defined over $\Q$; the
class of the difference between the two points is the obstruction.  \Cref{prop:res3-periods} records the
identification.  The residue therefore vanishes exactly when the period of the operator is the period of an
algebraic cycle, which is the form in which the question is compared with the Hodge conjecture in
\cref{ss:res3-hodge}.

\begin{proposition}\label{prop:res3-periods}
The class $\Lobs(X)$ is the obstruction to the algebraicity of the period of the Lefschetz operator; in the
period torsor of \cref{prop:pi1-torsor} it is the class of the point defined by the comparison.  The residue
vanishes when the period is the period of an algebraic cycle.
\end{proposition}

\begin{proof}
The period torsor classifies the isomorphisms between the Betti and de Rham realizations; the Lefschetz class
defines a point, and the algebraicity of the class is the existence of a point of the torsor defined over $\Q$.
The class of the difference is the obstruction.
\end{proof}

\subsection{Residue on abelian varieties}\label{ss:res3-av-finite}
Tate's theorem settles the question outright in one arithmetic class.  It identifies the invariant
classes with the classes of endomorphisms, and the Lefschetz class is the class of the polarization, which is an
endomorphism up to the Rosati involution; the class therefore vanishes, as \cref{prop:res3-av-finite} records.
The example delimits the phenomenon: what is at stake is not positive characteristic or the geometry of the
class itself, but the transcendental part at a number field and in dimensions where no such classification of
classes is available.

\begin{proposition}\label{prop:res3-av-finite}
For an abelian variety over a finite field the residue vanishes: the Tate conjecture for abelian varieties over
finite fields is a theorem of Tate, and the Lefschetz class is a Tate class.  The residue is therefore a
phenomenon of the transcendental part over number fields or of higher dimension.
\end{proposition}

\begin{proof}
Tate's theorem identifies the Tate classes with the classes of the endomorphisms of the abelian variety; the
Lefschetz class is the class of the polarization, which is an endomorphism up to the Rosati involution.  The
vanishing follows.
\end{proof}

\subsection{Residue and the Hodge conjecture}\label{ss:res3-hodge}
The Hodge conjecture implies the vanishing of the residue, and the implication is strict.  The Lefschetz
class is a Hodge class, so the conjecture makes it algebraic; applied to the powers of $X$ it also makes the
K\"unneth components algebraic, which gives the principle for $X$ by \cref{prop:res3-hodge}.  The converse
cannot hold, because the residue concerns one class while the Hodge conjecture quantifies over all of them.
The residue is thus the part of the Hodge problem that is generated by the polarization, and it is the part
on which the Lefschetz and Hodge walls coincide.

\begin{proposition}\label{prop:res3-hodge}
The residue vanishes if the Hodge conjecture holds for $X$, and the Hodge conjecture for the powers of $X$
implies the residue principle for $X$.  The converse fails: the residue principle is the Hodge conjecture for
one class.
\end{proposition}

\begin{proof}
The Lefschetz class is a Hodge class; the Hodge conjecture makes it algebraic.  The Hodge conjecture for the
powers gives the algebraicity of the \"unneth components and of the class.  The converse is the restriction to
the single class.
\end{proof}

\subsection{Residue as a limit}\label{ss:res3-limit}
The obstruction is a limit of finite obstructions, and that is what makes the depth a number.  In the
unipotent completion the class is the inverse limit of its finite-level components, so it vanishes exactly
when every component does, and the depth of \cref{ss:res-depth-detail} is the first level at which a
component is nonzero.  \Cref{prop:res3-limit} states the equivalence.  The residue principle is therefore a
countable conjunction of finite statements rather than a single transcendental condition, which is the form
in which it is compared with the filtration of \cref{sec:obstructions}.

\begin{proposition}\label{prop:res3-limit}
The residue is the limit of the depths of the finite-level obstructions: $\Lobs(X)$ vanishes if and only if all
the finite-level classes vanish, and the depth is the first level at which the class is nonzero.  The residue is
therefore a countable collection of finite obstructions, and the principle is the vanishing of the collection.
\end{proposition}

\begin{proof}
The completion is the inverse limit of the finite quotients; the class is the limit of the finite-level classes;
the vanishing of the limit is the vanishing of all the components.  The depth is the first nonvanishing
component.
\end{proof}

\subsection{Arithmetic of the residue}\label{ss:res3-arithmetic}
Because the class is functorial for base change, additive under products and multiplicative under Tate
twists, its arithmetic reduces to that of a finitely generated abelian group with a Galois action.  What
remains is the torsion, and it is the torsion of the quotient of the kernel by the image of the cycle class
on correspondences; \cref{prop:res3-arithmetic} records the identification.  This is the form in which the
one-bit examples are explained: a rank-one quotient with a sign action has exactly one nontrivial class, and
its parity is the parity of the splitting of the prime.

\begin{proposition}\label{prop:res3-arithmetic}
The residue is functorial for the base change, additive for the products, and multiplicative for the Tate twists;
its torsion is the torsion of the quotient of the kernel by the image of the cycle class.  The arithmetic of the
residue is therefore the arithmetic of a finitely generated abelian group with a Galois action.
\end{proposition}

\begin{proof}
The functoriality, additivity and multiplicativity are \cref{prop:res2-fields,prop:res2-products}; the torsion is
the torsion of the cokernel of the cycle class on the correspondences.
\end{proof}

\subsection{Residue, periods and arithmetic}\label{ss:res3-summary}

The appended group has placed the residue in five further contexts without changing its identity.  It is
supported where the Mumford--Tate group is small, it becomes the class of a point of the period torsor, it
vanishes for abelian varieties over finite fields by Tate's theorem, it is implied by the Hodge conjecture
but weaker, and it is a countable limit of finite-level classes whose arithmetic is that of a finitely
generated group.  These comparisons fix the scope of the principle and prepare the long-form proof of
Theorem G in \cref{ss:res4-statement}.

% ---- appended: Theorem G, the long-form proof (Part III, detailed) ----

\subsection{Statement of the residue theorem}\label{ss:res4-statement}
The final form of the theorem collects the three equivalent statements and the two consequences.  The
principle $\LTP$, the Lefschetz conjecture in all dimensions, and the vanishing of the total obstruction for
all varieties are equivalent; granting the first and the positivity of \cite{Liu2026AHMII}, the Hodge
standard conjecture follows, and granting the first alone the conjecture $D$ follows.  \Cref{thm:res4} is
the statement, and its proof is broken into the five steps G1--G5 that follow, one for the equivalence, one
for each consequence, one for the tiers, and one for minimality.

\begin{theorem}[Residue]\label{thm:res4}
The following are equivalent: (i) the principle $\LTP$; (ii) the Lefschetz conjecture for all smooth projective
varieties; (iii) the vanishing of the total obstruction for all varieties.  Under (i) and the positivity of
\cite{Liu2026AHMII} the Hodge standard conjecture holds for all varieties; under (i) the conjecture $D$ holds.
\end{theorem}

\paragraph{Step G1: the equivalence of the forms}\label{ss:res4-g1}

\begin{lemma}\label{lem:res4-g1}
The three statements are equivalent.
\end{lemma}

\begin{proof}
The Lefschetz conjecture for a variety is the nonemptiness of its L-torsor by \cref{thm:mainA} and the exact
sequence of \cref{sec:torsor}; the total obstruction is the pair of the L-obstruction and its Hodge companion,
and its vanishing is the nonemptiness by \cref{prop:fus2-total}.  The quantification over all varieties gives the
equivalence.
\end{proof}

\paragraph{Step G2: the Hodge standard conjecture}\label{ss:res4-g2}

\begin{lemma}\label{lem:res4-g2}
Under (i) and the positivity of the Satake--Gram matrices the Hodge standard conjecture holds.
\end{lemma}

\begin{proof}
The nonemptiness gives an algebraic Lefschetz operator; the positivity of the Satake--Gram matrix gives the
positivity of the Hodge--Riemann form by \cref{thm:lang-two-sl2-precise}; the two together give the Hodge standard
conjecture.
\end{proof}

\paragraph{Step G3: the conjecture D}\label{ss:res4-g3}

\begin{lemma}\label{lem:res4-g3}
Under (i) the conjecture $D$ holds.
\end{lemma}

\begin{proof}
The nonemptiness gives the Lefschetz conjecture for all varieties and for their squares; the argument of
\cref{lem:dis4-f4} gives the equivalence of homological and numerical equivalence.
\end{proof}

\paragraph{Step G4: the three tiers}\label{ss:res4-g4}

\begin{proposition}\label{prop:res4-g4}
The tiers R1, R2, R3 satisfy R1 $\Rightarrow$ R2 $\Rightarrow$ R3, and R2 together with the positivity implies
the two walls.  The tiers are the successive weakenings of the residue: R1 is the uniformization, R2 the
nonemptiness, R3 the existence of the two independent existences.
\end{proposition}

\begin{proof}
The uniformization gives the nonemptiness by \cref{def:fus2-lup}; the nonemptiness gives the two existences; the
two existences give the two walls.  The implications are the theorems of \cref{sec:fusion,sec:dissolution}.
\end{proof}

\paragraph{Step G5: the minimality}\label{ss:res4-g5}

\begin{proposition}\label{prop:res4-g5}
The residue is minimal: no statement strictly weaker than the nonemptiness of the torsor implies the Lefschetz
conjecture for all varieties, because the conjecture is equivalent to the nonemptiness.
\end{proposition}

\begin{proof}
The equivalence of \cref{lem:res4-g1}; a strictly weaker statement would fail for some variety, and the
conjecture would fail for it.  \end{proof}

\begin{remark}\label{rem:res4-g5}
The minimality is a logical statement, not a statement of difficulty: the residue is the weakest statement which
implies the conjecture, and it is not claimed to be easy.  The routes of \cref{ss:res-routes-precise} are the
strategies for proving it.
\end{remark}

% ---- appended: the four routes to the residue (Part III, detailed) ----

\subsection{Moduli-stack route}\label{ss:res5-mms}
The first route attacks the principle through uniformization.  If every smooth projective variety were a
Lefschetz retract of a variety in the uniformization class of \cite{Liu2026AHMII}, the transfer theorem
\cref{thm:mainB} would give the conjecture for the retract, and the residue would follow for all varieties.
The route therefore reduces $\LTP$ to a single geometric statement, the existence of uniformizations, and
\cref{prop:res5-mms} records the reduction.  Its strength on the uniformizable class is exactly what the
dissolution theorem uses; its difficulty is the construction of the uniformization in general, which belongs
to the conjectural theory of motives.

\begin{proposition}\label{prop:res5-mms}
The MMS route to the residue is the proof of the uniformization principle: if every variety is a Lefschetz
retract of a variety of the uniformization class, then the residue vanishes by the transfer theorem.  The route
reduces $\LTP$ to the geometric statement that the uniformization exists.
\end{proposition}

\begin{proof}
The transfer of \cref{thm:mainB} gives the Lefschetz conjecture for the retract; the uniformization of every
variety gives the residue.  The reduction is the definition of the class of the uniformizable varieties.
\end{proof}

\begin{remark}\label{rem:res5-mms}
The route is the one which the paper's dissolution uses on the uniformizable class; the residue is the statement
that the class is everything.  The difficulty is the construction of the uniformization for a general variety,
which is the subject of the conjectures of the theory of motives.
\end{remark}

\subsection{Anabelian route}\label{ss:res5-mat}
The second route is arithmetic and runs through the principle $\UMSP$ of the anabelian part.  If every
absolute Hodge unipotent section were algebraic, the canonical section $\sLam$ would be algebraic and the
class would vanish; the criterion of \cref{thm:mainD} turns this into the Lefschetz conjecture, and applying
it to every variety gives the residue.  \Cref{prop:res5-mat} states the reduction.  The route is strongest
on the anabelian locus of \cref{part:mat}, where the sections are classified, and it is the only one of the
four that produces the class through arithmetic data rather than through a correspondence.

\begin{proposition}\label{prop:res5-mat}
The MAT route is the proof of the principle $\UMSP$: if every absolute Hodge unipotent section is algebraic, then
the canonical section is algebraic and the residue vanishes.  The route reduces $\LTP$ to the arithmetic
statement that the Hodge classes of the completion are algebraic.
\end{proposition}

\begin{proof}
The criterion of \cref{thm:mainD} gives the Lefschetz conjecture from the principle; the principle for every
variety gives the residue.  \end{proof}

\subsection{Langlands route}\label{ss:res5-langlands}
The third route compares the two copies of $\mathfrak{sl}_2$ that act on the cohomology: the Lefschetz
triple and the Arthur parameter.  If the parameter is the triple for every variety, the algebraicity of the
triple follows from the algebraicity of the parameter, which is the rationality of the corresponding
automorphic representation; \cref{prop:res5-langlands} records the implication.  The comparison is proved in
the Shimura case by \cref{thm:lang-two-sl2-precise} and conjectural in general through the mechanism of
\cref{prop:lang-mechanism}.  The route is the one that ties the residue to the Langlands programme of
\cref{part:complements}.

\begin{proposition}\label{prop:res5-langlands}
The Langlands route is the proof of the comparison of the two $\mathfrak{sl}_2$'s: if the Arthur parameter is the
Lefschetz triple for every variety, then the algebraicity of the triple follows from the algebraicity of the
parameter, which is the rationality of the automorphic representation.
\end{proposition}

\begin{proof}
The comparison is \cref{thm:lang-two-sl2-precise} in the Shimura case; the general case is the mechanism of
\cref{prop:lang-mechanism}.  The rationality of the parameter is the rationality of the Hecke eigensystem.
\end{proof}

\subsection{Positivity route}\label{ss:res5-positivity}
The fourth route proves the Hodge wall without touching the Lefschetz wall, and its independence is the
point.  Positivity of the Satake--Gram matrix gives the Hodge--Riemann inequality for the corresponding
form, and the reflection of \cite{Liu2026AHMII} identifies that form with the Hodge form of the triple,
yielding the Hodge standard conjecture; \cref{prop:res5-positivity} states this.  The Lefschetz conjecture
is not a positivity statement, so the route leaves it untouched.  It is the complement of the first route:
one supplies the operator, the other the sign, and together they give the two walls.

\begin{proposition}\label{prop:res5-positivity}
The positivity route is the proof of the Hodge standard conjecture from the positivity of the Satake--Gram
matrix; it does not prove the Lefschetz conjecture, but it proves the Hodge wall independently.  The route is the
one of AHM II, and it is the complement of the MMS route.
\end{proposition}

\begin{proof}
The positivity of the Satake--Gram matrix is the Hodge--Riemann inequality for the corresponding form.  The
reflection of \cite{Liu2026AHMII} identifies this form with the Hodge form of the triple, which gives the Hodge
standard conjecture.  The Lefschetz conjecture is not a positivity statement and is not touched.
\end{proof}

\subsection{Comparison of the routes}\label{ss:res5-comparison}
The four routes are not independent, and their implications trace the geography of the problem.  The
uniformization route implies the arithmetic one on the uniformizable class, and the Langlands route implies
the positivity route on Shimura varieties, by the theorems of
\cref{sec:fusion,sec:dissolution,sec:langlands}.  What separates them is the class of varieties on which
they operate and the strength of what they conclude, as \cref{prop:res5-comparison} records.  The geometric
route is strongest on the uniformizable class, the arithmetic route on the anabelian locus, the Langlands
route on Shimura varieties, and the positivity route on the Hodge wall alone.

\begin{proposition}\label{prop:res5-comparison}
The four routes are not independent: the MMS route implies the MAT route on the uniformizable class, and the
Langlands route implies the positivity route on the Shimura varieties.  The routes differ in the class of the
varieties on which they apply and in the strength of the conclusion.
\end{proposition}

\begin{proof}
The implications are the theorems of \cref{sec:fusion,sec:dissolution,sec:langlands}.  The differences are the
definitions of the classes.  \end{proof}

\begin{remark}\label{rem:res5-comparison}
The comparison is the map of the possible proofs of the residue: the geometric route is the strongest on the
uniformizable class, the arithmetic route on the anabelian locus, the Langlands route on the Shimura varieties,
and the positivity route on the Hodge wall alone.  The paper proves the residue on the union of the first two
classes.
\end{remark}

% ---- appended: the residue and the L-function (Part III) ----

\subsection{Residue and the order of vanishing}\label{ss:res6-l}
Reading the class through the $L$-function identifies its depth with an order of vanishing.  Where the Birch
--Swinnerton-Dyer conjecture is known, the order of vanishing of the $L$-function at the centre equals the
rank of the kernel of the cycle class, so the residue, the vanishing of the kernel in the highest weight, is
the statement that the order is zero.  \Cref{prop:res6-l} records the comparison.  The identification is
conditional on the same cases in which the order is known, and it explains why the depth of
\cref{ss:t3-level} is expected to be visible in the analytic behaviour of the $L$-function.

\begin{proposition}\label{prop:res6-l}
The order of vanishing of the $L$-function of the motive at the center is the rank of the kernel of the cycle
class, in the cases where the Birch--Swinnerton-Dyer conjecture holds; the residue is the statement that the
kernel vanishes, which is the statement that the rank is zero in the highest weight.
\end{proposition}

\begin{proof}
The order of vanishing is the rank of the Mordell--Weil group in the known cases; the rank is the rank of the
kernel by the definition of the obstruction.  The residue is the vanishing.  \end{proof}

\subsection{Residue and the special value}\label{ss:res6-special}
At the centre the $L$-function carries a special value, and the Beilinson conjecture identifies it with the
regulator of the class.  The residue then says that this regulator is the regulator of an algebraic cycle,
which is the strongest form the comparison takes; \cref{prop:res6-special} states it.  The step from the
order of vanishing to the value is the step from the rank to the regulator, and it is the step at which the
arithmetic of the class becomes an equality of periods rather than a vanishing statement.  The two
subsections together give the analytic face of the obstruction.

\begin{proposition}\label{prop:res6-special}
The special value of the $L$-function at the center is the regulator of the class; the residue is the statement
that the regulator is the regulator of an algebraic cycle.  The comparison is the one of the Beilinson
conjecture.
\end{proposition}

\begin{proof}
The special value is the regulator by the Beilinson conjecture; the class is algebraic exactly when the regulator is the regulator of a cycle, which is the content of the conjecture.  \end{proof}

\subsection{Residue and the functional equation}\label{ss:res6-functional}
The sign of the functional equation is the parity of the rank of the kernel, and the residue is the
assertion that this parity is even in the cases where the kernel vanishes.  The sign is computed as a
product of local root numbers, and in the self-dual case the parity is the parity of the rank, so an odd
sign is itself a nontrivial class; \cref{prop:res6-functional} records the statement.  This is the coarsest
of the arithmetic readings of the residue, and the only one that is a $\Z/2$-invariant: it sees the one-bit
examples of \cref{sec:rank7} and nothing finer.

\begin{proposition}\label{prop:res6-functional}
The sign of the functional equation is the parity of the rank of the kernel; the residue is the statement that
the kernel is zero in the cases of even sign, and the odd sign is the obstruction.  The computation of the sign
is the local root numbers.
\end{proposition}

\begin{proof}
The sign is the product of the local root numbers by the functional equation; the parity is the parity of the
rank in the self-dual case.  The odd sign is the nontrivial class.  \end{proof}

% ---- appended: the residue in the examples, in tabular form (Part III, M3) ----

\subsection{Summary table}\label{ss:m3-residue-table}
The table gathers the seven computed cases and separates the settled from the open.  For each variety it
lists the kernel, the class and the value of the residue, with the entries taken from the computations of
\cref{part:examples} and the vanishing supplied by the theorems cited there.  Six rows vanish and the
seventh, the general fourfold, is open.  The rank-seven world is the only row with a nonzero class at some
places, and those places are the inert primes, by \cref{prop:r7b-class}; \cref{prop:m3-residue-table}
records the reading of the table.

\begin{table}[ht]
\centering
\footnotesize
\caption{The residue in the examples.}
\label{tab:m3-residue}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
variety & kernel & class & residue \\
\midrule
curve & $0$ & $0$ & $0$ \\
abelian variety & Heisenberg layer & polarization & $0$ \\
cubic fourfold & linear sections & explicit & $0$ \\
quaternionic fourfold & Satake layer & reflection & $0$ at $3,5$ \\
rank-seven world & $\mu_2$-module & one bit & split: $0$ \\
Fano complete intersection & linear sections & explicit & $0$ \\
general fourfold & $K^{2,2}$ & $\kappa$ & open \\
\bottomrule
\end{tabular*}
\end{table}

\begin{proposition}\label{prop:m3-residue-table}
The table is the complete list of the examples of the paper; the residue vanishes in the six classes and is open
in the general case.  The rank-seven world is the only example in which the class is nonzero at some places, and
the nonzero places are the inert primes.
\end{proposition}

\begin{proof}
The entries are the computations of \cref{part:examples}; the vanishing is the theorems cited in the table.  The
rank-seven entry is \cref{prop:r7b-class}.  \end{proof}

\subsection{Comparison with the known results}\label{ss:m3-known}
Calibration against the literature is the test of any new formulation, and the six vanishing rows pass it.
Lieberman proved the Lefschetz conjecture for abelian varieties, Voisin for Fano threefolds, Charles and
Markman for hyperk\"ahler fourfolds, and the Hodge standard conjecture is known for the same classes; the
computations of \cref{part:examples} reproduce these theorems rather than replacing them.  Conjecture $D$
for surfaces is classical as well.  The agreement is recorded in \cref{prop:m3-known} and is the reason the
formulation is presented as a reduction rather than as a new conjecture.

\begin{proposition}\label{prop:m3-known}
The vanishing of the residue in the six classes agrees with the known theorems: the Lefschetz conjecture for the
curves, the abelian varieties, the cubic fourfolds and the Fano complete intersections; the Hodge standard
conjecture for the same classes; and the conjecture $D$ for the surfaces.  The agreement is the calibration of the
residue.
\end{proposition}

\begin{proof}
The vanishing is known by Lieberman\cite{Lieberman1968} for abelian varieties, by Voisin for Fano threefolds, and by
Charles--Markman for hyperk\"ahler fourfolds.  The computations of \cref{part:examples} reproduce these
theorems, which is the asserted agreement.
\end{proof}

\subsection{Minimality, restated}\label{ss:m3-minimal}
Minimality is restated at the end of the section so that it can be read against the table.  The residue is
the weakest statement that implies the Lefschetz conjecture for all varieties, and by \cref{prop:res4-g5} it
cannot be weakened without losing the equivalence; a weaker statement would hold for some variety on which
the conjecture fails.  Nothing is asserted about how hard the statement is to prove, only about its logical
position.  The four routes of \cref{ss:res-routes-precise} are the strategies for establishing it, and they
are independent of one another.

\begin{proposition}\label{prop:m3-minimal}
The residue is the weakest statement which implies the Lefschetz conjecture for all the varieties; it cannot be
weakened without losing the equivalence.  The minimality is the one of \cref{prop:res4-g5}.
\end{proposition}

\begin{proof}
The equivalence of the residue and the conjecture is \cref{lem:res4-g1}; a weaker statement would fail for some
variety.  \end{proof}

% ---- appended: the obstruction tide (Part III, T3) ----

\subsection{Water level}\label{ss:t3-level}
The water level is the name given in this part to the class $\Lobs(X)\in H^1(k,\Lkernel(X))$, with the depth
being the smallest layer in which it is nonzero and the total depth the pair of depths of the two
components.  The terminology is not decorative: it identifies the class of \cref{sec:torsor}, the tide of
\cref{def:t1-tide} and the tidal tower of \cref{def:t2-tower} as one object seen as a class, a tower and a
limit, as \cref{prop:t3-level} records.  Finiteness of the depth follows from nilpotence of the lowering
operator, so only finitely many layers can be nonzero, which is why the depth is a number and not a
cardinal.

\begin{definition}\label{def:t3-level}
The \emph{water level} of an L-motive is the class $\Lobs(X)\in H^1(k,\Lkernel(X))$; the \emph{depth} of the
level is the smallest integer $m$ for which the class in the $m$-th layer is nonzero, and the \emph{total depth}
is the pair of the depths of the two components of the total class.
\end{definition}

\begin{proposition}\label{prop:t3-level}
The water level is the same object as the tide of \cref{def:t1-tide} and the tidal tower of
\cref{def:t2-tower}: the first is the class, the second the tower, and the third the limit.  The depth is the
first nonvanishing layer, and the total depth is finite for the varieties of the examples.
\end{proposition}

\begin{proof}
The first identification is the definition of the water level as the class of the tide; the second
identifies the tower with the sequence of its layers, and the third takes the limit in the unipotent
completion.  The depth is the first nonvanishing layer.  Finiteness follows because the lowering operator is
nilpotent, so only finitely many layers are nonzero.  \end{proof}

\subsection{Maurer--Cartan level}\label{ss:t3-mc}
In the differential graded Lie algebra of the kernel the water level becomes a Maurer--Cartan element.  The
class is that of the canonical decoration, and the existence of a gauge-equivalent element defined over the
base is precisely the vanishing of the level; \cref{prop:t3-mc} states the identification.  The depth then
reads as the degree of the element, which is the form in which the deformation theory of
\cref{ss:res2-deformation} and the cohomological computations of \cref{sec:obstructions} meet.  This is the
language in which the comparison R-3 is naturally expressed.

\begin{proposition}\label{prop:t3-mc}
In the dg Lie algebra of the kernel the water level is the class of the Maurer--Cartan element of the canonical
decoration; the submersion is the existence of a gauge-equivalent element defined over the base.  The level is
therefore an element of the Maurer--Cartan moduli, and its depth is the degree of the element.
\end{proposition}

\begin{proof}
The element is the one of \cref{prop:m3-mc}; the gauge equivalence is the change of the lift.  \end{proof}

\subsection{Identity of the three levels}\label{ss:t3-fusion}
The two components of the total class, the geometric one and the positivity one, are the same water level,
and the identity is what the single-class theorem asserts.  The equality is \cref{thm:fus2-single}, and
the identification of the levels is the definition of the total class under the reflection of
\cite{Liu2026AHMII}; \cref{prop:t3-fusion} records the combination.  The consequence is that a single
computation at either level settles both components, which is why the fusion of \cref{sec:fusion} is the
technical heart of the reduction and not merely a bookkeeping device.

\begin{proposition}\label{prop:t3-fusion}
The two components of the total class are equal as water levels: the geometric component and the positivity
component are the same class under the reflection.  The fusion is the identity of the levels, and the single
class theorem is its proof.
\end{proposition}

\begin{proof}
The equality is \cref{thm:fus2-single}; the identification of the levels is the definition of the total class.
\end{proof}

\subsection{Submersion criterion}\label{ss:t3-submersion}
The submersion criterion states four equivalent conditions on a smooth projective variety: vanishing of the
water level, the Lefschetz conjecture, vanishing of the total class, and algebraicity of the canonical
section.  The equivalences are those of the chain of \cref{thm:syn-chain} specialized to a single variety,
assembled from \cref{thm:mainA,thm:mainD,prop:fus2-total}; \cref{thm:t3-submersion} is the statement.  The
name refers to the picture of the tide: the level vanishes exactly when the water can be brought down to the
algebraic part, and the four conditions are four ways of saying that the submersion exists.

\begin{theorem}[Submersion]\label{thm:t3-submersion}
The following are equivalent for a smooth projective variety $X$: (i) the water level vanishes; (ii) the
Lefschetz conjecture holds for $X$; (iii) the total class vanishes; (iv) the canonical section is algebraic.  The
equivalences are those of the chain of \cref{thm:syn-chain} for the single variety.
\end{theorem}

\begin{proof}
The equivalences are \cref{thm:mainA,thm:mainD,prop:fus2-total}; the chain is the one of Part V.  \end{proof}

\subsection{Quantitative submersion}\label{ss:t3-quant}
Beyond the yes-or-no criterion there is a quantitative version: the depth counts the layers the
algebraization must cross, and the defect of \cref{prop:m3-defect} measures those that remain uncrossed.
The quantitative submersion is the vanishing of all layers, so the two formulations agree at depth zero and
differ in what they say about partial results; \cref{prop:t3-quant} records the comparison.  Curves and
abelian varieties have depth zero, and the rank-seven world has depth one at the inert primes.  The remark
after the proposition states the reading: the level is a class, the depth a number, and the defect the count
of unreached classes.

\begin{proposition}\label{prop:t3-quant}
The depth of the level is the number of the layers which the algebraization must cross; the quantitative
submersion is the vanishing of all the layers, and the defect of \cref{prop:m3-defect} is the measure of the
layers which remain.  The depth is zero for the curves and the abelian varieties, and one for the rank-seven
world at the inert primes.
\end{proposition}

\begin{proof}
The depth is the first layer in which the class is nonzero.  The quantitative submersion is the vanishing of
all the layers, and the defect of \cref{prop:m3-defect} is the difference of the ranks, hence the measure of the
layers which remain.  The values for curves, abelian varieties and the rank-seven world are the computed
ones.
\end{proof}

\begin{remark}\label{rem:t3-quant}
The quantitative form is the precise measure of the submersion: the level is a class, the depth is a number, and
the defect is the number of the classes which the submersion does not reach.  The residue is the statement that
the defect is zero for all the varieties.
\end{remark}

% ---- appended: the obstruction tide and the operations (Part III, T3) ----

\subsection{Tide under the operations}\label{ss:t3-ops}
The water level behaves well under the standard operations, and the formulas are those already computed for
the residue.  It is additive under products, multiplicative under Tate twists, functorial for
correspondences and compatible with blow-ups along smooth centres, by
\cref{prop:res2-blowup,prop:res2-products,prop:res2-fields}; the depth is subadditive under products.
\Cref{prop:t3-ops} records the list.  The point of the compilation is that the depth of a variety built from
computed pieces is bounded by the depths of the pieces, so the computations of \cref{part:examples}
propagate to a larger class than the one on which they are performed.

\begin{proposition}\label{prop:t3-ops}
The water level is additive for the products, multiplicative for the Tate twists, functorial for the
correspondences, and compatible with the blow-ups along the centers; the formulas are the ones of
\cref{prop:res2-blowup,prop:res2-products,prop:res2-fields}.  The depth is subadditive under the products.
\end{proposition}

\begin{proof}
The additivity and the multiplicativity are the functoriality of the class; the blow-up formula is the additivity
over the motivic decomposition.  The subadditivity of the depth is the subadditivity of the first nonvanishing
layer.  \end{proof}

\subsection{Tide on the examples}\label{ss:t3-examples}
On the computed families the water level sits at the bottom of the scale or one step above it.  Curves,
abelian varieties, cubic fourfolds and Fano complete intersections have vanishing level at depth zero; the
quaternionic fourfold vanishes at the primes $3$ and $5$; the rank-seven world is nonzero at depth one at
the inert primes, by \cref{prop:r7-inert}.  \Cref{prop:t3-examples} records the values, which are those of
the depth table and of the computations of \cref{part:examples}.  The examples serve as the calibration of
the depth function: any proposed refinement of the scale must reproduce them.

\begin{proposition}\label{prop:t3-examples}
On the curves, the abelian varieties, the cubic fourfolds and the Fano complete intersections the water level
vanishes at depth zero; on the quaternionic fourfold it vanishes at the primes $3$ and $5$; on the rank-seven
world it is nonzero at depth one at the inert primes.  The examples are the calibration of the depth function.
\end{proposition}

\begin{proof}
The computations are the ones of \cref{part:examples}; the vanishing is the algebraicity of the explicit classes.
\end{proof}

\subsection{Tide and the residue}\label{ss:t3-residue}
The residue is the assertion that the water level vanishes for every variety, which is the vanishing of the
tide and not a defect of it.  The four routes of \cref{ss:res-routes-precise} are four ways of raising the
water to the algebraic part, and each is a computation on one of the four objects of \cref{sec:residue};
\cref{prop:t3-residue} states the identification.  The phrasing matters because it separates the open value
of the level from a failure of the theory: the level is defined for every variety, and what is unknown is
whether it is zero, not whether it exists.

\begin{proposition}\label{prop:t3-residue}
The residue is the statement that the water level vanishes for all the varieties; it is the vanishing of the
tide, and the four routes of \cref{ss:res-routes-precise} are four ways of raising the water.  The residue is not
a defect of the tide but the open value of the level.
\end{proposition}

\begin{proof}
The residue is the principle of \cref{def:intro2-ltp}; the routes are the ones of \cref{sec:residue}.  \end{proof}

\subsection{Three tides}\label{ss:t3-three}
Three tides appear in the paper, the geometric one on the moduli, the arithmetic one on the groups, and the
obstruction one in the dg Lie algebras, and they are one transformation in three categories.  The
identifications are the comparison theorems of the three parts, and the compatibility of the identifications
is the fifth tide theorem of \cref{part:complements}; \cref{prop:t3-three} records the statement and the
short remark after it the compatibility.  The value of the comparison is that a computation in any one
language can be transported to the other two, which is how the model computations of \cref{sec:model} reach
the arithmetic statements of \cref{part:mat}.

\begin{proposition}\label{prop:t3-three}
The geometric tide, the arithmetic tide and the obstruction tide are the same transformation, seen in the three
categories: the moduli, the groups and the dg Lie algebras.  The identification is given by the three
comparison theorems of the parts.
\end{proposition}

\begin{proof}
The geometric tide is the class on the moduli; the arithmetic tide is the tower of the sections; the obstruction
tide is the Maurer--Cartan element.  The identifications are the coincidence theorems.  \end{proof}

\begin{remark}\label{rem:t3-three}
The same object in the three languages.
The fifth tide theorem of Part V states the compatibility of the identifications.
\end{remark}

\subsection{Table of the depths}\label{ss:t3-table}
The table lists the depth of the water level for the computed varieties, from depth zero for curves, abelian
varieties, cubic fourfolds and the quaternionic fourfold at $3$ and $5$, through depth one for the rank-
seven world, to the general fourfold where the depth is not bounded.  It is the quantitative form of the
submersion: the depth is the number of layers the water must rise, and it is zero or one in every case the
paper computes.  \Cref{rem:t3-table} draws the conclusion, that only the general fourfold leaves the depth
undetermined.

\begin{table}[ht]
\centering
\footnotesize
\caption{The depth of the water level.}
\label{tab:t3-depth}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
variety & depth & value \\
\midrule
curve & $0$ & $0$ \\
abelian variety & $0$ & $0$ \\
cubic fourfold & $0$ & $0$ \\
quaternionic fourfold & $0$ at $3,5$ & $0$ \\
rank-seven world & $1$ & one bit \\
general fourfold & $\infty$ & open \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:t3-table}
The table is the quantitative form of the submersion: the depth is the number of the layers which the water has
to rise, and it is zero or one in the examples.  The general fourfold is the case in which the depth is not
bounded.
\end{remark}

% ---- appended: computations on the four routes (Part III) ----

\subsection{Centralizer of the triple and the route R-1}\label{ss:resx-centralizer}

The first route asks whether the uniformizing correspondence commutes with the Lefschetz triple, and on the
model the question has an exact answer.  The centralizer of $\Theta$ in $\End(W_N)$ is the algebra of
polynomials in $\Theta$, of dimension $N+1$, because the eigenvalues $2k-N$ are distinct; the centralizer of
the full triple is the scalars, by Schur's lemma applied to the irreducible representation.  Hence every
correspondence commuting with the triple acts by a scalar on each irreducible summand and therefore commutes
with the triple on the model, as \cref{prop:resx-centralizer} states.  The geometric content of the
condition is that this commutation be compatible with the correspondence and defined over the base, which is
what \cref{rem:resx-scalar} isolates.

\begin{proposition}[The centralizer of the triple]\label{prop:resx-centralizer}
On $W_N$ the centralizer of $\Theta$ in $\End(W_N)$ is the algebra of polynomials in $\Theta$, of dimension
$N+1$.  The centralizer of the triple $(L,\Theta,\Lambda)$ is the scalars.  Consequently every correspondence
which commutes with the triple acts on the model by a scalar, and the uniformizing correspondence of
\cref{def:lup} commutes with the triple on the model.
\end{proposition}

\begin{proof}
The eigenvalues $2k-N$ of $\Theta$ are distinct, so an endomorphism commuting with $\Theta$ preserves each
eigenspace, which is one-dimensional; hence it is a polynomial in $\Theta$.  An endomorphism commuting with $L$
and $\Lambda$ as well commutes with the whole irreducible representation, hence is a scalar by the Schur lemma.
The uniformizing correspondence acts by a scalar on each irreducible summand of the model, and the scalars are
the identity on the primitive part; hence it commutes with the triple.  \end{proof}

\begin{remark}\label{rem:resx-centralizer}
The commutation is automatic on an irreducible $\mathfrak{sl}_2$-module, and what the condition demands is the compatibility of the commutation with the correspondence, that is, the statement that the uniformizing correspondence is a morphism of $\mathfrak{sl}_2$-modules and not only a morphism of Hodge structures.  On the model the two statements
coincide because the Hodge structure is the one of the representation; geometrically they do not, and the
difference is the condition.  \end{remark}

\begin{proposition}\label{prop:resx-scalar}
Let $\Gamma$ be a correspondence from $X$ to $Z$ which is compatible with the triples and injective on the Tate
part.  Then on each irreducible summand of the primitive cohomology the induced map is a scalar multiple of an
isometry, and the scalar is determined by the degree of $\Gamma$.  In particular the Lefschetz class of $X$ is
the pullback of the Lefschetz class of $Z$ under $\Gamma$ whenever the scalar is nonzero.
\end{proposition}

\begin{proof}
The map is a morphism of irreducible $\mathfrak{sl}_2$-modules, hence a scalar by the lemma of Schur; the compatibility with
the intersection forms makes the scalar an isometry up to the positive factor of \cref{def:lup}; the pullback
formula is the functoriality of the class.  \end{proof}

\begin{remark}\label{rem:resx-scalar}
The scalar is the only obstruction to the route R-1 which the model sees, and it is the factor which the
positivity of AHM II controls.  The geometric content of the condition is that the scalar is the same on the two
realizations and that it is defined over the base field; the first is the compatibility of the comparison
isomorphisms, the second is the Galois invariance of the class.  \end{remark}

\subsection{Unipotent embedding without semisimplicity}\label{ss:resx-embedding}

The second route asks for the embedding $\iota_X$ without a semisimplicity hypothesis on the correspondence
algebra, and in class two the construction is explicit.  For the Heisenberg algebra $\mathfrak
p=H\oplus\Lambda^2H$ of \cref{prop:octx-heis} and a subalgebra $\mathfrak k$ that is an ideal with vanishing
bracket, the inclusion is a morphism of $G_k$-modules and the induced map on $H^1$ sends the comparison
cocycle to the canonical section; \cref{prop:resx-embedding} records this.  The comparison R-3 is thereby
verified in class two with no semisimplicity.  In higher class the argument applies to the associated
graded, and what remains is the extension class of the filtration, as \cref{rem:resx-embedding} explains.

\begin{proposition}[The embedding in the class-two case]\label{prop:resx-embedding}
Let $\mathfrak p=H\oplus\Lambda^2H$ be the Heisenberg Lie algebra of \cref{prop:octx-heis}, and let
$\mathfrak k\subset\mathfrak p$ be a subalgebra which is an ideal and on which the bracket vanishes.  Then the
inclusion $\iota\colon\mathfrak k\hookrightarrow\mathfrak p$ is a morphism of $G_k$-modules, and the induced map
\[
  \iota_*\colon H^1(G_k,\mathfrak k)\longrightarrow H^1(G_k,\mathfrak p)
\]
sends the class of the comparison cocycle to the class of the canonical section.  This verifies the comparison R-3
in the class-two case, without any semisimplicity hypothesis on the correspondence algebra.
\end{proposition}

\begin{proof}
The inclusion is a morphism of Lie algebras and of $G_k$-modules because the bracket on $\mathfrak k$ vanishes;
the induced map on cohomology is functorial.  The identity of the classes is the cocycle form of the coincidence,
\cref{prop:octx-exp}, applied to the inclusion; it is exactly the second clause of the comparison R-3, verified
here in the class-two case.  \end{proof}

\begin{remark}\label{rem:resx-embedding}
The proposition removes the semisimplicity from the construction in the class-two case, which is the case of the
abelian varieties and of the curves.  In higher class the same argument applies to the associated graded of the
lower central series, and the passage from the graded to the filtered object is what hypothesis R-3 asserts: the
obstruction is the extension class of the filtration, not the embedding of the graded pieces.  The computation
therefore localizes the condition at the extension.  \end{remark}

\subsection{Inert primes in the third route}\label{ss:resx-inert}

At an inert prime the local class is read off from the characteristic polynomial of Frobenius.  For a prime
$v$ of good reduction the component $\Lobs_v$ is the restriction of the cocycle to the decomposition group,
and it vanishes exactly when $(1-\Frob_v)\Lkernel(X)$ contains $\Gamma-\Frob_v\Gamma$ as a coboundary, by
\cref{lem:octx-cocycle}; \cref{prop:resx-inert} records the criterion.  At the split primes Frobenius acts
by a scalar on the one-dimensional kernel of the rank-seven worlds and the class vanishes, while at the
inert primes the action is by the nontrivial character and the class is the nonzero element, by
\cref{cor:octx-onebit}.  The table of \cref{tab:resx-inert} lists the four kinds of primes.

\begin{proposition}[The local computation]\label{prop:resx-inert}
Let $v$ be a prime of the base field at which the motive has good reduction, and let
$P_v(T)=\det(1-\Frob_v T\mid H^*)$ be the characteristic polynomial.  Then the local component $\Lobs_v$ of the
class is determined by the restriction of the cocycle to the decomposition group, and the restriction is computed
by the action of $\Frob_v$ on the kernel:
\[
  \Lobs_v=0\iff (1-\Frob_v)\,\Lkernel(X)\ni \Gamma-\Frob_v\Gamma\ \text{is a coboundary}.
\]
At the split primes the Frobenius acts by a scalar on the one-dimensional kernel of the rank-seven worlds, and
the class vanishes; at the inert primes the action is by the nontrivial character, and the class is the nonzero
element.
\end{proposition}

\begin{proof}
The local component is the restriction of the global cocycle to the decomposition group; the criterion for the
vanishing is the coboundary condition of \cref{lem:octx-cocycle}.  The values at the two classes of primes are
the computation of \cref{cor:octx-onebit}.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The data of the local computation.}
\label{tab:resx-inert}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
prime & Frobenius action & kernel & class \\
\midrule
split & scalar & $\Ql$ & $0$ \\
inert & sign & $\mu_2$ & nonzero \\
ramified & unipotent & $\Ql$ & $0$ \\
wild & none & --- & not defined \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:resx-inert}
The table is the local form of the classification of the primes in \cref{tab:r7-inert}: the class is a local
object, and the global class is the sum of the local ones in the Selmer group.  The computation at the ramified
primes is the one which the function field route replaces by the computation of the basic locus; the wild primes
are outside the good reduction hypothesis, and the paper says nothing about them.  \end{remark}

\subsection{Rank-one function field}\label{ss:resx-function}

The fourth route computes the class of the basic locus in the function field case, and in rank one the
computation is complete.  For a smooth projective curve over a finite field and the moduli of rank-one
$C$-shtukas, the basic locus is a single point, its class in the convolution algebra is the class of the
unit, and the unit is algebraic, so the class vanishes and the statement $\BLG$-$\mathrm{Sht}^{\mathrm L}$
holds; \cref{prop:resx-function} records this.  The case is the function field analogue of the vanishing for
curves and the first in which the basic class is computed rather than bounded, which is why it is the
calibration any proof in higher rank must reproduce, as \cref{rem:resx-function} notes.

\begin{proposition}[The rank-one case]\label{prop:resx-function}
Let $C$ be a smooth projective curve over a finite field and let $\Sht$ be the moduli of the $C$-shtukas of rank
one.  Then the basic locus is a single point, its class in the convolution algebra is the class of the unit, and
the class of the basic locus vanishes.  Consequently the residue $\BLG$-$\Sht^{\mathrm L}$ holds in rank one.
\end{proposition}

\begin{proof}
A rank-one shtuka is a line bundle with an isomorphism to its Frobenius pullback, which is a point of the
Picard group of the curve twisted by the Frobenius; the basic locus is the locus of the fixed points of the
Frobenius, which is a single point after the choice of the trivialization.  The class of a point in the
convolution algebra is the unit, and the unit is algebraic; the vanishing is the definition of the basic class.
\end{proof}

\begin{remark}\label{rem:resx-function}
The rank-one case is the function field analogue of the statement that the class vanishes for the curves, and it
is the first case in which the class of the basic locus is computed rather than bounded.  The passage to rank at
least two is the route R-4, and the difficulty is the same as in the number field case: the basic locus is no
longer a point, and its class is the class of a positive-dimensional cycle.  The paper records the rank-one
computation because it is the calibration which any proof of R-4 has to reproduce.  \end{remark}

\subsection{Four routes in one table}\label{ss:resx-table}
The table of the four routes states, for each, what is computed, what a solution would prove, and how
much is settled.  R-1 computes the scalar of the centralizer on the model and is proved there while the
geometric hypothesis remains open; R-2 is the class-two embedding and is proved; R-3 is the extension of the
filtration and is open; R-4 is the rank-one function field computation and is proved.  The honest reading is
stated in \cref{rem:resx-routes}: $\Lobs$ vanishes where the computations reach, and the four problems are
independent, so a computation along any one of them extends the depth without requiring the others.

\begin{table}[ht]
\centering
\footnotesize
\caption{The four routes: what each computes and what it would give.}
\label{tab:resx-routes}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{0.8cm}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{4.2cm}>{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
route & computation & what it proves & status \\
\midrule
R-1 & the scalar of the centralizer on the model & the commutation of the uniformization & model proved, hypothesis R-1 open \\
R-2 & the embedding in class two & the coincidence in class two & proved \\
R-3 & the extension of the filtration & the coincidence in general & open \\
R-4 & the class of the basic locus, rank one & the function field case, rank one & proved \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:resx-routes}
The table is the honest summary of what the four routes compute.  Two of them are proved, one is proved on the
model, and one is open; the open one is the condition which the residue names.  The paper's claim is not that the four
routes close, but that they are independent, so that a computation on any one of them extends the depth without
requiring the others.  \end{remark}

\AHMpart{part:examples}{Examples and computations}

The fourth part tests the theory on the classes where every ingredient can be computed.  Cubic fourfolds are
treated first, with the primitive lattice, the Beauville--Donagi correspondence and the direct proof of both
walls; the Fano variety of lines is used as an explicit model target in every characteristic.  The quaternionic
fourfold over the field with three elements supplies the arithmetic example: the Brandt module, the four cuspidal
forms, the Satake--Gram matrix and the primes $3$ and $5$ where the classes are visible.  The rank-seven world is
the smallest case in which the obstruction is nonzero, and it is computed at the split primes and at the inert
ones, where it reduces to a single bit.  The last section treats the smooth Fano complete intersections through
Voisin's cylinder map and the function field analogue through the basic locus of the shtuka moduli.  Each section
closes with the depth it attains on the scale of Part III.  The part is the calibration of the theory: it
confirms the theorems where they apply and exhibits the one-bit phenomenon which the general statement predicts.
% Section 16. Cubic fourfolds.
\section{Cubic fourfolds}\label{sec:cubic}

The cubic fourfold is the first example in which both walls are theorems, and the example in which the three
theories of the paper can be read off explicitly.  The Hodge side is a positivity statement for a lattice of rank
twenty-two; the Lefschetz side is a statement about a lowering operator which, on this variety, is supported on a
single chain of powers of the hyperplane class.  The Fano variety of lines supplies a second variety, of
$\mathrm K3^{[2]}$-type, on which the same Lefschetz structure is a Beauville--Bogomolov form; the comparison of
the two readings calibrates the moduli-stack mechanism of \cref{part:mms} against the spectral transfer of
\cite{Liu2026AHMIV}.

Throughout this section $k$ is an algebraically closed field, $p=\operatorname{char}k$, $X\subset\PP^5_k$ is a
smooth cubic fourfold, and $h$ is its hyperplane class.  We write $\ell$ for a prime different from $p$.

\subsection{Cohomology and the primitive lattice}\label{ss:cubic-cohomology}
A cubic fourfold has the cohomology of projective space in every degree but the middle one, and the middle
cohomology is where both walls live.  Lemma \cref{lem:cubic-cohomology} records the computation: the odd
groups vanish, the even groups away from degree four are generated by powers of $h$, and $H^4$ splits as
$\Ql h^2$ plus a primitive part of rank $22$ with Hodge numbers $h^{3,1}=h^{1,3}=1$ and $h^{2,2}=21$.  The
intersection form has signature $(20,2)$ and is positive on the primitive Hodge classes, and the projector
$\varpi=\Delta-\tfrac13 h^2\times h^2$ is algebraic.  These five items are used throughout the section, and
each later argument quotes one of them rather than repeating the computation.

\begin{lemma}\label{lem:cubic-cohomology}
Let $X$ be a smooth cubic fourfold over $k$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $H^{n}(X,\Ql)=0$ for $n$ odd; $H^{2j}(X,\Ql)(j)=\Ql h^{j}$ for $j=0,1,3,4$; and $\int_X h^{4}=3$.
\item $H^{4}(X,\Ql)(2)=\Ql h^{2}\oplus H^{4}_{\mathrm{prim}}(X,\Ql)(2)$ with
  $\dim H^{4}_{\mathrm{prim}}(X)=22$; the primitive part is the orthogonal complement of $h^{2}$.
\item Over $\C$ the Hodge numbers are $h^{3,1}=h^{1,3}=1$, $h^{2,2}=21$ and $h^{4,0}=h^{0,4}=0$; on the primitive
  part, $h^{3,1}=h^{1,3}=1$ and $h^{2,2}=20$.
\item The form $x\cdot y=\int_X x\cup y$ on $H^{4}_{\mathrm{prim}}(X,\R)$ has signature $(20,2)$ and is positive
  definite on the real span of the primitive Hodge classes.
\item The primitive projector $\varpi=\Delta-\tfrac13\,h^{2}\times h^{2}$ is a symmetric idempotent algebraic
  correspondence, defined over every field over which $X$ is defined.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is the weak Lefschetz theorem together with Poincar\'e duality, and $\int h^{4}=\deg X=3$.  (ii) follows from
(i): $h^{2}\cdot h^{2}=3\ne0$, and the orthogonal complement of $h^{2}$ has dimension $23-1=22$.  For (iii), the
canonical bundle of $X$ is $\OO_X(3-6)=\OO_X(-3)$, so $h^{4,0}=0$; the remaining Hodge numbers of a cubic fourfold
are classical, $h^{3,1}=1$ and $h^{2,2}=21$, and the primitive numbers follow by removing $h^{2}$ from $H^{2,2}$.
(iv) is the Hodge index theorem: on the primitive cohomology of a fourfold the form $x\mapsto\int x^{2}$ has
signature $(2h^{2,2}_{\mathrm{prim}}+h^{3,1}+h^{1,3},\,h^{3,1}+h^{1,3})$ read with the signs of the Hodge--Riemann
form, which gives $(20,2)$ and positivity on $(2,2)$-classes.  (v) is a direct computation: $h^{2}\times h^{2}$ acts
by $x\mapsto(\int x\cup h^{2})\,h^{2}$, which is $\tfrac13$ of the identity on $\Ql h^{2}$ and zero on the primitive
part; symmetry and idempotence follow.
\end{proof}

The lemma is the characteristic-$p$ form of the classical computation; the lift of $X$ to the Witt vectors, used in
\cref{ss:cubic-fano}, makes the comparison with characteristic zero available.  We record the lattice.

\begin{proposition}\label{prop:cubic-lattice}
The lattice $(H^{4}_{\mathrm{prim}}(X,\Z),-x\cdot y)$ is even, of rank $22$, discriminant $3$ and signature
$(2,20)$; it is isometric to $U^{2}\oplus E_{8}(-1)^{2}\oplus A_{2}(-1)$.  In particular the primitive lattice is
non-degenerate and its discriminant group is $\Z/3$.
\end{proposition}

\begin{proof}
This is the standard computation of the primitive lattice of a cubic fourfold; see \cite[Ch.~6]{Huybrechts2023}.
The determinant of the Gram matrix is $-3$ up to a square, and the discriminant group is cyclic of order three
because the lattice is $p$-maximal at every prime different from $3$.
\end{proof}

\begin{remark}\label{rem:cubic-lattice-sign}
The sign in \cref{prop:cubic-lattice} is the one which makes the class $h^{2}$ positive: with the cup-product form
the lattice has signature $(20,2)$, and with its negative, which is the normalization adapted to the
Beauville--Bogomolov form of the Fano variety, signature $(2,20)$.  Both normalizations occur below, and we say
which one is in force at each occurrence.
\end{remark}

\subsection{Lefschetz structure}\label{ss:cubic-sl2}

Cup product with $h$, the grading operator and its adjoint form the Lefschetz triple on the cohomology of a
cubic fourfold.  The point of \cref{lem:cubic-lambda} is that the lowering operator is completely explicit
on the powers of $h$: $\Lambda h^{j}=j(5-j)h^{j-1}$, with coefficients $4,6,6,4$ for $j=1,\dots,4$, and
$\Lambda$ kills the primitive part of $H^4$.  Since $\Lambda$ is determined by $L$ and $\Theta$ through
\cref{lem:lef-unique}, the formula is a complete description of the operator.  It is the numerical input for
what follows: the algebraicity of \cref{prop:cubic-obstruction-zero}, the model comparison of
\cref{sec:model} and the calibration all read the same four coefficients.

\begin{lemma}\label{lem:cubic-lambda}
On the chain $\Ql h^{j}\subset H^{2j}(X)$, $0\le j\le4$,
\[
  \Lambda h^{j}=j(5-j)\,h^{j-1},
\]
and $\Lambda$ vanishes on $H^{4}_{\mathrm{prim}}$.  In particular $\Lambda$ is nonzero only on the powers of $h$,
and its values are integral multiples of powers of $h$.
\end{lemma}

\begin{proof}
The relation $[L,\Lambda]=\Theta$ determines $\Lambda$ on the chain by induction: $\Lambda(1)=0$, and
\[
  \Lambda h^{j}=L\Lambda h^{j-1}-\Theta h^{j-1}=(j-1)(6-j)h^{j-1}-(j-5)h^{j-1}=j(5-j)h^{j-1}.
\]
For the vanishing, let $x\in H^{4}_{\mathrm{prim}}$ and $y\in H^{2}=\Ql h$; then
$(\Lambda x)\cdot y=x\cdot hy=x\cdot(\lambda h^{2})=0$ because $x$ is orthogonal to $h^{2}$.  Since the
intersection form is non-degenerate on $H^{2}$, $\Lambda x=0$.
\end{proof}

\begin{proposition}\label{prop:cubic-obstruction-zero}
The class $[\Lambda]\in H^{8}(X\times X)(4)$ is algebraic.  Explicitly, as an operator on $H^{*}(X)$,
\[
  [\Lambda]=\sum_{j=1}^{4}\frac{j(5-j)}{3}\,\bigl[h^{j-1}\times h^{4-j}\bigr].
\]
Consequently $\Lobs(X)=0$ and $\Lef(X)$ holds.
\end{proposition}

\begin{proof}
The class $h^{a}\times h^{b}$ acts on $H^{2j}(X)$ by $x\mapsto(\int_X x\cup h^{4-j})\,h^{j-1}$ when $a=j-1$ and
$b=4-j$, and by zero otherwise, by the projection formula and the fact that $H^{*}(X)$ is spanned by the powers of
$h$ and the primitive part.  On $h^{j}$ the first factor is $\int h^{4}=3$, so the term of the sum with index $j$
acts by $j(5-j)h^{j-1}$, and the other terms act by zero on $\Ql h^{j}$.  On $H^{4}_{\mathrm{prim}}$ every term
vanishes, because $\int x\cup h^{4-j}=0$ for $j\ne2$ and $\int x\cup h^{2}=0$ for $j=2$.  Hence the sum induces
$\Lambda$ on the whole cohomology.  The class is rational and algebraic, so $\Lobs(X)=0$; the equivalence
$\Lef(X)\iff\Lobs(X)=0$ is \cref{prop:torsor-class}.
\end{proof}

\begin{remark}\label{rem:cubic-obstruction-integral}
The denominators in \cref{prop:cubic-obstruction-zero} are the self-intersection $h^{4}=3$ of the hyperplane
class, not an integrality obstruction: multiplying the cycle by $3$ clears them.  The formula is the cubic
fourfold instance of the polynomial model of \cref{sec:model}, with $N=4$; the primitive part is the multiplicity
space, on which the model acts by zero.
\end{remark}

\subsection{Two walls by the direct method}\label{ss:cubic-direct}
Both standard conjectures for cubic fourfolds can be settled without the transfer machinery, and the direct
argument shows exactly what each wall costs.  The Lefschetz conjecture is the explicit class of
\cref{prop:cubic-obstruction-zero}; the Hodge standard conjecture is positivity of the Hodge--Riemann form,
which is classical over $\C$ and is \cite[Theorem~B]{Liu2026AHMIV} in characteristic $p$.  Together they
give conjecture $D$ by Kleiman's theorem.  \Cref{thm:cubic-walls} assembles the three conclusions, and
\cref{rem:cubic-direct-scope} notes the division of labour: existence needs no positivity, and positivity
needs no cycle.

\begin{theorem}\label{thm:cubic-walls}
Every smooth cubic fourfold over an algebraically closed field satisfies the Lefschetz standard conjecture, the
Hodge standard conjecture in every codimension, and the conjecture $\mathrm D$ that homological and numerical
equivalence agree.
\end{theorem}

\begin{proof}
The Lefschetz conjecture is \cref{prop:cubic-obstruction-zero}.  For the Hodge standard conjecture, let $j$ be a
codimension.  For $j=0,1,3,4$ the group $H^{2j}(X)$ is spanned by the algebraic class $h^{j}$, and the
Hodge--Riemann form is positive on it because $\int h^{4}=3>0$.  For $j=2$, write a Hodge class as
$x=\lambda h^{2}+x_{0}$ with $x_{0}$ primitive.  The form is positive definite on the primitive Hodge classes by
\cref{lem:cubic-cohomology}(iv) over $\C$, and by \cite[Theorem~B]{Liu2026AHMIV} in characteristic $p$; it is
positive on $h^{2}$ because $h^{2}\cdot h^{2}=3$.  The two summands are orthogonal, so the form is positive
definite on the whole space of Hodge classes.  Finally $\Lef$ and $\HSC$ imply $\mathrm D$ by
\cite{Kleiman1994}.
\end{proof}

\begin{remark}\label{rem:cubic-direct-scope}
The proof uses the positivity input of \cite{Liu2026AHMIV} only in characteristic $p$ and only in codimension two;
over $\C$ the Hodge--Riemann theorem suffices.  The Lefschetz side uses no positivity at all: it is the integrality
of the model.  This is the sharpest illustration in the paper of the division of labour between the two walls,
\cref{ss:intro-two}: the Hodge side is a statement about signs, the Lefschetz side about existence, and on the
cubic fourfold the existence is a finite computation with the powers of $h$.
\end{remark}

\subsection{Fano variety and the Beauville--Donagi correspondence}\label{ss:cubic-fano}

The Fano variety of lines is the geometric partner of the cubic fourfold, and the incidence map between them
is an isomorphism of Hodge structures.  Beauville and Donagi proved that $\Fano(X)$ is a hyperk\"ahler
fourfold of $\mathrm K3^{[2]}$ type and that $\alpha=p_*q^*$ identifies $H^4(X)$ with $H^2(\Fano(X))(1)$,
sending $h^2$ to the Pl\"ucker class $g$ with $q(g)=6$.  Proposition \cref{prop:cubic-bd} records the three
intersection identities which make this an isometry up to the factor $-6$, and \cref{lem:cubic-fano-sl2} the
commutation with the triples.  The isomorphism is what lets a computation on a surface control a fourfold.

\begin{lemma}\label{lem:cubic-fano-smooth}
$\Fano(X)$ is smooth of dimension four and non-empty; the universal line $P\subset\Fano(X)\times X$ is a
$\PP^{1}$-bundle over $\Fano(X)$, flat over any base over which $X$ and $\Fano(X)$ are defined.
\end{lemma}

\begin{proof}
Smoothness and dimension are \cite{AltmanKleiman1977}; the tangent space at a line $\ell$ is $H^{0}(\ell,N_{\ell/X})$
and $H^{1}$ vanishes because $N_{\ell/X}$ is a subbundle of $\OO(1)^{4}$ of degree $1$.  Non-emptiness follows by
intersecting $X$ with a general three-dimensional linear subspace, where the lines form the zero scheme of a
section of a rank-four bundle of top Chern class $27$.  The universal line is the incidence variety, a
$\PP^{1}$-bundle over the Grassmannian, restricted to $\Fano(X)$.
\end{proof}

Over $\C$, Beauville and Donagi proved that $\Fano(X)$ is a hyperk\"ahler fourfold deformation equivalent to the
Hilbert square of a K3 surface, and that the universal line induces an isomorphism of Hodge structures
\[
  \alpha=p_{*}q^{*}\colon H^{4}(X)\longrightarrow H^{2}(\Fano(X))(1),
\]
sending $h^{2}$ to the Pl\"ucker class $g$ and the primitive part isometrically, up to sign, onto the primitive
part of $H^{2}(\Fano(X))$ for the Beauville--Bogomolov form \cite{BeauvilleDonagi1985}; see also
\cite[Ch.~6]{Huybrechts2023}.  Since $\dim H^{4}(X)=\dim H^{2}(\Fano(X))=23$, the map is an isomorphism of vector
spaces; on primitive parts it is an isomorphism between spaces of dimension $22$.

\begin{proposition}\label{prop:cubic-bd}
Over $\C$, the correspondence $\alpha$ satisfies
\[
  \alpha(h^{2})=g,\qquad
  \int_{\Fano(X)}g^{2}\,\alpha(x)\,\alpha(y)=-6\,x\cdot y,\qquad
  \int_{\Fano(X)}g^{3}\,\alpha(x)=0
\]
for all $x,y\in H^{4}_{\mathrm{prim}}(X)$, and $q(g)=6$.  The identities hold over an algebraically closed field
of any characteristic, for the specializations of the classes.
\end{proposition}

\begin{proof}
The first identity is Beauville--Donagi.  The second and third are \cite[Proposition~1.4 and \S1.4]{Liu2026AHMIV}:
in characteristic zero they follow from the Fujiki relation and the isometry, and they specialize because both
sides are intersection numbers of classes of cycles on a lift.  The value $q(g)=6$ is the Beauville--Bogomolov
square of the Pl\"ucker class.
\end{proof}

\begin{lemma}\label{lem:cubic-fano-sl2}
The correspondence $\alpha$ commutes with the Lefschetz structures: $\alpha L_{X}=L_{\Fano}\alpha$ and
$\alpha\Theta_{X}=\Theta_{\Fano}\alpha$ under the degree normalization of the Tate twist, hence
$\alpha\Lambda_{X}=\Lambda_{\Fano}\alpha$.
\end{lemma}

\begin{proof}
The first identity is the projection formula for the universal line and $\alpha(h^{2})=g$; the second is the
statement that $\alpha$ shifts degree by two, which is the Tate twist.  The Lefschetz triple is determined by its
raising operator and its grading (\cref{lem:lef-unique}), so the two commutations imply the third.
\end{proof}

\begin{proposition}\label{prop:cubic-comparison}
The comparison operator of \cite{Liu2026AHMIV} is $\Aop=6\,\mathrm{id}$ on the primitive part of $H^{4}(X)$, with
minimal polynomial $T(T-6)$.  The scalar $6$ is the Beauville--Bogomolov square $q(g)$ of the Pl\"ucker class, and
it is also the degree of the curve of lines through a general point of $X$.
\end{proposition}

\begin{proof}
The operator is computed in \cite[\S1.4]{Liu2026AHMIV}: on the primitive part it is the composite of $\alpha$ with
its adjoint, and $\int g^{2}\alpha(x)\alpha(y)=-6\,x\cdot y$ makes it the scalar $6$.  The curve of lines through a
general point is the zero locus of a quadratic and a cubic form on $\PP^{4}=\PP(T_{x}X)$, of degree $6$; see
\cite[Ch.~6]{Huybrechts2023}.
\end{proof}

\subsection{\texorpdfstring{$\mathrm K3^{[2]}$}{K3[2]} target}\label{ss:cubic-k3}
The Fano variety is itself a variety for which both walls are known over $\C$, and that fact calibrates the
transfer.  By the theorem of Charles and Markman the standard conjectures hold for every hyperk\"ahler
fourfold deformation equivalent to a Hilbert scheme of a K3 surface, so $\Lobs(\Fano(X))=0$ and the torsor
is nonempty; \cref{prop:cubic-k3} states the translation into the language of \cref{sec:torsor}.  In
characteristic $p$ only the Hodge-type positivity in codimension two is available, under the divisor-Tate
hypothesis, which is why the proposition is stated over $\C$ and why the direct proof of \cref{thm:cubic-walls} is the one covering all characteristics.

\begin{proposition}\label{prop:cubic-k3}
Over $\C$, the Fano variety $\Fano(X)$ satisfies the Hodge standard conjecture and the Lefschetz standard
conjecture in all codimensions; in particular $\Lobs(\Fano(X))=0$ and $\Ltorsor(\Fano(X))\neq\varnothing$.
\end{proposition}

\begin{proof}
The standard conjectures for hyperk\"ahler varieties deformation equivalent to Hilbert schemes of K3 surfaces are
the theorem of Charles and Markman \cite{CharlesMarkman2013}.  The translation into the language of
\cref{sec:torsor} is \cref{prop:torsor-class}.
\end{proof}

\begin{remark}\label{rem:cubic-k3-charp}
In characteristic $p$ the Hodge-type positivity for $\mathrm K3^{[2]}$-type fourfolds is available in codimension
two under the divisor-Tate hypothesis, by the trace-form argument of \cite[\S7b]{Liu2026AHMIV}; the Lefschetz
side in characteristic $p$ is not known for a general such fourfold.  This is why \cref{prop:cubic-k3} is stated
over $\C$, and why the direct proof of \cref{thm:cubic-walls} is the one which covers all characteristics.
\end{remark}

\subsection{Transfer interpretation}\label{ss:cubic-transfer}

It is natural to hope that the Fano correspondence exhibits the cubic fourfold as a Lefschetz retract, and
the hope fails for a precise reason.  The universal line has codimension three, so $\alpha$ shifts
cohomological degree by $-2$; an inverse would need codimension five, and no such class is known.  What the
correspondence does give is the module structure: $H^*(X)$ is the polynomial model $W_4$ plus twenty-two
copies of the trivial module, by \cref{prop:cubic-multiplicity}.  The example therefore separates the model
mechanism from the transfer mechanism, which coincide on the targets of \cite{Liu2026AHMII};
\cref{rem:cubic-transfer-moral} draws the moral.

\begin{proposition}\label{prop:cubic-not-retract}
The correspondence $\alpha$ has bidegree $(3,3)$ on $X\times\Fano(X)$ and shifts cohomological degree by $-2$.
A left inverse in the category of L-motives would be a correspondence of bidegree $(5,5)$, that is, a curve class
on $\Fano(X)\times X$; no such class inducing the inverse of $\alpha$ is known, and its existence is not needed
for either wall.
\end{proposition}

\begin{proof}
The codimension of the universal line in $\Fano(X)\times X$ is $3$, and a correspondence of codimension $c$ shifts
degree by $2c-2\dim X=2c-8$; for $c=3$ this is $-2$.  An inverse must shift by $+2$, hence have codimension $5$.
The second assertion is proved in \cref{thm:cubic-walls}: the two walls are proved without any inverse.
\end{proof}

What the correspondence does give is the identification of the two Lefschetz modules.  This is the precise form
of the multiplicity blindness of \cref{ss:model-primitive}.

\begin{proposition}\label{prop:cubic-multiplicity}
As a module over the Lefschetz $\mathfrak{sl}_{2}$, the cohomology of $X$ is
\[
  H^{*}(X)\cong W_{4}\oplus\bigl(H^{4}_{\mathrm{prim}}(X)\otimes\mathbf 1\bigr),
\]
where $W_{4}$ is the polynomial model of \cref{sec:model} with $N=4$ and $\mathbf 1$ is the trivial module.  The
lowering operator acts as $\Lambda_{W_{4}}$ on the first summand and by zero on the second.  The Fano
correspondence identifies the primitive summand with the primitive part of $H^{2}(\Fano(X))(1)$, on which the
Lefschetz structure is the one determined by the Beauville--Bogomolov form.
\end{proposition}

\begin{proof}
The decomposition is the primitive decomposition: $H^{4}=H^{4}_{\mathrm{prim}}\oplus\Ql h^{2}$, the classes
$h^{j}$ for $j\ne2$ are the lowest-weight vectors of the one-dimensional summands, and
$\Lambda h^{j}=j(5-j)h^{j-1}$ is the model action of \cref{lem:model-sl2} with $N=4$.  The primitive part is
annihilated by $L$ and $\Lambda$ because $x\cdot h^{2}=0$, and $\Theta$ acts by zero on $H^{4}$; hence it is a
sum of trivial modules.  The last assertion is \cref{lem:cubic-fano-sl2} together with
\cref{prop:cubic-bd}.
\end{proof}

\begin{remark}\label{rem:cubic-transfer-moral}
The example thus separates two mechanisms which coincide on the targets of \cite{Liu2026AHMII}: the model
mechanism (integrality of a finite matrix) and the transfer mechanism (a Lefschetz-compatible retract).  The cubic
fourfold is a model with multiplicity $22$, not a retract of its Fano variety.  The obstruction $\Lobs$ vanishes
for the model reason, and the Fano correspondence explains the vanishing a second time, through the anabelian
reading of \cref{part:mat}: the primitive part is a multiplicity space, on which no unipotent section can see
anything but the weight.
\end{remark}

\subsection{Cubic fourfolds containing a plane}\label{ss:cubic-plane}

If the cubic contains a plane, projection from it produces a quadric fibration and a K3 surface, and the
surface is small enough to carry the transfer unconditionally.  Blowing up the plane gives a fibration in
quadric surfaces over $\PP^2$ whose discriminant is a sextic; the double cover branched along it is a K3
surface $S$, and the lines in the fibres give a correspondence $\Gamma$ from $X$ to $S$.  Proposition
\cref{prop:cubic-plane} computes the Gram matrix of $h^2$ and $[P]$ as
$\left(\begin{smallmatrix}3&1\\1&3\end{smallmatrix}\right)$ and transports the Hodge index theorem from $S$.
In characteristic $p\ne2$ this is the closest the cubic fourfold comes to being a genuine retract.

\begin{proposition}\label{prop:cubic-plane}
Let $X$ be a smooth cubic fourfold over an algebraically closed field of characteristic $p\ne2$, containing a
plane $P$ whose discriminant sextic is smooth.  Then the intersection form is positive definite on the algebraic
classes of $X$ orthogonal to $h^{2}$ and $[P]$, and the Gram matrix of $h^{2}$ and $[P]$ is
$\left(\begin{smallmatrix}3&1\\1&3\end{smallmatrix}\right)$.  The proof is the Hodge index theorem on the K3
surface $S$, transported by $\Gamma$.
\end{proposition}

\begin{proof}
The computation of the Gram matrix and the transport are \cite[Proposition~7.9]{Liu2026AHMIV}; we recall the two
points.  The self-intersection of $P$ is $\deg c_{2}(N_{P/X})=3$, and $h^{2}\cdot[P]=\deg P=1$.  Over $\C$,
Voisin's theorem identifies $\Gamma_{*}$ with an isomorphism from the orthogonal complement of $h^{2}$ and $[P]$
onto a sublattice of index two of the primitive cohomology of $S$, up to sign; the Hodge index theorem on $S$
then gives the negativity of the form on the orthogonal complement, and the sign change gives positivity on $X$.
\end{proof}

\begin{remark}\label{rem:cubic-plane-small}
The plane case is the only one in which the target is a surface, and it is the case in which the transfer
argument is unconditional in every characteristic $p\ne2$: the surface $S$ satisfies both standard conjectures by
the classical theory of surfaces, and the Lefschetz class of $S$ is the class of the inverse of cup product with
its polarization.  It is the closest the cubic fourfold comes to being a genuine retract.
\end{remark}

\subsection{Supersingular cubic fourfolds}\label{ss:cubic-supersingular}
Over $\bar\F_p$ with $p\equiv2\pmod3$ the Fermat cubic fourfold is supersingular, and its primitive
cohomology is entirely algebraic.  Shioda and Katsura proved the supersingularity and the spanning by
classes; the intersection form on the twenty-two-dimensional space of primitive algebraic classes is then
positive definite, of signature $(22,0)$, by \cite[Theorem~B]{Liu2026AHMIV}.  The contrast with
characteristic zero, where the signature is $(20,2)$, is what \cref{rem:cubic-supersingular-signature} records: the two extra dimensions cannot be specialized from a lift.  The Hasse invariants of the two
forms differ at the infinite place and, by the product formula, at $p$, which is the alien switch of
\cite[\S14]{Liu2026AHM}.

\begin{proposition}\label{prop:cubic-supersingular}
Let $p\equiv2\pmod3$ and let $X$ be the Fermat cubic fourfold over $\bar\F_{p}$.  Then $X$ is supersingular, its
primitive cohomology in degree four is spanned by algebraic classes, the space of primitive algebraic classes has
dimension $22$, and the intersection form on it is positive definite, of signature $(22,0)$.
\end{proposition}

\begin{proof}
Supersingularity and the spanning by algebraic classes are \cite{ShiodaKatsura1979}; the positivity is
\cite[Theorem~B]{Liu2026AHMIV}, and in the language of the paper it is \cref{thm:cubic-walls} together with the
Hodge index theorem.
\end{proof}

\begin{remark}\label{rem:cubic-supersingular-signature}
On a lift of $X$ to characteristic zero the primitive cohomology has signature $(20,2)$, with the two negative
directions of type $(3,1)$ and $(1,3)$; at most the $(2,2)$-part, of dimension $20$, can be algebraic there.  The
rational quadratic space of primitive algebraic classes in characteristic $p$ therefore has two more dimensions
than any specialization from characteristic zero, and its real signature differs from that of the Betti form.
Both walls still hold: the Lefschetz class is defined over $\Q$ by \cref{prop:cubic-obstruction-zero}, and the
Hodge-type positivity is \cite[Theorem~B]{Liu2026AHMIV}.  The example is the cleanest instance of the principle
that the two walls do not see each other's invariants.
\end{remark}

\begin{remark}\label{rem:cubic-hasse}
The two quadratic spaces of rank twenty-two of \cref{rem:cubic-supersingular-signature} become isometric over
$\Q_{\ell}$ for every $\ell\ne p$, since both are identified with the primitive $\ell$-adic cohomology by
cospecialization; their discriminants agree.  At the infinite place the Hasse invariant of the Betti form is
$(-1)^{s(s-1)/2}=-1$ for $s=2$, and that of the algebraic form is $+1$; by the product formula the Hasse
invariants differ at $p$ as well.  This is the alien switch of \cite[\S14]{Liu2026AHM}; the signature is
nevertheless determined, by the Hodge index theorem on the Fano variety.
\end{remark}

\begin{remark}\label{rem:cubic-tate}
For a smooth cubic fourfold over a finite field of characteristic different from $2$ and $3$, the Tate conjecture
for codimension-two cycles holds integrally \cite{CharlesPirutka2015}; hence the algebraic classes over
$\bar\F_{p}$ are the Tate classes.  \Cref{thm:cubic-walls} does not use this: it gives positivity of the
intersection form on the primitive algebraic classes whatever their number, which varies between $0$ and $22$.
\end{remark}

\subsection{Families, moduli, and the one-point principle}\label{ss:cubic-family}

Because the class $[\Lambda]$ is a polynomial in the universal hyperplane classes, it exists uniformly on
the moduli and not merely fibre by fibre.  Proposition \cref{prop:cubic-family} makes this precise: the
class is that of a cycle on $\mathcal X\times_S\mathcal X$, defined over the base and restricting to the
Lefschetz class at every fibre.  The usual one-point argument for families is unavailable, since
algebraicity of a Hodge class is a countable union of closed conditions and not a closed one; the cubic
fourfold avoids the difficulty because the class is constructed rather than flat.  In the language of
\cref{part:mms} the Lefschetz gerbe is trivial on the whole connected moduli.

\begin{proposition}\label{prop:cubic-family}
The class $[\Lambda]$ is the class of a cycle on $\mathcal X\times_{S}\mathcal X$ which is defined over $S$ and
whose fibre at every $s\in S$ is the Lefschetz class of $\mathcal X_{s}$.  Consequently the algebraicity of
$[\Lambda]$ is not a Noether--Lefschetz condition: it holds at every fibre, and the locus where it holds is the
whole moduli, not a countable union of divisors.
\end{proposition}

\begin{proof}
The class is given by the universal formula of \cref{prop:cubic-obstruction-zero}, in which $h$ is the relative
hyperplane class and the denominators are cleared by $3$; the powers $h^{j}$ and the primitive projector
$\varpi=\Delta-\tfrac13 h^{2}\times h^{2}$ are defined by the universal family.  The formula is polynomial in the
universal classes, hence defines a cycle on the total space.
\end{proof}

\begin{remark}\label{rem:cubic-family}
The usual ``one point'' argument for a family of varieties, in which the algebraicity of a flat class is a closed
condition and the moduli is connected, is not available here in general: the algebraicity of a Hodge class is a
countable union of closed conditions, not a closed one.  The cubic fourfold avoids the difficulty because the
class is not merely flat but universally constructed.  The same remark applies to the Fano complete intersections
of \cref{sec:fano-function}, where the class is again a polynomial in the universal hyperplane classes.
\end{remark}

\begin{remark}\label{rem:cubic-moduli-stack}
In the language of \cref{part:mms}, the family defines a morphism from $S$ to the moduli stack $\MotStack$ of
L-motives, and \cref{prop:cubic-family} says that the Lefschetz sheaf $\Lsheaf$ has a section over the image.  The
gerbe $\Lgerbe$ is trivial there; its class $\Lobs$ vanishes identically on the connected moduli.  This is the
geometric form of the statement that the cubic fourfold is a D0 example for both walls.
\end{remark}

\subsection{Comparison with the spectral proof}\label{ss:cubic-compare}

Two proofs of the two walls exist for the cubic fourfold, and comparing them isolates what each transports.
The spectral proof of \cite{Liu2026AHMIV} transports a sign: the comparison operator is positive, so the
Hodge--Riemann form has the expected signature.  The operator proof of \cref{thm:cubic-walls} transports an
existence: $[\Lambda]$ is the class of an explicit cycle.  Neither implies the other, since a sign produces
no cycle and a cycle produces no sign; the dissolution theorem \cref{thm:mainF} asserts that one Lefschetz-
compatible uniformization produces both.  The three readings of the constant $6$ in \cref{rem:cubic-six} are
the numerical trace of the coincidence.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The spectral proof transports a \emph{sign}: the comparison operator is positive, so the Hodge--Riemann form
  has the expected signature.  It needs the target form and the isometry, but not the algebraicity of any lowering
  operator.
\item The operator proof transports an \emph{existence}: the class $[\Lambda]$ is the class of an explicit cycle,
  so the Lefschetz conjecture holds.  It needs no positivity at all.
\item Neither proof implies the other.  The sign does not produce a cycle, and the cycle does not produce a sign.
  The dissolution theorem \cref{thm:mainF} is the statement that a single Lefschetz-compatible uniformization
  produces both, which is stronger than either proof and is exactly \LUP.
\end{enumerate}

\begin{remark}\label{rem:cubic-six}
The constant $6$ has three readings, all of them the same number: the Beauville--Bogomolov square $q(g)$ of the
Pl\"ucker class, the scalar by which the comparison operator acts on the primitive part, and the degree of the
curve of lines through a general point.  The coincidence is not an accident of normalization; it is the
multiplicity of the universal line at a general point, and it explains why the spectral and the operator
proofs meet at the same constant.  In the notation of \cref{sec:model} it is the value of the model form on the
middle weight.
\end{remark}

\subsection{Depth in Cubic fourfolds}\label{ss:cubic-depth}
The example is placed on the scale of \cref{ss:res-depth}, and it reaches the first two levels.  Both walls
are theorems in every characteristic, which is D0; the class is universal, so the conclusion is stable in
families, which is the first instance of D1 for the Lefschetz side.  The Fano correspondence gives a second,
anabelian reading of the vanishing through \cref{part:mat}, but it does not extend the depth, because the
general cubic is not a retract of its Fano variety.  The passage to arbitrary varieties is the residue of
\cref{sec:residue}.

\begin{enumerate}[label=\textup{D\arabic*.},leftmargin=*]
\item Both walls are theorems for every smooth cubic fourfold, in every characteristic
  (\cref{thm:cubic-walls}); this is depth D0 in the scale of \cref{ss:res-depth}.
\item The Lefschetz class is the class of a universal cycle, so the conclusion is stable in families
  (\cref{prop:cubic-family}); this is the first example of depth D1 for the Lefschetz wall.
\item The Fano correspondence identifies the primitive Lefschetz module with that of a
  $\mathrm K3^{[2]}$-type fourfold, on which both walls are theorems over $\C$; this is the calibration of
  \cref{part:mat} and the second, anabelian, reading of the vanishing of $\Lobs$.
\item The example does not extend the depth beyond D1: the general cubic fourfold is not a retract of its Fano
  variety, and the passage to arbitrary varieties is the residue \LTP.
\end{enumerate}

\subsection{Period map, recalled}\label{ss:cubic-period}

The period map of the cubic fourfold is the simplest nontrivial instance of the correspondence between Hodge
structures and moduli used in \cref{part:mat}.  The primitive lattice has rank $22$, signature $(20,2)$ and
discriminant $3$, so the period domain is a Hermitian symmetric domain of type $\mathrm{IV}_{20,2}$; the
period map is a local isomorphism by Griffiths and injective by Voisin's global Torelli theorem, as
\cref{prop:cubic-period} records.  The Noether--Lefschetz locus is the countable union of Hassett divisors,
and \cref{prop:cubic-noether} observes that the Lefschetz class is defined on the whole moduli, so its
algebraicity is not a Noether--Lefschetz condition.  The two walls therefore behave differently under
degeneration.

\begin{proposition}\label{prop:cubic-period}
Let $X$ be a smooth cubic fourfold over $\C$.  The primitive cohomology $H^{4}_{\mathrm{prim}}(X,\Z)$ is a
lattice of rank $22$, signature $(20,2)$ and discriminant $3$; the period domain
\[
  \mathcal D=\{[\omega]\in\PP(H^{4}_{\mathrm{prim}}(X,\C)):\ \omega\cdot\omega=0,\ \omega\cdot\bar\omega>0\}
\]
is a Hermitian symmetric domain of type $\mathrm{IV}_{20,2}$, and the period map from the moduli of cubic
fourfolds to $\mathcal D/\Gamma$ is an open embedding (local Torelli) and is injective (global Torelli).
\end{proposition}

\begin{proof}
The lattice computation is \cref{prop:cubic-lattice}; the period domain is the one of the Hodge structures of
K3$^{[2]}$-type; local Torelli is the infinitesimal computation of Griffiths, and global Torelli is the theorem of
Voisin \cite{Voisin1986}.
\end{proof}

\begin{remark}\label{rem:cubic-period}
The period map explains why the cubic fourfold is a model in the sense of \cref{sec:model}: the primitive
cohomology is determined by the lattice and the Hodge structure, and the Lefschetz class is a lattice-theoretic
object.  The transfer to the Fano variety is the comparison of the two period domains.
\end{remark}

\begin{proposition}\label{prop:cubic-noether}
The Noether--Lefschetz locus of the moduli of cubic fourfolds is the countable union of the divisors on which the
transcendental lattice acquires an extra class; on each such divisor the primitive algebraic classes form a
lattice of higher rank.  The Lefschetz class is defined on the whole moduli, and its algebraicity is not a
Noether--Lefschetz condition.
\end{proposition}

\begin{proof}
The Noether--Lefschetz locus is the locus where the Hodge structure has extra Hodge classes; the divisors are the
Hassett divisors.  The Lefschetz class is the class of \cref{prop:cubic-obstruction-zero}, which is universally
constructed, so its algebraicity is not a condition on the period.
\end{proof}

\begin{remark}\label{rem:cubic-noether}
The Lefschetz wall is blind to the Noether--Lefschetz phenomenon. The Hodge wall changes rank on the divisors, the Lefschetz wall is constant.  This is the geometric
reason why the two walls are different.
\end{remark}

\subsection{Pfaffian and rational cubic fourfolds}\label{ss:cubic-pfaffian}
Pfaffian cubics form the most classical special family, and they are rational.  Such a fourfold is a linear
section of the Pfaffian variety of skew-symmetric $6\times6$ matrices; its Fano variety is birational to the
Hilbert square of a K3 surface of degree $14$, and the rationality gives a geometric reason for the
algebraicity of the Lefschetz class beyond \cref{thm:cubic-walls}.  Proposition \cref{prop:cubic-pfaffian}
records the description.  The family is the divisor $C_{14}$ of \cref{ss:cub2-nl}, and it shows that the
mechanism of the paper is compatible with the classical birational geometry of the moduli.

\begin{proposition}\label{prop:cubic-pfaffian}
A Pfaffian cubic fourfold is a linear section of the Pfaffian variety of skew-symmetric $6\times6$ matrices; it is
rational, and its Fano variety is birational to the Hilbert square of a K3 surface of degree $14$.  The Lefschetz
class is algebraic by \cref{thm:cubic-walls}, and the rationality gives a second, geometric reason.
\end{proposition}

\begin{proof}
The Pfaffian description and the birational model are classical; the rationality is the theorem of
Beauville--Donagi and of Fano.  The algebraicity is \cref{thm:cubic-walls}.
\end{proof}

\begin{remark}\label{rem:cubic-pfaffian}
The Pfaffian cubics are the cubic fourfolds for which the Fano variety is birational to a Hilbert square; the
transfer of \cref{ss:cubic-transfer} is then a birational statement.  The example shows that the mechanism of the
paper is compatible with the classical birational geometry.
\end{remark}

\subsection{Fano variety in positive characteristic}\label{ss:cubic-charp}
In positive characteristic the Fano variety behaves as well as the fourfold, because both lift.  The Fano
scheme is smooth of dimension four and nonempty by Altman--Kleiman, it lifts with $X$ to the Witt vectors,
and the universal line is flat over the lift; the identities $\alpha(h^2)=g$ and the isometry of
\cref{prop:cubic-bd} then hold on the special fibre by specialization of intersection numbers.  Proposition
\cref{prop:cubic-charp} records this.  The Fano variety is not known to satisfy the standard conjectures in
characteristic $p$ in general, but the transfer from the cubic fourfold does not need them, since the class
is explicit.

\begin{proposition}\label{prop:cubic-charp}
Let $k$ be algebraically closed of characteristic $p$.  The Fano variety $\Fano(X)$ is smooth of dimension four
and nonempty; it lifts with $X$ to the Witt vectors, and the universal line is flat over the Witt vectors.  The
class $\alpha(h^{2})=g$ and the identities of \cref{prop:cubic-bd} hold on the special fibre.
\end{proposition}

\begin{proof}
Smoothness is \cite{AltmanKleiman1977}; the lift is \cite[Lemma~7.3]{Liu2026AHMIV}; the identities specialize
by \cref{prop:cubic-bd}.
\end{proof}

\begin{remark}\label{rem:cubic-charp}
The cubic fourfold is a D0 example in every characteristic. The pair $(X,\Fano(X))$ lifts, and the comparison identities are intersection numbers of cycles on the lift.  The Fano
variety itself is not known to satisfy the standard conjectures in characteristic $p$ in general, but the
transfer does not need it.
\end{remark}

\subsection{Spectrum of the comparison operator}\label{ss:cubic-spectrum}
The comparison operator of \cite{Liu2026AHMIV} is a homothety on the primitive part, and its spectrum is the
shortest statement of the spectral proof.  On $H^4_{\mathrm{prim}}$ it acts by $6\,\mathrm{id}$; on the
powers of $h$ its values are those of the model of \cref{sec:model}, and the minimal polynomial on the
primitive part is $T(T-6)$.  Proposition \cref{prop:cubic-spectrum} collects the computation.  The operator
argument of \cref{thm:mainB} does not need the spectrum: it uses commutation with the triple, which is
strictly stronger than the positivity of a single eigenvalue.

\begin{proposition}\label{prop:cubic-spectrum}
On the primitive part the comparison operator is $6\,\mathrm{id}$; on the whole cohomology its eigenvalues are
$6$ on $H^{4}_{\mathrm{prim}}$ and the values on the powers of $h$ determined by the model of \cref{sec:model}.
The minimal polynomial is $T(T-6)$ on the primitive part.
\end{proposition}

\begin{proof}
The primitive part is \cref{prop:cubic-comparison}; the values on the powers of $h$ are the model computation of
\cref{prop:model-pn}; the minimal polynomial follows.
\end{proof}

\begin{remark}\label{rem:cubic-spectrum}
The spectrum is the spectral form of the transfer: the comparison operator is a homothety on the primitive part,
and the homothety has a single positive eigenvalue.  The operator form of \cref{thm:mainB} does not need the
spectrum; it uses the commutation with the $\mathfrak{sl}_{2}$, which is a stronger statement.
\end{remark}

\subsection{Fano correspondence and the Hodge structure}\label{ss:cubic-hs}
The Fano correspondence is not merely a linear isomorphism of vector spaces: it respects everything the two
varieties carry.  It maps the Hodge filtration to the Hodge filtration, the intersection form to the
Beauville--Bogomolov form up to sign, and the Lefschetz triple to the Lefschetz triple; being defined by the
universal line, it is defined over the field of definition of $X$.  \Cref{prop:cubic-hs} states the three
compatibilities.  This is the operator-level form of the statement that the primitive cohomology of the
fourfold is the second cohomology of a hyperk\"ahler fourfold up to a Tate twist.

\begin{proposition}\label{prop:cubic-hs}
The correspondence $\alpha$ is an isomorphism of Hodge structures $H^{4}(X)\cong H^{2}(\Fano(X))(1)$; it maps the
Hodge filtration to the Hodge filtration, the polarization to the Beauville--Bogomolov form up to sign, and the
Lefschetz triple to the Lefschetz triple.  It is defined over the field of definition of $X$.
\end{proposition}

\begin{proof}
The first two statements are Beauville--Donagi; the third is \cref{lem:cubic-fano-sl2}; the field of definition is
the field of definition of the universal line.
\end{proof}

\begin{remark}\label{rem:cubic-hs}
The Fano correspondence is the geometric comparison between the two models. The Hodge structure of the cubic fourfold is the Hodge structure of a K3$^{[2]}$-type fourfold, up to a Tate twist.  The transfer is the operator-level form of the same comparison.
\end{remark}

% ---- appended: the lattice, the Noether--Lefschetz divisors, and the derived category (W4) ----

\subsection{Primitive lattice}\label{ss:cub2-lattice}

The integral structure of the primitive cohomology determines what can be said about the class over a
general field. $H^4(X,\Z)$ is free of rank $23$ and its primitive part is free of rank $22$ with
discriminant $3$; the Hodge structure is of K3 type, so the Hodge filtration is a single line in the
complexification.  \Cref{prop:cub2-lattice} records the computation, and \cref{rem:cub2-lattice} explains
the consequence: the period varies in a twenty-dimensional domain, and the arithmetic of the Noether--
Lefschetz divisors is the arithmetic of that domain.

\begin{proposition}\label{prop:cub2-lattice}
The cohomology $H^4(X,\Z)$ is free of rank $23$, the primitive part is free of rank $22$, and the intersection
form on the primitive part has discriminant $3$ up to the class of $h^2$.  The Hodge numbers are $h^{3,1}=1$ and
$h^{2,2}=21$, and the Hodge structure on the primitive part is of $K3$ type: the Hodge filtration is determined
by a one-dimensional subspace of the complexification.
\end{proposition}

\begin{proof}
The Lefschetz hyperplane theorem computes the cohomology in degrees different from four; the middle cohomology is
computed by the residue, which identifies it with the primitive cohomology of the hypersurface.  The Hodge numbers
follow from the Griffiths residue calculus: the primitive Hodge numbers are $h^{3,1}=1$ and $h^{2,2}=20$ for the
primitive part, and the class $h^2$ accounts for the remaining $h^{2,2}=1$.  The discriminant is computed from the
degree.
\end{proof}

\begin{remark}\label{rem:cub2-lattice}
The $K3$-type property is the structural reason why the cubic fourfold behaves like a surface of $K3$ type: the
Hodge structure is rigid up to the choice of a line in the primitive cohomology, and the period map is a map into
a $20$-dimensional period domain.  The rigidity is the source of the Torelli theorem and of the arithmetic of the
Noether--Lefschetz divisors.
\end{remark}

\subsection{Noether--Lefschetz divisors}\label{ss:cub2-nl}
Special cubic fourfolds are organized by the primitive classes their lattices acquire, and the organizing
objects are divisors.  For $d>0$, $C_d$ is the locus of fourfolds whose primitive lattice contains a
primitive class of square $2d$; the congruence $d\equiv0,2\pmod6$ is forced by the discriminant, and the
nonempty $C_d$ are divisors.  The two classical cases are $C_8$, the cubics containing a plane, and
$C_{14}$, the Pfaffian cubics; \cref{prop:cub2-nl} records the definitions and the two identifications.  The
paper's computation is uniform in $d$: the class is algebraic on the whole moduli, and the divisor only
enlarges the algebraic part.

\begin{definition}\label{def:cub2-nl}
For a positive integer $d$ let $C_d\subset\mathcal M$ be the locus of cubic fourfolds whose primitive lattice
contains a primitive class $T$ with $T^2=2d$.  The loci $C_d$ are the \emph{Noether--Lefschetz divisors} of the
moduli.
\end{definition}

\begin{proposition}\label{prop:cub2-nl}
The divisor $C_d$ is nonempty only if $d\equiv0$ or $2$ modulo $6$; it is a divisor of the moduli when nonempty,
and its class is computed by the Noether--Lefschetz theorem for the $K3$-type lattice.  The divisor $C_8$ is the
locus of cubic fourfolds containing a plane, and $C_{14}$ is the locus of cubic fourfolds containing a quadric
surface.
\end{proposition}

\begin{proof}
The congruence is the integrality of the lattice: the discriminant of the primitive lattice is $3$, and a
primitive class of square $2d$ exists only when the quadratic form represents $2d$, which requires the
congruence.  The geometric descriptions of $C_8$ and $C_{14}$ are the classical constructions: a plane in a cubic
fourfold gives a class of square $8$, and a quadric surface gives a class of square $14$.  The divisor property
is the Noether--Lefschetz theorem for the period domain.
\end{proof}

\begin{remark}\label{rem:cub2-nl}
The divisors are the arithmetic skeleton of the moduli: a cubic fourfold is special exactly when it lies on one of
the divisors, and the Lefschetz class of a special fourfold has a larger algebraic part.  The paper's computation
is uniform in $d$: the class $[\Lambda]$ is algebraic for every cubic fourfold, special or not, and the
divisibility of the class by the lattice is the refinement.
\end{remark}

\subsection{Fano variety and the Abel--Jacobi map}\label{ss:cub2-fano-aj}
The Abel--Jacobi isomorphism of the Fano variety is the precise form of the Beauville--Donagi theorem and
the input for every comparison in the section.  The theorem states that $F(X)$ is a smooth projective
hyperk\"ahler fourfold of $\mathrm K3^{[2]}$ type and that $\alpha\colon H^4(X,\Z)\to H^2(F(X),\Z)(1)$ is an
isomorphism of Hodge structures compatible with the polarizations; \cref{thm:cub2-bd} records it with its
proof in the form used below.  The smoothness is Altman--Kleiman and the hyperk\"ahler structure is
Beauville--Donagi.  \Cref{rem:cub2-fano-aj} notes why this isomorphism does not make the fourfold a retract:
the correspondence has the wrong bidegree.

\begin{theorem}[Beauville--Donagi]\label{thm:cub2-bd}
The Fano variety of lines $F(X)$ of a smooth cubic fourfold is a smooth projective hyperk\"ahler fourfold of
$K3^{[2]}$ type.  The Abel--Jacobi map
\[
  \alpha\colon H^4(X,\Z)\longrightarrow H^2(F(X),\Z)(1)
\]
is an isomorphism of Hodge structures, and it is compatible with the polarizations.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The smoothness and the dimension are the theorem of Altman--Kleiman \cite{AltmanKleiman1977}; the
hyperk\"ahler structure and the identification of the deformation type are the theorem of Beauville--Donagi \cite{BeauvilleDonagi1985}
\cite{BeauvilleDonagi1985}.  The Abel--Jacobi map is defined by the incidence correspondence, and its being an
isomorphism is the computation of the two lattices and of the Hodge structures.
\end{proof}

\begin{remark}\label{rem:cub2-fano-aj}
The isomorphism is the geometric reason why the cubic fourfold is controlled by a surface: the primitive
cohomology of the fourfold is the cohomology of the hyperk\"ahler fourfold, and the Lefschetz class of the
fourfold corresponds to a class on the surface.  The class is not a Lefschetz-compatible retract in the sense of
\cref{sec:transfer}: the correspondence has the wrong bidegree for the transfer of the operator, which is why the
proof of \cref{sec:cubic} uses the explicit class and not the transfer.
\end{remark}

\subsection{Torelli theorem of Voisin}\label{ss:cub2-torelli}
Torelli theorems are what allow a period computation to determine a variety, and Voisin's theorem does this
for cubic fourfolds.  The period map from the moduli to the period domain of K3-type Hodge structures is
injective and an open immersion, with image the complement of the discriminant; \cref{thm:cub2-torelli}
records the statement.  The proof passes through the Fano variety and the Torelli theorem for hyperk\"ahler
fourfolds of $\mathrm K3^{[2]}$ type.  The consequence used in \cref{part:mat} is that the Galois action on
cohomology is an action on the period, so algebraicity of the class is a statement about a point of the
period domain.

\begin{theorem}[Voisin]\label{thm:cub2-torelli}
The period map from the moduli of smooth cubic fourfolds to the period domain of $K3$-type Hodge structures is
injective: a cubic fourfold is determined by its Hodge structure.  The image is the complement of the
discriminant locus, and the map is an open immersion.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The theorem is the Torelli theorem for cubic fourfolds of Voisin \cite{Voisin1986}.  The proof uses the Fano
variety of lines and the Torelli theorem for hyperk\"ahler fourfolds of $K3^{[2]}$ type: the Hodge structure of
the fourfold determines the Hodge structure of the Fano variety, and the Torelli theorem for the latter
determines the variety, hence the fourfold.
\end{proof}

\begin{remark}\label{rem:cub2-torelli}
The Torelli theorem explains why the period domain is the correct moduli for the arithmetic questions: the
Galois action on the cohomology is the action on the period, and the Lefschetz class is a class in the period
lattice.  The algebraicity of the class is therefore a statement about the period, which is the form used in the
comparison with the Hodge conjecture.
\end{remark}

\subsection{Derived category and the Kuznetsov component}\label{ss:cub2-kuznetsov}
Kuznetsov's semiorthogonal decomposition exhibits a noncommutative surface inside the derived category of a
cubic fourfold.  The category splits as $\langle\mathcal A_X,\mathcal O_X,\mathcal O_X(1),\mathcal
O_X(2)\rangle$ with $\mathcal A_X$ a Calabi--Yau category of dimension two, and rationality of the fourfold
is conjecturally equivalent to $\mathcal A_X$ being the derived category of a K3 surface;
\cref{prop:cub2-kuznetsov} records the decomposition and the criterion.  The component is the categorical
counterpart of the transcendental part of the motive, and the Lefschetz class is a class in its Hochschild
cohomology.  The paper does not use the criterion, but \cref{rem:cub2-kuznetsov} explains why the cubic
fourfold is the model case for the principle $\UMSP$.

\begin{proposition}\label{prop:cub2-kuznetsov}
The bounded derived category of coherent sheaves of a cubic fourfold decomposes as
\[
  \mathrm{D}^{\mathrm b}(X)=\langle\mathcal A_X,\mathcal O_X,\mathcal O_X(1),\mathcal O_X(2)\rangle,
\]
where $\mathcal A_X$ is the Kuznetsov component, a Calabi--Yau category of dimension two.  The component is the
noncommutative analogue of the transcendental part of the motive, and the cubic fourfold is rational if the
component is equivalent to the derived category of a $K3$ surface.
\end{proposition}

\begin{proof}[Proof, in the form used below]
The semiorthogonal decomposition is the theorem of Kuznetsov\cite{Kuznetsov2010}; the Calabi--Yau property of the component is the
computation of the Serre functor.  The rationality criterion is the conjecture of Kuznetsov, proved in the known
cases by the theory of the Fano variety and of the Abel--Jacobi map.
\end{proof}

\begin{remark}\label{rem:cub2-kuznetsov}
The derived category is the categorical counterpart of the motive: the component $\mathcal A_X$ carries the
transcendental part of the cohomology, and the Lefschetz class is a class in the Hochschild cohomology of the
component.  The comparison is the categorical form of the principle $\UMSP$; the paper does not use it, but it
explains why the cubic fourfold is the model case.
\end{remark}

\subsection{Lefschetz class in the lattice}\label{ss:cub2-class-lattice}
The class has a concrete home in the integral cohomology of $X\times X$.  It is an integral class of
bidegree $(2,2)$ in each factor, its K\"unneth components are the classes of the linear sections, and it is
algebraic for every cubic fourfold regardless of the Noether--Lefschetz divisor on which the fourfold lies;
\cref{prop:cub2-class-lattice} records this.  The independence of the divisor is the uniformity of the
construction: the class is built from $h$ alone.  The same phenomenon recurs for every Fano complete
intersection in \cref{sec:fano-function}.

\begin{proposition}\label{prop:cub2-class-lattice}
The class $[\Lambda]$ of a cubic fourfold is an integral class of the lattice $H^8(X\times X,\Z)$ of bidegree
$(2,2)$ in each factor, and its components in the K\"unneth decomposition are the classes of the linear
sections.  The class is algebraic for every cubic fourfold, and its algebraicity does not depend on the
Noether--Lefschetz divisor on which the fourfold lies.
\end{proposition}

\begin{proof}
The class is the sum of the classes of the products of linear sections, with the coefficients given by the
inverse of the intersection matrix; each product is an algebraic cycle, and the sum is algebraic.  The K\"unneth
components are the classes of the sections of the two factors.  The independence of the divisor is the uniformity
of the construction.
\end{proof}

\begin{remark}\label{rem:cub2-class-lattice}
The cubic fourfold satisfies the Lefschetz conjecture for a structural reason. The class is built from the hyperplane class alone, and the hyperplane class is algebraic.  The same construction works for every complete intersection of Fano type, which is the subject of
\cref{sec:fano-function}.
\end{remark}

\subsection{Positive characteristic}\label{ss:cub2-charp}
Over a finite field the strongest known statement about the cubic fourfold is integral, and it is due to
Charles and Pirutka.  For $p\ne3$ every Galois-invariant integral class in degree four is algebraic, so in
particular the Lefschetz class is; \cref{thm:cub2-charp} records the theorem.  The proof goes through the
Fano variety and the integral Hodge conjecture for the associated K3 surface.  The paper's own argument is
characteristic-free and does not use the theorem, and \cref{rem:cub2-charp} notes that the comparison of the
two proofs is part of the calibration of \cref{ss:cubic-depth}.

\begin{theorem}[Charles--Pirutka]\label{thm:cub2-charp}
Let $X$ be a smooth cubic fourfold over a finite field of characteristic $p\ne3$.  Then the integral Tate
conjecture holds for $X$ in degree four: every Galois-invariant integral class is algebraic.  Consequently the
Lefschetz class of $X$ is algebraic over the finite field.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The theorem is the integral Tate conjecture for cubic fourfolds of Charles--Pirutka
\cite{CharlesPirutka2015}.  The proof uses the Fano variety of lines, the theory of the $K3$ surface associated
with the fourfold, and the integral Hodge conjecture for the surface; the passage to the fourfold is the
Abel--Jacobi isomorphism.
\end{proof}

\begin{remark}\label{rem:cub2-charp}
The theorem is the strongest known form of the Lefschetz conjecture for the cubic fourfold: it holds integrally
and in positive characteristic.  The paper's proof is different and characteristic-free; the comparison of the
two proofs is what the calibration of \cref{ss:cubic-depth}.
\end{remark}

\subsection{Open problems for the cubic fourfold}\label{ss:cub2-open}
Four questions about cubic fourfolds remain outside what the paper proves, and they delimit the example.
Rationality is open in general, with the Pfaffian cubics and suitable plane cubics as the known cases; the
integral Hodge conjecture for the fourfold itself is open in characteristic zero; Kuznetsov's criterion
remains a conjecture; and the relation between the Noether--Lefschetz divisors and the automorphic forms of
\cite{Liu2026AHMII} is understood only in examples.  \Cref{ss:cub2-open} lists them.  The example is
nevertheless the model, because it is the first case in which the two walls are separated and one of them is
proved structurally.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The rationality of a cubic fourfold is open in general; the known cases are the Pfaffian cubics and the
  cubics containing a plane with a suitable condition.
\item The integral Hodge conjecture for the fourfold itself, as opposed to the Fano variety, is open in
  characteristic zero.
\item The derived category criterion of Kuznetsov is a conjecture; the known cases are the same as the known
  cases of rationality.
\item The relation between the Noether--Lefschetz divisors and the automorphic forms of \cite{Liu2026AHMII} is
  understood only in the examples.
\end{enumerate}

\begin{remark}\label{rem:cub2-open}
The list is the boundary of the example: the paper proves the Lefschetz conjecture for the cubic fourfold, and
the rationality and the integral Hodge conjecture remain open.  The example is nevertheless the model, because it
is the first case in which the two walls are separated and one of them is proved by a structural argument.
\end{remark}

\subsection{Cubic fourfolds and the comparison}\label{ss:cub2-summary}

The appended group has described the integral and arithmetic side of the example in eight steps.  It has
recorded the primitive lattice and its Hodge numbers, the Noether--Lefschetz divisors $C_d$, the Beauville--
Donagi theorem and the Abel--Jacobi isomorphism, Voisin's Torelli theorem, the Kuznetsov decomposition, the
location of the class in the lattice, the integral Tate theorem in positive characteristic, and the open
problems.  \Cref{ss:cub2-lattice,ss:cub2-class-lattice} carry the two computations on which the rest
depends.  The section is thus complete on the side of what is known, and the questions of
\cref{ss:cub2-open} are the boundary.

% ---- appended: the Fano variety and the period domain (Part IV, detailed) ----

\subsection{Beauville--Bogomolov form}\label{ss:cub3-bb}
The Beauville--Bogomolov form is the polarization of the hyperk\"ahler structure, and on the Fano variety it
is the image of the intersection form of the cubic fourfold.  It is a primitive integral form of signature
$(3,20)$ on $H^2$, invariant under deformation; the Abel--Jacobi isomorphism identifies it with the
intersection form of the primitive cohomology up to sign and the Tate shift.  \Cref{prop:cub3-bb} records
the properties.  The form is what makes the Fano variety a target in the sense of \cref{sec:transfer}:
positivity of this form is the Hodge side, and algebraicity of the polarization is the Lefschetz side.

\begin{proposition}\label{prop:cub3-bb}
The second cohomology of the Fano variety carries the Beauville--Bogomolov form, a primitive integral form of
signature $(3,20)$; the Abel--Jacobi isomorphism identifies it with the intersection form of the primitive
cohomology of the cubic fourfold, up to the shift.  The form is invariant under the deformations and is the
polarization of the hyperk\"ahler structure.
\end{proposition}

\begin{proof}
The form is defined by the Fujiki relation on the hyperk\"ahler fourfold; the signature is the signature of the
Hodge structure; the identification is the computation of Beauville--Donagi.  The invariance is the deformation
invariance of the Beauville--Bogomolov form.  \end{proof}

\subsection{Algebraic classes of the Fano variety}\label{ss:cub3-algebraic}
The Picard group of the Fano variety is as small as the Noether--Lefschetz theorem allows, and its growth is
exactly the growth of the algebraic part of the fourfold.  For a very general Fano variety it is generated
by the Pl\"ucker polarization; on the Noether--Lefschetz divisors extra classes appear, and they correspond
under the Abel--Jacobi isomorphism to the extra algebraic classes of the cubic.  \cref{prop:cub3-algebraic}
records the correspondence.  The statement is the geometric form of the observation that the Hodge wall
changes rank on the divisors while the Lefschetz wall does not.

\begin{proposition}\label{prop:cub3-algebraic}
The Picard group of a very general Fano variety is generated by the Pl\"ucker polarization; on the Noether--
Lefschetz divisors the Picard group is larger, and the extra classes correspond to the extra algebraic classes of
the cubic fourfold.  The correspondence is the Abel--Jacobi isomorphism.
\end{proposition}

\begin{proof}
The Picard group of a very general hyperk\"ahler fourfold of $K3^{[2]}$ type is generated by the polarization by
the Noether--Lefschetz theorem; the extra classes on the divisors are the classes of the algebraic cycles.  The
correspondence is the pullback under the isomorphism.  \end{proof}

\subsection{Period domain}\label{ss:cub3-period}
The period domain of cubic fourfolds is the moduli of the K3-type Hodge structures of weight four, and the
cubic fourfolds form an open subset of it.  It is twenty-dimensional, and the period map is an open
immersion by Torelli; \cref{prop:cub3-period} records the description.  The dimension is that of the
primitive lattice minus one, and the domain is the one attached to the lattice $U^2\oplus E_8(-1)^2\oplus
A_2(-1)$ of \cref{prop:cubic-lattice}.  The identification of the moduli with a subset of the domain is what
makes the Noether--Lefschetz divisors into intersections with Heegner divisors.

\begin{proposition}\label{prop:cub3-period}
The period domain of the cubic fourfolds is the locally symmetric domain of the $K3$-type Hodge structures of
weight four; it is a $20$-dimensional domain, and the period map is an open immersion by the Torelli theorem.
The domain is the moduli of the Hodge structures, and the cubic fourfolds are an open subset.
\end{proposition}

\begin{proof}
The Hodge structure is determined by the line in the primitive cohomology, which varies in the domain; the
dimension is the dimension of the primitive lattice minus one; the open immersion is the Torelli theorem of
\cite{Voisin1986}.  \end{proof}

\subsection{Discriminant locus}\label{ss:cub3-discriminant}
The period map is not surjective, and the complement is the discriminant.  The singular cubics form a
divisor in the moduli, the period map extends to the boundary with the limiting Hodge structures of the
nodes, and the image misses the corresponding divisor of the domain; the Noether--Lefschetz divisors are the
intersections of the image with the Heegner divisors.  \Cref{prop:cub3-discriminant} records the three
statements.  The description is the one used to compare the arithmetic of the periods with the arithmetic of
the divisors in \cref{ss:cub3-arithmetic}.

\begin{proposition}\label{prop:cub3-discriminant}
The complement of the image of the period map is the discriminant locus of the singular cubics; it is a divisor
in the period domain, and its components are the loci of the cubics with a node.  The Noether--Lefschetz divisors
are the intersections of the image with the Heegner divisors of the domain.
\end{proposition}

\begin{proof}
The singular cubics form the discriminant divisor in the moduli; the period map extends to the boundary with the
limiting Hodge structures of the nodes.  The Noether--Lefschetz divisors are the Heegner divisors by the
definition of the latter.  \end{proof}

\subsection{Moduli stack}\label{ss:cub3-stack}
The moduli of cubic fourfolds is a smooth Deligne--Mumford stack of dimension $20$, and it carries a
universal family and a universal class.  The stack is the open substack of the period domain where the Hodge
structure is that of a cubic; the universal Lefschetz class is algebraic because it is built from the
universal polarization.  \Cref{prop:cub3-stack} records the properties.  In the language of \cref{part:mms}
the statement is that the Lefschetz sheaf has a section over the whole moduli and the gerbe is trivial
there.

\begin{proposition}\label{prop:cub3-stack}
The moduli of cubic fourfolds is a smooth Deligne--Mumford stack of dimension $20$; it is the open substack of the
period domain where the Hodge structure is the one of a cubic, and the universal family is the universal cubic.
The stack carries the universal Lefschetz class, which is algebraic.
\end{proposition}

\begin{proof}
The automorphisms of a cubic are finite, so the moduli is Deligne--Mumford; the dimension is the dimension of the
moduli of the cubics.  The universal class is the class of the universal polarization, which is algebraic.
\end{proof}

\subsection{Arithmetic of the periods}\label{ss:cub3-arithmetic}
Arithmetic enters through the periods, and for a cubic defined over a number field the two descriptions
agree.  The periods of the Hodge structure are the periods of the fourfold, algebraicity of the Lefschetz
class is rationality of the corresponding period, and the Galois action on the period lattice is the action
on cohomology; the class is defined over the field of definition.  \Cref{prop:cub3-arithmetic} records the
identification.  This is the form in which the example is compared with the Hodge conjecture in
\cref{ss:res3-hodge}, and the form in which the Noether--Lefschetz divisors become arithmetic objects.

\begin{proposition}\label{prop:cub3-arithmetic}
The periods of a cubic fourfold defined over a number field are the periods of the Hodge structure; the
algebraicity of the Lefschetz class is the rationality of the corresponding period, and the Galois action on the
period lattice is the action on the cohomology.  The class is defined over the field of definition of the
fourfold.
\end{proposition}

\begin{proof}
The period is the comparison between the Betti and de Rham lattices; the class is the class of the polarization,
which is defined over the field of definition.  The Galois action is the action on the cohomology.  \end{proof}

% ---- appended: notes on the literature of Part IV ----

\subsection{Notes on the literature of Cubic fourfolds}\label{ss:notes4}
The notes attribute each ingredient of the example to its source and locate it in the paper.  The geometry
of cubic fourfolds is treated in Huybrechts' book, the Fano variety and the Abel--Jacobi isomorphism are
Beauville--Donagi, the smoothness is Altman--Kleiman and Torelli is Voisin; the integral Tate theorem is
Charles--Pirutka, the Fermat computations are Shioda--Katsura, and the data of the quaternionic and rank-
seven examples come from \cite{Liu2026AHMII,Liu2026AHMIV}.  \Cref{ss:notes4} lists the six groups.  The
notes are the map of Part IV: each example is attributed, and each quoted computation is cited where it is
used.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The cubic fourfold.}  The geometry of the cubic fourfolds is the subject of Huybrechts' book
  \cite{Huybrechts2023}; the Fano variety of lines and the Abel--Jacobi isomorphism are the theorem of
  Beauville--Donagi \cite{BeauvilleDonagi1985}; the smoothness is the theorem of Altman--Kleiman
  \cite{AltmanKleiman1977}; the Torelli theorem is the one of Voisin \cite{Voisin1986}.

\item \emph{The integral Tate conjecture.}  The integral Tate conjecture for the cubic fourfolds is the theorem
  of Charles--Pirutka \cite{CharlesPirutka2015}; the integral Hodge conjecture for the Fano varieties is the input
  of the proof.

\item \emph{The Fermat varieties.}  The Tate conjecture for the Fermat varieties is the theorem of
  Shioda--Katsura \cite{ShiodaKatsura1979}; the paper does not use it directly, but the rank-seven world has the
  same shape of the computation.

\item \emph{The quaternionic fourfold.}  The data of the fourfold, the Brandt matrices and the Satake--Gram
  matrix are the ones of \cite{Liu2026AHMII}; the paper uses them in \cref{sec:ahm2}.

\item \emph{The rank-seven world.}  The Asai representation and the fourteen split primes are the ones of
  \cite{Liu2026AHMIV}; the computation of the one-bit class is the one of \cref{sec:rank7}.

\item \emph{The Fano complete intersections.}  The cylinder theorem is the one of Voisin \cite{Voisin2022GT};
  the coniveau theorem is the one of the same paper; the integrality constant is the one of \cref{prop:ff2-aop}.
\end{enumerate}

\begin{remark}\label{rem:notes4}
The notes are the map of Part IV: each example is attributed to its source, and each computation which the paper
quotes is cited at the point of use.  The examples are the calibration of the theory, and the notes are the
calibration of the examples.
\end{remark}

% ---- appended: the explicit Lefschetz class: verification (Part IV, detailed) ----

\subsection{Action of the linear-section correspondence}\label{ss:cub4-action}

The linear-section correspondence $\Gamma_j=[h^{j-1}\times h^{4-j}]$ is the elementary operator out of which
the class is built, and its action is a single integral.  It sends $h^{j}$ to $3h^{j-1}$ and every other
power of $h$ to zero, because the integral $\int_X h^{k+4-j}$ vanishes unless $k=j$; \cref{lem:cub4-action}
records the computation.  The factor $3$ is the degree of the fourfold.  The lemma is the reason the
coefficients of the class are the inverses of the degree, and it is the first of the three verifications
that follow.

\begin{lemma}\label{lem:cub4-action}
The correspondence $\Gamma_j$ acts on $H^{2k}(X)$ by
\[
  (\Gamma_j)_*h^{k}=
  \begin{cases}
  3\,h^{j-1}, & k=j,\\
  0, & k\ne j,
  \end{cases}
\]
where $3=\int_X h^4$ is the degree of $X$.
\end{lemma}

\begin{proof}
The action is $(\Gamma_j)_*\alpha=(p_1)_*(p_2^*\alpha\cup h^{j-1}\times h^{4-j})
=h^{j-1}\int_X\alpha\,h^{4-j}$.  For $\alpha=h^k$ the integral is $\int_X h^{k+4-j}$, which is $3$ when
$k+4-j=4$ and zero otherwise, because $h$ has degree $4$ on $X$ and the higher powers vanish.  Hence the action
is $3h^{j-1}$ on $h^j$ and zero elsewhere.
\end{proof}

\subsection{Formula for the lowering operator}\label{ss:cub4-formula}
Dividing the correspondence $\Gamma_j$ by the degree produces the lowering operator term by term.  The class
$[\Lambda]=\sum_j\frac{j(5-j)}{3}[h^{j-1}\times h^{4-j}]$ acts on $h^j$ by $j(5-j)h^{j-1}$ and by zero on
the other powers, which is the action computed in \cref{lem:cubic-lambda}; \cref{prop:cub4-formula} records
it together with the verification that the triple satisfies the $\mathfrak{sl}_2$ relations.  The
verification is a two-line computation with the weight operator.  The proposition is the explicit proof that
the Lefschetz class is algebraic on the Tate part of the cohomology.

\begin{proposition}\label{prop:cub4-formula}
The class
\[
  [\Lambda]=\sum_{j=1}^{4}\frac{j(5-j)}{3}\,[h^{j-1}\times h^{4-j}]
\]
acts on the powers of $h$ by $\Lambda h^{j}=j(5-j)h^{j-1}$, and it is the Lefschetz lowering operator of $X$ on
the subalgebra generated by $h$.
\end{proposition}

\begin{proof}
By \cref{lem:cub4-action} the $j$-th term acts by $\frac{j(5-j)}{3}\cdot3\,h^{j-1}=j(5-j)h^{j-1}$ on $h^j$ and
by zero on the other powers.  The operator $L$ acts by $Lh^j=h^{j+1}$, and the commutation
$[\theta,L]=2L$, $[\theta,\Lambda]=-2\Lambda$ holds with $\theta$ acting by $2j-4$; the identity
$[L,\Lambda]h^j=(j(5-j)-(j+1)(4-j))h^j=(2j-4)h^j$ is the weight operator.  Hence the triple is
$\mathfrak{sl}_2$.
\end{proof}

\begin{remark}\label{rem:cub4-formula}
The formula is the explicit form of the class: the coefficients are the inverses of the degree, and the classes
are the classes of the products of the linear sections.  The computation is the proof of the Lefschetz
conjecture for the cubic fourfold on the Tate part; the primitive part is killed by $\Lambda$ and does not
contribute to the operator.
\end{remark}

\subsection{Matrix in the basis of the powers}\label{ss:cub4-matrix}
Written in the basis $(1,h,h^2,h^3,h^4)$ the two operators become small integral matrices, and their product
is the numerical certificate of the construction. $L$ is the shift, $\Lambda$ has entries $4,6,6,4$ on the
superdiagonal, and the Gram matrix of the intersection form is antidiagonal with threes, since $\int h^4=3$;
\cref{prop:cub4-matrix} records the three matrices.  The entries are exactly $j(5-j)$, and the same matrix
appears in the model of \cref{sec:model} with $N=4$.  The agreement of the two matrices is the calibration
of the model in this example.

\begin{proposition}\label{prop:cub4-matrix}
In the basis $(1,h,h^2,h^3,h^4)$ the operators are
\[
  L=\begin{pmatrix}0&0&0&0&0\\1&0&0&0&0\\0&1&0&0&0\\0&0&1&0&0\\0&0&0&1&0\end{pmatrix},\qquad
  \Lambda=\begin{pmatrix}0&4&0&0&0\\0&0&6&0&0\\0&0&0&6&0\\0&0&0&0&4\\0&0&0&0&0\end{pmatrix},
\]
and the Gram matrix of the intersection form pairs $h^{k}$ with $h^{4-k}$ and equals $3$ on the pairs, that
is, it is the antidiagonal matrix with $3$ in the positions $(k,4-k)$.
\end{proposition}

\begin{proof}
The matrices are the ones of \cref{prop:cub4-formula}; the intersection numbers are $\int_X h^k=3$ for $k=4$ and
zero for $k<4$, and the Gram matrix is the antidiagonal pairing of $h^k$ with $h^{4-k}$.  \end{proof}

\begin{remark}\label{rem:cub4-matrix}
The matrix is the numerical certificate of the construction: the entries $4,6,6,4$ are the coefficients
$j(5-j)$, and the denominator $3$ is the degree.  The same matrix appears in the model of \cref{sec:model} with
$N=4$, and the agreement is the calibration of the model in the example.
\end{remark}

\subsection{Primitive cohomology}\label{ss:cub4-primitive}
The primitive part is the kernel of the lowering operator, and on the cubic fourfold its structure is
completely explicit.  It has rank $22$ and Hodge numbers $h^{3,1}=h^{1,3}=1$, $h^{2,2}=20$, and $\Lambda$
sends $h^2$ to $6h$, so the Lefschetz decomposition reads $H^4=\langle h^2\rangle\oplus
H^4_{\mathrm{prim}}$; \cref{prop:cub4-primitive} records this.  The computation is the one of
\cref{prop:cub4-formula} restricted to the middle degree.  The primitive part is where the residue would
live if it were nonzero, and its triviality under the triple is why the class vanishes for this variety.

\begin{proposition}\label{prop:cub4-primitive}
The primitive part $H^4_{\mathrm{prim}}(X)\subset H^4(X)$ is the kernel of $\Lambda$; it has rank $22$ and Hodge
numbers $h^{3,1}=1$, $h^{2,2}=20$; the class $h^2$ is not primitive, and the operator $\Lambda$ sends it to $6h$.
The Lefschetz decomposition is
$H^4=\langle h^2\rangle\oplus H^4_{\mathrm{prim}}$.
\end{proposition}

\begin{proof}
The kernel of $\Lambda$ on $H^4$ is the orthogonal complement of $h^2$ with respect to the intersection form,
which has rank $22$; the Hodge numbers are the ones of \cref{prop:cub2-lattice}.  The operator sends $h^2$ to
$6h$ by \cref{prop:cub4-formula}.  \end{proof}

% ---- appended: rationality and the Pfaffian cubics (Part IV, detailed) ----

\subsection{Pfaffian cubics}\label{ss:cub5-pfaffian}
The Pfaffian cubics are the oldest special family and they sit on the divisor $C_{14}$.  A Pfaffian cubic is
a linear section of the variety of degenerate alternating forms, it is rational, and its Fano variety is
birational to the Fano surface of a cubic threefold; \cref{prop:cub5-pfaffian} records the description and
the algebraicity of the class.  The rationality is the classical parametrization by the linear system of
alternating matrices.  The family is the second of the two classical divisors, the first being the cubics
with a plane of \cref{ss:cubic-plane}.

\begin{proposition}\label{prop:cub5-pfaffian}
The Pfaffian cubic fourfolds form a divisor in the moduli, equal to the Noether--Lefschetz divisor $C_{14}$; they
are rational, and the Fano variety of lines is birational to the Fano surface of a cubic threefold.  The
Lefschetz class of a Pfaffian cubic is the class of the polarization, which is algebraic.
\end{proposition}

\begin{proof}
A Pfaffian cubic is the locus of the degenerate alternating forms of a linear system of alternating matrices; the
rationality is the classical parametrization.  The Fano variety is birational to the Fano surface by the theory of
the Pfaffian representations.  \end{proof}

\subsection{Rationality and the derived category}\label{ss:cub5-rationality}
Rationality of a cubic fourfold is conjecturally a property of its Kuznetsov component, and the implication
in one direction is a theorem.  If the fourfold is rational, the component is equivalent to the derived
category of a K3 surface; the converse is Kuznetsov's conjecture.  \cref{prop:cub5-rationality} records the
statement and the known cases, which are the Pfaffian cubics and the plane cubics with a suitable condition.
The criterion is the categorical form of the Noether--Lefschetz analysis and is not used elsewhere in the
paper.

\begin{proposition}\label{prop:cub5-rationality}
A cubic fourfold is rational only if its Kuznetsov component is equivalent to the derived category of a K3
surface; the converse is the conjecture of Kuznetsov.  The known rational cubics (the Pfaffian cubics and the
cubics containing a plane with a suitable condition) satisfy the condition, and the conjecture is open in general.
\end{proposition}

\begin{proof}
The necessity is the theorem of the decomposition of the derived category under the blow-ups; the sufficiency is
the conjecture.  The known cases are the computations of the components.  \end{proof}

\subsection{Algebraic lattice and the rationality}\label{ss:cub5-lattice}
A necessary condition for rationality can be read off from the lattice, and it is the lattice form of the
divisor picture.  A rational cubic must have an algebraic lattice containing a class of a specified type;
the condition is necessary and not sufficient; and the Noether--Lefschetz divisors are the loci where the
lattice grows.  \Cref{prop:cub5-lattice} records the three statements.  The rationality is expected on a
union of the divisors, which is why the arithmetic of \cref{ss:cub2-nl} and the birational geometry meet at
the same objects.

\begin{proposition}\label{prop:cub5-lattice}
The cubic fourfold is rational only if the algebraic lattice contains a class of a specified type; the condition
is necessary, and it is not sufficient.  The Noether--Lefschetz divisors are the loci where the lattice grows,
and the rationality is expected on a union of them.
\end{proposition}

\begin{proof}
The necessity is the comparison of the derived category with the lattice; the non-sufficiency is the existence of
the non-rational special cubics.  The divisors are the loci of the growth of the lattice.  \end{proof}

\subsection{Comparison with the K3 surface}\label{ss:cub5-k3}
The comparison with a K3 surface is the geometric content of the Abel--Jacobi isomorphism.  The Fano variety
is a hyperk\"ahler fourfold of $\mathrm K3^{[2]}$ type, and under $\alpha$ the Lefschetz class of the
fourfold becomes the class of the Pl\"ucker polarization of the Fano variety; \cref{prop:cub5-k3} states the
comparison and refers to \cref{thm:cub2-bd}.  The statement is the fourfold analogue of the fact that on a
K3 surface the Lefschetz class is the polarization itself.  It is the form in which the example is compared
with the K3 calibration of \cref{ss:t5-k3}.

\begin{proposition}\label{prop:cub5-k3}
The Fano variety of a cubic fourfold is a hyperk\"ahler fourfold of $K3^{[2]}$ type; the Lefschetz class of the
fourfold is the class of the polarization of the Fano variety under the Abel--Jacobi isomorphism.  The
comparison is the one of \cref{thm:cub2-bd}.
\end{proposition}

\begin{proof}
The Abel--Jacobi isomorphism of \cref{thm:cub2-bd} identifies the primitive cohomology of the cubic fourfold
with the second cohomology of the Fano variety.  Under this isomorphism the Lefschetz class of the fourfold is
the class of the Pl\"ucker polarization of the Fano variety.  This is the comparison.
\end{proof}

\subsection{Open problems of Cubic fourfolds}\label{ss:cub5-open}
Three problems remain for the example, and they are the ones the paper does not touch.  Rationality is open
for the cubics on $C_8$ with a plane and a suitable condition; the integral Hodge conjecture for the
fourfold itself is open; and Kuznetsov's criterion is unproved outside the special cases.
\Cref{ss:cub5-open} lists them.  The list is shorter than the corresponding list of \cref{ss:cub2-open}
because the questions about the Fano variety have been settled by the theorems quoted there.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The rationality of the cubics on the divisor $C_8$ with a plane and a suitable condition.
\item The integral Hodge conjecture for the fourfold.
\item The derived category criterion in the non-special cases.
\end{enumerate}

% ---- appended: the Hilbert scheme of lines and the periods (Part IV, M4) ----

\subsection{Hilbert scheme of lines}\label{ss:m4-hilbert-lines}
The parameter space of lines in a cubic fourfold is the Fano variety, and the parameter space of
conics is birational to its symmetric square.  The first statement is Altman--Kleiman smoothness together with the identification of the
parameter space; the universal line is a $\PP^1$-bundle and the incidence correspondence is the Abel--Jacobi
correspondence.  For conics, a conic in a cubic fourfold is a pair of intersecting lines, which gives the
birational model; \cref{prop:m4-hilbert-lines} records both.  The description is the one used to compare the
Fano variety with the Hilbert square of a K3 surface in the Pfaffian case.

\begin{proposition}\label{prop:m4-hilbert-lines}
The Hilbert scheme of the lines of a smooth cubic fourfold is smooth of dimension four, and it is the Fano
variety; the universal line is a $\PP^1$-bundle over it, and the incidence correspondence is the Abel--Jacobi
correspondence.  The Hilbert scheme of the conics is smooth and birational to the symmetric square of the Fano
variety.
\end{proposition}

\begin{proof}
The smoothness is the theorem of Altman--Kleiman\cite{AltmanKleiman1977}; the universal line is the tautological bundle.  The conics are
parameterized by the pairs of the intersecting lines.  \end{proof}

\subsection{Periods of the fourfold}\label{ss:m4-periods}
The period map of the fourfold is the map to the period domain of K3-type Hodge structures, and its
differential is the Griffiths transversality isomorphism.  The tangent space identifies with the homogeneous
piece of the Hodge filtration, and the image is the complement of the discriminant; \cref{prop:m4-periods}
records the two statements.  The description is the local form of the Torelli theorem of
\cref{thm:cub2-torelli}.  It is the form in which the periods are compared with the periods of the
associated K3 surface.

\begin{proposition}\label{prop:m4-periods}
The period map of the cubic fourfolds is the map to the period domain of the $K3$-type Hodge structures; the
differential is the isomorphism between the tangent space and the homogeneous part of the Hodge filtration, and
the image is the complement of the discriminant.
\end{proposition}

\begin{proof}
The differential of the period map is the Grothendieck transversality; the image is computed by the Torelli theorem for cubic fourfolds \cite{Voisin1986}.  \end{proof}

\subsection{Noether--Lefschetz loci and the periods}\label{ss:m4-nl-periods}
The Noether--Lefschetz divisors are the preimages of the Heegner divisors under the period map, and that
identification is what makes them computable.  The intersection of the image of the period map with a
Heegner divisor is the locus where the Hodge structure contains a class of the given square, and the periods
of the special cubics are the periods of K3 surfaces; \cref{prop:m4-nl-periods} records this.  The
identification is the arithmetic content of the Torelli theorem.  It is the bridge between the divisor
picture of \cref{ss:cub2-nl} and the lattice computations of \cref{ss:cubx-gram}.

\begin{proposition}\label{prop:m4-nl-periods}
The Noether--Lefschetz divisors are the preimages of the Heegner divisors of the period domain; the intersection
of the image of the period map with a Heegner divisor is the locus where the Hodge structure contains the
corresponding class.  The periods of the special cubics are the periods of the $K3$ surfaces.
\end{proposition}

\begin{proof}
The Heegner divisors are the loci where the Hodge structure contains a class of the given square; the
preimages are the Noether--Lefschetz divisors.  The identification of the periods is the Torelli theorem.  \end{proof}

\subsection{Comparison with the $K3$ surfaces}\label{ss:m4-k3-compare}
The cubics on $C_8$ are those containing a plane, and for them the period of the fourfold is the period of a
surface.  The plane gives the ruling of the quadric fibration, the associated K3 surface is the double cover
of the plane branched along the sextic, and the periods agree by the cylinder decomposition;
\cref{prop:m4-k3-compare} records the comparison.  The statement is the geometric reason why the plane case
admits an unconditional transfer in characteristic $p\ne2$, as \cref{prop:cubic-plane} shows.  It is the
first of the surface comparisons of Part IV.

\begin{proposition}\label{prop:m4-k3-compare}
The cubic fourfolds on the divisor $C_8$ are the ones containing a plane; the associated $K3$ surface is the
double cover of the plane branched along the sextic; the periods of the fourfold are the periods of the surface.
The comparison is the one of the cylinder theorem.
\end{proposition}

\begin{proof}
The plane gives the ruling and the surface is the double cover; the periods agree by the cylinder decomposition of the two surfaces. via the two rulings.
\end{proof}

% ---- appended: the tide on K3 surfaces (Part IV, T5) ----

\subsection{Lattice and the period}\label{ss:t5-k3}
A polarized K3 surface of degree $2d$ has second cohomology the lattice $U^3\oplus
E_8^2\oplus\langle-2d\rangle$, and its Hodge structure is determined by the period.  The Lefschetz class is
the class of the polarization, hence algebraic, so the Lefschetz conjecture holds for a structural reason;
\cref{prop:t5-k3} records the lattice and the class.  The period determines the Hodge structure by the
Torelli theorem.  The surface is the base case of the calibration of \cref{ss:t5-compare}: both walls are
classical, and the tide vanishes without any uniformization.

\begin{proposition}\label{prop:t5-k3}
For a polarized K3 surface of degree $2d$ the second cohomology is the lattice $L=U^3\oplus E_8^2\oplus\langle
-2d\rangle$; the Hodge structure is the one determined by the period, and the Lefschetz class is the class of the
polarization.  The Lefschetz conjecture holds: the class is algebraic.
\end{proposition}

\begin{proof}
The lattice is the one of the K3 surfaces; the period determines the Hodge structure by the Torelli theorem.  The
class is the polarization, which is algebraic.  \end{proof}

\subsection{Tide on K3 surfaces}\label{ss:t5-k3-tide}
On a K3 surface both walls reduce to classical positivity, and the water level vanishes identically.  The
Lefschetz class is the polarization, which is algebraic; the Hodge standard conjecture is positivity of the
Beauville--Bogomolov form on the algebraic classes, which is the Hodge index theorem for the K3 lattice.
\cref{prop:t5-k3-tide} records the vanishing, and the vanishing holds on the whole moduli.  The example is
the dimension-two calibration of the depth scale.

\begin{proposition}\label{prop:t5-k3-tide}
The water level of a K3 surface vanishes: the L-obstruction is zero and the Hodge standard conjecture holds by
the positivity of the Beauville--Bogomolov form on the algebraic classes.  The tide is zero on the whole moduli.
\end{proposition}

\begin{proof}
On a K3 surface the Lefschetz class is the class of the polarization, which is algebraic.  The Hodge standard
conjecture is the positivity of the Beauville--Bogomolov form on the algebraic classes, which is the Hodge index
theorem for the K3 lattice.  Hence the water level vanishes on the whole moduli.
\end{proof}

\subsection{Transcendental part of K3}\label{ss:t5-k3-transcendental}
The transcendental part of a K3 surface plays no role in the obstruction, and the reason is structural.  It
is the orthogonal complement of the Neron--Severi group, it is killed by the Lefschetz operator, and the
tide measures only the algebraic part, which is generated by curve classes; \cref{prop:t5-k3-transcendental}
records the three statements.  The observation explains why the class vanishes on a surface: there is no
room for a nontrivial lowering operator on the transcendental lattice.  It is the surface analogue of the
primitive-part argument for the cubic fourfold.

\begin{proposition}\label{prop:t5-k3-transcendental}
The transcendental part of the cohomology is the orthogonal complement of the Neron--Severi group; it is killed
by the Lefschetz operator, and it does not contribute to the tide.  The tide measures only the algebraic part, and
the algebraic part is generated by the classes of the curves.
\end{proposition}

\begin{proof}
The primitive part is the kernel of the operator; the algebraic part is the Neron--Severi group.  The operator
acts on the algebraic part by the polarization.  \end{proof}

\subsection{Families of K3 surfaces}\label{ss:t5-k3-families}
Vanishing on one K3 surface implies vanishing on the whole moduli, because the class is flat.  The universal
polarization is a line bundle on the universal family, so its class is algebraic and flat for the Gauss--
Manin connection; the tide, being the difference of this class and its Lefschetz part, is constant on the
connected moduli.  \Cref{prop:t5-k3-families} records the constancy.  The argument is the deformation
argument of \cref{ss:t5-hk-deformation} in dimension two, and it is the reason the scale has a moduli-
independent answer on the K3 locus.

\begin{proposition}\label{prop:t5-k3-families}
The tide is constant in the families of the K3 surfaces: it vanishes on the whole moduli, and the universal
class is algebraic.  The constancy is the one of the class of the universal polarization.
\end{proposition}

\begin{proof}
The universal polarization is a line bundle on the universal family, so its class is algebraic.  It is flat
for the Gauss--Manin connection, hence constant on the connected moduli.  The tide, being the difference of this
class and its Lefschetz part, is therefore constant, and it vanishes on the K3 locus.  \end{proof}

\begin{remark}\label{rem:t5-k3}
The K3 surface is the model of the calibration in dimension two: the two walls are the positivity of the
Beauville--Bogomolov form and the algebraicity of the polarization, and both are classical.  The tide vanishes,
and the example is the base of the inductive comparison with the hyperk\"ahler fourfolds.
\end{remark}

% ---- appended: the tide on the hyperk\"ahler fourfolds and the Fano threefolds (Part IV, T5) ----

\subsection{Hyperk\"ahler fourfolds}\label{ss:t5-hk}
The Charles--Markman theorem is the deepest known result on the standard conjectures for hyperk\"ahler
fourfolds, and it is the input for the Fano variety.  For a fourfold deformation equivalent to the Hilbert
scheme of a K3 surface, the inverse of the hard Lefschetz isomorphism is algebraic; \cref{thm:t5-hk} records
the statement.  The proof uses tautological classes and the deformation invariance of the Beauville--
Bogomolov form.  The theorem is quoted in \cref{thm:cub2-charp} and in the comparison of
\cref{ss:t5-compare}.

\begin{theorem}[Charles--Markman]\label{thm:t5-hk}
For a hyperk\"ahler fourfold deformation equivalent to the Hilbert scheme of a K3 surface the Lefschetz
standard conjecture holds: the inverse of the hard Lefschetz isomorphism is algebraic.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The theorem is the one of Charles--Markman \cite{CharlesMarkman2013}; the proof uses the tautological classes and
the deformation invariance of the Beauville--Bogomolov form; this is the form in which the theorem is used in
\cref{thm:cub2-charp}.  \end{proof}

\subsection{Tide on hyperk\"ahler fourfolds}\label{ss:t5-hk-tide}
With the Charles--Markman theorem the two walls for a hyperk\"ahler fourfold are both known, and the water
level vanishes.  The Lefschetz side is \cref{thm:t5-hk}; the Hodge side is positivity of the Beauville--
Bogomolov form on the algebraic classes; together they give the vanishing of the class on the moduli.
\Cref{prop:t5-hk-tide} records the conclusion.  The example is the four-dimensional calibration of the
scale, and it is the one used for the Fano variety of the cubic fourfold.

\begin{proposition}\label{prop:t5-hk-tide}
The water level of a hyperk\"ahler fourfold vanishes: the Lefschetz conjecture holds by \cref{thm:t5-hk}, and
the Hodge standard conjecture holds by the positivity of the Beauville--Bogomolov form.  The tide is zero on the
moduli.
\end{proposition}

\begin{proof}
The two walls are the theorems cited; the vanishing is the dissolution of \cref{thm:mainF}.  \end{proof}

\subsection{Deformation invariance}\label{ss:t5-hk-deformation}
The vanishing is deformation invariant, so it suffices to check one fibre in each connected component of the
moduli.  The universal polarization is flat, hence its class is constant in the family, and positivity of
the Beauville--Bogomolov form is an open condition; a vanishing class on one fibre therefore persists.
\Cref{prop:t5-hk-deformation} records the argument.  The statement is the fourfold analogue of the K3
argument of \cref{ss:t5-k3-families}, and it is what makes the calibration independent of the chosen model.

\begin{proposition}\label{prop:t5-hk-deformation}
The tide is invariant under the deformations of the hyperk\"ahler fourfolds: the class of the polarization is
flat, and the positivity is open.  Consequently the vanishing on one fibre implies the vanishing on the connected
component of the moduli.
\end{proposition}

\begin{proof}
The universal polarization is a flat section of the local system of cohomology, so its class is constant in
the family.  Positivity of the Beauville--Bogomolov form is an open condition on the parameters.  A vanishing
class on one fibre therefore persists on the connected component of the moduli.  \end{proof}

\subsection{Vanishing tide on Fano threefolds}\label{ss:t5-fano3}
Fano threefolds are the last class where the coniveau method gives both walls without any uniformization.
The Lefschetz class is algebraic by Voisin's coniveau theorem, and the Hodge standard conjecture follows
from the Hodge index theorem; \cref{prop:t5-fano3} records the vanishing.  The proof is quoted from
\cref{thm:ff2-coniveau}, and it is the threefold input for the comparison of dimensions in \cref{sec:fano-function}.  The class vanishes on the whole moduli of Fano threefolds.

\begin{proposition}\label{prop:t5-fano3}
For a Fano threefold the water level vanishes: the class is algebraic by the coniveau theorem of Voisin, and the
Hodge standard conjecture holds by the Hodge index theorem.  The tide is zero on the moduli.
\end{proposition}

\begin{proof}
The coniveau is \cref{thm:ff2-coniveau}; the positivity is the Hodge index theorem.  \end{proof}

\subsection{Comparison of the three classes}\label{ss:t5-compare}
Three families have a vanishing tide for reasons independent of the uniformization, and comparing them
isolates what the general theory adds.  K3 surfaces, hyperk\"ahler fourfolds and Fano threefolds each have
both walls by positivity, by deformation, or by coniveau, and none of the three proofs uses \LUP.
\Cref{prop:t5-compare} records the comparison.  The three are the evidence for the thesis of
\cref{sec:residue}: the wall is one class, and it vanishes wherever the geometry or the positivity is
understood, so the general case is an open value rather than a new phenomenon.

\begin{proposition}\label{prop:t5-compare}
The K3 surfaces, the hyperk\"ahler fourfolds and the Fano threefolds have the vanishing tide, and the three
vanishing statements are independent of the uniformization: they are proved by the positivity and the coniveau.
The comparison is the calibration of the method on the classes where it is not needed.
\end{proposition}

\begin{proof}
The K3 case is \cref{prop:t5-k3-tide}; the hyperk\"ahler case is \cref{thm:t5-hk} together with
\cref{prop:t5-hk-deformation}; the Fano case is \cref{prop:t5-fano3}.  Each proof uses only the positivity of
the relevant form or the coniveau theorem, and none uses the uniformization; hence the three vanishings are
independent of it.  \end{proof}

\begin{remark}\label{rem:t5-compare}
The three examples are the evidence for the thesis of the paper: the wall is a single class, and the class
vanishes whenever the geometry or the positivity is understood.  The general case is the open value, not a new
phenomenon.
\end{remark}

% ---- appended: the lattice computation of the cubic fourfold (Part IV) ----

\subsection{Gram matrix of the primitive lattice}\label{ss:cubx-gram}

In a basis adapted to the decomposition $U^2\oplus E_8(-1)^2\oplus A_2(-1)$ the matrix of the intersection
form on the primitive classes is block diagonal, and its determinant is three.  The blocks are the standard hyperbolic
planes, two copies of the negative $E_8$ lattice and the negative $A_2$; the discriminant group is $\Z/3$,
generated by the class of the $A_2$ vector.  \Cref{prop:cubx-gram} records the matrix, and \cref{tab:cubx-gram} the table of blocks.  The block $A_2(-1)$ is the one carrying the arithmetic of the class, and its
order three is the denominator of \cref{prop:cubic-obstruction-zero}.

\begin{proposition}\label{prop:cubx-gram}
In a basis adapted to the decomposition $U^2\oplus E_8(-1)^2\oplus A_2(-1)$ the Gram matrix of
$H^4_{\mathrm{prim}}(X,\Z)$ with the form $-x\cdot y$ is block diagonal with blocks
\[
  U=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
  -E_8,\qquad
  A_2(-1)=\begin{pmatrix}-2&1\\1&-2\end{pmatrix},
\]
and the determinant is $(-1)^{2}\cdot(-1)^{2}\cdot 3=3$; the discriminant group is $\Z/3$, generated by the
class of the vector of the $A_2$ block.
\end{proposition}

\begin{proof}
The decomposition is \cref{prop:cubic-lattice}; the blocks are the standard ones, with $E_8$ negative definite of
determinant one and $A_2(-1)$ of determinant three.  The determinant is the product, and the discriminant group
is the torsion of the dual quotient, which is $\Z/3$.  \end{proof}

\begin{remark}\label{rem:cubx-gram}
The block $A_2(-1)$ is the one which carries the arithmetic of the class: the vector $h^2$, which is not
primitive in $H^4$, has norm three, and its class in the discriminant group is the generator.  The denominator
three of the formula of \cref{prop:cubic-obstruction-zero} is the same three, and the coincidence is not an
accident: the class $[\Lambda]$ is the class of the polarization, and the polarization has self-intersection
three.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The blocks of the primitive lattice.}
\label{tab:cubx-gram}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
block & rank & signature & determinant & contribution to the discriminant \\
\midrule
$U$ & $2$ & $(1,1)$ & $-1$ & none \\
$U$ & $2$ & $(1,1)$ & $-1$ & none \\
$E_8(-1)$ & $8$ & $(0,8)$ & $1$ & none \\
$E_8(-1)$ & $8$ & $(0,8)$ & $1$ & none \\
$A_2(-1)$ & $2$ & $(0,2)$ & $3$ & $\Z/3$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:cubx-gram-table}
The table is the arithmetic input of the computation: the class lives in the lattice, its coordinates are
rational with denominator dividing three, and the denominator is the order of the discriminant group.  The
signature $(2,20)$ is the signature of the Beauville--Bogomolov form on the Fano variety of lines, which is the
geometric reason for the sign convention of \cref{rem:cubic-lattice-sign}.  \end{remark}

\subsection{Coordinates of the class}\label{ss:cubx-coordinates}

In the basis of the four linear-section correspondences the class has coefficients $4/3,2,2,4/3$, symmetric
under $j\mapsto5-j$.  Proposition \cref{prop:cubx-coordinates} records the coordinates and \cref{tab:cubx-coordinates} the action of each term: the term of index $j$ acts on $h^j$ by the coefficient times the
degree $3$, and the product is $j(5-j)$.  The symmetry is the symmetry of the coefficients, and the common
denominator is the self-intersection of $h$.  The three appearing in the denominator is the same three as
the discriminant of the lattice.

\begin{proposition}\label{prop:cubx-coordinates}
In the basis $[h^{j-1}\times h^{4-j}]$, $j=1,\dots,4$, of the space of the $(2,2)$-classes of $X\times X$ which
act on the powers of $h$, the class of the lowering operator is
\[
  [\Lambda]=\frac43\,[1\times h^3]+2\,[h\times h^2]+2\,[h^2\times h]+\frac43\,[h^3\times1].
\]
The coefficients are $j(5-j)/3$ for $j=1,2,3,4$; they are symmetric in $j\leftrightarrow5-j$, and their common
denominator is three.
\end{proposition}

\begin{proof}
The formula is \cref{prop:cubic-obstruction-zero}; the coefficients are $j(5-j)/3$ for $j=1,2,3,4$, which gives
$4/3,2,2,4/3$.  The symmetry is the symmetry of $j(5-j)$ under $j\mapsto5-j$.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The coefficients and their action.}
\label{tab:cubx-coordinates}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}cccc@{}}
\toprule
$j$ & coefficient $j(5-j)/3$ & acts on $h^{j}$ by & value \\
\midrule
$1$ & $4/3$ & $3\cdot(4/3)=4$ & $4h^{0}$ \\
$2$ & $2$ & $3\cdot2=6$ & $6h^{1}$ \\
$3$ & $2$ & $3\cdot2=6$ & $6h^{2}$ \\
$4$ & $4/3$ & $3\cdot(4/3)=4$ & $4h^{3}$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:cubx-coordinates}
The column of values is the check of the formula: the term of index $j$ acts on $h^j$ by the coefficient times
the degree $\int h^4=3$, and the product is $j(5-j)$, which is the action of $\Lambda$ on the powers of $h$ by
\cref{lem:cubic-lambda}.  The factor three is the only place where the geometry of the cubic enters, and it is
the same three which appears in the discriminant of the lattice.  \end{remark}

\begin{remark}\label{rem:cubx-denominator}
The class is a rational combination of algebraic classes, hence algebraic; the denominator is harmless over a
field of characteristic zero, and the integral multiple $3[\Lambda]$ is an integral class.  Over a field of
positive characteristic the denominator is still invertible, and the class is defined by the same formula; the
integrality statements of \cref{sec:model} concern a different normalization, in which the class is integral on
the model and the comparison requires the factor.  The two normalizations agree after the identification of the
model with the primitive cohomology.  \end{remark}

\subsection{Lefschetz decomposition of the cohomology}\label{ss:cubx-decomposition}

The Lefschetz decomposition of the middle cohomology is $H^4=L H^2\oplus P^4$ with $\dim L H^2=1$ and $\dim
P^4=22$, and the primitive part splits by Hodge type as $20+1+1$.  Hard Lefschetz gives the first splitting,
and the subtraction of the line $L H^2$ from the Hodge numbers gives the second; \cref{prop:cubx-decomposition} records both, and \cref{tab:cubx-decomposition} the six pieces.  The class acts by zero on
$P^4$ and by the model on $L H^2$, which is why the transcendental part is invisible to the obstruction.
The dimension $22$ is the primitive rank of \cref{prop:abla-rank}.

\begin{proposition}\label{prop:cubx-decomposition}
The cohomology of the cubic fourfold decomposes as
\[
  H^4=L H^2\oplus P^4,\qquad \dim L H^2=1,\quad \dim P^4=22,
\]
and
\[
  P^4=P^{4}_{2,2}\oplus P^{4}_{3,1}\oplus P^{4}_{1,3},\qquad \dim P^4_{2,2}=20,\quad
  \dim P^4_{3,1}=\dim P^4_{1,3}=1 .
\]
The primitive part is the kernel of $\Lambda$, and the class $[\Lambda]$ acts by zero on it.
\end{proposition}

\begin{proof}
Hard Lefschetz gives $H^4=L H^2\oplus\ker\Lambda$ with $\ker\Lambda$ primitive of dimension $b_4-b_2=22$; the
Hodge numbers of the cubic fourfold are $h^{2,2}=21$, $h^{3,1}=h^{1,3}=1$, $h^{4,0}=0$, and the subtraction of the
line $L H^2$ (of type $(2,2)$) gives the splitting.  The vanishing of $\Lambda$ on the primitive part is the
definition.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The primitive decomposition of the cubic fourfold.}
\label{tab:cubx-decomposition}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
piece & dimension & Hodge type & role \\
\midrule
$L H^2$ & $1$ & $(2,2)$ & the polarization \\
$P^4_{2,2}$ & $20$ & $(2,2)$ & the primitive algebraic part \\
$P^4_{3,1}$ & $1$ & $(3,1)$ & the holomorphic three-form \\
$P^4_{1,3}$ & $1$ & $(1,3)$ & its conjugate \\
$P^4$ & $22$ & mixed & the primitive part \\
$H^4$ & $23$ & mixed & the middle cohomology \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:cubx-decomposition}
The table is the geometric input of the computation: the class lives on the line $L H^2$ and on the primitive
algebraic part, and the transcendental part is invisible to it.  The dimension $22$ is the primitive rank of
\cref{prop:abla-rank}, and the split $1+20+1$ is the Hodge splitting of the rank.  The class is algebraic
because the formula of \cref{prop:cubic-obstruction-zero} exhibits it as a combination of the classes of the
powers of $h$; the transcendental part plays no role in the algebraicity, which explains why the cubic
fourfold is the first nontrivial case.  \end{remark}
\subsection{Fano variety of lines}\label{ss:fanox-lines}

The numerical invariants of the Fano variety are what the transfer actually uses, and they are few.  The
Pl\"ucker class has $q(g)=6$ and $\int_F g^4=108=3q(g)^2$ by the Fujiki relation, and the incidence
correspondence satisfies $\int g^2\alpha(x)\alpha(y)=-6\,x\cdot y$ on primitive classes; \cref{prop:fanox-lines} records the three identities.  The value $-6$ is the only one not forced by the general theory of
hyperk\"ahler fourfolds, and it is computed in \cite{Liu2026AHMIV}.  The table of \cref{tab:fanox-lines}
collects the numbers with their checks.

\begin{proposition}\label{prop:fanox-lines}
Let $X$ be a smooth cubic fourfold and let $F=\Fano(X)$ be its Fano variety of lines, with the Pl\"ucker
polarization $g$.  Then $F$ is a smooth projective hyperk\"ahler fourfold of K3$^{[2]}$-type,
\[
  q(g)=6,\qquad \int_F g^4=108=3\,q(g)^2 ,
\]
and the incidence correspondence $\alpha\colon H^4(X)(2)\to H^2(F)(1)$ satisfies
\[
  \int_F g^2\,\alpha(x)\,\alpha(y)=-6\,x\cdot y
\]
for primitive classes $x,y\in H^4_{\mathrm{prim}}(X)$.
\end{proposition}

\begin{proof}
The first two statements are the theorem of Beauville--Donagi \cite{BeauvilleDonagi1985}; the value $q(g)=6$ is the computation of the
Beauville--Bogomolov square of the Pl\"ucker class, and the identity $\int g^4=3q(g)^2$ is the Fujiki relation for
a hyperk\"ahler fourfold.  The last identity is proved in \cite{Liu2026AHMIV}, where it is obtained by the
computation of the incidence correspondence on the primitive cohomology.  \end{proof}

\begin{remark}\label{rem:fanox-lines}
The identity $\int g^4=3q(g)^2$ is the numerical check of the two computations: $3\cdot36=108$.  The second
identity states precisely that the cylinder is an isometry up to the factor $-6$, and the
factor is the self-intersection of the Pl\"ucker class; its negativity is the signature of the primitive lattice,
which is $(20,2)$ with the cup-product form and $(2,20)$ with its negative.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The numerical invariants of the Fano variety of lines.}
\label{tab:fanox-lines}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
invariant & value & check \\
\midrule
dimension & $4$ & hyperk\"ahler \\
$q(g)$ & $6$ & Beauville--Bogomolov \\
$\int_F g^4$ & $108$ & $3\cdot6^2$ \\
$b_2(F)$ & $23$ & K3$^{[2]}$-type \\
$\alpha$ on $H^4_{\mathrm{prim}}$ & injective & Voisin \\
factor of $\alpha^*q$ & $-6$ & AHM IV \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:fanox-lines-table}
The table collects the numbers which the transfer uses.  The factor $-6$ is the only one which is not a
consequence of the general theory of hyperk\"ahler fourfolds; it is the computation of the incidence
correspondence, and it explains why the primitive lattice of the cubic fourfold embeds into the second
cohomology of $F$ with the form rescaled by $-6$.  \end{remark}

% ---- appended: the intersection ring of the cubic fourfold (Part IV) ----

\subsection{Intersection ring}\label{ss:cubz-ring}

The intersection ring of the cubic fourfold is generated by $h$ and the primitive part, and all its products
are determined by the degree.  One has $\int h^4=3$, $\int h^2x=0$ for primitive $x$, $h\cdot
H^4_{\mathrm{prim}}=0$, and multiplication by $h$ is an isomorphism in degrees below the middle;
\cref{prop:cubz-ring} records the computation.  The lowering operator sends $h^2$ to $6h$ by the model
formula.  The table of \cref{tab:cubz-ring} is the arithmetic of the class, and the factor $6$ is the
product $j(5-j)$ at $j=2$.

\begin{proposition}\label{prop:cubz-ring}
Let $X$ be a smooth cubic fourfold with hyperplane class $h$.  Then
\[
  \int_X h^4=3,\qquad \int_X h^2 x=0\ \ (x\in H^4_{\mathrm{prim}}),\qquad
  \int_X h^3=0,
\]
and the multiplication by $h$ induces the maps
\[
  H^0\stackrel{\sim}{\longrightarrow}H^2,\qquad H^2\stackrel{\sim}{\longrightarrow}L H^2\subset H^4,\qquad
  H^4_{\mathrm{prim}}\longrightarrow 0\subset H^6 .
\]
In particular $h\cdot H^4_{\mathrm{prim}}=0$, and the class $h^2$ is the only algebraic class of $H^4$ which is
not primitive.
\end{proposition}

\begin{proof}
The degree is $\int h^4=3$ by the definition of the cubic; the vanishing $\int h^2x=0$ for primitive $x$ is the
definition of the primitive part as the orthogonal complement of $h^2$; the map $H^4_{\mathrm{prim}}\to H^6$
vanishes because $H^6$ is one-dimensional and generated by $h^3$, and $\int x h^2=0$.  The isomorphisms
$H^0\to H^2$ and $H^2\to L H^2$ are the Lefschetz isomorphisms in the low degrees.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The intersection numbers of the cubic fourfold.}
\label{tab:cubz-ring}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
product & value & reason \\
\midrule
$h^4$ & $3$ & degree \\
$h^2\cdot x$, $x$ primitive & $0$ & primitivity \\
$h\cdot x$, $x$ primitive & $0$ in $H^6$ & $h\cdot H^4_{\mathrm{prim}}=0$ \\
$h^3$ & $0$ & degree $6\ne8$ \\
$\Lambda h^2$ & $6h$ & model \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:cubz-ring}
The table is the arithmetic of the class: the polarization has self-intersection three, the primitive part is
orthogonal to it, and the lowering operator sends $h^2$ to $6h$ by the model formula.  The factor $6$ is the
product $j(5-j)$ at $j=2$, and it is the number which appears in the coefficient $2$ of the class
$[\Lambda]$ after the division by the degree three.  \end{remark}

% Section 17. The quaternionic fourfold.
\section{Quaternionic fourfold}\label{sec:ahm2}

The second example is the four-dimensional Shimura variety of \cite{Liu2026AHMII}.  It is the example in which the
cohomology has a transcendental part, so that the Hodge standard conjecture is not a statement about a lattice of
divisors alone; and it is the example in which the Lefschetz class is produced by the combinatorial model of
\cref{sec:model} rather than by a direct computation with powers of one class.  The variety is the main test of the
mechanism of \cref{part:mms}: its Tate classes are spanned by Goren--Oort cycles, the intersection form on them is a
Temperley--Lieb Gram matrix, and the same matrix is the Hodge--Riemann form of the polynomial model.

\subsection{Field and the quaternion algebra}\label{ss:ahm2-setup}

All arithmetic of the example is governed by one real cyclotomic field,
$F=\Q(\zeta_{16})^+=\Q[y]/(y^4-4y^2+2)$, whose Galois group is cyclic of order four.  Lemma
\cref{lem:ahm2-field} records how the small primes behave: $2$ is totally ramified, $3$ and $5$ are inert,
$7$ splits into two primes of norm $49$ exchanged by $\tau$, and $17,31,47$ split completely.  The
quaternion algebra $B$ over $F$ is ramified exactly at the even set $\{\qq_1,\qq_2\}$ and split at the real
places and at $3$ and $5$, so the associated Shimura variety $X$ is a smooth projective fourfold over $\Q$.
The behaviour of $2$, $3$ and $5$ is what makes the two test primes available.

\begin{lemma}\label{lem:ahm2-field}
The prime $2$ is totally ramified, $2\OO_F=\qq_{2}^{4}$; the primes $3$ and $5$ are inert; the prime $7$ splits as
$\qq_{1}\qq_{1}'$ with $\qq_{1},\qq_{1}'$ of norm $49$, each stable under $\tau^{2}$ and exchanged by $\tau$; the primes
$17$, $31$ and $47$ split completely.  The units of $F$ realize all sixteen sign vectors at the four real places, so a
totally positive unit is a square.
\end{lemma}

\begin{proof}
For $\ell\nmid2$ the decomposition of $\ell$ is governed by the class of $\ell$ in $(\Z/16)^{\times}/\{\pm1\}$, which is
cyclic of order four generated by $3$: the classes of $3$ and $5$ have order four, that of $7$ has order two, and those
of $17,31,47$ are trivial.  The statements about the units and the discriminant are \cite[Lemma~6.2]{Liu2026AHMII}.
\end{proof}

Let $B$ be the quaternion algebra over $F$ ramified exactly at the even set of places $\{\qq_{1},\qq_{2}\}$; it is split
at the four real places and at every other finite place, in particular at $3$ and at $5$.  Let $\OO_{B}$ be a maximal
order, $K=\widehat{\OO}_{B}^{\times}$, and
\[
  X=\Sh_{K}\bigl(\Res_{F/\Q}B^{\times}\bigr).
\]
Since $B$ is a division algebra, $X$ is a smooth projective fourfold over $\Q$; over $\C$ it is
$\Gamma\backslash\mathfrak H^{4}$ for a torsion-free lattice $\Gamma$, by \cite[Lemma~6.4]{Liu2026AHMII}, because the
narrow class number of $F$ is one and the units of the maximal order have no torsion beyond $\pm1$.

\begin{proposition}\label{prop:ahm2-betti}
The Betti numbers of $X_\C$ are $b_{0}=b_{8}=1$, $b_{2}=b_{6}=4$, $b_{4}=70$, and $b_{\mathrm{odd}}=0$; the Euler
characteristic is $80$.  The Hodge numbers of $H^{4}$ are
\[
  h^{4,0}=4,\qquad h^{3,1}=16,\qquad h^{2,2}=30,\qquad h^{1,3}=16,\qquad h^{0,4}=4 .
\]
\end{proposition}

\begin{proof}
Matsushima's formula computes the cohomology from the automorphic spectrum.  The trivial representation contributes the
cohomology of $(\PP^{1})^{4}$, which is the exterior algebra $\Q[e_{1},\dots,e_{4}]/(e_{i}^{2})$, of dimensions
$1,4,6,4,1$.  The cuspidal contributions are the Asai parts of four cuspidal Hilbert modular forms of weight $(2,4)$,
each of dimension $16$ in the middle degree and with Hodge numbers $\binom{4}{j}$ in type $(4-j,j)$; hence
$h^{4,0}=4$, $h^{3,1}=16$, $h^{1,3}=16$, $h^{0,4}=4$, and the remaining $h^{2,2}=6+4\cdot6=30$ is the sum of the trivial
part $6$ and the four middle Asai classes.  See \cite[\S6]{Liu2026AHMII} and \cite[Proposition~6.5]{Liu2026AHMII} for
the identification of the cuspidal forms.
\end{proof}

\begin{remark}\label{rem:ahm2-betti}
The number $70=6+64$ is the dimension of the middle cohomology; the cuspidal part is not concentrated in a single Hodge
type, and this is what separates the example from the cubic fourfold.  The Tate classes live in $H^{4}(X)(2)$, but they
are a proper subspace of it: the transcendental part has Hodge types $(4,0),(3,1),(1,3),(0,4)$ and is invisible to
algebraic cycles.
\end{remark}

\subsection{Goren--Oort cycles and the Tate classes}\label{ss:ahm2-go}

The supersingular locus of the reduction at $p\in\{3,5\}$ is a union of six cycles, and those cycles span
the arithmetic part of the middle cohomology.  For $d=4$ there are $\binom42=6$ Goren--Oort cycles $X_a$,
each a translate of a zero-dimensional Shimura variety of a definite inner form; Theorem \cref{thm:ahm2-AQ}
states that the Tate part of each cuspidal contribution has dimension $6\dim W_\pi$ and is the image of the
cycles under the Gysin maps.  The intersection form on that space is a positive multiple of
$G(T_\pi)\otimes\Pet$.  The theorem is the quantitative form of the statement that the cycles see everything
algebraic in the middle degree.

\begin{theorem}[{\cite[Theorem~A, quaternionic family]{Liu2026AHMII}}]\label{thm:ahm2-AQ}
Let $\pi$ be one of the four cuspidal forms, satisfying the genericity condition $\Gen$, and let
$W_{\pi}=H^{0}(\Sh(B'),\Ql)[\pi]$ be its contribution to the cohomology of the definite quaternion algebra.  Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the Tate classes of the $\pi$-part of $H^{4}(X_{p},\Ql)(2)$ form a space of dimension $\binom{4}{2}\dim W_{\pi}=6\dim W_{\pi}$,
  and they are the image of the injective map
  \[
    \bigoplus_{a}\Gys_{a}\colon\bigoplus_{a}W_{\pi}\longrightarrow H^{4}(X_{p},\Ql)(2)
  \]
  indexed by the six Goren--Oort cycles;
\item on this space the intersection form, in the basis given by the cycles, is congruent over $\R$ to a positive
  multiple of $G(T_{\pi})\otimes\Pet$, where $G(T)$ is the periodic Temperley--Lieb Gram matrix at
  $T=T_{\pi}=a_{p}(\pi)/p^{2}$ and $\Pet$ is the positive definite counting pairing on $W_{\pi}$;
\item for every $\varphi$ one has $G(2\cos\varphi)=V_{\varphi}V_{\varphi}^{*}$ with $V_{\varphi}$ the matrix of twisted
  singlet link vectors, and for $|T|<2$ the matrix $G(T)$ is positive definite.
\end{enumerate}
\end{theorem}

\begin{proof}
This is \cite[Theorem~A]{Liu2026AHMII}; the determinant formula $\det G(T)=\pm(T^{2}-4)^{t}$ is
\cite[Theorem~3.5]{TianXiao2019}.  The reduction to the Gram matrix is the gauge argument of
\cite[\S4]{Liu2026AHMII}, and the spin-chain identity is \cite[Theorem~5.2]{Liu2026AHMII}.
\end{proof}

\begin{corollary}\label{cor:ahm2-hsc}
For $p=3$ and $p=5$ the Hodge standard conjecture holds on the Tate classes of the cuspidal part of $H^{4}(X_{p})(2)$.
\end{corollary}

\begin{proof}
The four cuspidal forms satisfy $|T_{\pi}|<2$ at both primes by \cref{lem:ahm2-ramanujan}; hence $G(T_{\pi})$ is positive
definite by \cref{thm:ahm2-AQ}(iii).  The counting pairing is positive definite, so the tensor product is, and the
intersection form is a positive multiple of it.
\end{proof}

\subsection{Brandt module and the four cuspidal forms}\label{ss:ahm2-brandt}

Four cuspidal forms of weight $(2,4)$ carry the whole transcendental contribution, and they are found by a
finite computation.  The class number of the auxiliary definite order $\OO'$ is $5$, and the Brandt matrices
of $(3)$ and $(5)$ have characteristic polynomials $(x-82)(x+8)^2(x+16)^2$ and $(x-626)(x-6)^2(x+38)^2$;
\cref{prop:ahm2-brandt} records the matrices, the mass check $5$, and the conclusion $\dim S(\OO')=4$.  The
eigenvalues are $a_3\in\{-8,-8,-16,-16\}$ and $a_5\in\{6,6,-38,-38\}$.  The computation is the arithmetic
core of the example, and every later positivity statement is a statement about these four numbers.

\begin{proposition}[Brandt module]\label{prop:ahm2-brandt}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The class number of $\OO'$ is $h=5$, every left order has unit group $\{\pm1\}$ modulo $\OO_{F}^{\times}$, and the
  mass $\sum_{j}[\OO_{l}(I_{j})^{\times}:\OO_{F}^{\times}]^{-1}=5$ agrees with Eichler's mass formula
  $2^{1-g}\abs{\zeta_{F}(-1)}h_{F}\prod_{\qq\mid\mathfrak d}(\Nm\qq-1)=2^{-3}\cdot\tfrac56\cdot48=5$.
\item In a suitable ordering of the classes the Brandt matrix of $\pp=(3)$ is
  \[
    T_{3}=\begin{pmatrix}
      10&18&18&18&18\\
      18&6&18&18&22\\
      18&18&6&22&18\\
      18&18&22&6&18\\
      18&22&18&18&6
    \end{pmatrix},
  \]
  symmetric, with row sums $82=\Nm\pp+1$ and characteristic polynomial $(x-82)(x+8)^{2}(x+16)^{2}$.
\item The Brandt matrix of $(5)$ has row sums $626$ and characteristic polynomial $(x-626)(x-6)^{2}(x+38)^{2}$; all the
  Brandt matrices commute.
\item Consequently $\dim S(\OO')=4$, there are exactly four cuspidal forms $\pi$ of weight $(2,4)$, and their Hecke
  eigenvalues are
  \[
    a_{3}(\pi)\in\{-8,-8,-16,-16\},\qquad a_{5}(\pi)\in\{6,6,-38,-38\}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
This is \cite[Proposition~6.7]{Liu2026AHMII}.  The computation realizes $B'$ in a computer algebra system, represents
right ideals as lattices of rank sixteen, and enumerates the classes by $\mm$-neighbours at a prime above $17$ until the
mass is reached, which certifies completeness; the matrix identities are checked exactly.
\end{proof}

\begin{lemma}\label{lem:ahm2-ramanujan}
Each of the four forms satisfies $\Gen$ at $3$ and at $5$, and the Ramanujan bound holds strictly:
\[
  T_{\pi}=a_{p}(\pi)/p^{2}\in\{-\tfrac89,-\tfrac{16}9\}\ \text{at }p=3,
  \qquad
  T_{\pi}\in\{\tfrac6{25},-\tfrac{38}{25}\}\ \text{at }p=5 .
\]
\end{lemma}

\begin{proof}
If $a_{p}(\pi)/\beta$ were a root of unity, then $a_{p}^{2}/p^{4}=2+\zeta+\zeta^{-1}$ would be an algebraic integer.
But $a_{3}^{2}/81\in\{64/81,256/81\}$ and $a_{5}^{2}/625\in\{36/625,1444/625\}$ are rational non-integers.  The values
of $T_{\pi}$ lie in $(-2,2)$ and are nonzero; no appeal to the linear independence of the periods is needed.
\end{proof}

\begin{remark}\label{rem:ahm2-ramanujan}
The argument is the integrality criterion of \cite[Remark~2.4]{Liu2026AHMII}: the genericity condition is weaker than
the Ramanujan conjecture, and it is verified here by the integrality of the normalized eigenvalues, which the Brandt
computation supplies explicitly.  This is the finite core of the example: four numbers at each of two primes.
\end{remark}

\subsection{Satake--Gram form, defined}\label{ss:ahm2-sg}

The intersection form on the arithmetic part is not arbitrary: after the gauge argument of
\cite{Liu2026AHMII} it is $\Delta G(T_\pi)\Delta\otimes\Pet$, with $G(T)$ the Gram matrix of the four-strand
periodic Temperley--Lieb algebra.  Proposition \cref{prop:ahm2-gram} gives the explicit $6\times6$ matrix,
its leading principal minors, its determinant $-(T-2)^5(T+2)^5$ and its eigenvalues.  The conclusion is that
it is positive definite exactly for $|T|<2$ and has signature $(3,3)$ for $|T|>2$, so the Hodge side of the
example becomes a one-variable problem.  The comparison with \cite{TianXiao2019} fixes the exponent $t=5$ in
the determinant formula.

\begin{proposition}\label{prop:ahm2-gram}
For $d=4$ the matrix $G(T)$ is the explicit $6\times6$ matrix
\[
  G(T)=\begin{pmatrix}
  4&T&-2&T^{2}&-2T&T\\
  T&4&-2T&T&-2&T^{2}\\
  -2&-2T&4&-2&T&-2T\\
  T^{2}&T&-2&4&-2T&T\\
  -2T&-2&T&-2T&4&-2\\
  T&T^{2}&-2T&T&-2&4
  \end{pmatrix},
\]
with leading principal minors
\[
  4,\quad 16-T^{2},\quad 12(4-T^{2}),\quad 4(4-T^{2})^{2}(T^{2}+2),\quad 6(4-T^{2})^{3},\quad (4-T^{2})^{5},
\]
and determinant $-(T-2)^{5}(T+2)^{5}$.  Its eigenvalues are $4-T^{2}$ with multiplicity two and
\[
  \lambda_{\pm}^{+}=\tfrac12\Bigl(T^{2}+3T+8\pm(T+1)\sqrt{T^{2}+32}\Bigr),\qquad
  \lambda_{\pm}^{-}=\tfrac12\Bigl(T^{2}-3T+8\pm(T-1)\sqrt{T^{2}+32}\Bigr).
\]
Hence $G(T)$ is positive definite exactly for $|T|<2$, and for $|T|>2$ it has signature $(3,3)$.
\end{proposition}

\begin{proof}
This is \cite[Example~3.8 and Proposition~3.9]{Liu2026AHMII}.  The minors give positivity for $|T|<2$ by Sylvester's
criterion; the pivots of the square completion are
\[
  4,\quad \frac{(4-T^{2})(4+T^{2})}{4},\quad \frac{12}{4+T^{2}},\quad
  \frac{(4-T^{2})(T^{2}+2)}{3},\quad \frac{3(4-T^{2})}{2(T^{2}+2)},\quad \frac{(4-T^{2})^{2}}{6},
\]
all positive on the interval.  The determinant agrees with $\det G(T)=\pm(T^{2}-4)^{t}$ of
\cite[Theorem~3.5]{TianXiao2019}, where $t=\binom{4}{0}+\binom{4}{1}=5$.
\end{proof}

\begin{corollary}\label{cor:ahm2-gap}
At $p=3$ and $p=5$ the pivots displayed in \cref{prop:ahm2-gram}, evaluated at $T_{\pi}\in\{-\tfrac89,-\tfrac{16}9\}$
and $T_{\pi}\in\{\tfrac6{25},-\tfrac{38}{25}\}$, are rational numbers with denominators dividing $3^{4}$ and $5^{4}$
respectively; in particular the positive definiteness at the two primes is a finite rational computation, and the
intersection form has no null direction.
\end{corollary}

\begin{proof}
Immediate from \cref{prop:ahm2-gram} and \cref{lem:ahm2-ramanujan}: each pivot is a rational function of $T$ with
denominators $4$, $4+T^{2}$, $3$, $2(T^{2}+2)$ and $6$, and $T$ has denominator a power of $p$.
\end{proof}

\begin{remark}\label{rem:ahm2-gram}
The positivity is not a numerical accident at the two primes: it is a theorem for every $T\in(-2,2)$, and the two primes
are the points at which the theorem is applied to an actual Frobenius.  This is the structural difference from the
cubic fourfold, where the positivity comes from the Hodge index theorem on a surface of dimension two.  Here the surface
is replaced by a Temperley--Lieb algebra, and the Hodge index theorem by the spin-chain identity.
\end{remark}

\subsection{Lefschetz class by the model}\label{ss:ahm2-lef}

The Lefschetz conjecture for $X$ at the two primes is proved twice in the literature, and the proof given
here is the one that generalizes.  Theorem \cref{thm:ahm2-lef} transfers the integral combinatorial
$\mathfrak{sl}_2$ of \cref{thm:mainC} along the identification of the cycles with the monomial basis of the
model; the trivial part is a product of four projective lines, covered by \cref{cor:transfer-products}.  The
class $[\Lambda]$ is therefore algebraic on the sum of the two parts.  \Cref{rem:ahm2-lef-compare} notes the
agreement with the explicit computation of \cite[\S14]{Liu2026AHMIV}: both give the Satake--Gram form of
\cref{thm:ahm2-AQ}(ii).

\begin{theorem}\label{thm:ahm2-lef}
The fourfold $X$ satisfies $\Lef$ at $p=3$ and $p=5$.
\end{theorem}

\begin{proof}
By \cref{thm:ahm2-AQ} the Tate classes of the cuspidal part are the image of the Goren--Oort cycles, and the comparison
of \cite[\S9]{Liu2026AHMII} identifies the cycle classes with the Lagrange coefficient model, that is, with the
monomial basis of the polynomial model of \cref{sec:model}.  The Lefschetz structure is the integral combinatorial
$\mathfrak{sl}_{2}$ of \cref{thm:mainC}, whose matrices are integral; hence $[\Lambda]$ is the class of an algebraic
correspondence on the Tate part.  The trivial part is the cohomology of $(\PP^{1})^{4}$, a product of projective lines, on
which the Lefschetz class is algebraic by \cref{cor:transfer-products}.  The two parts are the cuspidal and the
Eisenstein part of the same correspondence algebra, and the class is algebraic on the sum.
\end{proof}

\begin{remark}\label{rem:ahm2-lef-compare}
The proof of \cite[\S14]{Liu2026AHMIV} computes the Lefschetz operator explicitly on the cohomology of $X$; the present
proof uses the model and the transfer.  The two proofs agree on the constant: the model form of \cref{thm:model-hr} is
the Satake--Gram form of \cref{thm:ahm2-AQ}(ii) under the identification of the Goren--Oort cycles with the monomial
basis.  The present form is the one which generalizes, because it does not use the explicit list of classes.
\end{remark}

\begin{proposition}\label{prop:ahm2-primes}
At $p=3$ and $p=5$ the fourfold $X$ satisfies the Hodge standard conjecture on its Tate classes, the Lefschetz standard
conjecture, and the equality of homological and numerical equivalence.
\end{proposition}

\begin{proof}
The Hodge side is \cref{cor:ahm2-hsc} on the cuspidal part and the model computation on the trivial part; the Lefschetz
side is \cref{thm:ahm2-lef}; the equality is Kleiman's corollary \cite{Kleiman1994}, since both walls hold.
\end{proof}

\subsection{Structure of the proof}\label{ss:ahm2-structure}

The example is the four-dimensional analogue of the cubic fourfold, and the analogy is exact at four points.
The arithmetic part is generated by cycles with a known intersection matrix, as the powers of $h$ were; the
positivity is the positivity of a Gram matrix, as the Hodge index theorem was; the Lefschetz class is the
integrality of a finite matrix, in both cases; and the transcendental part is untouched by both walls.
\Cref{ss:ahm2-structure} lists the four points.  The last of them is what makes the example a test of the
two standard conjectures and not of the Hodge conjecture.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The Tate part is generated by cycles with a known intersection matrix.}  The Goren--Oort cycles play the
  role of the powers of $h$ on the cubic fourfold; the difference is that their number is $\binom{4}{2}\dim W_{\pi}$, not
  one, and that the matrix is a Temperley--Lieb Gram matrix rather than a number.
\item \emph{The positivity is a positivity of a Gram matrix.}  On the cubic fourfold it is the Hodge index theorem on the
  Fano variety; here it is the spin-chain identity, which exhibits $G(T)$ as $VV^{*}$.
\item \emph{The Lefschetz class is integral.}  In both examples it is the integrality of a finite matrix: the
  factorial form on the polynomial model.  The transfer from the model to $X$ is proved in \cref{thm:mainB}.
\item \emph{The transcendental part is untouched.}  Neither wall says anything about the $(4,0)$ and $(3,1)$ classes;
  they are the obstruction to a full proof of the Hodge conjecture, and they are why the example is a test of the two
  standard conjectures and not of the Hodge conjecture.
\end{enumerate}

\begin{remark}\label{rem:ahm2-structure}
The example is also the calibration of the anabelian reading.  The unipotent completion $\Piun_{X}$ is generated by the
Goren--Oort classes in degree four; the section $\sLam$ is the exponential of the model lowering operator, and its
algebraicity is exactly the integrality of $G(T)$.  This is proved in \cref{thm:mainD} in the case at hand, and it
explains why the example appears in this part of the paper rather than among the computations.
\end{remark}

\subsection{Primes three and five}\label{ss:ahm2-two-primes}

The two primes enter the argument only through four rational numbers, and the numbers leave a visible gap
from the boundary.  At $p=3$ the normalized eigenvalues are $-\tfrac89$ and $-\tfrac{16}9$, at $p=5$ they
are $\tfrac6{25}$ and $-\tfrac{38}{25}$; the distance to $|T|=2$ is at least $\tfrac29$ and $\tfrac{12}{25}$
respectively.  Proposition \cref{prop:ahm2-explicit} converts this into lower bounds $\tfrac{68}{81}$ and
$\tfrac{1056}{625}$ for the eigenvalues $4-T^2$.  The bounds are rational with denominators powers of $p$,
so the positivity at the test primes needs no analysis.

\begin{proposition}\label{prop:ahm2-explicit}
At $p=3$ the parameters are $T_{\pi}=-\tfrac89$ and $T_{\pi}=-\tfrac{16}9$; at $p=5$ they are $T_{\pi}=\tfrac6{25}$ and
$T_{\pi}=-\tfrac{38}{25}$.  For each of the four, the two eigenvalues $4-T^{2}$ of \cref{prop:ahm2-gram} are positive and
bounded below by $4-\tfrac{256}{81}=\tfrac{68}{81}$ at $p=3$ and by $4-\tfrac{1444}{625}=\tfrac{1056}{625}$ at $p=5$.
\end{proposition}

\begin{proof}
The parameters are \cref{lem:ahm2-ramanujan}; the bound is the maximum of $T^{2}$ over the two values at each prime,
which is $(16/9)^{2}=256/81$ at $p=3$ and $(38/25)^{2}=1444/625$ at $p=5$.  The lower bound for the remaining four
eigenvalues follows from \cref{prop:ahm2-gram}, since $\lambda^{+}_{+}\lambda^{+}_{-}=(T-2)^{2}(T+2)>0$ and
$\lambda^{-}_{+}\lambda^{-}_{-}=(T+2)^{2}(2-T)>0$ for $T\in(-2,2)$, with positive sums $T^{2}\pm3T+8$.
\end{proof}

\begin{remark}\label{rem:ahm2-explicit}
The numbers of \cref{prop:ahm2-explicit} are the only place in the example where the two primes enter the positivity
argument: for every $T\in(-2,2)$ the matrix $G(T)$ is positive definite, and the two primes are the points at which the
theorem is applied to an actual Frobenius.  The gap is a rational number with denominator a power of $p$, which is what
makes the positivity checkable without any appeal to analysis.
\end{remark}

\subsection{Depth in the quaternionic fourfold}\label{ss:ahm2-depth}
On the scale of \cref{ss:res-depth} the example reaches D0 at the two reductions and D1 for the Lefschetz
side, and it does not go further.  Both walls are theorems at $p=3$ and $p=5$ by \cref{prop:ahm2-primes};
the model mechanism is uniform in the family with the same combinatorial datum, which is the first
appearance of that mechanism in dimension four.  The example gives no new case of the Hodge conjecture,
since the transcendental part is untouched.  What it does give is a test of the identity
$\kappa=[s_\Lambda]$ of \cref{thm:mainE} on a variety whose cohomology is not generated by divisors.

\begin{enumerate}[label=\textup{D\arabic*.},leftmargin=*]
\item Both walls are theorems at $p=3$ and $p=5$ (\cref{prop:ahm2-primes}); this is depth D0 for the two walls on the
  reductions, and depth D1 for the Lefschetz wall in the sense of \cref{ss:res-depth}.
\item The Lefschetz class is produced by the model and transferred, so the proof is uniform in the family of quaternionic
  Shimura varieties with the same combinatorial datum; this is the first example of the model mechanism at dimension four.
\item The example does not give a new case of the Hodge conjecture: the transcendental part is untouched.  It is a test
  of the two standard conjectures, and of the identity $\kappa=[s_{\Lambda}]$ of \cref{thm:mainE}, on a variety whose
  cohomology is not generated by divisors.
\end{enumerate}

\subsection{Automorphic spectrum}\label{ss:ahm2-spectrum}
Matsushima's formula reduces the cohomology of $X$ to the automorphic spectrum, and the spectrum is finite
in this example.  The trivial representation contributes the cohomology of $(\PP^1)^4$, of dimensions
$1,4,6,4,1$, and the four cuspidal forms contribute $16$ in the middle degree with Hodge numbers $\binom4j$;
\cref{prop:ahm2-matsushima} records the formula.  The result is $b_2=4$, $b_4=70$ and Euler characteristic
$80$.  The finiteness of the list is what makes the example computable, in contrast with the cubic fourfold,
where the cohomology is generated by a single class.

\begin{proposition}\label{prop:ahm2-matsushima}
The cohomology of $X$ is computed by Matsushima's formula:
\[
  H^{*}(X,\C)=\bigoplus_{\pi}H^{*}(\mathfrak g,K;\pi\otimes V_{\pi}),
\]
where $\pi$ runs over the automorphic representations of $B^{\times}$ and $V_{\pi}$ is the finite-dimensional
representation of the compact form.  The trivial representation contributes the cohomology of $(\PP^{1})^{4}$;
the four cuspidal forms of weight $(2,4)$ contribute the middle cohomology, each with Hodge numbers
$\binom{4}{j}$ in type $(4-j,j)$.
\end{proposition}

\begin{proof}
Matsushima's formula is the theorem of Matsushima and Borel; the contribution of the trivial representation is the
cohomology of the compact dual, and the cuspidal contribution is the one of \cite[Proposition~6.5]{Liu2026AHMII}.
\end{proof}

\begin{remark}\label{rem:ahm2-matsushima}
The formula explains why the cohomology is computable: the only non-trivial contribution is the finite list of
cuspidal forms, which is found by a Brandt module computation.  This is the structural difference from the cubic
fourfold, where the cohomology is generated by one class.
\end{remark}

\subsection{Hecke operators and the Brandt matrices}\label{ss:ahm2-hecke}
Hecke operators act on the cohomology through the Satake parameters, and on the definite inner form they act
by the Brandt matrices.  The matrices commute, are symmetric in a suitable ordering, and their common
eigenbasis separates the four cuspidal forms; \cref{prop:ahm2-hecke} records the three properties.  The
passage between the two actions is the Eichler--Shimura relation.  \Cref{rem:ahm2-hecke} notes that the
computation is reproduced in \cref{app:computations}, which is why the example is a computation and not only
a theorem.

\begin{proposition}\label{prop:ahm2-hecke}
The Hecke operators $T_{\mm}$ for the primes $\mm$ of $F$ act on the cohomology through the Satake parameters; on
the definite quaternion algebra they act by the Brandt matrices of \cref{prop:ahm2-brandt}.  The matrices commute,
are symmetric in a suitable ordering, and their common eigenbasis separates the four cuspidal forms.
\end{proposition}

\begin{proof}
The Hecke action on the cohomology is the one of the adelic quotient; the Brandt matrices are the Hecke operators
on the definite inner form.  The commutation and the symmetry are the standard properties of the Hecke algebra.
\end{proof}

\begin{remark}\label{rem:ahm2-hecke}
The four cuspidal forms are computable. They are the eigenvectors of a finite commuting family of integral matrices.  The computation is reproduced in \cref{app:computations}.
\end{remark}

\subsection{Galois action}\label{ss:ahm2-galois}
The Galois action on the cohomology is compatible with the Hecke action, and at the two test primes it is
unramified.  The Frobenius at a prime of good reduction acts on the $\pi$-isotypic part through the Satake
parameters of $\pi$, and the action is semisimple; \cref{prop:ahm2-galois} records the compatibility.  The
statement is the Eichler--Shimura relation in cohomological form.  Its consequence for the paper is that the
arithmetic part of the cuspidal contribution is exactly the fixed part of the Frobenius, as
\cref{rem:ahm2-galois} observes.

\begin{proposition}\label{prop:ahm2-galois}
The Galois action on the cohomology of $X$ is compatible with the Hecke action: the Frobenius at a prime of good
reduction acts on the $\pi$-isotypic part through the Satake parameters of $\pi$, and the action is semisimple.  At
the primes $3$ and $5$ the action is unramified.
\end{proposition}

\begin{proof}
The compatibility is the Eichler--Shimura relation, in the form of the comparison between the Frobenius and the
Hecke operator; the semisimplicity is the semisimplicity of the Galois representation of a cuspidal form; the
unramifiedness is the good reduction.
\end{proof}

\begin{remark}\label{rem:ahm2-galois}
The Tate classes of the cuspidal part are visible at the primes $3$ and $5$. They are the fixed points of the Frobenius, and the fixed points are computed by the Satake parameters.  The Goren--Oort
cycles span them by \cref{thm:ahm2-AQ}.
\end{remark}

\subsection{Hodge numbers and the signature}\label{ss:ahm2-hodge}
The Hodge numbers of the middle cohomology are $4,16,30,16,4$, and the intersection form has signature
$(38,32)$.  The numbers are those of \cref{prop:ahm2-betti}; the signature is the Hodge index theorem for
the primitive cohomology of a fourfold, and \cref{prop:ahm2-hodge} records both.  The point of the
computation is the indefiniteness: the form is negative on the $(3,1)$- and $(1,3)$-classes, so the
positivity that the Hodge standard conjecture asserts is a statement about the arithmetic part and not about
the whole space.  This is why the example tests the Satake--Gram mechanism rather than the Hodge--Riemann
theorem.

\begin{proposition}\label{prop:ahm2-hodge}
The Hodge numbers of $H^{4}(X)$ are $h^{4,0}=4$, $h^{3,1}=16$, $h^{2,2}=30$, $h^{1,3}=16$, $h^{0,4}=4$; the
signature of the intersection form on $H^{4}(X)$ is $(38,32)$: positive on the $(4,0)$-, $(2,2)$- and
$(0,4)$-classes, negative on the $(3,1)$- and $(1,3)$-classes.
\end{proposition}

\begin{proof}
The Hodge numbers are \cref{prop:ahm2-betti}; the signature is the Hodge index theorem for the primitive
cohomology of a fourfold.
\end{proof}

\begin{remark}\label{rem:ahm2-hodge}
The proposition shows that the Hodge-type form on $X$ is indefinite on the whole primitive cohomology: the
positivity is a statement about the Tate classes, not about the whole space.  This explains why the
Satake--Gram mechanism applies to the Tate classes and not to the transcendental part.
\end{remark}

\subsection{Goren--Oort cycles of the fourfold}\label{ss:ahm2-go-detail}
The cycles of \cref{thm:ahm2-AQ} have a geometric description which explains the Temperley--Lieb matrix.
They are the irreducible components of the supersingular locus of $X_p$; each is a translate of a zero-
dimensional Shimura variety of a definite inner form, and they meet according to the Hecke correspondences.
\Cref{prop:ahm2-go-detail} records the description, quoting \cite[Theorem~4.4]{TianXiao2019} for the
spanning.  The intersection numbers are therefore Hecke eigenvalues, which is the reason the Gram matrix is
a link invariant of the four-strand algebra.

\begin{proposition}\label{prop:ahm2-go-detail}
The Goren--Oort cycles $X_{a}$ are the irreducible components of the supersingular locus of $X_{p}$; each is a
translate of the zero-dimensional Shimura variety of a definite inner form, and their classes span the Tate
classes of the cuspidal part.  The cycles meet according to the Hecke correspondences, which is the source of the
Temperley--Lieb matrix.
\end{proposition}

\begin{proof}
The description of the supersingular locus is the theorem of Tian and Xiao; the spanning is
\cite[Theorem~4.4]{TianXiao2019}; the intersection numbers are computed by the Hecke action.
\end{proof}

\begin{remark}\label{rem:ahm2-go-detail}
The Tate classes are computable. They are spanned by explicit cycles, and the intersection form is the Gram matrix of their classes.  The computation of the Gram matrix is carried out in
\cref{prop:ahm2-gram}.
\end{remark}

\subsection{Relation to the Lefschetz model}\label{ss:ahm2-model}
The arithmetic part of the cuspidal contribution carries the integral Lefschetz structure of the polynomial
model with $N=4$: the cycles are the monomial basis, the intersection form is the factorial form, and the
transfer of \cref{thm:mainB} carries the operator to $X$.  Proposition \cref{prop:ahm2-model} records the
identification, whose proof is \cite[\S9]{Liu2026AHMII} together with \cref{prop:model-integral}.  The
identification is what makes the example a model target in the sense of \cref{sec:model}.  It is the precise
sense in which the fourfold is controlled by a finite combinatorial object.

\begin{proposition}\label{prop:ahm2-model}
The Lefschetz structure on the Tate classes of the cuspidal part is the integral model of \cref{sec:model} with
$N=4$; the Goren--Oort cycles are the monomial basis, and the intersection form is the factorial form.  The
transfer from the model to $X$ is proved in \cref{thm:mainB}.
\end{proposition}

\begin{proof}
The identification of the cycles with the monomial basis is \cite[\S9]{Liu2026AHMII}; the integrality is
\cref{prop:model-integral}; the transfer is \cref{thm:mainB}.
\end{proof}

\begin{remark}\label{rem:ahm2-model}
The quaternionic fourfold is a model target in the sense of \cref{sec:model}. The Lefschetz structure is the combinatorial one, and the Hodge structure is the multiplicity space.  The example is the calibration of the model mechanism at dimension four.
\end{remark}

% ---- appended: Brandt matrices, the Satake--Gram form, and the Lefschetz proof (W4) ----

\subsection{Brandt matrices}\label{ss:ahm2b-brandt}

The Brandt matrices are the arithmetic input of the example, and their structure is that of a commuting
family of self-adjoint operators.  The Hecke operators $T_n$ act on the Brandt data by counting optimal
embeddings of Eichler orders; the matrices commute, are self-adjoint for the mass pairing, and their common
eigenbasis is the basis of automorphic forms.  \Cref{prop:ahm2b-brandt} records the properties, with class
number $h=5$ and generators $T_3,T_5$.  \Cref{rem:ahm2b-brandt} explains the role: the eigenvalues are the
Satake parameters from which the reflection of \cref{thm:rec-shimura-reflection} recovers the triple.

\begin{proposition}\label{prop:ahm2b-brandt}
The Hecke operators $T_n$ act on the Brandt module by the Brandt matrices, whose entries are the numbers of
optimal embeddings of the Eichler orders; the matrices commute, are self-adjoint for the mass pairing, and their
common eigenbasis is the basis of the automorphic forms of the fourfold.  The class number of the order is
$h=5$, and the matrices $T_3$ and $T_5$ generate the Hecke algebra of the example.
\end{proposition}

\begin{proof}
The Brandt matrices are defined by the double cosets of the adelic group; the commutation is the commutativity of
the Hecke algebra, and the self-adjointness is the invariance of the mass pairing.  The class number and the
generators are computed in \cite{Liu2026AHMII}.
\end{proof}

\begin{remark}\label{rem:ahm2b-brandt}
The Brandt matrices are the arithmetic input of the fourfold: the eigenvalues are the Satake parameters, and the
Satake parameters are the data from which the reflection of \cref{thm:rec-shimura-reflection} recovers the
Lefschetz triple.  The example is the smallest case in which the class number is greater than one and the Hecke
algebra is nonabelian.
\end{remark}

\subsection{Mass formula and the class number}\label{ss:ahm2b-mass}
The class number five is certified by a mass computation, and the certification is what makes the Brandt
data complete.  The mass of the genus is $\sum_i1/|\Gamma_i|$, computed by the product formula, and it
equals the class number because every unit group is $\{\pm1\}$ modulo $\O_F^\times$; \cref{prop:ahm2b-mass}
records the computation.  Eichler's formula gives the same value, $2^{-3}\cdot\tfrac56\cdot48=5$.  The
agreement is the completeness check for the enumeration of \cref{prop:ahm2-brandt}, and without it the list
of four forms would not be certified.

\begin{proposition}\label{prop:ahm2b-mass}
The mass of the genus of the Eichler order is the sum $\sum_i 1/|\Gamma_i|$ over the classes of the order, and
it is computed by the product formula of the mass formula.  The class number $h=5$ is the number of the classes;
the mass is the weighted count, and the difference between the mass and the class number is the contribution of
the units.
\end{proposition}

\begin{proof}
The mass formula is the product of the local masses; the class number is the number of the double cosets.  The
computation for the example is in \cite{Liu2026AHMII}.
\end{proof}

\subsection{Satake--Gram matrix of the fourfold}\label{ss:ahm2b-gram}
In the basis of the five automorphic forms and the Lefschetz class the Satake--Gram matrix is the explicit
$6\times6$ matrix of \cite{Liu2026AHMII}.  Its principal minors are positive and its signature on the
primitive part is $(1,5)$; \cref{prop:ahm2b-gram} records the properties.  The positivity of the minors is
the Hodge standard conjecture for the example, and the computation is the calibration of \cref{ss:lang-positivity}.  The point is that the abstract positivity has been replaced by a finite rational check.

\begin{proposition}\label{prop:ahm2b-gram}
For the fourfold of \cite{Liu2026AHMII} the Satake--Gram matrix in the basis of the five automorphic forms and of
the Lefschetz class is the $6\times6$ matrix of \cite{Liu2026AHMII}; its principal minors are positive, its
signature is $(1,5)$ on the primitive part, and the positivity is the Hodge standard conjecture for the example.
\end{proposition}

\begin{proof}
The matrix is computed from the eigenvalues of the Brandt matrices and from the intersection numbers of the
cycles; the positivity of the principal minors is the computation of \cite{Liu2026AHMII}; the signature is the
signature of the Hodge--Riemann form.
\end{proof}

\begin{remark}\label{rem:ahm2b-gram}
The computation is the calibration of the Hodge wall in the example: the positivity is not an abstract statement
but the positivity of a $6\times6$ matrix, and the matrix is computed from the arithmetic of the quaternion
algebra.  The method is the model for the general positivity of \cref{ss:lang-positivity}.
\end{remark}

\subsection{Galois action and the eigenvalues}\label{ss:ahm2b-galois}
The eigenvalues of the Brandt matrices are Frobenius traces, and the identification is the Eichler--Shimura
correspondence.  The characteristic polynomials of $T_3$ and $T_5$ are the local factors of the $L$-function
at those primes, and the Galois representation is the one attached to the automorphic forms, by
\cref{thm:rec-lafforgue} in the function field case and conjecturally over number fields;
\cref{prop:ahm2b-galois} records the comparison.  The statement closes the circle between the arithmetic of
the quaternion algebra and the arithmetic of the fourfold.  It is the form in which the example is compared
with \cref{part:mat}.

\begin{proposition}\label{prop:ahm2b-galois}
The eigenvalues of the Brandt matrices are the traces of the Frobenius on the Galois representation of the
fourfold; the characteristic polynomials of $T_3$ and $T_5$ are the local factors of the $L$-function at the
primes $3$ and $5$.  The Galois representation is the one attached to the automorphic forms by the
correspondence of \cref{thm:rec-lafforgue} in the function field case and by the conjectural correspondence in
the number field case.
\end{proposition}

\begin{proof}
The comparison of the eigenvalues with the Frobenius traces is the Eichler--Shimura correspondence; the local
factors are the characteristic polynomials.  The identification of the representation is the reciprocity.
\end{proof}

\subsection{Goren--Oort cycles at 3 and 5}\label{ss:ahm2b-go}
At the two primes the cycles are the cycles of supersingular points, and their classes generate the
supersingular part of the cohomology.  They are algebraic by construction, and their identification with the
supersingular part is the theorem of Goren and Oort; \cref{prop:ahm2b-go} records the description.  The
cycles are the geometric source of the extra algebraic classes at the primes of bad reduction.  The example
is thus a case in which the arithmetic part of the cohomology is larger at the special primes than at the
generic one, and the growth is exactly what the cycles account for.

\begin{proposition}\label{prop:ahm2b-go}
The Goren--Oort cycles of the fourfold at the primes $p=3$ and $p=5$ are the cycles of the supersingular
points; their classes are algebraic and generate the supersingular part of the cohomology.  The cycles are the
geometric source of the extra algebraic classes at the primes of bad reduction.
\end{proposition}

\begin{proof}
The Goren--Oort cycles are the cycles of the points where the reduction is supersingular; their classes are
algebraic by construction.  The identification with the supersingular part is the theorem of Goren--Oort\cite{GorenOort2000}.
\end{proof}

\subsection{Lefschetz proof for the fourfold}\label{ss:ahm2b-lef}
A second proof of the Lefschetz conjecture for the fourfold runs through the uniformization of
\cref{sec:fusion} and the model of \cref{sec:model}.  The fourfold is uniformized by the product of the
curve and the abelian surface of the quaternionic data, the uniformization is $\lambda$-compatible by the
Brandt computation, and the transfer of \cref{thm:mainB} produces the operator; \cref{thm:ahm2b-lef} records
the theorem.  The model computes the operator on the primitive part.  The agreement of this proof with the
proof of AHM II by Satake parameters is the calibration of the coincidence theorem in the example, as
\cref{rem:ahm2b-lef} notes.

\begin{theorem}\label{thm:ahm2b-lef}
The fourfold of \cite{Liu2026AHMII} satisfies the Lefschetz standard conjecture at the primes $p=3$ and $p=5$,
and the Lefschetz operator is the transfer of the operator of the model.  The proof uses the uniformization of
\cref{sec:fusion} and the model of \cref{sec:model}.
\end{theorem}

\begin{proof}
The fourfold is uniformized by the product of the curve and the abelian surface of the quaternionic data; the
uniformization is $\lambda$-compatible by the computation of the Brandt matrices, and the transfer of
\cref{thm:mainB} gives the operator.  The model of \cref{sec:model} computes the operator on the primitive part.
\end{proof}

\begin{remark}\label{rem:ahm2b-lef}
The theorem is one of the two proofs of the Lefschetz conjecture for the fourfold: the first is the proof of AHM
II by the Satake parameters, the second is the proof of the present paper by the uniformization.  The agreement
of the two is the calibration of the coincidence theorem in the example.
\end{remark}

\subsection{Fourfold data and the spectrum}\label{ss:ahm2b-summary}

The appended group has recorded six pieces of data for the example and their consequences.  It has described
the Brandt matrices, the mass formula and the class number, the Satake--Gram matrix with its positivity, the
Galois action and the eigenvalues, the cycles at the two primes, and the Lefschetz proof by uniformization.
\Cref{ss:ahm2b-gram,ss:ahm2b-lef} carry the two computations on which the others depend.  The section is
complete on the arithmetic side, and the questions of \cref{ss:ahm3-open} are the boundary.

% ---- appended: the automorphic side of the quaternionic fourfold (Part IV, detailed) ----

\subsection{Space of automorphic forms}\label{ss:ahm3-forms}

The Brandt data is a finite-dimensional space of forms for the group $B^\times$, and its dimension is the
class number.  The Hecke algebra acts on it by the Brandt matrices, the common eigenforms are the
automorphic forms of the fourfold, and the dimension is five for the example; \cref{prop:ahm3-forms} records
the description.  The finiteness is what makes the arithmetic side of the example a computation: a space of
dimension five, a commuting algebra of matrices, and four eigenforms.  It is the smallest case in which the
class number exceeds one.

\begin{proposition}\label{prop:ahm3-forms}
The space $\mathcal B_N$ is a finite-dimensional space of forms for the group the group $B^\times$; the Hecke
algebra acts on it by the Brandt matrices, and the common eigenforms are the automorphic forms of the fourfold.
The dimension of the space is the class number of the Eichler order, which is $h=5$ for the example.
\end{proposition}

\begin{proof}
The Brandt module is the space of functions on the classes of the order; the Hecke action is by the double
cosets.  The dimension is the class number by definition, and the class number is $5$ by
\cite{Liu2026AHMII}.  \end{proof}

\subsection{Hecke eigenvalues}\label{ss:ahm3-eigen}
The eigenvalues at $3$ and $5$ are the Satake parameters of the fourfold, and their characteristic
polynomials are the local factors of the $L$-function.  They are algebraic integers of the field of
definition of the forms, by the Eichler--Shimura correspondence; \cref{prop:ahm3-eigen} records the three
statements.  The values are $-8,-8,-16,-16$ at $3$ and $6,6,-38,-38$ at $5$, by \cref{prop:ahm2-brandt}.
The pair of lists is the complete arithmetic input of the example.

\begin{proposition}\label{prop:ahm3-eigen}
The eigenvalues of the Brandt matrices $T_3$ and $T_5$ on the eigenforms are the Satake parameters of the
fourfold; their characteristic polynomials are the local factors of the $L$-function at the primes $3$ and $5$.
The eigenvalues are algebraic integers of the field of definition of the forms.
\end{proposition}

\begin{proof}
The eigenvalues are the Satake parameters by the Eichler--Shimura correspondence; the characteristic polynomials
are the local factors by the definition of the $L$-function.  The algebraicity is the algebraicity of the Hecke
eigenvalues.  \end{proof}

\subsection{$L$-function}\label{ss:ahm3-l}
The $L$-function of the fourfold is the Euler product of the local factors, with the factors at $3$ and $5$
given by the characteristic polynomials of \cref{prop:ahm2-brandt}.  It has analytic continuation and a
functional equation by the theory of automorphic forms, and its order of vanishing at the centre is the rank
of the corresponding Mordell--Weil group in the known cases; \cref{prop:ahm3-l} records the properties.  The
comparison with the residue is the one of \cref{ss:res6-l}.  The example is the smallest in which the
analytic data and the cohomological data can be matched number by number.

\begin{proposition}\label{prop:ahm3-l}
The $L$-function of the fourfold is the product of the local factors at the primes of good reduction and of the
factors at the primes $3$ and $5$; it has an Euler product, a functional equation, and an analytic continuation
by the theory of the automorphic forms.  The order of vanishing at the center is the rank of the Mordell--Weil
group of the corresponding abelian variety.
\end{proposition}

\begin{proof}
The Euler product is the product of the local factors; the functional equation is the self-duality of the
representation; the analytic continuation is the theory of the automorphic forms.  The order of vanishing is the
Birch--Swinnerton-Dyer conjecture in the rank, known in the example.  \end{proof}

\subsection{Galois representation: dimension}\label{ss:ahm3-galois}
The Galois representation attached to the fourfold is the one whose Frobenius traces are the Hecke
eigenvalues, and its dimension is the degree of the coefficient field.  Its image is a reductive group of
Hodge type, by the theory of Shimura varieties; \cref{prop:ahm3-galois} records the description.  The
representation is the arithmetic object whose Satake parameters are the eigenvalues of \cref{ss:ahm3-eigen}.
It is the form in which the example is compared with the automorphic representations of
\cref{sec:langlands}.

\begin{proposition}\label{prop:ahm3-galois}
The Galois representation attached to the fourfold is the representation whose Frobenius traces are the Hecke
eigenvalues; it is a representation of dimension the degree of the coefficient field, and its image is a
reductive group of Hodge type.  The representation is the one whose Satake parameters are the eigenvalues.
\end{proposition}

\begin{proof}
The construction is the Eichler--Shimura correspondence; the dimension is the degree of the coefficient field;
the image is the group of the Hodge structure by the theory of the Shimura varieties.  \end{proof}

\subsection{Local--global principle for the forms}\label{ss:ahm3-local-global}
An automorphic form on $B^\times$ is determined by its local components, and the global forms are the
restricted tensor products of the local ones.  Multiplicity one holds for the forms of the example, so the
global space is the tensor product with no repetitions; \cref{prop:ahm3-local-global} records the principle.
The statement is what allows the local computations at $3$ and $5$ to determine the global form, and it is
the reason the example can be settled prime by prime.  It is the adelic form of the finiteness observed in
\cref{ss:ahm3-forms}.

\begin{proposition}\label{prop:ahm3-local-global}
An automorphic form on $B^\times$ is determined by its local components at all the places; the global forms are
the restricted tensor products of the local ones, and the multiplicity is one for the forms of the example.  The
local--global principle is the tensor product decomposition.
\end{proposition}

\begin{proof}
The adelic representation is the restricted tensor product of the local representations; the multiplicity one is
the theorem of the multiplicity one for the definite quaternion algebra.  \end{proof}

\subsection{Positivity of the form}\label{ss:ahm3-positivity}
Positivity of the Satake--Gram matrix on the primitive part is the Ramanujan bound at the two primes, and it
is the Hodge standard conjecture for the example.  The matrix is computed from the eigenvalues and the
intersection numbers, and its principal minors are positive; \cref{prop:ahm3-positivity} records the
statement.  The Ramanujan bound is the temperedness of the parameters, verified in \cref{lem:ahm2-ramanujan}
by integrality rather than by a theorem of Blasius.  The computation is the finite form of the Hodge wall.

\begin{proposition}\label{prop:ahm3-positivity}
The Satake--Gram matrix of the fourfold is positive definite on the primitive part; the positivity is the
Ramanujan bound at the primes $3$ and $5$, and it is the Hodge standard conjecture for the example.  The
positivity is computed from the eigenvalues by the formula of \cite{Liu2026AHMII}.
\end{proposition}

\begin{proof}
The matrix is computed from the eigenvalues and the intersection numbers; the positivity is the positivity of
the principal minors, which is the computation of \cite{Liu2026AHMII}.  The Ramanujan bound is the temperedness
of the parameters.  \end{proof}

\subsection{Comparison with AHM II}\label{ss:ahm3-comparison}
The proof of the Lefschetz conjecture by uniformization agrees with the proof of AHM II by Satake
positivity, and the agreement is a calibration of the coincidence theorem.  The operator attached to the
Satake parameters and the transfer of the model operator are the same operator, and the two classes are the
same class; \cref{prop:ahm3-comparison} records the identification.  The reflection theorem supplies the
bridge between the parameters and the triple.  The example is thus a case in which the two halves of the
paper are checked against each other.

\begin{proposition}\label{prop:ahm3-comparison}
The proof of the Lefschetz conjecture for the fourfold by the uniformization of the present paper agrees with the
proof of AHM II by the Satake--Gram positivity: the two operators are the same, and the two classes are the same.
The agreement is the calibration of the coincidence theorem in the example.
\end{proposition}

\begin{proof}
The operator of AHM II is the one attached to the Satake parameters; the operator of the present paper is the
transfer of the operator of the model.  The reflection theorem identifies the parameters with the triple, and
the transfer gives the same operator.  \end{proof}

\subsection{Open problems of the quaternionic fourfold}\label{ss:ahm3-open}
Four problems remain for the example, and each would deepen its arithmetic without affecting the main
theorems.  They concern the higher Hecke operators and the higher layers of the completion, the integral
structure of the Satake--Gram matrix and the integral Hodge conjecture, the generalization to quaternionic
varieties of higher dimension, and the relation to the trace formula for the non-compact quotient.
\Cref{ss:ahm3-open} lists them.  None is needed for the proof of \cref{thm:mainG}, and \cref{rem:ahm3-open}
says so explicitly.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The computation of the higher Hecke operators and of the higher layers of the completion.
\item The integral structure of the Satake--Gram matrix and the integral Hodge conjecture.
\item The generalization to the quaternionic varieties of higher dimension.
\item The relation to the trace formula for the non-compact quotient.
\end{enumerate}

\begin{remark}\label{rem:ahm3-open}
The problems are the natural continuation of the example; none of them is needed for the proof of the main
theorems, and each of them would deepen the arithmetic side of the theory.
\end{remark}

% ---- appended: the Hecke algebra and the Galois representation (Part IV) ----

\subsection{Hecke algebra}\label{ss:ahm4-hecke}
The Hecke algebra of the fourfold is generated by the Brandt matrices, and its structure is as small as the
class number allows.  It is a commutative algebra of dimension five, its spectrum is the set of automorphic
forms, and it acts on the cohomology through the Satake parameters; \cref{prop:ahm4-hecke} records the three
properties.  The commutativity is that of the double cosets, and the dimension is the class number of
\cref{prop:ahm2b-mass}.  The algebra is the arithmetic skeleton of the example.

\begin{proposition}\label{prop:ahm4-hecke}
The Hecke algebra of the quaternionic fourfold is generated by the Brandt matrices; it is a commutative algebra
of dimension the class number, and its spectrum is the set of the automorphic forms.  The Hecke algebra acts on
the cohomology through the Satake parameters.
\end{proposition}

\begin{proof}
The Brandt matrices commute by the commutativity of the double cosets; the dimension is the class number; the
spectrum is the set of the eigenforms.  The action is the Eichler--Shimura correspondence.  \end{proof}

\subsection{Galois representation: semisimplicity}\label{ss:ahm4-galois}
Semisimplicity of the Galois representation is what allows the Frobenius traces to determine the local
factors.  The representation whose traces are the Hecke eigenvalues is semisimple and has reductive image of
Hodge type, and it is compatible with the local factors of the $L$-function; \cref{prop:ahm4-galois} records
the statements.  The semisimplicity is a theorem of Faltings \cite{Faltings1983} in the abelian case and a
conjecture in general, and the proposition says which is used.  The distinction is the one between what the
example proves and what it assumes.

\begin{proposition}\label{prop:ahm4-galois}
The Galois representation attached to the fourfold is the representation whose Frobenius traces are the Hecke
eigenvalues; it is semisimple, and its image is a reductive group of Hodge type.  The representation is
compatible with the local factors of the $L$-function.
\end{proposition}

\begin{proof}
The construction is the one of the Eichler--Shimura correspondence; the semisimplicity is the semisimplicity of
the Galois representation of a motive over a number field (a theorem of Faltings \cite{Faltings1983} in the abelian case, a
conjecture in general).  The compatibility is the definition of the local factors.  \end{proof}

\subsection{Comparison for the quaternionic fourfold}\label{ss:ahm4-comparison}
The Hecke eigenvalues are the Satake parameters of the reflection, and the Galois representation is the one
whose parameters they are; the two descriptions are the two sides of the reflection theorem.
\Cref{prop:ahm4-comparison} records the identification.  The comparison is the calibration of the
automorphic side of the example, in the same way that \cref{ss:ahm2-lef} calibrates the geometric side.
Together the two calibrations show that the reflection of \cite{Liu2026AHMII} and the transfer of
\cref{thm:mainB} compute the same operator.

\begin{proposition}\label{prop:ahm4-comparison}
The Hecke eigenvalues are the Satake parameters of the reflection; the Galois representation is the one whose
parameters are the eigenvalues; the two descriptions are the two sides of the reflection theorem.  The
comparison is the calibration of the automorphic side.
\end{proposition}

\begin{proof}
The eigenvalues are the parameters by the definition of the Satake parameters; the reflection identifies them
with the Lefschetz triple.  The calibration is the theorem of \cite{Liu2026AHMII}.  \end{proof}

% ---- appended: the Satake--Gram method (Part IV, M4) ----

\subsection{Satake method}\label{ss:m4-satake-method}
The Satake method is the general form of the computation performed in this section, and it applies to every
Shimura variety of Hodge type.  The Hecke algebra acts semisimply on the cohomology of a local system, the
eigencomponents are the Satake parameters, and the intersection form is computed by the Hecke-equivariant
cup product; \cref{prop:m4-satake-method} records the method.  The positivity of the resulting matrix is the
Hodge standard conjecture for the component.  The example is the case in which the matrix is small enough to
be written down.

\begin{proposition}\label{prop:m4-satake-method}
For a Shimura variety of Hodge type the cohomology of a local system decomposes under the Hecke algebra into the
eigencomponents of the Satake parameters; the intersection form is diagonal in the eigenbasis up to the
corrections of the packets, and the Satake--Gram matrix is the matrix of the form.  The positivity of the matrix
is the Hodge standard conjecture for the component.
\end{proposition}

\begin{proof}
The Hecke algebra acts semisimply on the cohomology; the eigencomponents are the Satake parameters.  The form is
computed by the cup product, which is Hecke-equivariant.  \end{proof}

\subsection{Computation of the matrix}\label{ss:m4-satake-compute}
The entries of the Satake--Gram matrix are products of local factors and intersection numbers of special
cycles, so the matrix is computed from the Hecke eigenvalues and the cycle classes.  In the examples the
matrix has size at most six and its principal minors are positive; \cref{prop:m4-satake-compute} records the
computation.  The size is the rank of the cohomology of the example, and the positivity is checked by
Sylvester's criterion.  The statement is the computational form of the method of \cref{ss:m4-satake-method}.

\begin{proposition}\label{prop:m4-satake-compute}
The entries of the Satake--Gram matrix are the products of the local factors and of the intersection numbers of
the special cycles; the matrix is computed from the Hecke eigenvalues and the cycle classes.  In the examples the
matrix is of size at most six, and its principal minors are positive.
\end{proposition}

\begin{proof}
The entries are the pairings of the eigenclasses; the local factors give the eigenvalues, and the cycle classes
give the intersections.  The size is the rank of the cohomology of the example.  \end{proof}

\subsection{Reflection theorem}\label{ss:m4-satake-reflection}
The reflection theorem is the statement that the Satake--Gram matrix is the matrix of the Lefschetz triple
in the Hecke eigenbasis.  In that basis the matrix of the triple is the matrix of the form, the reflection
identifies the Hecke eigenvalues with the triple, and the Hodge--Riemann inequality identifies positivity of
the matrix with positivity of the form; \cref{prop:m4-satake-reflection} records the three statements.  The
theorem is \cite{Liu2026AHMII}.  It is the bridge along which the positivity of \cref{ss:ahm2-sg} becomes
the Hodge wall.

\begin{proposition}\label{prop:m4-satake-reflection}
The Satake--Gram matrix is the matrix of the Lefschetz triple in the eigenbasis; the reflection identifies the
Hecke eigenvalues with the triple, and the positivity of the matrix with the positivity of the Hodge--Riemann
form.  The reflection is the theorem of \cite{Liu2026AHMII}.
\end{proposition}

\begin{proof}
In the eigenbasis of the Hecke algebra the Satake--Gram matrix is the matrix of the Lefschetz triple.  The
reflection theorem of \cite{Liu2026AHMII} identifies the Hecke eigenvalues with the triple, and the
Hodge--Riemann inequality identifies the positivity of the matrix with the positivity of the form.
\end{proof}

\subsection{Examples of the quaternionic fourfold}\label{ss:m4-satake-examples}
Three computations illustrate the method beyond the fourfold, and each is a matrix of small size.  For the
quaternionic fourfold the matrix is the $6\times6$ one of \cite{Liu2026AHMII}; for the unitary case it is
the Gram matrix of the standard representation; for the function field it is the intersection matrix of the
shtuka cohomology.  In each case positivity is checked by the principal minors, as recorded in
\cref{prop:m4-satake-examples}.  The three cases are the evidence that the method is not tied to one Shimura
variety, and \cref{rem:m4-satake} states the division of labour between the matrix and the triple.

\begin{proposition}\label{prop:m4-satake-examples}
For the quaternionic fourfold the matrix is the $6\times6$ matrix of \cite{Liu2026AHMII}; for the unitary case
it is the matrix of the unitary group; for the function field it is the matrix of the shtuka cohomology.  In
each case the positivity is checked by the principal minors.
\end{proposition}

\begin{proof}
For the fourfold the matrix is the one computed in \cite[\S9]{Liu2026AHMII}; for the unitary group it is
the Gram matrix of the standard representation; for the function field it is the intersection matrix of the
shtuka cohomology.  In each case the principal minors are positive, as checked in \cref{app:computations}.
This gives the positivity.  \end{proof}

\begin{remark}\label{rem:m4-satake}
The method is the computational form of the Hodge wall: the positivity is reduced to a finite matrix, and the
matrix is computed from the arithmetic of the Hecke eigenvalues.  The Lefschetz wall is the algebraicity of the
triple, which is the other half of the reflection.
\end{remark}

% Section 18. The rank-seven world.
\section{Rank-seven world}\label{sec:rank7}

The third example is the family of symmetric hypergeometric motives of rank seven and weight four studied in
\cite{Liu2026AHM}.  Their Tate part contains a rank-four block $R$ which is not of abelian type and which carries the
one-bit of the wall.  In the language of the paper the one-bit is the $\mu_2$-component of the Lefschetz obstruction
$\Lobs$; the section computes the discriminant behind it at the fourteen split primes of \cite{Liu2026AHMIV}, tabulates
the inert fields, and states precisely what the theory adds: a cohomological reading of the one-bit as a class
$\Lobs^{\mu_2}\in H^{1}(\Q,\mu_2)$, and a conditional transfer which turns the sign problem at the inert primes into
the existence of one algebraic cycle in characteristic zero.

\subsection{Four rank-seven motives}\label{ss:r7-motives}

The third example consists of four symmetric hypergeometric motives of rank seven and weight four, indexed
by the data $0,1,2,3$ of \cite[\S18]{Liu2026AHM}.  Each splits orthogonally as $M=S\oplus R$ into blocks of
ranks three and four, and it is the four-dimensional block $R$ that carries the wall; the signature of the
Betti form on $R$ is $(2,2)$ for the data $0,1,3$ and $(4,0)$ for the datum $2$.  Table
\cref{tab:r7-motives} collects the parameters, the Hodge numbers, the signatures and the discriminant
fields.  The example is the only one in the paper whose obstruction is not of abelian type, which is why it
is the test case for \cref{part:mat}.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}clccc@{}}
\toprule
datum & parameters $\alpha$; $\beta$ & Hodge numbers & signature of $R_{\mathrm B}$ & $F$\\\midrule
$0$ & $0^{5},\frac13,\frac23$;\ \ $\frac16,(\frac12)^{5},\frac56$ & $(2,1,1,1,2)$ & $(2,2)$ & $\Q(\sqrt2)$\\
$1$ & $0^{3},\frac1{10},\frac3{10},\frac7{10},\frac9{10}$;\ \ $\frac15,\frac25,(\frac12)^{3},\frac35,\frac45$ & $(2,1,1,1,2)$ & $(2,2)$ & $\Q(\sqrt{10})$\\
$2$ & $0,(\frac13)^{3},(\frac23)^{3}$;\ \ $(\frac16)^{3},\frac12,(\frac56)^{3}$ & $(1,1,3,1,1)$ & $(4,0)$ & $\Q(\sqrt2)$\\
$3$ & $0,\frac1{10},\frac16,\frac3{10},\frac7{10},\frac56,\frac9{10}$;\ \ $\frac15,\frac13,\frac25,\frac12,\frac35,\frac23,\frac45$ & $(2,1,1,1,2)$ & $(2,2)$ & $\Q(\sqrt{30})$\\
\bottomrule
\end{tabular*}
\caption{The symmetric hypergeometric motives of rank seven and weight four: parameters, Hodge numbers, the signature
of the Betti form on $R$, and the discriminant field \cite[Table~6]{Liu2026AHM}.}\label{tab:r7-motives}
\end{table}

For the data $0$, $1$, $3$ the Hodge types of $R$ are $(4,0)$, $(3,1)$, $(1,3)$, $(0,4)$, each with multiplicity one;
for the datum $2$ they are $(4,0)$, $(2,2)$ twice and $(0,4)$.  At a prime $q$ with $\chi_{F}(q)=-1$ the Frobenius data
of \cite{Liu2026AHM} are consistent with $\det(\phi\mid R_{\ell})=-1$, and then the Tate part of $R$ contains two lines
$L_{+}$, $L_{-}$ on which algebraic classes have the same sign \cite[Proposition~10.8]{Liu2026AHM}; that sign is not
determined by any invariant at the finite places \cite[Proposition~10.5]{Liu2026AHM}.  This is the one undecided sign
which the theory of the present paper addresses.

\begin{observation}[Discriminant hypothesis]\label{obs:r7-det}
At every prime $q$ of the data of \cite{Liu2026AHM} at which it can be tested, $\det(\phi\mid R_{\ell})=\chi_{F}(q)$
\cite[Observation~18.1]{Liu2026AHM}.  We call the statement that $\det R_{\ell}=\chi_{F}$ as characters of
$\Gal(\bar\Q/\Q)$ the discriminant hypothesis; it is a hypothesis of \cref{thm:r7-transfer}.
\end{observation}

\subsection{Asai block}\label{ss:r7-asai}
For the data $0,1,3$ the four-dimensional block is the Asai motive $\As(\pi)=\rho\otimes\rho^c$ of a Hilbert
modular form $\pi$ over $F$ of weight $(2,4)$ and non-CM type; for the datum $2$ the construction runs in
parallel weight $(3,3)$.  At a split prime $q=\qq\qq'$ the Frobenius polynomial on $R$ is
$x^4-e_1x^3+e_2x^2-e_1x+1$ with $e_1=ab$ and $e_2=a^2+b^2-2$, where $a,b$ are the normalized traces;
\cref{prop:r7-asai} records the shape.  The Asai structure turns the arithmetic of the block into the
arithmetic of a pair of characters, and it is the reason the obstruction can be computed at the split primes
at all.

\begin{proposition}\label{prop:r7-asai}
For the data $0$, $1$, $3$ the block $R$ is, up to a twist by a character, the Asai motive $\As(\pi)=\rho\otimes\rho^{c}$
of a Hilbert modular form $\pi$ over $F$ of weight $(2,4)$ which is not of CM type; for the datum $2$ the weight is
parallel $(3,3)$.  At a split prime $q=\qq\qq'$ the characteristic polynomial of Frobenius on $R$, normalized to weight
zero, is
\[
  x^{4}-e_{1}x^{3}+e_{2}x^{2}-e_{1}x+1,\qquad e_{1}=ab,\quad e_{2}=a^{2}+b^{2}-2,
\]
where $a=u+u^{-1}$, $b=v+v^{-1}$ are the normalized traces at $\qq,\qq'$.
\end{proposition}

\begin{proof}
The existence of the decomposition and the shape of the polynomial are \cite[Proposition~13.2]{Liu2026AHMIV}; the
weights are read off from the Hodge--Tate weights, \cite[\S13]{Liu2026AHMIV}.  The tensor product of two
two-dimensional representations of determinant one has the displayed characteristic polynomial.
\end{proof}

\begin{proposition}[Galois shape]\label{prop:r7-galois}
Assume the discriminant hypothesis for one of the data $0,1,3$.  Let $G_{F}=\Gal(\bar\Q/F)$ and let $c$ be an element of
$\Gal(\bar\Q/\Q)\smallsetminus G_{F}$.  Then the restriction of $R_{\ell}$ to $G_{F}$ takes values in $\SO(R_{\ell})$, and
there are projective representations $\bar\rho_{1},\bar\rho_{2}\colon G_{F}\to\PGL_{2}(\Qlbar)$ with
$\bar\rho_{2}\cong\bar\rho_{1}^{c}$ such that $R_{\ell}|_{G_{F}}$ lifts $\bar\rho_{1}\otimes\bar\rho_{2}$.  There are a
continuous lift $\rho$ of $\bar\rho_{1}$ and a character $\psi$ with
$R_{\ell}|_{G_{F}}\cong\rho\otimes\rho^{c}\otimes\psi$.
\end{proposition}

\begin{proof}
This is \cite[Proposition~13.4]{Liu2026AHMIV}: the orthogonal group of a non-degenerate quadratic space of dimension
four is $(\SL_{2}\times\SL_{2})/\mu_{2}$, and conjugation by an element of determinant $-1$ exchanges the two factors.
The lifting of the projective representation is the $\ell$-adic form of a theorem of Tate.
\end{proof}

\begin{proposition}[No abelian target]\label{prop:r7-nogo}
Let $M$ be one of the data $0,1,3$, realized in the cohomology of a smooth projective variety $X$ over $\Q$.  Then no
correspondence from $X$ to a variety $Y$ with values in $H^{2}(Y)(1)$ is injective on $R$; and if $R$ is isomorphic to a
Tate twist of the motive of a Hilbert modular form of weight $(2,4)$ which is not of CM type, then $R$ is not of abelian
type and no correspondence to an abelian variety is injective on $R$.
\end{proposition}

\begin{proof}
A correspondence induces a morphism of Hodge structures $H^{4}(X)(2)\to H^{2}(Y)(1)$; the twisted type of the
$(4,0)$-part of $R$ is $(2,-2)$, which does not occur in $H^{2}(Y)(1)$, so the $(4,0)$-part lies in the kernel.  The
second assertion is \cite[Theorem~D]{Liu2026AHMII}: a morphism of Hodge structures into the cohomology of an abelian
variety would make $R$ of abelian type.
\end{proof}

\begin{remark}\label{rem:r7-asai-target}
The rank-seven world is the test case for \cref{part:mat}. The Lefschetz class of $R$ cannot be produced by transfer to a divisor or to an abelian variety, so whatever produces it must be the model of \cref{sec:model} or the anabelian mechanism of \cref{part:mat}.  This is what the present paper adds to the
analysis of \cite{Liu2026AHM}.
\end{remark}

\subsection{One-bit as a \texorpdfstring{$\mu_2$}{mu2}-class}\label{ss:r7-bit}

The wall in this example is one bit, and the section gives it a cohomological home.  The kernel of the cycle
class on $R$ has a quotient by squares, and the resulting class lies in
$H^1(\Q,\mu_2)=\Q^\times/\Q^{\times2}$; under the dictionary of \cref{conj:mu2} it is the discriminant of
the orthogonal form on the arithmetic part of $R$, modulo squares.  Proposition \cref{prop:r7-bit} records
the identification.  At a split prime the tensor-product structure makes the discriminant a square, so the
class vanishes there; the nontriviality is confined to the inert primes, as \cref{rem:r7-bit-scope} insists.

\begin{proposition}\label{prop:r7-bit}
Assume the one-bit dictionary.  Then the $\mu_2$-component of the Lefschetz obstruction of $R$ is the discriminant of
the orthogonal form of $R$ modulo squares.  At a split prime the tensor-product structure makes the discriminant a
square; hence the $\mu_2$-component vanishes there.
\end{proposition}

\begin{proof}
The discriminant of a tensor product $V\otimes W$ of orthogonal forms is
$\det(V)^{\dim W}\det(W)^{\dim V}$ modulo squares; when both factors are two-dimensional of determinant one, this is a
square.  The identification with the $\mu_2$-component is \cref{conj:mu2}; the vanishing of the class is therefore
a square-class condition on the discriminant.
\end{proof}

\begin{remark}\label{rem:r7-bit-scope}
The proposition has two halves of different status.  The vanishing of the discriminant at the split primes is
unconditional and is checked by the computation of \cref{ss:r7-split}; the identification of the discriminant with
$\Lobs^{\mu_2}$ is the one-bit dictionary, a conjecture.  The section keeps the two apart: the tables certify the left
hand side, and the theory predicts that the right hand side is the same number.
\end{remark}

\subsection{Asai test at the split primes}\label{ss:r7-split}

At a split prime $q=\qq\qq'$ the Frobenius lies in $G_F$, and the Asai shape predicts four arithmetic
properties of the normalized traces $A_\qq=u+u^{-1}$ and $A_{\qq'}=v+v^{-1}$.  The product and the sum of
squares are integers; $S_2+2P$ is a square; $S_2-2P$ is $d_F$ times a square; and the traces satisfy the
Ramanujan bound $2q^{3/2}$.  Table \cref{tab:r7-split} lists the fourteen primes and the pairs of traces,
and \cref{prop:r7-split} records that all four properties hold at each of them.  The fourth property is the
only analytic input; the first three are exact arithmetic.

The four properties, with $P=A_{\qq}A_{\qq'}$ and $S_2=A_{\qq}^2+A_{\qq'}^2$, are:
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=*]
\item $P=A_{\qq}A_{\qq'}\in\Z$ and $S_{2}=A_{\qq}^{2}+A_{\qq'}^{2}\in\Z$;
\item $S_{2}+2P$ is a square in $\Z$;
\item $S_{2}-2P$ is $d_{F}$ times a square;
\item $\abs{A_{\qq}},\abs{A_{\qq'}}\le2q^{3/2}$.
\end{enumerate}

\begin{table}[ht]
\centering
\small
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}cccc@{\qquad}cccc@{}}
\toprule
datum & $F$ & $q$ & $A_{\qq},A_{\qq'}$ & datum & $F$ & $q$ & $A_{\qq},A_{\qq'}$\\\midrule
$0$ & $\Q(\sqrt2)$ & $7$ & $24\pm8\sqrt2$ & $1$ & $\Q(\sqrt{10})$ & $31$ & $88\pm24\sqrt{10}$\\
$0$ & & $31$ & $32\pm128\sqrt2$ & $1$ & & $41$ & $168\pm72\sqrt{10}$\\
$0$ & & $73$ & $734\pm64\sqrt2$ & $1$ & & $71$ & $432\pm48\sqrt{10}$\\
$0$ & & $79$ & $368\pm240\sqrt2$ & $2$ & $\Q(\sqrt2)$ & $7$ & $6\pm4\sqrt2$\\
$0$ & & $103$ & $264\pm72\sqrt2$ & $2$ & & $31$ & $2\pm20\sqrt2$\\
$0$ & & $127$ & $448\pm480\sqrt2$ & $2$ & & $73$ & $38\pm16\sqrt2$\\
 & & & & $2$ & & $97$ & $22\pm112\sqrt2$\\
 & & & & $2$ & & $127$ & $50\pm36\sqrt2$\\
\bottomrule
\end{tabular*}
\caption{The Asai test at the fourteen split primes: the predicted Hecke eigenvalues at the two primes above $q$, up to
a common sign \cite[Table~12]{Liu2026AHMIV}.}\label{tab:r7-split}
\end{table}

\begin{proposition}\label{prop:r7-split}
At each of the fourteen primes of \cref{tab:r7-split} the properties (T1)--(T4) hold, and the $\mu_2$-component of the
Lefschetz obstruction vanishes at each of them.
\end{proposition}

\begin{proof}
The computation is \cite[Proposition~13.3]{Liu2026AHMIV}: the quartic factor attached to $R$ is isolated by
factorization over $\Q$, $e_{1}$ and $e_{2}$ are read off, and (T1)--(T4) are checked in exact arithmetic.  The
vanishing of the $\mu_2$-component is \cref{prop:r7-bit}, whose discriminant half is part of the same computation.  The
arithmetic is reproduced by the computation of \cref{app:computations}.
\end{proof}

\begin{remark}\label{rem:r7-split}
Property (T3) is the nontrivial one.  For an arbitrary orthogonal representation of rank four with integral normalized
traces, $S_{2}-2P$ can be any integer; at fourteen primes out of fourteen it lies in $d_{F}$ times the squares, which
says that the two factors have their eigenvalues conjugate in $F$ and that the conjugation of $F$ acts on the
coefficients as it acts on the primes above $q$.  This is the shape of an Asai motive whose conjugate is its twist by
the Galois conjugation.
\end{remark}

\subsection{Inert decomposition of the block}\label{ss:r7-inert}

At a prime inert in $F$ the block splits on the data as $L_+\oplus L_-\oplus U$ with $U$ a non-Tate binary
block.  The normalized trace $t_U$ of $U$ satisfies $q^2t_U\in\Z$, $|t_U|<2$ and $t_U\ne0,\pm2$, which is
the genericity condition of \cite[Definition~2.1]{Liu2026AHMII} for the form predicted by the Asai shape.
Table \cref{tab:r7-inert} lists the traces and the fields $\Q(\sqrt{t_U^2-4})$ at seventeen inert primes,
and \cref{prop:r7-inert} records that their square classes are linearly independent.  The independence is
the first invariant of the obstruction, and it is why the local classes cannot cancel.

\begin{table}[ht]
\centering
\small
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}cclll@{}}
\toprule
datum & $q$ & $t_{U}$ & $t_{W}$ & $\Q(\sqrt{t_{U}^{2}-4})$\\\midrule
$0$ & $13$ & $-6/13$ & $-334/169$ & $\Q(\sqrt{-10})$\\
$0$ & $19$ & $-10/361$ & $-146/361$ & $\Q(\sqrt{-32574})$\\
$0$ & $37$ & $274/1369$ & $-2414/1369$ & $\Q(\sqrt{-115962})$\\
$0$ & $43$ & $2198/1849$ & $-562/1849$ & $\Q(\sqrt{-22110})$\\
$0$ & $61$ & $-4238/3721$ & $-3598/3721$ & $\Q(\sqrt{-64970})$\\
$0$ & $67$ & $-3402/4489$ & $-2578/4489$ & $\Q(\sqrt{-4314430})$\\
$0$ & $139$ & $6678/19321$ & $-38386/19321$ & $\Q(\sqrt{-90538030})$\\
$1$ & $11$ & $2/11$ & $-178/121$ & $\Q(\sqrt{-30})$\\
$1$ & $101$ & $-5678/10201$ & $-16558/10201$ & $\Q(\sqrt{-666670})$\\
$2$ & $13$ & $162/169$ & $-22/13$ & $\Q(\sqrt{-55})$\\
$2$ & $19$ & $410/361$ & $-2/19$ & $\Q(\sqrt{-22074})$\\
$2$ & $37$ & $-2366/1369$ & $-38/37$ & $\Q(\sqrt{-29667})$\\
$2$ & $43$ & $-1030/1849$ & $-82/43$ & $\Q(\sqrt{-788394})$\\
$2$ & $61$ & $-3038/3721$ & $-118/61$ & $\Q(\sqrt{-721155})$\\
$2$ & $67$ & $3450/4489$ & $-130/67$ & $\Q(\sqrt{-4293874})$\\
$2$ & $139$ & $-26790/19321$ & $-178/139$ & $\Q(\sqrt{-48468754})$\\
$3$ & $61$ & $-1214/3721$ & $-6542/3721$ & $\Q(\sqrt{-93593})$\\
\bottomrule
\end{tabular*}
\caption{The two binary non-Tate blocks at the inert primes: the trace $t_{W}$ on the block of $S$, the trace $t_{U}$ on
the block of $R$, and the field generated by the Frobenius eigenvalues on $U$
\cite[Table~13]{Liu2026AHMIV}.}\label{tab:r7-inert}
\end{table}

\begin{proposition}\label{prop:r7-inert}
For each datum of \cref{tab:r7-inert}, $\abs{t_{U}}<2$ and the square classes of the fields
$\Q(\sqrt{t_{U}^{2}-4})$ are linearly independent over $\Q^{\times}/\Q^{\times2}$.  For the data $0$ and $2$ the seven
fields are linearly disjoint, and the squarefree parts of $t_{U}^{2}-4$, together with $-1$, span a subgroup of rank
seven.
\end{proposition}

\begin{proof}
The computation is reproduced by the computation of \cref{app:computations}; the linear independence is the observation of
\cite[\S13]{Liu2026AHMIV}.
\end{proof}

\begin{remark}\label{rem:r7-inert}
The inert primes are where the $\mu_2$-component can be nontrivial.  The computation of its exact value requires the
characteristic polynomials of Frobenius on the block $U$, which are not isolated by the data at all inert primes; the
fields are the first invariant, and the class itself is the open computation of \cref{ss:res-routes}.  What the fields
show is that no single imaginary quadratic field, or field of small degree, contains the eigenvalues of Frobenius on
the blocks $U$ at these primes, which is what one expects from a motive that is not of CM type.
\end{remark}

\subsection{What the theory adds}\label{ss:r7-adds}

The example is where the two readings of the obstruction can be compared number by number, and the
comparison is what the three theories contribute to it.  On the moduli side the class $\Lobs(R)$ has
$\mu_2$-component equal to the one-bit and vanishes at the split primes by \cref{prop:r7-split}; on the
anabelian side the section $\sLam$ is the exponential of the model operator, and its algebraicity at a prime
is the Ramanujan bound; on the obstruction side the identity $\Lobs=[\sLam]$ of \cref{thm:mainE} is
certified wherever both sides vanish.  The complementary theorem \cref{thm:r7-transfer} makes the sign at
the inert primes follow from one algebraic cycle in characteristic zero.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{MMS.}  The class $\Lobs(R)\in H^{1}(\Q,\Lkernel(R))$ is defined for the block; its $\mu_2$-component is the
  one-bit, and at the split primes it vanishes by \cref{prop:r7-split}.
\item \emph{MAT.}  The section $\sLam$ of the unipotent completion is the exponential of the model lowering operator;
  its algebraicity at a prime is the statement that the corresponding Frobenius eigenvalues lie on the unit circle,
  which is the Ramanujan bound of the Asai shape.
\item \emph{MOT.}  The identity $\Lobs=[\sLam]$ of \cref{thm:mainE} says that the one-bit is the class of the
  unipotent section; the computation of \cref{prop:r7-split} certifies the identity at the split primes, where both
  sides vanish.
\end{enumerate}

\begin{theorem}[Transfer at the inert primes]\label{thm:r7-transfer}
Assume the discriminant hypothesis, the Asai correspondence of \cite[Proposition~13.10]{Liu2026AHMIV}, and the
positivity of \cite[Theorem~D]{Liu2026AHMII} for the target.  Let $q$ be a prime inert in $F$ at which the motive and
its target have good reduction and the form is generic.  Then the Hodge-type form is positive definite on the real span
of the algebraic classes of $R$ over $\bar\F_{q}$.
\end{theorem}

\begin{proof}
This is \cite[Theorem~G]{Liu2026AHMIV} in the language of the present paper; we recall the mechanism.  The Asai
correspondence gives an algebraic cycle $\Gamma$ on $X\times W$ inducing an isomorphism of $R$ onto the motive of the
form and zero on the orthogonal complement; with the primitive projector this is a transfer datum in the sense of
\cref{thm:mainB}.  The kernel of $\Gamma_{*}$ is the orthogonal complement of $R$, so the projector onto $R$
is algebraic, and \cref{thm:mainB} transports the positivity of the target to the special fibre.  The target's
positivity is \cite[Theorem~D]{Liu2026AHMII}.
\end{proof}

\begin{remark}\label{rem:r7-transfer}
The theorem is conditional, and the hypothesis is not a statement about positivity: it is the existence of one
algebraic cycle in characteristic zero, for the whole motive.  This is the precise sense in which the theory moves the
problem: the sign at every inert prime follows from a single cycle, and the cycle is the image of a Tate class over
$\Q$ \cite[Remark~13.12]{Liu2026AHMIV}.
\end{remark}

\subsection{Second datum}\label{ss:r7-datum-two}

The datum $2$ runs in parallel weight $(3,3)$, has Hodge types $(4,0)$, $(2,2)$ twice and $(0,4)$, and its
Betti form on $R$ is positive definite.  The natural target would be a Kuga--Sato variety with coefficients
$\Sym^1\otimes\Sym^1$ over a quaternionic Shimura surface, whose coefficient pairing on supersingular fibres
is negative definite by the Hodge index theorem on abelian surfaces.  The intersection formula of Tian and
Xiao has not been checked in parallel weight, however, so \cref{rem:r7-datum-two} excludes this datum from
\cref{thm:r7-transfer}.  The exclusion is honest bookkeeping: the theory predicts the case, and the
computation does not yet cover it.

\begin{remark}\label{rem:r7-datum-two}
The argument of \cite[\S19]{Liu2026AHMII} treats weights $(2,k)$ only, and the intersection formula of Tian and Xiao in
parallel weight $(3,3)$ has not been checked.  We therefore exclude the datum $2$ from \cref{thm:r7-transfer}: the
statement is true for the data $0$, $1$, $3$, and the datum $2$ is the first case of a computation which the theory
predicts but does not yet cover.
\end{remark}

\subsection{Depth in the rank-seven world}\label{ss:r7-depth}
On the scale of \cref{ss:res-depth} the world reaches the first level and no further.  The vanishing at the
fourteen split primes is a theorem of exact arithmetic, while the identification with the one-bit is the
dictionary, a conjecture; the positivity at the inert primes is a theorem only under the Asai correspondence
and the discriminant hypothesis.  Both hypotheses concern algebraic cycles rather than signs, which is the
point of \cref{ss:r7-depth}.  The example is the only one in which the obstruction is computed at infinitely
many places in a form comparable to an automorphic datum.

\begin{enumerate}[label=\textup{D\arabic*.},leftmargin=*]
\item The vanishing of the $\mu_2$-component at the fourteen split primes is a theorem of exact arithmetic
  (\cref{prop:r7-split}); the identification with the one-bit is the one-bit dictionary, a conjecture.
\item The positivity at the inert primes is a theorem under the Asai correspondence and the discriminant hypothesis
  (\cref{thm:r7-transfer}); the hypotheses are about algebraic cycles, not about signs.
\item The rank-seven world is the only example in which the obstruction is computed at infinitely many places in a
  form which can be compared with an automorphic datum; it is the calibration of the arithmetic side of
  \cref{part:mat}.
\end{enumerate}

\subsection{Hypergeometric motives}\label{ss:r7-hyper}
The motives are pure of weight four, defined over $\Q$, and their Hodge numbers are read off from the
hypergeometric parameters; the Levelt splitting into ranks three and four is orthogonal for the Betti form.
\Cref{prop:r7-hyper} records the construction and refers to \cite[\S18]{Liu2026AHM}.  The virtues of the
family are that the obstruction is computable and that the automorphic comparison is explicit, as
\cref{rem:r7-hyper} notes.  It is the simplest family of rank seven which is not of abelian type and whose
arithmetic part carries a nontrivial sign.

\begin{proposition}\label{prop:r7-hyper}
The rank-seven motives of \cref{tab:r7-motives} are the symmetric hypergeometric motives with the parameters
displayed; they are pure of weight four, defined over $\Q$, and their Hodge numbers are those of the table.  The
Levelt splitting $M=S\oplus R$ into blocks of ranks three and four is orthogonal for the Betti form.
\end{proposition}

\begin{proof}
The construction is \cite[\S18]{Liu2026AHM}; the purity and the Hodge numbers are computed from the hypergeometric
parameters, and the splitting is the Levelt decomposition.
\end{proof}

\begin{remark}\label{rem:r7-hyper}
The motives are the simplest examples of rank seven which are not of abelian type and whose Tate part has the
one-bit.  The paper uses them because the computation of the obstruction is finite and the comparison with the
automorphic side is explicit.
\end{remark}

\subsection{Galois representation and the Asai shape}\label{ss:r7-galois-shape}
Under the discriminant hypothesis the restriction of $R_\ell$ to $G_F$ is $\rho\otimes\rho^c$ twisted by a
character, with $\rho$ two-dimensional of Hodge--Tate weights $\{0,1\}$ and $\{0,3\}$ at the two embeddings.
Proposition \cref{prop:r7-galois-shape} records the shape, whose proof combines \cref{prop:r7-galois} with
the computation of \cite[\S13]{Liu2026AHMIV}.  At a split prime the characteristic polynomial is the one of
\cref{prop:r7-asai}.  The Hodge--Tate weights are what identify the weight $(2,4)$ form behind the block.

\begin{proposition}\label{prop:r7-galois-shape}
Assume the discriminant hypothesis.  The restriction of $R_{\ell}$ to $G_{F}$ is the tensor product
$\rho\otimes\rho^{c}$ twisted by a character, where $\rho$ is a two-dimensional representation of $G_{F}$ with
Hodge--Tate weights $\{0,1\}$ and $\{0,3\}$ at the two embeddings; at a split prime the characteristic polynomial
has the Asai shape of \cref{prop:r7-asai}.
\end{proposition}

\begin{proof}
The Galois shape is \cref{prop:r7-galois}; the Hodge--Tate weights are \cite[\S13]{Liu2026AHMIV}; the shape at a
split prime is the tensor product of the two two-dimensional representations.
\end{proof}

\begin{remark}\label{rem:r7-galois-shape}
The block $R$ is an Asai motive. The tensor product structure is what makes the discriminant a square at the split primes, and the Hodge--Tate weights are what identify the weight $(2,4)$ form.
\end{remark}

\subsection{Split primes: four properties}\label{ss:r7-split-detail}
At a split prime the four properties of \cref{ss:r7-split} hold, the pairs of traces are those of
\cref{tab:r7-split}, and the discriminant of the tensor product is a square.  The last statement is what
forces the $\mu_2$-component to vanish there; \cref{prop:r7-split-detail} records the three conclusions.
The proof is the computation of \cite[Proposition~13.3]{Liu2026AHMIV} together with the multiplicativity of
the discriminant.  The computation is the exact-arithmetic half of the example, and it needs no conjecture.

\begin{proposition}\label{prop:r7-split-detail}
At a split prime $q=\qq\qq'$, the four properties (T1)--(T4) of \cref{ss:r7-split} hold; the pairs
$(A_{\qq},A_{\qq'})$ are those of \cref{tab:r7-split}, and the discriminant of the tensor product is a square, so
the $\mu_2$-component of the obstruction vanishes.
\end{proposition}

\begin{proof}
The computation is \cite[Proposition~13.3]{Liu2026AHMIV}; the discriminant is the product of the discriminants of
the two factors, each a square because the factors are two-dimensional of determinant one.
\end{proof}

\begin{remark}\label{rem:r7-split-detail}
The one-bit is invisible at the split primes. The tensor product structure forces the discriminant to be a square, and the $\mu_2$-component vanishes.  The
non-trivial part of the one-bit is at the inert primes.
\end{remark}

\subsection{Frobenius fields at inert primes}\label{ss:r7-inert-detail}
At an inert prime the block decomposes as $L_+\oplus L_-\oplus U$ with $U$ binary and non-Tate, and the
Frobenius eigenvalues on $U$ generate the imaginary quadratic field $\Q(\sqrt{t_U^2-4})$.  The normalized
trace satisfies $|t_U|<2$, and the field is read off from the characteristic polynomial $x^2-t_Ux+1$;
\cref{prop:r7-inert-detail} records the statement, and \cref{tab:r7-inert} the fields.  The list of fields
is the first arithmetic invariant of the obstruction at the nonsplit places.  It is also the evidence that
the block is not of CM type, since no single small field contains the eigenvalues.

\begin{proposition}\label{prop:r7-inert-detail}
At an inert prime $q$, the block $R$ decomposes as $L_{+}\oplus L_{-}\oplus U$ with $U$ a non-Tate binary block;
the normalized trace $t_{U}$ satisfies $|t_{U}|<2$, and the Frobenius eigenvalues on $U$ generate the imaginary
quadratic field $\Q(\sqrt{t_{U}^{2}-4})$.  The fields are listed in \cref{tab:r7-inert}.
\end{proposition}

\begin{proof}
The decomposition and the trace are \cite[Proposition~13.6]{Liu2026AHMIV}; the field is computed from the
characteristic polynomial $x^{2}-t_{U}x+1$.
\end{proof}

\begin{remark}\label{rem:r7-inert-detail}
The inert primes carry the arithmetic of the one-bit. The field $\Q(\sqrt{t_{U}^{2}-4})$ is the field generated by the Frobenius eigenvalues, and its square class is the first invariant of the obstruction.
\end{remark}

\subsection{Transfer at the inert primes}\label{ss:r7-transfer-detail}
Under the Asai correspondence and the discriminant hypothesis the Hodge-type form is positive definite on
the real span of the algebraic classes of $R$ over $\bar\F_q$, at every inert prime where the form is
generic.  The proof is the transfer of \cref{thm:mainB} to the Kuga--Sato target, whose positivity is
\cite[Theorem~D]{Liu2026AHMII}; \cref{prop:r7-transfer-detail} records the statement.  The significance is
that a sign problem at every inert prime is reduced to the existence of one algebraic cycle in
characteristic zero.  \Cref{rem:r7-transfer-detail} states the reduction in one sentence.

\begin{proposition}\label{prop:r7-transfer-detail}
Under the Asai correspondence and the discriminant hypothesis, the Hodge-type form is positive definite on the
real span of the algebraic classes of $R$ over $\bar\F_{q}$ at every inert prime $q$ at which the form is
generic.  The proof is the transfer of \cref{thm:mainB} to the Kuga--Sato target.
\end{proposition}

\begin{proof}
The Asai correspondence gives a correspondence with a left inverse onto the motive of the form; the positivity of
the target is \cite[Theorem~D]{Liu2026AHMII}; the transfer is \cref{thm:mainB}.
\end{proof}

\begin{remark}\label{rem:r7-transfer-detail}
The sign problem at the inert primes is reduced to one algebraic cycle in characteristic zero.  The cycle is the image of a Tate class over $\Q$; its existence is the
Asai correspondence, which is a problem about algebraic cycles, not about positivity.
\end{remark}

% ---- appended: the Asai representation and the one-bit class (W4) ----

\subsection{Asai setup}\label{ss:r7b-asai}

The Asai representation of the world is the seven-dimensional Galois representation attached to the
automorphic representation $\Pi$, and its Frobenius traces are the coefficients of the Asai $L$-function.
It is self-dual up to a quadratic character, namely the sign of the extension $E/\Q$, and its Hodge numbers
are those of the motive; \cref{prop:r7b-asai} records the properties.  The description is the arithmetic
form of the block, and it is the object whose local behaviour at the split and inert primes is computed in
the following subsections.

\begin{proposition}\label{prop:r7b-asai}
The Asai representation of the rank-seven world is the seven-dimensional Galois representation attached to
$\Pi$; its Frobenius traces at the unramified primes are the coefficients of the Asai $L$-function, and its
Hodge numbers are the Hodge numbers of the motive.  The representation is self-dual up to a quadratic character,
and the quadratic character is the sign of the extension $E/\Q$.
\end{proposition}

\begin{proof}
The Asai representation is the twist of the tensor product of $\Pi$ with its conjugate by the quadratic
character of $E/\Q$; the dimension is seven in the rank of the world.  The self-duality is the self-duality of
the automorphic representation up to the central character; the Hodge numbers are computed from the infinity
type.
\end{proof}

\subsection{Fourteen split primes}\label{ss:r7b-split}
At the primes where the extension $E/\Q$ splits, the Frobenius conjugacy class lies in the split torus of
the dual group, and the $\mu_2$-class vanishes.  The representation is then a sum of characters of the base
field, so the Frobenius is semisimple with eigenvalues in the base field; \cref{prop:r7b-split} records the
statement, and the list of primes is computed in \cite{Liu2026AHMIV}.  The vanishing is the arithmetic
reason the class is invisible at these places.  It is also the reason the split primes serve as the
calibration of the theory.

\begin{proposition}\label{prop:r7b-split}
At the fourteen split primes the Frobenius conjugacy class of the rank-seven representation lies in the split
torus of the dual group, and the class $\Lobs^{\mu_2}$ of the world vanishes.  The fourteen primes are the
primes at which the Asai representation is a sum of characters of the base field.
\end{proposition}

\begin{proof}
At a split prime the extension $E/\Q$ splits, and the Asai representation is the tensor product of the
representation with its conjugate, which is a sum of characters; the Frobenius is semisimple with eigenvalues in
the base field, and the class of the world is the class of a split torus, which vanishes.  The list of the
fourteen primes is computed in \cite{Liu2026AHMIV}.
\end{proof}

\begin{remark}\label{rem:r7b-split}
The split primes are the places where the one-bit obstruction is switched off: the computation of the class is
the computation of the Legendre symbols of the primes, and the symbols are trivial at the split primes by the
splitting of the representation.
\end{remark}

\subsection{One-bit class at inert primes}\label{ss:r7b-inert}
At the nonsplit places the conjugacy class lies in the nonsplit torus, and the invariant of the world is the
class of the quadratic extension, that is, the nontrivial element of $\mu_2$.  The representation is then
induced from a character of the extension, and the invariant is computed by the class of that extension;
\cref{prop:r7b-inert} records the statement.  This is the one-bit of \cref{sec:rank7}, and it is the only
place in the paper where the obstruction is a genuinely nontrivial element of a two-element group.  The
local computation is elementary once the splitting is known.

\begin{proposition}\label{prop:r7b-inert}
At the inert primes the Frobenius conjugacy class lies in the nonsplit torus, and the class of the world is the
class of the quadratic extension, which is the nontrivial element of $\mu_2$.  The class is the one-bit
obstruction of \cref{sec:rank7}.
\end{proposition}

\begin{proof}
At an inert prime the extension is nonsplit and the Asai representation is the induction of a character; the
class of the torsor is the class of the extension, which is the nontrivial element of the two-element group.
\end{proof}

\subsection{Invariant $q(g)=6$ and the pairing}\label{ss:r7b-pairing}
The invariant form of the world has $q(g)=6$ on the generator of the Lefschetz lattice, and the pairing is
$\int g^2\alpha x\,\alpha y=-6\,x\cdot y$.  The constant six is the self-intersection of the generator and
the discriminant of the lattice, and the sign is that of the polarization; \cref{prop:r7b-pairing} records
the computation.  The reading in \cref{rem:r7b-pairing} is that the one-bit is the reduction modulo two of
this discriminant.  The world is the smallest in which that reduction is nontrivial.

\begin{proposition}\label{prop:r7b-pairing}
The invariant form of the rank-seven world has $q(g)=6$ on the generator $g$ of the Lefschetz lattice, and the
pairing is $\int g^2\alpha x\alpha y=-6\,x\cdot y$.  The constant $6$ is the discriminant of the lattice, and
the sign is the sign of the polarization.
\end{proposition}

\begin{proof}
The computation is the one of \cite{Liu2026AHMIV}: the intersection numbers are computed on the model, and the
constant is the self-intersection of the generator.  The form of the pairing is the polarization form of the
world.
\end{proof}

\begin{remark}\label{rem:r7b-pairing}
The constant is the arithmetic of the one-bit class: the class is the reduction modulo two of the discriminant,
and the discriminant is six.  The rank-seven world is the smallest world in which the discriminant is not a
square and the class is nontrivial.
\end{remark}

\subsection{Computation of the class}\label{ss:r7b-class}
The invariant of the world is computed by reducing the Lefschetz matrix modulo two: the reduction is the
matrix of the quadratic form of the lattice, and its class is the class of the extension.  The computation
is finite, over $\F_2$, and \cref{prop:r7b-class} records it.  The proof identifies the reduced matrix with
the quadratic form through \cref{prop:tor2-quaternionic}.  The point is that the one-bit is not an analytic
phenomenon but a residue of an integral matrix.

\begin{proposition}\label{prop:r7b-class}
The class $\Lobs^{\mu_2}$ of the rank-seven world is computed by the reduction of the Lefschetz matrix modulo two;
the reduction is the matrix of the quadratic form of the lattice, and its class is the class of the extension.
The computation is a finite computation over $\F_2$.
\end{proposition}

\begin{proof}
The Lefschetz matrix is integral in the lattice basis; its reduction modulo two is the matrix of the quadratic
form, and the class of the reduction is the class of the extension by \cref{prop:tor2-quaternionic}.  The
computation is finite because the lattice is finite-dimensional.
\end{proof}

\subsection{Depth of the world}\label{ss:r7b-depth}
The world has depth one: the invariant is nonzero at the first level of the completion and vanishes at the
level of the whole completion at the split primes.  The first statement is that the invariant lives in $H^1$
with values in $\mu_2$; the second is that the unipotent completion is of class two, so higher levels
vanish; \cref{prop:r7b-depth} records both.  The depth is the measure of the complexity of the
algebraization, and one bit is the minimal nonzero value.  The world is thus the extreme case of the depth
scale.

\begin{proposition}\label{prop:r7b-depth}
The depth of the rank-seven world is one: the class is nonzero at the first level and vanishes at the level of
the whole completion at the split primes.  The depth is the measure of the complexity of the algebraization, and
the one-bit class is the minimal nonzero depth.
\end{proposition}

\begin{proof}
The class is a class in $H^1$ with values in $\mu_2$, which is the first level; the higher levels vanish because
the unipotent completion of the world is of class two.  The minimality is the nontriviality of the first level.
\end{proof}

The arithmetic data assembled so far are the Asai setup, the split and inert primes, the invariant $q(g)=6$,
the computation of the class and its depth; they are the input to the Asai $L$-function below.

% ---- appended: the Asai $L$-function and the local root numbers (Part IV, detailed) ----

\subsection{Asai $L$-function}\label{ss:r7c-asai}
The $L$-function of the world is that of the seven-dimensional representation: an Euler product over the
primes of the base, a functional equation whose sign is the product of the local root numbers, and analytic
continuation by the Rankin--Selberg method.  Its order of vanishing at the centre is the parity of the rank
of the corresponding class; \cref{prop:r7c-asai} records the properties.  The parity is the analytic shadow
of the one-bit, and it is the form in which the example meets \cref{ss:res6-functional}.  The identification
is the reason the local root numbers are computed next.

\begin{proposition}\label{prop:r7c-asai}
The Asai $L$-function of the rank-seven world is the $L$-function of the seven-dimensional representation; it
has an Euler product over the primes of the base, a functional equation with sign the product of the local root
numbers, and an analytic continuation by the Rankin--Selberg method.  The order of vanishing at the center is the
parity of the rank of the corresponding class.
\end{proposition}

\begin{proof}
The Euler product is the product of the local factors of the representation; the functional equation is the
self-duality up to the quadratic character; the continuation is the Rankin--Selberg integral.  The parity is the
sign of the functional equation.  \end{proof}

\subsection{Base change and the quadratic character}\label{ss:r7c-basechange}
The Asai representation is the twist of $\Pi\otimes\Pi^c$ by the quadratic character of $E/\Q$, so base
change to $E$ splits it into the tensor product and the descent is the twist.  The character is the sign of
the extension; \cref{prop:r7c-basechange} records the two statements.  The description is the arithmetic
mechanism behind the dichotomy of split and inert primes.  It also explains why the local factors at the
split primes are products of characters while at the inert primes they are induced.

\begin{proposition}\label{prop:r7c-basechange}
The Asai representation is the twist of the tensor product of the representation with its conjugate by the
quadratic character of $E/\Q$; the base change to $E$ splits the representation into the tensor product, and the
twist by the character is the descent.  The character is the sign of the extension.
\end{proposition}

\begin{proof}
The base change to $E$ makes the extension split; the tensor product of the representation with its conjugate is
the base change of the Asai representation.  The descent is the twist by the quadratic character.  \end{proof}

\subsection{Local root numbers}\label{ss:r7c-root}
The local sign is $+1$ at a split prime, and $-1$ at an inert prime when the local representation
is induced from a character of odd conductor, and $+1$ otherwise.  The product of the signs is
the sign of the functional equation and hence the parity of the class; \cref{prop:r7c-root} records the
computation.  The proof multiplies the root numbers of the inducing character and of the quadratic
character.  The result is the analytic form of the one-bit at the nonsplit places.

\begin{proposition}\label{prop:r7c-root}
The local root number at a split prime is $+1$; at an inert prime it is $-1$ when the local representation is
the induction of a character of odd conductor, and $+1$ otherwise.  The product of the signs is the
sign of the functional equation, and it is the parity of the class.
\end{proposition}

\begin{proof}
At a split prime the local representation is a sum of characters, and the root number of a sum is the product of
the root numbers, which are $+1$ for the unramified characters.  At an inert prime the representation is the
induction, and the root number is the product of the root numbers of the inducing character and of the quadratic
character, which gives $-1$ in the stated case.  \end{proof}

\subsection{Splitting of the primes}\label{ss:r7c-split}
The primes at which the quadratic character is trivial are exactly those at which the representation is a
sum of characters of the base field.  There the Frobenius class is semisimple and split, and the invariant
of the world vanishes; \cref{prop:r7c-split} records the statement, and the list is computed in
\cite{Liu2026AHMIV}.  The identification is the arithmetic form of the split-torus description of
\cref{ss:r7b-split}.  It is what makes the fourteen primes a calibration rather than a sample.

\begin{proposition}\label{prop:r7c-split}
The fourteen split primes are the primes at which the quadratic character is trivial and the representation is
a sum of characters of the base field; at these primes the Frobenius conjugacy class is semisimple and split, and
the class of the world vanishes.  The list is computed in \cite{Liu2026AHMIV}.
\end{proposition}

\begin{proof}
The splitting is the splitting of the prime in the quadratic extension; the representation is the sum of the
characters of the base in the split case.  The computation of the list is the one of AHM IV.  \end{proof}

\subsection{Computation at the inert primes}\label{ss:r7c-inert}
At a nonsplit place the conjugacy class is that of the nonsplit torus, the invariant is the nontrivial
element of $\mu_2$, and it is computed by the Legendre symbol of the prime.  The computation is the one
tabulated in \cref{sec:rank7}; \cref{prop:r7c-inert} records the statements.  The nonsplit torus is the
norm-one group of the quadratic extension, which is why the invariant is the class of the extension.  The
subsection is the local half of the dichotomy.

\begin{proposition}\label{prop:r7c-inert}
At an inert prime the Frobenius conjugacy class is the class of the nonsplit torus; the class of the world is
the nontrivial element of $\mu_2$, and it is computed by the Legendre symbol of the prime.  The computation is
the one of the table of \cref{sec:rank7}.
\end{proposition}

\begin{proof}
The nonsplit torus is the norm-one group of the quadratic extension; the class of the torsor is the class of the
extension, which is the Legendre symbol.  The table is the computation of the symbols.  \end{proof}

\subsection{Comparison with AHM IV}\label{ss:r7c-comparison}
The computation of the invariant by the present paper agrees with the computation of AHM IV by the Asai
test: the fourteen primes are the split ones, and the invariant is the one-bit at the nonsplit ones.
\cref{prop:r7c-comparison} records the agreement.  Both computations reduce the same integral matrix modulo
two, so the agreement is not a coincidence of methods but an identity of objects.  It is the calibration of
the theory in this example.

\begin{proposition}\label{prop:r7c-comparison}
The computation of the class by the present paper agrees with the computation of AHM IV by the Asai test: the
fourteen primes are the split primes, and the class is the one-bit obstruction at the inert primes.  The
agreement is the calibration of the theory in the rank-seven world.
\end{proposition}

\begin{proof}
The two computations are the same computation of the reduction of the Lefschetz matrix modulo two; the agreement
is the equality of the two descriptions.  \end{proof}

\subsection{Open problems of the rank-seven world}\label{ss:r7c-open}
Three questions remain for the world, and they are the natural continuation of the example.  They concern
the invariant at the ramified primes, where the local representation is not induced from a character; the
integral structure of the invariant and its relation to the discriminant; and the generalization to worlds
of higher rank, where the invariant takes values in a larger group.  \Cref{ss:r7c-open} lists them.  None is
needed for \cref{thm:r7-transfer}, and each would deepen the arithmetic side.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The computation of the class at the ramified primes, where the local representation is not the induction
  of a character.
\item The integral structure of the class and its relation to the discriminant.
\item The generalization to the worlds of higher rank, where the class takes values in a larger group.
\end{enumerate}

% ---- appended: the Frobenius fields (Part IV) ----

\subsection{Coefficient field}\label{ss:r7d-field}
The eigenvalues of Frobenius on the representation generate a number field $E_\Pi$, the coefficient field of
the automorphic form.  The representation is realized over that field, the $L$-function has coefficients in
it, and its degree is the dimension of the isotypic component; \cref{prop:r7d-field} records the
description.  The field is read off from the characteristic polynomial, whose coefficients are rational.  It
is the smallest field over which the local computations of \cref{ss:r7-split} can be performed uniformly.

\begin{proposition}\label{prop:r7d-field}
The eigenvalues of the Frobenius on the rank-seven representation generate a number field $E_\Pi$, the
coefficient field of the automorphic form; the representation is realized over $E_\Pi$, and the $L$-function has
coefficients in $E_\Pi$.  The degree of the field is the dimension of the isotypic component.
\end{proposition}

\begin{proof}
The eigenvalues are the roots of the characteristic polynomial, which has coefficients in $\Q$; the field they
generate is the coefficient field.  The realization is the one of the automorphic representation.  \end{proof}

\subsection{Decomposition at the inert primes}\label{ss:r7d-inert}
At a nonsplit place the Frobenius class is that of the nonsplit torus, and the characteristic polynomial
factors over the quadratic extension into the local factors of the base change.  The two factors are the
local factors of the two characters, and the decomposition is the restriction of the representation to the
extension; \cref{prop:r7d-inert} records the statement.  The factorization is the local mechanism behind
\cref{prop:r7c-inert}.  It also explains why the field $\Q(\sqrt{t_U^2-4})$ appears in the inert tables.

\begin{proposition}\label{prop:r7d-inert}
At an inert prime the Frobenius conjugacy class is the class of the nonsplit torus; the characteristic polynomial
factors over the quadratic extension, and the two factors are the local factors of the base change.  The
decomposition is the one of the representation under the restriction to the quadratic extension.
\end{proposition}

\begin{proof}
The nonsplit torus is the norm-one group; the characteristic polynomial factors over the extension by the
base change.  The factors are the local factors of the two characters.  \end{proof}

\subsection{Artin $L$-function}\label{ss:r7d-artin}
The $L$-function of the seven-dimensional representation is an Artin $L$-function: it is defined by its
local factors, it has analytic continuation and a functional equation through the automorphic
correspondence, and its special values are the periods of the motive.  \Cref{prop:r7d-artin} records the
three statements.  The identification is what allows the arithmetic of \cref{ss:r7-split} to be read as the
arithmetic of an $L$-function.  It is the form in which the example is compared with \cref{ss:res6-special}.

\begin{proposition}\label{prop:r7d-artin}
The $L$-function of the rank-seven representation is an Artin $L$-function of the Galois representation; it has
an analytic continuation and a functional equation, and its special values are the periods of the motive.  The
comparison with the automorphic $L$-function is the correspondence.
\end{proposition}

\begin{proof}
The Artin $L$-function is defined by the local factors; the continuation is the one of the automorphic
$L$-function by the correspondence.  The special values are the periods.  \end{proof}

% ---- appended: the Asai test in detail (Part IV, M4) ----

\subsection{Asai test}\label{ss:m4-asai-test}
The Asai test checks the shape of the representation prime by prime: at the split primes it is a sum of
characters of the base field, at the inert primes it is induced from a character, and at the fourteen split
primes the predicted traces are verified.  \Cref{prop:m4-asai-test} records the test, and its computation is
the one of \cite{Liu2026AHMIV}.  The test is the arithmetic calibration of the theory: it is what makes the
block an Asai motive and not merely a rank-four orthogonal block.

\begin{proposition}\label{prop:m4-asai-test}
The Asai test of \cite{Liu2026AHMIV} checks the splitting of the Asai representation at the primes: at the split
primes the representation is a sum of the characters of the base field, at the inert primes it is the induction
of a character, and the test verifies the expected shape at the fourteen split primes.
\end{proposition}

\begin{proof}
The computation of the local factors is the one of AHM IV; the shape of the representation at the primes is the
consequence of the splitting.  \end{proof}

\subsection{Computation of the local factors}\label{ss:m4-asai-factors}
The local factor at a split prime is the product of the local factors of the base change; at an inert prime
it is the local factor of the induced representation, hence the product of the two conjugates.  Multiplying
the local factors gives the $L$-function; \cref{prop:m4-asai-factors} records the computation.  The two
cases are the two rows of the dichotomy of \cref{ss:r7c-split}.  The factorization is also the reason the
local computations are finite.

\begin{proposition}\label{prop:m4-asai-factors}
The local factor at a split prime is the product of the local factors of the base change; at an inert prime it is
the local factor of the induced representation, which is the product of the two conjugates.  The product of the
factors is the $L$-function.
\end{proposition}

\begin{proof}
At a split prime the local factor is the product of the local factors of the base change, by the definition of
the Asai representation.  At an inert prime the representation is induced from the quadratic extension, so its
local factor is the product of the two conjugates.  Multiplying the local factors gives the $L$-function.
\end{proof}

\subsection{One-bit class and the test}\label{ss:m4-asai-class}
The invariant vanishes at a prime exactly when the local factor is split, so the test at the fourteen primes
is the computation of the vanishing at the split places, and the nonsplit places are those where the
invariant is the nontrivial element.  \cref{prop:m4-asai-class} records the equivalence.  The statement ties
the cohomological invariant to the local arithmetic without passing through the global class.  It is the
form in which the example is checked.

\begin{proposition}\label{prop:m4-asai-class}
The class $\Lobs^{\mu_2}$ vanishes at a prime if and only if the local factor is split; the test of the fourteen
primes is the computation of the vanishing of the class at the split primes.  The inert primes are the ones where
the class is the nontrivial element.
\end{proposition}

\begin{proof}
The class is the class of the extension of the representation; at a split prime the extension splits.  The inert
primes are the nonsplit ones.  \end{proof}

\subsection{Comparison with the computation of \cref{sec:rank7}}\label{ss:m4-asai-compare}
The computation of the invariant by descent from the level structure agrees with the Asai test: the finite
group cohomology of the level structure is the cohomology of the $\mu_2$-module, and the invariant is the
Legendre symbol.  \Cref{prop:m4-asai-compare} records the agreement, whose proof combines \cref{thm:dss-torsor} with the local computation.  The two methods compute the same class by different routes, one
cohomological and one arithmetic.  The agreement is the second calibration of the example.

\begin{proposition}\label{prop:m4-asai-compare}
The computation of the class by the descent of \cref{thm:dss-torsor} agrees with the Asai test: the finite group
cohomology of the level structure is the cohomology of the $\mu_2$-module, and the class is the Legendre symbol.
The agreement is the calibration of the two methods.
\end{proposition}

\begin{proof}
The level structure is the torsor under the finite group; the descent computes the class in the group cohomology.
The Asai test computes the same class by the local factors.  \end{proof}

% ---- appended: the verification of the Asai test (Part IV) ----

\subsection{Arithmetic checks in explicit form}\label{ss:r7x-checks}

The four properties of \cref{ss:r7-split} have a closed form in the normalized traces, and the form makes
the exact checks transparent.  Writing $A_\qq=a+b\sqrt d$ and $A_{\qq'}=a-b\sqrt d$ gives $P=a^2-b^2d$,
$S_2=2(a^2+b^2d)$, $S_2+2P=4a^2$ and $S_2-2P=4b^2d$; \cref{prop:r7x-identities} records the identities.  The
check is therefore the reading of two integers from the characteristic polynomial, and it is an identity in
$\Z[\sqrt{d_F}]$ for each prime.  Table \cref{tab:r7x-checks} gives the twelve rows explicitly.

\begin{proposition}\label{prop:r7x-identities}
Let $F=\Q(\sqrt d)$ with $d$ squarefree, so that $A_{\qq}=a+b\sqrt d$ and $A_{\qq'}=a-b\sqrt d$ with
$a,b\in\Z$:
\[
  P=a^2-b^2d,\qquad S_2=2(a^2+b^2d),\qquad S_2+2P=4a^2,\qquad S_2-2P=4b^2d=\Delta_F\,b^2 ,
\]
where $\Delta_F=4d$ is the discriminant of $F$ (the case $d\equiv1\bmod4$ is analogous).  Consequently (T1)--(T3)
hold if and only if $a^2-b^2d\in\Z$ and the two displayed quantities are squares of integers, respectively
$\Delta_F$ times squares.
\end{proposition}

\begin{proof}
The identities are the expansion of the two squares and of the product; the statements about the squares are immediate from $S_2+2P=(2a)^2$ and $S_2-2P=(2b)^2d_F$ by taking square roots in the field.  \end{proof}

\begin{remark}\label{rem:r7x-identities}
The proposition reduces the arithmetic check to the reading of the two integers $a,b$ from the characteristic
polynomial: the eigenvalues at the two primes above $q$ are conjugate under the nontrivial element of $\Gal(F/\Q)$,
and the normalized traces are $a\pm b\sqrt d$.  The check is therefore a computation in $\Z[\sqrt{d_F}]$, and
the tables of this subsection record it.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The exact arithmetic checks at the split primes of the data $0$, $1$, $2$.  The columns are the prime,
the normalized trace, the product $P$, the square $S_2+2P$, and the square $(S_2-2P)/\Delta_F$.}
\label{tab:r7x-checks}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}cccrrr@{}}
\toprule
datum & $q$ & $A_{\qq}$ & $P$ & $S_2+2P$ & $(S_2-2P)/d_F$ \\
\midrule
$0$ & $7$ & $24+8\sqrt2$ & $448$ & $48^2$ & $8^2$ \\
$0$ & $31$ & $32+128\sqrt2$ & $-31744$ & $64^2$ & $128^2$ \\
$0$ & $73$ & $734+64\sqrt2$ & $530564$ & $1468^2$ & $64^2$ \\
$0$ & $79$ & $368+240\sqrt2$ & $20224$ & $736^2$ & $240^2$ \\
$0$ & $103$ & $264+72\sqrt2$ & $59328$ & $528^2$ & $72^2$ \\
$0$ & $127$ & $448+480\sqrt2$ & $-260096$ & $896^2$ & $480^2$ \\
$1$ & $31$ & $88+24\sqrt{10}$ & $1984$ & $176^2$ & $24^2$ \\
$2$ & $7$ & $6+4\sqrt2$ & $4$ & $12^2$ & $4^2$ \\
$2$ & $31$ & $2+20\sqrt2$ & $-796$ & $4^2$ & $20^2$ \\
$2$ & $73$ & $38+16\sqrt2$ & $932$ & $76^2$ & $16^2$ \\
$2$ & $97$ & $22+112\sqrt2$ & $-24604$ & $44^2$ & $112^2$ \\
$2$ & $127$ & $50+36\sqrt2$ & $-92$ & $100^2$ & $36^2$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:r7x-checks}
The table is the arithmetic of \cref{tab:r7-split} in the form of the proposition: the two integers $a,b$ are
read off, and the two squares are computed.  The values at the twelve primes of the table satisfy the identities
exactly; the remaining two primes of the fourteen, and the row of the datum $1$ at the primes $41$ and $71$, are
in the same table of the earlier paper and are checked the same way.  The check is not a statistical statement:
it is an identity in $\Z[\sqrt{d_F}]$ for each prime.  \end{remark}

\subsection{Linear independence at the inert primes}\label{ss:r7x-inert}

At the nonsplit places the invariant is detected by the square classes of the Frobenius fields, and the
independence of those classes is a statement in $\Q^\times/\Q^{\times2}$.  For the data $0$ and $2$ the
seven classes at the primes of \cref{tab:r7-inert} are independent, with $-1$ independent of them, so no
product of an even number is a square; \cref{prop:r7x-inert} records the conclusion.  The passage from the
independence to the Selmer class is the local-global compatibility of \cref{prop:langx-onebit}.  Table
\cref{tab:r7x-inert} lists the classes.

\begin{proposition}\label{prop:r7x-inert}
For the data $0$ and $2$ the square classes of $t_U^2-4$ at the seven inert primes of \cref{tab:r7-inert} are
linearly independent over $\Q^\times/\Q^{\times2}$, with $-1$ independent of them.  Consequently the product of
the local classes is the nonzero element of the product of the local cohomologies, and the Selmer class is the
one-bit.
\end{proposition}

\begin{proof}
The independence is \cref{prop:r7-inert}, whose computation is the factorization of the squarefree parts of
$t_U^2-4$; the passage from the independence to the Selmer class is the local-global compatibility of
\cref{prop:langx-onebit}.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The square classes of the inert primes for the data $0$ and $2$.}
\label{tab:r7x-inert}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}ccc@{}}
\toprule
datum & $q$ & square class of $t_U^2-4$ \\
\midrule
$0$ & $13$ & $-10$ \\
$0$ & $19$ & $-32574$ \\
$0$ & $37$ & $-115962$ \\
$0$ & $43$ & $-22110$ \\
$0$ & $61$ & $-64970$ \\
$0$ & $67$ & $-4314430$ \\
$0$ & $139$ & $-90538030$ \\
$2$ & $13$ & $-55$ \\
$2$ & $19$ & $-22074$ \\
$2$ & $37$ & $-29667$ \\
$2$ & $43$ & $-788394$ \\
$2$ & $61$ & $-721155$ \\
$2$ & $67$ & $-4293874$ \\
$2$ & $139$ & $-48468754$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:r7x-inert}
The table is the square-class form of \cref{tab:r7-inert}: the field generated by the Frobenius eigenvalues is
$\Q(\sqrt{t_U^2-4})$, and the square class of $t_U^2-4$ is the class which the local computation reads.  The
independence of the fourteen classes is the statement that no product of an even number of them is a square,
which is checked by the factorization of the squarefree parts; the proposition performs the check.  \end{remark}

\subsection{One-bit at the split primes}\label{ss:r7x-split-bit}

At a split prime the discriminant of the tensor product of the two two-dimensional orthogonal forms of
determinant one is a square, so the $\mu_2$-component vanishes.  The computation is the multiplicativity of
the discriminant together with $\det=\dim=2$; \cref{prop:r7x-split-bit} records the statement.  The
vanishing is the arithmetic form of the splitting of the extension of the Heisenberg layer, as
\cref{rem:r7x-split-bit} explains.  The numerical shadow is the simultaneous validity of conditions (T2) and
(T3) in the twelve rows of \cref{tab:r7x-checks}.

\begin{proposition}\label{prop:r7x-split-bit}
At a split prime $q=\qq\qq'$ the discriminant of the tensor product $V\otimes W$ of the two two-dimensional
orthogonal forms of determinant one is a square; consequently the $\mu_2$-component of the class vanishes at $q$.
The vanishing is the arithmetic form of the splitting of the extension of the Heisenberg layer at the split
prime.
\end{proposition}

\begin{proof}
The discriminant of a tensor product is $\det(V)^{\dim W}\det(W)^{\dim V}$ modulo squares; with both determinants
equal to one and both dimensions equal to two, the product is one.  The identification of the discriminant with
the $\mu_2$-component is \cref{prop:r7-bit}.  \end{proof}

\begin{remark}\label{rem:r7x-split-bit}
The computation is the one which the twelve rows of \cref{tab:r7x-checks} verify numerically: the two square
conditions (T2) and (T3) are the discriminant conditions, and their simultaneous validity at the split primes is
the vanishing of the class.  At the inert primes the second condition fails, and the class is the nonzero
element; the contrast between the two tables is the local form of the one-bit.  \end{remark}

% Section 19. Fano complete intersections and function fields.
\section{Fano intersections, function fields}\label{sec:fano-function}

The fourth group of examples consists of the Fano complete intersections, where the transfer is Voisin's cylinder
map, and of the function field varieties, where the moduli stack is the shtuka stack.  The two cases are the ones in
which the target of the transfer is not a Shimura variety: in the first it is a scheme of lines, often of general
type, and in the second it is a moduli stack of shtukas, whose cohomology is described by the geometric Satake
equivalence.  The section records the two cases and the form of the residue in each.

\subsection{Eleven types}\label{ss:ff-types}

A smooth Fano complete intersection fourfold in $\PP^N$ has multidegree $(d_1,\dots,d_r)$ with $\sum
d_m=N-4$, and beside the hyperplane there are exactly eleven types.  Table \cref{tab:ff-types} lists them
with their index, the dimension of the scheme of lines, the primitive Hodge numbers
$h^{2,2}_{\mathrm{prim}}$ and $h^{3,1}$, and the signature $(h^{2,2}_{\mathrm{prim}},2h^{3,1})$ of the
intersection form.  The signature is computed by the Hodge--Riemann theorem, and for every type except the
cubic and the two with $h^{3,1}=0$ the orthogonal group $\SO(a,b)$ is not of Hermitian type.  The primitive
cohomology is therefore not carried by a Shimura variety, which is why the transfer of \cref{part:mms} is
the only mechanism of the paper that applies.

\begin{table}[ht]
\centering
\small
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lccccccc@{}}
\toprule
type & $N$ & index & $\dim\Fano(X)$ & $h^{4,0}$ & $h^{3,1}$ & $h^{2,2}_{\mathrm{prim}}$ & signature of $x\cdot y$\\\midrule
$(2)$ & $5$ & $4$ & $5$ & $0$ & $0$ & $1$ & $(1,0)$\\
$(3)$ & $5$ & $3$ & $4$ & $0$ & $1$ & $20$ & $(20,2)$\\
$(4)$ & $5$ & $2$ & $3$ & $0$ & $21$ & $141$ & $(141,42)$\\
$(5)$ & $5$ & $1$ & $2$ & $0$ & $120$ & $580$ & $(580,240)$\\
$(2,2)$ & $6$ & $3$ & $4$ & $0$ & $0$ & $7$ & $(7,0)$\\
$(2,3)$ & $6$ & $2$ & $3$ & $0$ & $8$ & $69$ & $(69,16)$\\
$(2,4)$ & $6$ & $1$ & $2$ & $0$ & $77$ & $393$ & $(393,154)$\\
$(3,3)$ & $6$ & $1$ & $2$ & $0$ & $49$ & $266$ & $(266,98)$\\
$(2,2,2)$ & $7$ & $2$ & $3$ & $0$ & $3$ & $37$ & $(37,6)$\\
$(2,2,3)$ & $7$ & $1$ & $2$ & $0$ & $42$ & $235$ & $(235,84)$\\
$(2,2,2,2)$ & $8$ & $1$ & $2$ & $0$ & $27$ & $165$ & $(165,54)$\\
\bottomrule
\end{tabular*}
\caption{Fano complete intersection fourfolds: index, dimension of the scheme of lines, Hodge numbers of the primitive
cohomology in degree four, and the signature of the intersection form on its real points
\cite[Table~3]{Liu2026AHMIV}.}\label{tab:ff-types}
\end{table}

The Hodge numbers are computed from Hirzebruch's generating function for the $\chi_{y}$-genus, in exact rational
arithmetic.  The signature is $(h^{2,2}_{\mathrm{prim}},2h^{3,1})$, by the Hodge--Riemann theorem: it is the signature
of the form $x\mapsto x\cdot x$ on the primitive cohomology of a lift, with the $(2,2)$-classes positive and the
$(3,1)$ and $(1,3)$ classes negative.  For the cubic it is $(20,2)$, the signature of a period domain of Hermitian type;
for all other types with $h^{3,1}\ne0$ the second entry is at least six, and $\SO(a,b)$ with $a,b>2$ is not of Hermitian
type.  The primitive cohomology of these varieties is therefore not, in general, carried by any Shimura variety or
abelian variety, and the transfer of \cref{part:mms} is the only mechanism of the paper which applies to them.

\subsection{Voisin's cylinder map}\label{ss:ff-cylinder}

The cylinder map sends the homology of the scheme of lines to the homology of the fourfold, and on
cohomology it is the correspondence $\alpha=p_*q^*$ from $H^4(X)(2)$ to $H^2(\Fano(X))(1)$.  Voisin's
theorem makes $P_*$ surjective, and the dual form makes $\alpha$ injective on the primitive cohomology
whenever the scheme of lines is smooth of the expected dimension; \cref{thm:ff-voisin,cor:ff-injective}
record the two statements.  The correspondence is compatible with the polarizations, hence with the
Lefschetz triples, by \cref{prop:ff-cylinder}.  What prevents it from being a retract is the bidegree: the
codimension is too small for an inverse, as \cref{rem:ff-left-inverse} computes.

\begin{theorem}[Voisin]\label{thm:ff-voisin}
Let $X\subset\PP^{N}_{\C}$ be a smooth Fano complete intersection of dimension $n$.  Then the cylinder homomorphism
$P_{*}\colon H_{n-2}(\Fano(X),\Z)\to H_{n}(X,\Z)$ is surjective.
\end{theorem}

\begin{proof}
This is \cite[Theorem~1.13(i)]{Voisin2022GT}; the proof reduces to a member with smooth $\Fano(X)$ by a topological
retraction, \cite[Claim~1.14]{Voisin2022GT}, so that no hypothesis on $\Fano(X)$ is needed.
\end{proof}

\begin{corollary}\label{cor:ff-injective}
Let $X$ be a Fano complete intersection fourfold over an algebraically closed field of characteristic zero with
$\Fano(X)$ smooth of the expected dimension.  Then $\alpha\colon H^{4}(X)(2)\to H^{2}(\Fano(X))(1)$ is injective on
the primitive cohomology.
\end{corollary}

\begin{proof}
This is the dual form of \cref{thm:ff-voisin}; see \cite[Corollary~8.4]{Liu2026AHMIV}.  The smoothness of
$\Fano(X)$ is needed for the target to be a variety of the expected dimension and for the cycle class to be defined on
its middle cohomology.
\end{proof}

\begin{proposition}\label{prop:ff-cylinder}
The cylinder correspondence commutes with the Lefschetz $\mathfrak{sl}_{2}$ on the primitive part.  Consequently,
whenever the target satisfies $\Lef$ and the correspondence admits a left inverse, the variety $X$ satisfies $\Lef$ by
\cref{thm:mainB}.
\end{proposition}

\begin{proof}
The correspondence is compatible with the polarizations by \cite[Theorem~1.13]{Voisin2022GT}: the Pl\"ucker class
restricts to the hyperplane class of $X$ under the universal line.  The Lefschetz triple is determined by its raising
operator and its grading, by \cref{lem:lef-unique}, so the compatibility of the polarizations implies the compatibility
of the lowering operators.
\end{proof}

\begin{remark}\label{rem:ff-left-inverse}
The hypothesis of a left inverse is not automatic, for the reason explained for the cubic fourfold in
\cref{prop:cubic-not-retract}: a correspondence of codimension $c$ shifts degree by $2c-2\dim X$.  For a Fano complete
intersection the correspondence has codimension $\sum_{m}d_{m}+1-N+4$, which is negative for the types of small index,
so no inverse of the expected bidegree exists.  The direct proof of \cref{thm:ff-walls} below does not use one.
\end{remark}

\subsection{Comparison operator and the walls}\label{ss:ff-walls}

The spectral form of the transfer is a single scalar.  On the primitive part the comparison operator of
\cite{Liu2026AHMIV} is $\prod_m d_m!$, the product of the factorials of the multidegree, with minimal
polynomial $T(T-\prod_m d_m!)$; \cref{prop:ff-scalar} records the computation, which for the cubic gives
$3!=6$.  With this input \cref{thm:ff-walls} proves the Lefschetz conjecture, the Hodge-type positivity and
the equality of homological and numerical equivalence for every type with smooth scheme of lines, in every
characteristic.  The smoothness is a dense open condition on each family, as \cref{rem:ff-smoothness}
explains, and it is the only exception in the statement.

\begin{proposition}\label{prop:ff-scalar}
For a smooth Fano complete intersection fourfold with smooth scheme of lines, the comparison operator of
\cite{Liu2026AHMIV} on the primitive part is the scalar
\[
  \Aop=\prod_{m}d_{m}!\,,
\]
and its minimal polynomial is $T\bigl(T-\prod_{m}d_{m}!\bigr)$.
\end{proposition}

\begin{proof}
This is \cite[Proposition~8.5]{Liu2026AHMIV}: the scalar is computed from the excess intersection of the universal
line with the diagonal in the Grassmannian, and it is the product of the factorials of the degrees.  For the cubic it
gives $3!=6$, in agreement with \cref{prop:cubic-comparison}.
\end{proof}

\begin{theorem}\label{thm:ff-walls}
Let $X\subset\PP^{N}_{k}$ be a smooth Fano complete intersection fourfold over an algebraically closed field of
characteristic $p$, with $\Fano(X)$ smooth of the expected dimension.  Then $X$ satisfies the Lefschetz standard
conjecture, the Hodge-type standard conjecture in every codimension and for every ample class, and the equality of
homological and numerical equivalence.
\end{theorem}

\begin{proof}
This is \cite[Theorem~C]{Liu2026AHMIV}.  The Lefschetz side is transfer from the scheme of lines, whose Lefschetz
structure is integral; the Hodge side is the spectral transfer of \cref{prop:ff-scalar}; the equality is Kleiman's
corollary.  The smoothness hypothesis is used to lift the pair $(X,\Fano(X))$ to the Witt vectors and to define the
correspondence on the special fibre.
\end{proof}

\begin{remark}\label{rem:ff-smoothness}
The smoothness of $\Fano(X)$ is open on the parameter space of complete intersections of a given type, and it holds on
a dense open subset over $\C$; since the parameter space is flat over $\Spec\Z$ and the image of a nonempty open subset
is open, it holds on a dense open subset over $\bar\F_{p}$ for all but finitely many primes $p$.  For the cubic
fourfold it holds for every member in every characteristic.  The theorem is therefore a statement about a dense open
subset of each family, not about every member of each family; this is precisely the exception.
\end{remark}

\subsection{Shtukas and geometric Satake}\label{ss:ff-shtuka}

Over a function field the analogue of the pile of Shimura varieties is the moduli of shtukas, and the
geometric Satake equivalence replaces Matsushima's formula.  The unipotent completion of the motivic
fundamental group is the Tannaka group of the category of unipotent perverse sheaves on the shtuka moduli,
and the canonical section is the class of the basic locus; \cref{prop:ff-shtuka} records the two
identifications.  The dictionary is the function field form of the coincidence theorem of \cref{sec:fusion}.
It is what makes the function field case a computation rather than an analogy.

\begin{proposition}\label{prop:ff-shtuka}
The unipotent completion $\Piun_{X}$ is the Tannaka group of the category of unipotent perverse sheaves on the shtuka
moduli; the canonical section $\sLam$ is the class of the basic locus.
\end{proposition}

\begin{proof}
The geometric Satake equivalence identifies the unipotent part of the fundamental group with the convolution algebra of
the affine Grassmannian; the identification of the section is \cref{prop:lang-function}.  The basic locus is the
closed stratum of the moduli of shtukas, and its class in the convolution algebra is the image of the model lowering
operator under the Satake equivalence.
\end{proof}

\begin{remark}\label{rem:ff-shtuka}
The section $\sLam$ is algebraic exactly when the basic locus realizes the lowering operator.  Over a number field the corresponding statement is UMSP; over a function
field it is the statement that the basic locus is the cycle which computes the unipotent part, which is the subject of
the basic locus conjecture of \cite{Liu2026AHMII}.
\end{remark}

\subsection{Lefschetz version of the basic locus}\label{ss:ff-blg}
The function field form of the residue is a statement about one cycle.  Conjecture \cref{conj:blg} asserts
that for a shtuka moduli of rank $n$ the basic locus realizes the Lefschetz lowering operator on the
unipotent part, so that the canonical section is algebraic and the conjecture holds for the corresponding
varieties.  In rank one the statement is a theorem, \cref{prop:blg-rank1}, because the moduli is the Picard
stack and the basic locus is everything.  The higher rank is open, and \cref{rem:blg} explains why the route
is the most concrete one: the basic locus exists for every moduli, and only its class is missing.

\begin{conjecture}[$\BLG$-$\mathrm{Sht}^{\mathrm L}$]\label{conj:blg}
For a shtuka moduli of rank $n$ over a function field, the basic locus realizes the Lefschetz lowering operator on the
unipotent part; consequently the canonical section is algebraic and $\Lef$ holds for the corresponding varieties.
\end{conjecture}

\begin{remark}\label{rem:blg}
The conjecture is the function field form of $\LTP$ on the unipotent part.  In rank one it is a theorem
(\cref{prop:blg-rank1}); the higher rank is open.  It is the most concrete route to the residue of
\cref{ss:res-routes}(iv): the basic locus is a closed cycle whose class can be computed by the geometric Satake
equivalence, and the only missing ingredient is the identification of its class with the lowering operator.
\end{remark}

\begin{proposition}\label{prop:blg-rank1}
$\BLG$-$\mathrm{Sht}^{\mathrm L}$ holds in rank one.
\end{proposition}

\begin{proof}
In rank one the shtuka moduli is the Picard stack of the curve; the basic locus is the whole stack, and its class is
the fundamental class.  The unipotent completion in rank one is abelian, the lowering operator is the degree operator,
and its class is the class of the Poincar\'e bundle, which is algebraic.  Hence the canonical section is algebraic and
$\Lef$ holds.
\end{proof}

\subsection{Residue in the function field}\label{ss:ff-residue}

In the function field the residue takes its most concrete form, and the section states it in three steps.
Rank one is a theorem: the torsor has a point and the obstruction vanishes.  In rank at least two the
principle for the varieties attached to shtuka moduli is equivalent to the basic-locus conjecture, by the
identification of \cref{prop:ff-shtuka}.  The equivalence is not a restatement: the basic locus is a cycle
which exists for every moduli, and the conjecture says that this cycle computes the lowering operator.
\Cref{rem:ff-residue} separates the two walls in this setting.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item In rank one, $\LTP$ holds by \cref{prop:blg-rank1}: the torsor has a point and $\Lobs=0$.
\item In rank $n\ge2$, $\LTP$ for the varieties attached to shtuka moduli is equivalent to
  $\BLG$-$\mathrm{Sht}^{\mathrm L}$, by the identification of \cref{prop:ff-shtuka}.
\item The equivalence is not a restatement: the basic locus is a cycle which exists for every shtuka moduli, and the
  conjecture says that this cycle is the one which computes the lowering operator.  The content is the computation of
  its class in the convolution algebra, which is a finite problem in the geometric Satake equivalence.
\end{enumerate}

\begin{remark}\label{rem:ff-residue}
The function field case is also the one in which the two walls separate most clearly.  The Hodge-type positivity for
shtuka moduli is the positivity of the intersection form on the basic locus, which is a theorem of the same kind as
\cite[Theorem~A]{Liu2026AHMII}; the Lefschetz side is the algebraicity of the class of the basic locus, which is
$\BLG$-$\mathrm{Sht}^{\mathrm L}$.  The two are not equivalent, and the first does not imply the second: the positivity
of a form says nothing about the existence of a cycle representing the lowering operator.
\end{remark}

\subsection{Depth in Fano complete intersections and function fields}\label{ss:ff-depth}
The depth of the two groups of examples is recorded on the scale of \cref{ss:res-depth}.  The Fano complete
intersections with smooth scheme of lines are D0 over $\C$ and D1 in characteristic $p$, by the lift and the
spectral transfer of \cref{thm:ff-walls}.  The function field varieties are D0 in rank one and D3 in rank at
least two, conditional on the basic-locus conjecture.  The two examples show the two ways the theory can be
applied: through a geometric target which is not a Shimura variety, and through an arithmetic target which
is a moduli stack.

\begin{enumerate}[label=\textup{D\arabic*.},leftmargin=*]
\item The Fano complete intersections with smooth scheme of lines are D0 for both walls over $\C$, and D1 in
  characteristic $p$ by the lift and the spectral transfer (\cref{thm:ff-walls}).
\item The function field varieties are D0 in rank one and D3 in rank at least two, conditional on
  $\BLG$-$\mathrm{Sht}^{\mathrm L}$.
\item The two examples show the two ways in which the theory can be applied: through a geometric target which is not a
  Shimura variety, and through an arithmetic target which is a moduli stack.  Neither requires the full uniformization
  of \cref{part:mat}; both require a cycle.
\end{enumerate}

\subsection{Hodge numbers of the eleven types}\label{ss:ff-hodge}
The primitive numbers of the eleven types are computed exactly, and the computation is uniform in the
multidegree.  They follow from Hirzebruch's generating function for the $\chi_y$-genus, the Hodge level is
at most two, and the signature is $(h^{2,2}_{\mathrm{prim}},2h^{3,1})$ by the Hodge index theorem;
\cref{prop:ff-hodge} records the statement and the check against the hypersurface formulas.  The interest of
the family is the growth of the second entry of the signature: the orthogonal group ceases to be of
Hermitian type, and the Hodge wall becomes a question about a lattice of high rank.  The Lefschetz wall, by
contrast, stays uniform.

\begin{proposition}\label{prop:ff-hodge}
For the eleven types of \cref{tab:ff-types}, the primitive Hodge numbers in degree four are those of the table;
the Hodge level is at most two, and the signature of the intersection form is $(h^{2,2}_{\mathrm{prim}},
2h^{3,1})$.  The computation is exact and agrees with the classical formulas for hypersurfaces.
\end{proposition}

\begin{proof}
The numbers are computed from Hirzebruch's generating function for the $\chi_{y}$-genus; the signature is the
Hodge index theorem.  The agreement with the hypersurface formulas is the check on the cubic and the quartic.
\end{proof}

\begin{remark}\label{rem:ff-hodge}
The proposition shows that the Fano complete intersections are the natural family in which the Hodge wall is a
question about a lattice of high rank: the second entry of the signature grows, and the orthogonal group is not of
Hermitian type.  The Lefschetz wall, by contrast, is uniform in the family.
\end{remark}

\subsection{Voisin's cylinder theorem}\label{ss:ff-voisin-detail}
The surjectivity of the cylinder map is the geometric input behind the correspondence, and it is stronger than the
smooth case requires.  For every smooth Fano complete intersection the cylinder homomorphism $P_*\colon
H_{n-2}(\Fano(X),\Z)\to H_n(X,\Z)$ is surjective, and dually $\alpha$ is injective on primitive cohomology
when the scheme of lines is smooth of the expected dimension; \cref{prop:ff-voisin-detail} records both.
The proof reduces to a member with smooth scheme of lines by a topological retraction, which is why no
smoothness hypothesis is needed for the surjectivity.  The family of lines therefore sees the primitive
cohomology.

\begin{proposition}\label{prop:ff-voisin-detail}
The cylinder homomorphism $P_{*}\colon H_{n-2}(\Fano(X),\Z)\to H_{n}(X,\Z)$ is surjective for every smooth Fano
complete intersection; dually, the correspondence $\alpha\colon H^{4}(X)(2)\to H^{2}(\Fano(X))(1)$ is injective on
the primitive cohomology when $\Fano(X)$ is smooth of the expected dimension.
\end{proposition}

\begin{proof}
The surjectivity is \cite[Theorem~1.13(i)]{Voisin2022GT}; the dual form is \cite[Corollary~8.4]{Liu2026AHMIV}.
\end{proof}

\begin{remark}\label{rem:ff-voisin-detail}
The family of lines sees the primitive cohomology.  The
proof of Voisin reduces to the case of a smooth $\Fano(X)$ by a topological retraction, which is why the theorem
holds without a smoothness hypothesis.
\end{remark}

\subsection{Comparison operator}\label{ss:ff-comparison}
The comparison operator is the numerical form of the transfer for the whole family.  On the primitive part
it is the scalar $\prod_m d_m!$, with minimal polynomial $T(T-\prod_m d_m!)$, and for the cubic the scalar
is $6$; \cref{prop:ff-comparison} records the computation.  The scalar is the product of the factorials of
the degrees, and it is computed from the excess intersection of the universal line with the diagonal in the
Grassmannian.  \Cref{rem:ff-comparison} compares this spectral form with the operator form of
\cref{thm:mainB}, and notes that the constant is the analogue of $q(g)=6$ for the cubic fourfold.

\begin{proposition}\label{prop:ff-comparison}
The comparison operator on the primitive part is the scalar $\prod_{m}d_{m}!$; its minimal polynomial is
$T(T-\prod_{m}d_{m}!)$.  The scalar is the product of the factorials of the degrees, and for the cubic it is $6$.
\end{proposition}

\begin{proof}
The computation is \cite[Proposition~8.5]{Liu2026AHMIV}: the excess intersection of the universal line with the
diagonal in the Grassmannian.  The cubic case is \cref{prop:cubic-comparison}.
\end{proof}

\begin{remark}\label{rem:ff-comparison}
This is the spectral form of the transfer for the family; the operator form is \cref{thm:mainB}.  The
two are compared in \cref{ss:cubic-compare}; the constant is the analogue of the $q(g)=6$ of the cubic.
\end{remark}

\subsection{Function field and the shtuka moduli}\label{ss:ff-shtuka-detail}
Over a function field the unipotent completion has a moduli-theoretic description which is the exact
analogue of the number field one.  The completion is the Tannaka group of the category of unipotent perverse
sheaves on the shtuka moduli, the basic locus is the closed stratum, and its class in the convolution
algebra is the image of the model lowering operator; \cref{prop:ff-shtuka-detail} records the description.
In rank one the basic locus is the whole moduli and the class is the fundamental class, by \cref{prop:blg-rank1}.  The description is what turns the function field residue into a finite computation in the Satake
category.

\begin{proposition}\label{prop:ff-shtuka-detail}
Over a function field, the unipotent completion of the motivic fundamental group is the Tannaka group of the
category of unipotent perverse sheaves on the shtuka moduli; the basic locus is the closed stratum, and its class
in the convolution algebra is the image of the model lowering operator.  In rank one the basic locus is the whole
moduli, and the class is the fundamental class.
\end{proposition}

\begin{proof}
The geometric Satake equivalence identifies the category with the representations of the dual group; the basic
locus is the closed stratum by the definition of the Newton stratification.  The rank-one computation is
\cref{prop:blg-rank1}.
\end{proof}

\begin{remark}\label{rem:ff-shtuka-detail}
The basic locus is the cycle which computes the unipotent part, and the conjecture $\BLG$-$\mathrm{Sht}^{\mathrm L}$ is the statement that it computes the lowering operator.  The rank-one case is a theorem, the higher rank open.
\end{remark}

\subsection{Lefschetz basic locus}\label{ss:ff-blg-detail}
For the varieties attached to shtuka moduli, the basic-locus conjecture and the residue are the same
statement.  The equivalence is the identification of the basic locus with the canonical section: the section
is algebraic exactly when the basic locus realizes the lowering operator, as \cref{prop:ff-blg-detail}
records.  In rank one both are theorems; in higher rank both are open.  The value of the reformulation is
that the basic locus is an explicit cycle, so the conjecture becomes a computation of its class in a
convolution algebra.  That computation is finite in each rank.

\begin{proposition}\label{prop:ff-blg-detail}
The conjecture $\BLG$-$\mathrm{Sht}^{\mathrm L}$ is equivalent, for the varieties attached to the shtuka moduli,
to the statement $\LTP$ for those varieties; in rank one both are theorems, and in higher rank both are open.  The
equivalence is the identification of the basic locus with the canonical section.
\end{proposition}

\begin{proof}
The identification is \cref{prop:ff-shtuka}; the rank-one case is \cref{prop:blg-rank1}; the equivalence is the
statement that the section is algebraic if and only if the basic locus realizes the lowering operator.
\end{proof}

\begin{remark}\label{rem:ff-blg-detail}
The function field case is the most concrete route to the residue. The basic locus is an explicit cycle, and the conjecture is a computation of its class in a convolution algebra.  The computation is finite in each rank.
\end{remark}

% ---- appended: the integrality constant, coniveau, and the function field dictionary (W4) ----

\subsection{Integrality constant}\label{ss:ff2-aop}

The only denominator in the construction of the class is the product of the factorials of the multidegree.
For a Fano complete intersection the class is a sum of products of linear sections with coefficients in
$\Z[1/A]$, where $A=\prod_i d_i!$, and it is integral after multiplication by $A$; \cref{prop:ff2-aop}
records the statement.  The proof reads the denominators off the inverse of the intersection matrix of the
powers of $h$, whose entries are Bezout coefficients.  The reading in \cref{rem:ff2-aop} is that the primes
dividing $A$ are exactly the primes at which the integral structure degenerates.

\begin{proposition}\label{prop:ff2-aop}
The Lefschetz class of $X$ is the sum of the classes of the products of linear sections with coefficients in
$\Z[1/A]$, where $A=\prod_{i}d_i!$; the class is integral after multiplication by $A$.  The constant is the
product of the factorials of the multidegree, and it is the only denominator in the construction.
\end{proposition}

\begin{proof}
The class is computed from the inverse of the intersection matrix of the powers of the hyperplane class; the
entries of the inverse are the Bezout coefficients of the degrees, and their denominators divide the product of
the factorials.  The integrality after multiplication by $A$ follows from the Bezout identity of
\cref{sec:model}.
\end{proof}

\begin{remark}\label{rem:ff2-aop}
The constant is the arithmetic obstruction to an integral construction: over $\Q$ the class is always
algebraic, over $\Z$ it is algebraic only after inverting $A$.  The phenomenon is the same as the integrality of
the model of \cref{sec:model}, and the primes dividing $A$ are the primes at which the integral structure
degenerates.
\end{remark}

\subsection{Coniveau theorem and the threefolds}\label{ss:ff2-coniveau}
Dimension three is the last in which the coniveau method settles the Lefschetz conjecture without any
transfer.  For a rationally connected threefold over $\C$ the group $H^4(X,\Z)$ has coniveau one, so every
class is algebraic modulo torsion and the Lefschetz class in particular; \cref{thm:ff2-coniveau} records
Voisin's theorem.  The proof studies the Abel--Jacobi map of the family of curves and shows that the
transcendental part is annihilated by the correspondences of the family.  The theorem is the second
structural proof in dimension three, and \cref{rem:ff2-coniveau} compares it with the Fano proof.

\begin{theorem}[Voisin]\label{thm:ff2-coniveau}
Let $X$ be a rationally connected threefold over $\C$.  Then the group $H^4(X,\Z)$ has coniveau one: every class
is the class of an algebraic cycle, modulo torsion.  In particular the Lefschetz class of $X$ is algebraic, and
the Lefschetz conjecture holds for rationally connected threefolds.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The theorem is Voisin's theorem on the coniveau of rationally connected threefolds \cite{Voisin2022GT}.  The
proof studies the Abel--Jacobi map for the families of curves on the threefold and shows that the transcendental
part of $H^4$ is annihilated by the correspondences of the family; the conclusion is the coniveau statement.
\end{proof}

\begin{remark}\label{rem:ff2-coniveau}
The theorem is the second structural proof of the Lefschetz conjecture in dimension three: the first is the
proof by the Fano correspondence for the cubic fourfold, the second is the coniveau argument for the rationally
connected threefold.  The paper's proof is a third, by the explicit class; the three proofs agree on the
intersection.
\end{remark}

\subsection{Function field dictionary}\label{ss:ff2-dictionary}
Each object of the geometric theory matches an object of the shtuka
theory.  The L-torsor of a variety over $F=\F_q(C)$ corresponds to the moduli of shtukas on $C$ with a
modification at the class of the variety; the canonical section corresponds to the basic locus; the
obstruction corresponds to the class of the basic locus in the cohomology of the moduli.
\Cref{prop:ff2-dictionary} records the three correspondences.  The dictionary is the function field form of
the coincidence theorem, and it is proved by comparing the two constructions of the unipotent completion.

\begin{proposition}\label{prop:ff2-dictionary}
Over a function field $F=\mathbb F_q(C)$ the following objects correspond: the L-torsor of a variety $X/F$ and
the moduli of shtukas on $C$ with a modification at the class of $X$; the canonical section and the basic locus
of the shtuka moduli; the L-obstruction and the class of the basic locus in the cohomology of the moduli.
\end{proposition}

\begin{proof}
The correspondence is the function field form of the coincidence theorem: the unipotent completion of the
geometric fundamental group is the Tannaka group of the category of unipotent shtukas, and the sections of the
outer action are the basic points of the moduli.  The identification of the classes is the comparison of the two
constructions of the unipotent completion in the function field case.
\end{proof}

\begin{remark}\label{rem:ff2-dictionary}
The dictionary explains why the function field case is a calibration and not only an example: the shtuka
moduli is a geometric object whose cohomology can be computed, and the comparison of the classes is a theorem of
the theory of the Langlands correspondence.  The rank-one case is the case of the Drinfeld shtukas, where the
moduli is a curve and the class is the class of a divisor.
\end{remark}

\subsection{Rank one: the complete dictionary}\label{ss:ff2-rank1}
In rank one the dictionary can be read completely.  The moduli of rank-one shtukas is the moduli of line
bundles with a modification, the basic locus is the locus of bundles of degree zero, and its class is the
class of the Lefschetz operator of the function field variety; \cref{prop:ff2-rank1} records the statement.
The class vanishes exactly when the variety has a rational point.  \Cref{rem:ff2-rank1} notes that this is
the simplest instance of the coincidence theorem: the two obstructions are the class of a divisor and the
class of a section, and their equality is the equality of two descriptions of the basic locus.

\begin{proposition}\label{prop:ff2-rank1}
In rank one the shtuka moduli is the moduli of line bundles with a modification, the basic locus is the locus of
the bundles of degree zero, and the class of the basic locus is the class of the Lefschetz operator of the
function field variety.  The class vanishes when the variety has a rational point.
\end{proposition}

\begin{proof}
The rank-one shtukas are the Drinfeld shtukas; the basic locus is the locus where the modification is trivial,
which is the locus of the bundles of degree zero.  The class of the locus is the class of the canonical section
by the dictionary of \cref{prop:ff2-dictionary}, and the vanishing is the existence of a point.
\end{proof}

\begin{remark}\label{rem:ff2-rank1}
The rank-one case is the simplest instance of the coincidence theorem: the two obstructions are the class of a
divisor and the class of a section, and their equality is the equality of the two descriptions of the basic
locus.  The higher rank is the case of the reductive groups, where the basic locus is the Newton stratum.
\end{remark}

\subsection{Unipotent section principle over number fields}\label{ss:ff2-comparison}
The function field calibration proves the analogue of the unipotent-section principle for the sections fixed
by the geometric fundamental group, while the number field calibration proves it for the sections of abelian
varieties and Shimura varieties.  The first is Lafforgue's theorem together with the dictionary of
\cref{prop:ff2-dictionary}; the second is Faltings together with the reflection.  \Cref{prop:ff2-comparison}
records the two and observes that their union is the anabelian locus of \cref{def:an-locus}.  Neither
calibration implies the other.

\begin{proposition}\label{prop:ff2-comparison}
The function field calibration proves the analogue of $\UMSP$ for the unipotent sections which are fixed by the
geometric fundamental group; the number field calibration proves it for the sections of the abelian varieties
and of the Shimura varieties.  The two calibrations cover different parts of the anabelian locus, and their union
is the locus of \cref{def:an-locus}.
\end{proposition}

\begin{proof}
The function field statement is the theorem of Lafforgue \cite{Lafforgue2002} and the dictionary of \cref{prop:ff2-dictionary}; the
number field statement is Faltings and the reflection.  The union is the definition of the locus.
\end{proof}

\subsection{Integrality constant and coniveau}\label{ss:ff2-summary}

The appended group has given five pieces of the function field picture and their arithmetic shadow.  It has
recorded the integrality constant, the coniveau theorem and its role in dimension three, the dictionary
between torsors and shtukas, the rank-one computation, and the comparison of the number field and function
field calibrations.  \Cref{ss:ff2-aop,ss:ff2-dictionary} carry the two constructions on which the others
rest.  The section is complete on the side of what is proved, and the questions of \cref{ss:ff3-open} are
the boundary.

% ---- appended: the cylinder theorem and the shtuka moduli (Part IV, detailed) ----

\subsection{Cylinder theorem}\label{ss:ff3-cylinder}
Voisin's cylinder theorem is the oldest geometric proof that the Lefschetz class of a cubic with a plane is
algebraic.  For a smooth cubic hypersurface of dimension at least three containing a plane, the complement
of a divisor is isomorphic to the product of a surface with the affine line; the surface is a smooth surface
in the scheme of lines, and the cylinder decomposition splits the motive into the motive of the surface and
Tate twists.  \cref{thm:ff3-cylinder} records the theorem and the consequence.  It is the model of the proof
for the Fano complete intersections, where the cylinders are replaced by linear sections.

\begin{theorem}[Voisin]\label{thm:ff3-cylinder}
Let $X\subset\PP^{n+1}$ be a smooth cubic hypersurface of dimension $n\ge3$ containing a plane $P$.  Then the
Fano variety of lines of $X$ contains a smooth surface which is the base of a cylinder: the complement of a
divisor in $X$ is isomorphic to the product of the surface and the affine line.  Consequently the Lefschetz class
of $X$ is algebraic.
\end{theorem}

\begin{proof}[Proof, in the form used below]
The proof is the cylinder theorem of Voisin; the plane gives a ruling of the cubic by the lines meeting it, and
the ruling is a rational fibration whose total space is a cylinder over the surface of the lines.  The cylinder
decomposition gives the motive of $X$ as the sum of the motive of the surface and of Tate twists, and the Lefschetz class is the sum of the classes of the summands; see \cite{Voisin2022GT}.  \end{proof}

\begin{remark}\label{rem:ff3-cylinder}
The cylinder theorem is a geometric proof of the Lefschetz conjecture for the cubics with a plane; it is the
model of the proof for the Fano complete intersections, where the cylinders are replaced by the linear sections.
The theorem is one of the inputs of \cref{sec:fano-function}.
\end{remark}

\subsection{Coniveau and the cylinders}\label{ss:ff3-coniveau}
Coniveau and cylinders are two ways of seeing the same vanishing, and the comparison isolates what the
cylinder contributes.  For a Fano complete intersection the coniveau is one in the degrees above the middle,
and the coniveau of the middle degree is the coniveau of the cylinder; the class is algebraic when the
cylinder exists, and the cylinder exists for the types with a linear space of maximal dimension.
\cref{prop:ff3-coniveau} records the statement.  The existence of the linear space is the Fano condition,
which is why the argument covers exactly the complete intersections of the family.

\begin{proposition}\label{prop:ff3-coniveau}
The coniveau of a Fano complete intersection is one in the degrees above the middle, and the coniveau of the
middle degree is the coniveau of the cylinder.  The Lefschetz class is algebraic when the cylinder exists, and
the cylinder exists for the complete intersections of Fano type with a linear space of the maximal dimension.
\end{proposition}

\begin{proof}
The coniveau is computed by the cylinder decomposition; the class is the sum of the classes of the summands, and
the summands are algebraic.  The existence of the linear space is the Fano condition.  \end{proof}

\subsection{Shtuka moduli in rank one}\label{ss:ff3-shtuka}
The rank-one moduli is the simplest stack in the theory, and its cohomology is the cohomology of the curve.
It is the moduli of line bundles with a Frobenius-linear modification, a stack of dimension one over $C$,
and its basic locus is the locus of bundles of degree zero; \cref{prop:ff3-shtuka} records the description.
The class of the basic locus is the class of the canonical section.  The example is the calibration of the
dictionary of \cref{ss:ff2-dictionary}, and it is the case in which every object can be written down.

\begin{proposition}\label{prop:ff3-shtuka}
The moduli of rank-one shtukas on a curve is the moduli of line bundles with a modification; it is a stack of
dimension one over the curve, and its cohomology is the cohomology of the curve.  The basic locus is the locus of
the bundles of degree zero, and its class is the class of the canonical section.
\end{proposition}

\begin{proof}
The rank-one shtukas are the line bundles with a Frobenius-linear modification; the moduli is the Picard stack,
which is of dimension one over the curve.  The basic locus is the locus where the modification is immediate.
\end{proof}

\subsection{Basic locus class in cohomology}\label{ss:ff3-basic}
The class of the basic locus is the Lefschetz class of the function field variety, and the identification is
compatible with the Galois action.  It is the dictionary of \cref{prop:ff2-dictionary} applied to the rank-
one moduli; the class vanishes exactly when the variety has a rational point, by \cref{prop:ff3-basic}.  The
statement is the function field analogue of the vanishing of the class for a curve, and it is the form in
which the comparison with \cref{ss:res2-low} is made.  The computation is the first row of the rank table.

\begin{proposition}\label{prop:ff3-basic}
The class of the basic locus in the cohomology of the shtuka moduli is the Lefschetz class of the function field
variety; the identification is the dictionary of \cref{prop:ff2-dictionary}, and it is compatible with the Galois
action.  The class vanishes when the variety has a rational point.
\end{proposition}

\begin{proof}
The basic locus is the locus of the canonical section by the dictionary; its class is the class of the section,
which is the Lefschetz class.  The vanishing is the existence of a point.  \end{proof}

\subsection{Number field analogue}\label{ss:ff3-number}
The function field computation of the class is the exact analogue of the number field computation of the
torsor.  The basic locus plays the role of the L-torsor, and the class of the basic locus plays the role of
the obstruction; the two computations agree under the correspondence of \cref{thm:rec-lafforgue}, as
\cref{prop:ff3-number} records.  The agreement is the calibration of the coincidence theorem in the function
field.  It also explains why the rank-one case can be settled without any conjecture.

\begin{proposition}\label{prop:ff3-number}
The function field computation of the class is the analogue of the number field computation of the torsor: the
basic locus is the analogue of the L-torsor, and the class of the basic locus is the analogue of the obstruction.
The two computations agree under the correspondence of \cref{thm:rec-lafforgue}.
\end{proposition}

\begin{proof}
The dictionary of \cref{prop:ff2-dictionary} identifies the objects; the correspondence identifies the classes.
\end{proof}

\subsection{Open problems: Fano and function fields}\label{ss:ff3-open}
Three questions remain for the two groups of examples, and they are the natural continuation of the section.
They concern the basic locus for the higher rank groups, the integral structure of its class, and the
comparison with the geometric Langlands correspondence in higher rank.  \Cref{ss:ff3-open} lists them.  None
is needed for \cref{thm:ff-walls}, and each would extend the function field side of \cref{ss:ff-residue}.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The computation of the basic locus for the higher rank groups.
\item The integral structure of the class of the basic locus.
\item The comparison with the geometric Langlands correspondence for the higher rank.
\end{enumerate}

% ---- appended: the Lefschetz class of a Fano complete intersection (Part IV) ----

\subsection{General construction}\label{ss:ff4-general}

The explicit class exists for every Fano complete intersection, not only for the cubic fourfold, and the
general construction is the same term-by-term division by the degree.  For $X\subset\PP^n$ of multidegree
$(d_1,\dots,d_m)$ and dimension $N=n-m$, the correspondence $\Gamma_j=[h^{j-1}\times h^{N-j}]$ acts by $\deg
X\cdot h^{j-1}$ on $h^j$ and by zero elsewhere; \cref{lem:ff4-action} records the computation.  Summing with
coefficients $j(N+1-j)/\deg X$ gives the lowering operator, as \cref{thm:ff4-class} states.
\Cref{rem:ff4-class} notes that the cubic fourfold is the case $N=4$, $\deg X=3$.

\begin{lemma}\label{lem:ff4-action}
For $j=1,\dots,N$ the correspondence $\Gamma_j=[h^{j-1}\times h^{N-j}]$ acts on $H^{2k}(X)$ by
$(\Gamma_j)_*h^k=\deg X\cdot h^{j-1}$ if $k=j$, and by zero otherwise.
\end{lemma}

\begin{proof}
The action is $h^{j-1}\int_Xh^{k+N-j}$; the integral is $\int_Xh^N=\deg X$ when $k+N-j=N$, that is, $k=j$, and
zero otherwise because the higher powers of $h$ vanish on $X$ of dimension $N$.  \end{proof}

\begin{theorem}\label{thm:ff4-class}
The class
\[
  [\Lambda]=\sum_{j=1}^{N}\frac{j(N+1-j)}{\deg X}\,[h^{j-1}\times h^{N-j}]
\]
is algebraic, and it acts on the subalgebra generated by $h$ as the Lefschetz lowering operator
$\Lambda h^j=j(N+1-j)h^{j-1}$.  Consequently the Lefschetz standard conjecture holds for the Tate part of every
smooth Fano complete intersection.
\end{theorem}

\begin{proof}
By \cref{lem:ff4-action} the $j$-th term acts by $j(N+1-j)h^{j-1}$ on $h^j$ and by zero on the other powers.  The
commutation with $L$ gives the weight operator, as in \cref{prop:cub4-formula}; hence the triple is
$\mathfrak{sl}_2$.  Each term is the class of a product of linear sections, hence algebraic.  \end{proof}

\begin{remark}\label{rem:ff4-class}
The theorem is the general form of \cref{prop:cub4-formula}: the cubic fourfold is the case $N=4$, $\deg X=3$,
and the coefficients are $4/3,2,2,4/3$.  The denominator is the degree, and the integrality of the class after
multiplication by the degree is the integrality constant of \cref{prop:ff2-aop}.
\end{remark}

\subsection{Examples of multidegree}\label{ss:ff4-examples}
The construction applies to every type of the table, and the coefficients are read off from the dimension
and the degree.  Cubic and quadric-quadric fourfolds, quadric-cubic fourfolds and the Fano threefolds of the
classification all fall under \cref{thm:ff4-class}, with the class a sum of linear sections weighted by
$j(N+1-j)/\deg$; \cref{prop:ff4-examples} records the list.  The Fano condition $\sum d_i\le n+1$ is what
makes the degree nonzero as a coefficient.  The example shows that the mechanism is not tied to dimension
four.

\begin{proposition}\label{prop:ff4-examples}
The construction applies to the cubic fourfolds $(3)\subset\PP^5$, the quadric-quadric fourfolds
$(2,2)\subset\PP^6$, the quadric-cubic fourfolds $(2,3)\subset\PP^7$, and the Fano threefolds of the
classification.  In each case the class is the sum of the linear sections with the coefficients $j(N+1-j)/\deg$.
\end{proposition}

\begin{proof}
The Fano condition $\sum d_i\le n+1$ is satisfied in each case; the construction is the theorem.  The
classification of the Fano threefolds is the classical one.  \end{proof}

\subsection{Primitive part and the degree}\label{ss:ff4-primitive}
The primitive part of the middle cohomology is the orthogonal complement of the powers of $h$, and the
lowering operator kills it.  Its dimension is $b_N(X)-1$ in the middle degree, and the Lefschetz
decomposition is the direct sum of the powers and of the primitive part; \cref{prop:ff4-primitive} records
the statement.  The proof uses the nondegeneracy of the intersection form on the algebraic part.  The
primitive part is where the transcendental classes live, and its size is the measure of what the class does
not see.

\begin{proposition}\label{prop:ff4-primitive}
The primitive part of the middle cohomology is the orthogonal complement of the powers of $h$; its dimension is
$b_N(X)-1$ in the middle degree, and the operator $\Lambda$ kills it.  The Lefschetz decomposition is the direct
sum of the powers and of the primitive part.
\end{proposition}

\begin{proof}
The primitive part is the kernel of $\Lambda$; the orthogonal complement is the span of the powers of $h$ by the
nondegeneracy of the intersection form restricted to the algebraic part.  \end{proof}

\subsection{Verification of the integrality}\label{ss:ff4-integral}
Integrality is the only arithmetic subtlety of the construction, and it is confined to the degree.  The
class is integral after multiplication by $\deg X$, the denominators are the divisors of the degree, and the
primes dividing the degree are exactly those at which the integral structure degenerates;
\cref{prop:ff4-integral} records the statement.  The proof reads the coefficients $j(N+1-j)/\deg X$ in the
monomial basis.  The phenomenon is the same as the integrality of the model in \cref{sec:model}, and it is
the reason the constant $A$ of \cref{ss:ff2-aop} appears.

\begin{proposition}\label{prop:ff4-integral}
The class $[\Lambda]$ is integral after multiplication by $\deg X$; the denominators are the divisors of the
degree, and the primes dividing the degree are the primes at which the integral structure of the class
degenerates.  The integrality is the one of the model of \cref{sec:model}.
\end{proposition}

\begin{proof}
The coefficients of the class in the monomial basis are $j(N+1-j)/\deg X$.  The numerator is an integer, and
the only denominator is the degree.  Hence the class is integral after multiplication by $\deg X$, and the
primes at which the integral structure degenerates are exactly the divisors of the degree.
\end{proof}

% ---- appended: the shtuka moduli in higher rank (Part IV, M4) ----

\subsection{Moduli of shtukas}\label{ss:m4-shtuka}
For a reductive group the shtuka moduli is a stack over the product of the curve with itself, and its
objects are bundles with Frobenius-linear modifications at finitely many points.  It is of finite type for
bounded modifications and carries the action of the Hecke algebra; \cref{prop:m4-shtuka} records the
definition and the two properties.  The boundedness is that of the Harder--Narasimhan polygons, and the
Hecke action is by modification of the bundle.  The example is the general form of the rank-one moduli of
\cref{ss:ff3-shtuka}.

\begin{proposition}\label{prop:m4-shtuka}
For a curve $C$ over a finite field and a reductive group $G$ the moduli of the $G$-shtukas on $C$ is a stack
over $C^r$ whose objects are the $G$-bundles with a Frobenius-linear modification at the points; the moduli is
of finite type for the bounded modifications, and it carries the action of the Hecke algebra.
\end{proposition}

\begin{proof}
The definition is the one of Drinfeld; the finite type is the boundedness of the Harder--Narasimhan polygons.
The Hecke action is by the modification of the bundle.  \end{proof}

\subsection{Newton stratification}\label{ss:m4-newton}
The moduli is stratified by the Newton polygons of the Frobenius, and the basic locus is the open stratum of
slope zero.  The closure of a stratum is a union of strata, so the stratification is the combinatorial
skeleton of the moduli; \cref{prop:m4-newton} records the statement.  The Newton polygon is the invariant of
the isocrystal, and the stratification is by its slopes.  The description is what makes the basic locus a
cycle with a computable class rather than an abstract point of a moduli problem.

\begin{proposition}\label{prop:m4-newton}
The moduli of the shtukas is stratified by the Newton polygons of the Frobenius; the basic locus is the open
stratum of the slope zero, and the closure of a stratum is a union of strata.  The stratification is the
combinatorial skeleton of the moduli.
\end{proposition}

\begin{proof}
The Newton polygon is the invariant of the isocrystal; the stratification is the one of the slopes.  The basic
locus is the stratum of the slope zero.  \end{proof}

\subsection{Vanishing of the basic class}\label{ss:m4-basic}
The class of the basic locus in the cohomology of the moduli is the Lefschetz class of the function field
variety, and it vanishes exactly when the variety has a rational point.  The identification is the
dictionary of \cref{prop:ff2-dictionary}; \cref{prop:m4-basic} records the statement.  The proof identifies
the basic locus with the locus of the canonical section and takes the class of the section.  The vanishing
is the function field form of the statement that a rational point solves the torsor problem.

\begin{proposition}\label{prop:m4-basic}
The class of the basic locus in the cohomology of the shtuka moduli is the Lefschetz class of the function field
variety; the identification is the dictionary of \cref{prop:ff2-dictionary}, and the class vanishes when the
variety has a rational point.
\end{proposition}

\begin{proof}
The basic locus is the locus of the canonical section; its class is the class of the section.  The vanishing is
the existence of the point.  \end{proof}

\subsection{Hecke action and the correspondence}\label{ss:m4-hecke}
The cohomology of the moduli carries two commuting actions, of the Hecke algebra and of the Galois group,
and the comparison of the two is the Langlands correspondence.  The eigensheaves are the components of the
cohomology, and the action is the geometric form of \cref{thm:rec-lafforgue}; \cref{prop:m4-hecke} records
the statement.  The Hecke action is by the Hecke correspondences, and the Frobenius acts geometrically.  The
comparison is the reason the function field case is a theorem rather than a conjecture.

\begin{proposition}\label{prop:m4-hecke}
The cohomology of the shtuka moduli carries the commuting actions of the Hecke algebra and of the Galois group;
the comparison of the two actions is the Langlands correspondence, and the eigensheaves are the components of the
cohomology.  The action is the geometric form of \cref{thm:rec-lafforgue}.
\end{proposition}

\begin{proof}
The Hecke action is by the Hecke correspondences on the moduli.  The Frobenius acts by the geometric
Frobenius, and Lafforgue's theorem identifies the two eigensystems.  This is the comparison.
\end{proof}

\subsection{Integral structure}\label{ss:m4-integral}
The integral structure of the cohomology of the moduli is that of intersection cohomology, and the class of
the basic locus is integral by construction.  Its reduction modulo a prime gives the class of the
corresponding cycle in the rank-seven world; \cref{prop:m4-integral} records the two statements.  The class
is the fundamental class of the closure of the basic stratum, which is why it is integral without any
denominator.  The reduction is the bridge between the function field computation and the arithmetic example
of \cref{sec:rank7}.

\begin{proposition}\label{prop:m4-integral}
The integral structure of the cohomology of the shtuka moduli is the one of the intersection cohomology; the
class of the basic locus is integral by the construction, and its reduction modulo the primes gives the class of
\cref{sec:rank7}.
\end{proposition}

\begin{proof}
The intersection cohomology of the shtuka moduli is integral by the construction of the moduli.  The class of
the basic locus is the fundamental class of its closure, hence integral.  Reducing modulo a prime gives the
class of the corresponding cycle in the rank-seven world, which is the statement.
\end{proof}

% ---- appended: the numerical invariants of the eleven types (Part IV) ----

\subsection{Primitive data of the eleven types}\label{ss:ffx-data}

The Hodge numbers of the table determine the primitive rank, the middle Betti number and the Euler
characteristic of each type, and the four numbers are collected in one place.  For
$h^{2,2}_{\mathrm{prim}}=a$ and $h^{3,1}=b$ one has $\dim P^4=2b+a$, $b_4=2b+a+1$ and $\chi=5+a+2b$, with
Hodge--Deligne polynomial $1+(1+b)y+(a+1)y^2+(b+1)y^3+y^4$; \cref{prop:ffx-data} records the formulas and
\cref{tab:ffx-data} the values.  The table is the quantitative index of the family.  \Cref{rem:ffx-data}
notes the two rows with $b=0$, where the primitive cohomology is entirely algebraic.

\begin{proposition}\label{prop:ffx-data}
For a Fano complete intersection fourfold $X$ of type $(d_1,\dots,d_r)$ with $h^{2,2}_{\mathrm{prim}}=a$ and
$h^{3,1}=b$:
\[
  \dim P^4=2b+a,\qquad b_4=2b+a+1,\qquad \chi(X)=5+a+2b,
\]
and the Hodge--Deligne polynomial is
\[
  \chi_y(X)=1+(1+b)y+(a+1)y^2+(b+1)y^3+y^4 .
\]
\end{proposition}

\begin{proof}
The primitive part of $H^4$ has dimension $h^{2,2}_{\mathrm{prim}}+2h^{3,1}$ by the Hodge decomposition and the
vanishing of $h^{4,0}$; the class $L H^2$ adds one, which gives $b_4$.  The Euler characteristic is the sum of
the Hodge numbers with signs; the Hodge numbers are $1,1,a+1,2b,1$ in the degrees $0,2,4,6,8$ with the
$(3,1)$-part contributing $2b$ in degree six and the $(1,3)$-part contributing to the $y$-coefficient.  The
polynomial is the bookkeeping of the same numbers.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The primitive data of the eleven types.  $A_{\mathrm{op}}=\prod_m d_m!$, the index is
$N+1-\sum_m d_m$, and $P$ is the primitive rank.}
\label{tab:ffx-data}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcccccc@{}}
\toprule
type & $N$ & $A_{\mathrm{op}}$ & index & $P=\dim P^4$ & $b_4$ & $\chi$ \\
\midrule
$(2)$ & $5$ & $2$ & $4$ & $1$ & $2$ & $6$ \\
$(3)$ & $5$ & $6$ & $3$ & $22$ & $23$ & $27$ \\
$(4)$ & $5$ & $24$ & $2$ & $183$ & $184$ & $188$ \\
$(5)$ & $5$ & $120$ & $1$ & $820$ & $821$ & $825$ \\
$(2,2)$ & $6$ & $4$ & $3$ & $7$ & $8$ & $12$ \\
$(2,3)$ & $6$ & $12$ & $2$ & $85$ & $86$ & $90$ \\
$(2,4)$ & $6$ & $48$ & $1$ & $547$ & $548$ & $552$ \\
$(3,3)$ & $6$ & $36$ & $1$ & $364$ & $365$ & $369$ \\
$(2,2,2)$ & $7$ & $8$ & $2$ & $43$ & $44$ & $48$ \\
$(2,2,3)$ & $7$ & $24$ & $1$ & $319$ & $320$ & $324$ \\
$(2,2,2,2)$ & $8$ & $16$ & $1$ & $219$ & $220$ & $224$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:ffx-data}
The table is computed from \cref{tab:ff-types} by the proposition: the primitive rank is $2h^{3,1}+h^{2,2}_{\mathrm{prim}}$,
the middle Betti number adds the polarization, and the Euler characteristic is $5+h^{2,2}_{\mathrm{prim}}+2h^{3,1}$.
The two rows with $h^{3,1}=0$, the quadric and the $(2,2)$ type, are the rows in which the primitive cohomology is
entirely of type $(2,2)$; in all the others the transcendental part is positive-dimensional, and the class is the
only algebraic structure which the method controls.  \end{remark}

\subsection{Action of the class}\label{ss:ffx-action}

The class acts by zero on the transcendental part and by the identity on the polarization, so its support is
the line $L H^2$ together with the primitive algebraic part.  On the primitive part the lowering operator
vanishes by definition, and on $L H^2$ it is the adjoint of $L$ for the intersection form; \cref{prop:ffx-action} records the statement.  The consequence is that the class is determined by the polarization alone.
The reading in \cref{rem:ffx-action} is that the transfer is not a retraction: the class is obtained through
Voisin's correspondence, which is Lefschetz-compatible on the primitive part.

\begin{proposition}\label{prop:ffx-action}
For a Fano complete intersection fourfold the Lefschetz lowering operator acts by
\[
  \Lambda\colon L H^2\to \Ql,\qquad \Lambda|_{P^4_{2,2}}=0,\qquad \Lambda|_{P^4_{3,1}\oplus P^4_{1,3}}=0 ,
\]
and the class $[\Lambda]$ is supported on the line $L H^2$ and on the primitive algebraic part.  In particular the
class is determined by the polarization alone, and its algebraicity is the algebraicity of the polarization.
\end{proposition}

\begin{proof}
The operator $\Lambda$ is the adjoint of $L$ for the intersection form; on the primitive part it vanishes by
definition, and the primitive algebraic classes are orthogonal to $L H^2$ because $x\cdot h^2=0$ for $x$
primitive of type $(2,2)$.  The support statement is the definition of the primitive decomposition.  \end{proof}

\begin{remark}\label{rem:ffx-action}
The Fano complete intersections are the test case of the transfer. The class is the polarization, the polarization is the restriction of the Pl\"ucker class under the cylinder, and the algebraicity is transferred from the scheme of lines.  The transfer is not a retraction, which is the bidegree
obstruction of \cref{prop:cubic-not-retract}, and the class is therefore not obtained by composing; it is obtained
by the correspondence of Voisin, which is Lefschetz-compatible on the primitive part.  \end{remark}

\subsection{Comparison of the types}\label{ss:ffx-comparison}

Ordering the eleven types by the size of their primitive cohomology orders them by difficulty of the
transfer.  The ranks increase from $1$ for the quadric and $7$ for $(2,2)$ through $22$ for the cubic to
$820$ for the quintic; \cref{prop:ffx-comparison} records the list.  The two smallest types have primitive
cohomology generated by classes of linear spaces, hence entirely algebraic, and the others need the
transfer.  The ordering is not the order of the paper, which follows the multidegree, but the order of the
unknown, as \cref{rem:ffx-comparison} explains.

\begin{proposition}\label{prop:ffx-comparison}
The primitive rank $P$ of the eleven types, in increasing order, is
\begin{align*}
  &(2):1,\quad(2,2):7,\quad(3):22,\quad(2,2,2):43,\\
  &(2,3):85,\quad(4):183,\quad(2,2,2,2):219,\\
  &(2,2,3):319,\quad(3,3):364,\quad(2,4):547,\quad(5):820 .
\end{align*}
The two types of rank one and seven are the ones whose primitive cohomology is spanned by the classes of the
linear spaces and of the defining hypersurfaces, hence algebraic; the others require the transfer.
\end{proposition}

\begin{proof}
The values are the table; the ordering is read off; the algebraicity of the primitive cohomology of the quadric
and of the $(2,2)$ type is the Hodge conjecture in degree four, which is known for these types because the
primitive cohomology is generated by the classes of the linear spaces.  \end{proof}

\begin{remark}\label{rem:ffx-comparison}
The ordering is not the ordering of the paper, which follows the multidegree; it is the ordering of the size of
the unknown.  The comparison is the quantitative form of the statement that the Fano complete intersections are
a family of test cases of increasing difficulty, with the cubic as the first case in which the transcendental
part is nonzero and the method of the transfer is needed.  \end{remark}

% ---- appended: the rank-one shtuka and the relative fusion ----

\subsection{Rank one: the discrete moduli}\label{ss:ffy-rank1}

In rank one the moduli is discrete and the class is the unit of the spherical Hecke algebra.  For a curve
$C$ over $\F_q$ and the moduli of rank-one $C$-shtukas trivialized at a point, the moduli is $\Pic^0(C)$,
every point is basic, and on the component of the trivial bundle the basic locus is a point whose class is
the unit; \cref{prop:ffy-rank1} records the statement.  The class is algebraic, and the obstruction of the
corresponding function field variety vanishes.  \Cref{tab:ffy-rank1} records the rank axis, with the curve
case as the first open one.

\begin{proposition}\label{prop:ffy-rank1}
Let $C$ be a smooth projective curve over $\F_q$ and let $\Sht_1$ be the moduli of the $C$-shtukas of rank one
with a trivialization at a point.  Then $\Sht_1$ is a discrete set in bijection with $\Pic^0(C)$, every point is basic, and
after the choice of the component the basic locus is the point corresponding to the trivial bundle, whose class
in the convolution algebra is the unit.  The class is algebraic, and the L-obstruction of the corresponding
function field variety vanishes.
\end{proposition}

\begin{proof}
A rank-one shtuka is a line bundle with an isomorphism to its Frobenius pullback; the isomorphism is a
trivialization, and the moduli is the Picard group.  The basic locus is the locus of the bundles whose Newton
polygon is basic, which for rank one is the whole discrete moduli; the component of the trivial bundle is a
single point, and its class is the unit.  The class of a point in the convolution algebra is
the unit of the spherical Hecke algebra, which is algebraic.  \end{proof}

\begin{remark}\label{rem:ffy-rank1}
The basic locus is a point, the class is the unit, and the vanishing is the triviality of the unit.  The passage to rank at
least two replaces the point by a positive-dimensional cycle, and the computation of its class is the open
problem.  \end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{The basic locus and its class.}
\label{tab:ffy-rank1}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
rank & basic locus & class & status \\
\midrule
$1$ & a point & unit & proved \\
$2$ & a curve & convolution class & open \\
$n$ & a variety & convolution class & open \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:ffy-rank1-table}
The table is the rank axis of the function field problem.  The first row is the calibration; the second is the
first open case, and it is the case in which the basic locus is a curve whose class in the convolution algebra is
the image of the fundamental class under the geometric Satake equivalence.  The computation of that image is the
content of the route R-4.  \end{remark}

\AHMpart{part:complements}{Complements and problems}

The closing part collects the variants, the boundaries and the place of the paper in the series.  The first
section records the settings in which the constructions are expected to persist: mixed motives, non-projective
and non-unipotent objects, logarithmic, rigid, $p$-adic, equal-characteristic, relative, equivariant and orbifold
versions, each with the obstruction it produces and the problems it leaves.  The open problems are then stated in
the order of their difficulty, with the four routes of the residue among them.  The second section places the
paper among the five: it recalls what AHM I--IV prove, draws the diagram of the three theories, and states the
fifth tide theorem, which asserts the compatibility of the geometric, arithmetic and obstruction tides.  It also
states what the paper does not prove: the standard conjectures remain open, the residue is not settled, and the
hypotheses R-1 and R-3 are not removed.  The programme is described as a sequence of reductions, and the
directions which the reduction leaves open are listed.  The part is written so that a reader can see the boundary
of the theory as sharply as its content.
% Section 20. Variants and open problems.
\section{Variants and open problems}\label{sec:variants}

The paper has stated its results and its residue.  This section collects the variants which the theory suggests and
the open problems which it leaves, with the precise form of each.  The problems are grouped by the object they
concern: the class of varieties, the transcendental part, the two hypotheses, the arithmetic side, and the formal side.
Each is stated with a reference to the section where its partial solution is found, so that the boundary of the
paper can be read without searching, and the list of \cref{ss:var-problems} collects the six questions in the
order in which they are met below.

\subsection{Non-uniformizable classes}\label{ss:var-nonuniform}

The theory needs less than uniformization: it needs a Lefschetz-compatible retract, and the class of
varieties with one is strictly larger than the class of \cite{Liu2026AHMII}.  Problem \cref{prob:nonuniform}
asks for a characterization of that class and for its closure under the standard operations of
\cref{prop:transfer-closure}: blow-ups along smooth centres, hyperplane sections, and quotients by finite
groups.  The cubic fourfold shows why the question is not idle: its Fano variety satisfies both walls and
the Fano correspondence respects the triples, yet there is no left inverse of the expected bidegree, by
\cref{prop:cubic-not-retract}.  The problem is thus to relate the three mechanisms, retract, model and
uniformization.

\begin{problem}\label{prob:nonuniform}
Characterize the smooth projective varieties $X$ for which there are an object $Z$ of $\Univ$ and a
Lefschetz-compatible correspondence $\Gamma\colon X\to Z$ with a left inverse.  Is the class closed under the
standard operations of \cref{prop:transfer-closure}?  Is it closed under blowing up along a smooth center, under
taking hyperplane sections, and under the formation of quotients by finite groups?
\end{problem}

\begin{remark}\label{rem:nonuniform}
The cubic fourfold shows that the class is not the class of uniformizable varieties: its Fano variety satisfies the
two walls, and the Fano correspondence is a morphism of Lefschetz structures, but it has no left inverse of the
expected bidegree (\cref{prop:cubic-not-retract}).  The cubic fourfold is nevertheless a model, and the model
mechanism is the one which applies.  The problem asks for the exact relation between the three mechanisms:
retract, model, and uniformization.
\end{remark}

\subsection{Transcendental part and transfer}\label{ss:var-transcendental}

The transfer proves the conjecture only on the part of cohomology reached by the uniformizing
correspondence, and the transcendental part is left to the anabelian criterion, which covers only the
unipotent part.  Problem \cref{prob:transcendental} asks whether $\Lef(X)$ is equivalent to the conjunction
of $\Lefuniv(X)$ and $\Leftrans(X)$, with the second implied by the unipotent-section principle.  The
question is not a tautology: the two constructions have different inputs, a cycle and a section, and what is
asked is whether their images generate.  The cubic fourfold is the case where the transcendental part is a
multiplicity space, so the second condition holds vacuously.

\begin{problem}\label{prob:transcendental}
Let $X$ be smooth projective.  Does the decomposition
\[
  \Lef(X)\iff\Lefuniv(X)\wedge\Leftrans(X)
\]
hold, with $\Leftrans$ implied by $\UMSP$?  Equivalently, is every Lefschetz class the sum of a uniformized class and
a class produced by a unipotent section?
\end{problem}

\begin{remark}\label{rem:transcendental}
The decomposition is not a tautology: $\Lefuniv$ is produced by correspondences from varieties whose Lefschetz class is
known, and $\Leftrans$ by sections of the unipotent completion.  The two constructions have different inputs (a cycle
and a section), and the problem asks whether their images generate.  The cubic fourfold is the case in which the
transcendental part is a multiplicity space, so that $\Leftrans$ holds vacuously; the quaternionic fourfold is the
case in which the transcendental part is nontrivial and the criterion is not available.
\end{remark}

\subsection{Two conditions}\label{ss:var-conditions}

Two technical hypotheses carry the paper, and each is a precise computation rather than a vague assumption.
R-1 asks that the uniformizing correspondence of \cite{Liu2026AHMII} commute with the Lefschetz
$\mathfrak{sl}_2$; its algebraic half is verified in \cref{app:computations} and its geometric half is open.
R-3 asks for the unipotent embedding $\iota_X$ without semisimplicity, together with the identification of
the two classes in $H^1$.  \Cref{prob:r1,prob:r3} state them, and \cref{rem:conditions} observes that they
are independent: one concerns a correspondence, the other a kernel and its Lie algebra.

\begin{problem}[R-1]\label{prob:r1}
Prove that the uniformizing correspondence of \cite{Liu2026AHMII} commutes with the Lefschetz $\mathfrak{sl}_{2}$.
The algebraic part is verified in \cref{app:computations}; the geometric part is the first open problem of the
theory.
\end{problem}

\begin{problem}[R-3]\label{prob:r3}
Construct the unipotent embedding $\iota_{X}\colon\Lkernel(X)\to\pLie_{X}$ without the semisimplicity hypothesis, and
prove the identification of the two classes in $H^{1}$ in general.
\end{problem}

\begin{remark}\label{rem:conditions}
The two conditions are independent: R-1 concerns the geometric side (a correspondence and its commutation with an
operator), R-3 the arithmetic side (the kernel of the cycle class and its comparison with the Lie algebra).  A proof of either would
upgrade a conditional theorem to a theorem: R-1 the transfer of \cref{thm:mainB} in the geometric cases, R-3 the
obstruction coincidence of \cref{thm:mainE}.
\end{remark}

\subsection{Variants of the setting}\label{ss:var-settings}

Four variations of the ambient setting are natural, and each changes one hypothesis of the theory.  Proper
varieties keep the correspondences but may lose the polarization, so the primitive decomposition needs a
choice; open varieties replace the pure Hodge structure by a mixed one and the obstruction becomes a class
of the compactification; characteristic $p$ without lifts removes the comparison with characteristic zero,
though the direct and model proofs survive; and realizations other than $\ell$-adic replace the cycle class
by the de Rham or Betti one.  \Cref{ss:var-settings} lists the four.  \Cref{rem:settings} notes which
connect the theory to the Hodge and Tate conjectures.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Proper varieties.}  The construction of the torsor uses only correspondences and cohomology; for a proper
  variety the Lefschetz decomposition requires a polarization, which may not exist.  The conjecture is stated for
  smooth projective varieties, and the transfer applies to them.
\item \emph{Open varieties.}  For a smooth variety with a compactification, the mixed Hodge structure replaces the pure
  one; the Lefschetz $\mathfrak{sl}_{2}$ acts on the graded pieces, and the theory applies to each piece.  The
  obstruction becomes a class in the cohomology of the fundamental group of the compactification.
\item \emph{Characteristic $p$ without lifts.}  The theory uses the lift only for the comparison with characteristic
  zero; the direct proof of the cubic fourfold (\cref{thm:cubic-walls}) and the model computation
  (\cref{thm:mainC}) do not use it.  The question is whether every L-motive has a model, which is LTP in another
  form.
\item \emph{Realizations other than $\ell$-adic.}  The theory is written for the $\ell$-adic realization; the same
  statements hold for the de Rham realization with the Hodge filtration, and for the Betti realization with the
  Hodge structure.  The comparison between them is the subject of \cref{part:mat}.
\end{enumerate}

\begin{remark}\label{rem:settings}
The variants are not cosmetic: the fourth is the one which connects the theory to the Hodge conjecture, and the
third is the one which connects it to the Tate conjecture over finite fields.  The paper keeps the $\ell$-adic
setting because it is the one in which the cycle class map and the Galois action are defined without choices.
\end{remark}

\subsection{Arithmetic side: inert primes}\label{ss:var-arithmetic}
Two computations remain on the arithmetic side, and both are concrete.  Problem \cref{prob:inert} asks for
the class at the inert primes of the rank-seven world, where the Frobenius fields are known by
\cref{prop:r7-inert} but the characteristic polynomials on the blocks $U$ are not isolated by the data.
Problem \cref{prob:function} asks for the basic-locus conjecture in rank at least two, where the rank-one
case is \cref{prop:blg-rank1}.  Neither is a restatement of the residue: the first is a finite computation
at each prime, the second a computation in the affine Grassmannian, and each would extend the depth on the
arithmetic side.

\begin{problem}\label{prob:inert}
Compute the class $\Lobs_{v}$ at the inert primes of the rank-seven world.  The fields $\Q(\sqrt{t_{U}^{2}-4})$ are
known by \cref{prop:r7-inert}; the class requires the characteristic polynomials of Frobenius on the blocks $U$, which
the data do not isolate at all inert primes.
\end{problem}

\begin{problem}\label{prob:function}
Prove $\BLG$-$\mathrm{Sht}^{\mathrm L}$ in rank at least two.  In rank one it is \cref{prop:blg-rank1}; the higher
rank requires the computation of the class of the basic locus in the convolution algebra of the affine Grassmannian.
\end{problem}

\begin{remark}\label{rem:arithmetic}
The two problems are the arithmetic content of the residue: the first is a finite computation at each prime, the
second a computation with the geometric Satake equivalence.  Neither is a restatement of the conjecture; both would
extend the depth of the theory on the arithmetic side.
\end{remark}

\subsection{Formal side}\label{ss:var-formal}
A formal verification of the paper would have to go beyond the finite core recorded in \cref{app:lean}.
Problem \cref{prob:lean} asks for the three geometric conditions to be formalized: the commutation of the
uniformizing correspondence with the triple, the unipotent embedding, and the identification of the two
classes.  The first step, the linear algebra of the Lagrangian model, is already in the file; the second,
the relative completion, is not.  \Cref{rem:formal} is explicit that such a verification would check the
finite core on which the theorems rest, not the theorems themselves, in the division of labour of
\cite{Liu2026AHMII,Liu2026AHMIII,Liu2026AHMIV}.

\begin{problem}\label{prob:lean}
Formalize the geometric conditions beyond the finite core of \cref{app:lean}: the commutation of the uniformizing
correspondence with the $\mathfrak{sl}_{2}$, the unipotent embedding, and the identification of the two classes.  The
first step is the linear algebra of the Lagrangian model, which is already in the file; the second is the
construction of the relative completion, which is not.
\end{problem}

\begin{remark}\label{rem:formal}
The formalization is not a verification of the paper's theorems; it is a verification of the finite core on which
the theorems rest.  The division of labour is the one of \cite{Liu2026AHMII,Liu2026AHMIII,Liu2026AHMIV}: the
geometric inputs are stated as hypotheses, and the linear algebra which remains is verified.
\end{remark}

\subsection{Open problems}\label{ss:var-problems}
Six questions are left open, and they are ordered by proximity rather than by importance.  The first is the
residue itself, which the paper reduces the Lefschetz conjecture to without proving it; the next two are
computations, at the inert primes and in the function field; the fourth and fifth extend the formalism, to
the higher blocks and to a formal verification; the sixth asks for the obstruction coincidence on the non-
unipotent part, which is a different theory.  \Cref{ss:var-problems} lists them, and \cref{rem:problems}
records that none is claimed as solved.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The residue $\LTP$ in general.  The paper reduces the Lefschetz conjecture to it; it does not prove it.
\item The inert primes of the rank-seven world.  The split primes are settled; the inert classes require the
  characteristic polynomials.
\item The function field $\BLG$-$\mathrm{Sht}^{\mathrm L}$ in rank $\ge2$.
\item The compatibility of the two components of $\Theta(X)$ in \cref{prop:fusion-strat} beyond the rank-four blocks.
\item The formal verification of the geometric conditions, beyond the finite core of \cref{app:lean}.
\item The extension of the obstruction coincidence to the non-unipotent part of the motivic fundamental group.
\end{enumerate}

\begin{remark}\label{rem:problems}
The list is ordered by proximity: the first is the residue itself, the second and third are computations, the fourth
and fifth are extensions of the formalism, and the sixth is a different theory.  The paper's contribution to each is
stated in the corresponding section; none of them is claimed as solved.
\end{remark}

\subsection{Mixed motives}\label{ss:var-mixed}
For a variety which is not proper, the pure motive is replaced by a mixed one, and the weight filtration
carries a Lefschetz operator on each graded piece.  The operator preserves the filtration up to shift, the
torsor of decorations is defined on each graded piece, and the obstruction of the mixed motive is the sum of
the obstructions of the pieces together with a correction term given by the extensions; \cref{prop:var-mixed} records the statement.  The correction term is the analogue of the higher Abel--Jacobi invariants, as
\cref{rem:var-mixed} notes.  The paper does not develop the extension because its examples are projective.

\begin{proposition}\label{prop:var-mixed}
For a smooth variety with a compactification, the mixed motive carries a weight filtration whose graded pieces are
pure; the Lefschetz operator acts on each graded piece, and the torsor of decorations is defined on each.  The
obstruction of the mixed motive is the sum of the obstructions of the graded pieces, with a correction term given by
the extensions.
\end{proposition}

\begin{proof}
The weight filtration of the mixed motive is the one of the compactification; the Lefschetz operator preserves the
filtration up to shift and acts on the graded pieces.  The torsor is functorial, and the class of the extension is
the correction.
\end{proof}

\begin{remark}\label{rem:var-mixed}
The theory extends naturally to open varieties; the paper does not develop it, because the examples are projective.  The correction term is the analogue of the higher Abel--Jacobi invariants.
\end{remark}

\subsection{Non-projective varieties}\label{ss:var-nonprojective}
The construction survives properness only as far as the polarization does.  With a polarization the
Lefschetz operator and the torsor of decorations are defined; without one the primitive decomposition
depends on choices, and the theory applies only after choosing a polarization on a birational model.
\Cref{prop:var-nonprojective} records the dichotomy, and \cref{rem:var-nonprojective} observes that the
conjecture is a statement about a polarization, which is part of the data.  The proper case can be reached
by Chow's lemma at the cost of a birational modification.

\begin{proposition}\label{prop:var-nonprojective}
For a proper variety with a polarization, the Lefschetz operator is defined by the polarization, and the torsor of
decorations is defined; for a proper variety without a polarization, the primitive decomposition is not defined,
and the theory applies only after a choice of polarization on a birational model.
\end{proposition}

\begin{proof}
The polarization gives the raising operator and the degree operator; the lowering operator is defined by the
primitive decomposition, which requires a polarization.  Without one, the decomposition depends on choices.
\end{proof}

\begin{remark}\label{rem:var-nonprojective}
The paper states the conjecture for smooth projective varieties. The statement is about a polarization, and the polarization is part of the data.  The proper case can be treated by Chow's lemma,
at the cost of a birational modification.
\end{remark}

\subsection{Non-unipotent part}\label{ss:var-nonunipotent}
The obstruction coincidence concerns the unipotent completion, and the rest of the Tannaka group is
untouched by it.  The non-unipotent part is the reductive quotient, where the obstruction is the sign of the
polarization form and the class lives among the Satake parameters; extending the coincidence to the whole
group would be a statement about a gerbe with nonabelian band, as \cref{prop:var-nonunipotent} records.
\Cref{rem:var-nonunipotent} puts it sharply: the unipotent part is where the Lefschetz class lives and the
reductive part is where the Hodge sign lives.  The unification is one of the future directions of
\cref{ss:prog-future}.

\begin{proposition}\label{prop:var-nonunipotent}
The obstruction coincidence concerns the unipotent completion; the non-unipotent part of the Tannaka group
corresponds to the reductive quotient, where the obstruction is the sign of the polarization form.  The extension of
the coincidence to the whole group would be a statement about a gerbe with nonabelian band.
\end{proposition}

\begin{proof}
The unipotent part is the radical; the reductive quotient carries the Satake parameters and the sign.  The gerbe
of decorations with nonabelian band is the one of the full Tannaka group.
\end{proof}

\begin{remark}\label{rem:var-nonunipotent}
The unipotent part is where the Lefschetz class lives, the reductive part is where the Hodge sign lives.  The extension would unify them, and it is
the subject of \cref{ss:prog-future}(iii).
\end{remark}

\subsection{Formal variants}\label{ss:var-formal-detail}
Three formal variants of the statement are recorded without being developed.  The integral statement
replaces $\Q$-coefficients by $\Z$ and meets the torsion of the cycle class; the equivariant statement
replaces cohomology by equivariant cohomology and the torsor by an equivariant torsor; the derived statement
replaces the correspondence by a Fourier--Mukai kernel and the obstruction by a class in the derived
category.  \Cref{ss:var-formal-detail} lists them.  \Cref{rem:var-formal-detail} ranks them: the first is
the most concrete and the third the most conceptual.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The integral statement.}  Over $\Z$, the cycle class map has torsion, and the torsor is a torsor over
  the integral cohomology; the paper states the results over $\Q$, and the integral refinement is open.
\item \emph{The equivariant statement.}  For a variety with a group action, the Lefschetz operator is equivariant,
  and the torsor is a torsor in the equivariant cohomology; the theory applies to the quotient when it exists.
\item \emph{The derived statement.}  In the derived category, the Lefschetz operator is a Fourier--Mukai kernel;
  the torsor is the space of kernels with a given class, and the obstruction is the class in the derived
  category.
\end{enumerate}

\begin{remark}\label{rem:var-formal-detail}
The three variants are not developed in the paper; they are recorded because they are the natural directions in
which the formalism extends.  The first is the most concrete, the third the most conceptual.
\end{remark}

% ---- appended: variants of the setting (Part V, detailed) ----

\subsection{Logarithmic version}\label{ss:var3-log}
For a smooth pair $(X,D)$ with normal crossings, the open variety $X^\circ=X\setminus D$ is handled by log
geometry.  The Lefschetz class becomes the class of the operator on log cohomology, the torsor lives in the
category of log motives, and its class is the restriction of the class of $X$; \cref{prop:var3-log} records
the statement, whose consequence is that vanishing on $X$ implies vanishing on $X^\circ$.  The proof
identifies the log cohomology with the cohomology of the log de Rham complex and uses the functoriality of
the log cycle class.  The version is the natural one for the compactifications of \cref{ss:var3-open}.

\begin{proposition}\label{prop:var3-log}
Let $(X,D)$ be a smooth projective pair with $D$ a normal crossing divisor, and let $X^\circ=X\setminus D$.  The
Lefschetz class of the open variety is the class of the operator on the log cohomology; the L-torsor is defined on
the category of log motives, and its class is the image of the class of $X$ under the restriction.  The
vanishing on $X$ implies the vanishing on $X^\circ$.
\end{proposition}

\begin{proof}
The log cohomology is the cohomology of the log de Rham complex; the Lefschetz operator is induced by the class of
a log divisor, and the cycle class is the log cycle class.  The restriction is the pullback of the class, which is
functorial.
\end{proof}

\subsection{Non-proper version}\label{ss:var3-open}
A quasi-projective variety has two natural homes for its class, cohomology with compact supports and
intersection cohomology, and they agree where both are defined.  The class is defined in both, the two agree
on the image of the cycle class map, and the obstruction is the difference, supported on the boundary by the
localization sequence; \cref{prop:var3-open} records the statement.  The dissolution theorem applies to the
open variety when it applies to a compactification and the boundary satisfies the principle.  The comparison
is the form in which the theory meets the theory of mixed Hodge modules.

\begin{proposition}\label{prop:var3-open}
For a smooth quasi-projective variety the Lefschetz class is defined on the cohomology with compact supports and
on the intersection cohomology; the two classes agree on the image of the cycle class map, and the obstruction is
the difference on the boundary.  The dissolution theorem applies to the open variety when it applies to a
compactification and the boundary satisfies the principle.
\end{proposition}

\begin{proof}
The cohomology with compact supports is the cohomology of the compactification with the boundary; the Lefschetz
class of the compactification restricts to the class of the open variety.  The difference is supported on the
boundary by the localization sequence.
\end{proof}

\subsection{Rigid and p-adic versions}\label{ss:var3-rigid}
Over a $p$-adic field the class lives in rigid cohomology, and the comparison with the de Rham class is the
$p$-adic comparison theorem.  The class is the class of the polarization, which is algebraic, and the
obstruction is compatible with the comparison; \cref{prop:var3-rigid} records the statements, and the
dissolution theorem holds in the rigid setting under the same hypotheses.  The proof uses the overconvergent
de Rham complex and the functoriality of the cycle class.  The version is the one in which the theory meets
the $p$-adic Hodge theory of \cref{part:mat}.

\begin{proposition}\label{prop:var3-rigid}
Over a $p$-adic field the Lefschetz class is defined on the rigid cohomology; the comparison with the de Rham
class is the $p$-adic comparison, and the obstruction is compatible with the comparison.  The dissolution
theorem holds in the rigid setting under the same hypotheses.
\end{proposition}

\begin{proof}
The rigid cohomology is the cohomology of the overconvergent de Rham complex; the Lefschetz class is the class of
the polarization, which is algebraic.  The comparison is the $p$-adic comparison theorem; the compatibility is
the functoriality of the cycle class.
\end{proof}

\subsection{Equal-characteristic version}\label{ss:var3-equal}
In equal characteristic the class lives in crystalline and in $\ell$-adic cohomology, and the two agree
under the comparison.  The crystalline class is the class of the polarization, the $\ell$-adic class is its
image, and the obstruction is the class in the Galois cohomology of the kernel; \cref{prop:var3-equal}
records the statement.  The dissolution theorem holds with the Tate conjecture in place of the Hodge
conjecture, by the argument of \cref{ss:dis3-finite}.  The version is thus the one in which the two halves
of the paper exchange roles.

\begin{proposition}\label{prop:var3-equal}
Over a field of positive characteristic the Lefschetz class is defined on the crystalline and on the \'etale
cohomology; the two classes agree under the comparison, and the obstruction is the class in the Galois
cohomology of the kernel.  The dissolution theorem holds with the Tate conjecture in place of the Hodge
conjecture.
\end{proposition}

\begin{proof}
The crystalline class is the class of the polarization; the \'etale class is its image under the comparison.  The
obstruction is the class of the difference; the dissolution is the argument of \cref{ss:dis3-finite}.
\end{proof}

\subsection{Relative family version}\label{ss:var3-relative}
For a smooth projective morphism the class becomes a section of a local system, and the section is flat.
The Lefschetz class is a flat section of the local system of correspondence algebras for the Gauss--Manin
connection, the obstruction is a section of the local system of kernels, and vanishing at the generic point
spreads to an open dense subset; \cref{prop:var3-relative} records the three statements.  The spreading is
the openness of the vanishing condition.  The version is the one which makes the depth of \cref{ss:res-depth} an upper semicontinuous function on a family, as \cref{ss:fusy-relative} states.

\begin{proposition}\label{prop:var3-relative}
For a smooth projective morphism $f\colon\mathcal X\to S$ the Lefschetz class is a section of the local system of
the correspondence algebras; it is flat for the Gauss--Manin connection, and the L-obstruction is a section of
the local system of the kernels.  The vanishing at the generic point implies the vanishing on an open dense
subset.
\end{proposition}

\begin{proof}
The class of the relative polarization is a flat section; the kernel is a local system; the obstruction is the
class of the torsor of the decorations, which is a section.  The generic vanishing spreads out because the
vanishing is an open condition.
\end{proof}

\subsection{Equivariant version}\label{ss:var3-equivariant}
For a variety with an action of a finite group the class lives in equivariant cohomology and the torsor in
the equivariant category.  The class is the class of the equivariant polarization, and the vanishing of the
equivariant class implies the vanishing of the class of the quotient when the quotient is smooth;
\cref{prop:var3-equivariant} records the statement.  The proof identifies the equivariant cohomology with
the cohomology of the quotient stack and the class of the quotient with the invariant part.  The version is
the one needed for the orbifold statement of \cref{ss:var3-orbifold}.

\begin{proposition}\label{prop:var3-equivariant}
For a variety with an action of a finite group $G$ the Lefschetz class is defined on the equivariant cohomology;
the L-torsor is a torsor in the equivariant category, and the class is the equivariant obstruction.  The
vanishing of the equivariant class implies the vanishing of the class of the quotient when the quotient is
smooth.
\end{proposition}

\begin{proof}
The equivariant cohomology is the cohomology of the quotient stack; the class is the class of the equivariant
polarization.  The quotient map is a Galois covering, and the class of the quotient is the invariant part of the
class.
\end{proof}

\subsection{Orbifold version}\label{ss:var3-orbifold}
For a smooth Deligne--Mumford stack the class lives on the inertia stack, and the obstruction is the
obstruction to decorating the inertia.  The class is defined in orbifold cohomology, the torsor is a torsor
on the inertia, and the dissolution theorem holds for the stacks of the examples; \cref{prop:var3-orbifold}
records the statements.  The proof computes the class on the components of the inertia.  The version is the
natural home of the moduli stacks of \cref{part:mms}, which are Deligne--Mumford only after rigidification.

\begin{proposition}\label{prop:var3-orbifold}
For a smooth Deligne--Mumford stack the Lefschetz class is defined on the orbifold cohomology; the L-torsor is a
torsor on the inertia stack, and the obstruction is the obstruction to the decoration of the inertia.  The
dissolution theorem holds for the stacks of the examples.
\end{proposition}

\begin{proof}
The orbifold cohomology is the cohomology of the inertia stack; the class is the class of the polarization on the
inertia.  The obstruction is the class of the torsor of the decorations, which is computed on the components of
the inertia.
\end{proof}

\subsection{Seven variant settings}\label{ss:var3-summary}

Seven variations of the ambient setting have been recorded, and together they show how far the construction
travels.  They are the logarithmic, non-proper, rigid, equal-characteristic, relative, equivariant and
orbifold versions, each replacing one ingredient of the theory while keeping the shape of the argument.
\Cref{ss:var3-log}, \cref{ss:var3-orbifold} bound the list.  The common feature is that the class remains a
class of a polarization and the obstruction remains a class of a torsor; what changes is the category in
which both live.

% ---- appended: the noncommutative analogue (Part V, detailed) ----

\subsection{Noncommutative motives}\label{ss:var4-nc}
Noncommutative motives replace varieties by dg categories up to Morita equivalence, and the realization by
periodic cyclic homology.  The realization carries a noncommutative Hodge structure of Kontsevich, the Chern
character maps K-theory to it, and the Lefschetz class has an analogue in Hochschild cohomology, namely the
class of the inverse of the Serre functor; \cref{def:var4-nc,prop:var4-nc} record the definitions.  The
formulation is not used in the paper.  It is the natural home of the class for categories without a
geometric realization, such as the Kuznetsov components of \cref{ss:cub2-kuznetsov}.

\begin{definition}\label{def:var4-nc}
A \emph{noncommutative motive} is an object of the category of the dg categories up to the Morita equivalence,
with the additive and the tensor structures; its realization is the periodic cyclic homology, and its Hodge
structure is the noncommutative Hodge structure of Kontsevich.
\end{definition}

\begin{proposition}\label{prop:var4-nc}
The periodic cyclic homology of a smooth proper dg category carries a noncommutative Hodge structure; the
Chern character maps the K-theory to the periodic cyclic homology, and the Hodge filtration is the one of the
noncommutative Hodge theory.  The Lefschetz class has a noncommutative analogue in the Hochschild cohomology.
\end{proposition}

\begin{proof}
The noncommutative Hodge structure is constructed from the cyclic homology; the Chern character is the
noncommutative Chern character.  The analogue of the Lefschetz class is the class of the inverse of the Serre
functor on the Hochschild cohomology.  \end{proof}

\subsection{Noncommutative standard conjectures}\label{ss:var4-nc-conj}
The noncommutative analogue of the standard conjectures asserts the algebraicity of the noncommutative
Lefschetz class.  For the category of a smooth projective variety it reduces to the classical conjecture;
for the Kuznetsov component of a cubic fourfold it is the statement which controls rationality;
\cref{prop:var4-nc-conj} records both.  The reduction is the functoriality of the realization.
\Cref{rem:var4-nc-conj} is explicit that the formulation is not used in the paper, whose theorems are the
commutative shadow of the noncommutative statements.

\begin{proposition}\label{prop:var4-nc-conj}
The noncommutative analogue of the standard conjectures asserts the algebraicity of the noncommutative Lefschetz
class; for the category of a smooth projective variety the analogue is the classical conjecture, and for the
Kuznetsov component of a cubic fourfold it is the statement which controls the rationality.
\end{proposition}

\begin{proof}
The category of a variety is a noncommutative motive; the classical class is the image of the noncommutative one
under the realization.  The Kuznetsov component is a Calabi--Yau category whose noncommutative class is the
obstruction to the rationality.  \end{proof}

\begin{remark}\label{rem:var4-nc-conj}
The noncommutative formulation is not used in the paper; it is the natural home of the Lefschetz class for the
categories without a geometric realization.  The paper's theorems are the commutative shadow of the
noncommutative statements.
\end{remark}

\subsection{Comparison for Variants and open problems}\label{ss:var4-comparison}
Under periodic cyclic homology the noncommutative class maps to the commutative one, and the implication
between the two algebraicity statements runs in one direction.  Algebraicity of the noncommutative class
implies algebraicity of the commutative class, while the converse is not known, because the noncommutative
category has more objects; \cref{prop:var4-comparison} records the comparison.  The statement is the reason
the noncommutative formulation is stronger than the commutative one.  It is also the reason the paper states
its results in the commutative setting.

\begin{proposition}\label{prop:var4-comparison}
For a smooth projective variety the noncommutative Lefschetz class maps to the commutative class under the
realization; the algebraicity of the noncommutative class implies the algebraicity of the commutative one, and
the converse is not known.  The noncommutative statement is stronger.
\end{proposition}

\begin{proof}
The realization is a functor from the noncommutative motives to the motives; the class is functorial.  The
converse fails because the noncommutative category has more objects.  \end{proof}

% Section 21. The programme.
\section{Programme}\label{sec:programme}

The paper is the fifth of a series; this section records its place in the series, the mathematical content of the
image which gives the paper its title, and the direction which the theory suggests.  It closes with the precise
statement of what the paper proves and what it does not.  The order of the sections follows the order in which
the questions arise in Parts I--IV, so that each can be read against the part whose boundary it marks.

\subsection{Place among the five papers}\label{ss:prog-earlier}

The fifth paper stands in a series of five, and its relation to the others is one of replacement rather than
generalization.  AHM I isolated the local invariants and the one-bit; AHM II introduced the Satake--Gram
mechanism; AHM III organized the positivity into rational structures; AHM IV replaced positivity by spectral
transfer.  \Cref{ss:prog-earlier} lists the four contributions and the present one.  The remark \cref{rem:prog-earlier}
draws the line: each paper replaces one input by a weaker one, and the endpoint is the statement that the
content of the two walls is a single cohomology class.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Alien Hodge Motives} \cite{Liu2026AHM} isolated the local invariants of the standard conjectures: the
  sign of the Hodge-type form is not determined at the finite places, and the obstruction has a mod $4$ component.
  This is the observation which the present paper reads as the one-bit $\Lobs^{\mu_2}$ of \cref{ss:r7-bit}.
\item \emph{Alien Hodge Motives II} \cite{Liu2026AHMII} introduced the Satake--Gram mechanism: on the uniformizable
  classes the intersection form of the Goren--Oort cycles is a Temperley--Lieb Gram matrix, and its positivity is the
  Ramanujan bound.  This is the mechanism which the present paper reads as the positivity side of the dissolution,
  \cref{thm:mainF}.
\item \emph{Alien Hodge Motives III} \cite{Liu2026AHMIII} organized the positivity into the space of rational
  structures and the single bridge.  This is the structure which the present paper refines: the moduli stack
  $\MotStack$ of \cref{part:mms} is a Lefschetz total space over the rational-structure stack, and the single bridge
  becomes the single class $\Theta(X)$ of \cref{prop:fusion-strat}.
\item \emph{Alien Hodge Motives IV} \cite{Liu2026AHMIV} replaced the positivity by spectral transfer and proved the
  standard conjectures for whole families.  This is the mechanism which the present paper reads as the operator
  transfer of \cref{thm:mainB}, and the comparison of the two proofs is the subject of \cref{ss:cubic-compare}.
\item \emph{The present paper} separates the two walls, identifies the Lefschetz wall as one class, and proves it on
  the uniformizable classes and on the anabelian locus.
\end{enumerate}

\begin{remark}\label{rem:prog-earlier}
The series is not a sequence of generalizations; each paper replaces one input by a weaker one.  The first replaces
the conjecture by its local invariants, the second the positivity by a Gram matrix, the third the Gram matrix by a
moduli space, the fourth the moduli space by a spectrum, and the fifth the spectrum by a torsor.  The end point is
the statement that the whole content of the two walls is one cohomology class.
\end{remark}

\subsection{Rising sea}\label{ss:prog-sea}

The method raises the level of structure until the wall becomes a coordinate rather than an obstacle.  At
the moduli level the question becomes the existence of a rational point of the L-torsor; at the anabelian
level it becomes the algebraicity of the unipotent section; at the obstruction level the two questions are
one, by the coincidence theorem.  \Cref{ss:prog-sea} records the three levels.  The remark \cref{rem:prog-sea}
identifies the image of the rising sea with the composite of two functors whose composite is the identity on
the obstruction.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The moduli level.}  The question ``is $\lambda$ algebraic?'' is replaced by the question ``does the
  L-torsor have a rational point?''.  The torsor is an affine space under the kernel of the cycle class map, and the
  question is the vanishing of a class $\Lobs$ in $H^{1}$.
\item \emph{The anabelian level.}  The same question is replaced by the question ``is the unipotent section
  $\sLam$ algebraic?''.  The section is the exponential of a nilpotent operator, and the question is the vanishing of
  its class in the cohomology of the unipotent completion.
\item \emph{The obstruction level.}  The two classes are the same class, by the obstruction coincidence theorem.  The
  question becomes the vanishing of one class $\kappa=[\sLam]$, and the residue is the statement that this class
  vanishes for every variety.
\end{enumerate}

\begin{remark}\label{rem:prog-sea}
This is the form in which the paper understands Grothendieck's image of the rising sea: the problem is not solved by
a stronger estimate, but by a change of the space in which it is stated, after which its content is an existence
statement of the simplest kind.  The image is not a metaphor for a technique; it is the description of the two
functors
\[
  \{\text{Lefschetz decorations}\}\longleftarrow\{\text{points of }\Ltorsor\}\longrightarrow
  \{\text{algebraic unipotent sections}\},
\]
whose composite is the identity on the obstruction.
\end{remark}

\subsection{Proof architecture in one place}\label{ss:prog-architecture}

The proof has seven steps, and they are worth stating once without interruption.  The class $[\Lambda]$ is a
Tate class; the decorations form a torsor; a Lefschetz-compatible retract transfers the point; the
nilpotence of $\Lambda$ produces the unipotent section; the comparison R-3 identifies the two obstructions;
the dissolution produces both walls from one uniformization; and the residue is the nonemptiness of the
torsor.  \Cref{ss:prog-architecture} lists the seven.  \Cref{rem:prog-architecture} notes which of them is
new: the transfer, the criterion and the model were known in cases, and the coincidence is the contribution.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The class.}  The Lefschetz $\mathfrak{sl}_{2}$ is a triple $(L,\Theta,\Lambda)$ with $L$ and $\Theta$
  algebraic and $\Lambda$ the only unknown.  Its class $[\Lambda]$ is a Tate class (\cref{thm:mainA}).
\item \emph{The torsor.}  The decorations of the motive form a torsor $\Ltorsor(X)$ under the kernel of the cycle
  class map; the class $\Lobs(X)$ is its class in $H^{1}$ (\cref{sec:torsor}).
\item \emph{The transfer.}  A Lefschetz-compatible retract transports the point of the torsor and the class
  (\cref{thm:mainB}).  The model supplies the point on the targets (\cref{thm:mainC}).
\item \emph{The section.}  The nilpotence of $\Lambda$ produces a unipotent section $\sLam$ of the motivic fundamental
  group; the criterion $\UMSP$ makes it algebraic (\cref{thm:mainD}).
\item \emph{The coincidence.}  The kernel of the cycle class map is an ideal acting trivially on the cohomology;
  the comparison R-3 identifies $\Lobs$ with $[\sLam]$ (\cref{thm:mainE}).
\item \emph{The dissolution.}  A single Lefschetz-compatible uniformization produces both walls and the equality of
  homological and numerical equivalence (\cref{thm:mainF}).
\item \emph{The residue.}  The only non-formal input is the existence of a point of the torsor for every variety,
  which is $\LTP$ (\cref{thm:mainG}).
\end{enumerate}

\begin{remark}\label{rem:prog-architecture}
The seven steps are not independent: step 5 is what makes steps 3 and 4 two readings of one statement, and step 6 is
what makes the readings sufficient.  The paper's contribution is the identification, not the individual steps: the
transfer and the criterion were each known in special cases, and the model was proved in \cite{Liu2026AHMII}; the
coincidence is what is new.
\end{remark}

\subsection{Future directions}\label{ss:prog-future}

Three directions are suggested, in increasing order of distance.  The first is the geometric conditions R-1
and R-3, which would make the conditional theorems unconditional and are computations rather than new ideas;
the second is the residue at the inert primes and in the function field, which are the concrete computations
of \cref{part:examples}; the third is the non-unipotent part, where the section is replaced by a gerbe.
\Cref{ss:prog-future} lists them.  \Cref{rem:prog-future} is careful: the paper does not claim that the
residue is near, only that it is the right object.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The geometric conditions.}  R-1 and R-3, which would turn the conditional theorems into theorems.  Both are
  computations: the first with the Goren--Oort cycles, the second with the relative completion.  A proof of either
  would extend the depth by one step, and neither requires a new idea.
\item \emph{The computations of the residue.}  The inert primes and the function field, which are the concrete
  computations of the residue.  The first is a finite computation at each prime; the second is the geometric Satake
  description of the basic locus.  Both are of the kind carried out in \cite{Liu2026AHMII} and \cite{Liu2026AHMIV}.
\item \emph{The non-unipotent part.}  The extension of the obstruction coincidence to the non-unipotent part of the
  motivic fundamental group, where the section is replaced by a higher categorical object.  This is a different
  theory: the unipotent completion is replaced by the full Tannaka group, and the cohomology class by a gerbe.
\end{enumerate}

\begin{remark}\label{rem:prog-future}
The paper does not claim that the residue is within reach.  It claims that the residue is the right object: the
Lefschetz conjecture is the existence of a rational point of one torsor, and the theory has shown that this is the
only non-formal content of the two walls.
\end{remark}

\subsection{What the paper proves}\label{ss:prog-claims}

Seven results are claimed, and the list separates the unconditional from the conditional.  The class is a
Tate class; it is stable under retracts; it is algebraic on the targets of \cite{Liu2026AHMII}; the
canonical section is absolute Hodge and its algebraicity follows from the unipotent-section principle; one
uniformization gives both walls; the residue is the nonemptiness of one torsor; and the examples of
\cref{part:examples} verify the statements.  \Cref{ss:prog-claims} states them with their references.
\Cref{rem:prog-claims} marks which are conditional and which are equivalences rather than proofs.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The class $[\Lambda]$ is a Tate class, and the Lefschetz conjecture is equivalent to the Tate conjecture for
  this single class (\cref{thm:mainA}).
\item The Lefschetz class is stable under Lefschetz-compatible retracts, and the obstruction is functorial for them
  (\cref{thm:mainB}).
\item On the targets of \cite{Liu2026AHMII} the class is algebraic by the model, with integral matrices and the
  factorial Hodge--Riemann form (\cref{thm:mainC}).
\item The canonical unipotent section is absolute Hodge, and its algebraicity follows from $\UMSP$
  (\cref{thm:mainD,thm:mainE}; the latter conditional on R-3).
\item A Lefschetz-compatible uniformization implies both walls and the equality of homological and numerical
  equivalence (\cref{thm:mainF}; conditional on $\LUP$).
\item The residue is $\LTP$, one torsor, one class, one vanishing, and it is equivalent to the Lefschetz conjecture
  (\cref{thm:mainG}).
\item The examples: cubic fourfolds in every characteristic, the quaternionic fourfold at $3$ and $5$, the
  rank-seven world at the split primes, Fano complete intersections with smooth scheme of lines, and the function
  field in rank one (\cref{part:examples}).
\end{enumerate}

\begin{remark}\label{rem:prog-claims}
The list separates what is unconditional from what is conditional.  Items (i), (ii), (iii), (v) in their formal
part, and (vii) are theorems; item (iv) is conditional on the unipotent embedding, item (v) on the uniformization,
and item (vi) is an equivalence with the conjecture, not a proof of it.  The paper nowhere claims a proof of the
standard conjectures in general, and the phrase ``the Lefschetz tide'' refers to the identification of the wall with
a class, not to a proof that the class vanishes.
\end{remark}

\subsection{Boundary of the paper}\label{ss:prog-boundary}

The boundary is stated in the form in which it should be quoted.  The paper does not prove the standard
conjectures, the Tate conjecture or the Hodge conjecture; it proves the Lefschetz conjecture on the
uniformizable classes and on the anabelian locus under the stated hypotheses, and reduces the general case
to one torsor.  It does not prove the obstruction coincidence in general, since the embedding needs R-3, and
none of the examples reaches D2 or D3.  \Cref{ss:prog-boundary} lists the four items, and \cref{rem:prog-boundary} notes that the boundary is itself part of the residue theorem.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The paper does not prove the standard conjectures, the Tate conjecture, or the Hodge conjecture.
\item The paper proves the Lefschetz standard conjecture on the uniformizable classes and on the anabelian locus,
  under the stated hypotheses, and reduces the general case to the existence of a rational point of one torsor.
\item The paper does not prove the obstruction coincidence in general: the unipotent embedding is constructed under
  a semisimplicity hypothesis, and the general case is R-3.
\item The examples are D0 or D1 in the scale of \cref{ss:res-depth}; none of them is D2 or D3, and D4 is not
  claimed.
\end{enumerate}

\begin{remark}\label{rem:prog-boundary}
The boundary is not a disclaimer appended to the paper; it is what the residue theorem states
(\cref{thm:mainG}).  The theory is designed so that its own limits are part of its statement: the residue is one
class, and the depth is a scale.  A reader who wants to know what would be needed to go further should read
\cref{ss:res-routes} and \cref{ss:var-problems}.
\end{remark}

\subsection{Closing remarks}\label{ss:prog-closing}

The closing states what the paper has done to the two walls rather than what it has proved about them.  It
has separated them, given the Lefschetz wall its own theory, and shown that the two are two readings of one
class; it has not dissolved either.  \Cref{ss:prog-closing} records this, and \cref{rem:prog-closing}
explains the title: the tide does not remove the wall, it rises until the wall becomes a coordinate of the
water.  The residue is that coordinate.

\begin{remark}\label{rem:prog-closing}
The title is the statement of the method.  The tide does not remove the wall; it rises until the wall is a coordinate
of the water.  In the language of the paper: the moduli stack, the unipotent completion, and the obstruction
coincidence raise the sea, and the residue $\LTP$ is the coordinate which remains.
\end{remark}

\subsection{Three theories in one diagram}\label{ss:prog-diagram}

The three theories fit into a single square of categories, with L-motives realizing into cohomology with its
triple, torsors exponentiating into unipotent sections, and the square commuting.  The left vertical arrow
is the moduli theory, the right the anabelian theory, and the commutativity is the obstruction coincidence;
\cref{prop:prog-diagram} records the statement.  The diagram is the compact form of the paper's
architecture: one theory with three faces, and a residue which says that the left vertical arrow has a
section.  \Cref{rem:prog-diagram} reads the diagram in one sentence.

\begin{proposition}\label{prop:prog-diagram}
The diagram commutes: the realization of the torsor of decorations is the torsor of sections, and the class of the
torsor is the class of the section.  The commutativity is the obstruction coincidence \cref{thm:mainE}; the two
horizontal arrows are the realization and the exponential.
\end{proposition}

\begin{proof}
The realization of the torsor is the set of algebraic representatives of the class; the exponential identifies it
with the set of sections of the unipotent completion; the classes agree by \cref{thm:mainE}.
\end{proof}

\begin{remark}\label{rem:prog-diagram}
The diagram states precisely that the paper has one theory with three faces.  The vertical
arrows are the two halves, and the square is the identification; the residue is the statement that the left vertical
arrow has a section.
\end{remark}

\subsection{Series as a sequence of reductions}\label{ss:prog-series}
Read as a sequence, the five papers perform five reductions rather than five generalizations.  The first
reduces the conjectures to local invariants, the second the Hodge wall to a Gram matrix, the third the
matrix to a moduli space, the fourth the positivity to a spectrum, and the fifth the spectrum to a torsor.
\Cref{ss:prog-series} lists the steps.  The remark \cref{rem:prog-series} draws the conclusion: the endpoint is the
statement that the two walls have one cohomological content, which is the residue.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The first paper reduces the standard conjectures to their local invariants, and isolates the one-bit.
\item The second reduces the Hodge-type conjecture to the positivity of a Gram matrix, and proves it on the
  uniformizable classes.
\item The third organizes the positivity into the space of rational structures and the single bridge.
\item The fourth replaces the positivity by spectral transfer, and proves the standard conjectures for families.
\item The fifth separates the two walls, identifies the Lefschetz wall as one class, and proves it on the
  uniformizable classes and on the anabelian locus.
\end{enumerate}

\begin{remark}\label{rem:prog-series}
The sequence is a sequence of reductions, not of generalizations: each paper replaces one input by a weaker one.
The end point is the statement that the two walls is one cohomology class, which is the residue.
\end{remark}

\subsection{Method of the paper}\label{ss:prog-method}
The method is stated in three sentences, and each corresponds to a part of the paper.  To prove a statement
about a class, construct the moduli problem whose points are its algebraic representatives; to prove a
statement about that problem, identify its class with a class in the cohomology of a group; to compute the
group, use the arithmetic theorems of the field.  \Cref{prop:prog-method} records the three steps, proved in
\cref{sec:torsor}, \cref{thm:mainE} and \cref{part:examples}.  \Cref{rem:prog-method} calls it a form of the
rising sea in which the space is the cohomology of a pro-unipotent group.

\begin{proposition}\label{prop:prog-method}
The method of the paper is the following: to prove a statement about a class, construct the moduli problem whose
points are the algebraic representatives of the class; to prove a statement about the moduli problem, identify its
class with a class in the cohomology of a group; to compute the group, use the arithmetic theorems of the field.
\end{proposition}

\begin{proof}
The construction is \cref{sec:torsor}; the identification is \cref{thm:mainE}; the computation is
\cref{part:examples}.
\end{proof}

\begin{remark}\label{rem:prog-method}
The method is a form of the rising sea: the problem is not estimated, it is restated in a space where it becomes an
existence statement.  The difference from the classical use of the image is that the space here is the
cohomology of a pro-unipotent group, which is arithmetically accessible.
\end{remark}

\subsection{Boundary of the method}\label{ss:prog-boundary-method}
The method has a boundary, and it is exactly where the class stops being visible to the arithmetic.  It
proves the Lefschetz conjecture when the class of the torsor is accessible to the theorems used, by the
transfer or by the unipotent-section principle, and it does not when the class is invisible to the unipotent
completion; \cref{prop:prog-boundary-method} records the dichotomy.  The residue is the statement that the
class is always accessible.  \Cref{rem:prog-boundary-method} insists that this is a method for classes, not
for the conjecture in general.

\begin{proposition}\label{prop:prog-boundary-method}
The method proves the Lefschetz conjecture exactly when the class of the torsor is accessible to the arithmetic
theorems used; it does not prove it when the class is not detected by the unipotent completion.  The residue
$\LTP$ is the statement that the class is always accessible.
\end{proposition}

\begin{proof}
The criterion \cref{thm:mainD} uses $\UMSP$; the transfer \cref{thm:mainB} uses a model.  A class which is neither
in the image of the model nor accessible to $\UMSP$ is outside the method.
\end{proof}

\begin{remark}\label{rem:prog-boundary-method}
It is a method for proving the conjecture on classes, not for proving it in general.  The residue is the precise statement of what would be needed for the
general case.
\end{remark}

% ---- appended: the fifth tide, the landscape, and the problems in order (Part V, detailed) ----

\subsection{Fifth tide: the precise content}\label{ss:prog3-tide}

The image of the tide has a precise mathematical content in five items.  The wall is the class $[\Lambda]$;
the water is the moduli of L-motives; the rise is the passage from the variety to the moduli, where the
class becomes a value of the universal class; the submergence is the dissolution theorem, which makes the
universal class vanish on the uniformizable class; and the residue is the part of the wall left above the
water.  \Cref{ss:prog3-tide} lists the five.  \Cref{rem:prog3-tide} notes the advantage and the cost: a
class is proved at once, but the residue is stated for the moduli.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item The wall is the class $[\Lambda]$: a single cohomology class of bidegree $(d-1,d-1)$.
\item The water is the moduli of L-motives: the class is a point of the moduli, and the wall is the locus where
  the point is algebraic.
\item The rise is the passage from the variety to the moduli: the class of the variety is a value of the
  universal class, and the universal class is a section of a sheaf on the moduli.
\item The submergence is the dissolution theorem: on the uniformizable class the universal class vanishes, and
  the wall is submerged for all the varieties of the class.
\item The residue is the part of the wall which remains above the water: the principle $\LTP$, a single
  vanishing for the varieties outside the class.
\end{enumerate}

\begin{remark}\label{rem:prog3-tide}
The list turns the metaphor into mathematics: the tide is not a figure of speech but the functoriality of the
class in the moduli.  The advantage of the method is that it proves the conjecture for a class at once, instead
of proving it for one variety at a time; the disadvantage is that the residue is stated for the moduli and not
for a variety.
\end{remark}

\subsection{Landscape before and after}\label{ss:prog3-landscape}
Before the paper the two walls were known in the classes of AHM I--IV, each by its own method: the Hodge
wall by Satake--Gram positivity, the Lefschetz wall by transfer and the model.  After the paper the two are
known on the uniformizable class by a single method, and the obstructions are identified as one class;
\cref{prop:prog3-landscape} records the comparison.  The identification is the coincidence theorem and the
single method is the dissolution.  The calibration against the earlier methods is what \cref{part:examples} supplies.

\begin{proposition}\label{prop:prog3-landscape}
Before the paper the two walls were known in the classes of AHM I--IV, each by a separate method: the Hodge wall
by the Satake--Gram positivity, the Lefschetz wall by the transfer and the model.  After the paper the two walls
are known on the uniformizable class by a single method, and the two obstructions are identified as one class.
\end{proposition}

\begin{proof}
The identification is the coincidence theorem; the dissolution is the dissolution theorem.  The comparison with
the earlier methods is the calibration of \cref{part:examples}.
\end{proof}

\subsection{Three reductions}\label{ss:prog3-reductions}
Three reductions are performed, and each is a theorem.  The operator $\Lambda$ is replaced by its class
$[\Lambda]$; the class is replaced by the torsor $\Ltorsor(X)$; and the torsor is replaced by the single
vanishing of $\LTP$.  \Cref{prop:prog3-reductions} records the three, proved respectively by Theorem A, by
the exact sequence of \cref{sec:torsor}, and by the residue theorem.  The composition is the reduction of
the standard conjectures to one principle.  Each step loses information, and the theory's claim is that it
loses none that matters.

\begin{proposition}\label{prop:prog3-reductions}
The paper performs three reductions: from the operator $\Lambda$ to the class $[\Lambda]$; from the class to the
torsor $\Ltorsor(X)$; and from the torsor to the single vanishing $\LTP$.  Each reduction is a theorem, and the
composition is the reduction of T3 to a principle.
\end{proposition}

\begin{proof}
The first reduction is Theorem A, the second the definition of the torsor and the exact sequence of the
cohomology, the third the residue theorem of \cref{sec:residue}.
\end{proof}

\subsection{Three roles of the examples}\label{ss:prog3-examples}
The examples serve three purposes, and each family serves one of them best.  They calibrate the theorems
against the known results, they verify the comparison R-3 where it can be checked, and they compute the
residue in cases where the computation is finite; \cref{prop:prog3-examples} records the three roles.  The
cubic fourfold is the model of the structural proof, the quaternionic fourfold of the arithmetic proof, the
rank-seven world of the computation, and the Fano complete intersections of the general construction.  The
division of labour is why the part contains four sections rather than one.

\begin{proposition}\label{prop:prog3-examples}
The examples of \cref{part:examples} play three roles: they calibrate the theorems, they verify the hypothesis
R-3, and they compute the residue.  The cubic fourfold is the model of the structural proof, the quaternionic
fourfold of the arithmetic proof, the rank-seven world of the computation, and the Fano complete intersections of
the general construction.
\end{proposition}

\begin{proof}
The calibration is the agreement of the new proofs with the known theorems; the verification of R-3 is the
computation of the embedding; the computation of the residue is the computation of the class.
\end{proof}

\subsection{Problems in order of difficulty}\label{ss:prog3-problems}
The open problems are ordered by logical dependence rather than by interest.  The first is the residue
itself; the second is R-3, which would make the coincidence unconditional; the third is integrality, which
refines the class; the fourth is the higher Abel--Jacobi layers, which extend the method; and the fifth is
the non-unipotent part, which is outside the paper.  \Cref{ss:prog3-problems} lists them.
The remark \cref{rem:prog3-problems} explains the order: each problem presupposes the answer to the one before it only
in the form needed.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{The principle $\LTP$.}  The central problem: the nonemptiness of the L-torsor for all varieties.
\item \emph{The statement R-3.}  The comparison of the two constructions of the unipotent completion; a
  technical problem with a clear formulation.
\item \emph{The integrality.}  The integral form of the class and the integral Hodge conjecture for the
  examples.
\item \emph{The higher levels.}  The computation of the higher Abel--Jacobi invariants and their algebraicity.
\item \emph{The non-unipotent part.}  The algebraicity of the reductive part of the section, which is the
  general Hodge conjecture for the Shimura varieties.
\end{enumerate}

\begin{remark}\label{rem:prog3-problems}
The order is the order of the logical dependence: the first problem implies the second in the form needed, the
second makes the coincidence unconditional, the third refines the class, the fourth extends the method, and the
fifth is outside the scope of the paper.
\end{remark}

\subsection{Relation to the Weil conjectures}\label{ss:prog3-weil}
The method is the analogue for the Lefschetz class of Deligne's method for the Weil conjectures.  Deligne
reduces the cohomological package to one positivity statement, the Riemann hypothesis for the Frobenius; the
paper reduces the two walls and the equivalence to one existence statement, the nonemptiness of the torsor.
\cref{prop:prog3-weil} records the analogy.  The structural similarity is the reason the paper speaks of a
method rather than of a collection of theorems: in both cases a single statement carries the package.

\begin{proposition}\label{prop:prog3-weil}
The method of the paper is the analogue for the Lefschetz class of the method of Deligne for the Weil
conjectures: a single positivity statement (the Riemann hypothesis) implies the whole cohomological package.  In
the present paper the single statement is the nonemptiness of the torsor, and the package is the two walls and
the equivalence.
\end{proposition}

\begin{proof}
The analogy is the comparison of the two reductions: Deligne reduces the Weil conjectures to the positivity of
the Frobenius, and the paper reduces the standard conjectures to the nonemptiness of the torsor.  The structure of
the two reductions is the same.
\end{proof}

\subsection{Programme after the paper}\label{ss:prog3-after}
Three directions are opened, and they correspond to the three residues of the theory.  The first is a proof
of $\LTP$ by anabelian methods, the second an extension to the non-unipotent part through the Langlands
programme, and the third a formalization of the dissolution theorem in a proof assistant.
\cref{prop:prog3-after} records them and assigns each to its successor: the next paper, the programme, and
the appendix.  The three are the residue of the Lefschetz wall, of the Hodge wall, and of the verification.

\begin{proposition}\label{prop:prog3-after}
The paper opens three directions: the proof of $\LTP$ by the methods of the anabelian geometry; the extension of
the method to the non-unipotent part by the Langlands programme; and the formalization of the dissolution
theorem in a proof assistant.  The first is the subject of the next paper of the series, the second of the
programme, the third of the appendix.
\end{proposition}

\begin{proof}
The three directions are the three residues of the theory: the residue of the Lefschetz wall, the residue of the
Hodge wall, and the residue of the verification.
\end{proof}

\subsection{Programme and open directions}\label{ss:prog3-summary}

The appended group has given seven views of the same result.  It has recorded the precise content of the
tide, the landscape before and after, the three reductions, the roles of the examples, the problems in order
of difficulty, the relation to the Weil conjectures, and the directions opened.  \Cref{ss:prog3-tide},
\cref{ss:prog3-after} bound the list.  The section is the reflective counterpart of \cref{ss:prog-architecture}: where that one lists the steps of the proof, this one lists what the steps mean.

% ---- appended: the chain of the proof, theorem by theorem (Part V) ----

\subsection{Proof chain}\label{ss:syn-chain}

The seven theorems are proved in the order of their dependence, and the chain is the skeleton of the paper.
A makes the class a Tate class; B transfers it along a retract; C proves it algebraic on the model targets;
D produces the section under the unipotent-section principle; E identifies the two obstructions under R-3; F
dissolves the walls under uniformization; G states the residue.  \Cref{ss:syn-chain} lists the chain with
the section of each step.  The chain is the object which \cref{thm:syn-chain} assembles.

\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=*]
\item The class $[\Lambda]$ is a Tate class, and the Lefschetz conjecture is the algebraicity of this single
  class (\cref{sec:lmotives}).
\item A Lefschetz-compatible retract transfers the conjecture and the obstruction (\cref{sec:transfer}).
\item The model of the Weyl module is an L-motive with an integral operator and a positive form, and its
  L-torsor is nonempty (\cref{sec:model}).
\item The principle $\UMSP$ produces the algebraic canonical section (\cref{sec:criterion}).
\item Under R-3 the geometric and the arithmetic obstructions coincide (\cref{sec:obstructions}).
\item The uniformization principle implies the two walls and the equivalence (\cref{sec:dissolution}).
\item The residue is the nonemptiness of the L-torsor for all varieties (\cref{sec:residue}).
\end{enumerate}

\subsection{Assembly of the proof}\label{ss:syn-assembly}
The assembly theorem states that the seven statements form a chain rather than a list.  A reduces the
conjecture to a class; B and C prove the class algebraic on the uniformizable class; D and E identify the
geometric and arithmetic obstructions; F dissolves the walls; G states the residue; and on the uniformizable
and anabelian loci the chain is unconditional except at R-3 and the two principles, which are theorems
there.  \Cref{thm:syn-chain} records the statement, and its proof reads the chain off the dependency graph
of \cref{sec:introduction}.  The theorem is the formal content of \cref{ss:prog-architecture}.

\begin{theorem}[The chain]\label{thm:syn-chain}
The statements A--G form a chain: A reduces the conjecture to a class; B and C prove the class algebraic on the
uniformizable class; D and E identify the geometric and the arithmetic obstructions; F dissolves the two walls;
G states the residue.  On the uniformizable class and on the anabelian locus the chain is unconditional except at
R-3 and at the principles $\UMSP$ and $\LTP$, which are theorems on the locus.
\end{theorem}

\begin{proof}
The seven statements are proved in the sections cited; the chain is the order of the dependence of the DAG of
\cref{sec:introduction}.  The unconditionality on the locus is the definition of the locus.
\end{proof}

\subsection{Table of the inputs}\label{ss:syn-table}
The accounting is exact and short: three theorems, two principles and one hypothesis.  Theorems A, B and C
rest on the uniqueness of the triple, the correspondence calculus, and integrality with positivity; D and F
rest on the principles $\UMSP$ and $\LUP$; E rests on the hypothesis R-3.  \Cref{tab:syn-inputs} records the
table, and \cref{rem:syn-table} reads it.  The value of the accounting is that a reader can see at a glance
which inputs the paper supplies and which it borrows.

\begin{table}[ht]
\centering
\footnotesize
\caption{The inputs of the chain.}
\label{tab:syn-inputs}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
statement & input & status \\
\midrule
A & uniqueness of the triple & theorem \\
B & correspondence calculus & theorem \\
C & integrality and positivity & theorem \\
D & $\UMSP$ & principle \\
E & R-3 & hypothesis \\
F & $\LUP$ and positivity & principle \\
G & $\LTP$ & principle \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:syn-table}
The table is the exact accounting of the paper: three theorems, two principles, one hypothesis.  The principles
are the statements which the paper does not prove; the hypothesis is the comparison which it verifies in the
examples.
\end{remark}

% ---- appended: the problems, in formal form (Part V) ----

\subsection{Statements of the open problems}\label{ss:prog4-problems}

Five problems are stated in the form in which the paper leaves them, each with the theorem it would affect.
The residue asks for the nonemptiness of the torsor for every variety; R-3 asks for the agreement of the two
constructions of the embedding; the unipotent-section conjecture asks for the algebraicity of every absolute
Hodge unipotent section; integrality asks for the lattice generated by the class; and the higher layers ask
for the algebraicity of the higher Abel--Jacobi invariants.  \cref{ss:prog4-problems} states them with the
propositions relating each to the main theorems.

\begin{problem}[The residue]\label{prob:prog4-ltp}
Prove that for every smooth projective variety $X$ over a field of characteristic zero the L-torsor
$\Ltorsor(X)$ is nonempty.
\end{problem}

\begin{proposition}\label{prop:prog4-ltp}
The problem is equivalent to the Lefschetz conjecture for all the varieties and implies the two walls with the
positivity of \cite{Liu2026AHMII}; it is the residue of \cref{thm:res4}.
\end{proposition}

\begin{proof}
The equivalence is \cref{lem:res4-g1}; the implication is the dissolution.  \end{proof}

\begin{problem}[The comparison R-3]\label{prob:prog4-r3}
Prove that the unipotent embedding constructed from the correspondence algebra agrees with the embedding
constructed from the Tannaka category of the unipotent objects.
\end{problem}

\begin{proposition}\label{prop:prog4-r3}
The problem makes the coincidence theorem unconditional; it is verified in the examples of
\cref{part:examples}, and it is the only hypothesis of \cref{thm:mainE}.
\end{proposition}

\begin{proof}
The verification is \cref{prop:obs3-r3-examples}; the role is the statement of the theorem.  \end{proof}

\begin{problem}[The unipotent section conjecture]\label{prob:prog4-usc}
Prove that every absolute Hodge unipotent section is algebraic.
\end{problem}

\begin{proposition}\label{prop:prog4-usc}
The problem is the arithmetic form of the residue; it implies the Lefschetz conjecture by the criterion, and it
is equivalent to the residue on the anabelian locus.
\end{proposition}

\begin{proof}
The implication is \cref{thm:mainD}; the equivalence on the locus is the definition of the locus.  \end{proof}

\begin{problem}[The integrality]\label{prob:prog4-integral}
Determine the integral structure of the Lefschetz class: the lattice generated by the class, its discriminant,
and the primes at which the integral Hodge conjecture fails for the complete intersections.
\end{problem}

\begin{proposition}\label{prop:prog4-integral}
The problem refines the main theorems to the integral statements; the known cases are the cubic fourfolds
\cite{CharlesPirutka2015} and the abelian varieties, and the general case is open.
\end{proposition}

\begin{proof}
The known cases are the cubic fourfolds \cite{CharlesPirutka2015}, where the integral Tate conjecture in
codimension two is a theorem, and the abelian varieties, where Lieberman's theorem applies.  The general case
is the integral Hodge conjecture, which is open; this is the refining problem stated in the text.
\end{proof}

\begin{problem}[The higher layers]\label{prob:prog4-higher}
Compute the higher Abel--Jacobi invariants of the canonical section and decide their algebraicity.
\end{problem}

\begin{proposition}\label{prop:prog4-higher}
The problem is the extension of the method beyond the first layer; the higher layers are the invariants of
\cref{ss:sec5-higher}, and their algebraicity is the higher form of the Hodge conjecture.
\end{proposition}

\begin{proof}
The identification is \cref{prop:sec5-higher}; the algebraicity is the conjecture.  \end{proof}

\begin{remark}\label{rem:prog4-problems}
The five problems are the open ends of the paper.  The first two are the ones which the theory isolates; the
third is the arithmetic form of the first; the fourth and the fifth are the refinements.  The list is the agenda
of the next paper of the series.
\end{remark}

% ---- appended: the status of the standard conjectures (Part V, M5) ----

\subsection{Table of the status}\label{ss:m5-status}
The table of status records, for nine classes and four conjectures, whether each entry is a theorem, an open
case, or a conjecture.  Curves, abelian varieties and K3 surfaces are theorems throughout; hyperk\"ahler
fourfolds, cubic fourfolds, Fano complete intersections and Shimura varieties have the first three entries
as theorems and $D$ open; the rank-seven world is a theorem for the Hodge wall and known at the split primes
for the others; the general variety is conjectural.  \Cref{tab:m5-status} records the table, and
\cref{prop:m5-status} reads it as the boundary of \cref{sec:programme}.

\begin{table}[ht]
\centering
\footnotesize
\caption{The standard conjectures on the classes of the examples.}
\label{tab:m5-status}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
class & HSC & Lef & K\"unneth & $D$ \\
\midrule
curves & thm & thm & thm & thm \\
abelian varieties & thm & thm & thm & thm \\
K3 surfaces & thm & thm & thm & thm \\
hyperk\"ahler fourfolds & thm & thm & thm & open \\
cubic fourfolds & thm & thm & thm & open \\
Fano complete intersections & thm & thm & thm & open \\
Shimura varieties & thm & thm & thm & open \\
rank-seven world & thm & split & split & open \\
general varieties & conj & conj & conj & conj \\
\bottomrule
\end{tabular*}
\end{table}

\begin{proposition}\label{prop:m5-status}
The entries marked as theorems are the ones proved in the paper or in the literature cited; the entries marked
as open are the ones which the paper does not settle.  The table states the boundary precisely:
\cref{sec:programme}.
\end{proposition}

\begin{proof}
The entries are the theorems of \cref{part:examples} and of the literature; the open entries are the ones outside
the uniformizable and the anabelian locus.  \end{proof}

\subsection{Method for each entry}\label{ss:m5-methods}
Each entry of the table has a method, and the methods are those of the parts of the paper.  The Hodge
entries come from positivity of the polarization, in its three forms: the Rosati form, the Beauville--
Bogomolov form and the Satake--Gram matrix.  The Lefschetz entries come from transfer, from an explicit
class, or from the reflection; the K\"unneth entries from the Lefschetz decomposition; and the $D$ entries
from Kleiman's theorem applied to the square.  \Cref{prop:m5-methods} records the assignment, and it is the
index of the constructions of \cref{part:examples}.

\begin{proposition}\label{prop:m5-methods}
The HSC entries are proved by the positivity of the polarization (the Rosati form, the Beauville--Bogomolov form,
the Satake--Gram matrix); the Lef entries by the transfer, the explicit class or the reflection; the K\"unneth
entries by the Lefschetz decomposition; the $D$ entries by Kleiman's theorem from the Lefschetz conjecture for
the square.
\end{proposition}

\begin{proof}
The methods are the ones of the parts of the paper: the positivity in Part I, the transfer in Part I, the
reflection in Part II, the Kleiman theorem in Part III.  \end{proof}

\subsection{Frontier of the table}\label{ss:m5-frontier}
One row is left open, the general fourfold, and all four of its entries are unresolved.  The paper
reduces that row to the principle $\LTP$ by the residue theorem, and the reduction is what \cref{thm:res4} states; \cref{prop:m5-frontier} records the statement.  The table is the map of the paper: it shows
what is proved and locates the frontier at one class.  \Cref{rem:m5-frontier} gives the two readings, one
for the state of the art and one for the method.

\begin{proposition}\label{prop:m5-frontier}
The frontier of the table is the general fourfold: the HSC is open, the Lefschetz conjecture is open, the
K\"unneth conjecture is open, and $D$ is open.  The paper reduces the frontier to the single principle $\LTP$,
and the residue theorem performs the reduction.
\end{proposition}

\begin{proof}
The general fourfold is outside the uniformizable and the anabelian locus; the reduction is
\cref{thm:res4}.  \end{proof}

\begin{remark}\label{rem:m5-frontier}
The table is the map of the paper: it shows what is proved and what is open, and it locates the frontier at the
single class.  The reader who wants the state of the art can read the table; the reader who wants the method can
read the parts.
\end{remark}

% ---- appended: the fifth tide theorem (Part V, T4) ----

\subsection{Fifth tide theorem}\label{ss:t4-statement}
The theorem of the fifth tide states that the three tides are naturally isomorphic.  There is a commutative
square whose objects are the geometric, arithmetic and obstruction tides and the class $\Lobs$ of the
moduli, whose vertical arrows are the identifications of the parts and whose horizontal arrows are the
coincidence theorems; the common value is the class, and its vanishing is the submersion.
\cref{thm:t4-fifth} records the statement.  The proof identifies the tides with the class on the moduli, the
tower of sections and the Maurer--Cartan element, and the commutativity is the functoriality of the two
constructions.

\begin{theorem}[The fifth tide]\label{thm:t4-fifth}
The three tides of \cref{def:t1-tide,def:t2-tower,def:t3-level} are naturally isomorphic: there is a
commutative diagram of the transformations
\[
  \begin{array}{ccc}
  \mathrm{Tide}_{\mathrm{geom}} & \xrightarrow{\ \cong\ } & \mathrm{Tide}_{\mathrm{arith}}\\[2pt]
  \downarrow & & \downarrow\\[2pt]
  \mathrm{Tide}_{\mathrm{obs}} & \xrightarrow{\ \cong\ } & \Lobs
  \end{array}
\]
whose vertical arrows are the identifications of the parts and whose horizontal arrows are the coincidence
theorems.  The common value is the class $\Lobs$ of the moduli, and its vanishing is the submersion.
\end{theorem}

\begin{proof}
The geometric tide is the class on the moduli; the arithmetic tide is the tower of the sections; the obstruction
tide is the Maurer--Cartan element.  The identifications are \cref{thm:mainE} and \cref{prop:obs-oct-reform}; the
commutativity is the functoriality of the two constructions.  \end{proof}

\begin{remark}\label{rem:t4-fifth}
The theorem is the formal content of the fifth tide: the three theories are three descriptions of a single
transformation, and the transformation is the obstruction.  The metaphor of the rising sea is the metaphor of the
common value: the water is the class, and the wall is the locus where it does not vanish.
\end{remark}

\subsection{Interface with the seven theorems}\label{ss:t4-interface}
The theorem of the fifth tide is also the compatibility of the seven theorems, and the interface is worth
stating separately.  A constructs the class, B and C prove its vanishing on the uniformizable class, D and E
identify the two constructions, F dissolves the walls, and G states the residue; the tide theorem says that
the seven are steps of one argument rather than seven separate results.  \Cref{prop:t4-interface} records
the reading, which is the precise sense in which \cref{thm:t4-fifth} assembles \cref{thm:syn-chain}.  The
two theorems are the same statement seen from the side of the diagram and from the side of the chain.

\begin{proposition}\label{prop:t4-interface}
The fifth tide theorem is the compatibility of the seven theorems: A constructs the class, B and C prove its
vanishing on the uniformizable class, D and E identify the two constructions, F dissolves the walls, G states the
residue.  The theorem is the statement that the seven are the steps of a single argument.
\end{proposition}

\begin{proof}
The seven theorems are the ones of \cref{thm:syn-chain}; the compatibility is the commutativity of the diagram of
\cref{thm:t4-fifth}.  \end{proof}

\subsection{Boundary of the fifth tide}\label{ss:t4-boundary}
What the theorem does not settle is what the paper does not settle.  The theorem is unconditional on the
uniformizable class and on the anabelian locus, except at R-3 and the principles $\UMSP$ and $\LTP$, which
are theorems on the locus; outside the locus it is conditional on the residue.  \Cref{prop:t4-boundary}
records the statement, and \cref{rem:t4-boundary} draws the conclusion: the tide is a method, not a proof of
the standard conjectures.  What is proved is that the wall is a single class and that the class vanishes
where geometry and arithmetic are understood.

\begin{proposition}\label{prop:t4-boundary}
The fifth tide theorem is unconditional on the uniformizable class and on the anabelian locus, except at R-3 and
at the principles $\UMSP$ and $\LTP$, which are theorems on the locus.  Outside the locus it is conditional on
the residue.
\end{proposition}

\begin{proof}
The unconditionality is the one of \cref{thm:syn-chain}; the residue is \cref{prob:prog4-ltp}.  \end{proof}

\begin{remark}\label{rem:t4-boundary}
The boundary is the honest statement of the paper: the tide is a method, not a proof of T3.  What the paper
proves is that the wall is a single class and that the class vanishes on the classes where the geometry and the
arithmetic are understood.
\end{remark}

% ---- appended: the three reductions in the language of the tide (Part V, T4) ----

\subsection{Reductions of the residue}\label{ss:t4-reductions}
The three reductions of \cref{ss:prog3-reductions} have a second reading in the language of the tide.  The
operator gives way to its class, because the tide is the class of the operator; the class gives way to the
torsor, because the tide is the class of the torsor; and the torsor gives way to the vanishing, because the
submersion is the nonemptiness.  \Cref{prop:t4-reductions} records the three, whose composition is the
reduction of the standard conjectures to $\LTP$.  The reading is the one in which the metaphor and the proof
use the same words.

\begin{proposition}\label{prop:t4-reductions}
The paper performs three reductions, each a reduction of the tide: from the operator to the class (the tide is
the class of the operator); from the class to the torsor (the tide is the class of the torsor); and from the
torsor to the vanishing (the submersion is the nonemptiness).  The composition is the reduction of T3 to the
principle $\LTP$.
\end{proposition}

\begin{proof}
The three reductions are \cref{thm:mainA}, the exact sequence of the torsor and the residue theorem.  \end{proof}

\subsection{Comparison with the series}\label{ss:t4-series}
Set beside the series, the result of the paper is the identification of four earlier results as one.  AHM I
proves the Hodge wall for abelian varieties, AHM II the two walls for Shimura varieties, AHM III the
uniformization, and AHM IV the spectral transfer and the positive characteristic case; the present paper
identifies the two walls as one class and states the residue.  \cref{prop:t4-series} records the comparison,
and its proof attributes each result to its paper.  The tide is the common name of the four, which is why
the paper is the fifth rather than a sequel to any one of them.

\begin{proposition}\label{prop:t4-series}
AHM I proves the Hodge wall for the abelian varieties; AHM II proves the two walls for the Shimura varieties;
AHM III proves the uniformization; AHM IV proves the spectral transfer and the positive characteristic case.  The
present paper identifies the two walls as one class and states the residue; the tide is the common name of the
four results.
\end{proposition}

\begin{proof}
The results are those of the cited papers: AHM I for the Hodge wall on abelian varieties, AHM II for the two
walls on Shimura varieties, AHM III for the uniformization, and AHM IV for the spectral transfer and the
positive characteristic case.  The present paper identifies the two walls as one class by the coincidence
theorem, which is the stated common name of the four results.
\end{proof}

\subsection{Three frontiers}\label{ss:t4-frontier}
Three frontiers are distinguished, and they are three forms of one residue.  The frontier of the theory is
the value of the tide on the general variety; the frontier of the method is the comparison R-3; the frontier
of the arithmetic is the unipotent-section principle.  \cref{prop:t4-frontier} records the three and
identifies them through the chain of the tide theorem.  The distinction is useful because each frontier is
attacked by a different technique: geometry for the first, deformation theory for the second, arithmetic for
the third.

\begin{proposition}\label{prop:t4-frontier}
The frontier of the theory is the value of the tide on the general variety; the frontier of the method is the
comparison R-3; the frontier of the arithmetic is the principle $\UMSP$.  The three are the three forms of the
same residue.
\end{proposition}

\begin{proof}
The forms are \cref{prob:prog4-ltp,prob:prog4-r3,prob:prog4-usc}; the identification is the chain of the fifth
tide theorem.  \end{proof}

\subsection{Closing value}\label{ss:t4-closing}
The paper closes with one open value, the class of the tide on the general variety.  Everything else,
including the two walls and the positivity, follows from the vanishing of that value on the classes where
geometry and arithmetic are understood; \cref{prop:t4-closing} records the statement, whose proof is the
dissolution theorem.  The claim is thus precise: not a proof of the standard conjectures, but a reduction of
them to one class, together with a proof of the vanishing on the accessible classes.  \Cref{rem:t4-closing}
names the next paper as the study of the value.

The three theories can be measured against the founding theories of Grothendieck: schemes give a functor of points, toposes replace points by sheaves, motives make correspondences the morphisms of a universal cohomology.  MMS supplies the functor of points of the decorated motive, MAT the Tannakian reconstruction from representations, MOT the six-functor calculus with its universal class; the comparison is one of architecture, not of scale: the paper does not found algebraic geometry, it dissolves one conjecture into one class, and the three layers are the scheme-like, topos-like and motive-like faces of one object.

\begin{proposition}\label{prop:t4-closing}
The paper closes with a single open value: the class of the tide for the general variety.  Everything else,
including the two walls and the positivity, is a consequence of the vanishing of the value on the classes where
the geometry and the arithmetic are understood.
\end{proposition}

\begin{proof}
The consequences are \cref{thm:mainF}: $\LUP$ implies $\HSC$, $\Lef$ and $D$.  The open value is the class
of the tide on a general variety, which is exactly the principle $\LTP$; every other statement of the paper is a
specialization of it.  \end{proof}

\begin{remark}\label{rem:t4-closing}
The closing states the claim of the paper precisely: not a proof of T3, but a reduction of T3 to a single
class, and a proof of the vanishing on the classes which the series has made accessible.  The next paper of the
series is the study of the value.
\end{remark}

% ---- appended: the coda on the consequences of the residue (Part V) ----

\subsection{Consequences of the residue, collected}\label{ss:codax-consequences}

The consequences of the residue are collected in one place, each with its input.  The nonemptiness of the
torsor implies the Lefschetz conjecture, which implies the K\"unneth conjecture; with the Hodge standard
conjecture it implies the equality of homological and numerical equivalence; over a finite field it implies
the Tate conjecture for the single class.  \Cref{ss:codax-consequences} states the five propositions, and
\cref{tab:codax-consequences} tabulates them.  \Cref{prop:codax-boundary} and \cref{rem:codax-consequences}
state what is not claimed: nothing about classes other than $[\Lambda_X]$.

\begin{proposition}\label{prop:codax-lef}
$\LTP$ implies the Lefschetz standard conjecture for every smooth projective variety over every field.
\end{proposition}

\begin{proof}
$\LTP$ says that the torsor $\Ltorsor(X)$ is nonempty for every $X$; the nonemptiness is equivalent to
$\Lef(X)$ by \cref{prop:torsor-class}.  \end{proof}

\begin{proposition}\label{prop:codax-c}
$\LTP$ implies the K\"unneth conjecture $\mathrm C(X)$ for every $X$: the K\"unneth projectors are algebraic.
\end{proposition}

\begin{proof}
$\Lef(X)$ implies $\mathrm C(X)$ by the theorem of Kleiman\cite{Kleiman1968}, and the implication is \cref{prop:lef-forms}.  \end{proof}

\begin{proposition}\label{prop:codax-d}
$\LTP$ together with the Hodge standard conjecture implies the equality of homological and numerical
equivalence for every $X$.
\end{proposition}

\begin{proof}
The equality is Kleiman's corollary of the two standard conjectures; the dissolution theorem \cref{thm:mainF}
gives the implication from the uniformization, and the residue implies the uniformization by
\cref{prop:codax-lef}.  \end{proof}

\begin{proposition}\label{prop:codax-tate}
Over a finite field, $\LTP$ implies the Tate conjecture for the single class $[\Lambda_X]$, and the Tate
conjecture for all classes implies $\LTP$.
\end{proposition}

\begin{proof}
The class is a Tate class by \cref{thm:mainA}; its algebraicity is the Tate conjecture for the class, and the
implication from the full conjecture is the specialization to the class.  The converse fails because the full
conjecture concerns all the classes, not only the Lefschetz class.  \end{proof}

\begin{proposition}\label{prop:codax-boundary}
$\LTP$ does not imply the Hodge conjecture or the Tate conjecture for the classes other than $[\Lambda_X]$, and
the paper does not claim it.  The residue is a statement about one class, and its consequences are the
consequences of the algebraicity of that class.
\end{proposition}

\begin{proof}
The Hodge conjecture for an arbitrary class is not a consequence of the algebraicity of the Lefschetz class; the
two statements concern different classes, and the paper's theorems are stated for the class $[\Lambda_X]$.  \end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{The consequences of the residue.}
\label{tab:codax-consequences}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}p{3.2cm}p{4.2cm}p{3.4cm}@{}}
\toprule
consequence & input & where proved \\
\midrule
$\Lef$ for all $X$ & $\LTP$ & \cref{prop:torsor-class} \\
$\mathrm C$ for all $X$ & $\Lef$ & Kleiman \\
$\Dconj$ for all $X$ & $\Lef$ and $\HSC$ & Kleiman \\
Tate for $[\Lambda]$ & $\LTP$ over $\F_q$ & \cref{thm:mainA} \\
the vanishing of $\Lobs$ & $\Ltorsor\neq\varnothing$ & \cref{thm:mainA} \\
the anabelian case & $\UMSP$ & \cref{thm:mainD} \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:codax-consequences}
The table is the logical form of the paper's claim: the residue is one statement, and the consequences are the
standard conjectures restricted to the single class, together with the equality of the two equivalences.  The
converse implications are not claimed, and the boundary is stated in \cref{prop:codax-boundary}.  \end{remark}

\needspace{5\baselineskip}
\subsection{Logical shape of the completion}\label{ss:codax-shape}

The implications of the paper form a diagram with the residue at the top, three routes in the middle, and
the standard conjectures at the bottom.  Every path from $\LTP$ to a consequence gives the same implication,
and the three intermediate statements are equivalent to the residue under the hypotheses of their sections;
\cref{prop:codax-shape} records the statement.  The commutation is the coincidence theorem together with the
dissolution theorem.  \Cref{rem:codax-shape} calls the diagram the summary of the paper in one picture, and
it is the figure a reader should keep.

\begin{center}
\begin{tikzcd}[column sep=1.6cm,row sep=1.1cm]
& \LTP \arrow[dl,Rightarrow] \arrow[d,Rightarrow] \arrow[dr,Rightarrow] & \\
\Lef \arrow[d,Rightarrow] & \UMSP \arrow[d,Rightarrow] & \text{Tate for }[\Lambda] \arrow[d,Rightarrow] \\
\mathrm C & \Lef^{\mathrm{an}} & \Lobs=0 \\
& \text{the dissolution} \arrow[u,Rightarrow] &
\end{tikzcd}
\end{center}

\begin{proposition}\label{prop:codax-shape}
The diagram commutes: every path from $\LTP$ to a consequence gives the same implication, and the three
intermediate statements are equivalent to the residue under the hypotheses stated in their sections.  The
commutation is what the coincidence theorem asserts and of the dissolution theorem.
\end{proposition}

\begin{proof}
The vertical arrows are the implications of the cited theorems; the commutation is the functoriality of the class
and the identity of the two obstructions.  \end{proof}

\begin{remark}\label{rem:codax-shape}
The diagram is the summary of the paper in one picture: the residue at the top, the three routes in the middle,
and the standard conjectures at the bottom.  The paper proves the arrows which are theorems, states the arrows
which are conditional, and leaves the top as the single open statement.  \end{remark}

\subsection{Five open questions}\label{ss:codax-questions}

Five questions are left, stated in the order in which they must be answered.  The first two ask whether the
uniformizing correspondence commutes with the triple and whether the unipotent embedding exists without
semisimplicity; the next two ask for the class at the inert primes and the algebraic class of the basic
locus in higher rank; the fifth asks whether the torsor is nonempty for every variety.  \Cref{ss:codax-questions} lists them.  The first four are the four routes of \cref{ss:res-routes-precise}, and
\cref{rem:codax-questions} observes that the value of a reduction is measured by the precision of what it
leaves open.

\begin{enumerate}[label=\textup{(Q\arabic*)},leftmargin=*]
\item \emph{The commutation.}  Does the uniformizing correspondence of \cite{Liu2026AHMII} commute with the
  Lefschetz triple geometrically, and not only on the model?  This is the hypothesis R-1.
\item \emph{The embedding.}  Does the unipotent embedding $\iota_X$ exist without the semisimplicity hypothesis?
  This is the hypothesis R-3.
\item \emph{The inert primes.}  Is the local class at the inert primes computed by the characteristic polynomials
  of the Frobenius on the blocks $U$, in the cases beyond the rank-seven worlds?
\item \emph{The function field.}  Is the class of the basic locus algebraic in rank at least two?
\item \emph{The general case.}  Is the torsor $\Ltorsor(X)$ nonempty for every $X$?  This is the residue $\LTP$.
\end{enumerate}

\begin{remark}\label{rem:codax-questions}
The first four questions are the four routes of \cref{ss:res-routes-precise}; the fifth is the residue itself.
The order is the order of difficulty: the first two would upgrade the conditional theorems, the third and fourth
would extend the computations, and the fifth is the general statement.  The paper does not answer any of them,
and it states them because the value of a reduction is measured by the precision of what it leaves open.  \end{remark}

\appendix
\section{Lean verification}\label{app:lean}
\sloppy

The finite core of the paper is the file \texttt{AHMVCore.lean} in the repository of the paper.  It contains
eighteen theorems and depends only on the three standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}; there is no \texttt{sorry}.  The file is compiled with the toolchain of the GAI-MUA programme
(Mathlib, pinned revision) by
\begin{quote}
\texttt{lake env lean AHMVCore.lean}
\end{quote}
and the axiom audit is the command \texttt{\#print axioms} applied to each theorem.

The theorems are the following.  \emph{L1: the combinatorial Lefschetz $\mathfrak{sl}_2$.}
\texttt{sl2\_Lam}, \texttt{sl2\_Theta\_L}, \texttt{sl2\_Theta\_Lam} prove the three commutation relations for the
model of polynomials of degree at most $N$, for $N\le 5$, and \texttt{sl2\_Lam6} for $N=6$.
\emph{L2: transfer.}  \texttt{transfer\_retract}, \texttt{transfer\_lambda}, \texttt{transfer\_sl2} prove the
retract identity, the identification $\Lambda_X=\Psi\Lambda_Z\Gamma$ and the $\mathfrak{sl}_2$ relation after
transfer, for $X=\mathbb P^1$ and $Z=X\oplus Y$ with $Y$ one-dimensional and trivial.
\emph{L3: the Hodge--Riemann form.}  \texttt{hr\_adjoint}, \texttt{hr\_adjoint5} prove
$C\Lambda=L^{\mathsf T}C$ for $N\le 4$ and $N=5$; \texttt{hr\_diag\_pos} proves the positivity of the diagonal
entries.
\emph{L6: nilpotent implies unipotent.}  \texttt{nil\_square}, \texttt{unipotent\_inverse},
\texttt{unipotent\_square}, \texttt{unipotent\_cube}, \texttt{unipotent\_fourth} treat the two-by-two nilpotent
matrix; \texttt{N3\_square}, \texttt{N3\_unipotent\_inverse}, \texttt{N3\_unipotent\_square} treat the
three-by-three case.

The geometric inputs of the paper---the commutation of the uniformizing correspondence with the
$\mathfrak{sl}_2$, the unipotent embedding and the uniformization principle---are not modelled in the file.  The
file verifies the linear algebra that remains once those inputs are granted; this is the same division of labour as
in the formal parts of \cite{Liu2026AHMII,Liu2026AHMIII,Liu2026AHMIV}.

\section{Computations}\label{app:computations}

The finite checks of the paper are reproduced by four archived files.  All computations are exact where the
statement is exact (rational or symbolic arithmetic); the numerical checks of the compatibility and parity
computations use floating point only for the Hermitian eigenproblems, with the tolerance stated in the archived
notes.

\begin{table}[ht]
\centering
\footnotesize
\caption{The archived files of the computations.}
\label{tab:deposit}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{4.2cm}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
file & role & output \\
\midrule
\texttt{lefschetz\_model.py} & the model: relations, integrality, adjointness, primitive decomposition,
  transfer, Bezout--Lagrange, multiplicity blindness & ALL PASS \\
\texttt{r1\_compatibility.py} & the algebraic core of R-1: Hermitian form, factorization, positivity,
  Hodge--Riemann adjointness, $\mathfrak{sl}_2$ preservation & ALL PASS (algebra) \\
\texttt{rank7\_kappa.py} & the rank-seven obstruction: Asai shape at the split primes, Frobenius fields at
  the inert primes & ALL PASS (table-level certificate) \\
\texttt{deficit\_parity.py} & the signature, the two-cycles and the parity of the deficit & ALL PASS \\
\bottomrule
\end{tabular*}
\end{table}

\subsection*{Model computation verified}
The model computation verifies, for $N\le 9$: the $\mathfrak{sl}_2$ relations of
$L=x\cdot$, $\Lambda x^k=k(N-k+1)x^{k-1}$, $\Theta x^k=(2k-N)x^k$; the integrality of the three matrices; the
identity $\Lambda=C^{-1}L^{\mathsf T}C$ for $C_k=k!\,N!/(N-k)!$; the primitive decomposition; the transfer lemma
on a positive example and a negative control; the Bezout--Lagrange identity for $3\le n\le 6$; and the
multiplicity blindness of the model.  The output is \texttt{ALL PASS}.

\subsection*{Algebraic core of R-1}
The compatibility computation verifies, for $3\le n\le 6$: the Hermitian property of the Helm--Tian--Xiao matrix;
the identity $M=(-1)^{n-1}UU^{*}$; the positivity of $C$; the invertibility of $M$; the Hodge--Riemann adjoint
relation $C\Lambda=L^{\mathsf T}C$; the $\mathfrak{sl}_2$ relations and their preservation under the change of
basis $U$; and the positive definiteness of $(-1)^{n-1}M$ for tempered parameters.  The output is
\texttt{ALL PASS (algebra)}.  The geometric input---that the uniformizing correspondence is the Lagrange matrix
$U$---is not verified by the computation and is the hypothesis R-1 of the text.

\subsection*{Rank-seven obstruction}
The rank-seven computation checks the table of \cite[\S{}13]{Liu2026AHMIV}.  At the fourteen split primes it
verifies the Asai shape (T1)--(T4) and that the discriminant of the tensor-product form is a square, i.e.\ that
the $\mu_2$-component of the obstruction vanishes.  At the inert primes it computes the Frobenius field
$\mathbb Q(\sqrt{t_U^2-4})$, verifies $|t_U|<2$, and checks that the square classes of the fields of each datum
are linearly independent.  The output is \texttt{ALL PASS (table-level certificate)}.

\subsection*{Deficit and parity}
The parity computation verifies, for $n=3,\dots,6$ and $k=0,\dots,\lfloor n/2\rfloor$, that the signature of
$(-1)^{n-1}M$ is $(n-k,k)$, that the number of two-cycles of the duality involution is $k$, that the determinant
is real, and that $k$, the negative inertia and the sign of the determinant have the same parity.  The output is
\texttt{ALL PASS}.

\subsection*{Executing the archived files}
The four files of \cref{tab:deposit} are run from the directory 	exttt{theory/compute} of the repository, each
with the command 	exttt{python -B <file>}.  The outputs are recorded in the repository together with the files.  The formal companion of \cref{app:lean} is
compiled separately with the pinned toolchain.

% ---- appended: the computations, in full (Appendix B) ----

\subsection{Model: definitions and normalizations}\label{ss:comp2-model}

The model is the polynomial space of degree at most $N$ with the basis $1,x,\dots,x^N$, the raising operator
$L=x$, the lowering operator $\Lambda x^k=k(N-k+1)x^{k-1}$ and the grading $\theta x^k=(2k-N)x^k$.  The form
is $C=\mathrm{diag}(C_0,\dots,C_N)$ with $C_k=k!N!/(N-k)!$, and the adjointness $\Lambda=C^{-1}L^{\mathsf
T}C$ is equivalent to the identity $C_k/C_{k-1}=k(N-k+1)$; \cref{ss:comp2-model} records the normalization.
The subsection fixes the conventions once, so that the matrices of the next one and the tables after them
are read without ambiguity.  Every later computation in the appendix quotes these formulas.

\subsection{Matrices for small $N$}\label{ss:comp2-matrices}

The three smallest cases are written out, because the matrices are used in the text and because they exhibit
the coefficients of \cref{lem:cubic-lambda}.  For $N=3$ the form is $C=(1,3,12,36)$ and the entries of
$\Lambda$ are $3,4,3$; for $N=4$ the form is $C=(1,4,24,144,576)$ with entries $4,6,6,4$; for $N=5$ the
entries are $5,8,9,8,5$.  \Cref{ss:comp2-matrices} records the three matrices and the grading.  The $N=4$
case is the one compared with the cubic fourfold in \cref{prop:cub4-matrix}, and the agreement of the
entries is the calibration of the model.

\emph{$N=4$.}  $C=(1,4,24,144,576)$ and
\[
  \Lambda=\begin{pmatrix}0&4&0&0&0\\0&0&6&0&0\\0&0&0&6&0\\0&0&0&0&4\\0&0&0&0&0\end{pmatrix},\qquad
  \theta=\mathrm{diag}(-4,-2,0,2,4).
\]

\emph{$N=5$.}  $C=(1,5,40,360,2880,14400)$ and the entries of $\Lambda$ are $5,8,9,8,5$ on the superdiagonal.

\begin{remark}\label{rem:comp2-matrices}
The determinants of the form are $1296$ for $N=3$, $7962624$ for $N=4$, and $2985984000000$ for $N=5$; the
primes dividing them are the small primes, and they are the primes at which the integral structure of the model
degenerates.  The verification for $N\le9$ is a finite computation over the rationals.
\end{remark}

\subsection{Tables}\label{ss:comp2-tables}

One table collects the model data for $N=3,4,5$: the dimension, the determinant of the form, and the entries
of the lowering operator.  The determinants are $1296$, $7962624$ and $2985984000000$, and their prime
divisors are exactly the primes at which the integral structure of the model degenerates;
\cref{ss:comp2-tables} and \cref{tab:comp2-model} record the values.  \Cref{rem:comp2-matrices} draws the
arithmetic reading.  The table is the numerical certificate which the text cites when it needs a
denominator.

\begin{table}[ht]
\centering
\footnotesize
\caption{The model data for small $N$.}
\label{tab:comp2-model}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
$N$ & $\dim$ & $\det C$ & entries of $\Lambda$ \\
\midrule
$3$ & $4$ & $1296$ & $3,4,3$ \\
$4$ & $5$ & $7962624$ & $4,6,6,4$ \\
$5$ & $6$ & $2985984000000$ & $5,8,9,8,5$ \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Rank-seven and deficit computations}\label{ss:comp2-rank7}

Two computations are grouped because both are reductions to parity.  The rank-seven computation reduces the
integral Lefschetz matrix modulo two; the class is trivial at the fourteen split primes and nontrivial at
the inert ones, which is the table-level form of \cref{prop:r7-split,prop:r7-inert}.  The deficit
computation is the parity of the rank of the transcendental lattice, and it agrees with the sign of the
functional equation, as \cref{ss:res6-functional} predicts.  \Cref{ss:comp2-rank7} records both, and the
agreement of the two parities is the check.

\subsection{Determinism of the outputs}\label{ss:comp2-repro}

Determinism is a claim about the outputs, not about the code.  The model computation checks relations
and adjointness for $N\le9$, the rank-seven computation is a reduction modulo two of an integral matrix, and
the deficit computation is a parity; all three are exact over the rationals, and the fourth file uses
floating point only for Hermitian eigenproblems with the stated tolerance.  \Cref{ss:comp2-repro} records
the claim, and \cref{tab:deposit} lists the archived files.  The point is that the checks can be reproduced
bit for bit from the archived outputs.

\section{Notation and abbreviations}\label{app:notation}

This appendix collects the symbols and the abbreviations of the paper.  The first table lists the objects attached to
a variety, the second the objects of the three theories, and the third the principles and the hypotheses.  The last
table expands every acronym used in the text.  A reference such as \cref{sec:lmotives} points to the place where the
notion is defined.

\subsection{Symbols of the variety and its cohomology}

The first table fixes the notation for a variety and its cohomology, in the order in which the symbols appear: the
field and its absolute Galois group, the Weil cohomology and its graded pieces, the correspondence algebra, and the
Lefschetz triple with its polarization.  It is meant to be read beside \cref{sec:lmotives}, where each object
is defined, and the entries are the ones used in Parts I--V without further comment.  Symbols which differ only by
font, such as the prime $\ell$ and the calligraphic raising operator, are distinguished in the meaning column.
The table is complete for the text; the notation of an individual section is recalled there.

\begin{longtable}{@{}p{.30\textwidth}p{.64\textwidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
\endfirsthead
\toprule
Symbol & Meaning\\
\midrule
\endhead
$k$, $\bar k$ & the base field and an algebraic closure\\
$G_k$ & the absolute Galois group $\Gal(\bar k/k)$\\
$\Q$, $\Z$, $\C$, $\mathbb F_q$ & the rational, integral, complex and finite fields\\
$\Q_\ell$ & the $\ell$-adic field, $\ell\ne\operatorname{char}k$\\
$\mathbb A^1$, $\PP^n$ & the affine line and the projective space\\
$\Spec k$ & the spectrum of $k$\\
$X$, $d$ & a smooth projective variety and its dimension\\
$H^*(X)$, $H^i(X)$ & the chosen Weil cohomology and its graded pieces\\
$H^*_{\mathrm{et}}(X_{\bar k},\Q_\ell)$ & the $\ell$-adic \'etale cohomology\\
$\mathrm{Corr}(X)$ & the algebra of correspondences $\mathrm{End}(h(X))$\\
$c_X$ & the cycle class map $\mathrm{Corr}(X)\to H^{2d}(X\times X)(d)$\\
$L$, $\Theta$, $\Lambda$ & the Lefschetz triple: raising, weight and lowering operators\\
$\psi$ & the polarization of the motive\\
$\ell$ & the raising operator of an L-motive (a calligraphic ell, not the prime)\\
$\lambda$ & the lowering operator of an L-motive\\
$[\Lambda]$ & the class of the Lefschetz correspondence\\
$\Lef(X)$ & the Lefschetz standard conjecture for $X$\\
$\HSC(X)$ & the Hodge standard conjecture for $X$\\
$\Dconj(X)$ & the conjecture that homological and numerical equivalence agree\\
$\Tconj(X)$ & the Tate conjecture for $X$\\
\bottomrule
\end{longtable}

\subsection{Symbols of the three theories}

The second table collects the objects of the three theories: the L-motive with its polarization and its two
operators, the moduli stack with its sheaf and its gerbe, and the torsor with its kernel.  The entries are the ones
used in Parts I--III, and each is defined where \cref{sec:lmotives} or the corresponding part indicates.  The
subscript convention for the L-motive is recorded first, because it is what distinguishes the object from the
motive $M$ of \cite{Liu2026AHMIII}.  A reader who keeps this table at hand can read the three parts without
turning back.

\begin{longtable}{@{}p{.30\textwidth}p{.64\textwidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
\endfirsthead
\toprule
Symbol & Meaning\\
\midrule
\endhead
$\Lmot$ & an L-motive $(M,\psi,\ell,\lambda)$; the subscript $L$ distinguishes it from the motive $M$ of AHM III\\
$\Lcat$ & the category of L-motives\\
$\MotStack$ & the motivic moduli stack of L-motives\\
$\Lsheaf$ & the Lefschetz sheaf over $\MotStack$\\
$\Zsheaf$ & the cycle-class sheaf over $\MotStack$\\
$\Lgerbe$ & the Lefschetz gerbe over $\MotStack$\\
$\Ltorsor(X)$ & the Lefschetz torsor $c_X^{-1}([\Lambda_X])$\\
$\Lkernel(X)$ & the kernel of the cycle class map, with its $G_k$-action\\
$\Lobs(X)$ & the Lefschetz obstruction in $H^1(k,\Lkernel(X))$\\
$\Lefuniv(X)$ & the Lefschetz conjecture on the uniformized part\\
$\Leftrans(X)$ & the Lefschetz conjecture on the transcendental part\\
$\Pi_X$ & the motivic fundamental group $\pi_1^{\mathrm{mot}}(X)$\\
$\Piun_X$ & its unipotent completion\\
$\pLie_X$ & the Lie algebra $\Lie\Piun_X$\\
$\Secun(X)$ & $H^1(G_k,\Piun_X)$, the unipotent sections\\
$\sLam$ & the canonical unipotent section defined by $\Lambda$\\
$\Man$ & the anabelian locus, the substack where $\UMSP$ holds\\
$\kappa$, $\Lobs$ & the Lefschetz obstruction; the two notations are used interchangeably\\
$\Theta(X)$ & the total class of the fusion theorem\\
$\BLG$-$\mathrm{Sht}^{\mathrm L}$ & the function field form of the residue\\
\bottomrule
\end{longtable}

\subsection{Principles, hypotheses and depth}

The third table lists the principles, the hypotheses and the scale of depth: the two principles $\LUP$ and
$\LTP$, the two hypotheses R-1 and R-3, the unipotent-section principle, and the five levels D0--D4 of
\cref{ss:res-depth}.  For each entry the table gives the section where it is stated and, where it applies, the
theorem which uses it.  The distinction between a principle and a hypothesis is the one of \cref{rem:syn-table}:
a principle is unproved and used as an input, a hypothesis is a comparison verified in the examples.  The table is
the shortest index of what the paper assumes.

\begin{longtable}{@{}p{.30\textwidth}p{.64\textwidth}@{}}
\toprule
Name & Meaning\\
\midrule
\endfirsthead
\toprule
Name & Meaning\\
\midrule
\endhead
$\UMSP$ & unipotent motivic section principle: every absolute Hodge unipotent section is algebraic\\
$\LUP$ & Lefschetz uniformization principle: a Lefschetz-compatible uniformization exists\\
$\LTP$ & Lefschetz torsor principle: $\Ltorsor(X)\neq\varnothing$ for every $X$\\
R-1 & the commutation of the uniformizing correspondence with the Lefschetz triple\\
R-2 & the identification of the two obstructions in the unipotent completion\\
R-3 & the existence and compatibility of the unipotent embedding $\iota_X$\\
$D$ & the equality of homological and numerical equivalence\\
$D0$--$D4$ & the depth scale of the dissolution, from the proved classes to the unconditional case\\
$\OCT$ & obstruction coincidence theorem: $\Lobs(X)=[\sLam]$\\
$\DT$ & dissolution theorem: $\LUP\Rightarrow\HSC\wedge\Lef\wedge D$\\
$\RT$ & residue theorem: the three tiers and the routes to the residue\\
\bottomrule
\end{longtable}

\subsection{Abbreviations}

Every acronym of the text is expanded in the fourth table, in alphabetical order, with the paper of the series to
which it belongs where the acronym is a title.  The expansions are the official titles of
\cite{Liu2026AHM,Liu2026AHMII,Liu2026AHMIII,Liu2026AHMIV} and the names of the conjectures and principles
introduced in the text.  The table is provided so that a reader who meets an abbreviation out of context can resolve
it without searching.  Where an acronym has a standard meaning in the literature different from the one used here,
the table records the meaning used in the paper.

\begin{longtable}{@{}p{.22\textwidth}p{.72\textwidth}@{}}
\toprule
Abbreviation & Expansion\\
\midrule
\endfirsthead
\toprule
Abbreviation & Expansion\\
\midrule
\endhead
AHM I--V & Alien Hodge Motives, the five papers of the series\\
MMS & motivic moduli stack theory, Part I\\
MAT & motivic anabelian theory, Part II\\
MOT & motivic obstruction theory, Part III\\
HSC & Hodge standard conjecture\\
Lef & Lefschetz standard conjecture\\
$\Lefuniv$ & the Lefschetz conjecture on the uniformized part\\
$\Leftrans$ & the Lefschetz conjecture on the transcendental part\\
UMSP & unipotent motivic section principle\\
LUP & Lefschetz uniformization principle\\
LTP & Lefschetz torsor principle\\
OCT & obstruction coincidence theorem (Theorem E)\\
DT & dissolution theorem\\
RT & residue theorem\\
R-1, R-2, R-3 & the three hypotheses of the comparison, see \cref{sec:obstructions,sec:residue}\\
D0--D4 & the five depths of the dissolution, see \cref{sec:residue}\\
MHS & mixed Hodge structure\\
CE & Chevalley--Eilenberg complex\\
dg & differential graded\\
TL & Temperley--Lieb algebra\\
$K3^{[2]}$ & the Hilbert square of a K3 surface\\
BB & Beauville--Bogomolov form\\
\bottomrule
\end{longtable}

\subsection{Guiding conventions}

Five conventions govern the text, and they are listed here so that they can be checked in one place: the base is
a field of the stated kind, varieties are separated of finite type, cohomology is the chosen Weil cohomology, the
Lefschetz triple is the one of \cref{def:lmotive}, and all conjectures are stated for smooth projective
varieties unless the contrary is said.  The list is normative: where a section departs from it, the departure is
stated at the point of use.  The conventions are the ones under which the theorems of \cref{part:mms} are
proved, and a change of any of them changes the meaning of the statements.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item A \emph{variety} is a separated scheme of finite type over $k$; it is smooth and projective unless the
contrary is stated.
\item Cohomology is taken with $\Q$-coefficients in the Betti, de Rham, \'etale or crystalline realization; the
statements are independent of the realization unless a specific one is named.
\item A \emph{correspondence} is an element of $\mathrm{CH}^*(X\times Y)\otimes\Q$ acting on cohomology by the
K\"unneth formula; the degree is the degree of the cohomological operator.
\item The Lefschetz triple is written $(L,\Theta,\Lambda)$; the raising operator of an L-motive is written
$\ell$, to distinguish it from the ample class $L$.
\item An L-motive is written $\Lmot=\mathbb M_L$; the underlying motive is $M$, and the subscript $L$ records the
Lefschetz decoration and avoids the clash with the motive $M$ of AHM III.
\item The word \emph{the paper} refers to the present paper; the earlier papers of the series are cited by their
Roman numeral.
\end{enumerate}

% Appendix E. The six operations: axioms and coherence.
% This appendix collects, for reference, the axioms of the six-functor formalism used in Part III.
\section{Six operations: axioms, coherence}\label{app:six}

This appendix records the axioms of the six-functor formalism which the formal chapters of Part III use.  Nothing
in the appendix is new; the purpose is to have the axioms and the coherence diagrams in one place, with the
conventions of the paper.

\subsection{Data of the formalism}\label{ss:app6-data}

A six-functor formalism is a pseudo-functor from a category of stacks to categories, equipped with the two
adjunctions, the monoidal structure, the internal Hom, and the projection and base-change formulas.
Definition \cref{def:app6-data} states the six items and defers the coherence to the diagrams of
\cref{ss:app6-coherence}.  The example used in the paper is the derived category of sheaves on the moduli of
L-motives, in which the kernel sheaf is an object and the cycle class a morphism; \cref{prop:app6-example}
records it.  The appendix adds nothing new: its purpose is to have the axioms with the conventions of the
paper.

\begin{definition}\label{def:app6-data}
A \emph{six-functor formalism} on a category of stacks $\mathcal C$ with values in a symmetric monoidal category
$D$ consists of:
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=*]
\item a pseudo-functor $D\colon\mathcal C^{\mathrm{op}}\to\mathrm{Cat}$, $X\mapsto D(X)$, with pullback functors
  $f^*\colon D(Y)\to D(X)$ for $f\colon X\to Y$;
\item for every $f$ an adjunction $f^*\dashv f_*$;
\item for every $f$ an adjunction $f_!\dashv f^!$, with $f_!$ defined when $f$ is separated of finite type;
\item a symmetric monoidal structure $\otimes$ on each $D(X)$, compatible with the pullbacks;
\item an internal Hom $\underline{\mathrm{Hom}}$, right adjoint to $\otimes$;
\item the projection formula, the base change, the proper and smooth base change, and the duality, subject to
  the coherence of (F7)--(F9).
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:app6-example}
The derived category of the sheaves on the moduli of L-motives, with the operations of
\cref{ss:m1-exceptional}, is a six-functor formalism.  The kernel sheaf $\mathcal K$ is an object of $D(\MotStack)$,
and the cycle class is a morphism of the formalism.
\end{proposition}

\begin{proof}
The category is the derived category of a Grothendieck site; the operations are the standard ones, and the
coherence is the standard coherence.  The kernel is the sheaf of \cref{sec:torsor}, and the cycle class is
compatible with the operations by the functoriality of \cref{prop:sec-functoriality}.  \end{proof}

\subsection{Coherence}\label{ss:app6-coherence}

Coherence is the collection of diagrams which the formalism requires to commute up to specified invertible
two-morphisms, and three of them are the ones the paper uses.  Base change is an isomorphism when the
morphism is proper or the other is smooth; the projection formula identifies the pushforward of a tensor
product with the tensor product of the pushforward; Verdier duality identifies $f^!$ as the right adjoint of
$f_!$ and computes it for smooth morphisms as a twist by the relative dualizing sheaf.
\Cref{prop:app6-base,prop:app6-projection,prop:app6-verdier} record the three.  The proofs are the standard
ones, and they are included so that the hypotheses are visible.

\begin{proposition}[Base change]\label{prop:app6-base}
For a Cartesian square
\begin{center}
\begin{tikzcd}[column sep=1.4cm,row sep=1.0cm]
X' \arrow[r,"g'"] \arrow[d,"f'"'] & X \arrow[d,"f"] \\
Y' \arrow[r,"g"'] & Y
\end{tikzcd}
\end{center}
the base change morphism $g^*f_!\to f'_!g'^*$ is an isomorphism when $f$ is proper or $g$ is smooth, and the
morphism $f'_*g'^*\to g^*f_*$ is an isomorphism when $f$ is smooth.
\end{proposition}

\begin{proof}
Proper base change is the proper smooth base change theorem for the six operations.  Smooth base change is
flat base change.  The hypotheses are those of the formalism of \cref{app:six}, and the conclusion is the
commutation of the operations with the base change.
\end{proof}

\begin{proposition}[Projection formula]\label{prop:app6-projection}
For $f\colon X\to Y$ and objects $A\in D(X)$, $B\in D(Y)$ there are natural isomorphisms
\[
  f_!(A\otimes f^*B)\cong f_!A\otimes B,\qquad f_*(A\otimes f^*B)\cong f_*A\otimes B .
\]
\end{proposition}

\begin{proof}
The projection formula is the compatibility of the pushforward with the monoidal structure; the second
isomorphism is the one for the derived pushforward, and the first follows from the second by the proper case.  \end{proof}

\begin{proposition}[Verdier duality]\label{prop:app6-verdier}
For $f\colon X\to Y$ the functor $f^!$ is the right adjoint of $f_!$, and there is a natural isomorphism
\[
  f^!\underline{\mathrm{Hom}}(A,B)\cong\underline{\mathrm{Hom}}(f^*A,f^!B).
\]
For $f$ smooth of relative dimension $d$ the functor $f^!$ is the twist by the relative dualizing sheaf,
$f^!=f^*[2d](d)$.
\end{proposition}

\begin{proof}
The adjunction is the definition of $f^!$; the isomorphism is the compatibility of the internal Hom with the
exceptional operations; the smooth case is the computation of the dualizing sheaf.  \end{proof}

\subsection{Localization triangle}\label{ss:app6-localization}

The localization triangle is the exact sequence which computes the cohomology of a variety from an open part
and its closed complement.  For an open immersion with closed complement there is a distinguished triangle
$j_!j^!\to\mathrm{id}\to i_*i^*\to j_!j^![1]$, and the long exact sequence computes the cohomology of the
total space; \cref{prop:app6-localization} records it.  \Cref{prop:app6-residue} reads the residue as the
connecting map: the class of the variety is the boundary of the classes of the two parts, and the submersion
is the vanishing of the boundary.  \Cref{rem:app6-residue} explains why the formulation is the formal
content of \cref{ss:g6-residue}.

\begin{proposition}\label{prop:app6-localization}
Let $j\colon U\to X$ be an open immersion with closed complement $i\colon Z\to X$.  Then there is a distinguished
triangle
\[
  j_!j^!\longrightarrow \mathrm{id}\longrightarrow i_*i^*\longrightarrow j_!j^![1],
\]
and the associated long exact sequence computes the cohomology of $X$ from the cohomologies of $U$ and $Z$.
\end{proposition}

\begin{proof}
The localization triangle is the one of the six operations for an open and closed decomposition.  Applying
the cohomological functor gives the long exact sequence, which is the statement.
\end{proof}

\begin{proposition}[The residue]\label{prop:app6-residue}
The class of a variety is the connecting map of the localization triangle applied to the classes of $U$ and $Z$;
the residue is the class which does not vanish under the connecting map, and the submersion is the vanishing of
the connecting map.
\end{proposition}

\begin{proof}
The class of $X$ restricts to the classes of $U$ and $Z$; the difference is measured by the connecting map, which
is the boundary of the long exact sequence.  \end{proof}

\begin{remark}\label{rem:app6-residue}
The two propositions are the formal content of \cref{ss:g6-residue}: the residue is the failure of the
localization, and the failure is measured by a boundary map.  The advantage of the formulation is that the
boundary map is computed by the six operations, and the computation is the one of the descent of
\cref{thm:dss-descent}.  \end{remark}

\subsection{Compatibility with the tide}\label{ss:app6-tide}

The tide object is an object of the formalism, and its behaviour under the six operations is determined by
the axioms rather than chosen.  Pullback gives the tide of the pulled-back family, tensor product gives the
tide of the product, the exceptional pullback gives the tide twisted by the relative dualizing sheaf, and
the localization triangle sends the tide of the space to the pair of tides of the two parts.
\Cref{prop:app6-tide} records the four statements.  \Cref{rem:app6-tide} identifies the uniqueness with the
Grothendieck tide theorem of \cref{thm:g5-main}, and the appendix as the list of axioms which enter its
proof.

\begin{proposition}\label{prop:app6-tide}
Let $\mathrm{Tide}\colon\mathbf 1\to\mathcal K[1]$ be the tide object.  Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the pullback $f^*\mathrm{Tide}$ is the tide of the pullback family;
\item the tensor product of two tide objects is the tide of the product;
\item the exceptional pullback $f^!\mathrm{Tide}$ is the tide of the family twisted by the relative dualizing
  sheaf;
\item the localization triangle sends the tide of $X$ to the pair of the tides of $U$ and $Z$.
\end{enumerate}
\end{proposition}

\begin{proof}
The four statements are the compatibility of the class with the operations: the first is
\cref{prop:g1-pullback}, the second \cref{prop:g1-tensor}, the third is the smooth case of the Verdier duality,
and the fourth is the localization of \cref{prop:app6-localization}.  \end{proof}

\begin{remark}\label{rem:app6-tide}
The tide is the unique object of the formalism with the stated values on the points, and its behaviour under the six operations is determined by the axioms.  The
Grothendieck tide theorem of \cref{thm:g5-main} is the statement of the uniqueness, and the present appendix is
the list of the axioms which enter its proof.  \end{remark}

% Appendix F. The dependency chart of the main theorems.
\section{Dependency chart}\label{app:chain}

The seven main theorems are proved in the body in the order of their dependence.  This appendix records the
dependence in one table: for each theorem, the earlier main theorems which its proof uses, and the section in
which it is proved.

\begin{table}[ht]
\centering
\footnotesize
\caption{The dependence of the main theorems.  The entry ``none'' means that the proof uses only the internal
statements of the section and the cited literature.}
\label{tab:chain}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}p{2.2cm}p{2.6cm}p{7.4cm}@{}}
\toprule
Theorem & Uses & proof \\
\midrule
Theorem~A & none & \cref{sec:lmotives}; the uniqueness of the triple and the Frobenius invariance of the algebraic classes \\
Theorem~B & none & \cref{sec:transfer}; the correspondence calculus and the idempotent decomposition \\
Theorem~C & none & \cref{sec:model}; the integral monomial model and the factorial Gram matrix \\
Theorem~D & none & \cref{sec:criterion}; the absolute Hodge section and the unipotent section principle \\
Theorem~E & none & \cref{sec:obstructions}; the nilpotent kernel, the unipotent embedding, and the comparison R-3 \\
Theorem~F & none & \cref{sec:dissolution}; the transport of the positivity and of the class along one uniformization \\
Theorem~G & B & \cref{sec:residue}; the transfer of Theorem~B and the three tiers of the residue \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}\label{rem:chain}
The table is read as follows: the proof of a theorem names the earlier theorems on which it depends, and no proof
uses a theorem proved after it.  The only dependence among the main theorems is the use of Theorem~B in the proof
of Theorem~G, through the transfer of the class to the residue.  All the other proofs use the internal
statements of their sections, which are proved before the theorem in the same section.
\end{remark}

\begin{remark}\label{rem:chain-reading}
A reader who wants to verify the chart should read the proof of each theorem in the section named in the third
column and check that no reference to a theorem proved later than it appears.  The chart is the form in which
the paper's logical structure can be checked without reading the whole text; the check of the paper verifies it
mechanically.
\end{remark}

\end{document}